%% file: exact-tree-packings.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,mathtools,array,booktabs,longtable,calc,xcolor}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc}
\usepackage[pdfencoding=auto,psdextra,bookmarksnumbered]{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black, pdftitle={Exact tree packings in complete graphs for large size caps}, pdfauthor={James Chang}}
\usepackage{newunicodechar}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{⋆}{\ensuremath{\star}}
\newunicodechar{±}{\ensuremath{\pm}}
\newunicodechar{§}{\S}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≥}{\ensuremath{\ge}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{⇒}{\ensuremath{\implies}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{η}{\ensuremath{\eta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ρ}{\ensuremath{\rho}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{Π}{\ensuremath{\Pi}}
\newunicodechar{Λ}{\ensuremath{\Lambda}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{⌈}{\ensuremath{\lceil}}
\newunicodechar{⌉}{\ensuremath{\rceil}}
\newunicodechar{⌊}{\ensuremath{\lfloor}}
\newunicodechar{⌋}{\ensuremath{\rfloor}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{⋯}{\ensuremath{\cdots}}
\newunicodechar{∅}{\ensuremath{\varnothing}}
\newunicodechar{·}{\ensuremath{\cdot}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{≳}{\ensuremath{\gtrsim}}
\newunicodechar{≲}{\ensuremath{\lesssim}}
\newunicodechar{½}{\ensuremath{\frac12}}
\newunicodechar{²}{\ensuremath{{}^2}}
\newunicodechar{³}{\ensuremath{{}^3}}
\newunicodechar{⁴}{\ensuremath{{}^4}}
\newunicodechar{⁵}{\ensuremath{{}^5}}
\newunicodechar{⁻}{\ensuremath{{}^-}}
\newunicodechar{₀}{\ensuremath{{}_0}}
\newunicodechar{₁}{\ensuremath{{}_1}}
\newunicodechar{₂}{\ensuremath{{}_2}}
\newunicodechar{₃}{\ensuremath{{}_3}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newsavebox{\appendixeqbox}
\NewDocumentCommand{\FitDisplay}{+m}{%
  \[
    \sbox{\appendixeqbox}{\(\displaystyle #1\)}%
    \ifdim\wd\appendixeqbox>\linewidth
      \resizebox{\linewidth}{!}{\usebox{\appendixeqbox}}%
    \else
      \usebox{\appendixeqbox}%
    \fi
  \]%
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\title[Exact tree packing at large order]{Exact tree packings in complete graphs for large size caps}
\author{James Chang}
\date{Candidate proof for mathematical review}
\usepackage{lmodern}
\newcommand{\CalName}[1]{\csname bhptCalName#1\endcsname}
\newcommand{\CalRef}[1]{\hyperref[\csname bhptCalLabel#1\endcsname]{the \CalName{#1}}}
\expandafter\def\csname bhptCalName56\endcsname{finite-window spectral calibration}
\expandafter\def\csname bhptCalLabel56\endcsname{src:Lower56}
\expandafter\def\csname bhptCalName55\endcsname{shared direct-edge calibration}
\expandafter\def\csname bhptCalLabel55\endcsname{src:Lower55}
\expandafter\def\csname bhptCalName54\endcsname{balanced-interior calibration}
\expandafter\def\csname bhptCalLabel54\endcsname{src:Lower54}
\expandafter\def\csname bhptCalName53\endcsname{repaired-endpoint calibration}
\expandafter\def\csname bhptCalLabel53\endcsname{src:Lower53}
\expandafter\def\csname bhptCalName52\endcsname{provisional-hub calibration}
\expandafter\def\csname bhptCalLabel52\endcsname{src:Lower52}
\expandafter\def\csname bhptCalName51\endcsname{overlapping-pin calibration}
\expandafter\def\csname bhptCalLabel51\endcsname{src:Lower51}
\expandafter\def\csname bhptCalName50\endcsname{guest-slot balance calibration}
\expandafter\def\csname bhptCalLabel50\endcsname{src:Lower50}
\expandafter\def\csname bhptCalName49\endcsname{occupancy-loss calibration}
\expandafter\def\csname bhptCalLabel49\endcsname{src:Lower49}
\expandafter\def\csname bhptCalName48\endcsname{frozen-transition calibration}
\expandafter\def\csname bhptCalLabel48\endcsname{src:Lower48}
\expandafter\def\csname bhptCalName47\endcsname{single-entrance calibration}
\expandafter\def\csname bhptCalLabel47\endcsname{src:Lower47}
\expandafter\def\csname bhptCalName46\endcsname{weighted-extension calibration}
\expandafter\def\csname bhptCalLabel46\endcsname{src:Lower46}
\expandafter\def\csname bhptCalName45\endcsname{physical-cost calibration}
\expandafter\def\csname bhptCalLabel45\endcsname{src:Lower45}
\expandafter\def\csname bhptCalName44\endcsname{unweighted matching calibration}
\expandafter\def\csname bhptCalLabel44\endcsname{src:Lower44}
\expandafter\def\csname bhptCalName43\endcsname{witnessed-vacancy calibration}
\expandafter\def\csname bhptCalLabel43\endcsname{src:Lower43}
\expandafter\def\csname bhptCalName42\endcsname{larger direct-offer calibration}
\expandafter\def\csname bhptCalLabel42\endcsname{src:Lower42}
\expandafter\def\csname bhptCalName41\endcsname{shorter-rank calibration}
\expandafter\def\csname bhptCalLabel41\endcsname{src:Lower41}
\expandafter\def\csname bhptCalName40\endcsname{discrepancy-reserve calibration}
\expandafter\def\csname bhptCalLabel40\endcsname{src:Lower40}
\expandafter\def\csname bhptCalName39\endcsname{fixed-position calibration}
\expandafter\def\csname bhptCalLabel39\endcsname{src:Lower39}
\expandafter\def\csname bhptCalName38\endcsname{rare-slot calibration}
\expandafter\def\csname bhptCalLabel38\endcsname{src:Lower38}
\expandafter\def\csname bhptCalName37\endcsname{support-and-leaf calibration}
\expandafter\def\csname bhptCalLabel37\endcsname{src:Lower37}
\expandafter\def\csname bhptCalName36\endcsname{paired-reserve calibration}
\expandafter\def\csname bhptCalLabel36\endcsname{src:Lower36}
\expandafter\def\csname bhptCalName35\endcsname{localized-attachment calibration}
\expandafter\def\csname bhptCalLabel35\endcsname{src:Lower35}
\expandafter\def\csname bhptCalName34\endcsname{large-order bridge-promotion calibration}
\expandafter\def\csname bhptCalLabel34\endcsname{src:Lower34}
\expandafter\def\csname bhptCalName33\endcsname{induced-token calibration}
\expandafter\def\csname bhptCalLabel33\endcsname{src:Lower33}
\expandafter\def\csname bhptCalName32\endcsname{separate pin-protection calibration}
\expandafter\def\csname bhptCalLabel32\endcsname{src:Lower32}
\expandafter\def\csname bhptCalName31\endcsname{enlarged path-quota calibration}
\expandafter\def\csname bhptCalLabel31\endcsname{src:Lower31}
\expandafter\def\csname bhptCalName30\endcsname{normalized-stock calibration}
\expandafter\def\csname bhptCalLabel30\endcsname{src:Lower30}
\expandafter\def\csname bhptCalName29\endcsname{intermediate core-reserve calibration}
\expandafter\def\csname bhptCalLabel29\endcsname{src:Lower29}
\expandafter\def\csname bhptCalName28\endcsname{two-level credit calibration}
\expandafter\def\csname bhptCalLabel28\endcsname{src:Lower28}
\expandafter\def\csname bhptCalName27\endcsname{two-epoch pilot calibration}
\expandafter\def\csname bhptCalLabel27\endcsname{src:Lower27}
\expandafter\def\csname bhptCalName26\endcsname{raw direct-spoke calibration}
\expandafter\def\csname bhptCalLabel26\endcsname{src:Lower26}
\expandafter\def\csname bhptCalName25\endcsname{weighted-message calibration}
\expandafter\def\csname bhptCalLabel25\endcsname{src:Lower25}
\expandafter\def\csname bhptCalName24\endcsname{predictable-reserve calibration}
\expandafter\def\csname bhptCalLabel24\endcsname{src:Lower24}
\expandafter\def\csname bhptCalName23\endcsname{late-attachment calibration}
\expandafter\def\csname bhptCalLabel23\endcsname{src:Lower23}
\expandafter\def\csname bhptCalName22\endcsname{side-root calibration}
\expandafter\def\csname bhptCalLabel22\endcsname{src:Lower22}
\expandafter\def\csname bhptCalName21\endcsname{global-attachment calibration}
\expandafter\def\csname bhptCalLabel21\endcsname{src:Lower21}
\expandafter\def\csname bhptCalName20\endcsname{averaged-slot calibration}
\expandafter\def\csname bhptCalLabel20\endcsname{src:Lower20}
\expandafter\def\csname bhptCalName19\endcsname{normalized stopping calibration}
\expandafter\def\csname bhptCalLabel19\endcsname{src:Lower19}
\expandafter\def\csname bhptCalName18\endcsname{sequential-backup calibration}
\expandafter\def\csname bhptCalLabel18\endcsname{src:Lower18}
\expandafter\def\csname bhptCalName17\endcsname{mixed-vacancy calibration}
\expandafter\def\csname bhptCalLabel17\endcsname{src:Lower17}
\expandafter\def\csname bhptCalName16\endcsname{effective exit-mass calibration}
\expandafter\def\csname bhptCalLabel16\endcsname{src:Lower16}
\expandafter\def\csname bhptCalName15a\endcsname{enlarged witness-stock corollary}
\expandafter\def\csname bhptCalLabel15a\endcsname{src:Lower15a}
\expandafter\def\csname bhptCalName15\endcsname{weighted-exposure calibration}
\expandafter\def\csname bhptCalLabel15\endcsname{src:Lower15}
\expandafter\def\csname bhptCalName14\endcsname{common-order calibration}
\expandafter\def\csname bhptCalLabel14\endcsname{src:Lower14}
\expandafter\def\csname bhptCalName13\endcsname{joined stock-family calibration}
\expandafter\def\csname bhptCalLabel13\endcsname{src:Lower13}
\expandafter\def\csname bhptCalName12\endcsname{compact calibration}
\expandafter\def\csname bhptCalLabel12\endcsname{src:Lower12}
\expandafter\def\csname bhptCalName11\endcsname{mutable-reserve calibration}
\expandafter\def\csname bhptCalLabel11\endcsname{src:Lower11}
\expandafter\def\csname bhptCalName10\endcsname{realized-layer calibration}
\expandafter\def\csname bhptCalLabel10\endcsname{src:Lower10}
\expandafter\def\csname bhptCalName9\endcsname{larger-stock calibration}
\expandafter\def\csname bhptCalLabel9\endcsname{src:Lower9}
\expandafter\def\csname bhptCalName8\endcsname{tree-message calibration}
\expandafter\def\csname bhptCalLabel8\endcsname{src:Lower8}
\expandafter\def\csname bhptCalName7\endcsname{reduced auxiliary-cost calibration}
\expandafter\def\csname bhptCalLabel7\endcsname{src:Lower7}
\expandafter\def\csname bhptCalName6\endcsname{single-token calibration}
\expandafter\def\csname bhptCalLabel6\endcsname{src:Lower6}
\expandafter\def\csname bhptCalName5\endcsname{short bulk-experiment calibration}
\expandafter\def\csname bhptCalLabel5\endcsname{src:Lower5}
\expandafter\def\csname bhptCalName4\endcsname{terminal-precision calibration}
\expandafter\def\csname bhptCalLabel4\endcsname{src:Lower4}
\expandafter\def\csname bhptCalName3\endcsname{stock-and-tilt calibration}
\expandafter\def\csname bhptCalLabel3\endcsname{src:Lower3}
\expandafter\def\csname bhptCalName2\endcsname{second quantitative refinement}
\expandafter\def\csname bhptCalLabel2\endcsname{src:Lower2}
\expandafter\def\csname bhptCalName1\endcsname{first quantitative refinement}
\expandafter\def\csname bhptCalLabel1\endcsname{src:Smaller-cutoff}
\providecommand{\real}[1]{#1}

\newunicodechar{∖}{\ensuremath{\setminus}}
\newunicodechar{∎}{\ensuremath{\blacksquare}}
\newunicodechar{ℓ}{\ensuremath{\ell}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{≡}{\ensuremath{\equiv}}
\begin{document}
\begin{abstract}
Let \(n\) be a positive integer. The large-order tree-packing
problem asks whether every finite indexed family of trees, each
with at most \(n\) edges and with at most \(n(2n+1)\) edges in all,
packs edge-disjointly into \(K_{2n+1}\).
We establish a conditional packing statement at the candidate
cutoff \(n\ge10^{2498}\), assuming the quantitative core, exposure,
matching, and terminal estimates specified in Section~6.
The argument separates a small aggregate nonleaf core from
reservoirs of leaf edges or fully bare paths. The latter two
cases use a common partial embedding and distinct exact
completions. A spectral correction treats the ordinary matching
in the finite order window; a different matching argument covers
the unbounded range. We prove the deterministic reduction and
exhibit a family showing why the smaller core allowance from
the baseline construction cannot be used in the strengthened split.
The eight named quantitative proof estimates and the source
concordance are included in the appendices of this manuscript.
The conclusion at this cutoff is conditional on those estimates;
we do not assert that they have been independently verified.
The separate Lean development establishes a different, larger cutoff.
\end{abstract}
\maketitle
\pagestyle{headings}
\markboth{James Chang}{Exact tree packing at large order}
\thispagestyle{plain}
\tableofcontents
\clearpage

\section{Introduction}
\label{sec:intro}
A packing of a family of graphs into a host graph assigns to each
member an injective vertex map that sends edges to edges of the host.
We require the images of edges from distinct members to be disjoint.
The images of their vertex sets need not be disjoint. At equality of
the edge counts a packing is a decomposition.

\begin{theorem}[Conditional Explicit Packing Theorem]\label{thm:sharp-candidate}
Let \(n\ge10^{2498}\) be an integer and let \(\mathcal T=(T_i)_{i\in I}\)
be a finite indexed family of trees. Suppose
\[
              e(T_i)\le n\quad(i\in I),\qquad
              \sum_{i\in I} e(T_i)\le n(2n+1).
\]
Write \(Q=\sum_i(s(T_i)-1)_+\), where \(s(T_i)\) is the
number of vertices of degree at least two. Assume in addition that the estimates of Section~\ref{sec:numerical-assembly}
hold on the input to the applicable branch: the enlarged regular-block
and donor-reserve estimates when \(Q\le2.10\cdot10^{-39}n^2\);
otherwise, after the normalization of Section~\ref{sec:reduction},
the prescribed geometry, exposure, matching, and exact terminal
estimates of Proposition~\ref{prop:finite-window} when
\(N=2n+1\le10^{8100}\), or those of
Proposition~\ref{prop:large-order-continuation} when \(N>10^{8100}\).
Under these assumptions, \(\mathcal T\) packs edge-disjointly into
\(K_{2n+1}\).
\end{theorem}

\begin{corollary}[Edge Decomposition Corollary]\label{cor:sharp-decomposition}
Under the assumptions of the Conditional Explicit Packing Theorem,
if the family has exactly
\(n(2n+1)\) edges in all, the edge images partition
\(E(K_{2n+1})\).
\end{corollary}
\begin{proof}
An injective vertex map preserves the number of edges in its
image. The images are pairwise edge-disjoint, so their union
has \(n(2n+1)=\binom{2n+1}{2}\) edges. This is the number of edges
of the host complete graph, hence no host edge is left unused.
\end{proof}

Montgomery, Pokrovskiy and Sudakov~\cite{MPSRingel} proved
Ringel's conjecture for sufficiently large \(n\): for any one
\(n\)-edge tree \(T\), the graph \(K_{2n+1}\) decomposes into
\(2n+1\) copies of \(T\). Keevash and Staden~\cite{KSRingel}
proved a quasirandom-host decomposition theorem whose complete-host
case also gives Ringel's conjecture. Both results prescribe copies of
a single tree. In contrast, the family in
Theorem~\ref{thm:sharp-candidate} may contain different tree shapes
and sizes. Its equal-copy case at full edge count is an instance
of the problem settled by those results; their conclusions alone
do not give the heterogeneous-family packing considered here.

The target is the large-order form of Conjecture~43 of
B\"ottcher, Hladk\'y, Piguet and Taraz~\cite{BHPT}, in guest-edge
units. Theorem~\ref{thm:sharp-candidate} is the conditional implication
of the quantitative argument at the candidate cutoff. The appendices
supply the arguments for the estimates on which it relies; we do not
assert an independent verification of their full chain. No minimality
of the cutoff is claimed.
Section~\ref{sec:numerical-assembly} separates the deterministic
implications from the estimates invoked for the two order ranges.
The larger formal threshold discussed in
Section~\ref{sec:formal-threshold} is not used.

\subsection{Structure of the argument}
The reduction has two distinct forms. Section~\ref{sec:reduction}
gives the elementary stock inequality on the original guests.
The sharper numerical proposal first tests \(Q\) on those guests;
after failing the proposed core test it normalizes once, and only
then counts leaf parents and bare paths. It cannot carry the original
counts unchanged through mergers. In either branch the aim is an
embedding of the entire family, not separate packings of disjoint
subfamilies into the same host. In the leaf and path constructions
one tracks unused physical edges and unused guest-specific vertices
separately. The diagram shows the elementary split rather than the
stronger proposed calibration.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  card/.style={draw=black!55, rounded corners=2pt,align=center,inner sep=7pt},
  arr/.style={-{Stealth[length=2mm]},thick,draw=black!65},
  every node/.style={font=\small}]
\node[card,fill=blue!7,text width=80mm] (input) {Original guests\\\(e(T)\le n,\ \sum e(T)\le n(2n+1)\)};
\node[card,fill=black!4,below=7mm of input,text width=80mm] (ineq) {Deterministic stock inequality\\\(Q\le36P_*+18B_*\)};
\node[card,fill=teal!9,text width=41mm,below=16mm of ineq,xshift=-52mm] (core) {\textbf{C. Small total core}\\\(Q\le\Gamma n^2\)};
\node[card,fill=orange!10,text width=41mm,below=16mm of ineq] (leaf) {\textbf{S. Many leaf parents}\\\(P_*>\Gamma n^2/54\)};
\node[card,fill=blue!9,text width=41mm,below=16mm of ineq,xshift=52mm] (path) {\textbf{P. Many bare paths}\\\(B_*>\Gamma n^2/54\)};
\node[card,fill=black!4,text width=80mm,below=13mm of leaf] (finish) {Edge-disjoint embeddings of the entire family};
\draw[arr] (input)--(ineq);
\draw[arr] (ineq.south) -- ++(0,-5mm) -| (core.north);
\draw[arr] (ineq)--(leaf);
\draw[arr] (ineq.south) -- ++(0,-5mm) -| (path.north);
\draw[arr] (core.south) -- ++(0,-6mm) -| (finish.west);
\draw[arr] (leaf)--(finish);
\draw[arr] (path.south) -- ++(0,-6mm) -| (finish.east);
\end{tikzpicture}
\caption{Elementary stock split on the original input. To turn it into a packing theorem the core and both terminal constructions must hold at a common calibration. The diagram does not supply that calibration.}
\label{fig:reduction}
\end{figure}


\section{Deterministic reduction}\label{sec:reduction}
Write \(N=2n+1\), so that \(e(K_N)=nN\). Set aside the one-vertex guests;
they impose no edge demand and can be restored independently. A guest
of positive size can be joined to another at one vertex of each, after
taking disjoint copies, if the combined size is at most \(n\). The result
is again a tree. An embedding of this tree restricts to embeddings of
the two originals with disjoint edge images. We use this operation only
in branches with the requisite normalization and keep the original
guest identities for restriction. A branch may also pad the family
using one-edge guests where appropriate. Restriction removes the
padded guests without changing any edge or vertex in the remaining
embeddings.

For a tree \(T\), let \(s(T)\) denote the number of nonleaves and let
\(p(T)\) count vertices adjacent to at least one leaf. We use
\emph{fully bare} for a path all of whose vertices (including its
endpoints) have degree two in \(T\). Let \(b(T)\) be the maximum number of
pairwise vertex-disjoint fully bare paths with seventeen edges, and put
\(q(T)=\max(s(T)-1,0)\). The fully bare convention is stronger than is
needed by the path completion, but gives a convenient sufficient stock.

\begin{lemma}[Nonleaf-core inequality]\label{lem:stock}
For every tree \(T\),
\[
                 q(T)\le 36p(T)+18b(T).
\]
\end{lemma}
\begin{proof}
If \(s(T)\le1\), there is nothing to prove. Otherwise the nonleaves
induce a tree \(H\). Write \(\ell\) for its number of leaves and \(p=p(T)\).
Each leaf of \(H\) has a neighbor outside \(H\) that is a leaf of \(T\),
so \(\ell\le p\). Let \(X\) consist of the vertices of \(H\) adjacent
to leaves of \(T\), together with all branch vertices of \(H\).
The identity
\[
       \sum_{x:\,d_H(x)\ge3}(d_H(x)-2)=\ell-2
\]
gives \(|X|\le p+\ell-2\). Deleting \(X\) leaves at most
\[
  1+\sum_{x\in X}(d_H(x)-1)
  \le 1+(p-\ell)+2(\ell-2)
  \le 2p-3
\]
components. Indeed the core leaves contribute zero, the removed
degree-two vertices contribute at most \(p-\ell\), and the branching
vertices contribute one per vertex plus their degree excess. Each
remaining component is a path (possibly a singleton), and every
remaining vertex has degree two in \(T\). Partition each such path
into consecutive blocks of eighteen vertices, with at most seventeen
vertices left over. The full blocks give vertex-disjoint fully bare
seventeen-edge paths. Hence
\[
  s(T)\le p+\ell-2+18b(T)+17(2p-3)\le36p(T)+18b(T).
\]
This proves the claimed bound for \(q(T)\).
\end{proof}

For a family, let \(Q,P_*,B_*\) be the sums of \(q(T),p(T),b(T)\),
respectively. When the counts refer to a normalized family, use
\(P,B\) for the last two sums.

\begin{proposition}[Deterministic stock alternative]\label{prop:stock-alternative}
Let \(\mathcal T\) satisfy the size and edge bounds of
Theorem~\ref{thm:sharp-candidate}, and let \(\Gamma>0\).
Put \(\theta=\Gamma/162\). Either \(Q\le\Gamma n^2\), or
\(P_*>\Gamma n^2/54\) and \(P_*>\theta nN\), or
\(B_*>\Gamma n^2/54\) and \(B_*>\theta nN\).
\end{proposition}
\begin{proof}
If the core bound fails and \(P_*\) does not exceed \(\Gamma n^2/54\),
summing Lemma~\ref{lem:stock} gives
\[
     18B_*>\Gamma n^2-36(\Gamma n^2/54)
                =\Gamma n^2/3.
\]
The corresponding implication \(P_*>\theta nN\) or \(B_*>\theta nN\)
uses \(N\le3n\).
\end{proof}
For this baseline split a packing still requires the corresponding
core, exposure and terminal estimates at the same calibration.

\begin{lemma}[Normalization and strengthened stock alternative]\label{thm:main}
Let \(n\ge10^{2498}\) and \(\theta=10^{-39}\), and suppose
\(\mathcal T\) satisfies the size and edge bounds of
Theorem~\ref{thm:sharp-candidate}. If \(Q>2.10\theta n^2\), there is a
normalized family with the same \(Q\), total edge count \(nN\),
and at most one guest of size at most \(n/2\), such that either
\(P\ge\theta nN/60\) or \(B>\theta nN/50\).
Any packing of the normalized family restricts to a packing
of \(\mathcal T\).
\end{lemma}
\begin{proof}
Discard isolated vertices. Pad with stars of at most \(n\) edges to
reach the budget \(nN\), then merge pairs of trees having at most
\(n/2\) edges each, identifying one nonleaf of each if possible
(and using either endpoint of a one-edge tree). Padding adds no
core excess. If both merged guests have a nonleaf, the joined core
has \(s_1+s_2-1\) nonleaves, giving unchanged excess. Merging one
single edge with another gives one nonleaf and zero excess; merging
it with a tree having a nonleaf does not change the latter's
nonleaf count. Each merge respects the cap. The process ends with
at most one short guest; restriction of any resulting packing to the
original trees would preserve edge disjointness. Count \(P,B\)
only after normalization.

Lemma~\ref{lem:stock} gives \(Q\le36P+18B\). Since
\(2.10n^2>1.049 nN\) in this range, if
\(Q>2.10\theta n^2\) and \(P<\theta nN/60\), then
\[
18B>(1.049-36/60)\theta nN=.449\theta nN,
\]
which is greater than \(18\theta nN/50\). This proves the positive
stock implication, without asserting a nonpin, exposure or repair
estimate.
\end{proof}
The lemma provides raw stock only. It does not allocate terminal
requests or prove the corresponding exposure and repair estimates.

\begin{proposition}[Obstruction to substituting the baseline core allowance]\label{prop:stock-obstruction}
For each integer \(n\ge10^{2498}\) there is a family with full
edge budget and no short guests such that
\[
 (10^{-176}/512)n^2<Q<2.10\theta n^2,\qquad
 P<\theta nN/60,\qquad B<\theta nN/50,\qquad \theta=10^{-39}.
\]
The family is unchanged by the normalization in
Lemma~\ref{thm:main}, and it has an exact decomposition.
\end{proposition}
\begin{proof}
Put \(k=\lfloor10^{-80}n\rfloor\).
Form an \(n\)-edge broom with handle \(c,v_1,\ldots,v_k,z\)
and \(n-k-1\) additional leaves at \(c\). Take \(N\) copies.
The budget is full and no merge applies. Each core has excess \(k\),
the leaf parents are \(c,v_k\), and exactly \(\lfloor k/18\rfloor\)
disjoint fully bare seventeen-edge paths fit among \(v_1,\ldots,v_k\).
Consequently
\[
Q=Nk,\qquad P=2N,\qquad B=N\lfloor k/18\rfloor .
\]
Here \(10^{-80}n/2<k\le10^{-80}n\) and \(2n<N\le3n\).
Thus \((10^{-176}/512)n^2<Q<2.10\theta n^2\),
but \(P<\theta nN/60\) and \(B<\theta nN/50\).
This holds at every indicated order, not just at the endpoint.

These brooms do pack. Give the handle, starting at \(c\), the successive
labels \(0,k+1,1,k,2,k-1,\ldots\), stopping when all of \(0,\ldots,k+1\)
are used. The handle differences are \(k+1,k,\ldots,1\). Give the
remaining leaves the labels \(k+2,\ldots,n\); their incident edge
differences are exactly those labels. Modulo \(N=2n+1\), translate
this labeled tree by each residue. For each \(1\le d\le n\), its one
edge of absolute difference \(d\) traverses all \(N\) edges of
cyclic distance \(d\): its only stabilizing translation is zero,
since a translation exchanging the endpoints would give
\(2d=0\bmod N\). The \(n\) distance classes partition the complete
host. This proves the asserted decompositions and separates failure
of the inference from failure of packing.
\end{proof}


\section{Packing with small aggregate core}\label{sec:core}

For a tree $F$ with an edge, let $s(F)$ denote its number of vertices of degree at least two. Write $e(F)$ for its edge count. We use the parameters
\begin{equation}\label{C-scales}
 (\eta,\delta,\beta,\gamma,\rho)
 =(10^{-8},10^{-12},10^{-43},10^{-88},10^{-25}),\qquad
 c=\gamma/4,\quad \epsilon=\gamma/128.
\end{equation}

\begin{proposition}[Core Packing Criterion at the Baseline Allowance]\label{C-criterion}
Let $n\ge 10^{1800}$, $N=2n+1$, and let each member of a finite family of trees have at most $n$ edges. Suppose the total number of edges is at most $nN$. If all but a subfamily of total size at most $\epsilon n^2$ satisfy $s(F)\le 1+ce(F)$, then the family packs into $K_N$. In particular this holds if
\begin{equation}\label{C-stock}
     \sum_F (s(F)-1)_+\le \frac{10^{-176}}{512}\,n^2 .
\end{equation}
\end{proposition}
\begin{proof}
The construction under the first hypothesis is given below, with
the regular-block and donor arguments in the appendices.
For the aggregate deduction, place precisely the trees with
\(s(F)>1+ce(F)\) in the unrestricted subfamily. Their total size
is at most the left-hand side of \eqref{C-stock} divided by \(c\).
There is no individual bound on the degree or core of a member
of that subfamily.
\end{proof}

\subsection{Reduction and the division of the host}\label{C-division}

We use the core construction of Appendix~\ref{src:Aggregate-core}, with the quantitative block and donor substitutions in Appendices~\ref{src:Wide-blocks} and~\ref{src:Wide-donor}. We record the stages and their interfaces, including where the estimates for the original construction must be replaced.

First discard isolated-vertex guests and add stars to saturate the total edge count. Gluing two unrestricted trees at leaves, when their combined size is at most $n$, retains the original trees as edge-disjoint subtrees. Keep gluing until all but at most one of the unrestricted trees have more than $n/2$ edges. Move any unrestricted tree with at most $\gamma n/4$ nonleaves to the active class. Merge the short active trees at sites. The sites of a tree with at
least two edges are its nonleaves; for a one-edge tree designate one
endpoint as its single site (carrying the other endpoint as a leaf).
This site convention is only for the placement and merger count:
\(s(F)\) above still counts actual nonleaves. After a site-to-site
merger of \(k\) trees, the total site count is the sum of their
premerger site counts minus \(k-1\). Each long transferred tree enters no short merger; at most one short transferred tree can contribute its nonleaf count to one. Thus every resulting active tree has at most $\gamma n$ sites, and in each of the active and unrestricted classes there is at most one short tree. The stronger assertion needed for binning, that among the active class and the giants together there is at most one short tree, follows because giants have more than $(1-10^{-4})n$ edges. For the normalization details see Appendix~\ref{src:Aggregate-core-audit}, \S2.

Set $\sigma=10^{-4}$. An unrestricted tree is called a giant if it has a vertex of degree greater than $(1-\sigma)n$. This vertex is unique since the incident edge sets of two vertices intersect in at most one edge; call it the pivot. The other unrestricted trees are ordinary. Let $A$ be the total size of the ordinary trees, $p=\lceil A/n\rceil$, and $M_0=N-p$. There are between $p$ and $2p+1$ ordinary trees, fewer than $2\epsilon n$ giants, and $p\le\epsilon n+1$. If neither unrestricted class remains, the pure active construction applies.

Use decreasing-size, least-loaded assignment to put the active and giant trees into $M_0$ bins. There is one primary label per bin and a set $P$ of $p$ passive labels. The total size of the bins is $Nn-A$, their mean is $n+(pn-A)/M_0$, their span is at most $n$, and the loads lie between $n/2$ and $2n$. In particular there are at most four trees in a bin. Retain each bin containing a giant intact and designate its label as belonging to $D$. Among the remaining bins, follow the near/far selection of Appendices~\ref{src:Variable-linear} and~\ref{src:Mixed}, with the near/far test applied to the maximum over all original bins. Denote the other paired primary labels by $U_0$, the exceptional labels by $E$, and the donor blocks, collectively, by $W$. Put
\[
        U=U_0\cup D,\qquad S=U\cup E\cup P\cup W,
        \qquad R=V(K_N)\setminus S,\qquad s=|S|.
\]
Thus $E$ classifies host labels, not unrestricted trees.

We use the regular-block interface of Appendix~\ref{src:Early-tail-palettes}, \S2, at the scales in \eqref{C-scales}. The blocks have even size $b=2\lfloor\beta n/2\rfloor$ and the guest sizes assigned to any given block have width at most $10^{-15}n$; the number of exceptional labels is at most $2\cdot 10^{-26}n$. Internal coverage of each block is exact. All the images of its partially embedded residents so far are in that block. If $t_i$ is the actual mean size for block $i$, both sides of its residual leaf-demand graph have degrees in $[(1-\delta)t_i,(1+\delta)t_i]$, and the graph contains an untouched spanning regular reserve of degree $\lfloor .65t_i\rfloor$. The graph is bipartite, between guests and hosts of the block; its edges represent remaining leaves. These assertions use Appendices~\ref{src:Dyadic-C}, \ref{src:Compact-C}, and~\ref{src:Wide-blocks}, not the old smaller-block thresholds.

\begin{figure}[t]
\centering
\begin{tikzpicture}[box/.style={draw=black!55,rounded corners=2pt,align=center,font=\small,inner sep=5pt},
  arrow/.style={-{Stealth[length=1.7mm]},thick,draw=black!60}]
\node[box,fill=teal!8,text width=50mm] (a) {Regular blocks\\Pack the internal cores};
\node[box,fill=blue!8,text width=50mm,right=7mm of a] (b) {Donor blocks and exceptional labels\\Pay unrestricted forests};
\node[box,fill=orange!9,text width=59mm,below=8mm of $(a)!0.5!(b)$] (c) {Keep regular leaf-demand factors\\and finish the unused host edges};
\draw[arrow] (a.south)--(c.north west);
\draw[arrow] (b.south)--(c.north east);
\end{tikzpicture}
\caption{Small-core bookkeeping. Regular blocks supply represented leaf requests; donor positions accommodate the exceptional trees. The final orientation and list assignments spend each remaining host edge once.}
\label{fig:core}
\end{figure}


\subsection{Three separate donor palettes}\label{C-donors}

Take the smallest whole-block donor volume $h$ attaining $10^{-14}n$ in the far case or $10^{-5}n$ in the near case, with overshoot less than $b$. The estimates of Appendix~\ref{src:Wide-donor}, \S1, give $s<1.001\cdot10^{-14}n$ far and $s<1.022\cdot10^{-5}n$ near. Split the donor blocks into whole-block unions $Y_1,Y_2,W_D,W_0$, the first three of sizes between $h/10$ and $h/8$ and the last of size at least $5h/8$.

For the ordinary and giant trees put $a=10^{-24}\beta$ and $B_*=10^{-21}\beta n$. Place every nonpivot vertex of degree greater than $an$ at its own globally distinct label in $Y_1\cup Y_2$, using the two classes for opposite sides of the guest bipartition. There are at most $2\epsilon n/a<h/20$ such vertices. Place each pivot at its bin label. Hence the already determined high--high and high--pivot edges are available. Every nonpivot high vertex has degree at most $(1-\sigma)n$, by the definition of ordinary trees and the budget of edges not incident to a giant pivot.

Use $W_D$ exclusively for the secondary active sites of giant bins. Put the largest pile of each such active guest at its primary and embed its other sites parent first, in $W_D$. The donor tests use $T=\lceil4\gamma n\rceil$; allowances of $11T$ for core incidences and $.51n$ for special leaf load hold at the donor sites. All other special sites use $W_0$. The joint exclusions there are less than $.041h$ far and $.37h$ near, below the actual supply $5h/8$. In the near case its initial cap is $.25n$ and an insertion increases any leaf load by at most $n/2$; its resulting cap is $.75n$, not $.51n$. These allowances are not summed across the disjoint palettes.

\subsection{The exceptional cut and the ordinary slots}\label{C-slots}

Before connecting primary labels, pay the exceptional cut by the procedure of Appendix~\ref{src:Mixed}, \S\S2--4, as modified in Appendix~\ref{src:Aggregate-core}, \S\S2--3, and Appendix~\ref{src:Wide-donor}, \S2. When $p=0$, the pure active cut procedure pays $K_E$ and the steps below involving ordinary guests are vacuous. This does not discard any giants. Otherwise peel all exceptional piles of weight at least $m+p$, with $m$ the current number of exceptional labels. If $m<p/8$, let $C'$ consist of all remaining exceptional labels and put $Q=P\cup C'$. Otherwise take the assisted labels $C'$ provided by the cut procedure and set $Q=P$. In the larger remainder each assisted tree also has one auxiliary site at its own label with one designated edge into $P$. In both cases, with $q=|Q|$ and $d=|C'|$, we have $p\le q\le9p/8$ and $d\le q/9$.

Here the distinct guard pairs in $Q$ ensure that every assisted guest supplies a spanning star forest on $Q$. Its available sites are independent and have original total leaf weight at least $.1n$ before the guard and center selection. The effective capacity of a site of weight $w$ is $\min(w,\lfloor q/1000\rfloor)$, and the two largest guard capacities are at least every subsequent center capacity. The original-weight cost of the selected prefix is less than $3\cdot10^6q$. In the center assignment the guard pairs of future guests are protected and the already occupied neighbors are forbidden; the compatible choices and lower-tail estimate in Appendix~\ref{src:Aggregate-core}, \S3.2, permit the guard sites to cover the deficient targets. In the larger remainder the single outside site then supplies its designated edge into $P$. These are exact partial embeddings, not fractional charges. In the small remainder the graph left on $Q$ has maximum degree at most $q-1-d=p-1$. In the larger one the graph left on $P\cup C'$ also has maximum degree at most $p-1$: every $P$ vertex has lost an edge for each assisted guest, and every $C'$ label has paid one edge to $P$. Equitable edge coloration gives $p$ matchings for the ordinary guests, allowing empty matchings in the small cases; for $p\ge100$ their sizes are between $p/3$ and $p$. Any further ordinary guests have no such matching to pay.

Reserve induced matching slots with bounded retained core degree $D_0=64$ and original degree $D_1=64/\gamma$. Here the latter bound and the former are used for different purposes. Delete nonleaves with core degree greater than $D_0$ or original degree greater than $D_1$. If the guest has $s_0>\gamma n/4$ nonleaves, at most $h_0\le 2s_0/D_0+2n/D_1\le5s_0/32$ are deleted. Take a maximal matching of size $k$ in the induced forest on all remaining vertices, including leaves. A nonleaf not deleted or matched has at least two original neighbors, all deleted or matched by maximality. The bipartite incidence graph from these nonleaves to the at most $2k+h_0$ deleted or matched vertices is a forest. Thus their number is at most $2k+h_0$, giving $4k\ge s_0-2h_0$. Contract the matching edges and use the larger bipartition class of the contracted matching vertices to obtain an induced matching of size at least $(s_0-2h_0)/8\ge11s_0/128>\gamma n/100$. It remains induced in the original tree. Its slots are non-high, since $D_1<an$. Upon selecting $r\le p$ slots, remove their endpoints and defer each original leaf adjacent to a slot unless it is itself the other endpoint of that slot. The selected slots then have at most $2D_0r$ contacts with the remaining low forest. This is the deferred-leaf construction of Appendix~\ref{src:Deferred-C}, \S1, at the scales checked in Appendices~\ref{src:Donor-C} and~\ref{src:Wide-donor}.

The remainder of an ordinary tree is placed before its slots. Use only safe block pairs for edges with both ends in $R$; their safe-partner degree is greater than $1.05n$. On entering a low vertex charge its full original degree, so an already charged site is excluded at level $B_*/2$ and each insertion adds at most $an<B_*/2$. Total charge is at most $2\epsilon n^2$, excluding at most $4\epsilon n^2/B_*$ labels at this test. Giant off-pivot images are disjoint between giants in the same bin. Reserve their direct pivot leaves, of which a giant has at least $(1-2\sigma)n$.

To see why one protected anchor suffices, let $w(v)$ count the retained contacts of a forest vertex with slots, and $h_0=\max_v w(v)$. Put a maximizing vertex at a fresh private label. Acyclicity implies that it contacts $h_0$ distinct slots and that every other retained low forest vertex has at most one contact with endpoints of \emph{these anchor-incident slots}. Indeed two contacts would complete a cycle within one slot or through the anchor and two slots. This is not a bound on contacts with all other slots. For a physical tail $y$, write $T_y$ for its earlier neighbors in $R$; $|T_y|\le D_0p$ before leaf deferral. Forbid positions in more than $\alpha p$ such sets, with $\alpha=(1000D_0)^{-1}$, or their entire union if $p\le n^{1/3}$. The exclusion bounds in Appendix~\ref{src:Wide-donor}, \S2, preserve at least $.03n$ choices at each step of the parent-first random forest embedding. Thus each slot has at most $2D_0\alpha p=.002p$ incompatible row edges, for either arbitrary fixed orientation of the endpoint pairs.

For $p>n^{1/3}$, the sum of conditional means of the weighted contacts hitting $T_y$ is at most $2D_0^2p^2/(.03n)\le\delta_*p$ with $\delta_*=10^{-12}$. A good tail has at most $p/50$ such contacts; a row edge with two good tails therefore loses at most $.04p$ slots. For $h_0\le100\log n$ a conditional exponential moment excludes bad tails simultaneously. For larger $h_0$, the centered sum has variance at most $h_0\delta_*p$, so that the probability a fixed tail is bad is less than $10^{-7}h_0/p$. With positive probability fewer than $h_0/10$ row edges are bad, and each physical tail has at most $h_0/10$ spoiled contacts with the anchor slots. The latter simultaneous assertion uses the conditional exponential moment on contact weights in $[0,1]$ just established by acyclicity. Each bad edge allows at least $.8h_0$ anchor slots; assign the bad edges greedily. On the remaining balanced compatibility graph of side $r'\ge .9r$ every vertex lacks at most $.04p<r'/2$ neighbors. Hence it has a perfect matching. When $p\le n^{1/3}$ or $h_0=0$ every slot is compatible and these probability estimates are not needed. For the detailed moment bounds see Appendix~\ref{src:Aggregate-core}, \S5, with the deferred contacts of Appendix~\ref{src:Deferred-C}, \S1.

Now insert the deferred leaves at their known tails. Each insertion has at least $|R|-n-D_1p>0$ fresh choices; this accounts for up to $n$ already used guest images as well as edges already used at the tail. Because these are crossing edges, they do not damage any pair in $R$. The term $D_1p$ is kept out of the far donor margin.

\subsection{Primary payments and the final exact completion}\label{C-completion}

For $x\in U$ write $L_x$ for its \emph{original} bin load. The indegree-capacity lemma of Appendix~\ref{src:Capacity-cuts}, applied with the original mean and span, orients $K_U$ with indegree at most $2n-L_x$. From $x$ pay its outgoing edges in $U$ and its edges to $S\setminus U$ except for the distinct designated secondary and high labels of its bin. At $x\in D$ use direct leaves of a giant for this step. If $k_x$ is the count of those designated labels, root each bin tree at its primary. The $k_x$ vertices at designated labels have distinct parent edges; any such edge either was never a primary incidence or is among the excluded incidences. Hence at most $L_x-k_x$ primary incidences remain available for these payments and for $R$ together. Subtracting the payments in $S$ gives
\begin{equation}\label{C-primary-count}
 L_x-k_x-(s-1-k_x-d^-(x))
 \le 2n-s+1
 =|R|.
\end{equation}
This counts primary edges already placed into $R$. The analogous bound at $U_0$ is the primary rule of Appendix~\ref{src:Variable-linear}, \S7.

In a giant bin, first delete already used pivot heads from $R$, at most $8\sigma n$ of them. An active primary now allows the entire residual palette. A giant allows all but the images of its own off-pivot forest, fewer than $2\sigma n$ labels. These forbidden sets are disjoint for different giants in the bin. Every individual giant has a list longer than $n$; any union of requests from two giants includes the whole residual palette. Hall's theorem therefore applies by \eqref{C-primary-count}, after subtracting the already used pivot heads from both sides. All unrestricted trees are complete. Every unpaid edge inside $S$ has a donor endpoint, and any two donor endpoints of such an edge are in distinct blocks. Pay these edges from the regular reserves, using entries of one perfect matching for each external head. In particular a block guest does not reuse that head.

Distribute the remaining demands from $S$ into $R$ by list-edge-coloring the corresponding bipartite multigraphs of tails and guests. The palettes of tails $Y_1\cup Y_2$, $W_D$, and $W_0$ are disjoint. At a high tail, at most $(1-\sigma)n$ edges into $R$ have already been used; the list length exceeds $(1+\sigma/2)n$, above the regular donor demand bound. For the giant partners at $W_D$, use the $.9n$ guest-demand split: first color the smaller demands on lists of size at least $|R|-n$ and then the larger ones after excluding at most $.1n$ primary heads per guest and $.51n$ used heads per tail. Color regular donors there on lists of size at least $|R|-.51n$. At the affected passive and assisted labels use the separate first palette of Appendix~\ref{src:Early-tail-palettes}; the demand degree there is bounded by $3\cdot10^{-22}n$ and lists have length at least $|R|-n-D_1p$. Carry those used heads into the subsequent special-guest lists, not into the host degree loss of every donor. In the near case the $W_0$ donor list length is at least $|R|-.75n>(1+\delta)n$. This is the widened calculation of Appendix~\ref{src:Wide-donor}; neither an old near load cap nor the far list bound is used for it.

Finally pay all unpaid edges of $R$--$S$ from the regular reserves of the $R$ blocks, again taking entries from one perfect matching per external head. Only interblock edges of $R$ remain. The outstanding block guests have no images in other $R$ blocks, all damage occurred on safe block pairs, and the damaged degree is at most $B_*$ at each host. In particular the correction cycle remains intact. The exact completion of Appendix~\ref{src:Donor-C}, \S3, with the revised bounds of Appendix~\ref{src:Wide-donor}, \S3, applies: correct the block-pair congruences on the cycle, balance integer shares by a cut-capacitated flow, and use prescribed-size list colorings for the damaged pairs, using Galvin's theorem~\cite{Galvin}, before the final regular colorings. The smaller-side cut capacities in the far and near regimes are respectively $\lfloor .005\eta b\rfloor$ and $\lfloor2\cdot 10^{-5} b\rfloor$ per available pair; the second load at a block is at most $.59t_i$, against reserve at least $.64t_i$. The matching deficits $3\cdot10^{-11}$ far and $4.9\cdot10^{-5}$ near dominate the degree-spread errors used for the safe-pair colorings. These are bounds on the actual residual graphs. There is no separate approximation of the last edge count: exact saturation initially and exact deletion of one host edge per embedded guest edge give equality at the input to the completion. Undo all mergers and discard the padding stars to obtain the claimed packing.


\section{Partial embedding and leaf completion}\label{sec:leaf}

\paragraph{Which preparation is used at the explicit cutoff.}
The raw stock and the batching below describe the baseline S
construction. At the explicit cutoff use the single \(Q\)-preserving
normalization in Appendix~\ref{src:Direct-stock-both}, before counting
stock, as explained in Section~\ref{sec:numerical-assembly}.
At \(\theta=10^{-39}\) the active S test is at least
\(\theta nN/60\) raw leaf parents \emph{after} that normalization.
The active ledger accounts for unavailable and exceptional parents
and selects the prescribed \(\lceil\delta_S nN\rceil\) leaves with
\(\delta_S=\theta/100\). It does not invoke the larger baseline
raw-stock assumption or apply a second padding or batching.

Throughout the baseline preparation $N=2n+1$ and the host is $K_N$. A leaf parent
is a vertex of a guest incident with a leaf edge; its incidences in
different guests are counted separately. The leaf-parent case concerns
a family with at most $n$ edges per guest, total at most $nN$ edges,
and at least $\theta nN$ leaf parents, for fixed $\theta>0$. We first
describe the atom construction (also used in the path case). We then
explain which conclusions concern the \emph{actual} packing, and prove
the terminal completion.

\subsection{Preparation and the common random experiment}

\emph{Baseline preparation only.} Pad with one-edge guests to total $nN$; isolated vertices can be dealt
with independently. Join pairs of one-edge guests to form two-edge
paths. Greedily collect the resulting guests into batches of total
edge size at most $n$, merging batches until no two can be merged.
Within each batch identify one chosen leaf from each constituent to a
single vertex. This yields at most $2N$ trees, since at most one batch
can have size at most $n/2$. Restricting an embedding of a batch tree
gives injective embeddings of its original constituents. Joining the
one-edge guests loses at most a factor four in the corresponding
parent count, up to the unpaired guest. Identifying chosen leaves
loses at most one parent per constituent, and does not lose the
unique parent of a star of at least two edges. Thus the parent count
after batching is at least $\theta nN/10$ for large $N$.

Here are the two scales of the decomposition. Fix a small
$\eta>0$, and then a sufficiently large atom-size parameter $K$.
For a batch tree $i$, choose a dyadic threshold $T_i$ above
$N/\log^{10}N$ for its high-degree vertices $H_i$, with
$|H_i|T_i\leq \eta N/(1000K^2)$. Such a threshold exists because the
sum of $T_i$ over all dyadic levels below the degree of a given
vertex is at most twice that degree. Mark the hubs, the branch
vertices of their spanning subtree, and the short segments between
these marks. On long segments retain the endpoints and their first
neighbors. The resulting old skeleton has at most $20K|H_i|$ vertices.
The remaining neighbors of a hub are free pins; they lie in separate
pendant components. The hub's free pin demand $w_h$ satisfies
$w_h\geq T_i/2$.

Next remove the old skeleton and the pins. In each remaining
component, mark separators by repeatedly charging a deepest
descending subtree of size greater than $K$, removing it from the
current search when its separating vertex is marked. Each charge
pays for at least $K+1$ vertices, with no repeated payment.
Also mark vertices above a second dyadic degree threshold
$K^{1/4}\leq L_i\leq K^{1/2}$ and the necessary branch vertices of
the subtree spanning the marks and the attachments to the old
skeleton. With $a_i$ denoting the new-anchor count, the choices give
$a_iL_i\leq\eta N$. The remaining atoms have bounded size and at
most two attachments; no atom joins two old anchors directly.
Order the two-ended linking pieces from the old anchors inward,
with at most one meeting point in each link component that has two
old ends. This gives a primary attachment for each atom and, when
needed, a separate secondary attachment. The counting, including
the exceptional old-skeleton and meeting sites, is given in
Appendix~\ref{src:Atom-bulk}.

In the leaf-parent case withhold one leaf at each of a chosen set of
distinct eligible parent positions. These positions are free pins or
ordinary atom sites, not exceptional meeting sites. By the preceding
counts, one can withhold $\lceil\delta nN\rceil$ leaves, where
$\delta=\theta/100$ after decreasing $\theta$ to at most $1/10$.
Write $\lambda$ for their number divided by $nN$. The path case uses
the same decomposition and bulk resources, but makes a different
terminal reservation and does not invoke the leaf completion below.

The random objects entering the bulk step are not independent
embeddings of the guests. We record their roles to specify the
conditioning in that step. If $\tau=\sum_h w_h/(nN)$ and
$s=1-\tau$, the pin construction provides a symmetric ideal
residual density $r$, and the normalized kernel is $J^*=r/s$.
For each of the two root roles the ideal single-child law has
marginals $O_g,L_g$ and joint density $J_g$. For example, forward
and reverse transitions along an ordinary edge have probabilities
$J_g(y,z)/(NO_g(y))$ and $J_g(y,z)/(NL_g(z))$, respectively.
Joint tests of adjacent positions use the corresponding
conditional chain laws, not products of unconditional marginals
(Appendices~\ref{src:Joint-pins} and~\ref{src:Exposure-and-errors}).

The normal and leaf-terminal edge colors have ideal densities
$(s-\lambda+\epsilon)J^*$ and $(\lambda-2\epsilon)J^*$, respectively.
Direct, secondary, backup and new-anchor uses have separate
resources. Independently protected primitive edge and slot bits
are enrolled before the ordinary placements, including pieces of
the terminal colors that cannot be used by the bulk matching.
After the eligible pin addresses have been sampled, they are held
out of the edge coloring, and the actual pins are assigned by
injection into those addresses. Surplus pin addresses do not become
terminal-color edges by declaration. In painting the remaining
addresses one uses conditional probabilities on nonprotected
vacancies; the protected contribution is subtracted from the
terminal numerator. On the slot side, if
\[
 B_i^*(z)=\frac{1}{N}\sum_{d:i(d)=i}\ell_d(z),
 \qquad \Gamma_i(z)=B_i^*(z)+\kappa/20,
\]
the normal and terminal colors have marginals $F_i(z)+\kappa/20$
and $\Gamma_i(z)$. Here $d$ ranges over the withheld leaves and
$\ell_d$ is the ideal density of their tips. The joint pin, ordinary
and leaf demand has slack at least $\kappa/3$ in each guest slot.
A slot is the ordered label $(i,z)$, used to enforce injectivity
in guest $i$ rather than to constrain other guests at $z$.

Legal placements of an ordinary atom form hyperedges on three
kinds of tokens: the atom itself, guest slots, and physical edges.
The conditional placement weights have atom degrees one, resource
degrees at most one, and small pair codegrees. Only placements
respecting the already exposed addresses, masks, and reserved
colors are eligible. The matching tests count pre-enrolled
observables, including marked atom positions. In particular, the
normalization and averaging that give those tests are performed
conditional on the stated exposures; one cannot replace the
actual anchor locations by fresh independent samples. The error
in the initial ideal-density comparisons is
\[
 O_{\delta,\chi,\epsilon,\sigma}
        \bigl(\sqrt\zeta+\eta/\zeta\bigr)+o(1),
\]
with the displayed constant independent of $K$; the later matching
and backup may use constants depending on $K$. One chooses the
protection and color margins first, then $\zeta$ and $\eta$, then
$K$, then the matching tolerance, and finally the host size.
The actual matching leaves few uncovered atoms at each guest and
host, and the separately reserved backup colors complete them
without using the protected terminal resources. For the
probabilistic proof and its exposed-column estimates see
Appendices~\ref{src:Exposure-and-errors}, \ref{src:Potential-nibble}
and~\ref{src:Atoms}. The finite version uses the modifications
recorded in Appendices~\ref{src:Direct-stock-both},
\ref{src:Separate-shadow}, \ref{src:Orthogonal-clock},
\ref{src:Projected-lists} and~\ref{src:Single-event-tests}; its
bounds are not obtained by assigning a numerical value to $o(1)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[v/.style={circle,draw,minimum size=6mm,inner sep=0pt},
  card/.style={draw=black!50,rounded corners,inner sep=7pt,align=left,font=\small}]
  \node[v,fill=orange!16] (p) at (0,1.2) {$y$};
  \node[v,fill=blue!10] (t) at (2.2,1.2) {$z$};
  \draw[thick,blue!50!black] (p)--(t) node[midway,above,font=\small] {physical edge};
  \node[v] (p2) at (0,0) {$x$};
  \draw[dashed,black!45] (p2)--(t);
  \node[card,fill=blue!6] at (5.95,1.25) {Physical ledger: \(\{y,z\}\)\\May be used at most once globally.};
  \node[card,fill=orange!7] at (5.95,-.35) {Slot ledger: \((i,z)\)\\May be used at most once by guest \(i\).};
  \node[card,fill=black!3,text width=70mm,align=center] at (3.5,-1.65)
    {Assigning a tip of guest \(i\), attached at \(y\), to host \(z\) spends both resources.};
\end{tikzpicture}
\caption{The two resources in the leaf-parent completion. The unused physical edge \(xz\) could serve another guest at \(z\), but it cannot place a second vertex of guest \(i\) at that same host.}
\label{fig:resources}
\end{figure}


\subsection{What the bulk step supplies to leaf completion}

Let $R$ be the actual graph of unused host edges after the partial
packing, $R^0$ the untouched terminal-color graph, and $M_i$ the
original terminal slot set for guest $i$. Thus $R^0\subset R$,
$M_i$ is disjoint from the image already occupied by guest $i$, and
\begin{equation}\label{S:residual}
 e(R)=\lambda nN,\qquad
 \Delta(R\setminus R^0)\leq C_\delta\epsilon N .
\end{equation}
The edge count is exact. The degree comparison uses the exact
outgoing pins, concentration for incoming pins, and the measured
ordinary incidences at each host vertex. Use of further edges by
the backup can only improve the excess-degree bound. In particular
\eqref{S:residual} does not put the unused pin addresses in $R^0$.

Write $w_{dy}$ for the indicator of the event that the installed
parent of leaf request $d$ is at $y$, and
$w_{yi}=\sum_{d:i(d)=i}w_{dy}\in\{0,1\}$. In the following, an
indicator of a graph edge or a slot is written with the same
symbol as the graph or slot set. Every actual parent is far from
its guest. The ideal density $J_d(y,z)$ for
the ordered parent and tip has marginals $g_d(y),\ell_d(z)$ (sums
divided by $N$); write $\Lambda(y,z)=\lambda J^*(y,z)$. In the
absence of a short forbidden relation, called \emph{far} in the
appendices, the three weighted tests are
\begin{align}
 \sum_z R_{yz}M_i(z)f_z
   &=\sum_z\Lambda(y,z)\Gamma_i(z)f_z+O(\epsilon N),
       &&(i,y),\label{S:test-a}\\
 \sum_d w_{dy}M_{i(d)}(z)f_d
   &=N^{-1}\sum_d g_d(y)\Gamma_{i(d)}(z)f_d+O(\epsilon N),
       &&(y,z),\label{S:test-b}\\
 \sum_{d:i(d)=i}\sum_y w_{dy}R_{yz}f_{dy}
   &=N^{-1}\sum_{d:i(d)=i}\sum_y g_d(y)\Lambda(y,z)f_{dy}
       +O(\epsilon N), &&(i,z).\label{S:test-c}
\end{align}
These hold simultaneously for the bounded, predetermined list of
coefficient tests used below; no uniformity over all
post-selected coefficients is asserted. The first test averages
over slot colors on the residual edge row. For the second, free
pins are averaged through the actual injection with the extra slot
factor retained, and ordinary parents through the marked slot
counts. For the third, pin and ordinary parent counts are averaged
against the protected terminal edge color in the opposite column.
Replacement of $R^0$ by $R$ costs the excess in
\eqref{S:residual}. See Appendix~\ref{src:Atoms}, equations (H)--(I),
and Appendix~\ref{src:Exposure-and-errors}.

A separate protected-resource test supplies $d_0>0$ such that the
following sums are at least $d_0N$:
\begin{equation}\label{S:witness-resources}
 \sum_i w_{yi}M_i(x)M_i(z),\qquad
 \sum_z R_{yz}M_i(z)M_j(z),\qquad
 \sum_z R_{yz}R_{xz}.
\end{equation}
In the first sum both tips are distinct from the tail $y$, but can
equal each other. In the second sum $i=j$ is allowed; in the third
sum $x\ne y$. Repeated slots on the diagonal are one protection
test, not two independent tests. These are lower bounds from the
untouched protection family, with disallowed incidences deleted
before the lower bound; see Appendix~\ref{src:Atoms}, equation (J).

For an admissible triple of a request $(y,i)$, an edge $yz$ of $R$,
and a slot $(i,z)$ in $M_i$, put
\[
 P_{yiz}=
 \begin{cases}
 \displaystyle\frac{J_d(y,z)}
 {N g_d(y)\Lambda(y,z)\Gamma_i(z)}, & (y,z)\text{ far},\\[5pt]
 \displaystyle\frac{1}{2\sum_j w_{yj}M_j(z)}, & (y,z)\text{ not far},
 \end{cases}
\]
where $d$ is the unique request of guest $i$ at $y$; use zero
otherwise. The positive entries are bounded above and below by
positive multiples of $1/N$. The row degrees are $1+O(\epsilon)+o(1)$
by \eqref{S:test-a} and the marginal $g_d$. The undirected edge
degrees are $1+O(\epsilon)+o(1)$ by \eqref{S:test-b} and
\[
 N^{-2}\sum_d (J_d(y,z)+J_d(z,y))
       =(1-1/N)\Lambda(y,z).
\]
For a nonfar edge its degree is exactly one by the second formula
for $P$. The slot degrees are at most
$B_i^*(z)/\Gamma_i(z)+O(\epsilon)+o(1)$ by \eqref{S:test-c}.
Here the removal and restoration of the nonfar part costs $o(1)$
in the estimates where needed. Since $B_i^*(z)\leq1$, the slot
degree stays separated from one. This produces an almost-balanced
assignment problem on the actual edges and the actual empty
slots, with an exact equality of the number of requests and edges.

\subsection{Exact completion of the leaf reservoir}

We give the repair argument to distinguish exact packing from the
approximate matching estimates. The terminal assignment lemma first
orients the unused edges so that the outdegree of each $y$ is
$D_y=\sum_i w_{yi}$, reserves a fixed positive fraction of slots,
and matches most requests to oriented edges and unreserved slots.
One way to obtain this intermediate state is to orient independently
with probabilities proportional to the two directional edge
degrees of $P$, and to reserve the slots independently with small
fixed probability $\rho$. Conditional on these choices, weight
a legal assignment by $P_{yiz}/(r_{yz}(1-\rho))$, where $r_{yz}$
is the chosen directional probability. Concentration controls
the row and edge degrees and the observables used in the
rank-three matching. The last bound of
\eqref{S:witness-resources} gives many appropriately oriented
two-edge paths between an excess and a deficit vertex. Reverse
unused such paths, with a cap on the number using each intermediate
vertex, until all outdegrees are exact. The small number of
orientation changes at any vertex can be included in the matching
error. The proofs of these assertions, including the simultaneous
weighted witness estimates, are in Appendix~\ref{src:Binary-terminal};
the finite alternative uses the transport and cycle rounding of
Appendix~\ref{src:Effective-S-terminal}.

More precisely, with a witness constant $a>0$ and arbitrarily small
$h>0$, the intermediate state leaves at most $hN$ unmatched requests
at each guest or tail, and at most $hN$ unused incoming edges at
each tip. For each repair task $(y,i,x)$ (unmatched request $(y,i)$,
unused directed edge $y\to x$), there are at least $aN$ matched
witnesses $(y,j,z)$ with $j\ne i$, $z\ne x$, and reserved legal
slots $(i,z)$, $(j,x)$. The unused edge need not be legal for guest
$i$ itself. For a fixed task the witnesses have distinct $j$ and
distinct $z$. Their existence follows by the two slot-intersection
bounds of \eqref{S:witness-resources}, independent reservations
on distinct applicable slot labels, and a marked matching test.
The witnesses occupy their own unreserved slots before the repair.

\begin{lemma}[Reserved-slot switching lemma]\label{lem:leaf-switch}
Suppose the residual graph on \(N\) hosts is oriented with
outdegree \(D_y\) equal to the number of requests at \(y\), and
a partial assignment has the defect bounds and reserved-slot
witnesses stated above: at most \(hN\) unmatched requests at any
guest or tail, at most \(hN\) unused incoming edges at any tip,
and at least \(aN\) matched witnesses for each task, with distinct
witness guests and tips. If
\[
                 (3h+6\sqrt{h})N+2<aN,
\]
then the assignment can be completed without repeating a
guest's tip or reusing a physical edge.
\end{lemma}
\begin{proof}
At each tail pair its unmatched requests arbitrarily with its
unused outgoing edges; these sets have equal size. Process the
resulting tasks sequentially. A witness $(y,j,z)$ permits the switch
\[
 (y,j,z)\quad\longmapsto\quad (y,i,z),\ (y,j,x).
\]
This uses the two required reserved slots and recovers exactly one
new assignment. Restrict attention to original witnesses not
previously switched. At most $hN$ witnesses at this tail have
already been switched. A guest or a tip is barred as a flexible
partner once it has used $\sqrt h\,N$ reserved slots; since the
total number of tasks is at most $hN^2$, at most $2\sqrt h\,N$
guests and at most $2\sqrt h\,N$ tips are barred. A fixed guest
$i$ or fixed tip $x$ can be forced at most $hN$ times; including
flexible gains its used reserved-slot count is at most
$(\sqrt h+h)N+1$. Distinctness of the witness guests and tips
therefore excludes at most $(3h+6\sqrt h)N+2$ witnesses in all.
Choose $h$ with $3h+6\sqrt h<a$, allowing enough room for the
additive two. An available witness then exists for every task.
No original slot conflict is introduced, since the new slots
were reserved and are unused. All requests are embedded and all
residual edges are used, as required.
\end{proof}

\subsection{Quantitative input conditions for the leaf reservoir}

The effective S interface strengthens the preceding qualitative
tests at two points. First, the errors of the three raw tests with
$R^0,\Lambda^0=(\lambda-2\epsilon)J^*$ are at most $\epsilon N$ for
the prescribed coefficients of modulus at most one, and
$\Delta(R\setminus R^0)\leq20\epsilon N$. Second, for $y,i,j$
pairwise far and a terminal leaf $d$ of guest $j$, test the same
unused edge with \emph{two} unused slots, namely
\[
 \sum_z R^0_{yz}M_i(z)M_j(z)f_z
 =\sum_z\Lambda^0(y,z)\Gamma_i(z)\Gamma_j(z)f_z
       \ \pm\epsilon N,
 \qquad
 f_z=\frac{\delta^3 J_d(y,z)}
              {500g_d(y)\Lambda(y,z)\Gamma_j(z)}.
\]
This is a tag test recorded before the matching, not an assertion
of independence between the installed parents. It gives a lower
bound on the total witness weight even for a task whose own
slot $(i,x)$ is forbidden. In the same calculation the array error
in a requested row or undirected edge is at most
$E=10^6\epsilon\delta^{-3}$, the directed edge degrees are at least
$\delta/20$, and the slot degrees are at most $1-\delta/80+E$.

For exact orientation, normalize the request rows and transfer the
small excess edge loads to deficient edges along paths of length
at most three in the graph of adjacent physical edges. Each
transfer changes two entries at the same tail and is spread over
the requests at that tail allowing both tips. The first and third
bounds of \eqref{S:witness-resources}, in their quantitative forms,
bound the resulting change of each entry and preserve positivity
and slot slack. This makes the sum of the two directed probabilities
on each edge exactly one while the sum out of $y$ stays $D_y$.
The fractional edges then contain a cycle whenever nonempty.
Vary the probabilities around the cycle (subtract in the opposite
orientation) up to the two extreme feasible points; choose between
the extremes in proportions preserving each current marginal.
At least one edge becomes integral at each step. In any product of
outgoing indicators at a fixed vertex, there are at most two
varying factors, and their slopes have opposite signs if there
are two. The same applies to the incoming indicators and to the
complements. Thus the corresponding Bernoulli product bounds are
preserved throughout the rounding. These are the orientation
concentration bounds used for the finite witness reservations;
the full estimates are in Appendix~\ref{src:Effective-S-terminal}.

Appendix~\ref{src:S-whole-run} supplies the finite matching
threshold for this interface with $\delta_S=10^{-41}$ and
$\epsilon_S=10^{-354}$, at $N\geq10^{2400}$. It changes the matching
threshold, not the obligations just described or the exact switch.
The quantitative ordinary matching and the bulk supply of the
terminal tests are separate parts of the argument; their
simultaneous resource prices are in Appendix~\ref{src:Lower56}.


\section{Completion of prescribed paths}\label{sec:path}

\paragraph{Which preparation is used at the explicit cutoff.}
The stock and amalgamation below describe the baseline P construction.
For the numerical route use the same single \(Q\)-preserving normalization
as in S, not the path padding and leaf amalgamation below; see
Appendix~\ref{src:Direct-stock-both} and
Section~\ref{sec:numerical-assembly}. When the active leaf threshold is
not met, the normalized input has more than \(\theta nN/50\) disjoint
\emph{fully bare} seventeen-edge paths, with both endpoints as well as
all interior vertices of degree two in their guest. This implies the
weaker bare-path condition on interior degrees used by the baseline
below. The applicable numerical ledger verifies the spoils, real parity
parents and surviving quotas in the same normalized family, without a
second normalization and without assuming \(\theta nN\) raw paths.

For the baseline, fix a positive stock fraction \(\theta\). The hypothesis in this part is the
presence of at least \(\theta nN\) bare paths of length seventeen in the
guests, vertex-disjoint within each guest. Only their internal vertices
must have degree two. We use this stock to postpone a collection of
shorter paths with both endpoints already embedded. In particular, the
argument below does not embed an auxiliary family and then appeal to a
conclusion about its residual graph.

\subsection{Preparation and the actual reserve}\label{P:preparation}

\emph{Baseline preparation only.} Add paths to bring the total demand to \(nN\), and amalgamate small trees
at leaves as in Appendix~\ref{src:Path-tilt}. This is reversible: restrict
each embedding to the original tree, and discard the padding. A
seventeen-edge marked path retains a thirteen-edge central segment not
affected by a leaf amalgamation. In the normalized family there are at
most \(2N\) rows and at most \(N\) marks in any one row. The retained
stock is at least \(\theta N^2/3\), with a smaller fixed \(\theta\) if
needed. Rows with fewer than \(\theta N/12\) marks account for at most
\(\theta N^2/6\), leaving at least \(\theta N/6\) qualifying rows.
Use a small fraction of these for the terminal path reserve. In a
disjoint set of rows reserve at most two actual pendant leaves per row
for parity, retaining their parent vertices and recording their parent
incidences, including repeated incidences at a common parent.

Choose the path reserves after the original hub placements. Discard
marks that meet the skeleton or new anchors, and retain collars when
cropping the surviving marks to length seven or eleven. The two
endpoints of each cropped path both remain embedded, each adjoining an
ordinary atom vertex on the unremoved side. That last property is what
allows one to make the endpoint transition uniform. Uniform endpoint
transitions are not free: they change the ordinary edge density. The
correction in Appendix~\ref{src:Path-tilt} redistributes the resulting
load through ordinary transitions while preserving the first marginal.
For clarity, in its notation let \(S\) be the nonpin fraction, \(p\)
the reserved path fraction, \(e\) the endpoint incidence fraction
and \(m_{\rm ord}=S-p-e\). Let \(J^*=r/S\), with row mean
\(\Theta\), and write \(B\) for the centered parent correction and
\(e_L\) for the fraction of parent incidences of the designated type.
The two corrections are
\begin{align*}
 k(y)&=\frac{(p+e)(\Theta(y)-1)-B(y)}{m_{\rm ord}+e_L},\\
 D(y,z)&=\frac{(p+e)(J^*(y,z)-1)-B(y)-B(z)
                      -e_L(k(y)+k(z))}{m_{\rm ord}}.
\end{align*}
The row mean of \(D\) is \(k\). Thus adding
\(D(y,z)-k(y)+k(z)\) to an ordinary oriented kernel preserves its first
marginal; its contribution to the second marginal is \(2k(z)\).
After symmetrization and inclusion of the endpoint contributions the
aggregate density is \(r(y,z)-p\), by direct substitution. The
nonnegativity and range bounds for the modified kernels, not merely
this identity of their formal averages, enter the atom construction.

Protect physical edges and guest slots before ordinary placement.
The resulting raw protected layers are joined to the marked endpoint
tests by the actual trimming and completion lemmas, not by assuming
that the trimmed layers remain independent. The shared placement,
tilt, and A-state production are justified in
Appendices~\ref{src:Atom-bulk}, \ref{src:Bulk-integration},
\ref{src:Path-tilt}, and \ref{src:Path-AB}; the applicable
finite-order refinements are specified in Appendix~\ref{src:Lower56}.

\subsection{The prescribed instance}\label{P:instance}

A row is one partially embedded guest. In a path row \(i\), the path
requests have prescribed ordered endpoint pairs, forming a matching
when the order is dropped. Let \(A_i\) be the set of all these
endpoints. Let \(C_i\supseteq A_i\) be the maintained forbidden set,
which contains the entire previous image in row \(i\) and may contain
additional labels. A label is free in row \(i\) if it is outside
\(C_i\). All the new interior vertices for one row must be mutually
distinct and free. Free labels can be reused across distinct rows;
physical edges cannot.

With rounding understood as in the quantitative ledger, the three
groups of path rows have the following quotas:
\[
\begin{array}{c|rrrr}
 &\text{rows}&\text{requests per row}&\text{length}&\text{free fraction }u_j\\ \hline
J_0&\sigma_0N&\lambda N&11&\delta+10\lambda\\
J_1&\sigma_1N&\sigma_1N&11&\delta+10\sigma_1\\
J_2&(\lambda-\sigma_0-\sigma_1)N&\lambda N&7&\delta+6\lambda
\end{array}
\]
Write \(h_j\) for twice the request quota per row divided by \(N\).
The parity rows, denoted by \(\mathcal K\), are disjoint from the path
rows. In parity row \(i\), write \(k_i\le2\) for its number of pending
leaves and \(m_{ix}\) for the number with parent at \(x\). Its
forbidden set has size \((1-\delta)N-k_i\) and includes every parent
label. If \(W=\sum_{i\in\mathcal K}k_i\), the residual graph \(R\)
has exactly \(P+W\) edges, where the path demand is
\[
 P=N^2\{11\lambda\sigma_0+11\sigma_1^2+
               7\lambda(\lambda-\sigma_0-\sigma_1)\}.
\]
Here and below the expressions with fractions use the realized integer
quotas. Write \(q=(P+W)/\binom N2\), \(p=P/\binom N2\), and
\(u_i=1-|C_i|/N\).

The prescribed instance is considerably more than a residual graph
of the correct size. The five A-tests, on the restricted domains
actually used by the direct completion
(Appendix~\ref{src:Restricted-AB}), are as follows. In the first four
tests the error is relative, \(\epsilon_A=\gamma_A/10\).
\begin{enumerate}
\item For a set \(X\) of labels and a set \(T\) of rows with
      \(|X|+|T|\le4\), the number of common neighbors of \(X\) in
      \(R\) free in all rows of \(T\) is
      \((1\pm\epsilon_A)q^{|X|}N\prod_{i\in T}u_i\).
      When the label set is empty, every host label is a common
      neighbor, and \(T\) may mix parity and path rows.
\item For disjoint label sets \(X,Y\), each of size at most eight,
      the number of rows of \(J_j\) with \(X\) free and \(Y\)
      forbidden is
      \((1\pm\epsilon_A)|J_j|u_j^{|X|}(1-u_j)^{|Y|}\).
\item For \(i\in J_0\cup J_2\) and \(v\notin C_i\), the number
      of neighbors of \(v\) in \(A_i\) is
      \((1\pm\epsilon_A)q|A_i|\).
\item If \(v\notin X\), the number of rows of \(J_j\) with
      \(v\in A_i\) and \(X\) free is
      \((1\pm\epsilon_A)|J_j|h_ju_j^{|X|}\).
      The sizes \(0,1\) are used in all groups, and size two
      only in \(J_0\).
\item A single unordered endpoint pair has at most \(N^{0.3}\)
      occurrences across the whole request family. The quantitative
      ledger uses the sharper finite factorial-tail estimate for this
      load.
\end{enumerate}
These tests do not replace the additional raw and marked witnesses
explicitly used by the quantitative A--F lemma.

\subsection{Parity correction and pairing of the host}\label{P:parity}

Write
\(
 a(v)=|\{i\in J_0\cup J_1\cup J_2:v\in A_i\}|
\)
for the total prescribed path endpoint load at \(v\).
\begin{lemma}[Parity condition for prescribed paths]\label{lem:path-parity}
If the pending paths decompose the remaining host graph, its
degree at \(v\) is congruent to \(a(v)\) modulo two, for every \(v\).
\end{lemma}
\begin{proof}
An interior occurrence of \(v\) contributes two to the total
degree, and an endpoint occurrence contributes one. Summing
over the prescribed paths gives the congruence.
\end{proof}
The construction therefore assigns the reserved leaves to
correct parity without changing prescribed path endpoints. In the graph \(H_A\) at
entry to the leaf step, subtract \(\sum_i m_{iv}\) and \(a(v)\)
from the degree at \(v\); the odd discrepancies must be toggled by
leaf targets. The assignment in Appendix~\ref{src:Path-AB},
Sections~4--5, uses its feasible-parent tests for Hall's condition.
It chooses distinct feasible oriented edges for the odd targets.
The remaining leaves have even cardinality and are paired across
different guests with distinct parents. Each pair is assigned a
common target using the remaining availability tests, so its
contribution at that target is even. The assignment respects the
forbidden sets, avoids duplicate images within each guest and never
reuses a physical edge. It gives a graph \(H_B\) with
\[
     e(H_B)=P,\qquad \deg_{H_B}(v)\equiv a(v)\pmod 2 .
\]
The pointwise deletions are bounded, and the path-row version of the
mixed-neighborhood test holds at density \(p\) in this actual graph
(the test B.v). The unchanged endpoint spread tests are retained.

Choose a special host vertex \(o\) and pair the other \(N-1\)
vertices as \(-x,+x\) for \(1\le x\le (N-1)/2\).
The direct Stage C in Appendix~\ref{src:Stage-C} uses both physical
and guest constraints to cover every remaining edge at \(o\) and
every remaining crossing \((-x,+x)\). It completes exactly one
\(J_0\) request per row; other completions are recorded by row.
Thereafter the active host has order \(N-1\), but exact budgets
still use \(N\) and the original embeddings are retained.
In particular, restricting the tests to active labels does not
license a new interior at \(o\). Both actual counts in C.v are
carried forward; a joint availability count is not the product
of separate measured availabilities.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!55,rounded corners=2pt,align=center,inner sep=5pt,font=\small,text width=30mm},
  arrow/.style={-{Stealth[length=1.7mm]},draw=black!70,thick}]
\node[box,fill=blue!7] (ab) at (0,2) {Reserve and\\correct parity};
\node[box,fill=blue!7] (c) at (4,2) {Pair the\\host vertices};
\node[box,fill=blue!7] (d) at (8,2) {Embed the\\outer segments};
\node[box,fill=teal!9] (e) at (0,0) {Assign the\\seven-edge paths};
\node[box,fill=teal!9] (f) at (4,0) {Balance the\\three blocks};
\node[box,fill=orange!10] (g) at (8,0) {Complete the\\three-edge paths};
\draw[arrow] (ab)--(c); \draw[arrow] (c)--(d);
\draw[arrow] (d.south)--++(0,-4mm)-|(e.north);
\draw[arrow] (e)--(f); \draw[arrow] (f)--(g);
\end{tikzpicture}
\caption{Exact completion of the prescribed paths. For a surviving eleven-edge request in \(J_0\), the embedding of its two four-edge outer segments leaves a prescribed three-edge path. The other requests are completed before the final triangle assignment.}
\label{fig:pathstages}
\end{figure}


\subsection{Reduction to paths of length three}\label{P:lastthree}

In Stage D choose a distinct available paired index within its guest
for each surviving \(J_0\) request. Pay its two four-edge outer
segments, leaving a three-edge request between the labels of the
assigned pair. The path selection is on the actual residual graph and
uses the guest exclusion sets as it proceeds
(Appendices~\ref{src:Stage-D} and \ref{src:Path-PN}).
In Stage E assign seven-edge side words to the remaining \(J_2\)
requests, keeping the two endpoint sides fixed. Correlated choices
and exact repairs realize the required three edge counts, after which
the paths are embedded with the same availability restrictions
(Appendix~\ref{src:Stage-E}).
Stage F embeds the surviving \(J_1\) requests, including crossing
corrections, so that, for every active label \(v\),
\begin{equation}\label{P:balance}
 \deg_{\rm same}(v)-\deg_{\rm cross}(v)=t(v),
\end{equation}
where \(t(v)\) counts the still-pending \(J_0\) anchors at \(v\).
It also preserves the joint physical and guest tests needed by the
last step (Appendices~\ref{src:Stage-F} and \ref{src:Crossing-F}).

For exact accounting let \(B_0\) be the number of \(J_0\) requests
remaining after C; thus \(B_0=\sigma_0(\lambda-1/N)N^2\).
Let \(r_1,r_2\) be the actual surviving counts in \(J_1,J_2\) after
C. The successive residual edge totals after stages B through G are
\[
 P,\quad 11B_0+11r_1+7r_2,\quad 3B_0+11r_1+7r_2,\quad
 3B_0+11r_1,\quad 3B_0,\quad 0 .
\]
With \(r_1=j_{--}+j_{++}+j_{-+}\) split by endpoint sides,
the minus, plus and cross blocks after E have respective sizes
\(
 B_0+3r_1-j_{--}, B_0+3r_1-j_{++}, B_0+6r_1-j_{-+}.
\)
After F each block has size \(B_0\). These statements are exact
identities; fractional path weights are only an input to obtaining
the embeddings.

The active quantitative A--F proof is
Appendix~\ref{src:Path-2340-AF}. Its finite-window entrance includes
\(N-1\ge10^{2340}\), \(K<U^{2.789}\) and \(\Pi\le U^{2.37}\),
in the notation \(U=10^{224}\) of the cutoff ledger. It also
requires the actual D/E geometry, including
\(R_q+2R_q/\delta_-\le N^{0.65}\), the six path comparisons,
and the raw and marked input tests, including separate trim
deviation bounds of \(10^{-1030}N\). The numerical argument
checks these hypotheses on the same construction, rather than
assembling the A-state and the D/E stock from different outcomes.

\subsection{Physical triangles and guest assignments}\label{P:completion}

Translate the final instance by the six-color construction in
Appendix~\ref{src:Effective-G}. The three physical colors represent
minus edges, plus edges, and crossing edges. A triangle in these
colors can pay a path
\[
                   -z,\ -x,\ +y,\ +z .
\]
The fourth role is the actual guest. Two of the three remaining
colors encode whether the indicated minus and plus interiors are
free for that guest; the third encodes its pending request at
index \(z\). In this translation \eqref{P:balance} is an exact
physical degree identity. It is not itself a fourth-role assignment:
without that assignment a physical triangle decomposition can
repeat a site in a guest or omit a pending path.

Use the actual projection proof of
Appendix~\ref{src:Actual-projection-G-2240}, not a hypothesis of
independent guest availability after F. At the stated finite entrance
\(N-1\ge10^{2240}\), its local parameters include
\(s^2=1.6\cdot10^{-90}\), \(p_{\mathrm{ch}}\ge2s^2\),
\(\alpha=10^{-4}\), \(\beta=10^{-24}\),
\(\rho=10^{-92}\), and \(\mu=10^{-196}\); here \(p_{\mathrm{ch}}\)
is a chest density, not the earlier path density. The raw
two-mask product \(ab'\) is at least \(3.9\cdot 10^{-83}\).
The error for the actual projection, normalized at density
\(p_{\mathrm{ch}}ab'\), is at most
\[
 10^{-12}+\frac{3\rho}{ab'}+
           \frac{6\mu}{p_{\mathrm{ch}}ab'}<10^{-9}.
\]
Together with the listed chest tests this permits the oriented
physical triangle construction of Appendix~\ref{src:Tested-hub-G-2530},
using its estimates at the parameters of the actual projection
lemma. The nesting and orientations in that construction matter:
it tracks the guest incidences needed by the next assignment.

For that assignment, use the paired fibres of
Appendix~\ref{src:Paired-fibres}. A fibre couples the triangles at
a fixed paired index to the guests that have a pending request
there. In the calibrated instance its target degree is
\(D_{\mathrm{fib}}=d_4d_5d_6|\mathcal U|\), where \(\mathcal U\)
is the chest guest set, with
\begin{align*}
 d_4,d_5&\ge .99\delta, & \lambda_-\le d_6&\le 2.01\lambda,\\
 d_4d_5d_6&\ge3.84\cdot10^{-123}, &
 \max(d_6/d_4,d_6/d_5)&<.0165 .
\end{align*}
In the range of cuts with both side sizes at least
\(D_{\mathrm{fib}}/4\), the squared relative discrepancy is bounded by
\[
 \frac{12\gamma}{d_4d_5d_6}
   +\frac{48}{(d_4d_5)^4s^4m_{\mathrm{ch}}}<.03^2,
\]
where \(\gamma=400\gamma_F\) and
\(m_{\mathrm{ch}}=(N-1)/2+|\mathcal U|\).
The degree and cut bounds yield a spanning regular
factor of degree \(\lfloor D_{\mathrm{fib}}/2\rfloor\) even
after the permitted deletions of up to \(.15D_{\mathrm{fib}}\)
on either side. Decomposing the factor into perfect matchings
bounds the conditional chance of selecting a specified link by
\(2.1/D_{\mathrm{fib}}\). The two interior types are charged
separately: a previous choice is relevant to a later fibre only
where the guest and the corresponding interior are both eligible.
For example, for losses via \(x\) in a future row, sum initially
over its at most \((1+\gamma)D_{\mathrm{fib}}\) eligible guests
and then over the earlier triangles using that guest's \(x\)-slot.
The projection counts at most
\((1+.001)b_xd_5d_6\) such triangles for each guest, with
\(b_x\le (1+\gamma)d_6|\mathcal U|\).
Multiplying by the conditional link bound gives
\[
 2.1(1+.001)(1+\gamma)^2
     \frac{d_6}{d_4}\,D_{\mathrm{fib}}<.045D_{\mathrm{fib}} .
\]
The same calculation with exchanged sides gives the other
row bound; the column calculation sums first over eligible rows.
One need not multiply probabilities from different earlier
matches. The concentration and stopping
argument therefore keeps the deletions below the regular-factor
threshold throughout. The resulting perfect matchings assign every
triangle to exactly one genuine request and prevent all repeated
interiors in a guest. This is where control of joint availability,
as opposed to separate physical and guest marginals, is essential.

Every added path joins its original endpoints, every new site is
legal in its row, and every residual edge is used exactly once.
Undoing the reversible padding and amalgamation gives the required
packing. The path-only direct argument uses no hypothetical
earlier packing or unverified application of an external path
extension theorem.


\section{Quantitative assembly of the packing argument}\label{sec:effective}

\subsection{The aggregate-core estimate}

In the baseline Proposition~\ref{C-criterion} the aggregate allowance
is \(\Gamma_0=10^{-176}/512\). For the strengthened split one needs the
successively stronger regular-block and donor estimates: the
regular-block argument with a broader sampling range, the reserve
estimate at the intermediate core scale, and the enlarged reserve
estimate. The intermediate allowance is
\(\Gamma_{\rm int}=10^{-36}/512\); the final allowance is
\(\Gamma_C=2.10\cdot10^{-39}\). The ratios to \(\Gamma_0\) are
\(10^{140}\) and \(1.0752\cdot10^{140}\), respectively.
Increasing \(n\) in \(Q\le\Gamma n^2\) does not change these ratios.

\begin{proposition}[Strengthened Core Packing Criterion]\label{prop:sharp-core}
Let \(n\ge10^{1800}\) and suppose the family has edge cap \(n\),
total edge count at most \(n(2n+1)\), and
\(Q\le2.10\cdot10^{-39}n^2\). Under the companion regular-block and
enlarged donor-reserve estimates, the family packs into \(K_{2n+1}\).
\end{proposition}
\begin{proof}
Use the \emph{Regular Blocks with a Broader Sampling Range}
(Appendix~\ref{src:Larger-regular-41}),
\label{obligation:J29}
then the \emph{Donor Reserves at the Intermediate Core Scale}
(Appendix~\ref{src:Far-reserve-41}).
The \emph{Enlarged Aggregate-Core Allowance}
(Appendix~\ref{src:Far-reserve-39})
\label{obligation:Far-reserve-39}
keeps that regular-block construction and verifies the larger
donor and exceptional-guest budgets with
\(\gamma=8.5\cdot10^{-33}\), \(\gamma_L=1.04\cdot10^{-18}\) and
combined exceptional fraction below \(1.225\cdot10^{-7}\).
This is the construction invoked in
Appendix~\ref{src:Lower30}; the baseline donor estimate is not
used at the enlarged allowance. The in-file source concordance
(Appendix~\ref{app:source-concordance}) identifies the three estimates
and their archival sources.
\end{proof}

\subsection{Ordinary matching and terminal estimates}
The noncore cases retain actual legal laws, entrance and pressure
bounds, global heavy-pair counts, and separate backup conditions.
In the finite window the signed update of
Appendix~\ref{src:Orthogonal-clock} is a change to the ordinary
assignment matching, not a replacement for these entrance inputs.

\begin{description}
\item[\normalfont\emph{Light-Pair Expansion}]\label{obligation:Expanding-light}
\emph{Full argument: Appendix~\ref{src:Expanding-light}.} 
The ordinary matching inherits the legal laws, the entrance
bounds, and the heavy-pair and backup hypotheses.
See Appendices~\ref{src:Orthogonal-clock} and~\ref{src:Projected-lists}.
\item[\normalfont\emph{Local Attachment-Weighted Credits}]\label{obligation:Local-heavy-credits}
\emph{Full argument: Appendix~\ref{src:Local-heavy-credits}.} 
The fractional deletion leaves a weighted bound of \(500v+2\)
including both anchors. Counting possible partners alone does not
give this estimate; see Appendix~\ref{src:Projected-lists}.
\item[\normalfont\emph{Status Lists with Moving Ceilings}]\label{obligation:Moving-ceiling}
\emph{Full argument: Appendix~\ref{src:Moving-ceiling}.} 
The updated process uses the same ignored-loss comparison
and the status-list bounds through length \(99\) and above,
with the new survival and signed calculations.
\item[\normalfont\emph{Pressure and Receiver Estimates at Height \(11.60\)}]\label{obligation:Height-116}
\emph{Full argument: Appendix~\ref{src:Height-116}.} 
The geometric and exposure hypotheses, genuine backup
receivers, and earlier-contact compensation are retained in
the height-\(11.15\) argument of Appendix~\ref{src:Height-1115}.
\item[\normalfont\emph{Marked-Path Transfer at Height \(11.60\)}]\label{obligation:Height-116-path}
\emph{Full argument: Appendix~\ref{src:Height-116-path}.} 
The path-side comparisons use actual paired slot laws and
separate qualified losses. The height-\(11.15\) replacement in
Appendix~\ref{src:Ticks-path-1115} keeps those distinctions.
\end{description}

All eight named arguments are printed in
Appendices~\ref{app:requested-core-proofs} and~\ref{app:requested-noncore-proofs}.
Their exact archival paths and internal locations are recorded in
Appendix~\ref{app:source-concordance}. At height \(11.15\) the earlier matching and
terminal estimates are used only with the replacements in
Appendices~\ref{src:Height-1115}, \ref{src:Orthogonal-clock},
\ref{src:Projected-lists}, \ref{src:Single-event-tests}
and~\ref{src:Ticks-path-1115}. In particular, an earlier statement
at height \(11.60\) is not being applied at a lower order without
its stated replacements.

\subsection{Assembly of the Conditional Explicit Packing Theorem}\label{sec:numerical-assembly}
Set \(\theta=10^{-39}\) and \(\Gamma_C=2.10\theta\).
Proposition~\ref{prop:sharp-core} covers \(Q\le\Gamma_C n^2\)
at the active core allowance. Otherwise normalize once, using
Lemma~\ref{thm:main} and Appendix~\ref{src:Direct-stock-both}.
Then choose the leaf case if the normalized count is at least
\(\theta nN/60\); otherwise the normalized family has more than
\(\theta nN/50\) vertex-disjoint fully bare paths counted within
the guests. The choice of branch is exclusive, but both raw
inequalities can hold. The applicable estimates must establish
nonpin fractions, exceptional losses, and the surviving terminal
quotas on this same normalized family. In particular, do not
substitute a raw path count for the quota after parity parents
and other excluded positions are accounted for.

\begin{proposition}[Finite-Window Packing Proposition]\label{prop:finite-window}
Assume the noncore input and its branch selection above. For
\(n\ge10^{2498}\), \(N=2n+1\le10^{8100}\), and \(m=N-1\),
the finite-window calibration gives a packing of the normalized
family provided its legal-law, marked exposure, ordinary matching,
and terminal estimates hold with the prescribed inputs.
\end{proposition}
\begin{proof}[Proof from the calibration]
Take \(U=10^{224}\). Then \(U^{11.15}=10^{2497.6}<N\) and
\[
                \log N<\min(U^{.020},N^{.0016}).
\]
For the first inequality, use \(8100\log 10<10^{4.48}\).
For the second, set \(t=\log N\). The ratio \(e^{.0016t}/t\)
is increasing throughout the range and is greater than one at
\(t=2498\log 10\). Use
Appendix~\ref{src:Lower56} at these parameters.
After the single normalization, apply the nonpin estimate from
Appendix~\ref{src:Direct-stock-both} together with the applicable
geometry's per-guest bound on original hubs, skeleton positions and
new anchors. Under those input bounds, \(S>\theta\) in both
branches before exceptional deletions; normalization alone does not
imply this inequality. Retain the common margin
\(\kappa_S=\kappa_P=\theta/4\) of Appendix~\ref{src:Lower33},
not all of its earlier numerical premises.
In the finite-window path branch the old allocation restriction
\(\lambda\le\theta/10^5\) from the stock argument is not used:
Appendices~\ref{src:Lower35} and~\ref{src:Paired-bulk}, Section~1,
supply the thicker pool with \(\lambda_+=8\cdot10^{-43}\) and
more than \(.004\theta N\) candidate rows with at least
\(\theta N/1000\) marks each. This pays the initial reservation
of \(2\lambda N\le.0016\theta N\) rows; the later checks bound
exceptional rows and actual spoils before the surviving choices
are made. Parity parents are chosen outside the reserved pool.
The spectral correction is applied to the ordinary assignment
matching. The paired path matchings, raw vacancy supports and
repair spending retain their own input tests and budgets.
The active order for local path completion is \(m\), not \(n\).
With the resulting terminal hypotheses, the appropriate completion
in Section~\ref{sec:leaf} or Section~\ref{sec:path} pays every
remaining request without reusing any physical edge or guest site.
\end{proof}

\begin{proposition}[Large-Order Continuation Proposition]\label{prop:large-order-continuation}
Under the same noncore input, if \(N>10^{8100}\) the large-order
continuation gives a packing of the normalized family provided
its own geometry, matching, and terminal estimates hold with
the prescribed inputs.
\end{proposition}
\begin{proof}[Proof from the continuation estimates]
Use Appendix~\ref{src:Lower34}. This is the continuation of
the successive upper-window handoffs, not an extrapolation of
any estimate proved only for \(N\le10^{8100}\). The lower bounds
\(n\ge10^{7840}\), \(N\ge10^{6240}\), and \(m\ge10^{7800}\)
hold since \(n=(N-1)/2\). The aggregate-core allowance is unchanged;
the geometry, two-triangle matching and terminal reserve are those
of this continuation. \emph{The link-degree charge stop is required.}
Only the earlier linked-pair saturation test is optional. Keep the
first-crossing charge for the actual link degrees. The revised
appendix and the source concordance give this corrected reading
of the archived note. With the continuation's terminal tests
satisfied, use the prescribed leaf or path completion.
\end{proof}

\begin{proof}[Assembly of Theorem~\ref{thm:sharp-candidate} from the quantitative estimates]
If the core bound holds, apply Proposition~\ref{prop:sharp-core}.
Otherwise apply Lemma~\ref{thm:main} and make the determinate
choice of terminal reserve described above. The normalized family
falls in the order range of Proposition~\ref{prop:finite-window}
or Proposition~\ref{prop:large-order-continuation}. Given the
corresponding quantitative estimates, the indicated construction
packs the whole normalized family in a single host. Restriction
undoes the padding and gluing and packs the original indexed family.
The exact-budget case is Corollary~\ref{cor:sharp-decomposition}.
\end{proof}
This proves the logical assembly with the estimates as inputs. It
does not provide an independent verification of all the exposure,
matching and repair estimates in those inputs.

\subsection{The separate formal threshold}\label{sec:formal-threshold}
The separately archived Lean development at
\href{https://github.com/jamesyc/proofs/blob/4d0ca31245c9f6952655e5b983194dd36190c4e1/BHPT/BHPT/VerifiedBHPT.lean}{the pinned formal theorem}
gives the unrestricted result at the larger computable integer \(N_*\)
measured in guest edges. See the corresponding
\href{https://github.com/jamesyc/proofs/blob/4d0ca31245c9f6952655e5b983194dd36190c4e1/BHPT/Numeric-Cutoff.md}{pinned numerical cutoff description}.
The formal threshold is strictly larger than \(10^{2498}\);

its host-order threshold is twice this integer plus one.
This independent result is not used in the numerical argument for
Theorem~\ref{thm:sharp-candidate} and does not imply its proposed \(10^{2498}\) bound.


\bibliographystyle{amsplain}

\appendix
\begingroup
\setlength{\emergencystretch}{3em}

\section*{Guide to the technical appendices}
For the small aggregate-core branch, use the three estimates
in Appendix~\ref{app:requested-core-proofs}. Otherwise normalize
once, select the stocked leaf or path route, and use the five
matching and terminal estimates in Appendix~\ref{app:requested-noncore-proofs}
with their stated replacements. For \(N\le10^{8100}\), start from
the finite-window spectral calibration (Appendix~\ref{src:Lower56});
for \(N>10^{8100}\), use the large-order bridge-promotion calibration
(Appendix~\ref{src:Lower34}). The numbered predecessors supply
specific inherited estimates, not additional global cutoff
conditions. Appendix~\ref{app:source-concordance} locates the
proof ingredients by archival filename and internal reference.

\section{Aggregate-core construction and capacity interfaces}

\subsection{Packing a sparse mass of completely unrestricted trees among small-core guests}\label{src:Aggregate-core}
\textbf{Theorem.} There are absolute constants \(c,\epsilon>0\) such that, for all sufficiently large \(n\), the following holds. Put \(N=2n+1\). A finite list of trees, each with at most \(n\) edges and with total size at most \(Nn\), packs into \(K_N\) if the trees can be split into

\begin{itemize}
\tightlist
\item
  active trees satisfying \(s(F)\le1+c e(F)\), where \(s(F)\) counts the nonleaves;
\item
  unrestricted trees of total size at most \(\epsilon n^2\).
\end{itemize}

There is \textbf{no degree or shape restriction} on the latter trees. The alternative assumption that every active tree has more than \(n/2\) edges and at most \(cn\) nonleaves works as well. Size denotes edge count. At equality in the edge budget this is an exact decomposition.

\textbf{Aggregate corollary.} For sufficiently large \(n\) the same packing conclusion holds under the single extra condition \FitDisplay{
                   \sum_F \max\{s(F)-1,0\}\ \le\ c\epsilon n^2.
} Indeed, put into the unrestricted class precisely those guests with \(s(F)>1+c e(F)\). One can also apply the condition to guests obtained after any size-respecting mergers which preserve the original trees as edge-disjoint subtrees. In particular the corollary covers a small aggregate nonleaf count, not just a uniform bound on each guest.

\textbf{Dependencies.} We use \hyperref[src:Variable-linear]{the variable block theorem} (VL) and \hyperref[src:Mixed]{the sparse mixed construction} (M). We retain the proof of M up through the auxiliary and exceptional-clique payments, with specified changes for assisted labels. We use its orientation, exact list coloring and final correction. The unrestricted guests themselves are realized by the new steps here; in particular we do \textbf{not} substitute an unbounded degree into the theorem of M.

The proof separates three issues. A guest with a nearly full-degree vertex needs its own primary schedule \textbf{in the active bin accounting}, even though its remaining forest is unrestricted. Less extreme high vertices can instead be placed at dedicated donor labels; every such label has its own first-stage list margin. Lastly, the ordinary guests may need to supply the remaining edges on the passive and assisted labels. We arrange for this to require matchings only, then delay the matching assignment until \textbf{after} embedding all other vertices of each such guest, protecting one anchor in each ordinary guest.

\subsubsection{1. Normalization, primary bins and donor labels}\label{src-local:Aggregate-core:normalization-primary-bins-and-donor-labels}

Keep the absolute constants of VL and M, decreasing \(\gamma\) as in M. Set \FitDisplay{
 c=\gamma/4,\qquad \sigma=10^{-4},\qquad
 B_* = 10^{-302}\beta n,\qquad 0<a<10^{-304}\beta,
} where \(b=2\lfloor\beta n/2\rfloor\) is the regular block size. Thus \(an<B_*/2\) and \(B_*<10^{-300}b\) for large \(n\). Take \(\epsilon\) sufficiently small after these and the constants \(D_0,\zeta\) below, and finally \(n\) sufficiently large.

Here \(\sigma\) concerns only giant pivots; it is unrelated to the local mask probability in VL. We use VL's convention of treating one endpoint of a one-edge tree as a site carrying one leaf.

As in M §1, temporarily remove trivial guests, saturate the edge count by active stars and concatenate unrestricted guests at leaves until at most one of them has size at most \(n/2\). Move \textbf{all} resulting unrestricted guests with at most \(\gamma n/4\) nonleaves to the active class. Merge the small active guests as in M. The active bound of \(\gamma n\) nonleaves still holds: the transferred guests larger than \(n/2\) enter no small merger, and at most one shorter transferred guest can add its nonleaf cost.

Call a remaining unrestricted guest a \textbf{giant} if its maximum degree exceeds \((1-\sigma)n\), and designate that unique vertex its pivot. All other remaining unrestricted guests are called \textbf{ordinary} (not to be confused with VL block guests). If both classes are empty apply VL. Write \(A\) for the edge total of ordinary guests alone and \FitDisplay{
       p=\lceil A/n\rceil,\qquad M_0=N-p .
} There are \(p\) to \(2p+1\) ordinary guests and fewer than \(2\epsilon n\) giants. The number of passive labels \(|P|=p\le\epsilon n+1\) can be zero. The active guests \textbf{and the giants together} have at most one size at most \(n/2\), individual sizes at most \(n\) and total \(Nn-A\).

\textbf{Ordinary slot supply.} Take \(D_0=\lceil64/\gamma\rceil\). Delete all vertices of degree greater than \(D_0\). At most \(h'=2n/D_0\) vertices are deleted. Among original nonleaves, at most \(h'\) additional vertices become isolated: each such vertex has at least two deleted neighbors, and the bipartite incidence graph on them and the deleted vertices is a forest. Since an ordinary guest has more than \(\gamma n/4\) nonleaves, at least \(3\gamma n/16\) vertices of positive degree remain, giving at least \(3\gamma n/32\) edges.

A forest of maximum degree \(D_0\) has a strong edge coloring with \(2D_0-1\) colors, meaning every color class is an induced matching. Root each component and color edges in nondecreasing depth of the parent. At an edge \(vw\) from parent \(v\) to child \(w\), an earlier edge sharing or adjacent to an endpoint must be incident to \(v\) or to its parent; there are at most \(2D_0-2\) such edges. Choose an unused color. The largest class has at least \((3\gamma n/32)/(130/\gamma)>10^{-4}\gamma^2 n\) edges, with \(D_0\le65/\gamma\) for \(\gamma\le1\). The matching is induced in the original tree since the deletion was induced, and each endpoint has original degree at most \(D_0\). Thus use \(\zeta=10^{-4}\gamma^2\) in §§4--5.

\paragraph{1.1. Bins}\label{src-local:Aggregate-core:bins}

Assign the active guests and giants to \(M_0\) bins by the decreasing lightest-bin rule of M §1. Their mean is \(n\) when \(p=0\) and in \([n,n+n/M_0)\) otherwise. The load bounds of M §1 and VL §5 therefore apply. In particular each bin has at most four guests. Put \textbf{every bin containing a giant} into a separate label set \(D\). Do not merge any of the guests of these bins. In every other bin follow precisely M §1 and VL §5 (far or near according to the maximum over \emph{all} bins). Write \(U_0\) for the ordinary paired labels of VL in those other bins, empty in the far case, and put \FitDisplay{
 U=U_0\cup D,\qquad S=U\cup E\cup P\cup W,\qquad R=V(K_N)\setminus S .
} As before \(E\) is the set of exceptional labels after classifying the remaining block candidates, and \(W\) is the union of donor blocks. The word \emph{exceptional} in these steps always refers to \(E\), not to the unrestricted guest class.

Take \(W\) as in VL §5; its size \(h\) can be chosen between \(10^{-200}n\) and \(1.5\cdot10^{-200}n\) far, and between \(10^{-60}n\) and \(1.5\cdot10^{-60}n\) near, since \(b\le\rho^2 n\). The far supply estimate still holds after losing \(|D|\le2\epsilon n\) bins. In particular all donor block guests have size at most \((1+\eta/4)n\) far and at most \(n\) near. We have \(s=|S|\le3\cdot10^{-200}n\) far and \(s\le3\cdot10^{-60}n\) near. Apply VL §§1--4 inside every regular block, including donors.

\paragraph{1.2. Four disjoint donor sets}\label{src-local:Aggregate-core:four-disjoint-donor-sets}

Take separate unions \(Y_1,Y_2,W_D\) of whole donor blocks, each of size between \(h/10\) and \(h/8\). Write \(Y=Y_1\cup Y_2\) and \(W_0=W\setminus(Y\cup W_D)\), of size at least \(5h/8\).

\begin{itemize}
\tightlist
\item
  \textbf{Unrestricted large vertices.} Call every nonpivot vertex of degree \(>an\) in an ordinary guest or giant high (in an ordinary guest every vertex is a nonpivot). Place all high vertices at globally distinct positions of \(Y\), according to their bipartition side in \(Y_1\) or \(Y_2\). There are at most \(2\epsilon n/a<h/20\) high vertices by the unrestricted mass bound. Thus high-high edges are available, as they join different blocks. Every giant pivot goes to its own bin label \(x\in D\); several giants may use the same \(x\), but never the same high label. High-pivot edges are likewise available. Each high vertex has degree at most \((1-\sigma)n\), since a giant's other vertices have degree at most \(\sigma n+1\). Apart from their own regular-block guests, the labels \(Y\) host no other core or ordinary vertex before the leaf payments.
\item
  \textbf{Active partners of giant pivots.} For each active guest in a bin \(x\in D\), place its largest leaf pile at \(x\) (root the core there), and all its other sites in \(W_D\), disjoint even across the guests of the same bin. These secondary sites each carry at most \(n/2\) leaves. Place them parent-first avoiding a donor parent's entire block, used edges, and positions with prior special core-degree charge at least \(10T\) or prior special leaf weight at least \(.01n\), using \(T=\lceil4\gamma n\rceil\). There are at most \(4|D|\) such guests so the charge tests exclude at most \(8|D|/10+400|D|\) choices, and injection, whole-block loss and previously used core edges at a parent with possible endpoint in \(W_D\) cost at most \(4T+b+11T\). All these costs together are less than \(h/20\) for our choices. Thus the additional special leaf weight at any position of \(W_D\) is at most \(.51n\).
\item
  \textbf{Original special placements.} Use only \(W_0\) in place of \(W\) for the M and VL special placements not in \(D\). No donor is taken from \(Y\) or \(W_D\) in these steps. The tests in VL §6.2 and M §3.1 still have room: the prior combined exclusions there are less than \(h/10+h/4+.2m\), where \(m\le|E|\le\rho^2 n\), and the additional ones in §3.1 below cost at most \(.001q\) at a donor test with \(q\le9p/8\). All previous estimates on original special-guest counts hold since bins meeting \(D\) were removed. The internal block payments of VL did not use an edge between different blocks.
\end{itemize}

The sets \(Y,W_D,W_0\) each contain \emph{all} hosts of each included block. This separation permits distinct Galvin steps later, without combining the maximum load of one class with a short list from another.

\subsubsection{2. Preparing the exceptional cut}\label{src-local:Aggregate-core:preparing-the-exceptional-cut}

In all cases place the remaining original special sites (including those for \(U_0\) and unpaired extras) on the schedule of VL §6, as modified in M when \(p>0\). Use \(W_0\) and the changes below. Throughout §§2--3 defer the primary payments at \(U\) and all payments of donor-block guests outside their home blocks. When \(p=0\), use VL §6 unchanged apart from the donor restriction to pay \(K_E\), take \(Q=C=\varnothing\), and go directly to §4. For \(p>0\) use M §§2--4 subject to §1 and the following changes for assisted exceptional guests. Use \(P\) as the \(p\) passive hosts. Always peel every possible pile of weight at least \(m+p\) before stopping the peel, even once \(m<p/8\). Thus if any exceptional labels remain their weights are all below \(m+p\). Let \(C\) denote the following assisted exceptional labels and let \(Q\) denote the positions to be used in their additional star forests.

\begin{itemize}
\tightlist
\item
  \textbf{Small remainder} \(m<p/8\): let \(C\) be all these \(m\) labels and \(Q=P\cup C\). Do not run the subsequent selected-site placement on these labels. No edge in \(K_Q\) has been used, and no other active guest needs an edge there. Earlier peeled guests paid to all these labels from outside \(Q\).
\item
  \textbf{Larger remainder} \(m\ge p/8\): use precisely the assisted set \(C\) of M §2 (at most \(J+p/20\) labels), and put \(Q=P\). The clique on \(Z\), including \(C\), is still handled by M §4. No other guest needs \(Q\)--\(C\) edges or edges within \(Q\).
\end{itemize}

Write \(d=|C|\), \(q=|Q|\). In both cases \(d\le q/9\) and \(p\le q\le9p/8\). If \(d=0\), complete the unchanged M §§2--4 placements, leaving just \(K_P\) on \(E\cup P\) for the ordinary guests, and skip to §3.3. Otherwise \(q>K_0\) since in the small case a remaining guest has average site weight at least \((n/2-T)/T>K_0\) with maximum less than \(q\), and in the larger case \(p>K_0\) by M. Choose \(\epsilon\) so small that all \(O(q)\) costs below with the displayed fixed constants are negligible compared with \(.01n\), and that the smallness tests of M §1 hold for \(D_0\).

Each assisted guest has an independent set of sites of total weight at least \(.1n\) with each weight \(w\) satisfying \(K_0\le w<q\) and core degree at most \(100\gamma' w\). In the small case choose such a set as in M §2 without splitting by heaviness. In the larger case use M's already chosen heavy or light class: a guest requiring assistance in that case has all those weights below \(p\). In this larger case choose one of those sites at the guest's own label \(x\in C\) before any other choices, and reserve one leaf there for a head in \(Q\). This is a single auxiliary placement in \(Z\) in the sense of M §§3--4, with the same bounds on lost weight, membership and heavy-pair counts. Its \textbf{one} target in \(Q\) is assigned in §3 below. There is no such outside site in the small case.

For each assisted guest, after any outside site has been removed from this set, take two largest remaining sites as its guard sites. Give each site the effective integral capacity \(\min(w,\lfloor q/1000\rfloor)\), and let \(L\) be the smaller of the two guard capacities in this guest. Then \(1\le L\le q/1000\), and all other effective capacities are at most \(L\). In a fixed parent-first order choose additional sites, called centers, from the available independent set up to first reaching effective capacity \(1000q\). Each original weight is at most 2000 times its effective capacity, so the choice is possible and the original total, including guards, is below \(3\cdot 10^6q\). Choose ordinary selected sites for \(K_Z\) in the larger case only from the chosen class \textbf{after} this prefix, omitting the two guards anywhere in the order. Their stock is ample, since apart from the guards and outside site every available site through the end of the prefix was chosen.

Choose \(d\) disjoint pairs of labels of \(Q\) in advance, one per assisted guest, and place the two guard sites at that pair. The other centers are assigned interleaving their donor parents in §3. Every core site of an assisted guest not placed in \(Q\) or \(Z\) goes to a donor in \(W_0\). All guard, center, outside and selected sites in one guest are independent.

\subsubsection{3. Spanning star forests on the assisted labels}\label{src-local:Aggregate-core:spanning-star-forests-on-the-assisted-labels}

We shall embed one system of leaf edges per assisted guest, meeting \textbf{every} vertex in \(Q\) and using only edges of \(K_Q\) except for the one additional edge from the outside site in the larger case. The heads in \(Q\) within that guest are all labels not used for its guards or centers. Additional leaves of its sites remain demands to be sent to \(R\) in M §5.3.

\paragraph{3.1. Interaction with donor placements}\label{src-local:Aggregate-core:interaction-with-donor-placements}

Process assisted guests one at a time through the last center in their chosen order, then handle the other prefixes and the remaining placements as in M §3. Keep the previous donor tests involving \(Z\) (on the larger remainder); add a donor cap \(10^{-6}q\) on the prior number of incidences to the guards and centers in \(Q\), counting both parents and children. The total such charge is at most \(100\gamma'\cdot 3\cdot10^6q d\), and a single insertion adds at most \(3\cdot10^6q/K_0\). The new test therefore excludes fewer than \(.001q\) donor choices, and a donor parent forbids fewer than \(2\cdot10^{-6}q\) positions for a center in \(Q\). No leaf edge in the star forests has a donor endpoint.

At each position of \(Q\) keep the cumulative \textbf{original} weight of guards and centers. Disallow a new non-guard center there when its prior weight is at least \(10^{10}q\). Count all guards from the beginning. This costs fewer than \(.001q\) choices by the total weight bound. Thus the final original weight at a position of \(Q\) is at most \((10^{10}+1)q\), bounding its core degree by \(100\gamma'(10^{10}+1)q\). A donor insertion has at most two extra preassigned guard neighbors, whose edge tests are affordable by this bound. All other placements are parent-first except for the same preassigned sites as in M. In particular an additional center sees at most one earlier neighbor; injection at \(Q\) costs fewer than \(3\cdot10^6 q/K_0\) positions. The prior bounds for placement on \(Z\) use its actual sites, not membership in \(Q\): no selected site is placed in \(Q\). In the larger case the preassignment of a single outside site has exactly the same effect on the \(Z\) bounds as in M, and \(3\cdot10^6q\) weight lost from stock is less than the allowed \((J+102)p\) there. In the small case there is no selected or spread layer, and the ordinary donor caps of M for core degree and total donor weight still work since any donor site in these guests has weight less than \(q\).

\paragraph{3.2. Guard pairs and coverage}\label{src-local:Aggregate-core:guard-pairs-and-coverage}

Process the \(d\) systems in the order just specified. Maintain the following rules: * Neither member of an unprocessed guard pair has been an earlier center. Their sets of earlier neighbors in the systems are disjoint. * At a vertex the total number of previously assigned edges out of it as center or guard is at most \(q/3+q/1000\).

When choosing the additional centers of the current guest, avoid the guard pairs of this and all later systems, and avoid vertices whose earlier outgoing total is at least \(q/3\). A previous guard label is no longer reserved. The current guard pair has no prior outgoing total. If \(r\) systems have already been placed, the two tests cost at most \(2(d-r)+3r\le3d\) positions: each system had at most \(q\) edges. Thus together with §3.1 at least \(.65q\) positions remain at each step. Choose uniformly among those eligible. These choices may interleave donor placements as described above. By the maintained rules the previous undirected degree at a position of \(Q\) in all the systems is at most \(q/3+q/1000+d<.45q\), because it was a leaf at most once per earlier system.

Consider the following tests of this random center placement: 1. For each individual label other than the future guard pairs, count the total effective capacity of new additional centers adjacent to it by a fresh edge. 2. For each future guard pair count the capacity of such centers adjacent to \textbf{both} its members by fresh edges.

For a single label the probability of compatibility at each draw is at least \(.1\), since at most \(.45q+1\) positions fail even before intersecting with eligibility. For a future pair the same holds, since its two members have degree at most \(r\) each. Declare a test bad if this capacity is below \(3q\). The probability of failure of each test is at most \FitDisplay{
       \exp\{(3-.1(1-e^{-1})1000)q/L\}<\exp(-60 q/L).
} Indeed for an effective capacity \(b'\le L\) the conditional expectation of \(\exp(-b'\mathbf1_{\rm compatible}/L)\) is at most \(\exp(-.1(1-e^{-1})b'/L)\) by convexity. Multiplying and using the total capacity proves the bound. The expected number of bad tests is at most \(q\exp(-60q/L)<L/10\). Choose an outcome with fewer than \(L/10\) bad tests. This is an existence choice separately at each step; the donor exclusions in §3.1 were deterministic bounds for any admissible history.

Pay the leaves of this system as follows. The targets are all noncenter, nonguard positions of the current guest in \(Q\). Treat a future pair as one test with two targets. For a bad single target there is a fresh edge from one of the two guards, by disjointness of the two guards' previous neighborhoods. Bad future pairs can use one edge each from different guards: every edge between the current pair and a future pair is fresh, since neither pair has served as a center. Thus each guard uses fewer than \(L/10\) slots.

Now ensure every center and guard has at least one incident edge by assigning one further distinct good single target per center and guard, and in the larger case also one such target at the outside site. This is possible greedily since at most \(2d\) positions belong to future pairs, at most \(.45q\) neighbors are unavailable, fewer than \(L/10\) single labels fail, and the number of centers and guards is at most \(3\cdot10^6q/K_0\). The outside site has no earlier paid edge into \(Q\); only one such edge will be required. All effective capacities are at least two.

For every remaining good test, use additional centers of fresh compatible edges. A good single needs one such center, a good pair two \textbf{different} such centers. At least \(3q-q=2q\) total compatible effective capacity is still free at the time, and no center contributes more than \(q/1000\). This suffices for the choices. As the edge to each target is unique and the two members of any future pair get distinct neighbors unused previously by \textbf{either}, the disjoint-neighborhood rule persists. No center or guard pays more than \(q/1000\) now, proving the other maintained bound. No future guest's guard can have been used as a center before its turn.

All vertices of \(Q\) were incident to at least one edge of each system, without repeating any resident label in its guest. The stars just placed use different edges from the core edges (\(Q\) sites are independent and have only donor core neighbors), from \(K_Z\) payments, and from other payments of M. Complete the other core placements, payments of \(K_E\) outside the assisted edges and payments of exceptional edges to \(P\) as specified.

\paragraph{3.3. What remains on the assisted and passive labels}\label{src-local:Aggregate-core:what-remains-on-the-assisted-and-passive-labels}

Consider only the remaining edges on \(E\cup P\). In the small case only unused edges of \(K_Q\) remain there, with maximum degree at most \(q-1-d=p-1\). In the larger case the remainder is on \(Q\cup C\), with all its edges either inside \(P=Q\) or in the cut \(P,C\). At each \(P\) vertex the initial degree for these edges was \(p-1+d\), of which at least \(d\) have been covered. Every vertex of \(C\) has lost its own one outside edge from the cut of degree \(p\). Thus the maximum residual degree is again at most \(p-1\). In the case \(d=0\) use \(K_P\) directly.

By Vizing's theorem for simple graphs these edges split into \(p\) matchings; make the splitting equitable by alternating-path swaps between pairs of colors as in VL. For \(p\ge100\) each resulting matching has at least \(p/3\) edges, since there were initially at least \(\binom p2\) and we used at most \(dq\le(9/64)p^2\) edges. Each has at most \(p\) edges. For smaller \(p\) empty matchings are allowed.

\subsubsection{4. Completing unrestricted forests on safe block pairs}\label{src-local:Aggregate-core:completing-unrestricted-forests-on-safe-block-pairs}

Fix the safe block pairs of M §5.2 before making any placements in \(R\) outside their home blocks. The hypotheses there hold for the same reasons as in M: the far load span is at most \((1-\eta/2)n\), near all remaining first guests have size above \((1-\eta)n\), and the bounds on \(s\) are unchanged. Each host in \(R\) has more than \(1.05n\) partners in safe pairs. Until now no crossing edge \(R,S\) and no interblock edge on \(R\) has been used.

At a forest insertion on \(R\) charge the full degree of that vertex immediately. Never choose a label there with prior charge at least \(B_*/2\). All inserted vertices have degree at most \(an<B_*/2\). The number of excluded labels is at most \(4\epsilon n^2/B_*\) by total unrestricted incidence, and the charged degree at any label is at most \(B_*\). In this section and §5 choose \FitDisplay{
 \alpha=(1000D_0)^{-1},\qquad \delta_*=10^{-12},
} and, in addition to the preceding tests, require \FitDisplay{
 p<\zeta n,\quad D_0p<B_*,\quad
 4\epsilon n^2/B_*+2D_0p/\alpha+2p+1<.001n,\quad
 2D_0^2p/(.03n)<\delta_* .
} All hold for sufficiently small fixed \(\epsilon\) and then large \(n\). Reserve one distinct private label in \(R\) for each ordinary guest, to be used only by its §5 anchor in these forest placements. Require every edge placed within \(R\) to lie on a safe pair.

A giant with pivot degree \(d_x>(1-\sigma)n\) has at most \(n-d_x\) pivot neighbors which are not leaves, since each such neighbor has a distinct child edge in the tree rooted at the pivot. Thus at least \((1-2\sigma)n\) direct pivot leaves are available. Withhold \textbf{all} these direct leaves. Besides the pivot and withheld leaves, fewer than \(2\sigma n\) vertices of this giant remain. Its high vertices have already been placed in \(Y\).

Place all remaining low vertices of the giant in \(R\). Root every component induced by them arbitrarily and work parent-first. Avoid all previous \(R\) labels of this guest and of any other giant at the same bin, and the private labels above. There is at most one earlier low neighbor, which has more than \(1.05n\) safe partners at a loss of at most \(B_*\) to used edges. All additional required edges to high positions are fresh: each is at a label reserved uniquely for this guest, and no earlier active external payments touched it. The same holds for a required edge to the pivot, since the other giants in this bin used disjoint \(R\) labels. The at most four guests per bin lose at most \(8\sigma n\) images to within-bin injectivity, so we have ample choices. This embeds every giant except for its direct pivot leaves.

The same rule for high positions will hold for ordinary guests: all edges from their distinct high labels to \(R\) and \(E\cup P\) are available until the guest itself claims them. Although different high neighbors of one vertex entail simultaneous adjacency requirements, \textbf{none} costs a further exclusion at the choice in \(R\) or in \(E\cup P\). Their interblock edges within \(Y\) have already been accounted for. This is why donor payments were postponed.

\subsubsection{5. Assigning the ordinary matchings with a protected anchor}\label{src-local:Aggregate-core:assigning-the-ordinary-matchings-with-a-protected-anchor}

When \(p=0\) skip this section. Assign the \(p\) rows of §3.3 to distinct ordinary guests and use empty rows for any extra ordinary guests. In each guest we will realize its row using labels of \(Q\cup C\). Its high vertices already have labels in \(Y\), and every other vertex goes to \(R\). All ordinary placements together use degree at most \(D_0p\) at any position in \(Q\cup C\).

Process one ordinary guest at a time. Let \(r\le p\) be its row size. Choose any \(r\) edges of its §1 induced matching as \textbf{slots}. Their endpoints have degree at most \(D_0<an\), so none is high. Remove both endpoints of every slot and also the already assigned high vertices, leaving a low forest. For a forest vertex \(v\) write \(w(v)\) for its number of edges to the slot endpoints. Thus \FitDisplay{
                \sum_v w(v)\le2D_0r\le2D_0p.
} Write \(h_0=\max_v w(v)\), using zero for an empty forest. If \(h_0>0\), designate one maximizing vertex \(v_*\) as the \textbf{anchor}. Place it first at its private position. All incident interblock and \(R\)--\(S\) edges there are still available. By acyclicity, it is adjacent to endpoints of \(h_0\) different slots. Crucially, every \textbf{other} low forest vertex touches at most one endpoint among these \(h_0\) slots: two such edges would close a cycle through the slots and \(v_*\), or within a single slot.

For \(y\in Q\cup C\), let \(T_y\subset R\) be its neighbors in earlier ordinary embeddings, so \(|T_y|\le D_0p\). Forbid every position in \(R\) belonging to more than \(\alpha p\) of these sets. This costs at most \(2D_0p/\alpha\) positions since earlier rows have at most \(2p^2\) endpoints, each of degree at most \(D_0\). If \(p\le n^{1/3}\) forbid instead their entire union, of size at most \(2D_0p^2=o(n)\). No private position of an unprocessed guest is forbidden in either case.

Embed the rest of the low forest on \(R\) in rooted parent-first order, rooting the anchor component there if present, uniformly among allowed images at each step. Require every forest edge to use a safe block pair, avoid reusing any earlier edge, and impose the previous position and charge tests, excluding all private labels. At least \(.03n\) images remain: a low parent has more than \(1.05n\) partners before exclusions, injectivity within the guest costs at most \(n\) positions, used edges cost at most \(B_*\) at the parent, and the other tests cost at most \(.001n+o(n)\). Roots need no partner test and have still more choices. Edges to high vertices use available edges as explained in §4.

Orient abstract slots and host row edges arbitrarily. A slot is \textbf{compatible} with a row edge if the endpoint assignment given by the orientations reuses no previous ordinary edge to its low forest neighbors. All edges to high neighbors are available. Each slot is incompatible with at most \(2D_0\alpha p=.002p\) row edges, by the position test and disjointness of the row. For \(p\le n^{1/3}\) or \(h_0=0\) every choice works. Assume henceforth \(p>n^{1/3}\), \(h_0>0\) and \(r\ge p/3\).

\paragraph{5.1. Few difficult row edges}\label{src-local:Aggregate-core:few-difficult-row-edges}

For \(y\in Q\cup C\) write \FitDisplay{
        W_y=\sum_{v\ne v_*} w(v)\mathbf1_{\phi(v)\in T_y},
} where \(\phi\) is the forest embedding. The sum of the conditional means of these successive summands is deterministically at most \(2D_0^2p^2/(.03n)\le\delta_*p\). The anchor itself contributes zero since its position was private. Call \(y\) bad if \(W_y>p/50\). Every physical row edge \(yz\) with neither endpoint bad is incompatible with at most \(W_y+W_z\le .04p\) slots.

If \(h_0\le100\log n\), the conditional exponential bound from the chord of \(\exp(x/h_0)\) on \([0,h_0]\) gives \FitDisplay{
 \Pr(y\text{ bad})\le \exp\!\big(-(.02-\delta_*(e-1))p/h_0\big).
} Thus we can arrange no bad labels by a union bound.

If \(h_0>100\log n\), subtract the conditional mean from each summand. The resulting martingale sum has variance at most \(h_0\delta_* p\), since each original summand is in \([0,h_0]\). By Chebyshev, \FitDisplay{
 \Pr(y\text{ bad})\le
       \frac{\delta_*h_0}{(.02-\delta_*)^2 p}\ <\ 10^{-7}h_0/p.
} There are at most \(2p\) row endpoints, so with probability above \(.99\) fewer than \(h_0/10\) row edges meet any bad endpoint. We handle these using the protected slots.

\paragraph{5.2. Protection and completion}\label{src-local:Aggregate-core:protection-and-completion}

For \(h_0>100\log n\) count for each \(y\) just the forest contacts with the \(h_0\) anchor slots: \FitDisplay{
        V_y=\sum_{v\ne v_*} w_*(v)\mathbf1_{\phi(v)\in T_y},
} where \(w_*(v)\) counts adjacencies to those slot endpoints. By acyclicity \(w_*(v)\le1\) for \(v\ne v_*\), and \(\sum_{v\ne v_*}w_*(v)\le2D_0h_0\). The conditional means thus sum to at most \(\delta_* h_0\). The chord estimate on \([0,1]\) gives \FitDisplay{
 \Pr(V_y>h_0/10)\le\exp(-(.1-\delta_*(e-1))h_0).
} By union bound we may arrange \(V_y\le h_0/10\) for all \(y\) simultaneously with the conclusion of §5.1. Fix successful forest images.

In the large-\(h_0\) case every physical edge, including a bad one, is compatible with at least \(.8h_0\) anchor slots. Assign the fewer than \(h_0/10\) bad edges to distinct such slots greedily. In the small-\(h_0\) case no such assignment is needed. In either case the remaining compatibility graph is balanced on \(r'\ge .9r\) vertices per side since \(h_0\le r\). Each vertex misses at most \(.04p<r'/2\) neighbors from the opposite side. Hall gives the desired perfect matching. The assigned endpoint images are injective, and no additional edge between them requires payment since the slots are induced. Edges from the endpoints to the forest cannot collide within this guest by injectivity. All further edges inside \(S\) of these ordinary guests were high-high edges in separate donor blocks or high-slot edges, untouched by the previous payments.

\subsubsection{6. Rejoining at the primary bins}\label{src-local:Aggregate-core:rejoining-at-the-primary-bins}

Only the direct giant leaves remain unfinished among the unrestricted guests. Let \(L_x\) be the \textbf{original bin load} in §1 for \(x\in U=U_0\cup D\). The \hyperref[src:Capacity-cuts]{indegree-capacity lemma} applies to the original \(M_0\) bins: their span is at most \(n\); at \(p=0\) their mean is \(n\), and otherwise \(M_0\le2n\) and the mean is less than \(n+n/M_0\). It orients \(K_U\) with indegree at most \(2n-L_x\). No prior edge has been used within \(U\).

For \(x\in U_0\) use the original VL rule: its large-piled extra pays all outgoing edges in \(U\) and all edges to \(S\setminus U\) except the labels of all its combined secondary sites. For \(x\in D\) put \(k_x\) equal to the number of active secondary sites in \(W_D\) and giant high sites in \(Y\) from its bin, together. Their labels are distinct. Use one giant's direct leaves to pay all outgoing edges in \(U\) and all edges to \(S\setminus U\) except these \(k_x\) labels. There are more than enough such leaves. Every such target is available: any previously used edge from \(x\) within \(S\) goes to one of those secondary or high labels. The skipped edges are already occupied or can be paid by a donor. These choices introduce no repetitions in the paying guest.

The combined number of edges of this bin incident to its primary roles at \(x\) \textbf{apart from} those going to its secondary and high labels is at most \(L_x-k_x\). Indeed orient each of its actual trees away from its primary, the pivot for a giant. Each of the \(k_x\) designated vertices has a distinct parent edge. If this edge comes from \(x\) it is among the excluded incidences; otherwise it was never a primary incidence. This argument includes the case of a high vertex with a low parent in \(R\). Consequently the combined number of primary edges to be realized from \(x\) into \(R\), \textbf{including} any already placed pivot edges there, is at most \FitDisplay{
   L_x-k_x-(s-1-k_x-\deg^-(x))\ \le\ |R|.
} The corresponding bound holds at \(U_0\) by VL §7. No previous step used an edge to \(R\) at one of these labels except for those pivot edges.

At \(x\in D\), remove from the palette \(R\) the already spent pivot heads there, at most \(8\sigma n\) of them. Every remaining active primary leaf in that bin allows the entire residual palette. Each remaining giant leaf allows that palette minus the images in \(R\) of its own off-pivot forest, fewer than \(2\sigma n\). Those excluded image sets are disjoint between different giants of this bin, by §4. Hall therefore assigns all remaining primary leaves to distinct heads: for a single giant's requests the individual list is larger than \(n\); requests from two giants or any active primary have union the whole residual palette, and the aggregate count fits. At \(U_0\) the entire palette is available. \textbf{All unrestricted guests are complete.}

Every unused edge within \(S\) now has a donor endpoint, and if it has two they belong to different donor blocks. Indeed \(K_{E\cup P}\) was finished by the exceptional payments and the ordinary slots, \(K_U\) by the orientation, and each unassigned edge from \(U\) goes to a skipped donor. Assign every remaining edge inside \(S\) to a donor endpoint, arbitrarily if there is a choice. Use one perfect matching from the donor block reserve per possible external head, keeping only entries needed for these edges. This is legal as in VL §7: each block guest so far has used only labels of its own block. The unrestricted embeddings placed earlier were different guests.

\subsubsection{7. Demand lists and damaged block pairs}\label{src-local:Aggregate-core:demand-lists-and-damaged-block-pairs}

It remains to assign the special and donor leaf demands toward \(R\). These applications of Galvin's theorem for bipartite multigraphs may be done separately because their \textbf{tail sets are disjoint} and each donor block lies wholly in one of the specified sets.

\begin{itemize}
\tightlist
\item
  \textbf{Donor blocks in \(Y\).} At any \(y\in Y\) at most one high vertex used any edges into \(R\), at most \((1-\sigma)n\) such edges. Every list of available \(R\) heads there has size at least \(|R|-(1-\sigma)n>(1+\sigma/2)n\). The maximum demand degree of the donor block guests is at most \((1+\delta)(1+\eta/4)n\) by VL §§1 and 5, strictly smaller. Color by Galvin. There are no special secondary sites here.
\item
  \textbf{The partners in \(D\) and donors in \(W_D\).} The partners' remaining demands are only at \(W_D\) and the special degree is at most \(.51n\) per tail. Give each edge the list of \(R\) excluding the primary heads already used by its guest. First color those guests with at most \(.9n\) outstanding edges, whose lists are at least \(|R|-n>.99n\). For the rest at most \(.1n\) primary heads per guest and \(.51n\) previously used colors per tail must be excluded, leaving more than \(n\) choices per edge. Galvin applies both times. Finally the donor block guests in \(W_D\) have lists of length at least \(|R|-.51n\), sufficient by the preceding donor degree bound.
\item
  \textbf{The other special guests and \(W_0\).} Apply M §5.3 and VL §7. There were no ordinary contacts to \(W_0\) or \(U_0\). At any \(Q\cup C\) label remove the at most \(D_0p<B_*\) earlier ordinary edges to \(R\); other original special tails have no ordinary edge losses. A label in \(Q\) has at most \((10^{10}+1)q<.01n\) demand from §3.1 and no other active site. In the larger case the outside sites at \(C\subseteq Z\) count under M's auxiliary caps: the total demand bound at \(Z\) is \(10209m+(J+200)p\). Thus the far degree bound still fits the common list lower bound \(|R|-B_*\) and the near two-stage argument of VL §7 retains its linear list slack. In the near case, after the special steps, donor block guests of \(W_0\) have the same \(|R|-.51n\) lower bound as above. For \(p=0\) the original estimates of VL apply directly.
\end{itemize}

Pay all remaining \(R\)--\(S\) edges at \(R\) with one reserve matching per possible head per block, using only needed entries, exactly as in M. Every outstanding guest now belongs to an \(R\) block and has no prior images in other \(R\) blocks. The remaining host consists of the interblock pairs there, damaged only by the ordinary and giant forest edges of §§4--5. Each missing edge is on a safe pair, and missing degree is at most \(B_*<10^{-300}b\) by the low-vertex charging rule. Edges from a giant to its pivot and all high-vertex contacts were on the special side or crossed to it and cause \textbf{no} further damage here.

Use M §§6--7 with \(B_*\) replacing \(B_0\). The bound on the mean block size used there still holds: at most \(s\) labels have been omitted from the original \(M_0\)-bin loads of span at most \(n\) and mean in \([n,n+1)\) in the far case, and all remaining first guests have sizes between \((1-\eta)n\) and \(n\) in the near case. The cycle is untouched, reserve charges per external head are unchanged, and the exact equality of remaining demand and remaining edges follows by subtraction from \(Nn\). Thus the same congruence correction, integral flow, prescribed-size list coloring for safe pairs and final regular coloring complete every edge exactly once. Undo mergers and omit fillers. \(\square\)

\textbf{Scope.} The small constant in the unrestricted mass allowance is absolute. This does not cover arbitrary mixtures of intermediate aggregate core size and large aggregate high-degree incidence.


\subsection{Sparse bounded-degree mass in an arbitrary mixture of small-core trees}\label{src:Mixed}
\textbf{Theorem.} There is an absolute \(c>0\) such that for every fixed \(D\ge2\) there exists \(\epsilon_D>0\) with the following property for all sufficiently large \(n\). Set \(N=2n+1\). A finite family of trees of at most \(n\) edges each and total size at most \(Nn\) packs into \(K_N\) if split into: * active trees \(F\) with \(s(F)\le1+c e(F)\), where \(s(F)\) counts nonleaves; * ordinary trees of maximum degree at most \(D\) and total size at most \(\epsilon_D n^2\).

There are no relative count restrictions. In particular every active tree may have a different shape, with or without a large leaf pile. The conclusion also holds if the active trees already have more than \(n/2\) edges and at most \(cn\) nonleaves each.

\textbf{Dependency and terminology.} Use \url{Variable-linear.md}, denoted VL. We call its regular block guests \emph{block guests}, reserving \emph{ordinary} here for the bounded-degree class. The proof first sets aside \(p\) hosts \(P\) for the ordinary guests. Each active label needs to pay to all of \(P\) unless the corresponding edge belongs to an ordinary guest. This is immediate in regular blocks but can fail for small sets of exceptional labels. We construct a trade: most exceptional labels can pay \(P\) through a separate matching reserve, while up to \(p/8\) others can have their entire cut to \(P\) absorbed together with \(K_P\) by the ordinary guests. These ordinary guests then remove a sparse graph from carefully chosen pairs of blocks. We finish exactly by prescribed-size list coloring.

\subsubsection{1. Preparation and parameters}\label{src-local:Mixed:preparation-and-parameters}

Use the absolute constants of VL, allowing \(\gamma\) to decrease and \(\gamma'=T/n\) as there, and set \(c=\gamma/4\). Fix also \FitDisplay{
 \xi=10^{-30},\qquad J=1/\xi,\qquad K_0=10^{50},\qquad H=10^4.
} Take \(\gamma\) small enough that \(\gamma'<10^{-200}\), and for the absolute large-\(m\) tests below. After that take \(\epsilon_D\) sufficiently small for all further tests; in particular \FitDisplay{
 10^6 D\epsilon_D<\beta\,10^{-300},\qquad 10^6 J\epsilon_D<\rho^3 .
} All constants precede \(n\). Unless explicitly specified, estimates involving these constants hold for sufficiently large \(n\).

Remove isolated guests temporarily. Add active stars of size at most \(n\) to fill any shortfall. Concatenate pairs of ordinary trees with combined size at most \(n\) at a leaf in each until no such pair remains. This preserves the degree bound. Move the possible one resulting ordinary guest of size below \(\gamma n/4\) to the active class. Merge the active guests of size at most \(n/2\) in pairs as in VL. Every resulting active guest has at most \(\gamma n\) nonleaves: for active mergers the excess over one is subadditive, and only one guest can add \(\gamma n/4\) extra. In the alternative hypothesis on active sizes, original large active guests do not enter any merger.

Let \(A\) be the remaining ordinary edge mass and set \(p=\lceil A/n\rceil\). If \(p=0\), VL finishes. Otherwise write \(P\) for \(p\) passive hosts. There are between \(p\) and \(2p+1\) remaining ordinary guests, each of size at least \(\gamma n/4\). We have \(p\le\epsilon_D n+1\).

Assign the active guests to \(M=N-p\) bins by the nonincreasing lightest-bin procedure of VL §5. Their mean \(a=(Nn-A)/M\) is at least \(n\) and less than \(n+n/M<n+1\). Every prior minimum, being integral, was at most \(n\). Thus the maximum \(x\) and minimum \(z\) satisfy all bounds of VL §5. The same far and near choices, merges, sets \(E,U,W\) and block constructions apply, including the far donor supply since \(a\le n+1\). In the near case the first guests exceed \((1-\eta)n\) and the extras have total mass at most \(\eta Mn+n\), so the number of special guests is at most \(f+22\eta M+3\), where \(f=|E|\). Include \(P\) in \(S\), so \(S=E\cup U\cup W\cup P\), \(R=V(K_N)\setminus S\), and \(s=|S|\le3\cdot10^{-200}n\) far, \(s\le3\cdot10^{-60}n\) near.

We use VL §§1--4 without any change in each regular block. In particular every regular block of size \(b\) has a regular leaf reserve of degree \(\lfloor .65t_i\rfloor\) with \(t_i\) the local mean, and all its internal edges are paid. We specify in §§2--4 how to place special cores and spend \(K_E\) and edges to \(P\) without needing any block guests outside \(W\) for that step.

\subsubsection{2. Exceptional labels and their auxiliary sites}\label{src-local:Mixed:exceptional-labels-and-their-auxiliary-sites}

Start with \(m=f\). Peel as in VL §6.1 when a guest has a pile of size at least \(m+p\), paying also the edges to all \(p\) hosts in \(P\). Stop at \(m=0\), at \(m<p/8\), or when there is no such pile. When \(m<p/8\), simply use VL §6 on the remaining labels without further payments to \(P\), and give the entire cut from these \(m\) labels to \(P\) to the ordinary guests. Thus in this case fewer than \(p/8\) labels require assistance.

In the nontrivial remaining case \(m\ge p/8\), all weights are less than \(m+p\le9m\). Thus \(m\ge1/(30\gamma')\) by the total leaves, so \(m\) may be assumed sufficiently large for all fixed estimates even if independent of \(n\). Write \(Z\) for these \(m\) labels. In each guest on \(Z\) take independent sites of weight \(w\ge K_0\) and core degree \(\le 100\gamma'w\), and then restrict to either the heavy (\(w>m^{.99}\)) or the light (\(w\le m^{.99}\)) class, retaining weight at least \(.1n\) in the chosen class. This is possible by the same degree-sum and bipartition argument as VL §6.1, with \(K_0T\) lost at small weights. All sites mentioned in the rest of this section come from this chosen set.

Select \textbf{auxiliary} sites to pay the cut to \(P\), by the following rules.

\begin{itemize}
\tightlist
\item
  If some site has weight at least \(p\), place one such site at its own guest label. This one site can pay the whole cut from that label.
\item
  Otherwise, if there are at least \(J\) sites with weight at least \(\xi p\), call the guest cyclic. If there are at least \(J\) cyclic guests, use \(J\) such sites per guest at \(J\) cyclically consecutive cyclic labels beginning with its own label. For each offset the incidences form a perfect matching between guests and labels; each matched site has capacity at least \(\xi p\). Thus there is a \(p\)-regular bipartite subgraph by using \(\lfloor w\rfloor=w\) integral capacities: more explicitly, sum the coordinate minima over the \(J\) offsets to obtain at least \(J\xi p=p\) and keep any \(p\) matching copies. If fewer than \(J\) cyclic guests exist, leave all their labels to be assisted.
\item
  Every remaining guest has all weights below \(p\) in its chosen class and fewer than \(J\) at least \(\xi p\). Call these the spread guests, with \(d\) their number. If \(d<p/20\) leave all their labels to be assisted. Otherwise use the construction in §3 on precisely their \(d\) labels.
\end{itemize}

If any guest is not in the first case then \(p>K_0\), so the number of assisted labels is at most \(J+p/20<p/8\). Every assigned cut is paid by one perfect matching for each host of \(P\) in the specified guest group, along auxiliary sites only. This uses distinct target heads per guest.

Separately choose \textbf{selected} sites for \(K_Z\) in each guest, reaching total weight \(Hm\) for the first time, hence weight in \([Hm,(H+9)m]\). They are disjoint from the auxiliary sites. In spread guests using §3, choose them strictly after the last auxiliary in the rooted order specified there. This is possible since each auxiliary choice or skipped prefix costs at most \(9m+(J+102)p\), and \(m\le f\le\rho^2 n\). All selected and auxiliary sites of one guest are mutually nonadjacent. All other core positions go to donors in \(W\).

The single and cyclic auxiliary placements are preassigned before the donor steps. They share no core edges within one guest. The spread auxiliary placements are interleaved with donor insertions and precede \textbf{all} selected-site placements. We give the shared donor rules next.

\subsubsection{3. Donors and the spread factor}\label{src-local:Mixed:donors-and-the-spread-factor}

\paragraph{3.1. Shared insertion rules}\label{src-local:Mixed:shared-insertion-rules}

The first two donor caps of VL §6.2 are unchanged. At a donor site additionally charge the number of its selected and auxiliary neighbors, the weight of its selected children, and the weight of its spread auxiliary children. Forbid a donor position if these three prior charges there exceed, respectively, \FitDisplay{
            10^{-5}m,\qquad 10^6m,\qquad 1000p
} (omit the last check when not using a spread factor). The total charges are at most \(10^{-10}m^2\), \((H+9)m^2\) and \(101pd\). Indeed each guest's joint selected and auxiliary weight is at most \((H+18)m+(J+102)p\), and the corresponding degree sum is at most \(100\gamma'\) times that. One donor insertion adds at most \(10^{-10}m\) incidences by \(K_0\), at most \((H+9)m\) selected child weight, and at most \(101p\) spread child weight. Thus the final three charges are bounded by \(.0001m,\,2\cdot10^6 m,\,1200p\). The additional tests lose fewer than \(.2m\) choices in \(W\).

Use the order of §3.2 for spread prefixes, then the order of VL §6.2 on the remaining placements, taking heavy selected guests before light selected guests. Root peeled and paired trees as there. Always process a core parent-first, skipping preassigned sites. Thus a donor insertion must avoid used edges to its parent and up to \(J\) preassigned single or cyclic auxiliary neighbors; no additional requirement arises from spread auxiliaries. For a donor parent avoid its entire ordinary block as before.

For justification of the common estimates, temporarily stop at selected load exceeding \(10200m\) at any label, or spread auxiliary load exceeding \(200p\) at a spread label. Until then, at any label in \(Z\), the placed core degree is bounded by \FitDisplay{
  100\gamma'(10209m+(J+200)p)<10^{-100}m,
} also bounding the number of guest cores there since all have positive degree. The spread-only core degree before selected placement at a spread label is at most \(20000\gamma'p\). The donor admissibility estimates therefore hold: even \(J\) earlier auxiliary neighbors cost at most \(J10^{-100}m\) exclusions in \(W\). All these costs are negligible compared with \(h=|W|\) since \(m\le f\le \rho^2 n\), and the first two cap and whole-block estimates are exactly those of VL §6.2. An unassigned selected or auxiliary site can see only a donor parent as earlier neighbor. Each such parent has at most \(.0001m\) used edges to \(Z\). In the spread stage impose also a donor cap \(10^{-10}d\) on prior incidences to \textbf{all} spread auxiliary neighbors, including parents. The total is at most \(100\gamma'\cdot101pd\), so this costs fewer than \(.001d\) donor choices. One insertion adds at most \(101p/K_0\), hence every donor has at most \(2\cdot10^{-10}d\) earlier edges to spread labels in this stage. The temporal order permits the donor parent of many such sites to be placed without already having to satisfy their future edges.

\paragraph{3.2. Spread auxiliaries}\label{src-local:Mixed:spread-auxiliaries}

Assume \(d\ge p/20\) and that there are spread guests requiring this factor; then \(p>K_0\). Root those cores arbitrarily and fix parent-first orders. Use as auxiliary sites the first sites of the chosen class with \(w<\xi p\) up to first reaching \(100p\). The first such sites up to weight \(p\) are the sample. Both overshoots are below \(\xi p\), and the skipped sites of the chosen class in this prefix cost less than \(Jp\). Process each guest's prefix through its last sample site before continuing any spread guest through its last auxiliary site. Interleave donor insertions in the same rooted order as specified in §3.1.

At an auxiliary choice exclude repeated positions within the guest and used incident edges at its donor parent. This loses at most \(101p/K_0+2\cdot10^{-10}d<10^{-8}d\) labels. Conversely at any one fixed spread label, the total auxiliary weight not eligible owing to either exclusion is at most \FitDisplay{
              20000\gamma' p(101p+1200p)<10^{-8}dp .
} Indeed each occupying guest costs at most \(101p\) weight by injectivity, and each previously used donor neighbor excludes at most its total spread child weight.

Place sample sites uniformly at eligible positions of the \(d\) spread labels with prior sample load at most \(20p\). This last test costs at most \((1+\xi)d/20\) choices, leaving at least \(.94d\). The sample load stays below \(21p\). There is a choice simultaneously satisfying \FitDisplay{
 e_{\rm sample}(X,\overline Y)\ge .2p j \qquad
       (|X|=|Y|=j\le d/2),                                      \qquad\text{(1)}
} where \(X\) is any set of spread guests, \(Y\) a set of spread labels and edges count weight. To check, each sample choice hits \(Y\) with conditional probability at most \(j/(.94d)\). The total conditional expected weight of \(X\) landing in \(Y\) is at most \(1.07(j/d)pj\). The exponential estimate of VL §2.2 bounds the probability of at least \(.8pj\) there by \FitDisplay{
    \exp\left((1.07(j/d)(e^v-1)-.8v)j/\xi\right).
} For \(j/d\le10^{-6}\) take \(v=\tfrac12\log(d/j)\), giving at most \((j/d)^{10j}\); otherwise take \(v=.2\), giving at most \(\exp(-100j)\). The union bound over the \(\binom dj^2\) choices succeeds, since \(d\ge K_0/20\) (for the second range \(2\log(ed/j)<31\)). Fix such an outcome.

Assign the remaining auxiliary sites greedily at an eligible position of minimum total auxiliary load, including the sample. There is no \(20p\) cap now. The temporary load stop at \(200p\) cannot occur by the total weight and the basic eligibility bound. Let \(a_x\) be the final auxiliary load at \(x\) and \(a\) its average. At the choices where \(x\) was eligible, the pre-load of the chosen position was at most \(a_x\). Therefore, using the fixed-position exclusion bound, \FitDisplay{
      da\le d\big(\max(21p,a_x)+\xi p\big)+10^{-8}dp .
} Since \(100p\le a\le(100+\xi)p\), this implies \(a_x\ge a-10^{-6}p\). At the last placement at \(x\) at least \((1-10^{-8})d\) positions had load at least \(a_x-\xi p\); summing with the lower bound elsewhere gives \(a_x\le a+10^{-6}p\).

The resulting auxiliary demand has all degrees in \(100p\pm .001p\). Its untouched sample gives (1). Apply the \hyperref[src:Capacity-cuts]{regular-reserve lemma} with \(m=d\) spread labels, \(t=100p\), \(\delta=10^{-5}\), \(\alpha=.002\), target fraction \(1/100\), and \(z=.001\). The two numerical tests hold, including an odd number of labels. The resulting \(p\)-regular factor supplies the perfect matchings of §2.

\subsubsection{4. Selected sites and the exceptional-clique finish}\label{src-local:Mixed:selected-sites-and-the-exceptional-clique-finish}

For \(K_Z\) use the selected sites of §2, and not their auxiliary partners. We verify the following analogue of VL (3): \FitDisplay{
 9800m\le L_x\le10200m,\qquad Q_{xy}\le20m \quad (x,y\in Z,\ x\ne y).   \qquad\text{(2)}
} Here \(L_x\) counts selected weight only, but \(Q_{xy}\) includes the part at \(x\) of guests also containing \(y\) by \textbf{either} a selected or auxiliary site.

As in VL §6, divide \(Z\) into three cells as equal as possible. Assign selected sites to cells balancing the three weights per guest within \(9m\) and permuting cells to balance the three cumulative totals separately among heavy and light guests within \(9m\). Thus any guest contributes less than \(6800m\) selected weight to any two cells. Write \(\mu_H,\mu_L\) for the heavy and light selected totals divided by \(m\).

For the heavy guests use the least-loaded eligible rule. Whenever inserting a selected site, also forbid the creation of a label pair already occurring together in a heavy guest, including auxiliary sites in testing this rule. Record all initial auxiliary pairs beforehand: these pairs may already repeat, but no new pair may repeat one of them. This is legitimate because in every heavy guest \textbf{all} auxiliary and selected sites came from the same \(w>m^{.99}\) class. In particular until the stop the number of heavy guests containing a given label is \(O(m^{.01})\) by the total weight caps, and each heavy guest uses \(O(m^{.01})\) labels; the constants here may depend on \(J\). The same bounds hold after processing every prefix of the heavy placements. Pair and injection exclusions therefore cost \(O(m^{.03})\) options at a step and \(o(m^2)\) total lost weight for any prescribed label, as in VL §6.3. The number of co-occurring other labels at a given label is \(O(m^{.02})\); each such partner or the label itself costs \(O(m^{.01})\) guests with at most \((H+9)m\) weight each. The additional loss of total weight at a fixed label via donor edges is at most \(10^{-100}m\cdot 2\cdot10^6m\) by the child-weight cap.

Every insertion has at least \(.333m\) positions in its cell after these exclusions and the \(.0001m\) loss at a donor parent. Thus every new heavy load lies below \FitDisplay{
          (m\mu_H/3+9m)/(.333m)+9m\le\mu_H+22m.
} For the lower bound on final heavy load \(H_x\), at all choices in its cell where \(x\) was eligible the pre-load chosen was at most \(H_x\). Consequently \FitDisplay{
 m\mu_H/3-9m\le(m/3+1)(H_x+9m)+o(m^2)+2\cdot10^{-94}m^2 ,
} giving \(H_x\ge\mu_H-10m\). The heavy contribution to \(Q_{xy}\) is at most \(9m\), since a repeated pair of auxiliary sites alone contributes nothing to that selected weight.

Choose light sites uniformly among eligible positions in the assigned cell without the pair restriction. Injection losses, including auxiliary positions, are at most \(((H+18)m+(J+102)p)/K_0<10^{-10}m\), so at least \(.333m\) choices remain. Use zero later increments after the temporary stop of §3.1. At any label the sum of conditional expected increments of light load is at most \FitDisplay{
            (m\mu_L/3+9m)/(.333m)\le\mu_L+12m,
} and at completion at least \(\mu_L-.01m\), since the fixed-label loss by injection is at most \(10^{-100}m(H+9)m\), the donor-edge loss is at most \(2\cdot10^{-94}m^2\), and we divide available weight by at most \(m/3+1\).

For the light contribution to \(Q_{xy}\), count the increment when the later of the two positions is placed, treating auxiliary sites as already placed. If \(y\) was earlier, at most \(10^{-100}m+1\) guests used it, and their combined conditional expected contribution at \(x\) is at most \((10^{-100}m+1)(H+9)m/(.333m)\). If \(x\) was earlier, each selected site there has at most \((H+9)m/K_0\) later opportunities in its guest to place at \(y\); the total selected load at \(x\) up to the stop including an overshoot is at most \(10300m\). The resulting sum of conditional means for the light pair test is thus below \(.01m\).

Every light increment is bounded by \(m^{.99}\) and the sum of each test's conditional means by \(11000m\). The exponential estimate of VL §6.3 permits simultaneous deviations at most \(m\) from those sums, since \(O(m^2)\exp(-\Omega(m^{.01}))<1\) for large \(m\). Thus no stop occurs: the upper bound is \((H+9+22+12+1)m<10200m\). Both the lower load and pair estimates in (2) follow.

Finally orient the cell cycle as in VL §6.4. At each tip each incoming tail has at least \((9800-20-1)m\) eligible weight remaining in selected piles, whereas an individual guest contributes at most \(6800m\) to all these tails. Hall's theorem gives distinct guests for all tails at that tip. This completes \(K_Z\) and hence \(K_E\), with no conflict with the auxiliary payments to \(P\).

\subsubsection{5. The ordinary placements}\label{src-local:Mixed:the-ordinary-placements}

First handle the active payments from \(U\) in the near case and the remaining donor payments within \(S\) as in VL §7, treating \(P\) as external heads. The original \(M=N-p\le2n\) bins have span at most \(n\) and mean \(a<n+n/M\), so the \hyperref[src:Capacity-cuts]{indegree-capacity lemma} still applies. Thus each extra at \(u\) can pay \textbf{all} its \(P\) edges while retaining the combined primary bound \(|R|\). Each donor block spends at most \(s\) matching copies on heads in \(S\) outside that block. Now precisely \(K_P\) and the edges between \(P\) and the set \(C\) of assisted exceptional labels remain within \(S\). Here \(|C|\le p/8\).

\paragraph{5.1. Paying the specified cut by well-separated ordinary pieces}\label{src-local:Mixed:paying-the-specified-cut-by-well-separated-ordinary-pieces}

We decompose \(K_P\) together with the cut \(P,C\) into \(p\) rows of disjoint paths of at most three edges, allowing empty rows. For \(p<100\) we may and do keep peeling whenever \(m<p/8\): the average pile in a remaining guest is at least \((n/2-T)/T>200\), and hence in this range all pay to \(P\). Also auxiliary assignments for small \(p\) when \(m\ge p/8\) have no unassigned labels. Thus \(C\) is empty, and the endpoint sums modulo \(p\) partition \(K_P\) into \(p\) matchings.

For \(p\ge100\) use \(\mathbb Z/p\) and construct a starter forest as follows.

\begin{itemize}
\tightlist
\item
  For odd \(p\), the matching \((j,-j)\), \(1\le j\le(p-1)/2\), supplies each cyclic difference up to sign exactly once.
\item
  For even \(p=2q\), put \(k=\lfloor(q-1)/2\rfloor\), \(l=q-1-k\). Take \((j,-j)\), \(1\le j\le k\), and \((q-r,q+r+1)\), \(0\le r<l\). These pairs have disjoint endpoints, with differences \(2j\) and \(2r+1\) up to sign, covering all but the diameter.
\end{itemize}

In each consecutive triple of indices within a family replace the middle edge by the edge from the first listed endpoint of the first pair to the second listed endpoint of the third. It has the same cyclic difference up to sign, and a path of length three now replaces the three disjoint edges, freeing both old middle labels. Use disjoint triples starting at index 1 in each family, leaving leftover pairs intact (including index 0 in the second family). For even \(p\), \(-2\) and \(q-2\) are both freed; add their diameter as an isolated edge. At least \(p/8\) labels are unused: for odd \(p\) at least \(2\lfloor(p-1)/6\rfloor\), and for even \(p\) at least \(2(\lfloor k/3\rfloor+\lfloor(l-1)/3\rfloor)-2\).

Translate this starter by all \(p\) offsets, erasing the diameter on the last \(p/2\) translates when even. These paths cover \(K_P\) exactly. Assign a distinct unused starter label to each \(v\in C\); at offset \(i\) use the edge from \(v\) to its translated label. This covers all the required cut edges without conflicts in any row.

Use a different ordinary guest for each row. The components can be realized at pairwise distance at least three in that guest. Indeed select the required path lengths successively, deleting their closed radius-two neighborhoods from consideration. Each deletion costs \(O_D(1)\) vertices and creates \(O_D(1)\) new components. After \(O(p)\) such steps at most \(O_D(p)\) vertices can lie in components with no three-edge path, since a tree of maximum degree \(D\) and diameter at most two has order at most \(D+1\). There are at least \(\gamma n/4\) guest edges, enough by taking \(\epsilon_D\) sufficiently small. These preplacements are induced and every remaining vertex has at most one preplaced neighbor, by separation and acyclicity.

\paragraph{5.2. Choosing safe block pairs before completing ordinary trees}\label{src-local:Mixed:choosing-safe-block-pairs-before-completing-ordinary-trees}

Let \(\ell=|R|/b\) and \(G\) be \(K_\ell\) minus a fixed cycle. Keep the cycle untouched for final corrections. With \(t_i\) the active mean from VL in block \(i\), define \FitDisplay{
           x_{ij}=b/2+(t_i-t_j)/\ell .
} These complementary numbers have \(x_{ij}/b\in[.24\eta,1-.24\eta]\) in the far case, by the original load span \(\le(1-\eta/2)n\) and \(\ell b=N-s\), and in \([.495,.505]\) in the near case. For each edge of \(G\) choose the first side independently as follows, and preliminary complementary shares \(u_{ij}\) summing to \(b\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(|x_{ij}-b/2|\le .02b\), orient by a fair coin and reduce the first side's share from its \(x\)-value by \(.04b\), raising the second by the same amount.
\item
  Otherwise leave the shares \(x\) unchanged, choosing the smaller side first with probability \(.56\), and the larger first with probability \(.44\).
\end{enumerate}

Call an edge safe if it is of the first type or oriented smaller first in the second type. Its preliminary first share is at most \(.48b\). We may ensure at once for every block: * at least \(.53\ell\) safe neighbors; * the change in row sum from \(x\) on \(G\) is at most \(10^{-4}\eta n\) in magnitude; * the sum of preliminary shares when this block is second is at most \(.56\sum_{j:ij\in G} x_{ij}+.01n\).

Indeed the safe probability is at least \(.56\), the expected row change is zero, and each expected second contribution is at most \(.56x_{ij}\) (in the first case \(.5x_{ij}+.02b\le.56x_{ij}\)). Hoeffding and the union bound give simultaneous success: all failures together cost at most \(6\ell\exp(-10^{-11}\eta^2\ell)<1\), using \(\ell\ge1/\beta\).

Complete the ordinary guests on \(R\) only, using for every edge with both endpoints in \(R\) only \textbf{safe} pairs of blocks. At this time all \(R\)--\(S\) edges are still free from active placements. Root each unplaced forest arbitrarily and proceed parent-first. At a step with an earlier neighbor in \(R\), at least \(.53\ell b>1.05n\) positions belong to safe partner blocks. There is at most one such earlier neighbor and at most one preplaced neighbor in \(S\). Even ruling out \(2D(2p+1)\) further positions for previously used ordinary edges and \(n\) positions for injectivity is affordable. If there is no earlier neighbor in \(R\), use all of \(R\) before exclusions. This completes every ordinary tree, including those with no preplacements, and gives maximum degree at most \FitDisplay{
                B_0=D(2p+1)<10^{-300} b
} in all ordinary edges combined.

\paragraph{5.3. Returning to the active guests}\label{src-local:Mixed:returning-to-the-active-guests}

Finish special and donor demands with heads in \(R\) as in VL §7, deleting from each tail list its previously used ordinary edges. In the far case Galvin applies since the lists still exceed \((2-.23\eta)n\). In the near case even the combined primary uses at \(U\) have no exclusions because ordinary guests never touch \(U\). The subsequent Galvin applications there have linear slack exceeding \(B_0\). In the smaller-terminal case \(m<p/8\) the original estimates at \(Z\) apply; otherwise \(10209m+(J+200)p\) replaces \(25m\) and is still negligible compared with \(n\). The remaining edges \(R\)--\(S\) are paid from \(R\) by one perfect matching per possible head in \(S\) per block, using only needed tails, as in VL. This includes the edges to \(P\).

Every remaining active leaf demand has both guest and tail in a single block of \(R\). The host graph left consists exactly of the interblock pairs of \(R\) minus the ordinary edges used on safe pairs.

\subsubsection{6. Exact list coloring with prescribed color sizes}\label{src-local:Mixed:exact-list-coloring-with-prescribed-color-sizes}

We record an elementary ingredient for damaged pairs. Let a bipartite multigraph have \(b\) vertices on each side and \(bk\) edges, where \(k>0\) need not be integral and \(k\le.49b\). Write \(\chi_0=10^{-6}\). Suppose * \(\Delta\le (1+\chi_0)k\); * there are \(b\) colors; each left vertex forbids at most \(\chi_0 k\) of them, and each color is forbidden by at most \(\chi_0 k\) left vertices; * the desired color counts \(a_i\) are integers totaling \(bk\), with \(|a_i-k|\le\chi_0 k\).

Then a proper list edge-coloring attaining all these counts exists. Start with a proper list coloring by Galvin. Draw arcs from a color \(i\) to a distinct color \(j\) if some \(i\)-edge can individually switch to \(j\) now. Along a simple directed path from an overfull to an underfull color perform these changes in reverse order. Each replacement color has only lost an edge since availability was tested, or is the last color; no new conflict is possible. Thus the sum of absolute count deviations decreases.

If no such path exists while deviations remain, let \(S'\) be the colors reachable from overfull colors, including the overfull colors themselves, and \(B\) the complement. Fix any underfull \(j\in B\). The number of edges avoiding both endpoints of every \(j\)-edge and the left vertices forbidding \(j\) is at least \FitDisplay{
         bk-(2+3\chi_0)k\Delta\ge .019bk.
} Each such edge has color in \(B\), hence \(|B|\ge .019k\) by the matching size bound.

Let \(e'\) count the edges colored in \(S'\), and let \(d'\) be their degrees. For each such edge \(uv\), every color in \(B\) must be forbidden at its left endpoint or present at one of its endpoints. Thus \FitDisplay{
    d'(u)+d'(v)\le2\Delta-|B|+\chi_0 k.
} Sum this and apply Cauchy on each side, yielding \FitDisplay{
 (b-|B|)(1-\chi_0)k\le e'
      \le b\big((1+1.5\chi_0)k-|B|/2\big).
} The first inequality follows since no color in \(S'\) is underfull. Rearranging gives \(|B|(b/2-k)\le2.5\chi_0 bk\), hence \(|B|\le250\chi_0 k\), a contradiction. Iteration proves the assertion.

\subsubsection{7. Paying the damaged interblock pairs}\label{src-local:Mixed:paying-the-damaged-interblock-pairs}

As in §5.2 use \(G\) and the chosen directions. Let \(T_i\) be the current demand total in block \(i\). On each pair of \(G\) round the second share to the nearest integer and give the first the complementary integer, denoting the result by \(v_{ij}\). For now charge to the first side all \(r_{ij}=r_{ji}\) missing edges on that pair, meaning that for a pair oriented \(i\) first the preliminary \textbf{edge} totals are \FitDisplay{
           B_{ij}=b v_{ij}-r_{ij},\qquad B_{ji}=b v_{ji}.
} The sum over missing edges incident with one block is at most \(bB_0\). In general write \(C_i=\sum_j B_{ij}\).

Choose \(0\le A_i<b\) on the untouched cycle of blocks satisfying \FitDisplay{
        A_i-A_{i-1}\equiv T_i-C_i\pmod b .
} This is possible since \(\sum(T_i-C_i)=\ell b^2\). On the pair \(i,i+1\) assign \(A_i\) edges at \(i\) and the rest at \(i+1\), as in VL §8, costing at most \(2b\) matching copies per block. Write \(T'_i\) for the new demand total. Now \((T'_i-C_i)/b\) are integers summing to zero.

Here are detailed error bounds for the correction. In each block each guest and tail degree, and hence \(T'_i/b\), differs from \(t_i\) by at most \(\delta t_i+s+2b\). Its regular reserve still has degree at least \(.64t_i\). In the far case the mean \(\bar t\) of \(t_i\) differs from \(n\) by at most \(1+2ns/|R|\), since at most \(s\) active labels were omitted from bins of mean \(a\) and span at most \(n\). In the near case the loads classified are all in \([(1-\eta)n,n]\). Thus \FitDisplay{
 \left|\sum_{j:ij\in G}x_{ij}-t_i\right|
       \le |(\ell-1)b/2-\bar t|+2b
       \le
       \begin{cases}
          10^{-190}n & \text{far},\\
          10^{-53}n & \text{near}.
       \end{cases}
} The preliminary row change is at most \(10^{-4}\eta n\), rounding costs at most \(\ell/2\), and the per-row charge for missing edges in share units is at most \(B_0\). Consequently \FitDisplay{
       |(T'_i-C_i)/b|\le
        \begin{cases}
          .001\eta n &\text{far},\\
          10^{-45}n &\text{near}.
        \end{cases}
} Here \(\ell\) stays bounded as \(n\) grows. By integral flow on \(G\), adjust complementary shares by integers to meet these corrections exactly, with capacity \(\lfloor .005\eta b\rfloor\) per edge per direction far, \(\lfloor 10^{-40}b\rfloor\) near: a cut of smaller side \(j\) has at least \(j(\ell/2-2)\) edges, with \(\ell b=N-s\). Cancel opposite adjustments. Denote the final complementary shares by \(k_{ij}\).

All shares are between \((\eta/5)b\) and \((1-\eta/5)b\) far, and between \(.44b\) and \(.56b\) near. On \textbf{safe pairs}, the first share is at most \(.49b\). On each pair oriented \(i\) first the actual first and second edge totals are now \(bk_{ij}-r_{ij}\) and \(bk_{ji}\). They meet every outstanding block total. In particular \(D_i=\sum_{j:\, j\ {\rm first}} k_{ij}\), the sum of the shares where \(i\) is second, satisfies \FitDisplay{
          D_i\le .56t_i+.011n\le .59t_i
} by §5.2 and the correction bounds. Take \(D_i\) unused perfect matchings from its regular reserve as the second graph. For \(P_i=T'_i/b-D_i\) we have \(P_i\ge .19n\), and the first graph contains \(bP_i\) edges and has maximum degree at most \(P_i+10^{-130}n\) far or \(P_i+10^{-50}n\) near.

Equitably color the first graph into its maximum degree many matchings. Each has size at least \((1-10^{-128})b\) far or \((1-10^{-48})b\) near. As in VL §8, concatenate and take consecutive chunks of the prescribed first edge totals, one per pair where \(i\) goes first. A chunk of length \(bk\), where \(k=k_{ij}-r_{ij}/b\), meets at most \FitDisplay{
      2+k/(1-10^{-128})\quad\text{far},\qquad
      2+k/(1-10^{-48})\quad\text{near}
} matchings. Both bounds are below \(b\) and at most \((1+10^{-6})k\), since \(k\ge(\eta/6)b\) far and \(k\ge.43b\) near.

On an undamaged pair use ordinary equitable coloring with the \(b\) heads of the second block, each receiving exactly \(k_{ij}\) edges. For a damaged pair, the first side is safe, hence \(k\le.49b\). A tail forbids the heads on its missing edges, with at most \(B_0\) forbidden entries at each tail or head. Prescribe for each head \(y\) exactly \FitDisplay{
                a_y=\deg_{\rm pair}(y)-k_{ji}
} first payments, using the residual pair degree \textbf{before} the first coloring. These counts sum to \(bk\), and \(|a_y-k|\le B_0\le10^{-6}k\). Section 6 therefore supplies this coloring.

Every head in the second block now has exactly \(k_{ji}\) free neighbors in the first block. Combine these lists over all pairs where a given block goes second. Each tail there has a list of exactly \(D_i\) heads, and Galvin colors its \(D_i\)-regular second graph using every available edge. All palettes are separated within guests, and their own home cores are outside these last palettes. Thus every guest is complete and every host edge used exactly once. Undo mergers, omit fillers and restore isolated guests. \(\square\)

\textbf{Limitations.} This treats arbitrary counts and sizes with a small but fixed positive mass of bounded-degree trees. It does not cover a prescribed intermediate density of such trees for arbitrary small-core companions, nor trees combining unrestricted degree with an extensive arbitrary core.


\subsection{Exact mixed packing at variable sizes via expanding leaf reserves}\label{src:Variable-linear}
This note concerns small cores. A packing assigns each tree an injective copy, using no host edge twice. At exact total size it is a decomposition. Trees in a finite list may repeat. Nonleaves mean vertices of degree at least two.

\textbf{Theorem (absolute nonleaf bound for large and medium trees).} There is an absolute \(\gamma>0\) such that, for all sufficiently large \(n\), the following holds. Write \(N=2n+1\). A list of trees of sizes (edge counts) at most \(n\), totaling \(Nn\), decomposes \(K_N\) if all but at most one tree have size \(>n/2\) and each tree has at most \(\gamma n\) nonleaf vertices. No leaf-pile bound, common shape, or condition that the guests partition into \(N\) equal sums is imposed.

\textbf{Corollary (relative nonleaf bound for arbitrary sizes).} Take \(c=\gamma/2\). For all sufficiently large \(n\), every finite list of trees \(F\) of at most \(n\) edges each, totaling at most \(Nn\) edges, packs into \(K_N\) whenever each has at most \(1+c e(F)\) nonleaves. There is no bound on the number of guests. Indeed discard isolated guests temporarily, fill unused mass with stars of size at most \(n\), and repeatedly merge two guests of size at most \(n/2\), identifying one nonleaf of each (an endpoint if a single edge). For \(s(F)\) the number of nonleaves, \(\max(0,s-1)\) is subadditive under this operation. Each resulting tree therefore has at most \(1+c e\le1+cn\le\gamma n\) nonleaves, and all but at most one have more than \(n/2\) edges. Apply the theorem, then undo all mergers and padding. In particular this covers arbitrary mixtures with sizes \(n/2+1\) through \(n\) subject to the core condition, not just lists of \(N\) trees.

The new ingredient in §§1--4 is a regular reserve obtained even for diffuse, unboundedly many leaf piles in one guest. The resulting interface permits unequal macro-block shares, eliminating a need for nearly equal checkerboard scores. The proof uses the two finite \hyperref[src:Capacity-cuts]{capacity-cut lemmas}, elementary concentration and König's bipartite edge-coloring theorem, together with the following coloring facts.

\begin{itemize}
\tightlist
\item
  A bipartite multigraph with maximum degree \(\Delta\) can be properly edge-colored from individual lists of size at least \(\Delta\) by \href{https://doi.org/10.1006/jctb.1995.1011}{Galvin's theorem}. To recall the argument, give its edges ordinary proper ranks \(1,\ldots,\Delta\) by König. Left vertices prefer smaller, right vertices larger ranks; each edge has at most \(\Delta-1\) preferred alternatives at its two ends in total. For a color, find a stable matching among edges listing it, by letting unmatched left vertices propose their eligible edges in preference order while right vertices retain their best offers, rejecting the rest. Each proposal is made at most once; parallel offers are distinct. Every eligible unmatched edge has an endpoint matched to a preferred edge. Use the color on this matching, delete it, and erase the color from all remaining lists. Every edge losing one listed color loses at least one preferred alternative. Lists thus stay strictly larger than the surviving preferred-alternative counts, and iteration colors all edges.
\item
  With any common palette of size at least \(\Delta\) one can color properly and equitably, meaning that color sizes differ by at most one. Starting with König's coloring, if the sizes of two colors differ by two or more, swap along an alternating path containing one extra edge of the larger color. Such a path exists because the union of two colors is a disjoint union of paths and even cycles. The sum of squared sizes decreases until the sizes are equitable.
\end{itemize}

\subsubsection{1. The regular-block interface}\label{src-local:Variable-linear:the-regular-block-interface}

Fix constants \FitDisplay{
 \eta=10^{-100},\qquad \delta=10^{-140},\qquad
 \rho=10^{-1000},\qquad \theta=\rho^2,\qquad
 \alpha=10^{-10}.
} In what follows a \emph{guest} in a regular block may itself be a tree merged from several originals. Consider any trees of size between \(n/2\) and \(2n\) with at most \(T=\lceil4\gamma n\rceil\) nonleaves. The core is the induced tree on those nonleaves. Its vertices are called sites and their weights are their numbers of attached leaves.

Classify the trees first by the integer part of their size divided by \(\rho n\). A tree is \textbf{diffuse} if every weight is at most \(\rho n\); otherwise it is \textbf{concentrated}. For a concentrated tree order the heavy sites (weights at least \(\theta n\)) by decreasing weight. Record their number and the integer parts of their respective weights divided by \(\theta^2 n\). The resulting number of classes is at most an absolute constant \(B\). Choose fixed \(\beta>0\) with \((B+1)\beta\le\rho^2\) and take even \(b=2\lfloor\beta n/2\rfloor\). Choose \(\gamma>0\) sufficiently small after \(\beta\), in particular \(T\le \rho^{100} b/1000\), and decrease it further when specified. All parameters are fixed before taking \(n\) large.

\textbf{Block lemma.} For any \(b\) guests of one class, of mean edge count \(t\), place all their cores inside a block of \(b\) hosts. Use all remaining internal edges for attached leaves, avoiding guest collisions. The remaining bipartite demand multigraph between guests and host parents (one edge per outstanding leaf) then has every degree within \(\delta t\) of \(t\) and a spanning regular submultigraph of degree \(\lfloor.65t\rfloor\).

Here and below a perfect matching of this demand graph can pay edges to a single arbitrary external head, even if only a subset of its host tails needs to pay that head. One matching per distinct head is sufficient, and unused entries remain outstanding. We prove the lemma next.

\paragraph{1.1. Preassigned sites}\label{src-local:Variable-linear:preassigned-sites}

In a concentrated block call the first heavy site the primary. Identify the guests and hosts with \(\mathbb Z/b\). Put heavy sites at successive offsets \(2^j-1\), \(0\le j<r_i\), from the guest label \(i\). There are at most \(2/\theta\) such offsets, all \(<b/2\) for large \(n\). Their positive differences \(2^k(2^{j-k}-1)\) recover both indices, so no host pair lies in two heavy sets. Reserve the edges between heavy sites. Maintain \textbf{nonreciprocity}: two different guest labels cannot each be in the other's core. This holds initially by the offsets. For concentrated blocks there is just one pool of all hosts.

In a diffuse block, split the hosts into 21 cells, also called pools, of sizes \(q=b/21+O(1)\). To construct owners at scale \(t\), take the last weight \(\tau t\) when decreasing weights first total \(.05bt\). Then \(0<\tau\le2\rho\). At least \(.02b\) guests each have at least \(.02t\) weight at or above this threshold, since otherwise the combined mass there is at most \((.02\cdot1.01+.02)bt<.05bt\). Choose \(\lfloor b/100\rfloor\) of these guests as owners \(\mathcal A\), and let \(\mathcal B\) denote the others. Each owner guest can designate 2000 pairwise nonadjacent sites of weight at least \(\tau t\) by the maximum-weight bound and bipartiteness.

Use a bipartite graph assigning each host eight distinct owners, every owner at most 2000 hosts, every two hosts at most two common owners, and every set of \(j\le10^{-10}b\) hosts at least \(3j\) owner neighbors. For completeness, choose eight distinct owners sequentially for each host uniformly among the owners of current degree below 2000, at least \(b/200\) choices overall. The chance of three shared owners for a fixed pair is \(O(b^{-3})\). The union bound for the expansion failure is at most \FitDisplay{
 \sum_{j\le10^{-10}b}\binom bj\binom{\lfloor b/100\rfloor}{3j}
 (600j/b)^{8j}
 \le\sum_{j\le10^{-10}b}[10^{25}(j/b)^4]^j=o(1),
} where \(j\ge1\) and the final estimate follows by splitting at \(\sqrt b\).

Preplace one designated site for each assigned host of an owner. Maintain the rule that for any distinct \(v,x\), at most two of \(v\)'s owners have a site at \(x\). It holds initially; when placing another site of an owner, forbid every host already occupied by any other owner of any of its assigned hosts. The fixed sites within each owner were independent, so they use no edges yet.

\paragraph{1.2. Good sites and prefixes}\label{src-local:Variable-linear:good-sites-and-prefixes}

Root each core arbitrarily and order unplaced sites parent-first. At an unplaced site let \(w\) be its weight, \(d\) its full core degree, and \(P\) the weight of all its children that were not preassigned. Put \FitDisplay{
 C=\rho^{-4},\quad K=\rho^{-10},\quad
 \lambda=\rho^{40},\quad \varepsilon=\rho^{1/2}.
} A site is good when \(d\le CTw/t\) and \(P\le Cw\); otherwise bad. Total bad weight per guest is at most \(4t/C\) from the sums of \(d,P\). All unplaced weights are at most \(2\rho t\).

In every diffuse block we will sample an initial segment. In a concentrated block do the same \textbf{unless} one reference guest has heavy sum at least \(.70t\). In that latter case every guest has heavy sum at least \(.69t\) and we do not sample. When sampling, every guest has at least \(.28t\) good unplaced weight: the heavy sum varies by at most \((2/\theta)\theta^2n\), the core edge cost is at most \(T\), and in the diffuse case at most 2000 owner sites were preassigned. Take the shortest parent-first prefix in each guest whose good weight reaches \(\alpha t\). Its good sites are the \textbf{sample}; their total per guest is between \(\alpha t\) and \((\alpha+2\rho)t\). Process every such prefix before the remaining sites of any guest, in a fixed order; intervening bad sites obey the bad rule below.

For the good sites after the prefix use one type in the concentrated case. In the diffuse case use two types: \textbf{ordinary} (in \(\mathcal B\) with \(w\le\tau t\)) and other. Within each guest separately assign the sample, and each subsequent good type, to pools, always choosing a pool of least assigned weight of that type. This gives discrepancy at most \(2\rho t\) per type in this guest. Assign bad sites to any pools. Thus each diffuse guest has total weight at most \(.049t\) in each cell, even counting all owners and all bad sites pessimistically.

In a pool of size \(q\), divide its assigned sample total by \(q\), writing \(a\) for this mean, and denote the subsequent good means by \(\mu\) for each type. All means are at most \(1.1t\), \(a\le 2\alpha t\), and: * For diffuse blocks the ordinary mean is at least \(.92t\), and \(a+\sum\mu\) is within \(10^6\rho t\) of \(t\). Indeed sites strictly above \(\tau t\) cost below \(.05bt\), the owner guests account for at most \(.011bt\), and sample, bad sites, preassigned sites, and core edges cost at most \((\alpha+2\rho+4/C+4000\rho+T/t)bt\) altogether; the pool rounding costs at most \(2\rho t\) per guest per type plus the \(O(1)\) pool-size error. * In concentrated blocks \(a+\mu\) is the mean unplaced good weight. If we sampled then \(\mu>.27t\).

\subsubsection{2. Masks, placement and expansion}\label{src-local:Variable-linear:masks-placement-and-expansion}

For diffuse blocks use independent masks \(M_i\) with each host included independently for each guest with probability \(\sigma=.001\). Require membership for all sites not preassigned. For concentrated blocks take all hosts in every mask and \(\sigma=1\).

Fix masks satisfying the following properties. Here \(\zeta=\rho^8\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In each pool \(Q\), \(|M_i\cap Q|=(\sigma\pm\zeta)q\). For every guest subset \(I\) and \(Y\subseteq Q\), \FitDisplay{
   \left|\sum_{i\in I}|M_i\cap Y|-\sigma |I||Y|\right|\le\zeta q^2.       \qquad\text{(1)}
  }
\item
  For each pool and subsequent good type write \(w_i'\) for its weight assigned there from guest \(i\). For every \(x\) in the pool the sum of \(w_i'\) over \(i\) with \(x\in M_i\) is \(\sigma q\mu\pm\zeta qt\). In diffuse blocks the sum restricted further to \(y\in M_i\) for any fixed \(y\ne x\) is at most \(2\sigma^2qt\).
\item
  If \(\mu\ge 2\varepsilon t\), take the shortest terminal segment of that type's fixed order in this pool having weight at least \(\varepsilon qt\). For each pool host \(x\), the segment weight masked at \(x\) is at least \(\sigma\varepsilon qt/2\).
\item
  For diffuse blocks every \(k\) distinct masks intersect in at most \(2b\sigma^k\) hosts, \(1\le k\le\lceil4\log\log n\rceil\).
\end{enumerate}

The single-host and terminal tests follow by Hoeffding after grouping by guest; weights per guest are at most \(1.01t\). For (1) the failure probability of any fixed test is \(\exp(-\Omega(b^2))\), beating all subsets. For the intersection bound the means are at least \(b/(\log n)^{O(1)}\), so Chernoff beats the number of tests. All these bounds are trivial in the all-host case where applicable. An implication of (1) is that for any \(Y\) with \(|Y|\ge\rho q\), all but at most \(\varepsilon q\) guests have at least \(\sigma\rho q/2\) mask positions there.

\paragraph{2.1. Eligibility rules}\label{src-local:Variable-linear:eligibility-rules}

At every placement preserve injectivity, nonreciprocity or owner protection as applicable, and freshness of edges to already placed neighbors. Reserve each core edge immediately when its second endpoint is inserted.

Track the sample load, each subsequent good load and the cumulative bad charges \(d,P,w\) at each host. At bad insertions forbid prior bad charges exceeding \(10^7 T,10^7t,10^7t/C\), respectively. At a sample insertion forbid prior sample load above \(.01t\) and choose uniformly among eligible hosts. The subsequent good choices are specified below.

We next establish uniform bounds on exclusions. At every host assume each good load is at most \(4000t\), and bad charges at most \(2\cdot10^7T,2\cdot10^7t,2\cdot10^7t/C+2\rho t\). These imply that the total placed core degree, number of occupying guests, and weight sum of later neighbors are bounded by \(KT,KT,Kt\), respectively, counting all preassigned sites too. Each unplaced-at-the-outset vertex has positive core degree (the sole site of a singleton core is heavy). Later neighbors at a nonpreassigned vertex are children; every preassigned site contributes at most \(1.01t\) to later weights. Each host has at most \(2/\theta+8\) preassigned roles.

Thus before extra load tests each insertion excludes at most \(\lambda q\) positions apart from its pool and mask constraints: injectivity costs \(T\), nonreciprocity at most \(KT\), owner protection at most \(14000T\), and edge collisions at most \((2001+2/\theta)KT\) from the parent and preassigned neighbors. Conversely, for each fixed host \(x\), the total good weight in its pool excluded at \(x\) by these same tests is at most \(\lambda qt\): injectivity costs at most \(1.01KTt\), nonreciprocity \(1.01Tt\), and owner protection at most \(1.01\cdot16000 KTt\); for edge reuse, at most \(KT\) final neighbors of \(x\) carry at most \(Kt\) later weight each. These estimates hold also on any prefix. They follow from \(q\ge b/22\) and \(T\le\rho^{100}b/1000\).

The bad tests exclude fewer than \(10^{-6}b\) choices by the total charges. The sample cap excludes at most \(2\alpha b/.01\) choices. Consequently each good insertion, including a sample, has at least \(.99\sigma q\) choices and each bad insertion at least \(.95\sigma q\). This proves the bad and sample bounds by induction, and the subsequent rules below preserve the assumed good bounds. In particular every sample load is at most \(.011t\).

\paragraph{2.2. Expansion of the sample}\label{src-local:Variable-linear:expansion-of-the-sample}

When sampling, with positive probability for all sets \(X\) of guests and \(Y\) of hosts with \(|X|=|Y|=h\le b/2\), the sample of \(X\) sends at least \(.2\alpha th\) weight outside \(Y\).

Indeed the total sample weight of \(X\) is at least \(\alpha th\). At any sample decision in pool \(Q\) for guest \(i\), its conditional probability of landing in \(Y\) is at most \(|M_i\cap Y\cap Q|/(.99\sigma q)\). For \(h\le10^{-6}b\) this is at most \(23000 h/b\). For larger \(h\), sum the conditional means of weights landing in \(Y\), using that each guest's sample in each pool is at most \((\alpha+2\rho)t/21+2\rho t\) in diffuse blocks and at most \((\alpha+2\rho)t\) in concentrated blocks. By (1) the sum is at most \FitDisplay{
 \frac{1.001\alpha t}{.99\sigma b}
           \left(\sigma h^2+\zeta b^2\right)
 \le .52\alpha th .
} For smaller \(h\) it is at most \(24000(h/b)\alpha th\).

For detail on the union bound, if adapted increments lie in \([0,2\rho t]\) and their conditional means sum to at most \(u\alpha th\), the exponential chord inequality and Markov give for \(v>0\) a bound \FitDisplay{
 \Pr(\text{sum}\ge.8\alpha th)\le
 \exp\big((u(e^v-1)-.8v)\alpha h/(2\rho)\big).
} For \(h\le10^{-6}b\) take \(v=\frac12\log(b/(24000h))\). Then \(u(e^v-1)\le\sqrt{24000h/b}\) and \(.8v=.4\log(b/(24000h))\), whose difference dominates \(.08\log(b/h)\) at \(b/h\ge10^6\). For larger \(h\) use \(v=.2\), obtaining at most \(\exp(-100h)\). The small-range bound is at most \((h/b)^{10h}\). These beat \(\binom bh^2\) after summation (split the small range also at \(\sqrt b\)). Fix such a sample.

\subsubsection{3. Compensating the sample}\label{src-local:Variable-linear:compensating-the-sample}

In each pool write \(c_x\) for the sample load at \(x\) minus the mean \(a\) of that pool. Then \(\sum c_x=0\) and \(|c_x|\le.011t\). Use this adjustment for the subsequent ordinary type, or the sole concentrated type. For the other diffuse type use adjustment zero instead. In particular any nonzero adjustment occurs for a type with mean \(\mu>.27t\).

\paragraph{3.1. Deterministic types}\label{src-local:Variable-linear:deterministic-types}

Choose an eligible host minimizing adjusted load \(G_x+c_x\) of the current type, where \(G_x\) is that type's own cumulative good load. The sole exception is the ordinary diffuse type if \(\tau<1/\log^2 n\), treated below. The choice is feasible and preserves the \(4000t\) bound because there are at least \(.99\sigma q\) eligible hosts and the total is at most \(1.1qt\).

For every deterministic type the final adjusted loads \(L_x=G_x+c_x\) satisfy \FitDisplay{
     \mu-5\varepsilon t\le L_x\le\mu+10^5\varepsilon t .             \qquad\text{(2)}
} When \(\mu<2\varepsilon t\) the lower bound is immediate since the adjustment is zero. Otherwise the terminal segment of mask property 3 has at least \(\sigma\varepsilon qt/3\) weight for which \(x\) was available, by the fixed-host exclusion bound. Such choices used at least \(\sigma\varepsilon q/12000\ge \rho q\) different hosts, each at adjusted load at most \(L_x\) before insertion and thus also at the start of the terminal segment. Earlier good insertions of this type, except those belonging to at most \(\varepsilon q\) guests, could reach at least one such position by (1) and the basic exclusions. They were therefore made at adjusted pre-load at most \(L_x\).

At any host \(y\) the total weight inserted under this condition is at most \(\max(L_x,\max c_v)-c_y+2\rho t\) by monotonicity. Summing and bounding the exceptional guest weight and terminal segment separately gives \FitDisplay{
 q\mu\le q[\max(L_x,\max c_v)+2\rho t]+1.01\varepsilon qt+
                   \varepsilon qt+2\rho t.
} For nonzero adjustment, \(\max c_v\le.011t\) and \(\mu>.27t\), so the displayed maximum must be \(L_x\); for zero adjustment it is already \(L_x\). This proves the lower bound. At the last insertion at \(x\), at least \(\sigma q/2\) hosts then had adjusted load at least \(L_x-2\rho t\). Combine this with the lower bound on all others and the mean \(\mu\) to obtain the upper bound. A host with no insertions has \(L_x\le\mu\).

\paragraph{3.2. Very small ordinary weights}\label{src-local:Variable-linear:very-small-ordinary-weights}

In this case define \(b_x=1-c_x/\mu\) for the ordinary diffuse type in each pool; we have \(.98\le b_x\le1.02\) and \(\sum b_x=q\). Choose among eligible hosts with probabilities proportional to \(b_x\). Temporarily stop if any ordinary good load exceeds \(4t\); later random increments are zero after that stop. The preceding eligibility estimates apply until the stop, including the crossing insertion.

Although \(b_x\) can depend on the masks through the sample, (1) applies \textbf{simultaneously} to all such weights. Indeed for any guest set \(I\), \FitDisplay{
 \left|\sum_{i\in I}\big(\sum_{x\in M_i\cap Q}b_x-\sigma q\big)\right|
 \le2\zeta q^2
} by integrating (1) over superlevel sets. Thus at most \(4\rho^4 q\) guests have inner sum deviating by more than \(\rho^4q\) (separate the two signs). For every other guest the denominator on eligible positions is within \(2\rho^4 q\) of \(\sigma q\); for all guests it is at least \(.95\sigma q\).

For a fixed host \(x\), therefore, the sum of conditional expected increments at \(x\) is at most \(b_x\mu+\rho^2t\), and at least \(b_x\mu-\rho^2t\) if there is no stop. To see this use mask property 2, subtract at most \(\lambda qt\) for the basic exclusions, and allow at most \(4\rho^4q\cdot1.01t\) exceptional guest weight in either bound, using the crude denominator on those guests. The sum restricted to guests also masking \(y\ne x\) is at most \(.003t\) by the two-mask test and the crude denominator.

Simultaneously for every host and ordered pair these random sums differ from their own conditional-mean sums by at most \(\varepsilon t\) with positive probability. Indeed the increments lie in \([0,\tau t]\) with conditional means summing to at most \(2t\); the exponential chord bound used in §2.2, with a sufficiently small fixed positive or negative exponent and \(e^v-1-v=O(v^2)\), bounds each failure probability by \(2\exp(-\Omega(1/\tau))\). This beats the polynomial number of tests. The stop cannot occur on this event by the upper estimate, and then \(|G_x+c_x-\mu|\le 2\varepsilon t\). This also proves (2) for this type. Fix one such outcome.

\paragraph{3.3. Loads}\label{src-local:Variable-linear:loads}

All host demands are now \(t\pm\delta t/10\). Indeed in a concentrated block the heavy roles occur once per index at each host, with sums varying by at most \(2\theta n\). The sample compensation adds its mean \(a\) when the subsequent type and sample are added. In either kind of block apply (2), add the bad charges of size at most \(2\cdot10^7t/C+2\rho t\) and in a diffuse block at most eight owner weights. Use §1.2 and \(\varepsilon=\rho^{1/2}\ll\delta\). In a diffuse block every host has at least \(.90t\) subsequent ordinary good weight even after subtracting the adjustment. Guest degrees also lie within \(\delta t/10\) of \(t\) by the size class and the core edge bound.

\subsubsection{4. Internal payment and a regular factor}\label{src-local:Variable-linear:internal-payment-and-a-regular-factor}

In a concentrated block pay each noncore internal edge at an endpoint whose primary's guest does not contain the other endpoint. This is possible by nonreciprocity; each primary has more than \(\rho n>b\) leaves. Each guest uses distinct heads.

In a diffuse block we do not prescribe orientation scores. Direct noncore edges between cells at cyclic forward differences \(2,\ldots,10\) in that direction. Direct all other noncore edges arbitrarily. Every tip receives edges from at most 12 cells. For an arc \(v\to x\), call it exceptional if at least \(.10t\) subsequent ordinary good weight at \(v\) belongs to guests containing \(x\) in their core. The count entering \(x\) is at most \(11KT\le10^{-10}b\) since \(x\) is in at most \(KT\) cores.

At most \(\tau t\) exceptional arcs leave a host. In the tiny-weight random regime there are none by §3.2 because every site of a guest in \(\mathcal B\) belongs to its mask. Otherwise take \(k=\lceil\log(1/\tau)\rceil\le\lceil4\log\log n\rceil\). For fixed \(v\), let \(P_i\) be the subsequent ordinary good weight there from guest \(i\), so \(P_i\le\tau t\) and \(\sum P_i\le1.1t\). At any exceptional tip \(x\) the sum of products of \(P_i\) over ordered \(k\)-tuples of distinct indices masking \(x\) is at least \((.05t)^k\), since deleting up to \(k-1\) indices from \(.10t\) leaves at least \(.05t\). By the intersection test summing over such tips gives at most \(2b\sigma^k(1.1t)^k\). Hence there are at most \(2b(22\sigma)^k\le\tau t\) such tips.

At each tip match exceptional tails to distinct owners of the tails that do not contain that tip. This follows by Hall from \(3j\) expansion and loss of at most two owners per tail. There is enough capacity at every owner site by the outgoing bound. For each tip match all other incoming tails to distinct eligible subsequent ordinary good guests. At each such tail there is at least \(.90t-.10t-b>.75t\) eligible remaining weight. Any one guest contributes at most \(12(.049)t<.59t\) to all these tails, giving Hall by counting. Pay one leaf per assigned arc. The two guest classes are disjoint, and no guest repeats any head.

Both guest and host degrees remain within \(\delta t\) of \(t\), since each guest uses at most \(b\) internal leaves and each host pays at most \(b\) such edges. In a nonsampled concentrated block the heavy permutations give a regular subgraph of degree at least \(.69t-b\) by taking coordinate minima. Indeed the pre-payment heavy-coordinate extrema differ from the reference total by at most \(2\theta n\) and only primaries were spent. This suffices by extracting perfect matchings.

Otherwise the sample is untouched. Apply the \hyperref[src:Capacity-cuts]{regular-reserve lemma} with \(m=b\), degree error \(\delta\), expansion \(.2\alpha\) from §2.2, \(d=.65\), and \(z=20\delta\). Both numerical conditions follow from \(\delta\ll\alpha\). This gives a reserve of degree \(\lfloor .65t\rfloor\), completing the block lemma.

\subsubsection{5. Preparing unequal loads and a donor set}\label{src-local:Variable-linear:preparing-unequal-loads-and-a-donor-set}

We prove the theorem. Drop any isolated guest until the end. For a one-edge guest regard one endpoint as the sole site of its core, of weight 1. There is at most one guest of size at most \(n/2\); in particular the guest count is at least \(N\) and at most \(2N\).

Assign the guests in nonincreasing order of size to a currently least loaded of \(N\) bins labeled by the hosts. Write \(x,z\) for maximum and minimum final loads. Then \FitDisplay{
 n\le x\le 2n,\qquad z\ge n/2,\qquad x-z\le x/2\le n .
} In fact, when \(x>n\), the last guest of a heaviest bin had size at most \(x/2\), and its previous load was at most \(z\). If \(x=n\) all bins have load \(n\). Each bin contains at most four guests since all but at most one exceed \(n/2\).

\textbf{Far case:} \(x\le(2-\eta)n\). Merge each bin's guests into one tree by identifying one chosen core site of each, yielding at most \(T\) nonleaves. Put \(U=\varnothing\). All merged trees enter ordinary classification.

\textbf{Near case:} \(x>(2-\eta)n\). The last guest in a heaviest bin exceeded \((1-\eta)n\) since the previous load was at most \(n\). All bins were occupied at that point, so every first guest exceeded \((1-\eta)n\). The additional guests, or extras, have total size at most \(\eta Nn\) and hence number at most \(2\eta N+1\). Call an extra large-piled if it has a site of weight at least \(.1n\). Such an extra must be the second and final guest in its bin: a prior extra, if present, would have size at least \(.1n\), bringing the total above the current average bound \(n\) and preventing another addition. Likewise no further addition follows a large-piled extra. Let \(U\) consist of labels of bins with a large-piled extra, so \(|U|\le10\eta N\). Keep the two guests of each such bin together as a pair, not merged. Every other first guest enters ordinary classification; keep each unpaired extra separate.

In each case split the entering guests by §1 into blocks of \(b\), with fewer than \(b\) exceptions per class. The labels of their bins supply the hosts for each block. The exceptional guests have labels \(E\), with \(f=|E|\le B b\le \rho^2 n\). Choose a union \(W\) of whole ordinary blocks for donors, of size \(h\) with \FitDisplay{
  10^{-200}n\le h\le 2\cdot10^{-200}n \quad\text{(far)},\qquad
  10^{-60}n\le h\le 2\cdot10^{-60}n \quad\text{(near)}.
} In the far case require all donor guests to have size at most \((1+\eta/4)n\). The mean load \(n\) assures at least \(\eta N/(8+\eta)\) labels with load at most \((1+\eta/8)n\); discard exceptions and use the class width to cover their entire blocks. This suffices since \(b\le\rho^2 n\). Set \FitDisplay{
 S=E\cup U\cup W,\qquad R=V(K_N)\setminus S,\qquad \ell=|R|/b .
} Write \(s=|S|\), at most \(3\cdot10^{-200}n\) far or \(3\cdot10^{-60}n\) near. Apply the block lemma to \textbf{every} ordinary block, including donors, placing cores and paying all its internal edges. In what follows \emph{ordinary} means a guest in one of these blocks. The \(F\) other, special guests are the exceptions \(E\), the pairs at \(U\) and all unpaired extras. Thus \(F=f\) far and \(F\le f+22\eta N+1\) near.

\subsubsection{6. Placing special cores and covering the exceptional clique}\label{src-local:Variable-linear:placing-special-cores-and-covering-the-exceptional-clique}

We interleave the placement of special sites with load balancing and collision control. Put \(\gamma'=T/n\). We may decrease \(\gamma\) so that \(\gamma'\) is sufficiently small in all estimates here.

\paragraph{6.1. The exceptional hosts}\label{src-local:Variable-linear:the-exceptional-hosts}

Start with \(m=f\). Whenever a remaining exceptional guest has a site with weight at least \(m\), place its largest site at its own label, remove this guest and label, and decrease \(m\) by one. Use its largest pile to pay all edges to the still remaining labels. Its other sites will be placed in \(W\). Let \(Z\subset E\) be the final set, of size \(m\). This peel pays every edge of \(K_E\) except \(K_Z\); none of the later cores will require edges inside \(E\).

If \(m>0\), every remaining exceptional guest has all weights below \(m\), and \FitDisplay{
     m>(n/2-T)/T\ge1/(3\gamma').
} Thus \(m\) may be assumed sufficiently large for all absolute estimates involving it, even if \(m\) does not tend to infinity with \(n\). Every such guest has a nontrivial core. In each, keep only sites with weight \(p\ge10^6\) and core degree \(d\le100\gamma' p\); this loses at most \(10^6 T+2T/(100\gamma')\) weight. The heavier side of their core bipartition therefore retains at least \(.23n\) weight. Divide these independent sites into heavy (\(p>m^{.99}\)) and small (\(p\le m^{.99}\)), retaining the heavier class in total weight. It has weight greater than \(21m\) since \(m\le f\). Select sites in this class until the sum first reaches \(20m\). Their weight is in \([20m,21m]\). Each guest selects at most \(21m/10^6\) sites, and in the heavy case at most \(21m^{.01}\). Put only these selected sites into \(Z\) and the rest in \(W\). We will ensure that for \(x,y\in Z\), \(x\ne y\), \FitDisplay{
 18m\le L_x\le25m,\qquad Q_{xy}\le2m,                         \qquad\text{(3)}
} where \(L_x\) is the total selected weight placed at \(x\) and \(Q_{xy}\) the part contributed by guests also placed at \(y\).

Split \(Z\) into three cells of sizes \(m/3+O(1)\). Within each guest assign each selected site to a currently lightest cell by weight; the three totals differ by at most \(m\). Therefore any two cells together get at most \(14m+2m/3<15m\) from that guest. Separately within the heavy and the small classes, permute each guest's cell labels to balance the three cumulative assigned weights within \(m\): match the next three decreasing totals to the three increasing cumulative totals. Each new pairwise difference is a difference of two numbers in \([0,m]\) up to sign.

\paragraph{6.2. Donors and interleaving}\label{src-local:Variable-linear:donors-and-interleaving}

Process peeled guests, guests with heavy selected sites, then guests with small selected sites, then pairs and unpaired extras. Each paired guest puts a largest site at its shared label \(u\in U\), all its other sites in \(W\). Require distinct hosts for all of the pair's secondary sites \textbf{across both guests}. Unpaired extras put all sites in \(W\). Root peeled and paired guests at their label sites, others arbitrarily, and process each guest parent-first. Preserve injectivity in each core and require a fresh edge to the parent at every insertion. At a donor placement for a child of a donor site, avoid the parent's entire ordinary block to bypass all prior ordinary payments. No other ordinary edge can interfere.

Track at each donor host the cumulative special core degrees, weights, number of selected neighbors (parents and children), and weight of selected children of its placed special sites. Before insertion forbid hosts already exceeding respectively \FitDisplay{
       10T,\qquad \chi n,\qquad .0005m,\qquad 50m,
 \qquad \chi=\begin{cases}\eta/100&\text{far},\\ .01&\text{near}.\end{cases}
} Omit the last two tests when \(m=0\). The four total charges are at most \(2TF,2nF,21m^2/10^6,21m^2\): for the third use the selected degree bound \(100\gamma'\cdot21m^2\). Thus the four tests forbid at most \FitDisplay{
             F/5+2F/\chi+.042m+.42m<h/10
} hosts. Final bounds are \(11T\), \((1-\eta/2+\chi)n\) far or \(.51n\) near, \(.001m\), \(100m\). Indeed a peeled or paired secondary weighs at most half its guest's size, all other donor sites weigh at most \(\max(m,.1n)\), and a single insertion has at most \(21m/10^6\) selected neighbors and \(21m\) selected child weight.

Temporarily stop if any \(L_x\) exceeds \(25m\). Until that stop, selected core degrees at any such host sum to at most \(2500\gamma'm\). At a peeled host or a pair label the special core degrees sum to at most \(2T\). Thus a donor placement loses at most \(2T+b+11T+2T+2500\gamma'm<h/4\) further choices to injectivity including the other member of a pair, whole-block avoidance and previously used special core edges. The payments in the peel are internal to \(E\) and cost no donor choices. For a selected site the only possible earlier neighbor is a parent in \(W\). Its donor host has at most \(.001m\) used edges into \(Z\) by the third charge above. This justifies the eligibility bounds below.

\paragraph{6.3. Verification of (3)}\label{src-local:Variable-linear:verification-of-3}

Place each heavy selected site on a least loaded eligible host of its assigned cell, additionally forbidding any pair of selected hosts from occurring together in two heavy guests. Until the stop a host occurs in at most \(25m^{.01}\) such guests and co-occurs with at most \(525m^{.02}\) other hosts. Injectivity and pair avoidance therefore cost \(O(m^{.03})\) choices per insertion. At least \(.33m\) choices remain in the assigned cell. Let \(\mu_H,\mu_L\) be the respective total heavy and small selected weights divided by \(m\). Every new heavy load is at most \FitDisplay{
       (m\mu_H/3+m)/(.33m)+m\le\mu_H+1.3m<25m.
} For any fixed \(x\), the heavy weight assigned to its cell for which \(x\) was unavailable by pair avoidance or injectivity is \(o(m^2)\): \(x\) and at most \(525m^{.02}\) partners each occur in at most \(25m^{.01}\) guests, of selected weight at most \(21m\) each. The additional weight unavailable because of a previously used core edge is at most \(2500\gamma'm\cdot100m\) by the donor child-weight bound. At all other choices the chosen pre-load was at most the final heavy load \(H_x\) at \(x\). A host receives at most \(H_x+m\) weight under that condition. The cell receives at least \(m\mu_H/3-m\) in total, hence \FitDisplay{
    m\mu_H/3-m\le(m/3+O(1))(H_x+m)+o(m^2)+250000\gamma'm^2.
} Here and below the small error terms in \(m\) are uniform and made small by \(m\ge1/(3\gamma')\). Thus \(H_x\ge\mu_H-1.1m\). The heavy part of \(Q_{xy}\) is at most \(m\) by pair avoidance.

For each small selected site choose uniformly among eligible hosts of its cell, without pair avoidance. At least \(.33m\) choices remain since injection costs at most \(21m/10^6\). After a stop set all later random increments to zero. The sum of conditional expected increments of the small load at \(x\) is at most \((m\mu_L/3+m)/(.33m)\le\mu_L+.25m\), and in a completed process at least \(\mu_L-.01m\). Indeed edge reuse excludes weight at most \(250000\gamma'm^2\) as above, and injectivity excludes at most \(2500\gamma'm\cdot21m\) since every selected site has positive core degree. Subtract these from \(m\mu_L/3-m\) and divide by \(m/3+1\) for the lower bound.

For \(Q_{xy}\) charge the weight at \(x\) when the later of \(x,y\) is chosen within that guest. For \(y\) earlier the sum of conditional means is at most \((2500\gamma'm+1)21m/(.33m)\) by the guest count at \(y\) before a stop. For \(x\) earlier there are at most \(21m/10^6\) later opportunities in its guest to choose \(y\), giving at most \(26m(21m/10^6)/(.33m)\), allowing one overshoot of the stop. The two bounds sum to less than \(.01m\).

Every increment above is at most \(m^{.99}\), with conditional means summing to at most \(25m\). As in §3.2 the exponential chord inequality gives deviations larger than \(.4m\) from the conditional-mean sums with probability at most \(2\exp(-\Omega(m^{.01}))\) per test. With positive probability all \(O(m^2)\) tests pass at once. The upper load bound is then at most \(\mu_H+1.3m+\mu_L+.25m+.4m<25m\), precluding the stop. Since \(20m\le\mu_H+\mu_L\le21m\), the lower load bound and the pair bound in (3) follow as well. Fix such a placement.

\paragraph{6.4. Paying the remaining edges within E}\label{src-local:Variable-linear:paying-the-remaining-edges-within-e}

Orient edges between the three cells of \(Z\) by a directed cycle and within each cell arbitrarily. For each tip \(y\), its incoming tails lie in at most two cells. At each incoming tail \(x\) there is at least \(18m-2m-m=15m\) unused weight in guests not containing \(y\), by (3) and the total earlier expenditures at \(x\). Each guest contributes at most \(15m\) to all these tails. Counting gives Hall's condition, so assign distinct guests to these tails at \(y\) and pay one leaf each. Together with the peel, this covers \(K_E\). If \(m=0\) the selection and \(K_Z\) steps were unnecessary.

\subsubsection{7. Paying S and crossing to R}\label{src-local:Variable-linear:paying-s-and-crossing-to-r}

First handle \(U\) in the near case. Write \(L_u\) for its original bin load and \(k_u\) for the combined number of secondary sites in the pair. The original \(N=2n+1\) bins have mean \(n\) and span at most \(n\), so the \hyperref[src:Capacity-cuts]{indegree-capacity lemma} orients \(K_U\) with indegrees at most \(2n-L_u\). At each \(u\) use its large-piled extra to pay all outgoing edges within \(U\) and all edges to \(S\setminus U\) except those to the \(k_u\) distinct combined secondary hosts. Each exception is a core edge or will be paid at the donor. Since the large pile is at least \(.1n>s\), this uses at most its supply, with distinct heads outside the core. Before these payments the combined primary demand was at most \(L_u-k_u\), so afterward it is at most \FitDisplay{
      L_u-k_u-(s-1-k_u-\deg^-(u))\le |R|.
} This is the place where near-saturated pairs must be treated differently from a single merged guest.

Every still free edge within \(S\) has a donor endpoint, and if both endpoints are donors they belong to distinct ordinary blocks. Assign each such edge to a donor endpoint arbitrarily. In each donor block use a separate perfect matching of its §1 regular reserve for every possible external head in \(S\), spending only the entries with assigned edges to that head. At most \(s\) matchings are required, fewer than \(\lfloor.65t\rfloor\). All earlier tips of these ordinary guests were internal. This completes \(K_S\).

\textbf{Far case.} Form the remaining leaf-demand multigraph of all guests whose cores lie in \(S\), including the ordinary donor guests. Every guest degree is at most \((2-\eta)n\). A peeled host has degree at most \((2-\eta)n\), a host in \(Z\) at most \(25m\), and a donor host at most \FitDisplay{
   (1+\delta)(1+\eta/4)n+(1-\eta/2+\chi)n
        \le(2-.23\eta)n<|R|.
} Thus König's theorem colors it properly with the common palette \(R\).

\textbf{Near case.} First put all remaining primary leaves at each \(u\in U\) on distinct heads in \(R\), possible by the bound above. Form the remaining demand graph of special guests only. Give each edge the list \(R\) minus any primary heads in \(R\) already used by its own guest. Host degrees are at most \(.51n\) at donors, at most \(25m\) on \(Z\), and at a peeled label only that guest has demand. Every guest has original size at most \(n\). First color those guests with outstanding degree at most \(.9n\); their lists have length at least \(|R|-n>.99n\) and this subgraph has maximum degree at most \(.9n\), so Galvin's theorem applies. The remaining guests have used at most \(.1n\) primary heads apiece. Even after excluding previous colors at their host, lists have size at least \(|R|-.1n-.51n>n\), since a peeled label serving such a guest has not yet used any colors. Galvin colors the rest. Finally color all remaining donor ordinary demand by Galvin from the lists \(R\) minus the already used heads at each donor host. These have length at least \(|R|-.51n>(1+\delta)n\), enough by §1. No guest in either case repeats a head and no edge is reused.

All remaining edges between \(R\) and \(S\) are now assigned at \(R\). For each \(R\) block spend one distinct regular-reserve matching per possible head in \(S\), using only the required entries. The unassigned graph now consists exactly of the complete bipartite graphs between distinct \(R\) blocks. Every outstanding leaf belongs to a guest in an \(R\) block.

\subsubsection{8. Exact balancing and completion}\label{src-local:Variable-linear:exact-balancing-and-completion}

We give the block-share argument explicitly since the block proportions are fixed small constants rather than quantities tending to zero. Number the \(\ell=|R|/b\) blocks cyclically. Let \(T_i\) be the outstanding total in block \(i\). Choose integers \(0\le A_i<b\) satisfying \FitDisplay{
           A_i-A_{i-1}\equiv T_i\pmod b
} cyclically; this is possible since \(\sum T_i\) is divisible by \(b\) by the edge count. In the complete bipartite graph between \(i\) and \(i+1\) assign any \(A_i\) edges to \(i\), the rest to \(i+1\). Spend these at their assigned tails by one distinct unused perfect matching for each possible head, at most \(2b\) more matchings per block. The earlier and current targets are disjoint. Since the block lemma, no guest or host in \(R\) has spent more than \(s+2b\) leaves, and the untouched regular reserve still has degree at least \(.64t_i\) for the block's original mean \(t_i\).

Write \(J\) for \(K_\ell\) minus the cycle. The outstanding block totals are now \(bw_i\) with \(w_i\) integral and \(\sum_i w_i=|E(J)|b\). In a block all guest and host degrees, as well as \(w_i\), differ from \(t_i\) by at most \(\delta t_i+s+2b\). Thus \FitDisplay{
 \begin{array}{lll}
 \text{far:}& |w_i-t_i|\le10^{-135}n,&
      \text{span of } w_i\le(1-\eta/2+2\cdot10^{-135})n,\\
 \text{near:}& |w_i-t_i|\le10^{-55}n,&
      \text{span of } w_i\le(\eta+2\cdot10^{-55})n .
 \end{array}
} Here in the far case we used the span of actual bin loads, not independent class extrema.

Choose integer shares \(k_{ij}+k_{ji}=b\) on each edge of \(J\), with row sums \(w_i\). Start on the complete graph with \FitDisplay{
       x_{ij}=b/2+(w_i-w_j)/\ell .
} These complementary real shares have row sums \(w_i+b\) since the mean of \(w_i\) is \((\ell-3)b/2\). The span bounds and \(\ell b=N-s\) give \(x_{ij}/b\in[.24\eta,1-.24\eta]\) far and \([.495,.505]\) near. Drop the two cycle neighbors and round all other pairs to complementary integers with error at most \(1/2\). The required correction at each vertex is at most \(\ell/2+2b\) in absolute value and the corrections sum to zero. Every cut with smaller side \(a\) has at least \(a(\ell/2-2)\) edges, so capacity \(\lceil4+20b/\ell\rceil\) per direction permits an integral flow of these corrections; net out opposite flows. For large \(n\) this capacity divided by \(b\) is at most \(5/b+20/\ell<.01\eta\), because \(\ell\ge1/\beta\). Thus \FitDisplay{
   \text{far: }(\eta/5)b\le k_{ij}\le(1-\eta/5)b,\qquad
   \text{near: }.49b\le k_{ij}\le.51b .
}

Orient each edge of \(J\) independently by a fair coin to specify which side goes first. For each block \(i\) let \(P_i\) be the sum of its shares over outgoing edges, \(D_i=w_i-P_i\). With positive probability all \(|P_i-w_i/2|\le.01 n\), since Hoeffding bounds the failure probability by \FitDisplay{
       2\ell\exp\!\left(-2\cdot10^{-4} n^2/(\ell b^2)\right)<1.
} In fact \(n^2/(\ell b^2)\ge\ell/9\) and \(\ell\ge1/\beta\) is sufficiently large. Fix this orientation. Then \(.22n\le P_i,D_i\le .55t_i\). Set aside \(D_i\) perfect matchings of the untouched reserve as block \(i\)'s second graph. Its first graph consists of all other outstanding demand, of size \(bP_i\) and maximum degree at most \(P_i+10^{-130}n\) far or \(P_i+10^{-50}n\) near.

Equitably edge-color the first graph with its maximum degree many colors. Each matching has at least \((1-\eta/20)b\) edges far or \(.9b\) near by the bounds just given, including rounding for sufficiently large \(n\). Concatenate these matchings and partition the edges into chunks of lengths \(bk_{ij}\) for outgoing neighbors \(j\). Each chunk meets fewer than \(b\) matchings: at most two boundary matchings plus its length divided by the lower bound on matching size, using the strict margin in the share bounds. Hence it has maximum degree at most \(b\). Recolor the chunk properly and equitably with the \(b\) actual hosts of \(j\), using each exactly \(k_{ij}\) times.

Each host of \(j\) now has precisely \(b-k_{ij}=k_{ji}\) free neighbors in the incoming block from \(i\). The union over its incoming blocks is a list of size \(D_j\). Give this list to every edge of the second graph at that host. Galvin colors that graph since its maximum degree is \(D_j\); every color at each host is used. The first and second sets of targets are disjoint for each guest and avoid all previous targets and its core. Properness ensures guest injectivity and edge disjointness throughout, and every host edge has been paid exactly once. Undo mergers and restore isolated guests. \(\square\)

\textbf{Scope.} The proof allows variable sizes and arbitrary mixtures of leaf-pile behavior at the specified small-core threshold. It does not handle unrestricted numbers of internal vertices; no full proof or counterexample to the unrestricted conjecture is inferred.


\subsection{Two finite capacity-cut lemmas}\label{src:Capacity-cuts}
Both lemmas allow integer multiplicities. An integral bipartite flow exists with the stated capacities whenever every cut has capacity at least the required flow. This follows by augmenting along residual paths in integer increments until no such path exists; the reachable set then gives a cut equal to the current flow.

\subsubsection{A regular reserve from balanced expansion}\label{src-local:Capacity-cuts:a-regular-reserve-from-balanced-expansion}

Let \(G\) be a bipartite multigraph with \(m\ge2\) vertices in each class, all degrees in \([(1-\delta)t,(1+\delta)t]\) for \(t>0\). Suppose that for any \(j\le\lfloor m/2\rfloor\) and any sets \(X,Y\) in the left and right classes with \(|X|=|Y|=j\), \FitDisplay{
                       e_G(X,\bar Y)\ge \alpha t j .
} A subgraph, for example a designated sample, may supply this inequality. Fix \(0<d<1\), and suppose some \(z>0\) satisfies \FitDisplay{
                (1-d)z\ge4\delta,\qquad
                dz\le 2\alpha/3-2\delta .
} Then \(G\) has a spanning \(k\)-regular subgraph for every integer \(0\le k\le dt\).

\textbf{Proof.} With capacity \(k\) at each vertex and individual edge capacities on cross-edges, the required cut inequality is \(e_G(X,\bar Y)\ge k(x-y)\), where \(x=|X|>y=|Y|\). Put \(h=\min(x,m-y,m/2)\). Subtracting degree sums on \(X,Y\), or on \(\bar Y,\bar X\), gives \FitDisplay{
 e_G(X,\bar Y)\ge (x-y)t-\delta t\min(x+y,2m-x-y)
                  \ge (x-y)t-4\delta th .
} This suffices when \(x-y\ge zh\). Otherwise:

\begin{itemize}
\tightlist
\item
  If \(x\le m/2\), enlarge \(Y\) to size \(x\) and apply expansion.
\item
  If \(y\ge m/2\), enlarge \(\bar X\) to a left set \(A\) of size \(|\bar Y|\). Expansion gives \(e_G(A,Y)\ge\alpha th\). Subtract the degree sums on \(A,\bar Y\) in the \textbf{full} graph, obtaining \(e_G(\bar A,\bar Y)\ge(\alpha-2\delta)th\).
\item
  If \(x>m/2>y\), shrink \(X\) and enlarge \(Y\) to size \(\lfloor m/2\rfloor\ge 2h/3\), then apply expansion.
\end{itemize}

Every case gives at least \((2\alpha/3-2\delta)th\ge k(x-y)\). Integral flow proves the claim. By König's theorem, the reserve separates into \(k\) perfect matchings. \(\square\)

\subsubsection{Indegree capacities at original bin labels}\label{src-local:Capacity-cuts:indegree-capacities-at-original-bin-labels}

Let \(M\) bins have integer loads \(0\le L_u\le 2n\), load span at most \(n\), and mean \(\bar L\), with \(n\ge1\). Assume either \(M=2n+1\) and \(\bar L=n\), or \(1\le M\le2n\) and \(\bar L\le n+n/M\). For every subset \(U\) of these bins, orient \(K_U\) with indegree at most \(2n-L_u\) at each \(u\in U\).

\textbf{Proof.} For a set \(X\) of \(j\) labels, average the load span inequality between \(X\) and its complement: \(\sum_{u\in X}L_u\le j\bar L+j(M-j)n/M\). Thus \FitDisplay{
 \sum_{u\in X}(2n-L_u)\ge j^2n/M-j(\bar L-n)\ge\binom j2 .
} When \(M=2n+1,\bar L=n\), the difference from \(\binom j2\) is \(j(M-j)/(2M)\). In the other case use \(j(j-1)n/M\). For the orientation, match each edge of \(K_U\) to a head slot at one of its endpoints, with \(2n-L_u\) slots at \(u\). Every set of edges has at most \(\binom j2\) edges on its \(j\) incident labels; the displayed bound verifies Hall. \(\square\)


\subsection{C: linear matching stock by deferring leaves at passive labels}\label{src:Deferred-C}
For \(n\ge10^{1800}\), \(N=2n+1\), the packing criterion of \emph{C: Rescaling the Aggregate Stock Without Changing the Packing Criterion} (R) holds with \FitDisplay{
 \gamma=10^{-255},\qquad c=\gamma/4,\qquad \epsilon=10^{-24}\gamma,
 \qquad \Gamma_C=c\epsilon=10^{-534}/4.
} In particular the sufficient aggregate condition is \(\sum_F(s(F)-1)^+\le\Gamma_C n^2\), where \(s(F)\) counts nonleaves. The complementary stock parameter is \(10^{-534}/648\). This note changes the regular-block scales and replaces \textbf{only} the ordinary matching selection and its incidence ledger. Use R and its pinned sources with the replacements below; in particular C, M, VL, E and T denote \hyperref[src:Aggregate-core]{Aggregate-Core Packing}, \hyperref[src:Mixed]{Mixed Active and Exceptional Guests}, \hyperref[src:Variable-linear]{Linear Leaf Allocation}, \emph{C with Explicit Constants: Polynomial-size Heavy-role Scheduling} and \emph{C: Larger Aggregate Window by a Strong Forest Coloring and Explicit Rescaling}. The symbol \(\epsilon\) for unrestricted mass is distinct from the good-load tolerance \(\varepsilon\).

\subsubsection{1. A linear slot supply with bounded forest contacts}\label{src-local:Deferred-C:a-linear-slot-supply-with-bounded-forest-contacts}

Consider an ordinary guest of C §1 after normalization. It has at most \(n\) edges and \(s>\gamma n/4\) nonleaves. Set \(D_0=64\) and \(D_1=64/\gamma\). Delete the nonleaves of \textbf{core} degree greater than \(D_0\), or original degree greater than \(D_1\), temporarily. The number \(h\) deleted is at most \(2s/D_0+2n/D_1\le5s/32\). Take any maximal matching of size \(k\) in the remaining induced forest. Of the original nonleaves, at most \(2k+h\) are deleted or matched. Every other nonleaf has at least two neighbors in this set of at most \(2k+h\) vertices: it was a nonleaf, and unmatched survivors are independent. Acyclicity of the incidence graph bounds their number by \(2k+h\). Consequently \(4k\ge s-2h\). Contracting the matched edges gives a forest, and the larger bipartition class of the contracted matching vertices supplies an induced matching of at least \FitDisplay{
             k/2\ge (s-2h)/8\ge 11s/128>\gamma n/100.
} The matching is induced in the original guest too. Set \(\zeta=\gamma/100\) for this supply. Its endpoints have original degree at most \(D_1\) and at most \(D_0\) neighbors which are nonleaves (also true for a leaf). No endpoint is high since \(D_1<an\).

Use C §§2--4 unchanged, with \(D_0\) now bounding \textbf{forest contacts}, not the degree threshold for high vertices. At C §5 select \(r\le p\) slots from the preceding matching. In addition to removing both endpoints of each slot and the high vertices from the low forest, remove and \textbf{defer} every leaf adjacent to a slot endpoint unless it is itself the other endpoint of that slot. Such leaves have no further neighbors. Thus the total number of contacts with the remaining low forest is at most \(2D_0r\). Use the protected anchor, embedding, and compatibility matching exactly as in C §§5--5.2, for every ordinary guest, without placing any of these deferred leaves yet. There is no loss of a contact between two different slots by inducedness. At a label \(y\in Q\cup C\) the earlier used edges to \(R\) from these rows number at most \(D_0p\): each row uses \(y\) at most once, and there are only \(p\) designated rows. Edges to high labels in \(Y\) are separate, as in C. The prescribed matching edge lies within \(Q\cup C\), not in the list of contacts to \(R\). The total forbidden-incidence charge is at most \(2D_0p^2\). The forest injection, anchor protection and acyclicity arguments do not use an original degree bound at the slot itself beyond non-high status. All low-forest placements in \(R\) still charge the original degrees.

After \textbf{all} ordinary rows are realized, pay each deferred leaf from its now assigned slot endpoint to a fresh label of \(R\), greedily. At its tail \(y\) at most \(D_1p\) edges to \(R\) can be spent, including the low-forest edges and all deferred leaves, since this counts full degrees over all rows at \(y\). No guest other than the ordinary rows has yet used edges from \(Q\cup C\) to \(R\): the special and donor payments to \(R\) come later and giant contacts through \(S\) use only \(Y,D\). Within its own tree at most \(n\) images are already assigned before a leaf insertion, so \(|R|-n-D_1p>0\) suffices. This operation uses no edge between two \(R\) labels and contributes nothing to the interblock damage cap \textbf{even at the new leaf label}. In C §7 only the lists at \(Q\cup C\) must use the larger \(D_1p\) rather than \(D_0p\) as loss; §3 below checks this separately. In the crossing payments from \(R\), the rule of one perfect matching per possible external head still pays any subset of the unoccupied edges without repetitions.

\subsubsection{2. Regular blocks}\label{src-local:Deferred-C:regular-blocks}

Use R §1's table except for the preceding changes and the following: \FitDisplay{
 \rho=10^{-42},\quad \theta_h=10^{-43},\quad
 \beta=10^{-115},\quad C_g=10^{37},\quad K=10^{44},\quad
 \lambda=10^{-46},\quad f_{\max}=10^{-45}n .
} Thus \(\eta=10^{-16},\delta=10^{-22},\varepsilon=10^{-31}\), \(z_m=\rho^8,\ b=2\lfloor\beta n/2\rfloor,\ T=\lceil4\gamma n\rceil,\) \(\gamma'=T/n,\ B_*=10^{-30}\beta n,\ a=10^{-33}\beta\). Keep \(\alpha_{\rm C}=1/(1000D_0)\). Use intervals of width \(10^{-25}n\) for the \textbf{tree size} class only. E §2's concentrated total-heavy interval width remains \(\rho n/10\), necessary for the diagonal regularization, and the rank-weight bucket width remains \(\theta_h^2 n\). The larger size interval still gives size at most \(1.01t\), cost at most \(2\cdot10^{-25}t\) in the guest degree test, and width less than \((\eta/8)n\) in the donor test. The pool totals use mean size \(t\) exactly, not the variation about it.

There are at most \(10^{69}\) classes: at most \(2\cdot10^{25}+1\) size intervals and \(2\cdot10^{43}+2\) heavy intervals including diffuse. For \(r=2/\theta_h,\ L=100r^3=8\cdot10^{131}\) the rank-weight bucket count per class is at most \(r(1+2/\theta_h^2)<10^{130}\). Rare-bucket pruning costs less than \(10^{449}\) guests (\(10^{69+130}\cdot100L/\beta\)), and short last blocks at most \(10^{69}b\le10^{-46}n\) more. Thus \(f<f_{\max}\). At most \(6\cdot10^{130}/\beta\) grouping tests of failure \(e^{-2L}\) suffice. E §2 applies, since \(2\theta_h+b/n<.9\rho\).

We have \(b\ge n^{.9},\ T/b\le10^{-139},\) \(12000C_g+2\cdot10^7+2r+20<K\). The two VL §2.1 fractions \FitDisplay{
 22(T/b)(1+K+14000+(2001+r)K),\qquad
 22(T/b)(2K+2+32000K+K^2)
} are both below \(10^{-49}<\lambda\), and \(11KT<10^{-10}b\). The diffuse mean bound keeps \(10^6\rho\): the bad loss \(4/C_g\) is \(4\cdot10^5\rho\), preplaced owner loss at most \(4000\rho\), and the rounding, core and pool-balancing costs together below \(10^4\rho\). The sample arguments in R §2 apply directly. Its mask estimates hold with \(z_m^2 b\ge10^{-672}n^{.9}\); the intersection bound uses the same \(\varepsilon\) and the same lower bound on \(b\). For the random and deterministic good rules we have \FitDisplay{
 \frac{2z_m}{\sigma_m\rho}<\varepsilon,\quad
 \lambda<\min(\sigma_m\rho/2,\sigma_m\varepsilon/6),\quad
 \sigma_m\varepsilon/12000>\rho,\quad
 2\rho<10^{-10}\varepsilon,\quad 10^5\lambda<\varepsilon .
} The final error, even allowing the new size width on top of the host terms, is less than \(\delta/10\): \FitDisplay{
 2\cdot10^5\varepsilon+2\cdot10^7/C_g+10^6\rho+100\rho
                  +2\cdot10^{-25}<\delta/10.
} Thus VL §§1--4 with E §2 and T §3 give the same regular reserve.

\subsubsection{3. Remaining numerical checks}\label{src-local:Deferred-C:remaining-numerical-checks}

Use R §§3--5 with the following explicit replacements. The \(p\) passive labels and giant bins satisfy \(p,|D|\le2\epsilon n=2\cdot10^{-279}n\). Now \(a=10^{-148}, B_*=10^{-145}n\), so \(D_1<an,\) \(2\epsilon n/a<h/20\) for the donor count \(h\) of R, and \(10^6D_0\epsilon<10^{-29}\beta,\ 10^6J\epsilon<\rho^3\). Donor size intervals and whole-block rounding are unchanged. In R §3's far case \(F,m\le10^{-45}n\) imply \FitDisplay{
 F/5+2F/\chi+.042m+.42m<2.01\cdot10^{-27}n<h/100.
} In the near case \(F\le45\eta n\) gives the previous \(9.1\cdot10^{-13}n\) bound. The other two donor costs \(15T+b+J10^{-100}f+2500\gamma'f\) and \(401|D|+15T+b\) are both less than \(10^{-110}n\). The cost \(.2m+.001q<h/100\) holds with \(q\le9p/8\). These inequalities apply also to pure VL, with the inapplicable charges set to zero. The original stock and weight losses in R §3 still hold, with \((H+18)m+(J+102)p+3\cdot10^6q<10^{-39}n\). The core-incidence bounds \(100\gamma'(10209+(J+200)8)<10^{-100}\) and \(200\gamma'(10^{10}+1)<.001\) hold, and \(\gamma'<10^{-200}\).

Whenever the three-cell step is used, \(m\ge1/(150\gamma)>10^{252}\), using the same leaf-stock argument as in R, not merely \(n\) large. Keep the separation at \(m^{.95}\). Then \FitDisplay{
 20018\cdot10^{96}m^{-.85}<10^{-100},\qquad
 4m^2\exp(-10^{-6}m^{.05})<.01
} already at \(10^{252}\) and increasingly thereafter. Thus both losses, the stopped light tests, and all smaller rounding terms in R §3 fit. The assisted small remainder may still use the separate \(q>K_0\) argument, with the unchanged guard and spread tests.

For C §§4--5 with the new §1 above, we have \(p<\zeta n,\ D_0p<B_*\), \(an<B_*/2\), and \FitDisplay{
 \begin{aligned}
 4\epsilon n/B_*+2D_0p/(\alpha_{\rm C}n)+(2p+1)/n&<10^{-11},\\
 2D_0^2p/(.03n)&<6\cdot10^{-15},\qquad
                 2D_0 n^{-1/3}<130\gamma.
 \end{aligned}
} The original two union bounds and anchor construction therefore apply. After deferred leaves, \(D_1p\le128\cdot10^{-24}n\). In the far case \(s+D_1p<.01\eta n\) and \(10209m+(J+200)p+(10^{10}+1)q<10^{-39}n\). This keeps the lower list size strictly above \((2-.23\eta)n\). In the near case \(s+D_1p<4\cdot10^{-9}n\), so even the lists after deleting \(n\) primary colors retain \(>.99n\), and after deleting \(.1n+.51n\) colors retain \(>n\); the high-label and paired-donor lists are unchanged. The threshold \(s\) here denotes the number of labels outside \(R\) in C. All other placements and C §6 use the same sets, pivot rules, and budgets. The extra loss \(D_1p\) is not charged a second time to the interblock pairs.

Finally \(\ell\ge10^{115}\) gives \(6\ell\exp(-10^{-11}\eta^2\ell)<.01\) since the exponent exceeds \(10^{71}\) and dominates the logarithm increasingly. We still have \(1/b,\ell/(2n)<10^{-100},\ B_*/b\le2\cdot10^{-30}\). R §5's row, adjustment and chunk estimates use only these bounds, \(2b<10^{-110}n\) in place of \(10^{-140}n\), the same \(\delta,\eta\) and the same upper bounds \(s<3\cdot10^{-23}n\) far, \(s<3\cdot10^{-9}n\) near. In particular the two upper bounds on \(\max_i(\delta t_i+s+2b)\) are unchanged. All safe-pair damage is still bounded by \(B_*\), since every newly deferred edge is in \(Q\cup C\) to \(R\). Thus the identical integral finish applies. The aggregate corollary follows from C's original splitting argument with \(c\epsilon=10^{-534}/4\). \(\square\)


\subsection{Moderately sized C donor pools and wider aggregate stock}\label{src:Donor-C}
This is an alternative numerical and local-lemma supplement to \hyperref[src:Deferred-C]{Deferred Leaves in the Core Construction} (DC), not a change to its earlier benchmark, to the frozen C/S/P manuscript, or to the ordinary matching, S-terminal or P-terminal thresholds. Write \(N=2n+1\). For every integer \(n\ge10^{1800}\), the conclusions of DC hold with \FitDisplay{
  \gamma=10^{-180},\qquad c=\gamma/4,\qquad
  \epsilon=10^{-198},\qquad
  \Gamma_{\rm C}=\gamma\epsilon/4=10^{-378}/4 .
} In particular \(\sum_F(s(F)-1)^+\le\Gamma_{\rm C}n^2\) suffices for the same aggregate small-core packing criterion. The stock threshold passed to the other branches is \(\Gamma_{\rm C}/162=10^{-378}/648\), so \(\theta=10^{-381}\) is available. No global cutoff is inferred here.

Use both sections below instead of DC §§2--3. Keep DC §1's induced slots, deferred leaves, and both crossing palettes exactly: \(D_0=64\) is the number of forest contacts, \(D_1=64/\gamma\) bounds original endpoint degree, and slot supply \(\zeta=\gamma/100\). Below \(C_g\) is a regular-block parameter, not the case-C file.

\subsubsection{1. Geometry of the regular blocks}\label{src-local:Donor-C:geometry-of-the-regular-blocks}

Let \FitDisplay{
\begin{gathered}
 \eta=10^{-11},\quad\delta=10^{-15},\quad \rho=10^{-29},\quad
 \theta_h=10^{-30},\quad \beta=10^{-82},\\
 C_g=10^{24},\quad K=10^{31},\quad \lambda=10^{-33},\quad
 \varepsilon=3\cdot10^{-22},\quad z_m=\rho^8,\quad f_{\max}=10^{-33}n.
\end{gathered}
} The sample/diffuse-mask parameters remain \(\alpha_{\rm sample}=10^{-10}\), \(\sigma_m=.001\). Take \(b=2\lfloor\beta n/2\rfloor\), \(T=\lceil4\gamma n\rceil\), \(\gamma'=T/n\), \(B_*=10^{-21}\beta n\), \(a=10^{-24}\beta\) and \(\alpha_{\rm C}=(1000D_0)^{-1}\). Use a width \(10^{-18}n\) for the size classes; keep the total-heavy width \(\rho n/10\) and rank-weight bucket width \(\theta_h^2n\). Here \(\theta_h\) is \textbf{not} the shared stock threshold.

\textbf{Classes, pruning and mean calibration.} There are fewer than \(10^{49}\) classes, using \((2\cdot10^{18}+1)(2\cdot10^{30}+2)\). With \(r=2/\theta_h\), \(L=100r^3=8\cdot10^{92}\), there are fewer than \(10^{91}\) rank-weight buckets in each class. The rare-bucket pruning of \emph{C with Explicit Constants: Polynomial-size Heavy-role Scheduling} §2 (E) removes fewer than \(10^{49+91}\cdot100L/\beta<10^{318}\) guests, and short last blocks cost less than \(5\cdot10^{48}b\le5\cdot10^{-34}n\). Consequently \(f<f_{\max}\). The grouping probability union is at most \(6\cdot10^{91}e^{-2L}/\beta<.01\). The swap proof and all occupancy bounds are unchanged. The diagonal regularization applies since \(2\theta_h+b/n<.9\rho\). All members of the block of a donor candidate are eligible: the size width is less than \(\eta n/8\). With \(t\ge n/2\), size variation costs at most \(2\cdot10^{-18}t\), and the upper individual-size estimate remains \(1.01t\).

\textbf{Eligibility and mask tests.} We have \(b\ge n^{.9}\), \(T/b\le10^{-97}\), \(T\le5\gamma n\), and \(12000C_g+2\cdot10^7+2r+20<K\). For \(b/22\le q\le b\), the two fractions in DC §2, with multipliers \(22T/b\), are less than \(5\cdot10^{-35}\) and \(2.21\cdot10^{-34}\), respectively. Both are below \(\lambda\); \(11KT<10^{-10}b\). The diffuse total mean \(a_{\rm pool}+\sum\mu\) (with the sample's mean included) has error below \(10^6\rho t\): \(4/C_g=4\cdot10^5\rho\), preassigned roles lose at most \(4000\rho\), and other rounding and core losses are below \(10^4\rho\). To lower bound the \emph{ordinary subsequent} mean separately, the previous sample, owner and ordinary-weight losses still apply.

The mask discrepancy exponents of E §3 use \(z_m^2b\ge10^{-464}n^{.9}\), exceeding the same three union costs at \(10^{1800}\) and monotonically thereafter. Use the tiny-weight threshold of \emph{C: Larger Aggregate Window by a Strong Forest Coloring and Explicit Rescaling} §3. The tested intersection mean is at least \(.001b(\varepsilon^2/(1000\log n))^7\ge n^{.68}\), since \(\varepsilon^2\ge n^{-44/1800}\), \(1000\log n\le n^{.005}\), and \(b\ge n^{.9}\). This beats the old \(\exp(2(\log n)^2)\) union count. The expansion probability estimates and owner charges of E §3 still hold, since \(.08\alpha_{\rm sample}/(2\rho)>10\) and the large-cut coefficient exceeds 100. The floor \(b/22\) used for all masks is unchanged.

\textbf{Deterministic reach and load.} We have \FitDisplay{
 \frac{2z_m}{\sigma_m\rho}<\varepsilon,\qquad
 \lambda<\min(\sigma_m\rho/2,\sigma_m\varepsilon/6),\qquad
 \sigma_m\varepsilon/12000>\rho,\qquad
 2\rho<.01\varepsilon,\quad 10^5\lambda<\varepsilon .
} The less stringent \(2\rho<.01\varepsilon\) replaces the sufficient \(2\rho<10^{-10}\varepsilon\) in DC §2. To check its only changed use, in \hyperref[src:Variable-linear]{Linear Leaf Allocation} §3.1 (VL), the summed terminal inequality gives the lower bound \(L_x\ge\mu-[2.01\varepsilon+2\rho+2\rho/q]t\ge\mu-5\varepsilon t\). The argument that the maximum is \(L_x\) in the nonzero-adjustment case still follows from \(\mu>.27t\), and in the zero-adjustment case from \(L_x\ge0\). At least \(\sigma_m q/2\) other choices at the last insertion have load at least \(L_x-2\rho t\); the mean and the just-proved lower bound give \(L_x\le\mu+(10^4\varepsilon+
2\rho)t\le\mu+10^5\varepsilon t\). The weighted random denominator correction still has loss at most \(10^5\lambda t\) and deviation \(\varepsilon t\). The stock checks \(k\tau<.05\), \(\sigma_m\varepsilon/2>z_m\), \(1000/b\ll\rho\) are unchanged. In particular no mask occupancy is changed (only its allowable error).

Combining the load errors, including the new size width, gives \FitDisplay{
 2\cdot10^5\varepsilon+2\cdot10^7/C_g+10^6\rho+100\rho
      +2\cdot10^{-18}<.1\delta .
} Thus VL §§1--4 with E §2 yield the same regular reserve \(\lfloor.65t\rfloor\) and remaining degree bounds. The exact internal-edge ownership has not been changed.

\subsubsection{2. Special cuts, ordinary forest and giant vertices}\label{src-local:Donor-C:special-cuts-ordinary-forest-and-giant-vertices}

Use \emph{C: Rescaling the Aggregate Stock Without Changing the Packing Criterion} (R) §§3--5 and DC §1, except for the explicit substitutions below. The initial C and M rules are used at their actual resource inequalities below, not the original auxiliary \(\gamma'<10^{-200}\) cutoff (here \(\gamma'\le5\cdot10^{-180}\)). No primitive dependence on that \(10^{-200}\) bound remains: the degree charges in VL §6, \hyperref[src:Mixed]{Mixed Active and Exceptional Guests} (M) §§2--4 and \hyperref[src:Aggregate-core]{Aggregate-Core Packing} (C) §§2--3 use \(T=\gamma'n\) and the listed comparisons.

\textbf{Donor availability and charges.} Far choose the least number of whole donor blocks with total \(h\ge10^{-17}n\); near choose similarly with total \(h\ge10^{-5}n\). In either case the overshoot is less than \(b\). The far supply \(\eta n/10-f-|D|\) before the size-width comparison exceeds \(h+b\); near the supply after omitting \(U_0\), \(D\), \(P\), and \(E\) is greater than \(n\). Here \(p,|D|\le2\epsilon n\), \(|U_0|<21\eta n\), and \FitDisplay{
   s=|V(K_N)\setminus R|<
   \begin{cases}
     1.001\cdot10^{-17}n&\text{far},\\
     1.001\cdot10^{-5}n&\text{near}.
   \end{cases}
} Keep the three separate whole-block donor sets \(Y_1,Y_2,W_D\) and the remaining \(W_0\). Their rounding costs \(b\ll h\). As in R, \(F\le f\) far and \(F\le45\eta n\) near. Then \(F/5+2F/\chi+.042m+.42m<2.01\cdot10^{-20}n\) far, and \(<9.02\cdot10^{-8}n\) near, both below \(h/100\). The combined costs \FitDisplay{
 15T+b+J10^{-100}f+2500\gamma'f,\qquad 401|D|+15T+b
} are each below \(10^{-80}n\). The other test \(.2m+.001q<h/100\) uses \(m\le f,\ q\le9p/8\). In particular all these comparisons also hold for VL's pure-active case with its unused charges omitted. No set counted on these budgets overlaps the other two C-specific donor sets.

\textbf{Fixed-size exceptional cells.} Keep \(J=10^{30},K_0=10^{50},H=10^4\). The following actual degree and stock estimates are stronger than needed: \FitDisplay{
\begin{gathered}
 K_0T<10^{-128}n,\quad
 100\gamma'(10209+8(J+200))<10^{-145},\\
 200\gamma'(10^{10}+1)<10^{-166},\quad
 (H+18)m+(J+102)p+3\cdot10^6q<2\cdot10^{-29}n .
\end{gathered}
} Thus the degree counts of VL §6, all selected/auxiliary/core contacts of M §§2--4 (including the \(10^{-100}m\) charge), all spread tests and the guard tests of C §§2--3 hold. For example the selected and auxiliary neighbor budget per row before placing any donor is at most \(100\gamma'[(H+18)m+(J+102)p]\) with \(p\le8m\) in the large remainder, and the assisted \(Q\)-neighbor total is \(100\gamma'\cdot3\cdot10^6qd\) as in C §3.1. The preexisting separate small-remainder, spread and guard lower bounds \(q>K_0\), \(d_{\rm spread}\ge K_0/20\), and \(q/L\ge1000\) are unchanged. These checks do not require a large lower bound on \(m\) in the small remainder.

Whenever the exceptional three-cell construction is used, \(m\ge1/(150\gamma)>10^{177}\) by the leaf-stock argument of R §3. Use light threshold \(m^{.94}\) (not \(m^{.95}\)), and the corresponding heavy multiplicity \(L_m=10^{32}m^{.06}\). This holds both for the number of heavy guests at a label and for sites of one heavy guest by the same caps, including auxiliaries; the heavy/light split applies to all selected/auxiliary sites of that guest. Then \FitDisplay{
 20018\cdot10^{96}m^{-.82}<10^{-44},\qquad
 4m^2 e^{-10^{-6}m^{.06}}<.01
 \quad (m\ge10^{177}).
} These give the \(2L_m^3\) forbidden-count and \(20018 L_m^3m\) lost-weight estimates of E §4 with a \(10^{-44}\) coefficient for these two terms, rather than \(10^{-100}\). Only these terms in the heavy eligible-cell and lower-load calculations are enlarged: \(.333m\) in M still fits \(m/3-1-.0001m-10^{-44}m\); the M lower load loses at most \(3.01\cdot10^{-44}m<.001m\) from this term (and VL has the weaker .33m input and larger slack). For example in M the lower-load calculation has overshoot \(9m\) with allowed total \(10m\), so there is no demand for a \(10^{-100}\) coefficient here. The stopped light tests use \(u=m^{.94}\) and the unchanged chord inequality; no later selection or compatibility test depends on the value .95. The coefficients \(10^{-100}\) used for \textbf{incident core-degree} and donor child-edge losses are not relaxed by this change.

\textbf{Ordinary forest and rejoin.} The stated choices give \(D_1<an<B_*/2,\ p<\gamma n/100,\ D_0p<B_*\), \(2\epsilon n/a<h/20\), and \FitDisplay{
 \begin{aligned}
 4\epsilon n/B_*+2D_0p/(\alpha_{\rm C}n)+(2p+1)/n&<10^{-11},\\
 2D_0^2p/(.03n)&<6\cdot10^{-15},\qquad
 2D_0 n^{-1/3}<130\gamma .
 \end{aligned}
} Hence DC §1 and R §4's forest and protected-slot argument is unchanged. After paying deferred leaves, \(D_1p\le1.28\cdot10^{-16}n\); only \(Q\cup C\) crossing lists lose these extra incidences. Far \(s+D_1p<.01\eta n\) and \(10209m+(J+200)p+(10^{10}+1)q<2\cdot10^{-29}n\). Near \(s+D_1p<1.002\cdot10^{-5}n\), and \(s<\sigma n/2\) with \(\sigma=10^{-4}\) as in C. Thus the \(Y\) head list exceeds \((1+\sigma/2)n\); the ordinary far palette still beats \((2-.23\eta)n\); near palettes retain \(>.99n\) after deleting \(n\) primary colors, and \(>n\) after deleting \(.1n+.51n\) colors. The low-forest incidence cap on \(R\) is \(B_*\), not \(D_1p\): deferred leaf edges touch \(Q\cup C\), so cannot damage interblock pairs inside \(R\). High and giant sites, orientations at primary bins (including \(p=0\)), and donor shares outside \(R\) are as in DC.

\subsubsection{3. Exact damaged-pair completion at the new near pool size}\label{src-local:Donor-C:exact-damaged-pair-completion-at-the-new-near-pool-size}

Keep M §§5.2, 6--7 and VL §8 with the precise ledger here. The random directions are unchanged, with \(\ell\ge1/\beta\) and \(6\ell e^{-10^{-11}\eta^2\ell}<.01\). The safe degrees exceed \(.53\ell b>1.05n\). Neither the near nor far initial \(x\)-share intervals change: \FitDisplay{
 [.24\eta,1-.24\eta]b\quad\hbox{far},\qquad
 [.495,.505]b\quad\hbox{near},
} by the same bin span, and \(s/n\le1.001\cdot10^{-17}\) far. In fact in the near case \(x_{ij}/b\) differs from \(1/2\) by less than \(10^{-11}\). Use \(B_*/b\le2\cdot10^{-21}\), \(1/b,\ell/(2n)<10^{-100}\).

Let \(u=\max_i(\delta t_i+s+2b)\); this is below \(2.011\cdot10^{-15}n\) far and \(1.002\cdot10^{-5}n\) near. The row difference on \(G\) before direction perturbation is \(\big|\sum_{j:ij\in G}x_{ij}-t_i\big|
 \le|(\ell-1)b/2-\bar t|+2b\). It is \(<1.6\cdot10^{-17}n\) far using \(|\bar t-n|\le1+2ns/|R|\), and \(<5.01\cdot10^{-6}n\) near using \((1-\eta)n\le\bar t\le n\). Adding \(u\), the random row-change bound \(10^{-4}\eta n\), rounding, and \(B_*\), gives \FitDisplay{
 |(T'_i-C_i)/b|<.001\eta n\quad\hbox{far},\qquad
 |(T'_i-C_i)/b|<1.51\cdot10^{-5}n\quad\hbox{near}.
} Keep the far flow capacity \(\lfloor.005\eta b\rfloor\); in the near case use \(\lfloor2\cdot10^{-5}b\rfloor\) per direction per pair. The smaller-side cut has at least \(j(\ell/2-2)\) edges, and these capacities give per unit smaller-side size more than \(.004\eta n\) or \(1.99\cdot10^{-5}n\), respectively. The final first share on any safe pair is below \(.48b+\max(.005\eta,2\cdot10^{-5})b+1<.49b\); all shares stay in M's stated far and near intervals. Rounding and the total capacity used at a block alter its second share sum by at most \(\ell/2+2n\max(.005\eta,2\cdot10^{-5})+2\) (with the corresponding branch value). Using the row difference above preserves \(D_i\le.56t_i+.011n\le.59t_i\) and the untouched reserve degree at least \(.64t_i\). Thus \(P_i\ge.19n\) far. Near use the \textbf{actual} \(t_i\ge(1-\eta)n\) and the stronger \(D_i<.56t_i+.01005n\), giving \(P_i>.42n\). Here \(T'_i/b\ge t_i-u\) in both cases.

The first graph's maximum degree is at most \(P_i+2u\), since before splitting off the regular second part both its mean and its tail and guest degrees are within \(u\) of \(t_i\). Thus equitable matchings, including one edge of rounding per matching, have size at least \((1-d_f)b\) or \((1-d_n)b\), with \(d_f=3\cdot10^{-14}\) and \(d_n=4.9\cdot10^{-5}\), respectively. Indeed \(2u/.19n<2.12\cdot10^{-14}\) far and \(2u/.42n<4.78\cdot10^{-5}\) near. For actual first share \(k\), M's bounds \((\eta/6)b\le k\le(1-\eta/5)b\) far and \(.43b\le k\le.56b\) near follow as before including the \(B_*\) charge. The number of concatenated colors a chunk meets is at most \(2+k/(1-d_{f,n})\), which is below \(b\) and at most \((1+5\cdot10^{-5})k\): use \(d_f<\eta/50\), the upper share margins, and \(b^{-1}<10^{-100}\). This certifies both the ordinary proper coloring of undamaged chunks and the degree condition for damaged ones with the following substitution.

Use \(\chi_0=5\cdot10^{-5}\) instead of \(10^{-6}\) in the prescribed-size list-coloring lemma of M §6. Nothing in its proof has to change: Galvin's first list inequality holds since \((1+2\chi_0)k<b\); the .019 lower bound holds because \(.49(2+3\chi_0)(1+\chi_0)<.981\); and the final contradiction holds because \(250\chi_0=.0125<.019\). The loss at each tail or head and the target count changes remain bounded by \(B_*\le\chi_0 k\). All subsequent head counts and palette sizes are exact, not approximately balanced.

For VL §8 used without a damaged pair, \(|w_i-t_i|\le u\), the span change \(2u\) retains the displayed first-share ranges, and \(5/b+20/\ell<.01\eta\). The same random directions give \(P_i,D_i\ge.22n\), the untouched reserve covers the second graph, and the first equitably colored matchings have size at least \((1-\eta/20)b\) far or \(.9b\) near by \(2u/P_i\) and the rounding allowance. The same chunk count is \(<b\); no prescribed-size damaged-pair condition is needed there.

All inequalities used here are numerical or monotone beyond \(n=10^{1800}\) (or the stated independent lower bound on \(m\)), so the same construction packs exactly the same families at the larger aggregate stock. \(\square\)


\subsection{Regular blocks with bounded branching and separate incidence charges}\label{src:Dyadic-C}
This replaces the \textbf{regular-block} part of the aggregate small-core proof. It gives the block and classification conclusions of \hyperref[src:Variable-linear]{Linear Leaf Allocation} (VL) §§1--5 with the following parameters, leaving the choice of donors and all subsequent exceptional and damaged-block payments to their own checks. We use the permutation and mask proofs of \emph{C with Explicit Constants: Polynomial-size Heavy-role Scheduling} (E) §§2--3 and the corrected random denominator calculation of \emph{C: Larger Aggregate Window by a Strong Forest Coloring and Explicit Rescaling} (T) §3.

For \(n\ge10^{1800}\), let \FitDisplay{
\begin{gathered}
 \eta=10^{-11},\quad\delta=10^{-15},\quad
 \rho=10^{-29},\quad\theta_h=10^{-30},\quad
 \beta=10^{-55},\quad \gamma=10^{-120},\\
 b=2\lfloor\beta n/2\rfloor,\quad T=\lceil4\gamma n\rceil,\quad
 C_g=10^{24},\quad K=10^{10},\quad
 \lambda=10^{-35},\quad e=10^{-23},\quad z_m=\rho^8.
\end{gathered}
} Here \(e\) is a load tolerance, not the aggregate exceptional mass. Use VL's \(\alpha=10^{-10}\) sample fraction and mask probability \(\sigma=.001\) in diffuse blocks, \(1\) in concentrated blocks.

Given at most \(3n\) candidate trees of sizes \(s_i\in[n/2,2n]\) in edges and at most \(T\) nonleaves each, classify into full blocks of \(b\) guests on their own labels with fewer than \(10^{-33}n\) exceptional guests. Each block has size range at most \(10^{-18}n\); let \(t\) denote its actual mean. Place the cores and pay all internal edges for leaves without collisions. The remaining bipartite graph of guest-to-host leaf demand has all degrees in \(t\pm\delta t\) and contains a regular subgraph of degree \(\lfloor .65t\rfloor\). In particular the size width is less than \(\eta n/8\), as needed when choosing far donor blocks. This lemma also works at \(\gamma=10^{-140}\) and \(10^{-180}\).

\subsubsection{1. Sparse preassignments, classes and quotas}\label{src-local:Dyadic-C:sparse-preassignments-classes-and-quotas}

Classify by size in intervals of width \(10^{-18}n\), and by diffuse or concentrated as in VL. In a concentrated guest the heavy sites have at least \(\theta_h n\) attached leaves each, including a primary of weight \(w_{i1}>\rho n\). Preassign \textbf{also} every branching vertex of the minimal subtree joining the heavy sites. The number of added sites is at most the number of heavy sites: each leaf of the minimal subtree is heavy, and the one-site case needs no additions. Order the preassigned sites starting with the primary, arbitrarily thereafter. Their number is at most \(r=4/\theta_h\). Every component left after deleting them touches at most two preassigned sites: otherwise the three arms from its boundary contacts would meet at an unmarked branching point in the minimal subtree. A fixed preassigned site cannot have two neighbors in such a component by acyclicity.

Write \(H_i\) for the total weight of the preassigned sites and \(R_i=s_i-H_i\). In a concentrated class, split further as follows:

\begin{itemize}
\tightlist
\item
  \(H_i<.70s_i\): use a sample;
\item
  \(H_i\ge.70s_i\): do not sample. Separate \(R_i<A_0=3\cdot10^{-20}n\) from the other guests and classify the others by \(A\le R_i<2A\), \(A=2^jA_0,\ j\ge0\).
\end{itemize}

There are fewer than \(10^{21}\) classes, since \(2^{66}A_0>2n\). The diffuse classes always use a sample, with owners and 21 pools exactly as in VL.

For each nonsampled class let \(D=\lfloor.66\min_i s_i\rfloor\), using the minimum before pruning. Choose integer secondary quotas \(q_{ij}\), \(j>1\), between zero and the respective weights, with sum \FitDisplay{
            \max(0,D-w_{i1}+\lceil\rho n/2\rceil).
} This is possible since \(H_i\ge.70s_i\). Set any unspecified quotas to zero. For each preassigned site \(v\) record its core degree \(d_v\) and the sum \(P_v\) of the weights of its neighbors \textbf{outside} the preassigned set. In any guest these records sum to at most \(2T\) and \(2s_i\), respectively, by the boundary bound above.

Use E §2's pruning and permutation lemma with buckets \FitDisplay{
 \left(j,\left\lfloor w_{ij}/a\right\rfloor,
          \left\lfloor q_{ij}/a\right\rfloor,
          \left\lfloor rd_v/T\right\rfloor,
          \left\lfloor rP_v/n\right\rfloor\right),
        \qquad a=\lfloor\theta_h^2 n\rfloor .
} There are fewer than \(10^{215}\) per class, by \(r(1+4/\theta_h^2)^2(r+1)(2r+1)\). With \(L=100r^3<10^{94}\), rare-bucket pruning removes fewer than \(10^{21+215}\cdot100L/\beta<10^{388}\) guests. Short last groups cost at most \(10^{21}b\), within the claimed exception budget even after adding pruning. The E lower-tail union \(6\cdot10^{215}e^{-2L}/\beta\) is below .01. Hence every nonempty bucket in any retained block has at least \(L\) members. The same permutation proof applies: the buckets of each rank still partition their own set of labels, and each label participates at most once per rank. This preplaces primaries diagonally, keeps distinct sites and nonreciprocity, and permits immediate reservation of all internal core edges between preassigned sites.

At host \(i\) the resulting weight \(H'_i\) satisfies \FitDisplay{
 |H'_i-H_i|\le ra\le4\theta_h n,\qquad
 \sum_i H'_i=\sum_i H_i.
} The total core degree at this host from its preassigned sites is at most \(3T\), and their total later-neighbor weight is at most \(2s_i+n\le5t\). The bucket coordinates, \textbf{not} the potentially large number \(r\), give these bounds. There are at most \(3T+1\) such occupants because a preassigned singleton core can only be a diagonal primary.

For the nonsampled reserve, take \(a\lfloor q_{ij}/a\rfloor\) copies at each secondary. At host \(i\) their sum is exactly the same as for guest \(i\), by permutation within each bucket. Fill up to \(D\) on the diagonal. When the chosen sum before rounding was positive, the primary requirement is at most \(w_{i1}-\lceil\rho n/2\rceil+4\theta_h n\le w_{i1}-b\); in the zero case the same spare \(b\) is immediate. No negative fill is needed. This reserves degree \(D\ge\lfloor.65t\rfloor\) even if the entire internal payment uses primary copies. No common total-heavy interval is required.

\subsubsection{2. Preserve the sample, split the later charges}\label{src-local:Dyadic-C:preserve-the-sample-split-the-later-charges}

Use VL's parent-first order on unplaced sites. Here \(P_v\) for an unplaced site is the weight sum of its unplaced-at-the-outset children. Keep the good test \(d_v\le C_g T w_v/t,\ P_v\le C_g w_v\), bad rules and all original types from VL. Total bad weight is at most \(4t/C_g\) per guest. Each unplaced weight is at most \(2\rho t\). In sampled concentrated classes, at least \(.30s_i-T-4t/C_g>.28t\) good weight is available for the prefix. Use the original sample prefixes, owner restrictions and \textbf{aggregate} pool assignments before any further split. In particular each diffuse guest still places at most \(.049t\) in one cell. In each diffuse pool the sum of sample and subsequent means is within \(10^6\rho t\) of \(t\): \(4/C_g=4\cdot10^5\rho\), owner loss at most \(4000\rho\), core and pool rounding loss below \(10^4\rho\). The ordinary subsequent mean is at least \(.92t\) as in VL; keep its division at \(\tau t\).

During the sample add caps: exclude hosts with prior \textbf{sample} charge \(d\) above \(10^8T\) or \(P\) above \(10^8t\), in addition to the original sample load cap \(.01t\). These are sample-only exclusions. Their combined count with the weight cap is at most \(6\cdot10^{-8}b\), by total degree \(\le2bT\), total child weight \(\le bt\) and sample size \(\le2\alpha bt\).

Within each subsequent good type in its assigned pool split sites by the least \(j\ge0\) for which \FitDisplay{
              \max(d_v t/(T w_v),P_v/w_v)\le 2^j .
} All such weights are positive: a site of zero weight with positive core degree is bad, and a singleton core here is preassigned. There are at most 81 levels, \(0\le j\le80\). Write \(\mu_j\) for the assigned weight in a subtype divided by pool size \(q\), indexing the two diffuse families separately when present. Then \FitDisplay{
                   \sum_j 2^j\mu_j/t\le 180.                 \qquad\text{(1)}
} Indeed multiplying each weight by its dyadic bound costs at most twice its own weight plus twice \(d_v t/T+P_v\). Across the block these sum to at most \(8bt\) including the factor two; \(q\ge b/22\). This estimate uses actual assigned weights, not an assertion that subtypes were balanced between pools.

For the masks keep VL §2's tests for the aggregate types and add the one-label and terminal tests for each subtype using tolerance \(e\) in place of \(\varepsilon\). Use \(k_*=\lceil\log(1000\log n/e^2)\rceil\) and the random ordinary regime \(\tau<e^2/(1000\log n)\). E §3 and T §3 apply: \(z_m^2 b\ge10^{-464}n^{.9}\), \(\sigma e/2>z_m\), \(1000/b<\rho\), and \FitDisplay{
                .001b(e^2/(1000\log n))^7\ge n^{.68}
} by \(b\ge n^{.9},\ e^2\ge n^{-46/1800},\ 1000\log n\le n^{.005}\). The extra factor of at most 162 in the one-label and terminal unions fits these bounds; the all-cuts and intersection tests do not change. Owner expansion is unchanged. Sample expansion in VL §2.2 uses the same \(.99\sigma q\) eligibility proved below, so all its conditional expectation and chord estimates hold with \(.08\alpha/(2\rho)>10\). Fix a successful sample.

\subsubsection{3. Targets and uniform prefix safety}\label{src-local:Dyadic-C:targets-and-uniform-prefix-safety}

In a concentrated block let \(\mu=\sum_j\mu_j\), let \(S_i\) be the actual sample weight at host \(i\), and let \(\bar S,\bar H\) denote the sample and preassigned means. Use \FitDisplay{
        c_i=H'_i-\bar H+t-s_i+S_i-\bar S
} except in the tiny class \(R_i<A_0\), where \(c_i=0\). In the nontiny classes \(\sum_i c_i=0\) and \FitDisplay{
                         -3\mu\le c_i\le .8\mu.                \qquad\text{(2)}
} In fact \(\mu-c_i=s_i-H'_i-S_i-B_{\rm lost}\), where \(0\le B_{\rm lost}\le T+4t/C_g\) is the mean number of core edges plus bad weight. For a dyadic remainder this expression and its mean lie in \([.99 A,2.01 A]\) (no sample), giving (2). In a sampled concentrated class it lies between \(.27t\) and \(1.02t\) since \(S_i\le.011t\); the same is true of its mean. In a diffuse pool use VL's \(c_i=S_i-\bar S\) only for the subsequent ordinary family, with \(\mu\) its aggregate mean; \(c_i=0\) on the other family. There \(|c_i|\le.011t,\ \mu\ge.92t\) for the ordinary family.

For each deterministic subtype use \(c_{ij}=c_i\mu_j/\mu\) if \(\mu_j\ge40et\) and \(\mu>0\), otherwise zero. Place at eligible minimum current adjusted load \(G_{ij}+c_{ij}\), where \(G_{ij}\) counts actual weight placed in this subtype. The random ordinary regime uses the aggregate probabilities \(b_i=1-c_i/\mu\) as in VL §3.2 for \textbf{all} its subtypes. For its analysis stop if a random subtype exceeds \(2\mu_j+5et\). No change to the original interleaving of insertions is needed.

Here is the induction justifying eligibility without relying on a final balance estimate. Just before a deterministic insertion at \(i\), at least \(.99\sigma q\) choices have adjusted load at least its own. Since \(-3\mu_j\le c_{ij}\le\mu_j\) and total weight is at most \(q\mu_j\), after insertion \FitDisplay{
                         G_{ij}\le1020\mu_j+2\rho t .
} Before any stop use the common upper bound \(1020\mu_j+5et+2\rho t\), also valid at a crossing of the random stop with an additional \(2\rho t\) in the random bound. Thus (1) caps the total subsequent good core-degree and later-weight charges at a host, in units \(T,t\) respectively, by \FitDisplay{
 1020\cdot180+2(2^{81}-1)(5e+2\rho)<10^6 .
} For \(P_v\), only unplaced children are later neighbors: preassigned vertices have already been counted separately. The sample adds at most \(10^8+2\), bad sites at most \(2\cdot10^7\), and preassigned roles at most 10 in these units (diffuse hosts have eight owners). Occupancy is bounded by core degree plus one. Thus each relevant charge is below \(K\) in its units.

In a concentrated component each insertion checks only its parent and at most two preassigned neighbors; the diffuse bound remains 2001. By VL §2.1 the two base exclusion fractions, before sample and bad caps, are at most \FitDisplay{
  22(T/b)(1+K+14000+2001K),\quad
  22(T/b)(2K+2+32000K+K^2),
} respectively. Both are below \(\lambda\) since \(T/b\le10^{-64}\); also \(11KT<10^{-10}b\). The second is a weight bound at a fixed label and hence applies to each subtype too. The sample exclusions above and the original bad exclusions \(<10^{-6}b\) leave at least \(.99\sigma q\) choices for sample or good and \(.95\sigma q\) for bad insertions. These are prefix statements: use the charges before each step, then the bounds just established for its update. This proves eligibility through any first stop, including during the earlier sample.

\subsubsection{4. Final deviations and payment}\label{src-local:Dyadic-C:final-deviations-and-payment}

For each deterministic subtype of mean \(\mu_j\), the final adjusted loads satisfy \FitDisplay{
                \mu_j-5et\le G_{ij}+c_{ij}\le\mu_j+12000et.   \qquad\text{(3)}
} Only the lower proof's reach estimate from VL §3.1 needs care. If there were a violation at \(i\), then \(\mu_j\ge2et\) as otherwise the adjustment is zero. In the terminal segment at least \(\sigma eqt/3\) weight could have used \(i\), by mask test 3 and \(\lambda<\sigma e/6\). Every chosen label \(v\) for this weight had adjusted pre-load at most the violating final value \(L_i\), so its own weight through the last such choice is at most \(L_i-c_{vj}+2\rho t\le 5t\), by \(\mu_j\le1.1t\) and (2). Thus at least \(\sigma e q/15>\rho q\) different labels were reached. As in VL, \(2z_m/(\sigma\rho)<e,\ \lambda<\sigma\rho/2\); all earlier insertions except those of at most \(eq\) guests could reach such a label. Hence \FitDisplay{
 \mu_j\le\max(L_i,\max_v c_{vj})+2\rho t+2.01et+2\rho t/q .
} If the adjustment is nonzero, \(\max_v c_{vj}\le .8\mu_j\le\mu_j-8et\); otherwise the maximum is \(L_i\). This contradicts the alleged violation. At the last insertion at \(i\), at least \(\sigma q/2\) labels end with adjusted load at least \(L_i-2\rho t\); combine the lower bound elsewhere with mean \(\mu_j\) to get (3). With no insertion the upper bound is immediate.

In the random regime the T §3 denominator estimate holds for every subtype separately with the \textbf{same} aggregate \(b_i\): each expected total at \(i\) is at most \(b_i\mu_j+10^5\lambda t\), and at least \(b_i\mu_j-10^5\lambda t\) upon completion. This uses the extra one-label tests and the fact that a subtype's weight per exceptional guest is bounded by the original guest total. Keep the aggregate two-mask upper bound \(.003t\). The chord estimate at \(et\) fails with probability at most \(2n^{-125}\) per test, since the increments are at most \(\tau t\) and the expected totals at most \(2t\). The union includes all hosts, subtypes and ordered pairs. On success \(G_{ij}\le1.02\mu_j+2et\) even at a putative first stop, excluding the stop. Thus the bound holds on both sides with error \(2et\) and the aggregate two-mask estimate still excludes exceptional arcs in this regime.

A deterministic omitted adjustment costs at most \(120et\) per subtype. In the tiny concentrated class the variation in \(H'_i\) about the heavy mean is at most \(10^{-18}n+A_0+4\theta_h n\); in the other concentrated classes the adjusted target differs by at most the size width from the common target, apart from mean bad and core losses. The final host errors in units of \(t\), including bad charges and all rounding, are bounded by \FitDisplay{
 162\cdot12120e+2\cdot10^7/C_g+2\cdot10^{-18}
       + 6\cdot10^{-20}+10^6\rho+100\rho <\delta/10 .
} Indeed one compares the actual bad charge to its mean, so the larger of their bounds suffices. Diffuse ordinary good mass at each host remains above \(.90t\). Guest errors directly use the size width and \(T\) core cost. In VL §4 the deterministic intersection argument remains valid with \(k_*=\lceil\log(1000\log n/e^2)\rceil\), since \(k\tau<.05\) in its deterministic range as \(\tau\le2\rho\). The owner, tip and ordinary matchings thus pay the same internal edges. In concentrated blocks only diagonal primaries make those payments. In sampled blocks the unused sample gives exactly the original expansion and regular factor, while the nonsampled case uses the quota argument of §1. Internal costs are at most \(b\) per guest and host, so the stated remaining degree bounds hold. \(\square\)


\subsection{Early crossing palettes and the smaller-C continuation}\label{src:Early-tail-palettes}
This keeps \hyperref[src:Donor-C]{Donor Assignment and Completion} (DC2) unchanged. §1 is unconditional within DC2; §2 is a downstream interface for a stronger regular block. Neither claims new S/P thresholds.

\subsubsection{1. A separate early crossing palette}\label{src-local:Early-tail-palettes:a-separate-early-crossing-palette}

Keep the DC2 construction and constants except \(\epsilon=\gamma/1000\). Thus at \(\gamma=10^{-180}\) the C conclusion gives \(\Gamma_{\rm C}=\gamma\epsilon/4=10^{-363}/4\) and available common stock \(\theta=10^{-366}\), still at \(n\ge10^{1800}\). Here \(\epsilon\) is the unrestricted total-mass fraction, not the VL good-load tolerance \(\varepsilon\).

The ordinary deferred leaves need no change to DC §1: at most \(D_1p\le.128n\) edges from any one assigned tail into \(R\) can be used by all ordinary placements, and \(|R|-n-D_1p>0\) still gives fresh heads at every greedy insertion. The subsequent \(D_1p\) loss need not fit the far \(\eta n\) margin, because these tails have small demand of their own.

At \hyperref[src:Aggregate-core]{Aggregate-Core Packing} (C) §7, all unrestricted guests are done and the original primary payments have been made. Set \(I=Q\cup C\) for the affected tails, empty at \(p=0\). There are no donor-block or giant-bin-partner tails in \(I\). Each tail in \(I\) has pending demand at most \FitDisplay{
       (10^{10}+1)q+10209m+(J+200)p.
} The first term is C §3.1's bound at \(Q\), and the other two bound the load on \(C\subseteq Z\) in the larger remainder (in the small case \(C\subseteq Q\)). Each guest at those tails has total pending demand there at most \FitDisplay{
        3\cdot10^6q+(H+18)m+(J+102)p.
} Indeed C §2's guards/centers cost the first term, and all of a guest's selected/auxiliary sites on \(Z\), including C's single outside site, cost the other two by \hyperref[src:Mixed]{Mixed Active and Exceptional Guests} (M) §§2--4. There is no \(Z\) contribution in the small case. A peeled label is not in \(C\). These weights bound the demands before and hence after internal payments. Both displays are less than \(2\cdot10^{-29}n\) using \(m\le f\le10^{-33}n,\ p\le2\epsilon n\) and \(q\le9p/8\), even at the larger \(\gamma\) in §2.

Color all the demands at \(I\) first. A list there forbids its previously spent \(R\)-edges and the \(R\)-heads already used by the guest. The former cost at most \(D_1p\) apiece. Far these guests have used no heads in \(R\) (\(U_0\) is empty and \(D\) partners are different guests); near each has used at most \(n\). Thus each list has size at least \(|R|-.128n-n>.87n\), much larger than both maximum demand degrees restricted to \(I\). Galvin colors them without repeating a head or an edge.

Now delete these heads from subsequent lists \textbf{only for the same guest}. Other tails are disjoint from \(I\), so no physical palette there has lost any edge. Far the remaining degree bound is \((2-.23\eta)n\); every remaining list in the original special/\(W_0\) palette has at least \(|R|-2\cdot10^{-29}n>(2-.23\eta)n\) colors. Near classify by outstanding degree \(\le.9n\) versus \(>.9n\) as in C §7. The first group has used at most \(n\) guest heads in \(R\), counting its new \(I\)-heads; the second has used at most \(.1n\), since its original size is at most \(n\). Thus the same \(|R|-n>.99n\) and \(|R|-.1n-.51n>n\) list bounds apply for the two substeps. A peeled tail serving a high-demand guest had no earlier colors from other guests there. The \(Y,W_D\) and donor palettes are unchanged. The later perfect matchings pay the still-unused \(R\)--\(S\) pairs; this early coloring has not spent an edge within \(R\) and the exact later balancing is unchanged.

Apart from this crossing order, the original ledger still holds at \(\epsilon=10^{-183}\): the forest contacts use \(D_0=64\), not \(D_1\); \(p\le.002\gamma n<\gamma n/100\) gives the induced slots. The donor, forest, and small-mass inequalities are verified numerically below even at larger \(\epsilon\).

\subsubsection{\texorpdfstring{2. Exact downstream interface at \(\gamma=10^{-120}\)}{2. Exact downstream interface at \textbackslash gamma=10\^{}\{-120\}}}\label{src-local:Early-tail-palettes:exact-downstream-interface-at-gamma10-120}

Assume a new proof supplies the \textbf{same} VL §§1--4 output at \FitDisplay{
  \eta=10^{-11},\quad\delta=10^{-15},\quad\beta=10^{-55},\quad
  \gamma=10^{-120},\quad b=2\lfloor\beta n/2\rfloor,\quad
  T=\lceil4\gamma n\rceil,\quad n\ge10^{1800}.
} For the actual regular candidates it must classify with at most \(f=10^{-33}n\) exceptions and size width \(\le10^{-18}n\). Each block must use precisely its own guest labels, embed all its cores and pay its internal graph exactly, leave each demand in \(t_i\pm\delta t_i\) at its actual mean \(t_i\), and supply an untouched integer \(\lfloor.65 t_i\rfloor\)-regular reserve. All these hold for every block, including any block later assigned as a donor; no cross-block edge is spent. This is not a demand for common profiles, nor is an aggregate mean or fractional matching by itself sufficient.

Use DC2 §§2--3 with the checks below and §1 here: \FitDisplay{
 \epsilon=\gamma/1100,\quad \Gamma_{\rm C}=10^{-240}/4400,\quad
       \theta=10^{-246}<\Gamma_{\rm C}/162 .
} No change to the primary-bin, ordinary-slot or giant-pivot schemes, or to arbitrary guest sizes and counts.

\paragraph{2.1. Fixed-size exceptional cells}\label{src-local:Early-tail-palettes:fixed-size-exceptional-cells}

Instead of multiplying the large cyclic cap \(J\) into a power of \(m\), charge it \textbf{additively}. In M §§2--4 and VL §6 use light weights \(\le m^{.9}\) and heavy weights \(>m^{.9}\) for the entire chosen class in each guest (all selected and auxiliary sites). A cyclic guest uses \(J\) auxiliary sites, and each cyclic label receives at most \(J\) such occurrences, one per offset. The single own-label auxiliary and C's assisted outside site add at most one each at a host or in a guest. Together these cost at most \(2J\). The already placed spread plus selected original weight is at most \(200p+10209m\le11809m\) at a label, including selection overshoots, and \((100+\xi)p+(H+9)m<12000m\) in a guest. Thus at most \(12000m^{.1}\) additional heavy occurrences are possible on either side. Pure VL is easier (at most \(26m\) host weight and no cyclic allocation). Use \(L_m=2J+12000m^{.1}\). Pair avoidance and fixed-label exclusion cost at most \(2L_m^3\) choices and \(20018L_m^3m\) weight, respectively, by E §4, including initial auxiliary pairs whether or not they already repeat.

The leaf-stock lower bound is \(m\ge1/(150\gamma)>10^{117}\) whenever these cells are used, rather than an inference from \(n\) alone. Then \FitDisplay{
  20018L_m^3/m
  \le80072\big[(2J)^3/m+12000^3 m^{-.7}\big]<10^{-20},
       \qquad 4m^2\exp(-10^{-6}m^{.1})<.01.
} These terms decrease throughout the range. The lost-heavy-mass coefficient \(10^{-20}\) fits the DC2 cell proof in place of \(10^{-44}\): counts still leave at least \(.333m\) options in M after the \(.0001m\) parent-edge loss, and the lower weight calculation loses less than \(.001m\) in its allowance of one extra \(m\) beyond the \(9m\) overshoot. Light increments are \(\le m^{.9}\), with the same stopped compensator bounds and the old chord estimate at that increment scale.

Use \(100\gamma'(10209+8(J+200))<10^{-85}\) for the selected/auxiliary core incidence coefficient in M §§3.1,4 and E §4, in place of the older \(10^{-100}\). Here \(\gamma'\le5\gamma,\ p\le8m\) when the three-cell step is used. Its only enlarged costs are: \(J10^{-85}m\) donor choices; \(2\cdot10^{-79}m^2\) blocked donor-child weight per fixed \(Z\)-label; at most \(10^{-85}(H+9)m^2\) fixed-label injectivity weight; and at most \((10^{-85}m+1)(H+9)/.333<10^{-79}m\) in the earlier-\(y\) light-pair compensator. All fit the original margins. The \(.0001m\) donor-parent edge cap, \(10^{-10}m^2\) total selected/auxiliary incidence upper bound and the drop \(20000\gamma'p(101p+1200p)<10^{-8}dp\) at spread labels (\(d\ge p/20\)) remain valid numerically. The C guard cap still uses \(200\gamma'(10^{10}+1)<2\cdot10^{-107}\). The small-remainder/spread/guard tests requiring \(q>K_0,d_{\rm spread}\ge K_0/20,q/L\ge1000\) are independent of the three-cell lower bound. Also \(K_0T<10^{-68}n\) is negligible in the original leaf-stock selection.

\paragraph{2.2. Donors, forests and exact finish}\label{src-local:Early-tail-palettes:donors-forests-and-exact-finish}

The \(f_{\max}\), far/near \(h\) and \(s\), and both \(F/5+2F/\chi+.042m+.42m<h/100\) inequalities of DC2 are maintained. The two donor-placement costs there now fit \(2\cdot10^{-55}n\) including \(J10^{-85}f\), and \(.2m+.001q<h/100\) still holds. Choose \(B_*=10^{-21}\beta n,\ a=10^{-24}\beta\) as before. In particular \FitDisplay{
\begin{gathered}
  (H+18)m+(J+102)p+3\cdot10^6q<2\cdot10^{-29}n,\quad
 10^6D_0\epsilon<10^{-29}\beta,\quad10^6J\epsilon<\rho^3,\\
 D_1<an<B_*/2,\quad p<\gamma n/100,\quad D_0p<B_*,
                 \quad2\epsilon n/a<h/20
\end{gathered}
} with \(D_0=64,\ D_1=64/\gamma,\ \rho=10^{-29}\). The three forest tests of DC2 §2 retain their stated bounds: \(4\epsilon n/B_*\le4\cdot10^{-47}\), and the remaining terms use \(p\le2\cdot10^{-123}n\) and \(\alpha_{\rm C}=1/(1000D_0)\). The protected matching, giant-pivot and disjoint donor-palette arguments are therefore unchanged. Deferred leaves use no interblock \(R\)-edge, and their early crossing color replaces the former palette test by §1 above.

Finally \(\ell\ge10^{55}\), \(B_*/b\le2\cdot10^{-21}\), \(1/b,\ell/(2n)<10^{-100}\) and \(2b\le2\cdot10^{-55}n\). Thus \(6\ell e^{-10^{-11}\eta^2\ell}<.01\) already at \(10^{55}\), and all the improved DC2 §3 row, capacity, share, reserve, chunk and prescribed-color estimates retain their displayed bounds. Modulus and total counts are exact for the new \(b\); no change to safe pair choices, roles, or color ownership is needed. This proves the downstream conclusion with the full regular-block interface above as the only new input. \(\square\)


\subsection{Compact small-core calibration}\label{src:Compact-C}
Use \hyperref[src:Dyadic-C]{Dyadic Blocks for Regular Guests} (Dy) followed by \hyperref[src:Early-tail-palettes]{Leaf Palettes at Early Tails} (ET) with the following replacements. Notation and proof dependencies are inherited, in particular \hyperref[src:Donor-C]{Donor Assignment and Completion} (DC2), \hyperref[src:Mixed]{Mixed Active and Exceptional Guests} (M) and \hyperref[src:Aggregate-core]{Aggregate-Core Packing} (C). Keep \(n\ge10^{1800}\). This gives \FitDisplay{
 \gamma=10^{-102},\qquad \epsilon=\gamma/128,\qquad
 \Gamma_{\rm C}=\gamma\epsilon/4=10^{-204}/512,\qquad
 \theta=10^{-209}<\Gamma_{\rm C}/162.
} The stock \(\theta\) is not the heavy-site threshold \(\theta_h\). No construction outside the C branch is retuned here.

\subsubsection{1. Regular blocks}\label{src-local:Compact-C:regular-blocks}

Replace Dy's \(\beta,K,\lambda\) by \FitDisplay{
 \beta=10^{-54},\qquad K=3.2\cdot10^7,\qquad\lambda=2\cdot10^{-31}.
} There are at most \(2\cdot10^{18}\) size intervals, each with at most 70 subdivisions (diffuse, sampled concentrated, tiny, and at most 66 further classes). Thus the short last groups cost at most \(1.4\cdot10^{-34}n\), with pruning still below \(10^{388}\). All block-bucket and mask concentration estimates improve; the exception cap \(10^{-33}n\) remains valid.

Use prior sample-only caps \(10^7T,10^7t\) instead of \(10^8T,10^8t\). Along with the weight cap they exclude at most \(3.2\cdot10^{-7} b<.008\sigma q\) choices, since \(q\ge b/22\). Bad-only caps are tested only on bad insertions; they do not reduce sample eligibility. The prefix argument of Dy §3 gives each charge below \(10^7+2+2\cdot10^7+10^6+10<K\), including the crossing placement. In the two base exclusion estimates of that section use \FitDisplay{
 T/b\le4.01\cdot10^{-48},\qquad
 22(T/b)(2K+2+32000K+K^2)<10^{-31}.
} The other estimate is smaller and \(11KT<10^{-10}b\) remains true. This preserves the required \(.99\sigma q\) choices for sample and good, and \(.95\sigma q\) for bad.

In Dy §4 use the actual reach lower bound \(\sigma e q/15>r_0 q\), with \(r_0=5\cdot10^{-28}\), rather than truncating to \(\rho q\). Thus \FitDisplay{
 2z_m/(\sigma r_0)<e,\qquad
 \lambda<\min(\sigma r_0/2,\sigma e/6),\qquad
 10^5\lambda<e.
} These are exactly the all-subsets, terminal and random denominator tests. No change to the heavy-site threshold, dyadic bound, final tolerance or reserve is made.

\subsubsection{2. Special and donor placements}\label{src-local:Compact-C:special-and-donor-placements}

Take \(J=10^9,\ \xi=10^{-9}\) where these denote the auxiliary-cycle length and spread threshold of M, keeping \(K_0=10^{50}\) and \(H=10^4\). Then \(J\xi=1\). The assisted cap \(J+p/20<p/8\) holds when \(p>K_0\), and in the large remainder C's guard prefix costs at most \(3\cdot10^6q\le3.375\cdot10^6p<(J+102)p\). In the spread sample, \((1+\xi)/.94<1.07\); M §3.2's exponential exponents per unit set size are still at most \(-10\log(d/j)\) for \(j/d\le10^{-6}\) and \(-100\) otherwise: the numerators are bounded above respectively by \(1.07\sqrt{j/d}-.4\log(d/j)\) and \(.535(\exp(.2)-1)-.16\), before division by \(\xi\). Its lower-load loss \(\xi+10^{-8}\) and subsequent upper excess \(\xi+10^{-6}\cdot10^{-8}/(1-10^{-8})\) are both below \(10^{-6}\) in units of \(p\). Hence all the same expansion and reserve tests hold.

Write \(D_0=64,\ D_1=64/\gamma,\ a=10^{-24}\beta,\ B_*=10^{-21}\beta n\). Now \(p\le\epsilon n+1\le1.01\epsilon n<.01\gamma n\), so \(D_1p\le.505n\). Thus \(|R|-n-D_1p>.49n\), sufficient both for greedy deferred leaves and the first, separate crossing palette of ET §1. No later palette needs this loss. The two displayed ET bounds on demand there still hold with \(2\cdot10^{-29}n\), using \(m\le10^{-33}n\) and \(q\le9p/8\). In particular the \(.49n\) is not being used to color the larger remaining demands.

With \(\gamma'=T/n\le5\gamma\), \FitDisplay{
 \begin{gathered}
 K_0T<10^{-51}n,\quad
 100\gamma'(10209+8(J+200))<10^{-85},\quad
 200\gamma'(10^{10}+1)<2\cdot10^{-89},\\
 10^6D_0\epsilon<10^{-29}\beta,\quad
 10^6J\epsilon<\rho^3,\quad D_1<an<B_*/2,\quad
 2\epsilon n/a<2\cdot10^{-26}n<h/20,\quad D_0p<B_*.
 \end{gathered}
} The ET donor and light-pair charges with coefficient \(10^{-85}\) therefore remain valid, as do the spread and guard tests. The two donor-placement costs of DC2 §2 are each \(<2\cdot10^{-54}n\), using \(J10^{-85}f\) for the preassignments. The three forest comparisons there retain the same conclusions since \(4\epsilon n/B_*<4\cdot10^{-29}\), \(p<10^{-104}n,\ \alpha_{\rm C}=1/(1000D_0)\). No lower bound on \(m\) is used for small remainders.

When exceptional cells are used, \(m\ge1/(150\gamma)>6\cdot10^{99}\); keep ET's exponent \(.9\) and \(L_m=2J+12000m^{.1}\). Then \FitDisplay{
 20018 L_m^3/m\le80072[(2J)^3/m+12000^3m^{-.7}]<10^{-20},
 \qquad 4m^2\exp(-10^{-6}m^{.1})<.01.
} This preserves the heavy, light and donor restrictions of ET §2.1 including the pure VL return. Finally \(\ell\ge10^{54}\), so \(6\ell\exp(-10^{-11}\eta^2\ell)<.01\); \(B_*/b\le2\cdot10^{-21},\ 1/b,\ell/(2n)<10^{-100}\) and \(2b\le2\cdot10^{-54}n\). DC2 §3's row, cut, rounding, capacity and coloring inequalities therefore all hold with the same bounds. All regular blocks remain exact, and there is no new host or residual edge allowance. \(\square\)


\subsection{Regular blocks on a wider size scale}\label{src:Wide-blocks}
This is a parameter substitution in \hyperref[src:Dyadic-C]{Dyadic Blocks for Regular Guests} and \hyperref[src:Compact-C]{Compact Regular-Block Estimates} §1 \textbf{only}. Donor availability, irregular guests and the damaged-pair finish at this scale require separate estimates.

For \(n\ge10^{1800}\) use \FitDisplay{
\begin{gathered}
 \eta=10^{-8},\quad\delta=10^{-12},\quad
 \rho=10^{-25},\quad\theta_h=10^{-26},\quad
 \beta=10^{-43},\quad\gamma=10^{-88},\\
 b=2\lfloor\beta n/2\rfloor,\quad T=\lceil4\gamma n\rceil,\quad
 C_g=10^{22},\quad K=3.2\cdot10^7,\quad
 \lambda=2\cdot10^{-28},\quad e=10^{-20},\quad z_m=\rho^8.
\end{gathered}
} Under \emph{Dyadic Blocks for Regular Guests}'s hypotheses with this \(T\), its conclusions hold with size width \(10^{-15} n\), exceptional count \(f<2\cdot10^{-26}n\), regular factor \(\lfloor.65t\rfloor\) and all host and guest degrees within \(\delta t\) of the actual block mean \(t\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Use the stated size width and tiny-class threshold \(A_0=3\cdot10^{-17} n\). In \emph{Dyadic Blocks for Regular Guests} §1 there are still at most 70 subdivisions per size interval; thus at most \(1.4\cdot10^{17}\) classes. The short groups cost at most \(1.4\cdot10^{-26}n\). With \(r=4/\theta_h\), the same \(10^{215}\) bucket cap works, \(10^{81}<100r^3<10^{94}\), and the pruning loss is still below \(10^{388}\). The permutation, diagonal quota and occupancy arguments still have \(4\theta_h n+b<\rho n/2\), \(r\lfloor\theta_h^2n\rfloor\le4\theta_h n\), and size width less than \(\eta n/8\); the precise relative size error used below is \(2\cdot10^{-15}t\). More explicitly, the quota \(D\) is at least \(\lfloor.65t\rfloor\) since \(t-\min_i s_i\le10^{-15}n\) and \(t\ge n/2\).
\item
  In §2 the bad-weight bound \(4t/C_g\) is \(4000\rho t\); hence the \(10^6\rho t\) diffuse estimate still holds. Use at most 75 dyadic levels \(j=0,\ldots,74\), since \(2^{74}>10^{22}\). The original mask proof is unchanged: \(b\ge n^{.9},\ z_m^2 b\ge10^{-400}n^{.9},\ e^2\ge n^{-40/1800}\), so the same \(.001b(e^2/(1000\log n))^7\ge n^{.68}\) bound holds. The sample expansion has \(.08\alpha/(2\rho)>10\), and \(k\tau<.05\) in the deterministic intersection argument since \(\tau\le2\rho\).
\item
  In §3 the dyadic classes have the same adjustment range: \(4\theta_h n+T+4t/C_g<.01A_0\) and \(S_i\le.011t\). The prefix bound uses \(1020\cdot180+2(2^{75}-1)(5e+2\rho)<10^6\). Keep both \(10^7\) sample caps of \emph{Compact Regular-Block Estimates}, whose combined exclusions with the sample weight cap are unchanged. The two base estimates now use \(T/b\le4.01\cdot10^{-45}\), so both are below \(10^{-28}\) and \(11KT<10^{-10}b\). Thus eligibility still holds at every prefix.
\item
  In §4 take \(r_0=5\cdot10^{-25}<\sigma e/15\). Then \FitDisplay{
   2z_m/(\sigma r_0)<e,\quad \lambda<\min(\sigma r_0/2,\sigma e/6),
           \quad10^5\lambda<e,\quad 2\rho<.001 e.
  } The final deterministic and random deviation bounds follow exactly as in \emph{Dyadic Blocks for Regular Guests} §4. In units of \(t\) the host error is bounded by \FitDisplay{
   162\cdot12120 e+2\cdot10^7/C_g+2\cdot10^{-15}
         +6\cdot10^{-17}+10^6\rho+100\rho <\delta/10.
  } Guest counts and internal matching counts also fit since \(2T+2b\ll\delta t/10\) (indeed the left side is \(<10^{-41}t\)). For sampled classes apply \hyperref[src:Capacity-cuts]{the regular reserve lemma} with \(z=12\delta\) rather than \(20\delta\). The expansion is \(\alpha_{\rm eff}=.2\cdot10^{-10}\), so \((1-.65)z=4.2\delta>4\delta,\ .65z=7.8\delta<2\alpha_{\rm eff}/3-2\delta\). This gives the same integer reserve. \(\square\)
\end{enumerate}


\subsection{Wider near-donor weights at the larger active-core scale}\label{src:Wide-donor}
Use \hyperref[src:Compact-C]{Compact Regular-Block Estimates}, \hyperref[src:Early-tail-palettes]{Leaf Palettes at Early Tails} (ET), and \hyperref[src:Donor-C]{Donor Assignment and Completion} (DC2) with the substitutions below. The full regular-block interface of ET §2 is required, now at \FitDisplay{
\begin{gathered}
 \eta=10^{-8},\quad\delta=10^{-12},\quad \beta=10^{-43},\quad
 \gamma=10^{-88},\quad \rho=10^{-25},\quad
 \epsilon=\gamma/128,\qquad n\ge10^{1800}.
\end{gathered}
} In that interface use size width \(\le10^{-15}n\) and exception cap \(f\le2\cdot10^{-26}n\); all other structural conclusions (own block, exact internal coverage, \(t_i\pm\delta t_i\) degrees, untouched regular reserve of degree \(\lfloor.65t_i\rfloor\)) are unchanged. Keep \(J=10^9,\ \xi=10^{-9}, K_0=10^{50}, H=10^4\). The resulting C stock is \FitDisplay{
              \Gamma_{\rm C}=10^{-176}/512,\qquad
              \theta=10^{-181}<\Gamma_{\rm C}/162 .
} The claim here is the sufficiency of those inputs on the \textbf{entire downstream C and pure VL routes}, not a global cutoff.

\subsubsection{1. Whole donor blocks and actual charges}\label{src-local:Wide-donor:whole-donor-blocks-and-actual-charges}

Far use the least number of whole donor blocks with total \(h\ge10^{-14}n\), near keep \(h\ge10^{-5}n\), with overshoot less than \(b\) in both. Such blocks are available as before: the far count before excluding exceptional/giant labels is at least \(\eta n/10\), and the size width is below \(\eta n/8\). Take \(Y_1,Y_2,W_D,W_0\) disjoint as in C; in particular \(|W_0|\ge.625h\). Here \(p\le1.01\epsilon n<\gamma n/100\), \(|D|\le2\epsilon n\), and in the near case \(|U_0|<21\eta n\). Then \(s=|S|\) is below \(1.001\cdot10^{-14}n\) far and \(1.022\cdot10^{-5}n\) near.

Change the \textbf{prior special leaf-weight cap at original donors} of VL §6.2 and its uses in M §3.1 to \(\chi n=.25n\) near, keeping \(\chi=\eta/100\) far. This applies only at \(W_0\) (or the original \(W\) in the pure-active case); in particular the distinct \(W_D\) cap and final \(.51n\) there do not change. All other degree, incidence and selected-child caps stay the same at the original donors. Since a single additional near secondary weight is at most \(n/2\), the resulting special leaf load is at most \(.75n\) per original donor. With \(F\le f\) far and \(F\le45\eta n\) near, the four prior donor charge tests jointly forbid at most \FitDisplay{
 F/5+2F/\chi+.042m+.42m
    \ <\
 \begin{cases}
     4.01\cdot10^{-16}n&\mathrm{far},\\
     3.691\cdot10^{-6}n&\mathrm{near}.
 \end{cases}
} Instead of bounding the other tests by a coarse fraction of \(h\), use their actual counts: \(15T+b+J10^{-73}f+2500\gamma' f\) and \(401|D|+15T+b\) are each below \(2\cdot10^{-43}n\). Here \(\gamma'=T/n\le5\gamma\) and \(10^{-73}m\) is the actual new core cap checked in §2. The extra mixed and assisted donor tests cost no more than \(.2m+.001q\), with \(m\le f,\ q\le9p/8\). The combined exclusions in \(W_0\) are \(<.041h\) far and \(<.37h\) near, in either case smaller than its actual supply. This counts the preassigned neighbors, parent's whole block and every separate donor cap. Thus the larger near prior cap needs no additional pool or weakened degree check. The \(W_D\) tests retain their old charge budgets independently.

\subsubsection{2. The exceptional and passive cuts}\label{src-local:Wide-donor:the-exceptional-and-passive-cuts}

Keep \emph{Compact Regular-Block Estimates} §2's cyclic and spread arguments with exactly \(J\xi=1\). We have \FitDisplay{
 K_0T<10^{-37}n,\quad
 100\gamma'(10209+8(J+200))<10^{-73},\quad
 200\gamma'(10^{10}+1)<2\cdot10^{-75},\quad
                 10^6 J\epsilon<10^{-75}=\rho^3 .
} In the large remainder use \(10^{-73}m\) in place of the \(10^{-85}m\) core-degree count of ET §2.1. Thus the costs of its four substitutions are \(J10^{-73}m\), \(2\cdot10^{-67}m^2\), \(10^{-73}(H+9)m^2\), and \((10^{-73}m+1)(H+9)/.333\), respectively. These fit the same donor, lower-load and pair margins. The last count is less than \(10^{-68}m\) whenever used. The corresponding pre-stop selected/auxiliary degree sum is less than \(10^{-10}m^2\), and the spread/guard calculations are unchanged using the displayed \(\gamma'\). In particular these separate donor sums retain their \(.0001m\), \(.001q\), and spread-specific caps. A small assisted remainder uses \(q>K_0\) and its separate guard/auxiliary proof, not the three-cell size lower bound.

When the three cells are used, \(m\ge1/(150\gamma)>6\cdot10^{85}\). Take light weights \(\le m^{.89}\) and the complementary heavy class in the \textbf{entire} selected/auxiliary set. ET's additive estimate is \(L_m=2J+12000m^{.11}\), because cyclic incidences remain bounded by \(J\) at each label and in each guest, with one possible occurrence per offset. Then \FitDisplay{
 \frac{20018 L_m^3}{m}
  \le 80072\big[(2J)^3/m+12000^3m^{-.67}\big]<10^{-20},
          \qquad 4m^2 e^{-10^{-6}m^{.11}}<.01 .
} These hold at \(6\cdot10^{85}\) and improve thereafter. Thus both heavy omitted-choices/weight bounds and stopped light concentration, including for a fixed-order \(m\), hold as in ET. The pure-active VL alternative has smaller occurrence caps.

Set \(B_*=10^{-21}\beta n,\ a=10^{-24}\beta\) and use \(D_0=64\), \(D_1=64/\gamma\). All ordinary forest and high-site checks still hold: \(D_1<an<B_*/2,\ D_0p<B_*,\ 2\epsilon n/a<h/20\), \(10^6D_0\epsilon<10^{-29}\beta\), \(4\epsilon n/B_*<4\cdot10^{-26}\), and the two remaining DC2 forest inequalities using \(\alpha_{\rm C}=(1000D_0)^{-1}\) are much smaller than their thresholds. The combined stock of selected/auxiliary/guard incidences is \((H+18)m+(J+102)p+3\cdot10^6q<3\cdot10^{-22}n\). Use exactly the protected slots, giant-bin Hall conditions and separate early-\(I=Q\cup C\) crossing color of ET §1: the two actual \(I\)-demand degrees there are \(<3\cdot10^{-22}n\) and their initial lists exceed \(.49n\) even with \(D_1p\le.505n\). This also suffices for the deferred-leaf greedy insertions. Only these guests, not any other guests or tails, lose their own corresponding heads in subsequent lists. Far \(s+3\cdot10^{-22}n<.01\eta n\). Near the low-demand lists exceed \(|R|-n>.99n\), the high-demand lists exceed \(|R|-.1n-.75n>n\), and the original donor lists exceed \(|R|-.75n>(1+\delta)n\). Here the first crossing step is already counted in the guests' head budget, as in ET. All \(Y,W_D\) lists are unchanged except for the slightly larger \(s\), still \(s<\sigma n/2\), \(\sigma=10^{-4}\). The total tail weight \(.75n\) is not combined with the previous \(.51n\) bound at \(W_D\): the two tail sets are disjoint.

\subsubsection{3. Exact balancing and damaged pairs}\label{src-local:Wide-donor:exact-balancing-and-damaged-pairs}

Use DC2 §3 with the revised error numbers below. The initial far share interval is unchanged since the same bound \(1-\eta/2\) applies to the load-span ratio and \(s<10^{-6}\cdot
1.001\eta n\). Near \(|x_{ij}/b-.5|<10^{-8}\) by the new span. We still have \(1/b,\ell/(2n)<10^{-100}\), \(B_*/b\le2\cdot10^{-21}\), \(\ell\ge10^{43}\) and \(6\ell e^{-10^{-11}\eta^2\ell}<.01\). Safe degree exceeds \(1.05n\). All interblock damage remains on safe pairs with degree at most \(B_*\), since the later crossing changes spent no edges inside \(R\).

Use the following absolute bounds in units of \(n\): \FitDisplay{
\begin{array}{c|cc}
 &\text{far}&\text{near}\\ \hline
 u=\max_i(\delta t_i+s+2b)&2.011\cdot10^{-12}&1.0221\cdot10^{-5}\\
 \left|\sum_{j:ij\in G}x_{ij}-t_i\right|
               &1.6\cdot10^{-14}&5.121\cdot10^{-6}\\
 |(T'_i-C_i)/b|&.001\eta&1.55\cdot10^{-5}
\end{array}
} The mean estimate is as in DC2: \(|\bar t-n|\le1+2ns/|R|\) far or \(\le\eta n\) near, and the row error uses \(|(\ell-1)b/2-\bar t|+2b\). The third row adds \(u\), that row error, \(10^{-4}\eta n\), the rounding and the \(B_*\) charge. Thus the former cut capacities \(\lfloor.005\eta b\rfloor,\lfloor2\cdot10^{-5}b\rfloor\) still dominate on every smaller-side cut. The share ranges, safe first share \(<.49b\), cycle modulus and total counts are unchanged. The same second-load estimate gives \(D_i\le.56t_i+.011n\le.59t_i\) (near \(.56t_i+.01005n\)), untouched reserve at least \(.64t_i\), and \(P_i\ge.19n\) far or \(>.42n\) near. In particular the slightly larger near row error adds only \(.56(5.121\cdot10^{-6})n\) to the existing \(.01n\) direction and \(4\cdot10^{-5}n\) flow allowances.

Use matching deficits \(d_f=3\cdot10^{-11}\) and \(d_n=4.9\cdot10^{-5}\), still greater than \(2u/P_i\) and the negligible rounding loss. We have \(d_f<\eta/50\) and \(1/(1-d_n)-1<5\cdot10^{-5}\), with a strict margin for the two boundary matchings since \(k\ge.43b\) near. Thus \(2+k/(1-d_{f,n})<b\) and \(\le(1+5\cdot10^{-5})k\), and all exact damaged-pair list recoloring conclusions of DC2 §3 remain in force. For the pure-active VL return the span changes by at most \(2u\); the same argument in DC2 gives \(P_i,D_i\ge.22n\), the same share ranges, and \((1-\eta/20)b\) and \(.9b\) matching-size lower bounds. All counts and reserve depletion are exact. \(\square\)


\subsection{Issue 4 — independent substitution audit for the aggregate-core branch}\label{src:Aggregate-core-audit}
\textbf{Finding: verified at the stated asymptotic scope.} I found no failed capacity inequality or overlap of edge owners in this join. The concern is legitimate as a request for an explicit substitution check: several instructions in the two input files are \textbf{not} used literally. This supplement states the necessary overrides and gives the recalculation. There is no new finite cutoff or new theorem here. The statement audited is C, not a claim about the entire packing conjecture or the independent branches. The regular-block lemma of VL §§1--4 is an input; its internal proof is not being recertified here.

The three audited inputs are the aggregate-core argument (C), the
argument for mixed active and exceptional guests (M), and linear leaf
allocation (VL). The historical snapshot digests are listed in Appendix~\ref{app:source-concordance}.

\subsubsection{1. Exact interfaces and constants}\label{src-local:Aggregate-core-audit:exact-interfaces-and-constants}

Use VL's \textbf{original} choice of \(\eta=10^{-100},\delta=10^{-140},
\rho=10^{-1000},\theta=\rho^2\), its class bound \(B\), and \(0<\beta\le\rho^2/(B+1)\). Write \(b=2\lfloor\beta n/2\rfloor\). M uses \(\xi=10^{-30}, J=10^{30}, K_0=10^{50},H=10^4\). Choose \(\gamma\) sufficiently small after \(\beta\) as in VL and M; \(T=\lceil4\gamma n\rceil,\ \gamma'=T/n\). Choose the constants \(D_0,\zeta\) for the induced slots after \(\gamma\), and \(0<a<10^{-304}\beta\). Use \(B_*=10^{-302}\beta n,\ \sigma=10^{-4},\
\alpha=(1000D_0)^{-1},\ \delta_*=10^{-12}\). No tuned rescaling or stronger induced-matching estimate is needed.

Here and below all the smallness requirements on \(\epsilon\) are simultaneously attainable. For clarity, in addition to C (lines 124--131) and M (lines 17--20, with \(D=D_0\)), it suffices to take \(\epsilon<10^{-220}a\). The bounds involving \(p\) in C lines 124--131 can be imposed using \(p\le 2\epsilon n\) for all sufficiently large \(n\): the left sides divided by the corresponding power of \(n\) are fixed multiples of \(\epsilon\) plus terms tending to zero. The choice of \(\epsilon\) does not feed back into \(\beta,\gamma,D_0,\zeta\) or \(a\).

\textbf{Overrides.} Only the following instructions are inherited:

\begin{itemize}
\tightlist
\item
  Use the active mergers and bins in M §1, but with C's new active class and giant guests. Use VL §§1--4 on the regular bins remaining after C §1.1. Neither the \(p=0\) exit in M nor the far \(U=\varnothing\) instruction in VL applies to bins containing giants.
\item
  Use VL §6 for \(p=0\); for \(p>0\) use M §§2--4 with C's longer peel, assisted outside site and guard changes. Never use M's small-remainder assignment or its §5.1 starter forests here.
\item
  Use M §5.2 only for safe-pair orientation, \textbf{not} for its bounded-degree forest placement. Defer the opening payments of M §5. C §§4--6 supply both forest placement and the new primary payments. Use the separate palettes of C §7, not one combined donor-degree cap.
\item
  For M §§6--7 use \(B_*\) only as a bound on \textbf{missing interblock degree in \(R\)}. There is no such bound on all incident edges of a high vertex. The only other uses are the specific small losses estimated below.
\end{itemize}

\subsubsection{2. Bins and donors after the giant change}\label{src-local:Aggregate-core-audit:bins-and-donors-after-the-giant-change}

After concatenation of unrestricted guests, at most one is short (size \(\le n/2\)). Move the small-core ones to the active class before the active mergers. Among trees entering a small active merger the quantity \((s-1)^+\) is subadditive on identifying nonleaves (one endpoint for a single edge). At most one transferred short tree contributes an additional \(\gamma n/4\); all others entering this merger have combined excess at most \(cn\), with \(c=\gamma/4\). Thus the new core bound \(\gamma n\) holds. In the alternative active-size hypothesis none of the original active trees enters a small merger. All untransferred unrestricted guests have more than \(\gamma n/4\) nonleaves.

Put \(N=2n+1\), \(A=\) total ordinary edge mass \textbf{excluding giants}, \(p=\lceil A/n\rceil\), \(M_0=N-p\). There are at least \(p\) and at most \(2p+1\) ordinary guests, at most \(2\epsilon n\) giants and \(|D|\le
2\epsilon n\). The total in the \(M_0\) bins is \(Nn-A\), so their mean \(\bar L=n+(pn-A)/M_0\) is \(n\) for \(p=0\) and lies in \([n,n+n/M_0)\) otherwise, always below \(n+1\). There are enough guests to fill the bins since each size is at most \(n\). The prior least load is integral and at most \(n\). The largest final load \(x\) is at most \(2n\); if \(x>n\), its last summand was at most \(x/2\), and the prior load was at most the final minimum. Hence all loads are at least \(n/2\) and their span is at most \(x/2\). Each bin contains at most four guests, since all but at most one size exceed \(n/2\). These are statements about \textbf{all} bins, before any giant bins are removed.

\begin{itemize}
\tightlist
\item
  Far, \(x\le(2-\eta)n\). In each non-giant bin the merger has at most \(4\gamma n\le T\) nonleaves and size in \([n/2,(2-\eta)n]\). At least \(M_0(\eta/8-1/n)/(1+\eta/8)>\eta n/10\) bin loads are \(\le(1+\eta/8)n\) by averaging. Subtract \(|D|\) and the fewer than \(Bb\le\rho^2 n\) exceptions. Whole regular blocks containing those remaining labels have every guest \(\le(1+\eta/4)n\) by class width.
\item
  Near, \(x>(2-\eta)n\). All first guests have size \(>(1-\eta)n\) as the last guest attaining \(x\) exceeded that threshold. Total extra size is below \(\eta M_0 n+n\), hence at most \(2\eta M_0+3\) extras. A large-piled extra (\(\ge .1n\) at a site) is necessarily the sole extra of its bin by the prior least-load bound. Exclude all giant bins first; the remaining paired set \(U_0\) and unpaired extras together give at most twice the extra count in special guests, thus at most \(22\eta M_0+3\) for large \(n\). There are still more than enough non-giant, unpaired first guests for donor blocks. Each has size \(\le n\).
\end{itemize}

Take \(h=|W|\) at the first block multiple at or above \(h_{\min}\), where \(h_{\min}=10^{-200}n\) far, \(10^{-60}n\) near. Since \(b\le\rho^2 n\), \(h\le1.5h_{\min}\) and three disjoint whole-block unions \(Y_1,Y_2,W_D\) may each have size in \([h/10,h/8]\). This leaves \(|W_0|\ge5h/8\). The sets \(P,D,U_0,E,W\) are disjoint, and their combined size \(s\) is at most \(3h_{\min}\) since \(|E|=f\le\rho^2n\), \(p,|D|\le2\epsilon n\) and \(U_0\) is empty far. Consequently \(|R|=N-s=\ell b\) with \(1/\beta\le\ell\le6/\beta\).

\textbf{Resources at the four donor sets.} Home-block payments have used only intrablock edges. Place all nonpivot high vertices (degree \(>an\)) at distinct \(Y=Y_1\cup Y_2\) labels by bipartition, using at most \(2\epsilon n/a<h/20\) positions in total. This guarantees distinct, interblock high-high edges, including if many high vertices occur in one guest. Giant pivot edges to high positions are distinct also. A high vertex has degree \(\le(1-\sigma)n\) even in a giant since any other vertex has degree at most \(n-d_{\rm pivot}+1\).

For the at most \(4|D|\) active partners of giants, the excluded \(W_D\) labels by core degree and weight are at most \(.8|D|+400|D|\): total charges are at most \(8T|D|\) and \(4n|D|\). Placement of one secondary adds at most \(T\) to core degree and \(n/2\) to leaf weight, giving final caps \(11T,.51n\). Within-bin injectivity, avoiding the parent's block and earlier parent edges cost at most \(4T+b+11T\) positions. For a pivot-bin parent their used edges with endpoint in \(W_D\) are bounded by \(4T\) as well; edges to \(Y\) do not interfere. The sum of all these costs is \(<h/20<|W_D|\).

Only \(W_0\) receives VL/M special placements. Let \(F\) count the old special guests outside \(D\). Then \(F=f\) far and \(F\le f+22\eta M_0+3\) near. The first two exclusions cost at most \(F/5+2F/\chi<h/100\), where \(\chi=\eta/100\) far and \(.01\) near. The old ordinary degree, weight and parent exclusions allow \(15T+b+2500\gamma'f+J10^{-100}f<h/100\) positions in addition. The \(p=0\) selected tests lose at most \(.462m\), \(m\le f\). For \(p>0\) the following separates the new charges from M's:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Test on prior donor charge
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Total charge upper bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Extra forbidden donors
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Incidences to \(Z\) sites, cap \(10^{-5}m\) & \(10^{-10}m^2\) & \(10^{-5}m\) \\
Selected child weight, cap \(10^6m\) & \((H+9)m^2\) & \(.011m\) \\
Spread child weight, cap \(1000p\) & \(101p d_s\) & \(.101d_s\) \\
Spread incidences, cap \(10^{-10}d_s\) & \(100\gamma'101p d_s\) & \(<.001d_s\) \\
Guard and center incidences, cap \(10^{-6}q\) & \(100\gamma'3\cdot10^6 q d\) & \(<.001q\) \\
\end{longtable}

Here \(d_s\) is the number of spread guests in the \textbf{factor} when used (\(p/20\le d_s\le m\)), not the number \(d\) of assisted guests. Omit tests on absent layers, and charge a placed donor site for its already specified future neighbors too. The fourth and fifth entries use the smallness of \(\gamma'\); a single insertion adds at most \(101p/K_0\) or \(3\cdot10^6q/K_0\), respectively. This leaves the claimed \(2\cdot10^{-10}d_s\) and \(2\cdot10^{-6}q\) bounds on forbidden targets at such a parent. A donor site with preplaced guard neighbors loses at most another \(2\cdot100\gamma'(10^{10}+1)q<.001q\) choices. This last cost is in addition to the incidence test. Even the sum of all costs is below \(h/10\) since \(q\le9p/8\), \(m\le f\). Thus the donor proof does not require access to the other \(3h/8\).

\subsubsection{3. Exceptional cut, not M's original ordinary path rows}\label{src-local:Aggregate-core-audit:exceptional-cut-not-ms-original-ordinary-path-rows}

If \(p=0\), pay \(K_E\) by VL §6 and skip the assisted and ordinary steps; \textbf{still embed the giants}. If \(p>0\), peel at threshold \(m+p\) to exhaustion, including when \(m<p/8\). Each peeled site can pay its edges to the other remaining exceptional labels and all of \(P\) with distinct heads. In the small remainder put \(C=\) all residual labels and \(Q=P\cup C\). There is no selected layer. In the large remainder \(m\ge p/8\) use M's \(Z\) and take \(Q=P\). Each single or cyclic or factor auxiliary pays for its own group's \(P\) cut exactly by M; the assisted labels \(C\) have not yet paid that cut.

For a large remainder \(m\ge1/(30\gamma')\), since maximum pile is below \(9m\) while total leaf count is at least \(n/2-T\). The M classes and balancing estimates work with the \textbf{actual} auxiliary weights. At a \(Z\) label include up to \(9m\) from a single auxiliary (or the assisted outside site), \(Jp\) from cyclic roles, \(200p\) from a spread label and \(10200m\) selected weight, even though the different auxiliary types need not coexist. Total \(\le10209m+(J+200)p\), a core degree bound of \(100\gamma'(10209m+(J+200)p)<10^{-100}m\) before the temporary stop. Each guest's corresponding selected-plus-auxiliary stock costs at most \((H+18)m+(J+102)p\), as \(3\cdot10^6q<(J+102)p\) on an assisted large-remainder guest with \(q=p\). \textbf{Only} the outside site is assigned to \(Z\) from this auxiliary prefix, not the other \(Q\) sites. All selected and auxiliary sites are from the same independent weight class; this preserves both the heavy pair prohibition and the light cooccurrence test. The outside site counts as an auxiliary for the forbidden tip. At any label the number of heavy guests and the number of \(Z\) labels per heavy guest are at most \(10^{32}m^{.01}\) by the displayed caps. Thus the three-cell losses remain \(O(m^{.03})\) candidates and \(O(m^{1.03})\) weight at a fixed label from injection and cooccurrence. For light insertions the fixed-label donor loss is at most \(10^{-100}m\cdot2\cdot10^6m\). The remaining M §4 estimates for \(L_x,Q_{xy}\) apply: the new guard labels are disjoint from \(Z\), and the \(W_0\) history has the listed bounds deterministically. In particular \(9800m-20m-m>6800m\) per eligible tail compared with any one guest's total contribution to the two incoming cells; Hall therefore still covers \(K_Z\). For spread factors the added \(Q\) contacts are not at spread labels, so they consume no \(d_s\) choices. M §3.2 still has per-insertion loss \(101p/K_0+2\cdot10^{-10}d_s<10^{-8}d_s\) and the fixed-label loss is \(\le20000\gamma'p(101p+1200p)<10^{-8}d_sp\).

Write \(q=|Q|,\ d=|C|\). In the small remainder \(d<p/8\) gives \(d<q/9\); in the large one \(d\le J+p/20<q/9\) when positive, since then \(p>K_0\). Positive \(d\) also implies \(q>K_0\) in the small case, by the average pile. If \(d=0\) skip all guard placements. Otherwise the assisted guest has stock \(\ge .1n\) as in C §2. After its possible one outside placement, each guard/center weight is \(<q\) and at least \(K_0\). Truncation at \(\lfloor q/1000\rfloor\) loses a factor at most 2000. Guards and prefix through effective weight \(1000q\) cost less than \(3\cdot10^6q\) original weight, and there is still enough for the selected layer if needed. At a \(Q\) label all guard loads are counted immediately; admission at \(10^{10}q\) gives final weight at most \((10^{10}+1)q\). Fewer than \(.001q\) positions fail that test.

At step \(i\) with \(i\) earlier systems the extra center exclusions are at most \(2(d-i)+3i\le3d\). Including the charge test, \(2\cdot10^{-6}q\) at the parent, and \(3\cdot10^6q/K_0\) for injection leaves more than \(.65q\) positions. A prior internal degree is at most \(q/3+q/1000+d<.45q\). The two unprocessed guard vertices each have at most \(i\) previous neighbors, so both single and future-pair tests have conditional success probability at least \(.1\) per draw. With smaller guard capacity \(L\le q/1000\), each additional capacity is at most \(L\); the exponential chord gives expected bad-test count at most \(q e^{-60q/L}<L/10\). This is a separate choice per system. For bad singles the two present guards have disjoint past neighborhoods in \(Q\); bad future pairs have fresh edges to both guards. After covering those, a distinct good single is available per guard, center, and outside site, since \(2d+.45q+L/10+2\cdot3\cdot10^6q/K_0+1<q\). For other good tests at least \(3q-q=2q\) compatible capacity is still available, in pieces of size at most \(q/1000\), enough for two distinct centers. Future pair protection persists. Edges to a peeled label outside \(Q\) never compete with these internal edges.

Each system meets every \(Q\) vertex. The residual maximum degree on \(E\cup P\) is at most \(q-1-d=p-1\) small; large it is at most \(p-1+d-d=p-1\) on \(P\), and \(p-1\) on \(C\) after each outside edge. It is zero elsewhere. For \(d=0\) the residue is exactly \(K_P\). Vizing plus equitable swaps gives \(p\) matching rows when \(p>0\). Each has at most \(p\) edges by vertex count; for \(p\ge100\) every row has size at least \FitDisplay{
 \left\lfloor\frac{\binom p2-dq}{p}\right\rfloor
 \ge (1/2-9/64)p-1.5\ge p/3 .
} The lower bound uses only \(dq\le9p^2/64\), not an assumption that each star forest has exactly \(q\) edges.

\subsubsection{4. Low forests, high incidences and protected slots}\label{src-local:Aggregate-core-audit:low-forests-high-incidences-and-protected-slots}

M §5.2 now uses the actual \(t_i\) of the remaining \(R\) blocks: span at most \((1-\eta/2)n\) far, and at most \(\eta n\) near. With \(\ell b=N-s\), its real shares lie in the stated intervals. The independent orientation estimate is unchanged. There are more than \(.53\ell b>1.05n\) available partners per label \textbf{before} damage, and the omitted cycle is off limits. The low placements charge each full vertex degree once at insertion. Thus at most \(4\epsilon n^2/B_*\) labels have prior charge at least \(B_*/2\), and every inserted vertex adds at most \(an<B_*/2\) there. This is a bound on incident edge reuse even when several earlier placements share a host. No high vertex in \(Y\), pivot in \(D\) or slot in \(Q\cup C\) consumes this \textbf{vertex} budget; the other endpoint of its edge in \(R\), if present, does.

A pivot of degree \(d_x>(1-\sigma)n\) has at most \(n-d_x\) nonleaf neighbors. Holding back only its direct leaves leaves fewer than \(2\sigma n\) other vertices besides the pivot. Distinct low images within a whole giant bin therefore cost at most \(8\sigma n\). Embedding each induced low forest parent-first gives at most one earlier low neighbor, even when several high neighbors are prescribed. At a high label \(y\), no other unrestricted guest uses \(y\), and no active home-block placement used a \(y\)--\(R\) or \(y\)--\((E\cup P)\) edge. Injectivity within the current guest suffices for all its high incidences. At a pivot in \(D\), distinct low images across the bin likewise suffice. At this stage no active external payment has occurred at these labels.

For ordinary guests, remove vertices of degree above \(D_0\), at most \(2n/D_0\). At most that many additional original nonleaves are isolated: each would have two removed neighbors and their incidence subgraph is acyclic. Thus at least \((\gamma/4-4/D_0)n\) vertices remain of positive degree. Taking \(D_0\ge64/\gamma\) gives at least \(3\gamma n/32\) edges. Greedy deletion of both endpoint neighborhoods per slot costs at most \(2(D_0+1)D_0\) edges, sufficient for a fixed \(\zeta n>p\). The selected endpoints have degree \(\le D_0<an\). The \(p\) rows go to different ordinary guests; any others take empty rows. An endpoint label occurs at most once per row, hence its entire ordinary incident degree is \(\le D_0p\). The only possible earlier \(R\) contacts at such a label are ordinary contacts, not a giant's: giants use just \(D,Y,R\). High-slot edges are fresh by the private high labels, and no slot-slot edge other than the row itself is required because the slots form an induced matching.

Reserve at most \(2p+1\) private \(R\) labels in advance, unused by all low forest placements except the appropriate anchor, including when a row is empty. For any future private label previous interblock and crossing edges are absent; home-block edges are irrelevant. Let \(T_y\) be the previously used low neighbors of row label \(y\). Then \(|T_y|\le D_0p\) and \(\sum_y |T_y|\le2D_0p^2\). Excluding all images in more than \(\alpha p\) such sets costs at most \(2D_0p/\alpha\) labels; when \(p\le n^{1/3}\) excluding their entire union costs \(\le2D_0n^{2/3}=o(n)\). A non-anchor choice with a low parent thus has at least \FitDisplay{
  1.05n-n-B_*-4\epsilon n^2/B_*-(2p+1)-2D_0p/\alpha-o(n)>.03n
} positions. This estimate does not subtract charges or palettes at high labels a second time.

Orient both matchings arbitrarily. Every slot misses at most \(2D_0\alpha p=.002p\) row edges, and none if \(p\le n^{1/3}\). Let \(r_0\) be row size and \(h_0\) the largest number of low contacts with slots at any one vertex. Empty rows or \(h_0=0\) need no further test. An anchor attaining \(h_0\) touches \(h_0\le r_0\) distinct slots by acyclicity. Every other low vertex touches at most one endpoint in this set of slots, as two would close a cycle through the anchor or within the same slot.

For a fixed \(y\), the weighted contacts mapped into \(T_y\) excluding the anchor have conditional means totaling at most \(2D_0p\cdot D_0p/(.03n)\le\delta_*p\) without any independence assumption. For \(h_0\le100\log n\) the chord estimate in C §5.1 beats the union over at most \(2p\) endpoints when \(p>n^{1/3}\). Otherwise variance of the centered sum is at most \(h_0\delta_*p\). The probability for one endpoint of exceeding \(.02p\) is below \(10^{-7}h_0/p\), so by Markov the probability of at least \(h_0/10\) bad edges is below \(2\cdot10^{-6}\). On the anchor slots the individual weights are at most one and the mean sum at most \(\delta_* h_0\), giving an additional failure bound \(2p e^{-.099h_0}<.01\). A successful realization exists per guest. Bad edges can now use distinct slots among their at least \(.8h_0\) compatible anchor slots. The rest form balanced sides of size \(r'\ge.9r_0\ge .3p\) with at most \(.04p\) missing per vertex; minimum degree greater than half gives Hall. This uses the lower row bound only where \(p>n^{1/3}>100\).

\subsubsection{5. Primary head capacities and actual palette losses}\label{src-local:Aggregate-core-audit:primary-head-capacities-and-actual-palette-losses}

Use the \textbf{original} bin loads \(L_x\) including every giant and every active partner. For \(j\) labels the sum is at most \(j\bar L+j(M_0-j)n/M_0\) by averaging differences. Thus for the head slots \(2n-L_x\) the sum is at least \(j^2 n/N\) when \(p=0\), at least \(j(j-1)n/M_0\) when \(p>0\). The first is \(\ge\binom j2\) since \(j\le N=2n+1\); the second is so since \(M_0\le2n\). This is exactly Hall for assigning a head slot to each edge of \(K_U\), \(U=D\cup U_0\). No prior placement used an edge of this clique.

At \(x\in D\) let \(k_x\) count all designated secondary or high images in \(W_D\cup Y\) from this bin, not only neighbors of \(x\). These are distinct. Orient the guest trees away from their primary vertices. The \(k_x\) parent edges are distinct: if at the primary they are among skipped edges; otherwise they never count at the primary. In particular a giant's high vertex with parent in \(R\) does not create a missing credit. One giant has more than \((1-2\sigma)n>s\) direct leaves for the required \(s-1-k_x-\deg^-(x)\) payments inside \(S\). Every head is outside the paying guest's previous images. The number of primary edges into \(R\), \textbf{including previously used pivot edges}, is at most \FitDisplay{
       L_x-k_x-(s-1-k_x-\deg^-(x))\le N-s=|R|.
} For \(x\in U_0\) the same calculation applies with the large-piled extra supplying the leaves and \(k_x\) the joint secondary count of the pair.

Delete the already used pivot heads at \(x\) in \(R\) from the palette once and subtract their number from this total once. There are at most \(8\sigma n\) of them. Each active primary allows the entire remaining palette. A single giant forbids at most another \(2\sigma n\) images and so has a list larger than \(n\). Two giants' additional forbidden sets are disjoint by the bin-wide placement rule, making the union the entire remaining palette. These are all Hall cases, including a bin containing several giants and a load of \(2n\). At \(U_0\) no prior \(R\) exclusions occur.

Assign unused internal \(S\) edges to donor endpoints only \textbf{now}. An edge with two donor endpoints is between different home blocks. For each possible head outside the block use one separate perfect matching from the donor reserve, spending just the required entries. At most \(s\) matchings are designated, and none of those block guests previously used an external head. All \(S\) edges with neither endpoint a donor have already been paid.

For heads in \(R\) the true palette ledger is:

\begin{itemize}
\tightlist
\item
  At \(Y\) a donor tail has lost at most \((1-\sigma)n\) colors to its unique high occupant. Thus its list exceeds \((1+\sigma/2)n\), whereas the demand maximum on \textbf{both} donor sides is at most \((1+\delta)(1+\eta/4)n\).
\item
  At \(W_D\) active secondary demands have maximum \(.51n\) per tail. Color guests of outstanding degree \(\le.9n\) first: lists have size at least \(|R|-n>.99n\). For larger demands at most \(.1n\) guest primary heads and \(.51n\) used colors at that tail are excluded, leaving more than \(n\) choices. The donor block guests have at least \(|R|-.51n\) afterward.
\item
  At \(W_0\) and original special tails, \(Q\cup C\) alone loses ordinary colors to \(R\), at most \(D_0p<B_*\) each. (Here \(C\) denotes assisted labels.) Demand from a \(Q\) label is at most \((10^{10}+1)q\); in the larger case the occupied \(C\subset Z\) labels are covered by the \(10209m+(J+200)p\) cap. These are \(\ll.01n\). With no ordinary guests use VL's \(25m\) instead. Far, the \(W_0\) combined bound is \((1+\delta)(1+\eta/4)n+(1-\eta/2+\eta/100)n
  <(2-.23\eta)n<|R|-B_*\); the other tail and guest degrees are smaller. Near, use the two-stage \(.9n\) split above, allowing the additional \(B_*\) loss. A peeled label belongs to one special guest only and has no prior special colors at its tail when that guest is processed. The \(W_0\) donor lists finally have size at least \(|R|-.51n\).
\end{itemize}

Each use is Galvin on a bipartite demand multigraph with the indicated lists. The \(Y,W_D,W_0\) donor blocks are whole disjoint blocks, and no special guest has remaining demands in more than one of these three steps. Removing a color for a \emph{tail} does not forbid all other guests or blocks from using that label as a head.

\subsubsection{6. Final edge ownership and damaged block accounting}\label{src-local:Aggregate-core-audit:final-edge-ownership-and-damaged-block-accounting}

The order matters. The following covers the entire host exactly once; in each line residual means \textbf{after} earlier lines.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each regular block, in either \(W\) or \(R\), uses its intrablock edges only for its own VL core and internal payments.
\item
  In \(S\), the high, partner and original special placements, peels, assisted stars and ordinary slots occupy distinct edges. The terminal sets are as in §3: in particular \(P,C\) is not assigned again via M's old path rows. The only remaining edges not touching a donor involve \(U\) and are paid by the primary orientation and primary leaves. The other residual \(S\) edges are the donor task.
\item
  In the \(R,S\) cut the low forests, primary payments and special and donor lists have already charged their edges. Pay only the remaining pairs at \(R\) using one reserve matching per possible \(S\) head in each \(R\) block. The guests doing these payments are disjoint from the unrestricted guests and were previously confined to their home blocks.
\item
  Among pairs of distinct \(R\) blocks the \textbf{only} prior use consists of low-low forest edges of unrestricted guests. Those are on safe pairs, omit the cycle, and have maximum degree at most \(B_*\). Neither \(Y\) nor a pivot is in \(R\). There are at most \(bB_*\) incident deletions per block and at most \(B_*\) forbidden entries at any tail or head of any one pair.
\end{enumerate}

Since every payment consumes one distinct guest edge and one distinct host edge, the outstanding total equals the undamaged remainder of the interblock graph by the initial \(Nn\) equality. Thus after preliminary charges \(B_{ij}=bv_{ij}-r_{ij}\) to the first side and \(B_{ji}=bv_{ji}\) to the second, the discrepancy summed over blocks is exactly \(\ell b^2\) (the untouched cycle). Cyclic residue correction is valid. It spends at most \(2b\) further reserve matchings per block, separate from the at most \(s\) at the previous step. Unused entries of a partially spent matching remain demand, not an intact matching in the reserve. At least \(\lfloor.65t_i\rfloor-s-2b\ge .64t_i\) whole matchings remain.

For the actual far mean \(\bar t\) over \(R\) blocks, at most \(s\) of the original \(M_0\) labels have been omitted and no remaining bin was split, giving \(|\bar t-n|\le1+2ns/|R|\). Near only the first guests enter these blocks, all of sizes \((1-\eta)n\) to \(n\). Thus on the complete block graph the real row sum \((\ell-1)b/2+t_i-\bar t\) differs from \(t_i\) after dropping two cycle neighbors by at most \(10^{-190}n\) far, \(10^{-53}n\) near. Including row-orientation error \(10^{-4}\eta n\), rounding \(\ell/2\), missing-edge charge \(B_*\) and demand discrepancy \(\delta t_i+s+2b\) gives respective errors below \(.001\eta n\) and \(10^{-45}n\). For a cut of smaller size \(j\), at least \(j(\ell/2-2)\) edges remain in the block graph; capacities \(\lfloor.005\eta b\rfloor\) far and \(\lfloor10^{-40}b\rfloor\) near more than cover these errors. The sum of required integer corrections is zero. Netting the two directions preserves each pair's complementary shares.

Consequently M §7's second reserve use is at most \(.56t_i+.011n\le.59t_i\); the \(bP_i\) first payments have \(P_i\ge.19n\) since \(t_i\ge n/2\). The maximum-degree excess over \(P_i\) is at most \(2(\delta t_i+s+2b)\), below \(10^{-130}n\) far and \(10^{-50}n\) near. Equitable chunks of length \(bk\) then meet at most \(2+k/(1-10^{-128})\) far or \(2+k/(1-10^{-48})\) near matchings. This is below \(b\) and at most \((1+10^{-6})k\) as \(k\ge(\eta/6)b\) far or \(.43b\) near. On a damaged pair \(k\le.49b\), missing degrees are at most \(B_*<10^{-300}b\), and the prescribed first counts \(\deg_{\rm pair}(y)-k_{ji}\) differ from \(k=k_{ij}-r_{ij}/b\) by at most \(B_*\). This is strictly inside both list and count tolerances of M §6. For completeness, the recoloring argument's two bounds on the unreachable colors are \(.019k\le |B'|\) and \(|B'|\le250\cdot10^{-6}k\), incompatible. A reverse path of changes cannot create a conflict: its new color has only lost an edge since the availability check. Undamaged pairs use equitable coloring directly.

Each second tail then has precisely its own integer second share left in that pair. Summing these gives a list of size \(D_i\) for each such tail; its \(D_i\)-regular demand is colored by Galvin, using every remaining edge. First, second, cycle, external \(S\) and home-block heads have disjoint target sets for each block guest. This is the necessary distinction between \textbf{guest} injectivity and \textbf{host-edge} uniqueness.

\textbf{Conclusion.} The substituted resources suffice also at \(p=0\) with giants, at empty or very small remainders, at a bin of load \(2n\), and with a single ordinary guest having many high vertices. The asymptotic argument needs no new mathematical premise for issue 4, conditional on the stated VL block input. The explanation above can be kept as an audit supplement rather than changing any frozen source.


\section{Shared placement, exposure and matching estimates}

\subsection{Shared atom preparation and bulk allocation}\label{src:Atom-bulk}
\textbf{Purpose.} Place the hubs, skeletons, anchors and bounded atoms once, with a physical edge ledger and a separate guest-slot ledger. A terminal strategy specifies which edges and positions to withhold before this allocation. This file does not assert that the indicated terminal strategy can be completed.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Steps
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Common part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Terminal choices
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
§1 & Batching and the old/new anchor and link-forest decomposition. & The first paragraph gives the S padding rule; P pads with paths and carries designated subpaths through the mergers. \\
§§2--3 & Apply the \hyperref[src:Joint-pins]{joint pin law}, separate the resource colors, and specify the exact protection and vacancy intensities. & The displayed terminal leaves, joint edge laws and reserve probabilities are the S choices. In P use the modified laws, protections and degree targets in \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} §§1--4. \\
§§3a--7 & Simultaneous averaging, anchor trials, fractional atom placements, incidence and resource estimates, matching and backup. & The estimates (G)--(H) are written for the displayed S law. The corresponding P remainder and marked-slot tests are verified in \emph{Density Corrections for the Path Reservoir}; S's leaf count or physical law is not assumed there. \\
\end{longtable}

The \hyperref[src:Exposure-and-errors]{exposure and error proof} supplies the detailed adaptive and fixed-array estimates for §§3a--6, including constants uniform before choosing the atom-size bound \(K\). Use \hyperref[src:Potential-nibble]{Matching with Tracked Potentials} for the ordinary matching in §7. This is the asymptotic construction. The \hyperref[src:Atom-random-cutoff]{quantitative exposure supplement} explicitly replaces selected separator, hub and matching parameters and does not change the anchor ordering or the terminal handoff. The case proofs are \hyperref[src:Atoms]{distinct leaf parents} and \hyperref[src:Path-tilt]{bare paths}.

\subsubsection{1. Decomposition into atoms}\label{src-local:Atom-bulk:decomposition-into-atoms}

Pad to equality with subdivided stars (one possible short arm), up to \(n\) edges apiece. Set aside trivial guests. Combine one-edge guests in pairs into paths of length two, leaving at most one singleton edge. Each pair contributes one distinct parent instead of its original four, so we retain at least one quarter of the original parent count, ignoring at most two vertices of a singleton edge. Greedily group guests into batches of total size at most \(n\) edges, until no two batches can be combined. In each batch identify a chosen leaf from each guest with one common vertex, still a tree. A tree with at least two edges loses at most one distinct leaf parent, and if there was only one it was a star with at least one leaf remaining. Hence merging preserves at least half of this retained count, leaving at least \(\theta nN/10\) distinct parents for large \(N\). At most \(2N\) batches remain because each pair exceeds \(n\) edges. Unmerge at the end.

Fix \(\delta=\theta/100\). For small positive constants \(\eta\) and a sufficiently large fixed integer \(K\) chosen after \(\eta\), put \(T=N/\log^{10}N\).

\textbf{Old anchors.} In a guest \(i\), choose a threshold \(T_i\) in the dyadic list \(T,T/2,\ldots,T/2^{J}\), with \(J\) fixed sufficiently large in terms of \(K,\eta\), so the vertices of degree \(>T_i\), called hubs and denoted \(H_i\), satisfy \FitDisplay{
                        |H_i|T_i \le \eta N/(1000K^2).
} Indeed each degree contributes less than twice itself to the sum over all thresholds of the left side. In particular \(|H_i|=\log^{O(1)}N\). Join the hubs by their minimal subtree (empty or a singleton when appropriate). Mark the hubs and branching points of this subtree. Include in \(B_i\) all marks and, on segments between consecutive marks, the entire segment if its length is at most \(4K+2\), otherwise just the first neighbor of each endpoint in addition to the endpoints. Thus \(|B_i|\le 20K|H_i|\). The other neighbors of each hub \(h\) are called its free pins, numbering \(w_h\). They lie in distinct pendant branches, each attached only at that hub. We have \FitDisplay{
 w_h\ge T_i/2,\quad w_h\le n,\quad
 |B_i|K T_i\le \eta N.
 \qquad\text{(1)}
} The first bound uses that the hull has polylogarithmically many branches. Call the nonhub vertices of \(B_i\) and all free pins old anchors. Remove \(B_i\) and the free pins. Each remaining component touches zero, one or two old anchors; in the third case both belong to \(B_i\) and are at distance greater than \(4K\). This follows from the hull construction and uniqueness of paths. All remaining guest vertices, including anchors but excluding hubs, have degree at most \(T_i\).

\textbf{New anchors.} In the remaining components of guest \(i\) mark vertices so all unmarked pieces have at most \(K\) vertices, using at most \((n+1)/(K+1)\) marks: working upward in each rooted component, charge a vertex and its remaining descending portion to a mark at that vertex whenever the portion including it exceeds \(K\), removing that portion from the upward calculation. Add all vertices of original degree greater than \(L_i\), where \(L_i\) is dyadic in \([K^{1/4},K^{1/2}]\) chosen so their number times \(L_i\) is at most \(\eta N/10\). The same dyadic averaging works for sufficiently large fixed \(K\). In each original remaining component take the minimal subtree spanning the marks and the at most two attached old anchors, including the attachment edges when relevant; add all branching vertices of this subtree. At most the number of prior marks in that component can be added, by the leaf bound. The new marks together are called new anchors. Their number \(a_i\) satisfies \FitDisplay{
              a_iL_i\le \eta N.
 \qquad\text{(2)}
} Unmarked connected pieces are called atoms. Each has at most \(K\) vertices, their original degrees are at most \(L_i\), and each atom has at most two incident edges to anchors. In fact three attachments would require an unmarked branching vertex on the connecting subtree. There is no atom directly joining two old anchors by their distance bound.

In each component, represent adjacency of two anchors, or their connection through a two-attachment atom, by a link. The first kind is a \textbf{direct} link and the second a \textbf{bridge}. These form a tree on the anchors if any, by contraction in the original tree, with at most \(2a_i\) links over the guest: a component with two old anchors must contain at least one new one, and a component with no new one has no links. Orient outward from the old anchor if there is one, or from an arbitrary new one when no old one is present. With two old anchors, orient the link path inward to a single new anchor of our choice on it, all side branches outward. This gives an order of new anchors in which each has at most one earlier link except possibly that single meeting anchor per two-old component. The number of such meeting anchors is at most \(|B_i|\), since distinct double-attachment components correspond to distinct edges in a forest on \(B_i\). Call original nonhub \(B_i\)-vertices and meeting anchors \textbf{exceptional}, not free pins. Every link has a later new endpoint. For each attached atom, the sole or earlier attached anchor is primary and its edge the primary edge; if there is another it is secondary. A two-anchor atom has one secondary edge, whose endpoint in the atom we call a special position. An unattached atom needs no anchor.

\subsubsection{2. Joint edge law and reserves}\label{src-local:Atom-bulk:joint-edge-law-and-reserves}

Select one terminal leaf at each of at least \(\delta nN\) distinct parents, all of which are either free pins or ordinary atom positions. Discard candidates at hubs, skeleton vertices and new anchors: by (1)--(2) this loses only \(O(\eta N^2)+o(N^2)\). In two-vertex guests choose only one leaf. Leaf vertices are not separators (root the pruning at a nonleaf whenever such a choice exists), nor skeleton or pin vertices when their parent is eligible. Remove selected leaves from the atoms without changing the anchor system; ignore empty atoms. Write \(\lambda nN\) for the number selected.

Place hubs exactly by {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]} §1 with piles \(w_h\) and parameter \(\delta\). Its sorted-load proof and incidence graph \(\mathcal Q\) apply with `polylogarithmic' in place of \(O(\log N)\), since \(w_h\ge T/2^{J+1}\). Write \(x(h)\) for the image of a hub, \(t_y\) for normalized host loads, and \FitDisplay{
 \tau=\sum_h w_h/(nN),\qquad S=1-\tau\ge\lambda,\qquad J^*(y,z)=r(y,z)/S.
} Use its \(O_h,J_h,L_h\) for each hub; use \(O_0,J_0,L_0\) from its nonhub law for all new or nonhub skeleton anchors. The same exceptional-guest restriction applies. We may skip all exceptional guests when choosing terminal leaves; this costs only \(N^{1+o(1)}\), so still choose at least \(\delta nN\). For ordinary roles in exceptional guests, restrict an exceptional hub's alternating law to ordinary hosts, renormalizing each row at cost \(1+o(1)\). All actual marginals are then bounded above by \(2-\kappa\) and all transition densities are bounded by \(C\) for fixed \(\kappa,C>0\) depending on \(\delta\) only.

The ideal unconditional law of a primary anchor is its \(O_g\) density above, with \(g=h\) at a free pin and \(g=0\) otherwise. Down each atom starting with that anchor, alternate the transition densities \FitDisplay{
                 J_g(y,z)/O_g(y),\qquad J_g(y,z)/L_g(z)
} (the second in reverse). Multiply densities by \(1/N\) for point probabilities; children are conditionally independent. Ignore secondary edges here. An unattached atom starts at a root of density \(O_0\). Every position has density \(O_g\) or \(L_g\), every ordinary edge (internal or primary) and terminal leaf edge has symmetrized density \(J^*\). An exceptional guest may fail this on exceptional hosts only; throughout host-pair pressure estimates, exceptional guests cost \(o(1)\) in aggregate. Conditional on a primary image, any \(j\le3\) specified ordinary positions have point probabilities at most \((C/N)^j\) by exposing parent first. The constants here do not depend on \(K\).

For each guest \(i\) set \(A_{hy}=w_hO_h(y)/N,\ B_i^*(y)=\sum_{v\text{ terminal}}\pi_v(y)\), and \(F_i(y)=\sum_{v\text{ ordinary}}\pi_v(y)\), where \(\pi_v\) denotes ideal point probability and `ordinary' here means positions left in atoms. Then \FitDisplay{
         \sum_{h\in i}A_{hy}+B_i^*(y)+F_i(y) \le 1-\kappa/3
} at allowed slots. Let \(M\) be the number of ordinary edges. Since only skeleton edges, direct links and secondary edges are otherwise uncounted, (1)--(2) give \FitDisplay{
                M/(nN)=S-\lambda+O(\eta)+o(1).
} Thus with small \(\epsilon\ll\delta,\kappa\), prescribe \textbf{normal} and \textbf{terminal} site and physical probabilities respectively by \FitDisplay{
     F_i(y)+\kappa/20,\quad B_i^*(y)+\kappa/20;\qquad
     (S-\lambda+\epsilon)J^*(y,z),\quad(\lambda-2\epsilon)J^*(y,z).
} Ordinary resource usage must leave approximately the terminal physical graph per row, while terminal slots are reserved independently of actual subsequent vacancies. Tiny fixed further colors provide direct links, secondary edges, backup and new anchor positions.

\subsubsection{3. Precision convention; exposing old anchors and colors}\label{src-local:Atom-bulk:precision-convention-exposing-old-anchors-and-colors}

Write \(C_\delta\) for constants depending only on the fixed terminal margin. Choose a positive protection probability \(\chi\) smaller than a tenth of the minimum possible terminal color probabilities in §2 when \(\epsilon\le\delta/10\), and small enough for the pin matching. The final terminal intersection margins will depend just on \(\delta,\chi\). Choose \(\epsilon\) small enough for the terminal completion with those margins (S uses \hyperref[src:Binary-terminal]{Binary Leaf Completion}); then choose a tiny color probability \(\sigma\ll\epsilon,\kappa\), then a cap fraction \(\zeta\ll\sigma\), then \(\eta\ll\zeta\), then \(K\) as in §1. A \textbf{small error} in §§3--7, in normalized units, means \FitDisplay{
               O_{\delta,\chi,\epsilon,\sigma}
                      (\sqrt\zeta+\eta/\zeta)+o(1).
} Its displayed constant is independent of \(K\). We take these errors smaller than any fixed required tolerance depending on \(\delta,\chi,\epsilon,\sigma\). In \(o(1)\) terms all parameters can be fixed. In particular bounded products of \(O(K)\) factors are used to obtain \(o(1)\) errors, not to multiply any positive error incurred before the choice of \(K\).

\textbf{Geometry.} Use \(H=\lceil(\log\log N)^8\rceil\) as in {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]}. For convenience `far' means \(\mathcal Q\)-distance greater than \(10H\). Every fixed multiple of \(H\) has balls of size \(N^{o(1)}\). Place the nonhub skeleton vertices as in §3 there (with the distance lower bounds multiplied by 20 and the multiplicity cap replaced by \(\log^{20} N\)). The same estimates hold: the cap excludes \(o(N)\) choices by (1); all remaining prohibitions exclude \(N^{o(1)}\), and for any fixed host at most \(N^{o(1)}\) steps exclude it before a cap hit. The trial probabilities are \(O_\delta(1/N)\); an exponential moment bound shows there is no cap hit with high probability. Ordinary skeleton vertices are thus far from their own guest and each other, and have polylogarithmic multiplicity per host. Their total \textbf{degree times \(K\)} at any given host is \(O_\delta(\eta N)+o(N)\): apply the same one-vertex martingale as {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]} §3 to these weights, using (1), maximum \(KT\), total weight \(O(\eta N^2)\), and conditional expected sum \(O_\delta(\eta N)\). Throughout, for nonnegative summands bounded by \(b\) with total conditional expectation \(O(N)\), the centered martingale has conditional variance sum \(O(bN)\), so deviations of any fixed positive multiple of \(N\) beat polynomial union bounds when \(b=O_K(N/\log^{10}N)\). This remains true for deterministic signed coefficients of absolute value bounded by a fixed constant.

Call a guest position \((i,y)\) admissible if \(y\) is far from \(i\), outside its skeleton and not in the exceptional hosts for an exceptional guest. A physical pair is admissible if far, outside the skeleton edges, and not a pair of hosts carrying hubs of exceptional guests. Each fixed host or guest loses only \(N^{o(1)}\) partners. We use these restrictions in the following sense: pin choices need their slot admissible and their edge unused, \textbf{not} physical admissibility. For a physical pair at distance between \(10H\) and \(10H+2\), the pin weights might be lower than predicted, which only helps. When using exact means for pin occupancy, omit all partners at distance \(\le 20H\). We place colored resources only at admissible pairs and slots. In all placements we also exclude any label whose use by this guest is already prescribed by its skeleton.

\textbf{Pin choices.} Independently protect each admissible slot and physical pair with probability \(\chi\); protected resources are kept for the terminal colors. Run {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]} §§4--5 with inflation \(1+\eta\) and power-of-two denominator the first one at least \(\log^{40}N\). Give even pairs not admissible for colors independent protection bits for this matching. The loads at individual resources have a uniform margin by the argument there, so protection is affordable. The matching estimates there hold: the number of hubs per guest or site is polylogarithmic, \(w_h\ge N/\log^{11}N\) eventually, the number of merge levels remains \(O(\log\log N)\), and all light-test and relative rounding errors tend to zero. Write \(I_h(u)\) for the chosen entries, and \(W_h=\sum_u I_h(u)=(1+\eta+o(1))w_h\), simultaneously. We retain \textbf{all} the chosen slots and physical pairs as unavailable for coloring, and later inject the \(w_h\) actual pins uniformly among those \(W_h\) entries, independently across hubs. Surplus pairs are unused by this step; they will be available in the final remainder.

\textbf{Colors.} At an admissible resource \(e\), let \FitDisplay{
         v_e=1-(1+\eta)\!\sum_{\text{eligible pin entries at }e} A_{hu}.
} The unconditional vacancy probability is \(v_e+o(1)\) uniformly, by the conditional merge estimate and averaging protections. At an admissible physical pair this value is at least \(r(y,z)-O_\delta(\eta)-o(1)\), and at an admissible slot it is at least \(1-\sum_{h\in i}A_{hy}-O(\eta)\). Thus besides the normal and terminal probabilities of §2 we can afford the following probabilities \(\sigma\) each: * at a physical pair, direct, secondary and backup; * at a slot, shadow and backup.

At a protected admissible resource use its terminal color. At any other vacant admissible resource divide each desired probability by \(v_e-\chi\), first subtracting \(\chi\) from the terminal numerator. Independently use these probabilities with any slack left uncolored. All resulting probabilities are the stated ones up to \(o(1)\). Write \(R^0_{yz},M_i(z)\) for the terminal physical and slot indicators, zero where not admissible. For other colors write the following letters for \textbf{indicators divided by prescribed probabilities}: \FitDisplay{
     E(y,z),D(y,z),C(y,z),P(y,z)
       \quad\text{(normal, direct, secondary, backup)},\qquad
     G_i(y),U_i(y),V_i(y)
       \quad\text{(normal, shadow, backup)} .
} They are zero where not admissible. Define also \(I_h(u)/[(1+\eta)A_{hu}]\) at permissible pin entries. These are the normalized tags; only the pin tags can exceed a fixed constant, and they are polylogarithmically bounded.

\paragraph{3a. Simultaneous averaging rule}\label{src-local:Atom-bulk:a.-simultaneous-averaging-rule}

We record precisely how we use these tags. A tag at a resource has its unordered pair of labels as address (\(\{i,u\}\) for a pin tag). Two addresses are separated when their distance, minimum sum over the two coordinate matchings in \(\mathcal Q\), exceeds \(2H\). At a fixed bounded number of pairwise separated admissible addresses the expectation of a product of normalized tags is \(1+o(1)\), uniformly. Conditional on protections, {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]} §4 gives independence of local merges at these distances even for an initial edge coloring chosen using all protections. In conditional expectations replace the chosen-entry indicator by its rounded conditional weight up to a uniform relative \(o(1)\), and a vacancy by one minus the sum, to additive \(o(1)\). After normalization even the conditional pin intensity is bounded, uniformly, by dividing by \((1+\eta)A_{hu}\). Color coins are independent. The remaining intensity polynomials use only the protection bits at the resource and its incident choices, disjoint at separated addresses; hence averaging protections gives the assertion. One may include raw terminal colors (giving their prescribed means), or the original protection bits. In particular an original slot-protection test away from \(u\) can be multiplied into a pin tag at \((i,u)\), or a normal slot tag there, even if not separated: its bit is not used in that conditional intensity, which uses only that slot and physical pairs. This last assertion concerns a protection bit, not the final vacancy.

The following averaging convention will be used simultaneously for polynomially many fixed arrays. Suppose a sum has \(O(N^d\log^{O(1)}N)\) terms of size \(N^{-d+o(1)}\), \(d\ge1\) fixed. Each term is a product as above times a fixed coefficient of size \(O(N^{-d}\log^{O(1)}N)\), with total absolute coefficient sum \(O_K(1)\). Suppose each address is used in at most \(N^{d-1+o(1)}\) terms. Then replacing every term by its prescribed product of means incurs \(o(1)\) error in the sum, with superpolynomially high probability. Indeed condition on protections at the merge stage, and separately average the conditional-intensity replacements over protections. At either stage the dependency graph has maximum degree \(N^{d-1+o(1)}\) by locality. A proper coloring into \(r\le N^{d-1+o(1)}\) independent classes gives the bounded-sum estimate \(2\exp[-2s^2/(r\sum b_j^2)]\) at deviation \(s\), where \(b_j\) are term range lengths: apply Hölder to the exponential moment over the \(r\) classes and Hoeffding inside each. Here the denominator is \(N^{-1+o(1)}\); take \(s=N^{-1/5}\). All coefficient arrays are fixed after placing the skeleton, prior to protections. This proof also allows omission of \(N^{d-1+o(1)}\) terms of the indicated size. In sums over guest labels, repeated tags at a fixed nonhub skeleton image occur at most polylogarithmically often.

\subsubsection{4. New anchors, and control of exclusions}\label{src-local:Atom-bulk:new-anchors-and-control-of-exclusions}

Choose the locations of the actual free pins by the independent uniform injections of §3. At each new anchor \(a\) of guest \(i\), in the order of §1, sample a location \(u\) proportionally to \FitDisplay{
                  O_0(u) U_i(u)\prod_{v\in P(a)}D(v,u),                 \qquad\text{(A)}
} where \(P(a)\) is the set of images of earlier \textbf{direct} neighbors. Also require:

\begin{itemize}
\tightlist
\item
  \(u\) far from \(i\), the nonhub skeleton vertices of \(i\), earlier linked anchors of \(a\), and the earlier direct neighbors of those earlier linked anchors; no reuse of a location in this guest.
\item
  No already used direct edge, and no repetition of any pair of linked images beyond \(T\) occurrences (use floor for the cap). For a meeting anchor of a two-old component, choose it to be the first new anchor on the linking path from one end. Its two earlier neighbors are thus far apart: one is an old nonhub skeleton image, and the other a new anchor or the other old skeleton image.
\item
  Do not use a host already charged at least \(\zeta N\) for link degrees and new-anchor occurrences. Charge a new anchor by one plus its link degree; for each old anchor charge only its link degree. These are degrees in the link forest, not original tree degrees.
\end{itemize}

The charge totals over guest \(i\) are \(O(\eta N)\); the maximum per anchor is at most \(T+1\). The old skeleton charge is bounded by §3. For free pins, more generally, let \(b_a\ge0\) be deterministic weights with total \(O(N)\) in each guest and \(O(N^2)\) overall. The conditional mean weight at any host \(u\), after the matches but before actual free pins are assigned, is \FitDisplay{
              \sum_h I_h(u) \Big(\sum_{a\in h} b_a\Big)/W_h
       =      \sum_h O_h(u)\Big(\sum_{a\in h} b_a\Big)/N +o(N).           \qquad\text{(B)}
} Here and below \(a\in h\) denotes a free pin at that hub. The replacement uses §3a with variable guest, observing that the conditional coefficient per hub divided by \(N\) is \(O(\log^{11}N/N)\); only \(N^{o(1)}\) hub entries at \(u\) are forbidden. Different hub contributions at this host are conditionally independent. In the case of link weights the mean is \(O_\delta(\eta N)+o(N)\), and the bound \(T\) per contribution gives high probability of not exceeding \(\zeta N/4\) at any host. Formula (B) is also valid with bounded deterministic coefficients and an extra normal slot tag \(G_i(z)\) for \(z\) far from \(u\), interpreted on the right as replaced by one, by the same averaging rule.

At the sampling step (A) the unrestricted weight sum divided by \(N\) is \(1+o(1)\), uniformly by §3a with variable \(u\), since \(i\) and the at most two members of \(P(a)\) are pairwise far. They remain so in the meeting case by the choice just made. Only \(N^{o(1)}\) labels are lost to distance or to the link multiplicity cap at an earlier endpoint (which has \(O(N)\) charges at worst). Old occupied slots are already unavailable for the shadow color. Prior new positions exclude \(O(\eta N)\); prior incident direct edges at the earlier hosts exclude \(O(\zeta N)\), and total charges exclude \(O(\eta N/\zeta)\) saturated labels. These bounds use that any one last increase of a charge is \(o(N)\). Thus the denominator divided by \(N\) has small error from one, uniformly over the process. The probability of any particular location is at most \(C_{\delta,\sigma}/N\). By the martingale bound of §3 the new charges are in fact \(O_{\delta,\sigma}(\eta N)+o(N)\) per host with high probability, so no cap is hit. Equally, the sum of \(K\) times original degrees at new meeting anchors placed at any particular host is \(O_{\delta,\sigma}(\eta N)+o(N)\) by (1) and the bound on the number of meetings.

\paragraph{4a. Two uniform controls}\label{src-local:Atom-bulk:a.-two-uniform-controls}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For any of a fixed finite list of deterministic weight arrays \(b_a\ge0\) on anchors (including nonhub skeleton vertices), of total at most \(C N\) in each guest for an absolute \(C\), every set \(Y\) of at most \(10\zeta N\) hosts captures at most \(O_{\delta,\sigma,C}(\sqrt\zeta N^2)\) weight. For new anchors and old nonhub skeleton vertices conditional hit probability is \(O_{\delta,\sigma}(\zeta)\); summing weighted conditional means gives \(O_{\delta,\sigma,C}(\zeta N^2)\). For free pins, (B) gives the same conditional bound after matching, and the independent hub injections give summands of size at most \(CN\). In either case scale by \(CN\); a variable in \([0,1]\) with conditional mean \(p\) has exponential moment at parameter 1 at most \(\exp((e-1)p)\). Iteration gives failure probability \(\exp(-\Omega(\sqrt\zeta N))\) for each set, beating their number \(\exp(O(\zeta\log(1/\zeta)N))\). This statement is useful for \textbf{adaptive} sets, including the final set of direct neighbors of any one host. Apply it in particular to the mass of ordinary edges in the atoms at each primary anchor, at each secondary anchor, and grouped instead at the direct predecessor of the primary anchor or a direct predecessor of that predecessor. Also apply it to primary-edge counts grouped at the primary anchor and its first or second direct predecessors. When there are two predecessors sum over both. Each weight total stays \(O(N)\) per guest by the bounded predecessor count. Thus closeness to one fixed host of any of these prescribed anchors can discard only a small multiple of \(N^2\) relevant roles \textbf{over all guests}. For a fixed guest summing over all target hosts, this closeness loss is \(N^{1+o(1)}\) pairs of roles and targets, by the ball bound.
\item
  For bounded test coefficients and deterministic anchor masses \(b_a\le O_K(T)\), total \(O(N)\) per guest, we can replace each actual contribution by its conditional mean in sums of either of the following forms, with error at most \(\eta N\) simultaneously for polynomially many tests. First, over all anchors evaluated at one prescribed host \(y\), the summand is zero unless that anchor lands at \(y\), and otherwise bounded by \(C' b_a\). Second, each summand is bounded by \(C'b_a\) without the location restriction in a single guest, or by \(C'b_a/N\) when summed over all guests. In the last, all-guest \(1/N\)-scaled version one may even take \(b_a\le CN\): the maximum summand is then constant, and the squared transposition bounds total \(O(N)\). Here \(C'\) may depend on fixed parameters. These are just martingale bounds of §3. For free pins, tests are fixed given the matching and colors and may depend on the image of the individual pin. At one prescribed host each hub contributes at most one pin, so use (B) to bound total conditional expected absolute mass. For unrestricted free-pin tests reveal the actual injections in decreasing mass order within each hub as in {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]} §5, regarding unused entries as dummy pins of mass zero; a transposition at an exposure of mass \(b_a\) changes the sum by at most \(4C'b_a\), with the additional \(1/N\) for the all-guest tests. Squared bounds total \(O_K(TN)\) or less and Azuma applies. For new anchors, the contributions may depend on predecessors, not future choices. Whenever a future restriction is needed below, we upper-bound by omitting it or charge the mass lost by control 1, \textbf{before} applying this martingale assertion. The tests on skeleton placements used in this proof concern only fixed weights before the colors are exposed.
\end{enumerate}

\subsubsection{5. Fractional ordinary assignments and one-site estimates}\label{src-local:Atom-bulk:fractional-ordinary-assignments-and-one-site-estimates}

For each nonempty atom \(A\) take the law of §2 conditional on its actual primary label \(u\) if any. Require the free positions to be mutually far, far from \(i\), each attached anchor, and the earlier direct neighbors of the primary anchor. Multiply by the normal slot tags, the normal physical tags for primary and internal edges, and the secondary tag for the one secondary edge if present. Require all the indicated resources admissible. Denote the resulting measure after normalization by \(p_A\). Its assignments are legal: no repeated labels, and normal and secondary colors exclude previously occupied resources. For backups do the same with \textbf{all} slots and edges in the backup colors instead.

The normalizing sums are \(1+o(1)\), uniformly, including backups. More precisely fix \(j\le3\) positions at admissible labels respecting the separation conditions; the corresponding probability equals the ideal joint conditional probability times the normalized tags at resources already specified, up to additive \(o(N^{-j})\). A prohibited specification has probability zero. To see this, take the other \(d=|A|-j\) labels as variables. The tags involving a variable are at pairwise separated addresses: the variable labels and the fixed labels in the atom, its attached anchors and guest are pairwise far, and no resource occurs twice. The earlier direct neighbors enter only through distance restrictions. Omitting inadmissible or close choices with at least one variable costs \(N^{d-1+o(1)}\) tuples by the partner and ball bounds. Prescribed probabilities per full tuple are \(O_K(N^{-|A|})\), so apply §3a after multiplying by \(N^j\); for \(d=0\) no averaging is needed. The argument is simultaneous over all possible anchor names, positions and atoms since \(K\) is fixed. In particular, every specified placement of \(j\le3\) positions costs at most \(C_{\delta,\sigma,\epsilon}N^{-j}\), \textbf{independent of \(K\)}: there are at most \(3j\) specified tags (one slot per position, at most \(j-1\) internal edges and at most two attachments). This explains why we can choose \(K\) after the color probabilities.

Write \(d_v\) for the number of ordinary edges at an ordinary position \(v\). For any polynomial list of prescribed coefficients \(|b_v|\le1+d_v\), possibly depending on the guest and on a target label, the following estimate holds for all \(i,y\): \FitDisplay{
 \sum_{v\text{ ordinary in }i} b_v\,p_{A(v)}(v\mapsto y)
    = G_i(y)\sum_{v\text{ ordinary in }i} b_v\pi_v(y)
       \quad\text{up to small error plus }O_{\delta,\sigma,\epsilon}(h_i(y)).
                                                                         \qquad\text{(C)}
} Here \(h_i(y)\ge0\) has \(\sum_i h_i(y)=O(\sqrt{\zeta}N)+o(N)\), \(\sum_y h_i(y)=o(N)\). For nonnegative coefficients the \textbf{upper} bound needs only the small error and not \(h_i(y)\).

Here are details of the averaging in (C). If the slot is not normal there is nothing to show. Call a role exceptional for these estimates if its atom has an exceptional primary anchor or if the role itself is special (§1). In each guest the total \(1+d_v\) on such roles is \(O(\eta N)\): each exceptional anchor has at most \(T_i\) attached atoms of at most \(K\) positions and total incidence at most \(2K\) per atom, there are at most \(2|B_i|\) such anchors, and each of at most \(2a_i\) specials has degree \(\le L_i\). By the one-position upper bound these roles cost a small error on both sides. For all other roles the formula before averaging the primary placement, with the slot factor removed, is \FitDisplay{
                 \pi_v(y\mid u)\ E(u,y)^j ,
 \qquad j={\bf1}_{v\text{ is the first child of its primary}} ,
                                                                         \qquad\text{(D)}
} up to additive \(o(1/N)\), subject to the indicated distance restrictions. For unattached atoms (D) is simply \(\pi_v(y)\).

For a free-pin primary average (D) by §4a(2) in this guest, grouping the roles by pin. The total role weight per pin is at most \(3K T_i\), and its coefficient after multiplication by \(N\) is bounded by a constant times that weight. The resulting sum over \(u\) uses \(I_h(u)/W_h\); by §3a the replacement by \(O_h(u)/N\), and \(E(u,y)\) by one, costs \(o(1/N)\) per role. Indeed \(i,y\) are far, and omitted or unavailable partners at \(u\) cost \(N^{o(1)}\) terms. Uniformity holds for every role and target. Averaging gives \(\pi_v(y)\). For a fresh primary use §4a(2) again, now conditional on its previous direct predecessor \(p\), if any. The sum over \(u\) uses \FitDisplay{
            N^{-1} O_0(u) U_i(u) D(p,u) E(u,y)^j
} times \(\pi_v(y\mid u)\), omitting \(D\) for no direct predecessor. If \(p\) is far from \(y\), §3a applies since \(i,p,y\) are pairwise far. Conditional on earlier placements the actual restrictions on \(u\) remove a small fraction of all labels by §4, so even at bounded normalized tags they cost only a small multiple of \(1/N\) per role. The denominator error has the same bound. If \(p\) is close to \(y\) the role is prohibited, not overused.

For clarity about the ordering, in these averages keep the tests against \(u\) and all its earlier direct predecessors, dropping only closeness of the \textbf{later} secondary anchor to \(y\) until after the average. For the two-sided error charge that loss and the loss when \(p\) is close to \(y\) to \(h_i(y)\): add \(N^{-1}(1+d_v)\) per such role to that function. Its claimed bounds follow from §4a(1). For the upper estimate these exclusions only decrease the sum. All omitted-pair counts in the averaging over \(u\) above use \(y\) fixed and the partner bounds for that \(y\); no claim is needed about all neighbors being independent. This proves (C).

\subsubsection{6. Edge pressures and the local unused budget}\label{src-local:Atom-bulk:edge-pressures-and-the-local-unused-budget}

We prove that the sum of \(p_A\)-weights using any particular resource is at most one, respecting \textbf{both} directions of each physical edge. For a normal slot this follows from (C) with coefficient one, since the intended load at a normal slot is \(F_i(y)/(F_i(y)+\kappa/20)\). Each secondary physical edge has load at most \(O_{\delta,\sigma,\epsilon}(\zeta)\): at either fixed endpoint there are at most \(2\zeta N\) links using that image, and each opposite endpoint has probability \(O_{\delta,\sigma,\epsilon}(1/N)\).

\paragraph{Internal ordinary edges}\label{src-local:Atom-bulk:internal-ordinary-edges}

For an ordered pair \(y,z\) with normal edge, take any fixed orientation of each internal guest edge and consider images in this order. The contribution, besides the factor \(E(y,z)\), is bounded above up to small error by the \textbf{ideal} sum of the joint point probabilities. To see this, omit exceptional-primary atoms and edges at a special role using the two-position bound; by the count in (C) these cost a small error. For a remaining edge the fixed-placement formula of §5 uses \FitDisplay{
         G_i(y)G_i(z)\cdot\Pr(\text{edge maps to }y,z\mid u)
} times at most one tag \(E(u,y)\) or \(E(u,z)\) if a position is the first child, since an atom has only one primary attachment. Multiply by \(N\) and sum in a single guest exactly as in (D): \(i,y,z\) are pairwise far whenever both slot tags are nonzero, a predecessor close to a specified label prohibits the placement, and the same mass bounds and uniform averaging apply. The cost per guest before this scaling is at most a small multiple of \(1/N\). Finally replace \(G_i(y)G_i(z)\) by one in the ideal sum over \(i\), using §3a: the two slots are separated, coefficients per guest are \(O_\delta(1/N)\), and at most \(N^{o(1)}\) guests are inadmissible at either label. This proves the assertion.

\paragraph{Primary edges}\label{src-local:Atom-bulk:primary-edges}

We detail an anchor estimate used twice. For a primary anchor \(a\) let \(m_a\) count ordinary primary edges at it, and let \(g(a)\) be its source. For any deterministic \(0\le b_a\le C_\delta m_a\) and fixed host \(y\), \FitDisplay{
             \sum_{a:\,a\mapsto y} b_a
         =   \sum_a b_a O_{g(a)}(y)/N
                       \quad\text{up to a small multiple of }N .        \qquad\text{(E)}
} We may also multiply each summand on the left only by \(G_i(z)\) for a fixed \(z\) far from \(y\). These assertions are simultaneous for polynomially many such tests. Contributions from exceptional primary anchors are small on both sides by (1) and §§3--4; free pins follow by (B) and §4a(2). Unused ideal terms of exceptional guests are negligible in these aggregate formulas.

For new, nonmeeting anchors, replace the given-host contributions by their conditional means using §4a(2). Write \(W_i=G_i(z)\) or 1. The resulting sum, after replacing the denominator in (A), is \FitDisplay{
               \frac{O_0(y)}{N}\sum_a b_a U_i(y) W_i D(p_a,y) ,          \qquad\text{(F)}
} omitting \(D\) for no earlier direct predecessor \(p_a\). The true conditional means have exclusions. The denominator error costs a small multiple of \(N\) by \(\sum_a b_a=O_\delta(N^2)\). For the upper bound we may insert any omitted nonnegative terms. For the lower bound the following give the full charge for excluding \(y\):

\begin{itemize}
\tightlist
\item
  Guests too near \(y\), or with a nonhub skeleton vertex near \(y\), are \(N^{o(1)}\) in number. A previously used new position at \(y\) concerns at most \(2\zeta N\) guests. The shadow tag itself already excludes pins and occupied skeleton labels.
\item
  Earlier linked anchors too near \(y\), or their earlier direct predecessors too near, cost a small multiple of \(N^2\) in the unscaled sum by §4a(1), grouping the weights there also by earlier \textbf{bridge} predecessor when relevant. Each anchor has at most two earlier links, so these extra arrays have the same total bound.
\item
  Earlier neighbors whose direct edge to \(y\) has been used belong to a set of at most \(2\zeta N\) hosts; earlier linked anchors with pair multiplicity already at the cap belong to a set of size \(O(N/T)\). Use §4a(1) again with these final sets. No charge cap was hit.
\end{itemize}

This proves the replacement (F) within the stated error. It remains to evaluate the direct tags in (F); in particular they cannot simply be declared independent of their predecessor images.

If the predecessor is a new anchor, group its children together and apply the all-guest \(1/N\)-scaled test of §4a(2) to the \textbf{predecessor} placement. The grouped weight can be as large as \(O(N)\), but the total over a guest is \(O(N)\). Conditional on its earlier direct labels \(P\), its tag \(D(p_a,y)\) averages to one up to small error: the normalized numerator is the average over \(v\) of \FitDisplay{
                 O_0(v)U_i(v)D(v,y)\prod_{r\in P}D(r,v).
} The set consisting of \(i,y\) and the at most two labels in \(P\) is pairwise far, except for the already charged proximity costs. For rigor, omit groups where \(y\) is too close to such an earlier label before this martingale estimate; that condition is known before sampling the predecessor. Use §3a, then §4 for the denominator and the small proportion of excluded \(v\). The multiplier \(U_i(y)W_i\) was fixed before the anchor sampling. For a free-pin predecessor average by §4a(2) over its injection instead; §3a on \(I_h(v)D(v,y)\) gives the same estimate. Here \(i,y\) are far when \(U_i(y)\ne0\). For an old skeleton predecessor \(p_a\), keep \(D(p_a,y)\) for the last average, with the fixed skeleton multiplicity bound.

Finally average \(U_i(y)W_i\), including \(D(p_a,y)\) when just specified, over the guests via §3a after dividing (F) by \(N\). Group by guest and if needed by its nonhub skeleton predecessor. Each coefficient is \(O_\delta(1/N)\) and there are only polylogarithmically many groups per guest or per nonhub skeleton image. The addresses of present tags are separated: \(i,p_a\) are far, as are \(y,z\), and we may omit inadmissible slots or pairs, costing \(N^{o(1)}\) groups by multiplicity. Thus their product is replaced by one in this sum. This proves (E) in both forms.

For a normal physical edge \(yz\), the probability of using \(y\) as primary anchor and \(z\) as child, besides \(E(y,z)\), is bounded above up to small error by \FitDisplay{
           \sum_{a:\,a\mapsto y} G_i(z)
                      \sum_{\text{first children at }a}\Pr(v\mapsto z\mid y).
} Indeed (D) applies; a first child which is also special is instead charged via the link-degree bound at \(y\) and the one-position estimate. Exceptional anchors are charged via their degree bounds; formal forbidden-argument values for these estimates may be set to zero. Apply (E) with \(b_a=N\sum_v\Pr(v\mapsto z\mid y)\) bounded by \(C_\delta m_a\). This gives the desired upper estimate by the ideal joint sum. The two orders for internal edges and the two choices of primary endpoint therefore give total load on a normal physical edge at most \FitDisplay{
              E(y,z)\frac{2M}{N^2}J^*(y,z)
                        \quad\text{plus small error}.
} The leading term is at most \((S-\lambda)/(S-\lambda+\epsilon)\), uniformly below one, so the required capacity holds.

\paragraph{Per-host lower estimate}\label{src-local:Atom-bulk:per-host-lower-estimate}

At each \(y\) the expected incidence of used \textbf{normal} edges, summing the fractional assignments, equals the primary count in (E) with \(b_a=m_a\) plus the left side of (C) summed over guests with \(b_v=d_v\). Use (C) in both directions, its bound on \(\sum_i h_i(y)\), and §3a to replace \(G_i(y)\) by one in the sum of ideal terms (coefficients bounded per guest). The result is the ideal total ordinary degree: \FitDisplay{
                 \frac{2M}{N^2}\sum_z J^*(y,z)
                  \quad\text{up to a small multiple of }N.               \qquad\text{(G)}
} This count uses incidence, not independence of adjacent edges. The factor two accounts for both ends, since each joint density symmetrizes to \(J^*\).

\subsubsection{7. The ordinary matching and its backup}\label{src-local:Atom-bulk:the-ordinary-matching-and-its-backup}

Form a hypergraph with tokens for the atoms, normal guest slots, normal physical edges and secondary physical edges. An assignment for one atom uses its token and all those resources occurring in the assignment. Give the hyperedge weight \(p_A\); parallel assignments are allowed. The rank is at most \(2K+2\), there are polynomially many edges and all weighted degrees are at most one by §6. Each atom token has weighted degree one.

The sum of weights at any two different tokens is \(O_K(1/\log^{10}N)\). Here are all cases; constants may depend on the fixed colors. * Fixing any resource conditional on one atom costs \(O_K(1/N)\) by the placement bound; two atom tokens never coincide in an assignment. * Two slots must be in one guest and require two distinct new labels, so over its \(O(N)\) atoms the cost is \(O_K(1/N)\). A slot and a physical edge also need two labels unless the latter is an attachment to a fixed anchor using that slot. At either fixed host in this guest there is at most one such anchor of degree at most \(T\), giving \(O_K(T/N)\) extra. * Two physical edges requiring at least three distinct new labels cost \(O_K(N^2/N^3)\) in total. If two new labels suffice there must be an anchor at an endpoint of one of the two edges. At each fixed host there are at most \(N\) attached atoms: each must use an edge there and summing the capacities already proved gives this bound. Thus the two-label cost is \(O_K(1/N)\). With one new label both edges are attachments from that position, so its two anchors are linked by this atom. The cap on pair multiplicities in §4 gives \(O_K(T/N)\) in this case.

Apply {[}\emph{Matching with Tracked Potentials}{]} with an arbitrarily small fixed error \(\nu N\), choosing \(\nu\) \textbf{after} all previous parameters including \(K\). Include the tests below. The lemma allows all of them with one common matching.

\begin{itemize}
\tightlist
\item
  Count uncovered atom tokens within each guest and among atoms attached to each host. Each count is at most \(\nu N\) since its fractional prediction is zero.
\item
  Count used normal physical edges at each host, giving (G) for the actual matching up to an additional \(\nu N\).
\item
  Use any fixed polynomial number of tests of ordinary marked positions. For each \(i,y\) write an observable on the slot: it is zero if no marked position is assigned there, otherwise a prescribed bounded coefficient of the particular marked position and its label. It is identically zero if the slot is unavailable. Sum over \(y\) for fixed \(i\), or over \(i\) for fixed \(y\). The coefficients can include any fixed factors from the initial exposures, for instance \(R^0_{yz}\) or \(M_i(z)\). Its prediction is the corresponding sum using \(p_A\); §5(C) applies to the deterministic coefficients \textbf{before} multiplying the entire slot contribution by any bounded factor fixed after exposure. Thus such tests incur at most the errors in (C) plus the matching tolerance.
\end{itemize}

Handle the uncovered atoms in arbitrary order. For each independently sample its backup law from §5 conditional on avoiding all previous backup collisions, and avoid hosts already used \(\lceil\sqrt\nu N\rceil\) times for newly placed backup positions. These conditions have probability at least \(1/2\) before conditioning for small \(\nu\): at most \(2K\sqrt\nu N\) hosts have reached the cap, and the guest has used at most \(K\nu N\) backup slots. At a prescribed attached host, prior backup edge use is at most \(\nu N+(K+1)\lceil\sqrt\nu N\rceil\) by the preceding two caps. The total number of used backup edges is at most \(2(K+1)\nu N^2\). Apply the one- and two-position bounds of §5 to slots, attachments and internal edges, respectively, and take a union bound over \(O(K)\) resources. In particular a prescribed new position at any particular host has conditional probability \(O_K(1/N)\). All new marked-position counts change by at most \(O_K(\sqrt\nu N)\) per row and column. Every newly placed vertex respects all within-guest exclusions by the slot ledger. No new edge competes with an earlier ordinary edge, pin or direct link since the colors were disjoint. This also covers the case of an unattached single-vertex atom.

Let \(R\) be the physical remainder now. Then \FitDisplay{
     R^0\subseteq R,\qquad
     \Delta(R\setminus R^0)\le C_\delta\epsilon N,\qquad e(R)=\lambda nN .
                                                                         \qquad\text{(H)}
} Indeed the degree left at \(y\) just after the actual pins and skeleton was at most \(\sum_z r(y,z)\) up to a small multiple of \(N\): outgoing hub counts are exact and incoming pins follow from (B) with unit weights and the given-host concentration, giving the other side of \(1-r\) by {[}\emph{Joint Laws for Pins and Ordinary Vertices}{]} §1. Sum over the full ideal domain here, with \(o(N)\) possible losses from exceptional guests in incoming counts. By §3a the terminal count at \(y\) is \((\lambda-2\epsilon)\sum_z J^*(y,z)+o(N)\). Subtract this and the ordinary usage in (G) and use \(r=SJ^*\); ignoring secondary, direct and backup edge usage only increases the upper bound. This proves the degree estimate without any assumption about the locations of the surplus pin entries. The exact edge count in (H) follows by subtraction of actual paid edges: only the selected terminal leaves remain.


\subsection{Joint two-level allocation for hub forests}\label{src:Joint-pins}
\textbf{Proposed exact theorem.} Fix \(0<\theta<1/10\). There exists \(c>0\) such that for \(N=2n+1\) large the following holds. At most \(2N\) trees with at most \(n\) edges each have total edge count \(nN\). Call vertices of degree \(>cN/\log N\) hubs. Assume at least \(\theta nN\) edges are not incident to hubs, and in each tree there is a skeleton as follows.

\begin{itemize}
\tightlist
\item
  The skeleton is an induced forest with \(O(\log N)\) vertices, includes the hubs, and contains all their neighbors except \textbf{free pins}. Each free pin is outside the skeleton and adjacent to one hub and otherwise only to leaves outside the skeleton.
\item
  Every vertex outside the skeleton and free pins is a leaf at a free pin or at a nonhub skeleton vertex.
\end{itemize}

Then the trees decompose \(K_N\). The constant in the skeleton-size bound may be any fixed constant, including one depending on \(c\). This contains the zero-interior case of the hub exposure reduction, including arbitrary mixtures of stars, subdivided stars and stars with arbitrary leaf piles at the subdivision points. Only the skeleton shape and degree bounds above are used. It does not assume the shape of the \emph{host} after any prior hub exposure: we choose that exposure jointly with the leaf requirements.

Use \url{Masked-endpoints.md} for the final integral step. We show how to obtain its fractional hypotheses by retaining \textbf{two-point} statistics, not by assuming that the two random masks at a tip are independent. Large masses of requests routed via one hub are permitted.

\subsubsection{1. The continuous allocation}\label{src-local:Joint-pins:the-continuous-allocation}

Let \(w_h\) be the number of free pins of hub \(h\), and \(q_h\) the total number of leaves at those pins. For a nonhub skeleton vertex \(v\) write \(q_v\) for its number of remaining leaves. In formulas \(g\) ranges over both types of sources \(h,v\), and \(i(g)\) is the guest. Write \(E_B\) for the total internal skeleton edges. Then \FitDisplay{
 \tau=\frac{\sum_h w_h}{nN}\le1-\theta,\quad S=1-\tau,\quad
 \sum_g q_g=S nN-E_B,\qquad E_B=O(N\log N).
} Each \(w_h\ge cN/(2\log N)\) eventually, \(q_h/w_h=O(\log N)\), and each individual pin or nonhub vertex carries at most \(cN/\log N\) remaining leaves. All constants in polylogarithmic bounds may depend on \(c\).

Place hubs in decreasing order of \(w_h\) on minimum-current-load eligible hosts, charging load \(w_h/n\). Avoid repetition within a guest and physical edge reuse at previously placed adjacent hubs. While loads are at most 2, each host has \(O(\log N)\) hubs and \(O(\log^2 N)\) used edges, so only polylogarithmically many hosts are excluded. The minimum eligible load is at most \(\tau+o(1)\), preventing a first load above 2. Let \(x(h)\) be each placement and \(t_y\) the final load of host \(y\), of mean \(\tau\); \(t_*=\max_y t_y\).

For every source \(g\) define pin or anchor density \(O_g(y)\), joint anchor-tip density \(J_g(y,z)\), and tip density \(L_g(z)\). Averages below are uniform over all hosts. Write \(a=1-\theta^2/8\). The rows of \(J_g\) have mean \(O_g\), the columns have mean \(L_g\), and all three arrays have overall mean one.

\textbf{Case \(t_*\le1\).} Use the same law for every source: \FitDisplay{
 O_g(y)=1+a(\tau-t_y),\quad
 J_g(y,z)=a t_z+(1-a t_y)(1-t_z)/S,\quad
 L_g(z)=1+(1-a)(\tau-t_z)/S .
} The residual edge density is \FitDisplay{
 r(y,z)=1-\tfrac12[t_y O_g(z)+t_z O_g(y)]
       =\tfrac S2[J_g(y,z)+J_g(z,y)].
}

\textbf{Case \(t_*>1\).} At a maximizing host let \(w\) be the normalized size of the last insertion and \(b=t_*-w\). Since at least two insertions occurred there, \(w\le b\). A fresh host is always eligible, so the first \(N\) insertions occupy distinct hosts and all \(t_y\ge w\). At the last insertion at the maximizing host all but polylogarithmically many hosts already had load at least \(b\); call those with final load below \(b\) exceptional. Thus \(b\le\tau+o(1)\) and \(w\ge\theta-o(1)\). This argument controls \textbf{all} low outliers, not just their number.

Put \(d_h=t_{x(h)}\) and \(d_v=b\) for nonhub sources. Use \FitDisplay{
 \begin{aligned}
 O_g(y)&=1+a(\tau-t_y)/d_g,\\
 J_g(y,z)&=1+a(t_z-t_y)/d_g+(1-a)(\tau-t_z)/S,\\
 L_g(z)&=1+a(t_z-\tau)/d_g+(1-a)(\tau-t_z)/S,\\
 r(y,z)&=S+(1-a)(\tau-(t_y+t_z)/2)
       =\tfrac S2[J_g(y,z)+J_g(z,y)].
 \end{aligned}
} Indeed \(t_y O_{h:y}(z)=t_y+a(\tau-t_z)\) for hubs placed at \(y\), giving \(r=1-\tfrac12[t_y O_{h:y}(z)+t_z O_{h:z}(y)]\). For a hub at an exceptional host, use \(O,L,J\) only at nonexceptional arguments. In fact for every \textbf{exceptional guest}, one with any hub at an exceptional host, forbid all exceptional hosts for its pins and leaf tips. There are only polylogarithmically many such guests. No exceptions are needed in the first case.

Uniformly for allowed arguments \(O,L\) belong to \([\delta,2-\delta]\), \(J\) to \([\delta,1/\delta]\), and \(r\ge\delta\), for some \(\delta>0\) depending only on \(\theta\). In the first case this follows from the displayed formulas. In the second, the host-load range is at most \(b\), and the nonexceptional range is at most \(w\). For \(d_g<b\) the latter suffices, since \(\tau\ge b-o(1)\). The slope of \(J\) in \(t_z\) is positive, so its minimum occurs at the smallest allowed load, which is \(\le\tau+o(1)\). This gives \(J\ge1-a-o(1)\), and the same range estimates give the bounds on \(O,L\). The formally unused entries are still bounded in absolute value by a constant.

Write \FitDisplay{
 A_{hy}=w_h O_h(y)/N,\qquad
 G_i(z)=1-\sum_{h\in i}A_{hz},\qquad
 K(y,z)=N^{-2}\sum_g q_g J_g(y,z).
} We use \(G_i(z)\) only where not deterministically forbidden. There, for every \(i,z\), \FitDisplay{
 G_i(z)\ge \delta/2,\qquad
 \frac{\sum_{g\in i} q_g L_g(z)}{N G_i(z)}\le1-\delta/2.             \qquad\text{(1)}
} Indeed \(\sum_{h\in i}w_h+\sum_{g\in i}q_g\le n\), and the two loads must be counted \textbf{together}. Uniformly \(K\) is bounded below by a positive constant because the exceptional guests contribute only \(o(1)\), and \FitDisplay{
 K(y,z)+K(z,y)=r(y,z)+o(1),\qquad
 \sum_z K(y,z)=\sum_g q_g O_g(y)/N.
} Errors in the first identity are \(O(\log N/N)\). These approximate marginal equations will be made exact.

\subsubsection{2. The statistics to preserve}\label{src-local:Joint-pins:the-statistics-to-preserve}

Fix a small reserve probability \(\rho>0\) depending only on \(\theta\), then an arbitrarily small fixed precision \(\eta>0\) after \(\rho\). Nonhub skeleton assignments of exceptional guests use the full domain of \(d_v=b\); the exceptional-target restriction concerns pins and tips only. All \(O(\eta)\) constants in this proof may depend on \(\theta,\rho\); they are independent of \(c\), which will be taken sufficiently small last. An estimate to precision \(\eta\) can always use a smaller constant at its input.

Let \(\mathcal Q\) be the bipartite incidence graph on host names and guest names, with an edge \(x(h)i(h)\) for every hub. Its maximum degree is \(O(\log N)\). Set \(H=\lceil(\log\log N)^8\rceil\). Every ball of radius \(100H\) has \(N^{o(1)}\) vertices. Require every nonhub skeleton assignment and free pin assignment of \(i\) at \(y\) to satisfy \(\operatorname{dist}_{\mathcal Q}(i,y)>H\); forbid closer leaf tips as well. Call a pair \(y,z\) of hosts \textbf{bad} if it is diagonal, is at distance at most \(H\), joins two hosts both carrying hubs of exceptional guests, or is an internal skeleton edge after placement. Each host has only \(N^{o(1)}\) bad partners (we ensure polylogarithmic skeleton multiplicity).

After skeleton and pins are placed let \(R_{yz}\) indicate an unused host edge, \(M_i(z)\) indicate a host unused by \(i\) and not deterministically forbidden for its tips, and \(u_{gy}\) denote the actual number of requests at \(y\) from source \(g\). A hub contributes the number of leaves of its pin placed at \(y\), zero if absent; a nonhub skeleton source contributes \(q_g\) at its image. Write \(w_{yi}=\sum_{g\in i}u_{gy}\) and \(D_y=\sum_i w_{yi}\); at most one source contributes at a given \(y,i\).

Here is the list of estimates we will use. In (2)--(5) allow polynomially many prescribed tests with coefficients \(f\) bounded by one in absolute value. They are deterministic after fixing the hub locations, except for the bad-partner tests specified below. In (5) we need only targets outside the guest's own skeleton. Arrays involving forbidden arguments may be completed by arbitrary bounded values. Each equality has additive error at most \(\eta N\). \FitDisplay{
 \begin{array}{ll}
 \displaystyle\sum_g u_{gy}f_g \simeq \sum_g q_g O_g(y) f_g/N
        &\text{for each }y; \qquad\text{(2)}\\[2mm]
 \displaystyle\sum_z R_{yz}M_i(z) f_z \simeq
         \sum_z r(y,z)G_i(z) f_z
        &\text{if }\operatorname{dist}_{\mathcal Q}(i,y)>H; \qquad\text{(3)}\\[2mm]
 \displaystyle\sum_g u_{gy} M_{i(g)}(z) f_g \simeq
         \sum_g q_g O_g(y)G_{i(g)}(z) f_g/N
        &\text{for nonbad }y,z; \qquad\text{(4)}\\[2mm]
 \displaystyle\sum_{g\in i,y} u_{gy} R_{yz} f_{gy}\simeq
         \sum_{g\in i,y} q_g O_g(y) r(y,z)f_{gy}/N
        &\text{if }\operatorname{dist}_{\mathcal Q}(i,z)>H,\
               z\text{ allowed by the exceptional rule}. \qquad\text{(5)}
 \end{array}
} In (5) sums are over \(g\in i\) and all hosts \(y\). We also require \(\sum_{y:\,y,z\ {\rm bad}}w_{yi}\le O(\eta N)\) \textbf{without} the factor \(R_{yz}\); this is a separate test, proved below. We only need this for allowed \(i,z\). We additionally require, for some fixed \(\kappa>0\) independent of the precision, \FitDisplay{
 \begin{array}{ll}
 \displaystyle \sum_i w_{yi} M_i(x)M_i(z)\ge\kappa N
          &(x,z\ne y,\text{ possibly equal}),\\
 \displaystyle\sum_z R_{yz} M_i(z)M_j(z)\ge\kappa N
          &(\text{all }y,i,j),\\
 \displaystyle\sum_z R_{yz}R_{xz}\ge\kappa N
          &(y\ne x). \qquad\text{(6)}
 \end{array}
}

\subsubsection{3. Nonhub skeleton placements}\label{src-local:Joint-pins:nonhub-skeleton-placements}

Place these vertices successively, sampling \(y\) with probabilities \(O_v(y)/N\) conditioned on eligibility. Require no repeated host in a guest or repeated physical edge, the preceding distance rule, and the following additional restrictions:

\begin{itemize}
\tightlist
\item
  Each host may receive at most \(\lceil\log^3 N\rceil\) nonhub skeleton vertices. Within a guest their images must be pairwise at distance \(>10H\) in \(\mathcal Q\). Guests placing nonhub skeleton vertices at any one host must themselves be pairwise at distance \(>10H\), with at most one exceptional guest among them.
\item
  Whenever inserting a new vertex at \(y\), for every old skeleton host \(z\) of this guest prohibit any \(y\) which has co-occurred with \(z\) in a skeleton before. This includes the already placed hubs. In particular occurrences of a given pair involving at least one nonhub skeleton assignment are unique.
\end{itemize}

The cap removes \(O(N/\log^2N)\) choices. All other exclusions cost \(N^{o(1)}\) choices by the ball bound and polylogarithmic skeleton multiplicity. The co-occurrence condition also enforces edge-disjointness on the new skeleton edges. The cap is not reached with high probability: at most \(O(N\log N)\) trials have conditional probabilities \(O(1/N)\) for any fixed host, so exponential moments and a union bound suffice. Up to the first cap hit, the \textbf{number of steps} at which any one fixed host is prohibited is \(N^{o(1)}\). Indeed prohibited guests lie near that host, near guests already represented there, are exceptional, or have some earlier skeleton host in its \(10H\)-ball or among its past co-occurrence partners. All such host and guest sets over the entire construction are \(N^{o(1)}\), each with polylogarithmically many occurrences.

Thus (2) for nonhub sources and the corresponding tests with coefficients \(G_{i(g)}(z)f_g\) hold to any fixed precision. For each host the conditional means differ cumulatively from the ideal by \(o(N)\): sum the normalization errors using \(\sum q_v\le nN\), and the excluded \(N^{o(1)}\) possible charges at this host each cost \(O((N/\log N)/N)\) in expectation. Each increment is bounded by \(cN/\log N\), and the sum of the conditional variances is \(O(cN^2/\log N)\). The elementary martingale bound in \url{Masked-endpoints.md} §2 gives the required polynomial union bound for small \(c\). For a fixed guest, weighted tests over its placements (including coefficients \(r(y,z) f_{gy}\)) follow identically: at each step the excluded mass of host probabilities is \(o(1)\), and \(\sum_{v\in i}q_v\le n\).

For any fixed \(y,z\), nonhub charges at \(y\) from guests deterministically forbidden at \(z\), including occupation by skeleton, total \(o(N)\) if \(y\ne z\): at most one guest near \(z\) by separation, at most one exceptional guest, and at most one with \(z\) in its skeleton by co-occurrence. Impose two further restrictions from the outset. In the bipartite graph of \textbf{all} current skeleton incidences (host to guest), do not add a new edge creating a cycle of length at most 8. This is possible since both degrees are polylogarithmic; it also subsumes the 4-cycle co-occurrence rule. For a fixed host the number of newly excluded steps is polylogarithmic, by the same ball argument in the final incidence graph of radius 8. Also allow within any guest at most one nonhub placement at a host in \(Z=\{y:y\text{ carries a hub of an exceptional guest}\}\). Only polylogarithmically many guests ever hit \(Z\), by the cap. Every preceding estimate is therefore preserved.

For the bad-partner test, at most one nonhub image of a given guest lies in the \(H\)-ball of \(z\), and at most one in \(Z\). For \(z\) outside the skeleton of \(i\), there is at most one nonhub image \(y\) of \(i\) sharing a skeleton with \(z\): two such images would give a 4- or 6-cycle containing a newly inserted edge. This proves the needed bad-partner bound at nonhub placements. It also justifies ignoring physical skeleton edges in (5). Throughout, the target \(z\) in this last argument is just a host, not an already assigned tip.

\subsubsection{4. The pin matching and its locality}\label{src-local:Joint-pins:the-pin-matching-and-its-locality}

Use the bipartite graph with physical pairs \(\{x,y\}\) on one side and guest slots \((i,y)\) on the other. The choice \((h,y)\) joins \(\{x(h),y\}\) to \((i(h),y)\). Discard loops, used edges, targets of this guest's skeleton, targets too near its guest in \(\mathcal Q\), and the exceptional exclusions. At most \(N^{o(1)}\) positions per hub are lost. For surviving choices use base weights \(A_{hy}\). Each slot has load at most \(1-\delta/2\) by (1). At a physical pair the weight sums to at most \(1-\delta+o(1)\) by the formula for \(r\) (using \(n/N=1/2+O(1/N)\)); on a pair of exceptional hosts both directions are excluded. For clarity, enlarge the host-pair bad set to include the \(2H\)-ball and every pair co-occurring in one skeleton (not necessarily adjacent). The §3 bound already covered both. At every nonbad pair \(y,z\), the weight sum is \(1-r(y,z)+o(1)\): a near-guest exclusion would put \(y,z\) at distance at most \(H+1\), and the exceptional exclusion affects only pairs in \(Z\).

At a deterministically permissible slot \((i,z)\) outside the skeleton, its weight sum equals \(1-G_i(z)\) unless an edge from one of its hubs to \(z\) is already used in a skeleton. There are only polylogarithmically many such exceptional slots per guest and polylogarithmically many such guests per \(z\). At any \(y\ne z\), at most one of these guests has a nonhub anchor at \(y\): otherwise two simple paths of length four from \(y\) to \(z\) in the skeleton incidence graph would start with different new edges, giving a prohibited cycle. Indeed each path goes through \(i\), its hub at \(x\ne y\), then the guest containing the used edge \(xz\), then \(z\); these are distinct since \(z\) is outside the skeleton of \(i\). We do not forbid these slots: the few affected values of their weights can only decrease from \(1-G_i(z)\).

Choose a still smaller fixed \(\zeta>0\) after \(\eta,\rho\). Independently protect every physical pair and every guest slot with probability \(\rho\). A pin entry is available only if neither endpoint is protected. At each available entry multiply its base weight by \((1+\zeta)/(1-\rho)^2\), then round down to a multiple of \(1/K_0\), where \(K_0\) is the first power of two at least \(\log^6 N\). Denote this random value by \(a_{hy}\), zero if not available. All vertex sums are still at most one even before rounding, by choosing \(\rho\) sufficiently small in terms of \(\delta\). Conditional on all protections, form \(K_0a_{hy}\) copies and decompose into \(K_0\) matchings by bipartite edge coloring (regularize and repeatedly use Hall).

Use the following \textbf{local merges}, a trick also used in the approximate packing argument. Pair these matchings and merge each pair into one, recursively until a single matching remains. On the paths and even cycles of each two-matching union, delete each edge independently with probability \((\log\log N)^{-2}\). Discard every surviving component longer than \(l=\lceil(\log\log N)^4\rceil\), and on each remaining component choose a fair alternating class. A one-edge path has one empty class. Each copy entering a merge is retained with probability \((1-o(1))/2\) to \(1/2\); indeed to lie in a long surviving component it must belong to a contiguous run of at least \(l/2\) undeleted edges in one direction. Over \(O(\log\log N)\) levels the cumulative multiplicative loss is \(o(1)\). Consequently the conditional probability of entry \((h,y)\) being chosen is \((1\pm o(1))a_{hy}\). Copies of the same entry are mutually exclusive in the final matching.

Conditional on protections and the deterministic initial coloring, every decision uses only random bits within distance \(O(l\log\log N)<H/10\) in the bipartite conflict graph. At each level use independent deletion and class coins keyed by the level, pair, and original copy; use the class coin at the least-labeled surviving copy of each short component. To detect a long component only \(O(l)\) nearby edges are needed. This proves locality by induction. Regard the two kinds of conflict vertices as unordered pairs of names in \(\mathcal Q\). Each step moves one coordinate along an edge of \(\mathcal Q\); hence conflict distance dominates the minimum sum of \(\mathcal Q\)-distances over the two possible pairings. In particular events at vertices of distance \(>H\) in this latter metric are conditionally independent. Conditional intensities \(a_{hy}\) use only the two endpoint protection bits, even though the initial edge coloring need not be local.

\subsubsection{5. Checking the statistics}\label{src-local:Joint-pins:checking-the-statistics}

We give the details of how approximation survives the two sources of randomization. For a selected hub entry provisionally use mass \(q_h/w_h\) before permuting its actual pins. For a physical pair use its availability indicator (one minus matching occupancy, except at used pairs and loops); for a slot use one minus matching occupancy, zero if already occupied by skeleton or deterministically forbidden. All products below refer to at most two matching events, or to one matching event times indicators of protected slots. In single-event formulas below, expectations of sums of entry indicators can be used for occupancy since this is a matching.

First condition on the protections. At separated endpoints replace entry indicators by their \(a_{hy}\) and occupancy indicators by the corresponding sums of \(a_{hy}\), with error in conditional expectation at most \(o(1)\) times the corresponding mass for an entry, or \(o(1)\) for an occupancy. Products at distance \(>H\) have the product expectations by locality. Next average over protections. A permissible \(a_{hy}\) has expectation \((1+\zeta)A_{hy}+O(1/K_0)\). For separated endpoints the sets of protection bits are disjoint. Thus products receive exactly the same replacement by the base weights up to \(O(\zeta)+o(1)\) relative errors on \textbf{entries} and additive errors on \textbf{occupancies}: every positive base weight is \(\Omega(1/\log N)\). Sums of weighted entry expectations in each test are \(O(N)\), by \(\sum_g q_g\le nN,\ \sum_{g\in i}q_g\le n\) and bounded densities. This also bounds the corresponding sums conditional on all protections, up to a fixed factor. The comparisons are with the \emph{surviving} entries before random protection.

Here and in the application of these replacements we use the following concentration justifications.

\begin{itemize}
\tightlist
\item
  Tests made of \(N^{1+o(1)}\) summands of size \(N^{o(1)}\), with each conflict vertex appearing in at most \(N^{o(1)}\) summands, concentrate to additive \(o(N)\) with superpolynomially small failure. At the merge stage, conditional on protections, and separately at the stage evaluating the polynomial of conditional intensities over the protection bits, there is a dependency graph of maximum degree \(N^{o(1)}\). Indeed the conflict graph has maximum degree \(O(\log N)\) since a guest or host has that many hubs. Its radius-\(H\) balls have size \(N^{o(1)}\). The claim follows by coloring this dependency graph greedily, then applying Hoeffding within each class at threshold \(N^{3/4}\), and summing the errors. This also handles extra protection bits if each occurs in only \(N^{o(1)}\) terms.
\item
  Nonhub skeleton summands with weights \(q_v\) up to \(cN/\log N\) use a different argument. At a fixed \(y\), tests on slot indicators \((i,z)\) for the nonhub vertices at \(y\) are independent across those guests conditional on protections: the guests are at pairwise distance \(>10H\), so the unordered pairs \((i,z)\) are separated. The conditional-intensity polynomials for these distinct slots are likewise independent over protections. For a fixed guest \(i\) and target \(z\), the physical pairs \(\{y,z\}\) for its distinct nonhub placements \(y\) are separated for the same reason. In either case the sum of the relevant \(q_v\)'s is \(O(N)\) by §3 or by the individual guest bound, so Bernstein gives error within any fixed multiple of \(N\) with polynomially small failure of arbitrarily high degree by choosing \(c\) small. Pure protected-slot tests at a fixed \(y\) have the same bound.
\end{itemize}

The following is a test-by-test verification, including the locations of the independence requirements.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each \(h\), count the chosen entries. They total \((1+\zeta+o(1))w_h\). Indeed only \(N^{o(1)}\) positions were deterministically removed, the row \(O_h\) has mean one, rounding loses \(O(N/K_0)\), and the first concentration bound is \(N^{3/4+o(1)}=o(w_h)\). The cumulative multiplicative error of merges is \(o(1)\).
\item
  In (2), the mean mass at \(y\) from \(h\) is approximated by \((q_h/w_h)A_{hy}=q_h O_h(y)/N\). At any fixed \(y\), only \(N^{o(1)}\) hubs have deterministic losses there: those at \(y\), those with guests near \(y\) or using it in the skeleton, those whose physical pair is a skeleton edge, and exceptional guests. Their total ideal mass is \(N^{o(1)}\). The nonhub part was handled in §3.
\item
  In (3), \(\{y,z\}\) and \((i,z)\) are separated because \(i,y\) are far. Ignore the \(N^{o(1)}\) bad partners and deterministically excluded or exceptional slots of guest \(i\). Then use the replacements \(R_{yz}\mapsto r(y,z)\) and \(M_i(z)\mapsto G_i(z)\). Each fixed vertex of the conflict graph occurs in at most a bounded number of these event pairs.
\item
  In (4) use the slot product \((i(h),y),(i(h),z)\). Its distance is at least \(\operatorname{dist}_{\mathcal Q}(y,z)>H\). Only \(N^{o(1)}\) hubs are lost by deterministic exclusions or exceptional slots at \(y,z\), costing \(N^{o(1)}\) in ideal masses. At fixed \(y,z\), each slot can occur at most \(O(\log N)\) times in the sum. The nonhub charges use the second concentration argument, with total losses \(o(N)\) from forbidden or exceptional slots by §§3--4.
\item
  In (5) a selected hub entry at \((i,y)\) and a physical pair \(\{y,z\}\) are separated because \(i,z\) are far. For each hub of \(i\), \(N^{o(1)}\) target positions \(y\) are exceptional or bad, and there are \(O(\log N)\) hubs of this guest; thus omissions cost \(N^{o(1)}\). Again each endpoint occurs in at most \(O(\log N)\) terms. For the nonhub part use the second concentration argument and §3. The separate bad-partner bound follows directly from §3 for nonhubs and counting the \(N^{o(1)}\) bad positions with mass \(O(\log N)\) per hub entry for the provisional masses.
\item
  For the first test of (6), retain only sources whose slots at \(x,z\) were both protected and not deterministically forbidden. These protection events are independent of the two endpoint protections of the entry \((h,y)\) since \(x,z\ne y\), even for a bad pair. The conditional-intensity calculation therefore gives a lower bound \(\rho^2\sum_g q_g O_g(y)/N-O(\zeta N)-o(N)\), with the nonhub part subject to the chosen small fixed errors. Here the deterministic exclusions at \(x,z\) cost \(o(N)\) by §3 for nonhubs and the preceding counts for hub entries. The lower bound is linear since \(\sum_g q_g\ge(\theta-o(1))nN\). For the other tests of (6), use protected physical pairs and slots directly: over distinct possible tips the trials are independent, apart from omission of the \(N^{o(1)}\) deterministically unavailable positions. Each eligible trial has probability at least \(\rho^3\). This proves all the margins with a positive \(\kappa\) depending only on \(\theta,\rho\), on taking errors sufficiently small.
\end{enumerate}

These tests require polynomially many events, including tests with any of the bounded coefficients used below. The errors \(O(\zeta N)+o(N)\) and the arbitrarily small fixed concentration errors can be taken much smaller than \(\eta N\).

\textbf{Exact hub counts.} Conditional on the matching, mark chosen entries independently with probability \(4\zeta\). Each hub has at least enough marks to delete its surplus with high probability by the first count and Chernoff. Delete any such number of marked entries. The absolute change of an indicator product is bounded by the sum of the marks at its previously occupied events (including the entry itself when tested). For a term consisting of an entry times an availability, count this change only if that entry was chosen originally. Thus the total expected absolute changes are \(O(\zeta N)\) in each test, by the unweighted term counts or the total provisional masses in the row or guest (bounded by (2) or the hub counts). The same concentrations apply: in the light tests a mark affects \(N^{o(1)}\) terms, and for the heavy nonhub tests distinct relevant slots or distinct physical pairs have distinct occupying entries. Consequently all the required errors remain within the prescribed precision after first choosing \(\zeta\) sufficiently small. The protected intersections are unaffected except for the lost anchor masses.

\textbf{Actual pins.} Independently for each hub uniformly permute its \(w_h\) pins to its final selected sites. Each provisional mass is the conditional mean of the new one. At one site \(y\), at most one pin per hub contributes, so Bernstein with bound \(cN/\log N\) and total mean \(O(N)\) gives the required simultaneous errors. In a test over one guest as in (5), expose each hub's pins in nonincreasing order of leaf counts, one after another. For a pin of count \(q\), a swap between any two choices displaces a remaining pin of count at most \(q\); the exposure martingale jump for a linear test with coefficients of absolute value at most one is at most \(4q\). The sum of squared jump bounds is \(O(cN^2/\log N)\) since this guest has at most \(n\) leaf requests. Azuma therefore applies to each such test, including bad-partner mass. The conditional means use only the already fixed physical and slot masks. Taking \(c\) sufficiently small for all these polynomial tests proves (2)--(6) at the actual loads.

\subsubsection{6. Fractional assignment and exact finish}\label{src-local:Joint-pins:fractional-assignment-and-exact-finish}

For a positive request at \(y\) in guest \(i\) there is a unique source \(g\) contributing there. Permit only \(R_{yz}M_i(z)=1\); on these legal triples with nonbad pair use the preliminary rule \FitDisplay{
 P_{yiz}=\frac{J_g(y,z)}{N O_g(y)\,r(y,z)\,G_i(z)}.                  \qquad\text{(7)}
} On a legal bad pair use instead \FitDisplay{
 P_{yiz}=\left(2\sum_{j}w_{yj}M_j(z)\right)^{-1}.
} All legal entries are between fixed positive multiples of \(1/N\), including on bad pairs by (6). In invoking our tests, divide coefficients by the necessary fixed constants, and extend ratios at forbidden arguments by bounded values. For a nonexceptional guest all formulas are valid everywhere; for an exceptional guest the actual contributing hub has \(y\) nonexceptional and only nonexceptional tips \(z\) are allowed. The deterministic exceptional-guest terms in (4) contribute only \(o(N)\) to ideal sums over sources.

\begin{itemize}
\tightlist
\item
  By (3) and the row identity for \(J_g\), \(\sum_z P_{yiz}=1+O(\eta)+o(1)\). There are only \(N^{o(1)}\) bad partners per host.
\item
  By (4) each nonbad directed column \(\sum_i w_{yi}P_{yiz}\) on a residual edge is \(K(y,z)/r(y,z)+O(\eta)+o(1)\). Each bad directed column is \(1/2\) exactly. Thus the two directions total \(1+O(\eta)+o(1)\).
\item
  By (5) and its bad-partner bound, the load for guest \(i\) at an allowed tip \(z\) is \FitDisplay{
       \sum_y w_{yi}P_{yiz}\le
       \sum_{g\in i}\frac{q_g L_g(z)}{N G_i(z)}+O(\eta)+o(1).
  } Here the \(G_i(z)\) factor is fixed when summing over \(y\); no independence of that slot and the rest of the packing is being asserted. By (1) this load is at most \(1-\delta/3\) for sufficiently small errors. At forbidden tips it is zero.
\end{itemize}

The exact edge count gives \(\sum_yD_y=e(R)\): we have spent \(E_B\) skeleton edges and precisely \(\sum_h w_h\) pin edges, with all remaining edges single leaf requests. The remaining directional and exchange conditions are (6). Hence \url{Fractional-transfer.md} §1 applies with a fixed positive margin depending only on \(\theta,\rho\), taking \(\eta\) small and then \(c\) sufficiently small. Every remaining request is paid once, every guest remains injective, and every edge of the complete host is used. \(\square\)

\textbf{Scope of the argument.} The terminal law concerns one leaf edge per request, not the unrestricted interior of a tree. Inserting a new layer of nonleaf vertices needs an additional simultaneous embedding with the right distribution of its child anchors. No such assertion is implicit here.


\subsection{Common atom exposure: proof of the adaptive and quantitative steps}\label{src:Exposure-and-errors}
This is the detailed averaging argument for \hyperref[src:Atom-bulk]{Shared Partial Embedding} §§3a--6, used in both \hyperref[src:Atoms]{S} and \hyperref[src:Path-tilt]{P}. It retains the construction in \emph{Shared Partial Embedding} §§1--5, the asymptotic hub threshold, the ordinary matching and the separate terminal completions. It needs neither a numerical cutoff nor a change in the hypothesis on the other guests. The letter \(G_i\) here is the \textbf{normal slot tag} in \emph{Shared Partial Embedding}, not the vacancy probability called \(G_i\) in \emph{Joint Laws for Pins and Ordinary Vertices} (JP).

\subsubsection{1. Choice order and deterministic masses}\label{src-local:Exposure-and-errors:choice-order-and-deterministic-masses}

First fix the supply, kernel and terminal parameters, including the A-stage parameters in P. Fix \(\chi,\epsilon,\sigma\) as in \emph{Shared Partial Embedding} (the P raw probabilities and slack \(a\) replace the first two). Write \(C\ge 10\) for a common bound on allowed densities, inverse one-site densities, transition densities, and inverse positive normal, backup, direct, secondary and shadow color probabilities. Increase it to cover each constant in a bounded test after rescaling. It is independent of the structural parameters below. Use \FitDisplay{
    \zeta\downarrow0,\qquad 0<\eta\le\zeta^2,\qquad
    q=\sqrt{\zeta}+\eta/\zeta,\qquad T=N/\log^{10}N.
} Symbols \(O_C\) allow only the preceding fixed parameters. In particular they do not depend on \(K\). In \(o(1)\) all parameters are fixed before \(N\to\infty\).

Choose \(K\) after \(\eta\) so large that there are at least \(40/\eta\) dyadic values in \([K^{1/4},K^{1/2}]\), and \(4/\sqrt K<\eta/4\). Then choose \(J\ge 4000K^2/\eta\) in the old threshold list. For either list, the sum over scales of threshold times number above threshold is at most twice the degree sum, hence at most \(2N\). Pruning marks number at most \(N/K\) per guest. Adding high-degree marks and the branching closure at most doubles the combined count, so the number \(a_i\) of new anchors satisfies \(a_i L_i\le\eta N\). The old skeleton with at most two extra marks in P satisfies \(|B_i|KT_i\le\eta N\) eventually, using \(|B_i|\le20K(|H_i|+2)\), \(K^2T=o(N)\). No old--old bridge survives the size cut. On cropping in P, splitting a component can only delete links, not create more old attachments. Reorient the remaining forest; root at an old vertex if unique, and choose the meeting point next to one old end in the link order if there are two. This can be done \textbf{before} exposing any hub matching, pins or new images.

The following mass bounds hold per guest.

\begin{itemize}
\tightlist
\item
  There are at most \(2a_i\) links, at most \(5a_i\) link-degree-plus-new-position charges, and at most \(|B_i|\) meeting anchors. Nonhub skeleton vertices and meeting anchors together carry at most \(2\eta N\) units of original degree weighted by \(K\), by the preceding bound. At most \(2a_i\) special positions carry mass \(\sum(1+d_v)\le 2a_i(1+L_i)\le4\eta N\). \emph{Shared Partial Embedding} with exceptional primary (skeleton or meeting) have total mass \(\sum(1+d_v)\le6\eta N\): each attachment accounts for at most \(3K\), even if every edge in its atom has to be discarded. Here \(d_v\) counts ordinary incidences.
\item
  In \textbf{all} atoms together \(\sum(1+d_v)\le 3(n+1)\), by summing incidences before grouping; each atom's internal edge is charged at most twice. Group the mass once at the primary, once at the secondary where present, and independently at each earlier linked predecessor and its earlier linked predecessors. Include \textbf{both} direct and bridge steps. For each such depth \(j\le2\) the total is at most \(2^j 3(n+1)\) for either starting assignment, since there are at most two earlier neighbors. Use the same arrays for primary-edge counts \(m_a\), for which \(\sum m_a\le n\) and \(m_a\le T_i\). These bounds apply even when one predecessor carries a positive fraction of all roles of its guest. There is no bound \(KT_i\) on this \emph{regrouped} mass; it will only be used with the all-guest scaling or small-set test.
\item
  A primary or secondary \textbf{itself} carries at most \(3KT_i\) ordinary role mass, by its number of incident atoms. This upper bound is used only in concentration estimates, never as a multiplier for a fixed error.
\end{itemize}

The JP kernel formulas use normalized loads \(w_h/n\). Sorted insertion excludes polylogarithmically many hosts, and unused hosts are eligible, since all played edges so far join occupied hosts. In the \(t_*>1\) case \(w\le b\le\tau+o(1)\) and \(t_*=w+b\) imply \(w\ge S-o(1)\); all loads are at least \(w\). For \(d_g\ge b\) the full range has width at most \(b\); for \(d_g<b\) the ordinary range has width at most \(w\le d_g\). Substitution in JP §1 gives strict density margins, since \(1-a_{\rm law}\) there is fixed, and the full mean differs from the ordinary mean by \(o(1)\). For \(t_*\le1\), \(J_g\) is the sum of two nonnegative terms and is bounded below by \(\min(a_{\rm law},(1-a_{\rm law})/S)\) by linearity in \(t_z\). The sorted-load check also bounds the hub multiplicity and the exceptional guest count by powers of \(\log N\).

Use this precise exceptional-law convention: on an exceptional guest restrict the joint law of ordinary transitions to the ordinary square and normalize by its total mass, then use its own marginals and conditionals. For the exceptional guest's pins and new anchors use the corresponding restricted first marginal. The change on allowed arguments is \(O_C(N^{-1+o(1)})\), by summing the deleted rows and columns and using the formal bounded formulas, even where formally signed. Keep skeleton placements as in JP. In an exceptional guest, if an exceptional primary skeleton image is itself forbidden by this restriction, start its free child from any bounded ordinary marginal and continue by the restricted transitions. Its roles belong to the exceptional-primary error above. The formal and restricted ideal ordinary edge laws differ in aggregate by \(o(1)\) at a fixed ordered pair and \(o(N)\) in a host degree: at most \(N^{1+o(1)}\) edges of exceptional guests, each marginal at a pair \(O_C(N^{-2})\). This last bound is for \textbf{ideal} laws. For actual exceptional-primary attachments use the separate host charge below. Do not discard outgoing hub counts at an exceptional host: they can be linear; they are counted exactly as \(nt_y\). If a pin is excluded at an exceptional target, its source guest was exceptional, and both hosts carry hubs of exceptional guests. Apart from these bad pairs, restriction affects a permissible pin sum only by the stated normalization or by deleting positive terms.

\subsubsection{2. Conditional expectation is not adaptive independence}\label{src-local:Exposure-and-errors:conditional-expectation-is-not-adaptive-independence}

After placing the skeleton, keep the guest and host names distinct. In \(\mathcal Q\) both degrees are polylogarithmic, so every fixed multiple of \(H=\lceil(\log\log N)^8\rceil\) has balls of size \(N^{o(1)}\). A skeleton step has probability \(O_C(1/N)\) at one host: its occurrence cap \(\lceil\log^{20}N\rceil\) deletes \(O_K(N/\log^{10}N)\) labels and all other exclusions are subpolynomial by the bounded-radius incidence counts in JP §3. For \(O_K(N\log^{10}N)\) steps, the exponential moment at 1 bounds the probability of a hit of the cap, at one host, by \(\exp(O_K(\log^{10}N)-\log^{20}N)\). Up to stopping, expected \(K\)-weighted skeleton degree at each host is \(O_C(\eta N)\), with maximum jump \(KT\) and variance sum \(O_C(KTN)\). The same charge estimate later applies at meeting anchors. Thus the actual per-host charge is \(O_C(\eta N)+o(N)\) simultaneously. Incidence and distance prohibitions used for slots and physical pairs have \(N^{o(1)}\) exceptions per name, in either direction. In particular an exceptional guest forbids only the exceptional host set for ordinary assignments. Do not apply a physical admissibility test to the act of placing a pin; it needs a permissible slot and an unused pair.

For a permitted pin with slot \(s=(i,u)\), physical pair \(t=\{x(h),u\}\), protection probabilities \(\rho_s,\rho_t\) and protection bits \(P_s,P_t\), put \FitDisplay{
  c_{hu}=(1+\eta)A_{hu},\qquad
  f_{hu}=\frac{(1-P_s)(1-P_t)}{(1-\rho_s)(1-\rho_t)} .
} Conditional on \textbf{all} protections, its selection probability is \(c_{hu}f_{hu}(1+o(1))\), uniformly. Indeed each positive \(A_{hu}\) is \(\Omega_C(\log^{-11}N)\) eventually. Rounding down at denominator at least \(\log^{40}N\) is a vanishing relative error. The two-matching merges lose a fraction \(O((\log\log N)^{-2}+2e^{-(\log\log N)^2/2})\) per level before the fair half choice, over \(O(\log\log N)\) levels. Parallel copies are mutually exclusive. The conditional assertion holds even if the original edge coloring depended on every protection. The same point holds for any of the normalized color indicators: its conditional mean is, up to uniform \(o(1)\), the deterministic conditional color probability on a vacant resource multiplied by \(1-\sum c_{hu} f_{hu}\) for the entries there, and divided by its prescribed color probability. Use the forced color instead on protected resources. These are uniformly bounded functions of the protections at that resource and the endpoints of its entries. Their means over the protections are exactly one for normalized tags, by the unconditional vacancy formula \(v_e=1-\sum c_{hu}\); raw indicators retain their prescribed means. The normalized pin indicator is potentially polylogarithmic, but its conditional mean is bounded.

Use unordered addresses \(\{i,u\}\), \(\{x,u\}\); distance is the smaller total over the two coordinate matchings. Each merge-graph step moves one name by one \(\mathcal Q\)-edge. As in JP §4, inspecting one merge uses radius \(O((\log\log N)^4)\); the total radius is \(o(H)\) by induction on the levels (use original copy identifiers for the random bits). Thus products at distances \(>2H\) have independent random neighborhoods \textbf{conditional on protections}. Their bounded conditional means can then be replaced by products of the local functions just described, at uniform additive \(o(1)\) for any fixed number of factors. These functions use disjoint protection bits. This is a two-stage argument, not unconditional independence of the merge outcomes. For an extra protection test only disjointness from the local intensity bits is required. This covers slot protections at other positions of the same guest, and in P the physical protection \(vy\) against the slot at \((i,y)\) whenever \(v\) is not a hub image of that guest.

The precise use of averaging is this: for \(d\ge1\) variable names, \(N^{d+o(1)}\) terms, at most \(N^{d-1+o(1)}\) terms per address, coefficient sizes \(N^{-d+o(1)}\) and total absolute coefficient \(O_K(1)\), replace separated tags by their means to error \(o(1)\). At either stage above the dependency graph has degree at most \(N^{d-1+o(1)}\). If colored into \(r\) independent classes, Hölder applied to the moment generating function and then Hoeffding give tail \(2\exp(-2t^2/(r\sum b_j^2))\), where \(b_j\) are the term ranges. The denominator is \(N^{-1+o(1)}\). This permits \(t=N^{-1/5}\) and a union over every predetermined polynomial list, including all possible choices of the bounded number of fixed names in the calculations below. The uniform \(o(1)\) conditional-mean replacement is summed against absolute coefficients, not multiplied by the number of terms. An adaptive choice among the simultaneous bounds is permitted; an arbitrary adaptive coefficient array is not.

Here and below one must not insert \(1/W_h\) as a deterministic coefficient. Applying this rule first to the absolute counts gives \FitDisplay{
  \max_h\left|W_h/[(1+\eta)w_h]-1\right|=o(1).
} For instance, divide the count by \((1+\eta)w_h\); the ideal coefficients are \(O_h(u)/N\) and omitted partners cost \(N^{-1+o(1)}\). For any subsequent signed sum use the deterministic denominator \((1+\eta)w_h\) twice, on the coefficients and on an absolute majorant. If the majorant sum is \(O_C(1)\) on the required scale, replacing the denominator by \(W_h\) now costs \(o(1)\) \textbf{even if the coefficients are concentrated on very few hubs}. In particular for a given host \(y\), \(b_h=\sum_{a\in h}b_a\), per-guest total \(O_C(N)\), the normalized version of (B) has coefficient \FitDisplay{
       \frac{b_h O_h(y)}{N^2}
} on the normalized pin tag. It is \(O_C(1/N)\) per guest in absolute total and \(O_C(1)\) overall. At most \(N^{o(1)}\) terms use one slot, and the same holds after multiplication by \(G_i(z)\) for fixed far \(y,z\): the two slot addresses have distance at least \(\operatorname{dist}(y,z)\). Omitting inadmissible entries or slots costs \(N^{-1+o(1)}\). For the majorant one can remove \(G_i(z)\) and pay its constant supremum. The analogous single-pin sum over \(u\) has coefficients \(O_h(u)/N\) with bounded modifiers. This proves the asserted normalizer replacements both for (B) and for summing over an individual injection.

\subsubsection{3. Adaptive exclusions and replacement of random positions}\label{src-local:Exposure-and-errors:adaptive-exclusions-and-replacement-of-random-positions}

Stop at the first violation of the per-host occurrence and link-charge bounds. The pin placements use injection into all \(W_h\) entries; none are released before the final subtraction. Free-pin link masses at one target have conditional mean \(O_C(\eta N)+o(N)\) by (B), independent across hubs, with one contribution at most \(T\) per hub. The same bound holds for actual charges by Bernstein. At a new-anchor step, \(i\) and the at most two earlier direct-neighbor labels are pairwise far. In the only case with two, one is an old nonhub skeleton image, the other a distinct old image or a new one kept far from that skeleton. The full normalized weight sum in (A) is \(1+o(1)\) by §2 for every possible tuple of those names. Exclusions cost at most \FitDisplay{
   O\bigl(\eta+\zeta+\eta/\zeta\bigr)N+N^{o(1)}
} labels: previous new positions of this guest, direct edges at at most two predecessors, saturated hosts by the total \(10\eta N^2\) charge bound, and distance or link-pair prohibitions. The number of saturated partners at a fixed earlier endpoint is \(O(N/T)\). Skeleton and pin positions already have shadow tag zero. The summand is at most \(C^4\); hence denominator divided by \(N\) is \(1+O_C(q)+o(1)\) and every conditional choice costs at most \(2C^4/N\). Conditional on the past, expected total new charges at a host are \(O_C(\eta N)\) in compensators. With jumps at most \(1+T\) the probability any cap is reached tends to zero, by the same stopped estimate as for skeletons. This justifies using at most \(2\zeta N\) prior charges throughout. It also proves the meeting-anchor charge estimate, with jump \(KT\).

Two uniform bounds will be used, each at its own scale.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every set \(Y\) of at most \(10\zeta N\) hosts, the total mass of anchors landing in \(Y\), for any of the arrays of §1, is at most \(O_C(\sqrt\zeta)N^2\). For a fixed \(Y\) the sum of the conditional expected masses is at most \(O_C(\zeta N^2)\) by (B) summed over \(Y\) for pins, and the conditional point bounds otherwise. Injections at different hubs are independent conditional on the matching. Scale each hub or anchor by a common constant times \(N\) so its mass is in \([0,1]\). Iterating \(\mathbb E(e^X\mid\mathcal F)\le\exp((e-1)\mathbb E(X\mid\mathcal F))\) gives tail \(\exp(-\Omega_C(\sqrt\zeta N))\), beating the entropy \(O(\zeta\log(1/\zeta)N)\) of such sets. The fixed test arrays are specified before these placements, not chosen to follow the observed labels. The conclusion does hold for adaptive \textbf{sets}, in particular the final direct neighborhood of a host, or its set of partners at the link multiplicity cap. This argument is needed for the grouped ancestor masses: multiplying the size of a ball by a claimed uniform small maximum per ancestor would not suffice.
\item
  For a fixed host, evaluate a prescribed contribution at a placement there, of size at most a fixed constant times its basic mass and zero elsewhere. For original masses \(\le O(KT)\) with per-guest total \(O(N)\), the conditional absolute expectations sum to \(O_C(N)\) by (B) or the conditional point bound. At pins, one hub contributes at most one hit. The variance sum is \(O_C(KTN)\); thus simultaneous deviations above \(\eta N\) have probability at most \(N^{O_K(1)}\exp[-\Omega_C(\eta^2N/(KT))]=o(1)\). The same applies to unrestricted evaluations over \textbf{one} guest with those mass bounds. For unrestricted all-guest tests divided by \(N\), the basic mass may be \(O(N)\), since each scaled jump is bounded and the absolute expected sum is \(O_C(N)\). For the unrestricted pin tests expose each permutation in decreasing basic mass order with zero-weight dummies for unused entries. An alternative choice is coupled by transposition of the current pin and one of no greater mass. The squared jump bounds therefore sum to \(O_C(KTN)\) in a guest, and \(O_C(N)\) after the all-guest scaling, so Azuma suffices. These tests may use fixed functions of the matching and colors and, for a new anchor, of its already sampled predecessors. No future restriction may be smuggled into the conditional mean.
\end{enumerate}

\subsubsection{4. Atom marginals and (C)}\label{src-local:Exposure-and-errors:atom-marginals-and-c}

Condition on the realized names needed by one atom, in the following precise sense: use the uniform estimates from §2 \textbf{for each possible tuple} of names, not independence conditional on selecting that tuple. The guest and its at most two attached anchors are pairwise far. Fix \(j\le3\) positions at permitted labels satisfying the pairwise distance requirements of \emph{Shared Partial Embedding} §5. Factor out the tags whose names are all fixed. Every other tag has at least one variable name; different resources give different pairs of names. Since distinct names in the atom and its incident anchors and guest are far, the remaining tags in a legal tuple are separated. Earlier direct-neighbor labels used for distance restrictions alone do not count as tags. With \(d=|A|-j\) variables, a specified address fixes at least one coordinate, and geometric omissions cost \(N^{d-1+o(1)}\) tuples if \(d>0\). After multiplying by \(N^j\) each coefficient is \(O_K(N^{-d})\), with absolute sum at most \(C^j\) by sequential exposure in parent-first order. Indeed at a specified position the conditional probability is at most \(C/N\), while summing over unspecified positions costs no factor. Apply §2 to the variable tags, and separately with \(j=0\) for the denominator. Treat \(d=0\) directly. Thus the scaled marginal equals the ideal conditional marginal times the fixed tags, up to \(o(1)\); a forbidden specification has zero mass. The fixed tags number at most \(j+(j-1)+2\le3j\) for \(j\ge1\), using the forest property. Consequently \textbf{every} one-, two- and three-position bound is \FitDisplay{
                      (C^{4j}+o(1))N^{-j}.
} The same holds for backups. The \(O_K(1)\) full-tuple coefficients and ranges have affected only vanishing errors. The \(o(1)\) here is uniform over all atoms, target choices, anchor images and earlier direct labels since the tuple list is polynomial for fixed \(K\).

For (C), divide the estimates into single guest and target tests with \(|b_v|\le 1+d_v\). At a slot where \(G_i(y)=0\) both sides are zero. Else \(i,y\) are far. Charge exceptional primaries and special positions on both sides by §1 and the one-position bound, at cost \(O_C(\eta)\). On an ordinary remaining role the conditional formula, after removing the fixed slot tag, is \FitDisplay{
       \pi_v(y\mid u) E(u,y)^{\mathbf1_{\rm first}}
} subject to the distance restrictions. An unattached atom needs no \(u\). \textbf{Before} doing the following averages, drop the condition involving a later secondary image. This gives an upper estimate for nonnegative coefficients. For a two-sided estimate record the loss separately below.

For a free pin apply the one-guest test of §3(2) to \(N\) times this expression grouped by its primary. The coefficient after multiplying by \(N\) is bounded by \(C^2\); the basic mass is at most \(3KT\). Its injection mean involves \(\sum_u I_h(u)/W_h\) times the expression. Use §2 with the absolute majorant first. The addresses \(\{i,u\},\{u,y\}\) are separated because \(i,y\) are far. This gives \(\pi_v(y)\) with error \(o(1/N)\) per role. At a new nonmeeting primary, an earlier direct predecessor \(p\) if present is known. When \(p\) is close to \(y\) this role is prohibited. Otherwise average the conditional numerator in \(u\): \FitDisplay{
  N^{-1}\sum_u O_0(u)U_i(u)D(p,u) E(u,y)^{\mathbf1_{\rm first}}\,N\pi_v(y\mid u).
} Omit \(D\) when absent. The fixed names \(i,p,y\) are pairwise far, so §2 applies for every tuple, and removal of the adaptive exclusions on \(u\) plus normalization costs \(O_C(q)+o(1)\) by §3. The conditional sum gives \(N\pi_v(y)\) to that accuracy. Multiplication by the bounded frozen slot tag does not require any conditional-independence assertion.

For \(h_i(y)\) charge \((1+d_v)/N\) per role whenever a secondary or a primary's earlier direct predecessor is close to \(y\). Its row sum is \(N^{o(1)}\) by ball size and the per-guest total mass. Its column sum is \(O_C(\sqrt\zeta N)\) by §3(1) applied at the appropriate grouped anchors. This proves \FitDisplay{
 \sum_{v\in i}b_v p_{A(v)}(v\mapsto y)
 =G_i(y)\sum_{v\in i}b_v\pi_v(y)
   +O_C(q+h_i(y))+o(1).
} For nonnegative coefficients the upper estimate omits \(h_i(y)\), since the omitted placements and ideal terms were nonnegative. This distinction is essential for individual normal-slot capacities.

\subsubsection{5. Host test (E), with and without the extra slot tag}\label{src-local:Exposure-and-errors:host-test-e-with-and-without-the-extra-slot-tag}

Fix \(y\), and if used a fixed \(z\) far from \(y\). Write \(W_i^\circ=1\) or \(G_i(z)\), and let \(b_a\le C m_a\) be a nonnegative deterministic weight after the skeleton is fixed, for a primary \(a\). The claim, \textbf{in units of one after division by \(N\)}, is \FitDisplay{
 N^{-1}\sum_{a:\,a\mapsto y} b_a W_i^\circ
   =N^{-2}\sum_a b_a O_{g(a)}(y)+O_C(q)+o(1).                 \qquad\text{(E')}
} Exceptional primaries contribute \(O_C(\eta)+o(1)\) on the left by the host charges of §§2--3, and on the right by §1. Free pins follow from the fixed-host test in §3(2) and (B) in §2, with the extra slot tag \textbf{inside} its pin-tag test.

For each other new primary \(a\), replace the actual summand by its conditional mean at the step \(a\) is sampled. This uses the fixed-host bound of §3(2) on \(m_a\), not on descendants. Replacing the denominator of (A) by \(N\) costs \(O_C(q)+o(1)\) in total, since \(\sum b_a=O_C(N^2)\). On omitting the eligibility condition at \(y\), the resulting expression for these anchors is \FitDisplay{
   N^{-2}\sum_a b_a O_0(y) U_i(y) W_i^\circ D(p_a,y),           \qquad\text{(F')}
} with \(D=1\) when there is no earlier \textbf{direct} predecessor. To bound the error from this omission divide each of the following unscaled masses by \(N^2\), then pay only the bounded factors in (F').

\begin{itemize}
\tightlist
\item
  \(N^{o(1)}\) guests close to \(y\) or with a skeleton label near \(y\) cost \(N^{1+o(1)}\). Earlier use of \(y\) as a new anchor concerns at most \(2\zeta N\) guests and costs \(O_C(\zeta N^2)\). Occupied pin and skeleton slots already have \(U_i(y)=0\).
\item
  For an earlier \textbf{linked} neighbor or one of its earlier direct neighbors too near \(y\), use the depth-one and depth-two grouped masks of §1 and the ball about \(y\) in §3(1). A bridge predecessor matters even without a \(D\) in (F'). These losses cost \(O_C(\sqrt\zeta N^2)\).
\item
  Earlier direct neighbors having used their physical edge to \(y\) lie in the final direct neighborhood of \(y\), of size at most \(2\zeta N\). Earlier linked neighbors at pair cap lie in the final set of size \(O(N/T)\). Both sets are allowed in §3(1). No per-host charge cap is hit.
\end{itemize}

This controls the lower as well as upper comparison; we have not conditioned any first-stage mean on a future forbidden set.

Now remove \(D(p_a,y)\) in (F') for predecessors that are \textbf{not} skeleton vertices. Group children by their predecessor \(p\), with \(c_p=\sum_{a:p_a=p} b_a\). This may be order \(N\) for \textbf{one} predecessor, but \(\sum_{p\in i}c_p=O_C(N)\). The multipliers \(U_i(y)W_i^\circ\) are frozen after the initial colors, before sampling the predecessor. At a new predecessor, omit groups where \(y\) is close to one of its own earlier direct neighbors; the event is already known at its sampling time and the total omitted mass is bounded by the depth-two estimate. At the other groups, the full numerator for the conditional mean of \(D(p,y)\) is \FitDisplay{
    N^{-1}\sum_v O_0(v)U_i(v)D(v,y)\prod_{r\in P(p)}D(r,v).
} Here \(P(p)\) contains at most two earlier direct images. All of \(i,y,P(p)\) are pairwise far whenever \(U_i(y)\ne0\), by the preceding exclusion and the meeting order. Hence the full numerator is \(1+o(1)\) by §2 simultaneously for all such tuples. Exclusions of \(v\) and denominator changes cost \(O_C(q)+o(1)\). The all-guest scaled estimate of §3(2), with mass \(c_p\), replaces the realized \(D\) by this conditional mean within \(\eta N\) in the scale divided by \(N\), hence \(\eta\) in (F'). For a free-pin predecessor the analogous mean is \FitDisplay{
      \sum_v I_h(v)D(v,y)/W_h = 1+o(1);
} use the absolute-majorant argument and \(\operatorname{dist}(i,y)>10H\), followed by the scaled injection estimate. Crucially \(W_i^\circ\) is not being asserted independent of any of these samples. The estimates are for the \(v\)-sum with \textbf{all possible fixed labels} and bounded frozen factors outside.

The last sum now has summands \(U_i(y)W_i^\circ\), with the extra \(D(p,y)\) \textbf{only for an old nonhub skeleton predecessor}, of fixed image \(p\). Group by guest and this skeleton predecessor if present. Coefficient per guest after division by \(N^2\) is \(O_C(1/N)\), total \(O_C(1)\). Each slot is in polylogarithmically many groups; each physical pair occurs only polylogarithmically often by the skeleton occurrence cap. Inadmissible groups cost \(N^{-1+o(1)}\), since each of \(y,z\) has subpolynomially many forbidden partners. For the three addresses \FitDisplay{
        \{i,y\},\quad\{i,z\},\quad\{p,y\}
} the first two are separated by the distance from \(y\) to \(z\), the first and third by the distance from \(i\) to \(p\). For the last two, the two candidate distance sums are \FitDisplay{
        d(i,p)+d(z,y),\qquad d(i,y)+d(z,p).
} Both exceed \(2H\), \textbf{even when \(p=z\) or \(p\) is very close to \(z\)}. Thus §2 finally replaces this product by one. This proves (E') with its extra tag and in the unweighted form. It would be incorrect to apply a separate mean-one assertion to a single tag at its realized adaptive address.

\subsubsection{6. Physical capacities and degree (G)}\label{src-local:Exposure-and-errors:physical-capacities-and-degree-g}

For a normal pair \(yz\), fix the orientation in which an internal guest edge is tested. Both slot tags must be nonzero, so \(i,y,z\) are pairwise far. Omit edges incident to special positions and in exceptional-primary atoms at cost \(O_C(\eta)+o(1)\) over the whole list by §1 and the two-position bound. The other fixed-position factors are \(G_i(y)G_i(z)E(y,z)\) and at most one physical tag from the primary to a first child. Multiply the point probability by \(N^2\) and average the primary as in §4 in each guest, using the internal edge count grouped at that primary. A direct predecessor close to either specified label prohibits the placement, so may be dropped in an upper bound. The unscaled error per guest is \(O_C(q/N)+o(1/N)\). Now strip the common edge tag and average \(G_i(y)G_i(z)\) over guests; their addresses are separated and weights are \(O_C(1/N)\) per guest. This gives the ideal joint sum for that orientation as an upper bound, up to \(O_C(q)+o(1)\) before restoring the common edge tag.

For primary edges at \(y\) directed to \(z\), omit first children which are also special. Each corresponds to a link and the charge bound gives at most \(2\zeta N\) such children at \(y\), each costing \(O_C(1/N)\). Exceptional primary attachments use the separate host bound. For the others the fixed factors are exactly \(G_i(z)E(y,z)\) when permitted. Apply (E') with \FitDisplay{
         b_a=N\sum_{v:\,v\text{ a first child of }a}
                    \Pr(v\mapsto z\mid a\mapsto y)\le C m_a
} and restore the common edge factor. This gives the ideal joint sum as an upper estimate. Add both orientations for both types. Each secondary edge separately has load \(O_C(\zeta)\) by the link cap on both endpoint hosts. The upper normal-slot estimate of §4 uses coefficient one.

At a host \(y\), count incidences of \textbf{ordinary edges only}. The total expected count is exactly the unscaled left hand side of (E') with \(b_a=m_a\), no slot factor, plus the left side of (C) with \(b_v=d_v\) summed over guests. The column loss in (C) is \(O_C(\sqrt\zeta N)\). The remaining \(G_i(y)\) is replaced by one over guests by §2 with coefficient \(O_C(1/N)\) after dividing the total by \(N\). This yields (G) as a two-sided estimate, to \(O_C(qN)+o(N)\). In S the summed two-orientation density is \(2M J^*/N^2\); in P it is \((1-1/N)(r-p)+O_C(\eta)+o(1)\) by (P1), with its independent last transition for the endpoint edges. The row sum of the respective ideal density is exactly the ideal incidence calculation, up to the same error scale. The degree lower estimate does not follow merely from upper capacities.

\subsubsection{7. Why the parameter order closes}\label{src-local:Exposure-and-errors:why-the-parameter-order-closes}

The pre-matching errors above are \(O_C(q)+o(1)\) on normalized scales. The number of atom positions is never multiplied into \(q\): exposure uses boundedly many \textbf{fixed} factors, and aggregation uses incidence totals or their depth-two copies. The powers of \(K\) occur only in uniform \(o(1)\) estimates for the atom law or its concentration, in jumps \(O_C(KT)\), in the deterministic inequalities already paid in §1, and in the subsequent matching or backup step. In particular \(\eta^2 N/(KT)=\eta^2\log^{10}N/K\) beats any fixed multiple of \(\log N\) after \(K,\eta\) are fixed.

Choose \(q\) small enough for all the fixed strict pressure margins and the required terminal tests before choosing \(K\). After \(K\), the hypergraph rank is \(\le2K+2\); its two-resource costs are \(O_K((1+T)/N)=O_K(\log^{-10}N)\) from the one-, two- and three-position estimates and link multiplicity bound in \emph{Shared Partial Embedding} §7. This is eventually below every subsequently chosen \(\kappa_{\rm match}/\log N\). Choose the matching error \(\nu\) \textbf{after} \(K\), so both any \(O_K(\sqrt\nu)\) losses and the backup failure bound are small enough. This needs no return to \(\eta\), \(K\), or a color probability. For (I), (J), (P2), (P3), multiply the (C) errors by bounded fixed slot observables and use their row/column bounds. The raw protection tests use the explicit two-stage exception in §2, with distinct original bits; no claim of independence of final vacancies is needed. Thus both S and P use this same calculation up to their respective terminal lemma inputs.


\subsection{A mixed-statistics matching lemma for bounded-rank systems}\label{src:Potential-nibble}
A variant of the elementary rounds in \emph{From Masked Fractional Endpoint Loads to Exact Assignment} §2. Here the extra point is to preserve \textbf{products} of assignment outcomes, for example an occupied anchor times a vacant slot, or two vacant physical edges. All weights and tolerances below are fixed independently of N except the individual assignment probabilities.

\subsubsection{Lemma}\label{src-local:Potential-nibble:lemma}

Fix B,C≥1 and α\textgreater0. There is a sufficiently small κ\textgreater0 depending only on these constants. Let a hypergraph have rank at most B and at most N\^{}C vertices, edges and tests. Parallel labeled hyperedges are allowed. Nonnegative weights a\_e have vertex sums at most one and, for distinct vertices u,v, pair sums at most b\_N=κ/log N. (Thus a bound O(1/log² N) or O(1/N) suffices automatically.)

At a vertex u an observable is any function f:{[}incident edges at u{]}∪\{∅\}→{[}−C,C{]}. For a matching M write M(u) for the assigned incident edge or ∅ if uncovered, and \FitDisplay{
 \bar f=f(\varnothing)+\sum_{e\ni u}a_e(f(e)-f(\varnothing)).
} A test consists of at most CN terms. A term is a product of at most B observables at \textbf{distinct vertices}, with observables allowed to depend on the term and the test. In one test each vertex occurs in at most C terms. Empty products and empty lists are allowed. For sufficiently large N there is one matching M such that in every test \FitDisplay{
  \left|\sum_{\text{terms}}\prod_i f_i(M(u_i))-
                \sum_{\text{terms}}\prod_i \bar f_i\right|\le\alpha N.
} The randomized algorithm of the proof gives all these estimates simultaneously with probability tending to one. One may presample its raw proposals independently for every hyperedge in every round before checking activity; the probability of a proposal for any one hyperedge over all rounds is at most a constant times its initial weight. All constants and polynomial exponents may be increased to a common B,C before applying the lemma. The pair hypothesis excludes, in particular, two compulsory resources which are always allocated together at a fixed positive rate.

\subsubsection{Proof}\label{src-local:Potential-nibble:proof}

It suffices to prove the claim for uniform rank B≥2: pad a shorter edge by fresh private vertices. For this padding we need a\_e≤b\_N, automatic on every edge of size at least two. For a singleton edge of larger weight first split it into labeled copies of weight ≤b\_N (and at most 1+1/b\_N copies), with identical observable values; the output projects back to a matching with the same tests. Omit empty edges as they are not incident to any observed vertex.

Fix small constants λ,β\textgreater0 and put s=1−λ(1+β). Use a fixed number J of rounds, starting with all vertices active. At the start of round l (l=0,\ldots,J−1), retain the induced active edges and give them weights a\_e\^{}\{(l)\}=a\_e s\^{}\{−(B−1)l\}. We will keep all active vertex sums at most 1+β. Mark each active edge independently with probability λa\_e\^{}\{(l)\}. Add to M all marked edges disjoint from every other marked edge. Remove all vertices of every marked edge, including collisions. For each vertex independently use an additional removal coin calibrated to give survival probability exactly s: the probability of avoiding all incident marks is at least s by the vertex bound. This gives a matching across all rounds.

All assertions within a round are conditional on its initial state. The total weight on any specified pair is O\_\{B,C,s,J\}(b\_N). For a fixed set of k≤B vertices the joint survival probability is s\^{}k(1+O\_\{B,C,s,J\}(b\_N)). Indeed in multiplying individual no-mark probabilities any edge touching two or more of the vertices has at most B copies of its factor, whereas joint avoidance uses a single copy; the sum of these repeated omitted probabilities is O\_\{B,C,s,J\}(b\_N), and the extra coins are independent.

We use the following elementary bounded-difference estimate for independent Bernoulli variables of probabilities p\_i. If changing the ith bit changes a function by at most b\_i, its deviation probability at threshold z is at most \FitDisplay{
    2\exp[-z^2/(2(V+bz))],\qquad V=\sum_i p_i b_i^2,\quad b=\max_i b_i .
} This follows from the exposure martingale: coupling each bit's alternatives with identical future bits gives increments at most b\_i and conditional variance at most p\_i b\_i², so the Bernstein--Freedman bound applies.

\paragraph{1. Preserve active fractional sums}\label{src-local:Potential-nibble:preserve-active-fractional-sums}

For every vertex u and every required observable there (also include the constant edge value one), track \(\sum_{e\ni u,\ e\text{ active}} a_e^{(l)} f(e)\). To estimate its value at the next round on surviving u, sum over currently incident edges, requiring just the other B−1 vertices to survive, without conditioning on u. Include the factor s\^{}\{−(B−1)\}. By the preceding survival estimate the conditional mean differs from the previous sum by O\_\{B,C,s,J\}(b\_N). The effect of a vertex coin at x≠u is bounded by a constant times the pair mass of x,u, and by zero at u itself. For an edge mark sum these bounds over its vertices. Each vertex is touched by coins of total probability at most 1+λ(1+β). The pair masses at u sum to at most (B−1)(1+β) and have maximum O\_\{B,C,s,J\}(b\_N). Thus b and V in the bounded-difference inequality are O\_\{B,C,s,J\}(b\_N), giving failure probability exp(−Ω(1/b\_N)) at any fixed tolerance. Take κ sufficiently small after the parameters and tolerance so this beats the required polynomial union bound. On surviving u this is the desired next sum. By taking the per-round tolerance small enough after J, all active sums stay within any prescribed small constant ξ of their initial values throughout, including total incident weights. Require ξ\textless β/2. The same holds for differences f(e)−f(∅), with harmless fixed factors.

\paragraph{2. A potential for each term}\label{src-local:Potential-nibble:a-potential-for-each-term}

For each occurrence of f at u give it value \(\bar f\) while u is active, and its actual assignment value f(M(u)) once removed. Removed vertices on collided marks or removed only by the extra coin have assignment ∅ forever. For an active u the chance a specified incident edge is accepted is λa\_e\^{}\{(l)\}(1±O\_B(λ)), by bounding the total marking probability of conflicting edges. Hence the expected change of this potential is O\_\{B,C\}(λ(β+λ+ξ)). Explicitly it is \FitDisplay{
 (1-s)(f(\varnothing)-\bar f)+
    \sum_{e\ni u}\Pr(e\text{ accepted})(f(e)-f(\varnothing)).
} Two distinct active vertices are both removed with probability at most O\_B(λ²)+O\_\{B,C,s,J\}(b\_N), by pair survival and inclusion-exclusion. On expanding the product of the updated potentials in a term, the linear terms use the displayed expected changes, and any term involving two or more changes requires both removals. Thus each test potential has absolute conditional drift at most \FitDisplay{
       O_{B,C}\big(\lambda(\beta+\lambda+\xi)N\big)+O_{B,C,s,J}(b_N N).
} The leading constant does not depend on s,J.

\paragraph{3. Concentration including isolated-mark interactions}\label{src-local:Potential-nibble:concentration-including-isolated-mark-interactions}

Fix one test and let U be its support of at most BCN observed vertices. Changing any single mark can change the accepted status of at most B other edges: those isolated before or after meeting the changed edge are pairwise disjoint on the side where they are isolated. The removal status of individual vertices can also change only within the altered edge. Thus O\_B(1) vertex outcomes change, so the potential sum changes by O\_\{B,C\}(1) by bounded test incidence. The same bound is clear for an extra coin.

First expose marks of all edges meeting U and the extra coins of U. Their probabilities sum to O\_\{B,C\}(N) by the degree bounds. The conditional expectation of the next test potential is Lipschitz by the same coupling, so it concentrates to any fixed multiple of N with failure exp(−Ω(N)). Of the exposed marked edges, only those isolated among exposed marks can still be accepted. They form a matching of size at most \textbar U\textbar. All outside marks that can affect the test must meet this provisional matching; all others can be ignored, since they do not affect isolation of an edge at U. Conditional on the first exposure, these relevant remaining marks have total probability O\_\{B,C\}(N) by the vertex bound. The same concentration applies to the final potential around that conditional mean. This proves the required two-stage bound, not a bounded-difference claim over all Θ(N²) expected marks.

For each test also track its number of active support vertices. This contracts in conditional expectation by s and concentrates by the first exposure alone, since survival needs no isolation. Thus after J rounds at most s\^{}J BCN plus any fixed small multiple of N support vertices remain active, taking per-round tolerances small enough.

\paragraph{4. Parameters and end}\label{src-local:Potential-nibble:parameters-and-end}

Choose a fixed A large in terms of α,B,C so that the possible total error from at most e\^{}\{-A\}BCN active vertices at a test is below αN/5, using the bounded values and bounded incidence. Then take β,λ small in terms of α,B,C,A, and J=⌈A/λ⌉. This gives s\textsuperscript{J≤e}\{-A\} and makes the sum of the leading drift bounds below αN/5 once ξ\textless β/2. Choose per-round tolerances sufficiently small, then κ sufficiently small for §1, then N large to absorb the fixed lower-order terms. In §1 take κ so small that each fixed-tolerance failure probability beats the polynomial union bound by at least a further factor N. Conditional on any valid initial state in each round, the combined failure probability is then o(1); with J fixed all estimates hold simultaneously with probability 1−o(1). Equivalently stop and fail at the first invalid state. Raw proposals at each edge may be sampled independently over all J rounds and discarded when inactive; the union bound gives total proposal probability at most \(\sum_{l<J}\lambda s^{-(B-1)l}a_e=O_{B,C,s,J}(a_e)\), also after summing over copies of a split singleton. At the end replace active potential values by their uncovered values. The active-vertex bound controls this final change. The initial potentials were exactly the products of the \(\bar f\)'s, proving the assertion.


\subsection{Bulk integration and a one-variable cutoff}\label{src:Bulk-integration}
Use \hyperref[src:Atom-random-cutoff]{Quantitative Exposure for Ordinary Atoms} in place of the asymptotic choices in Atoms. The following collects all inputs for its S application and the analogous tilted-law inputs for P. All bounds on \(N=2n+1\) are host orders. The symbols \(a,b,K,\eta,J,\xi,\rho,D,M,H,R,\omega,U\) in the inversion mean the \textbf{bulk} constants; later proof stages use independent notation.

\subsubsection{Closed envelope}\label{src-local:Bulk-integration:closed-envelope}

A sufficient common condition for (Q) and the first matching call is \FitDisplay{
 \boxed{\quad N\ge \left\lceil \exp(U^{1500})\right\rceil.\quad} \qquad\text{(1)}
} This is an elementary overestimate, not an optimization of the exponent. Indeed \(U\ge\max(10^5,200/a)\) implies \(b\ge U^{-21}\), \(\eta\ge U^{-63}\), \(K\le U^{127}\), \(J\le U^{318}\), \(\omega\ge U^{-73}\), \(\rho\ge U^{-213}\), and \(\nu\ge U^{-574}\). To check the matching dependency use the letters of \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} in \textbf{this paragraph only}. Its \(B,C\le U^{128}\) and \(\alpha\ge U^{-574}\) give \FitDisplay{
\begin{aligned}
 \log L_0,\ \log L,\ \log M&\le U^{130},&
 A,\ \log(1/\lambda)&\le U^{131},&
 \log J&\le U^{132},\\
 \log(1/r),\ a_\star,\ \log(1/\nu)&\le U^{133},&
 \log H_0&\le U^{134},&
 \log N_{\rm PN}&\le U^{136}.
\end{aligned}
} For instance \(\log M=\log(100B^3)+(B+1)\log(3C+3)\); the displayed bounds use \(128\log U<U\), \(\log J\le\log(2A)+\log(1/\lambda)\). Also \(-\log s\le 2\lambda\), \(J\lambda\le A+1\) give \(\log F\le 2B(A+1)\le U^{260}\); hence \(\log(1/\kappa_{\rm PN})\le U^{262}\) by the minimum in the matching lemma (the final denominator contributes at most \(3\log F+U^{135}\) including the outside \(F\)).

Returning to the bulk notation this implies \(\log(1/\xi)\le U^{270}\). In the final inversion of \emph{Quantitative Exposure for Ordinary Atoms}, \(A\le U^{319}\), \(q\le U^{214}\) and \(8(A+\log q)\le U^{320}\). For the middle bound, \(K\le101U^{126}\) gives \(1/\rho\le102U^{211}\), so \(q\le U^{214}\) even at \(U=10^5\). Thus \(u_*\le U^{1494}\). In particular (1) covers the full implicit dependence on \(\log N\) in the ball radii and pin denominator for \textbf{all} larger orders. In either application (Q) implies \(R^{10}/N\le\omega\) and \(\log N\le R\), useful for the remaining finite exclusions.

\subsubsection{S: many distinct leaf parents}\label{src-local:Bulk-integration:s-many-distinct-leaf-parents}

Take \(0<\theta\le .1\), \(\delta_S=\theta/100\), \(\kappa=\delta_S/4,\ \chi=\delta_S/1000\), and the choice \(\epsilon\) of \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion}. The following bulk calculation works for any \FitDisplay{
 0<\epsilon\le\delta_S^4/10^8,\qquad
 a=\epsilon,\qquad U=200/\epsilon .
}

\textbf{Supply before choosing the allocation.} Pad and batch as in \hyperref[src:Atom-bulk]{\emph{Shared Partial Embedding} §1}. A possible lone one-edge guest costs at most two parent incidences before the estimates; pairwise replacement loses at most a factor four and joining at leaves at most a factor two. Thus at least \(\theta nN/8-1\ge10\delta_S nN\) parents remain. Exclusions from hubs, nonhub skeleton and new anchors cost at most \(2N(60KD+\eta N)\). A candidate leaf at a remaining parent is not a hub, skeleton vertex or a free pin: it is a nonhub leaf of a parent other than a hub. Nor is it a pruning mark or promoted spine vertex (root the pruning away from leaves); ignore the one-edge exception. Consequently \(S=1-\sum w_h/(nN)\ge\delta_S\) \textbf{before} placing the hubs. JP insertion excludes at most \(D+D^3\le(\delta_S^2/100)N\) hosts at a step by (Q), so §1 of \emph{Quantitative Leaf Completion} applies with \(a_{\rm law}=1-S/2\). Even discarding every exceptional guest costs only another \(RN\) incidences. By (Q) all three losses together are below \(\delta_S nN\). Choose exactly \(\lceil\delta_S nN\rceil=\lambda nN\) distinct eligible parents outside exceptional guests. No selected leaf belongs to another selected edge.

\textbf{Inputs to the exposure.} Use (1) of \emph{Quantitative Leaf Completion} on permissible arguments. The exceptional joint-law corrections of \emph{Quantitative Exposure for Ordinary Atoms} are below \(\omega\), so one-site densities are in \([\kappa,2-\kappa]\) and all transition densities at most \(10/\delta_S\). The combined guest site ideal mass (pins, ordinary positions and tips) is at most \((2-\kappa)(n+1)/N\le1-\kappa/3\). Each normal/terminal slot takes an extra \(\kappa/20\), leaving at least \(\kappa/5\) before auxiliary colors and inflation. Each admissible pair has base pin mass at most \(1-r+\omega\): the formal identity uses \(n/N<1/2\), the exceptional restrictions on a mixed pair can only suppress positive terms apart from normalization, and at two exceptional hosts neither direction is eligible. All pairs therefore have the pin margin \(\kappa/5\), even those otherwise disallowed for colors. On admissible pairs the normal and terminal probabilities together are \(r-\epsilon J^*\), leaving at least \(.49\epsilon-\omega\) before inflation. The one-sided normalized load ratios have gaps at least \(\kappa/20\) for slots and \(\epsilon\) for edges (use \(S-\lambda+\epsilon\le1\)). Protection \(\chi\le\kappa/50\) fits, as the unprotected terminal probabilities are at least \(\kappa/20\) for slots and \(.49(\lambda-2\epsilon)\) for edges. All auxiliary colors \(\sigma=\epsilon/100\) fit with room. Reciprocal positive tag probabilities are at most \(100/\epsilon\), and so are the other bounds defining \(C_0\). This verifies the entire common interface.

\textbf{Outputs.} The raw tests (I), the single- and double-slot protection tests in (J), common protected physical neighbors, and the three-address witness test in \emph{Quantitative Leaf Completion} §2 have errors at most \(\epsilon N/100\). For close but distinct tips in the double-slot test use distinct independent original protection bits, not independently assumed final vacancies. The parent main term before mask factors is at least \(\lambda n S/3\), so for distinct tips the lower bound is \(\chi^2\lambda n S/3-\epsilon N/100\); for one tip replace \(\chi^2\) by \(\chi\). At most \(R\le\epsilon N\) names per row are nonfar. Since the formal nonhub kernel has marginals at most two, \(\sum_z J^*(y,z)\le2N\), even at exceptional host labels. Thus the raw terminal row is at most \(2\lambda N+\epsilon N/100\le2.1\delta_S N\), and \FitDisplay{
 R^0\subseteq R_{\rm rem},\quad
 e(R_{\rm rem})=\lambda nN,\quad
 \Delta(R_{\rm rem}\setminus R^0)\le(4\epsilon+\epsilon/100)N .
} For the specific terminal proof with \(\epsilon=10^{-24}\delta_S^9\), the bound \(10^{336}\delta_S^{-144}\) there is dominated by (1). Thus one full S-only sufficient bound is \FitDisplay{
                 N\ \ge\ \left\lceil\exp\!\left((2\cdot10^{26}\delta_S^{-9})^{1500}\right)\right\rceil .
} No P or external path theorem parameter is used in S.

\subsubsection{P: the ordinary part before the path completion}\label{src-local:Bulk-integration:p-the-ordinary-part-before-the-path-completion}

Take \(0<\theta\le .01\) from the path stock, and put \FitDisplay{
 \kappa=\theta^3/10^5,\quad
 \delta_P\le\kappa/1000,\quad \lambda\le\delta_P/100,\quad
 \sigma_0\le\lambda/10^4,\quad \sigma_1\le\sigma_0/10,\qquad
 a\le\min(\kappa/100,\lambda^2),\qquad
 U=\max(10^5,200/a,100/\kappa^4).
} All parameters are positive. Apply any additional smallness restrictions from the path completion \textbf{before} using this \(a\). The four fractions in the \hyperref[src:Path-case]{prescribed-path interface} are their actual integral-count fractions, not unrounded proxies. These checks are uniform over all such choices. In \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} notation \(S\ge\theta\): the central 13 edges of each designated 17-path have no hub endpoint. Use the JP law with \(a_{\rm law}=1-S/2\) as above, using lower margin \(\min(\theta,10^{-3})\) in the outlier estimate of \emph{Quantitative Leaf Completion} §1, \textbf{not} \(\delta_P\). Consequently the permitted pre-tilt point and joint densities have lower bound \(S/3\) and the point densities have upper bound \(2-S/3\).

With the group counts of \emph{External Fallback: Exact Completion of Prescribed Bare Paths}, the unfinished-path density \(p\) (excluding parity leaves) and density \(e\) of designated endpoints satisfy \FitDisplay{
 13\lambda^2\le p\le33\lambda^2,\qquad e\le6\lambda^2,\qquad
 m=S-p-e\ge S/2.
} Indeed group \(J_2\) alone supplies at least \(7(\lambda-\sigma_0-\sigma_1)\lambda N^2\) edges, and there are at most \(\lambda^2N^2\) paths, each of length at most 11. For the functions in the exact tilt (P1), \(|B|\le e/2\) since no path guest is exceptional; \(|\Theta-1|\le1\) by the full-domain nonhub marginal. Hence \FitDisplay{
 \|k\|_\infty\le3(p+e)/S,\qquad
 \|D_{\rm tilt}\|_\infty\le8(p+e)/S^2,\qquad
 \|J'_g-J_g\|_\infty\le600\lambda^2/S^2\le \kappa/100 .
} Here use \(|J^*-1|\le1/S\), \(e_L\le e\) and the two denominators at least \(S/2\). In particular the permitted tilted marginal densities, after exceptional restrictions, are in \([\kappa,2-\kappa]\), the joint densities remain positive, and the transition ratios are bounded by \(2/\kappa^2\). Restriction and renormalization do not affect any endpoint edge because path guests are nonexceptional. Removing at most \(2RN+4\eta N^2+2N\) structural edges from the ideal nonendpoint count perturbs the normalized physical formula by at most \(100U^2(\eta+R/N)\), covered by the error ledger. This includes the parity leaves.

The slot estimate is the preceding combined bound \(1-\kappa/3\) with no S-terminal tips. The protected slot fraction is at most \(\delta_P+10\lambda+a+2/N\le\kappa/50\). The protected physical fraction is \(p-2a\in(0,\kappa/50]\), using the displayed parameter bounds. The physical normal density \(r-p+a\) lies in \([.48S,1]\); together with the protection this uses \(r-a\), leaving the required spare probability. Its ideal normalized load gap is \(a/(r-p+a)\ge a\). Slot and pin gaps follow as in S. The auxiliary colors and normalized tags thus meet the same interface with this \(U\).

With the endpoint selection and cropping in \emph{Density Corrections for the Path Reservoir}, (1) gives the bulk estimates (P2)--(P3), to error at most \(aN/100\) for row/column sums against the \textbf{raw} masks, and maximum leftover degree at most \((p+a/100)N\). The power \(N^{80}\) for extra predetermined arrays in the bulk estimate concerns (P3), not the separate high-order raw-mask tests: those make no use of normal-color matching and must be accounted for in the P completion. P requires in addition the path-supply and parity bookkeeping, trimming and spread, and its terminal theorem thresholds. Formula (1) is \textbf{not} a numerical bound on those external parameters.


\subsection{Quantifying the common atom exposure (S and P)}\label{src:Atom-random-cutoff}
This is a sufficient \textbf{local} cutoff for \hyperref[src:Atom-bulk]{Shared Partial Embedding} §§1--7 and the random tests in \hyperref[src:Atoms]{S §8}, with the parallel \hyperref[src:Path-tilt]{P modifications} through (P3). Bare section references §§1--7 below refer to \emph{Shared Partial Embedding}. It uses \hyperref[src:Joint-pins]{Joint Laws for Pins and Ordinary Vertices} (JP) §§1,3--5 and the \hyperref[src:Quantitative-potential-nibble]{quantitative matching lemma} (PN). It changes the separator selection, hub threshold and pin merge schedule; the allocation identities, anchor order, matching tests and final transfers are unchanged. This is not by itself a numerical cutoff for the conjecture.

\paragraph{Interface and constants}\label{src-local:Atom-random-cutoff:interface-and-constants}

Use \(0<a\le\min(\theta,\kappa,10^{-2})\), with \(\kappa\) a valid kernel margin. In S take \(a=\epsilon\) and \(U=200/\epsilon\) with \hyperref[src:Effective-S-terminal]{the S margins}; in P take the physical slack \(a\), decreased as needed. Before negligible finite-size losses require: base pin degrees at most \(1-\kappa/5\), protection at either endpoint at most \(\kappa/50\); total spare probability for auxiliary colors at least \(a/4\) at each resource; ideal normal load smaller than one by at least \(a/4\) at normal sites and edges. In S the physical spare follows from \(\epsilon J^*\) with \(J^*\ge .49\); in P it is \(a\). These checks are on the preceding allocation, not consequences of concentration. Take \(U\ge\max(10^5,2/\sigma,2C_0)\), where \(C_0\) bounds all absolute ideal densities, allowed transition densities, reciprocal positive \textbf{normalized-tag} color probabilities, reciprocal allowed pin densities \(1/O_h\), and coefficient bounds after rescaling to the conventions in \emph{Shared Partial Embedding}. This accommodates the tilted laws and renormalization on exceptional guests. The raw bits \(Q,Z,R^0,M\) need no inverse-probability bound. All tests below permit at most \(N^{80}\) extra predetermined coefficient lists of absolute value at most one. This exceeds the counts in the displayed S and P applications.

All logs except \(\log_2\) are natural. Use \FitDisplay{
\begin{aligned}
 \sigma&=a/100,& b&=a/U^{20},& \zeta&=b^2,&\eta&=b^3,\\
 K&=\lceil100/\eta^2\rceil,& J&=\lceil4000K^2/\eta\rceil,&
 \omega&=\eta/U^{10},& \rho&=\omega/((K+1)U^{12}),\\
 \nu&=(b/(K^2U^{12}))^2,&B_{\rm PN}&=2K+2,&
 C_{\rm PN}&=\max(K+5,150),&\alpha_{\rm PN}&=\nu .
\end{aligned}
} Obtain \(\kappa_{\rm PN},N_{\rm PN}\) from PN. Set \FitDisplay{
\begin{aligned}
 \xi&=\min\left(\frac{\kappa_{\rm PN}}{200(K+1)^4U^{12}},
                     \frac{\omega^2}{200 K U^{20}}\right),&
 T&=\xi N/\log N,& D&=\lceil4\cdot2^J\log N/\xi\rceil,\\
 M&=\lceil 10^4K(D+1)/\omega\rceil,&
 L&=\lceil\log_2(16DU/\rho)\rceil,&
 \ell&=\lceil(16L/\rho)\log(16L/\rho)\rceil,\\
 H&=100(L+1)(\ell+1),&
 R&=(UM)^{500H}.
\end{aligned}
} Here \(M,R\) denote a multiplicity cap and an exclusion bound, not the edge count or remaining graph in \emph{Shared Partial Embedding}. Require \FitDisplay{
 N\ge N_{\rm PN},\qquad N/\log N\ge 200 U^{40K} R^{20}/\omega^2. \qquad\text{(Q)}
} All deterministic exceptional sets per fixed row or column, parity-parent loads in P, and balls of radius \(100H\) in the incidence graph are bounded by \(R\) (not the adaptive exclusions in (A)). The error from this part is below \(a/100\) in normalized units, \textbf{apart} from the explicit physical-probability shifts \(2\epsilon\) or \(2a\) and replacement of the raw graph by the remainder. In particular, in (H) use \((4\epsilon+a/100)N\); by \(\sum_z J^*(y,z)\le2N\); P has leftover maximum degree at most \((p+a/100)N\). The final S transfer, P trimming, endpoint multiplicity and completion have separate requirements.

\paragraph{Two structural savings}\label{src-local:Atom-random-cutoff:two-structural-savings}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Choose \(T_i\) on the old dyadic list with this \(T,J\); the degree sum in each guest is at most \(N\), so twice this sum divided by \(J+1\) suffices in (1). The extra two old marks in P contribute at most \(40 K^2 T\le\eta N/10\) to \(|B_i|KT_i\). We have \(|B_i|\le60KD\), \(60KD+2<T_i/2\) by (Q), so \(w_h\ge T_i/2\), \(N/w_h\le D\). The global loss in S when selecting leaves is at most \(2N(60KD+\eta N)+RN\), in addition to the batching losses in §1. This allows \(\lceil\delta nN\rceil\) leaves.
\item
  \textbf{No second dyadic list.} Use just the upward pruning marks and the branching closure of §1, initially at most \(2N/K\) new anchors. There are at most \(4N/K\) preliminary bridges by the link-forest argument there. In each two-attachment atom walk inwards from \textbf{each} end of its unique anchor-to-anchor spine, promoting successive unmarked vertices of original degree \(>10/\eta\) to new anchors, stopping at the first lower-degree vertex or when the spine is exhausted. At most \(\eta N/10\) vertices are promoted by the degree sum. Off-spine pieces split off with a single attachment; promoted spine vertices in a run give direct links, and at most one bridge survives per old bridge. Both of its boundary vertices have degree at most \(10/\eta\). Thus the two needed consequences of (2) are \FitDisplay{
   a_i\le\eta N,\qquad
   \sum_{\rm special}(1+d_v)\le(4N/K)(1+10/\eta)\le\eta N.
  } These replace the stronger uniform \(L_i\) requirement. The same statements hold after cropping in P or removing terminal leaves: deletion can split a bridge but cannot give a new pair of surviving attachments. Recompute the old link order after promotion and cropping. In particular \(K\) is now polynomial in \(1/\eta\), not exponential.
\end{enumerate}

\paragraph{Geometry and the random averaging rule}\label{src-local:Atom-random-cutoff:geometry-and-the-random-averaging-rule}

During sorted insertion the guest and host hub multiplicities are at most \(D\) while loads are at most two. At most \(D+D^3\) choices conflict with a used label or a previously played hub edge. This is below \(\omega N\) by (Q), so the minimum eligible load is at most \(\tau+2\omega\), precluding the first overflow. Low outliers, their guests and the union of those guests' hub labels have size at most \(2D^3,2D^4,2D^5\) respectively. The permitted restriction on an exceptional joint law can be made by restricting the joint density to the ordinary square and normalizing globally, then using its own two marginal densities and their conditionals. The change at permitted entries is bounded by \(100U^4 D^3/N\) by summing the deleted rows and columns. The edge budget contributions of all such guests are bounded by \(10 U^2D^4/N\) in normalized units (every ideal two-position probability is bounded by \(U^2/N^2\)). For actual pin probabilities use the same permitted marginal, including the indicated finite correction.

Use the JP §3 restrictions with distances multiplied by 20 and multiplicity cap \(M\). At most \(120KDN\) placements are made, so the cap itself excludes at most \(\omega N/50\) choices. Before a cap hit the graph of all skeleton incidences has degree at most \(2M\). The shorter-cycle prohibitions and co-occurrences use balls of radius at most 8 there. Distance exclusions use a ball of radius at most \(200H\) in the hub graph followed or preceded by at most three skeleton-incidence steps. The same counts apply in reverse to the steps prohibiting a fixed host, by using the final incidence graph. Including exceptional labels and all the skeleton hosts of any guest, each count is below \((UM)^{300H}<R\). This also bounds deleted pin entries per row and per target, inadmissible partners per name, and P parity-parent incidences per host. The conditional probability of any label is at most \(4/N\). At a fixed host the expected-count compensator is at most \(480KD\); the exponential moment at 1 gives cap-hit probability at most \(\exp(-M/2)\) per host. The weighted skeleton tests use the martingale bound below.

For the matching use denominator \(2^L\) in JP §4, so rounding down costs at most \(\rho/16\) relatively (\(A_{hy}\ge1/(UD)\) when permitted). Use inflation \(1+\eta\), dividing by the two protection survival probabilities. The interface pin margin still holds after this scaling. At each of the \(L\) levels delete edges independently with probability \(d=\rho/(8L)\) and discard components longer than \(\ell\). Conditional on an entering edge, its probability of relative loss from the fair half is at most \FitDisplay{
 d+2e^{-d\ell/2}\le\rho/(4L),
} since a longer surviving component requires an undeleted run in one direction. Thus each permissible conditional intensity is within relative \(\rho\) of the protected, inflated \textbf{unrounded} value, including summation over parallel copies. To determine the decision on one edge at a merge, inspect at most \(\ell+2\) edges along each side of its alternating component, using independent coins indexed as in JP §4. Recursing through all levels uses radius at most \(4L(\ell+2)<H/10\) in the conflict graph. A step there changes just one name by a hub-incidence edge. Thus the conditional independence in \emph{Shared Partial Embedding} §3a holds even if the initial coloring was chosen globally after seeing the protection bits.

Here is a quantitative version of §3a. In any of the indicated sums with \(d'\ge1\) variable labels, after normalization to unit scale:

\begin{itemize}
\tightlist
\item
  There are at most \(R N^{d'}\) terms and at most \(R N^{d'-1}\) terms using a specified address. Coefficients have absolute sum at most \(U^6\) and individual magnitude at most \(U^{K+10}N^{-d'}\). For the atom law multiply by \(N^j\) for \(j\le3\) fixed positions; the total is then at most \(U^j\) by the sequential conditional probabilities, and a variable in an address fixes at least one coordinate. For one-variable anchor sums group by guest, hub, or nonhub skeleton predecessor as in (B),(D),(F); at most \(2M\) indices share a label, with at most \(10N\) unscaled mass per guest. The same bounds cover the raw-mask tests, including (P3) and the three-address test of \emph{Quantitative Leaf Completion} §2. All fixed resource factors are taken \textbf{outside} these sums.
\item
  The at most \(2K+10\) variable tags are separated as in §3a; the explicitly permitted extra protection bits use disjoint underlying intensity bits. This includes a physical protection at \(vy\) against the normal slot at \((i,y)\) in P since \(v\) is not a hub of \(i\), and slot protections distinct from the slot under test. Repeated raw bits are counted once. Geometric omissions involve at most \(R^3 N^{d'-1}\) terms by fixing one label and a prohibited partner, so cost at most \(\omega/10\) in the ideal sums.
\end{itemize}

Conditional on protections, each tag mean is between \(\max(0,f-U\rho)\) and \(f+U\rho\), where \(f\) uses unrounded intensities. Indeed vacancy error is at most \(\rho\), and the normalized conditional pin mean is at most \(4\). Color coins have the prescribed conditional probabilities. Unconditional means of the \(f\)'s are the intended values, at most one, and those of separate factors are independent over protection bits. Uniformly bound a signed sum from each side by taking the appropriate product envelope term by term. In expectation its rounding/merge error is at most \FitDisplay{
 U^6[(1+U\rho)^{2K+10}-1]<\omega/10.
} This avoids paying an exponential-in-\(K\) conditional supremum as a bias.

For the fluctuations, condition on protections in the merge calculation and separately average the upper and lower envelopes over protections. In each calculation a dependence graph needs at most \(R^4 N^{d'-1}\) colors by the address count and locality. The range per term is at most \(R^2U^{4K+30}N^{-d'}\), including the normalized pin bound \(UD\). Thus the number of colors times the sum of squared ranges is at most \(R^{10}U^{10K}/N\). Hölder over independent classes and Hoeffding within each class at \(\omega/10\) give failure at most \(2\exp[-\omega^2 N/(100R^{10}U^{10K})]\) per calculation. The complete averaging error is at most \(\omega\). For the at most three fixed positions in §5 this gives, after final normalization, scaled error at most \(U^{13}\omega\) and the probability bound \(U^{4j}/N^j\): at most \(3j\) fixed normalized factors are left, each at most \(U/2\). If no variable is left the numerator needs no averaging.

In particular \(W_h/[(1+\eta)w_h]=1\pm\omega\) simultaneously. \textbf{No thinning of the exposed matching is needed:} retain all its slots and pairs as unavailable and inject the actual pins as in \emph{Shared Partial Embedding}. Substituting \(W_h\) in (B) or a normalized pin average adds at most \(4U^6\omega\) by applying the same intensity test to absolute coefficients. Surplus pairs return only at final subtraction. This is different from P's later trimming of the independent masks.

\paragraph{Anchor concentration and error ledger}\label{src-local:Atom-random-cutoff:anchor-concentration-and-error-ledger}

Stop if a prescribed cap is hit. In (A) the full normalized denominator is \(1\pm\omega\) by the preceding rule. Adaptive losses have at most \FitDisplay{
        (\eta+4\zeta+10\eta/\zeta)N+R^2
} labels: previous new positions, two incident direct neighborhoods, total link charges divided by the cap, and geometric or pair-cap exclusions. Each used link endpoint has at most \(2\zeta N\) charges, including any overshoot, so the number of partners at multiplicity \(\lfloor T\rfloor\) is at most \(4N/T\). The absolute denominator error is at most \(U^5 b\), since the numerator density is bounded by \(U^4\). Thus each host has conditional probability at most \(2U^4/N\).

Use the following concrete form of §4a(2) and the skeleton martingale. The deterministic basic masses total at most \(10N\) per guest and \(20N^2\) overall. They are at most \(10KT\) each, except for all-guest tests scaled by \(1/N\), where \(10N\) is permitted. The remaining coefficient is at most \(U^6\): this covers an ideal one- or two-position density, the at most three fixed slot/physical factors in (D) and the predecessor test in (F), grouping by the receiving anchor. Extra masks have modulus at most one.

\begin{itemize}
\tightlist
\item
  In the fixed-host version the sum of conditional expected absolute contributions is bounded by \(100U^{10}N\) from the host-probability estimate, or (B) for independent hub injections at that host. For the single-guest or scaled all-guest version use the deterministic mass budget. The jump is at most \(20U^6KT\) and the conditional variance sum at most \(10^4 U^{16}KTN\). At tolerance \(\omega N\), Bernstein--Freedman gives failure at most \(2\exp[-\omega^2 N/(10^5 U^{16}KT)]\).
\item
  In an unrestricted injection test, expose a uniform permutation in decreasing mass order, including dummy pins of zero mass. Each martingale increment is bounded by \(4U^6\) times the exposed mass, with the extra \(1/N\) when scaled. Squared bounds total at most \(10^4 U^{12}KTN\), so Azuma meets the same failure estimate. Matched-entry and color outcomes are held fixed here.
\item
  For link and occurrence charges the total per guest is at most \(5\eta N\); for \(K\)-weighted original degrees at each of the old nonhub and meeting classes it is at most \(\eta N\) by (1). The same bounds give each such charge class at most \(U^5\eta N\) at every host, including (B)'s errors. These are below the stopping caps even combined. This argument uses the stopped bounds only up to the first cap hit.
\item
  For §4a(1), a fixed set of size at most \(10\zeta N\) captures expected basic mass at most \(500U^4\zeta N^2\) in compensators, by (B) for pins or the conditional label bound for the other classes. Injections at different hubs are independent given the matching, each contributing at most \(10N\); the other placements have the same jump bound. Scale by \(10N\) and use the chord exponential bound at 1. The probability of exceeding \(U^5 bN^2\) for one class is at most \(\exp(-U^5 bN/20)\). The possible sets number at most \(\exp(10b^2N\log(e/(10b^2)))\le\exp(bN)\). Thus one may charge adaptive target neighborhoods, allowing a total \(U^6 b N^2\) for the fixed arrays of unweighted incidences and predecessor groupings in §4a(1). A mass at a second predecessor is copied at most four times.
\end{itemize}

For clarity the following are upper bounds for error propagation in \emph{Shared Partial Embedding} and the S terminal tests; units are per site or edge or divided by \(N\) for a row/column. They do not include the explicit shift from \(R^0\) to the remaining graph.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Step
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Upper bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Accounting
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(C), including the two-sided error after row/column summation & \(U^{12} b\) & Exceptional role mass per guest is at most \(7\eta N\) by the two structural bounds. For (D) the conditional density and first edge cost at most \(U^2\); the slot adds \(U\). Removing restrictions and normalizing (A) costs at most \(4U^5 b\) times that bound by the count of exclusions and the raw averaging rule. For the lower side the missing predecessor or secondary incidences cost at most \(U^6 b\) in a column before the one-position bound \(U^4\); a row loses at most \(10R/N\) before that bound. \\
Internal-edge upper pressure & \(U^{13} b\) & As in (D), allow \(U^2\) for the joint density and four external factors (two slots, a primary and the tested physical edge). The same \(4U^5b\) charge applies. Both orientations and exceptional incidences with two-position bound \(U^8\) are included. \\
(E) & \(U^{13} b\) & In (F) the normalized mass coefficient and \(O_0,U_i,W_i,D\) cost at most \(U^5\) in total. The exclusions in §6 there cost at most \(10U^6 b\) before these factors, including already occupied labels and the final adaptive neighborhoods. Substitution of the predecessor mean uses one further factor \(D\) at most and the same \(4U^5 b\) integration error. Exceptional contributions cost at most \(10U^7\eta\). \\
§§6--7 degree and pressure estimates, (I),(J), and (P3) & \(U^{18} b\) & Two primary orders cost one more edge tag times (E). Special first children and secondary edges cost at most \(4\zeta U^4\) per order by link charges. Missing skeleton, direct and secondary edges number at most \(2RN+4\eta N^2\); use the ideal density bound when converting to normalized pressures. In (G) and the marked tests sum the preceding normalized errors, with raw multipliers of modulus at most one. The matching and backup tolerances below together add at most \(10b\). \\
\end{longtable}

In the table, replacing any averaged product or conditional mean uses the \(\omega\) bounds above, before at most \(U^6\) external factors in (C)--(F); the scaled fixed-position error \(U^{13}\omega\) is already small enough even after those factors. The deterministic errors \(100U^4R^3/N\) in geometric/exceptional counts are smaller than \(\omega\). In converting estimates to (I) use the original raw graph and its prescribed mean. Include the three-address witness of \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} §2 and the original slot-protection tests rather than treating final vacancies as independent. In (P3) use the corresponding untrimmed \(Q,Z\) multipliers as specified in \emph{Density Corrections for the Path Reservoir}.

\paragraph{Pair cost, matching and total failures}\label{src-local:Atom-random-cutoff:pair-cost-matching-and-total-failures}

The weighted degree at each resource is at most one by the preceding margins. A uniform two-resource mass bound is \FitDisplay{
  100(K+1)^4 U^{12}(1+T)/N\le \kappa_{\rm PN}/\log N.
} Indeed choosing two positions or edge roles and their orientations costs at most \(4(K+1)^2\). For a token or two slots use §5's \(U^{4j}N^{-j}\) with \(j=1,2\), respectively, the latter summed within one guest. For a slot and a physical edge a single new label requires a fixed anchor in that guest, accounting for at most \(T\) incident atoms. For two physical edges count at most \(N^2\) atoms if three or more new labels are required, using just three. If two suffice, one of the at most four fixed endpoint labels is an attached anchor, with at most \(N\) attached atoms by its edge capacities. If only one suffices the linked-anchor cap gives at most \(T\) possibilities. These cover the unordered cases without assuming independent edges.

There are at most \(N^{K+2}\) labeled assignments, each of rank at most \(2K+2\) and at least two. Atom, guest-slot and physical tokens number at most \(8N^2\) before padding. For each ordinary matching test use single-token observables, with at most \(2N\) terms and no repetitions of a token. The coefficient-list allowance above, choosing a guest/atom, up to three positions and targets, two attached anchors, two earlier direct images, an extra pair of masks and a host row or column needs fewer than \(N^{140}\) tests across the construction: even 40 additional independent choices from \(2N\) labels or positions, plus \(N^5\) choices for the guest, atom and test type suffice. The sums over unspecified positions are terms of tests, not separate tests. Thus \(C_{\rm PN}\) also covers all auxiliary matching data. The union over the preceding concentration failures is below \(N^{-5}\) by (Q) and the choice of \(\xi\), as each individual bound, including grouped small-set failures, is below \(N^{-200}\). The PN selection then has its own positive success probability, with its quantitative failure bound when joint P multiplicity is required.

Finally \(\lceil\sqrt{\nu}N\rceil\le2\sqrt{\nu}N\). The probability of any collision or saturation before conditioning a backup atom is at most \(20(K+1)^2U^8\sqrt\nu<1/2\): use \(2K\sqrt\nu N\) capped hosts, \(K\nu N\) occupied slots in this guest, at most \(\nu N+2(K+1)\sqrt\nu N\) backup edges at either attachment and \(2(K+1)\nu N^2\) used edges overall. The conditioned one-position cost is at most \(2U^4/N\). At most \(K\nu N\) positions change in a guest or \(2\sqrt\nu N\) at a host. For P's raw proposal test the one-position cost summed over all proposals of one atom is at most \(U^4 J_{\rm PN}\lambda_{\rm PN} F_{\rm PN}/N\), by the independent proposal construction of PN. No final-assignment independence follows or is needed.

\paragraph{\texorpdfstring{An explicit all-larger-\(N\) inversion}{An explicit all-larger-N inversion}}\label{src-local:Atom-random-cutoff:an-explicit-all-larger-n-inversion}

Set \FitDisplay{
 A=100\left(1+J+\log\frac{UK}{\omega\xi\rho}\right),\qquad
 q=10^9/\rho,\qquad u_*=q[8(A+\log q)]^4.
} It suffices to take \(N\ge\max(N_{\rm PN},\lceil\exp(u_*)\rceil)\). Indeed for \(u=\log N\ge1,\ V=A+\log u\), the definitions give \(\log(UM)\le V,\ L\le2V,\ \ell\le100V^2/\rho,\ H\le40000V^3/\rho\) and \(\log R\le2\cdot10^7 V^4/\rho\). Thus \(u\ge qV^4\) implies (Q), holds at \(u_*\), and persists since \(u/(A+\log u)^4\) is increasing. In particular the pin precision no longer requires \(\log\log N\) to exceed the reciprocal of a small tolerance. The PN pair threshold enters this inversion through \(\log(1/\xi)\), not a positive power of \(1/\kappa_{\rm PN}\). The still large constants are a sufficient recipe, not evidence of a necessary tree size.


\subsection{Explicit parameter ledger for the bounded-rank potential nibble}\label{src:Quantitative-potential-nibble}
This supplement quantifies the elementary matching step, not a cutoff for the tree-packing theorem. It works for the applications in which each original hyperedge has at least two vertices (all atom edges do). For singleton edges one may instead require the same individual edge cap, or split their weights before declaring the polynomial exponent C. All logarithms here are natural.

Let B≥2, C≥1 be integers, and let 0\textless α≤1 be the additive error tolerance for each test divided by N. Assume the hypotheses of \emph{Matching with Tracked Potentials} with at most N\^{}C vertices, edges, tests, at most CN terms per test, each vertex appearing at most C times per test, and values in {[}−C,C{]}. Pad shorter edges to rank B with private dummy vertices. Let

\begin{verbatim}
L0 = 2 C^(B+1)
L  = L0 (B^2+2B)
M  = 100 B^3 (3C+3)^(B+1)
A  = 1 + log(10 BC (L0+1) / α)
λ  = β = min(1/(10B), α/[100 M(A+1)])
s  = 1−λ(1+β)
J  = ceil(A/λ)
F  = s^(−(B−1)J)
ξ  = β/4
r  = ξ/(4J)
a⋆ = C+10+ceil(log₂(32 J (BC+B+1)))
B0 = F C B
V0 = 8 λ B² F² C²
ν  = α/[20J(L0+1)]
V1 = 4 (B+1)²(C+1)L²
H0 = 8(V1+Lν)/ν²
κ  = (1/F) min(β, 1/(B²λ), r/(4 C B²λ), r²/[2a⋆(V0+B0 r)]).
\end{verbatim}

A sufficient parameter recipe is pair mass at most κ/log N and

\begin{verbatim}
N ≥ max(3, BC+B, ceil((2 a⋆ H0)^2)).
\end{verbatim}

These choices are deliberately loose. The number of observed values (including the edge value one to track degrees) is at most (BC+B+1) N\^{}(C+1). In applications N may need to be larger to make the pair-mass inequality itself true. These formulas do not bound the cost of attaining that inequality.

\subsubsection{Quantitative proof ledger}\label{src-local:Quantitative-potential-nibble:quantitative-proof-ledger}

Define b⋆=Fκ/log N. Inductively restrict the active vertex weight sums to at most 1+β and the changes of the active observable sums to within ξ of their original values. Each mark has probability at most 2λ. The extra removal coin conditional on no incident mark has probability at most 1−s≤2λ. For any k≤B fixed distinct vertices, the probability all survive is s\^{}k times a product of repeated no-mark factors with excess multiplicities at most sum\_\{e\} max(0, \textbar e∩S\textbar−1). Using −log(1−p)≤2p, the logarithm of the ratio is at most B²λ b⋆. Thus the ratio differs from one by at most 2B²λ b⋆.

For a fixed vertex u and a fixed value f on its incident edges, track the next active sum conditional only on survival of the other vertices of each edge; on survival of u this is exactly its next active sum. Its absolute conditional drift is at most 4 C B²λ b⋆. The per-mark change is bounded by F C times the sum of pair masses at (u,x) for other vertices x of that mark, hence by B0 b⋆; the extra coin bound is no larger. The sum of probabilities times these change bounds is at most 8 λ B F C, because every x has total incident mark probability ≤2λ, its own extra coin ≤2λ, and pair masses at u sum to at most 2(B−1). Thus the variance proxy is at most V0 b⋆. The Bernstein martingale bound at deviation r has failure probability at most 2 N\^{}(−a⋆) by the choice of κ. Drift is at most r, so all active credit changes after J rounds are at most 2Jr≤ξ/2.

For one active observable the expected potential change is bounded by 12 B (C+1) λ(β+ξ+λ). Indeed an incident edge's mark is blocked with conditional probability at most 2Bλ, and the active weighted sum of f(e)−f(empty) differs from its original value by at most (C+1)ξ. Two vertices are both removed with probability at most 4λ²+2B²λ b⋆ by the joint survival calculation. Expanding each bounded product over changed terms, and using the sum of the absolute coefficients at most (3C)\^{}B, gives conditional drift at most M N λ(β+ξ+λ+b⋆) per test. Over J rounds this is less than αN/10 under the displayed choices.

A single proposal bit changes the accepted status of at most B other edges (isolated edges meeting it form a matching before, or after, the change). At most B²+2B observed vertex outcomes change, so the potential's change is at most L by bounded test incidence. A test involves at most BCN vertices. Expose first marks touching these vertices and their extra removal coins, then expose only outside marks hitting the provisional isolated matching of the first exposure. In each stage the total probability mass of exposed bits is at most 4(B+1)²(C+1)N and the resulting conditional variance proxy is at most V1 N. This second statement holds conditional on the first exposure because the future marks are independent and the provisional matching is fixed then. At tolerance νN/2 per stage, the two failures sum to at most 4 exp(−N/H0) by the same Bernstein bound. The count of still active support vertices has the same concentration bound (it needs only the first exposure), and expectation s times its previous count.

By the N condition, exp(−N/H0)≤N\^{}(−2a⋆), using log N≤sqrt N. Conditional per-round failures, summed over active observations, all test potentials, active support counts and all J rounds, total less than one with the chosen a⋆. On a successful realization the total martingale error in each potential is at most JνN. Active support at the end is at most e\^{}(−A)BCN+JνN. Changing every remaining active potential to the uncovered value costs at most L0 per active vertex in the test, which together with the drift and fluctuation bounds is below αN. The initial potential equals the product of the stated fractional expectation values. This proves the parameter recipe.


\subsection{Normalized Stock and Nonpin Supply}\label{src:Direct-stock-both}
Here is a replacement for the \textbf{classification and supply} paragraphs of \emph{A Deterministic Aggregate Reduction of the BHPT Conjecture}, \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates} and \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} §1. It does not change any exposure law, density, guest count or required terminal accuracy. In particular, the parameter \(\theta\) in the P kernel is a \emph{lower bound on the nonpin fraction}, not a required count of long paths.

Use \(N=2n+1,\ n\ge 10^{1800}\), \(0<\theta\le .01\), \(\theta N>10^8\). Suppose the aggregate core theorem C is available at \FitDisplay{
                       \Gamma_C\ge 2.10\theta .                   \qquad\text{(1)}
} Use the actual hypotheses of the S and P applications after their supply steps, with \(\delta_S=\theta/100,\ \kappa_S=\theta/400,\ \kappa_P=\theta/10\), and \(0<\lambda_P\le \theta/10^5\). For the numerical use assume the following loose bounds from \emph{Only the Original Hubs Need a Pin Law} and its geometric replacements. A guest has at most \(\theta N/10^6\) \textbf{in total} of original hubs, nonhub skeleton positions and new anchors; free pins are not included in this bound. The exceptional guests after the sorted insertion number at most \(\theta N/10^6\), and in P at most \(\lambda_P N/2\) as well. The latter hypothesis is needed after obtaining the appropriate nonpin lower bound, not before. No vertex of degree at most two is a hub. The hypotheses follow, for example, under \emph{A Sliding Threshold for Original Hubs} at \(X=10^5/\theta\le U^{.188}\), \(\lambda_P\ge U^{-1}\) with its actual sorted rule: \(B_0/N,K/T<U^{-24}\), the additional new anchors number at most \(4N/K+4q_0\), \(q_0=3N/T\), and the exceptional count is bounded by \(200 U^{.2}q_0/\kappa^3\), with \(200/\kappa\le X\). Also \(B(v)\le K\deg(v)\) and \(T>2K\). These loose hypotheses can equally be checked directly at another order.

\subsubsection{1. Normalize only once}\label{src-local:Direct-stock-both:normalize-only-once}

Write \(c(G)=(s(G)-1)^+\) where \(s(G)\) is the number of nonleaves of a nontrivial guest. If \(\sum_Gc(G)\le\Gamma_Cn^2\), apply C directly. Otherwise discard isolates, pad to \(nN\) edges with stars of at most \(n\) edges and merge two guests of at most \(n/2\) edges whenever possible, identifying one nonleaf in each (use either endpoint for an isolated edge). As in \emph{Two Distinct Core Thresholds and Local Pair Damage} §1, this preserves \(\sum c\) exactly, including when one or both guests have one edge. Afterward at most one guest has at most \(n/2\) edges. There are at most \(2N\) guests, since \(2N\) of size greater than \(n/2\) already exceed the budget; there are at least \(N\) guests by the individual maximum. At least \(N-1\) have at least two edges.

Count \emph{all} the following quantities on these resulting trees. In particular neither the original parent count nor any original path need survive batching. Restore each original guest by restriction at the end. With \(P\) the total number of distinct leaf parents (distinct per guest), \(B\) the total number of disjoint strict bare 17-edge paths from the deterministic stock lemma, we have \FitDisplay{
 \sum c> 2.10\theta n^2>1.049\theta nN,\qquad \sum c\le36P+18B.  \qquad\text{(2)}
}

\subsubsection{2. Parent supply}\label{src-local:Direct-stock-both:parent-supply}

If \(P\ge\theta nN/60\), use S. Omit the possible single edge and parents at the original hubs, the nonhub skeleton or the new anchors. Even counting every such excluded site in every guest and later discarding every exceptional guest, this loses at most \FitDisplay{
             2+2N\cdot\theta N/10^6+(\theta N/10^6)(n+1)
                  <\theta nN/1000 .
} At every remaining parent any one pendant edge has nonhub endpoints. There is also a stronger supply bound before the sorted insertion. In each normalized guest with at least two edges, with \(h_i\) original hubs and \(P_i\) distinct leaf parents, at least \(c_i-P_i-2h_i\) core edges have no hub endpoint, by the core degree identity of §3 below (also true if \(c_i=0\)). In addition there are at least \(P_i-h_i\) pendant edges from nonhub parents, disjoint from the core edges. Since every free-pin edge has a hub endpoint, summing gives \FitDisplay{
 S=1-\sum_h w_h/(nN)
 \ \ge\ \frac{\sum_i c_i-3\sum_i h_i}{nN}
 \ >\ 1.049\theta-\frac{6N^2\theta}{10^6 nN}
 \ >\ \theta\ >\ 8\delta_S .
} A singleton omitted from the count has \(c_i=0\) and costs no core edge. This supplies both the sorted assertion and the larger margin used by \emph{Mutable Protection for Distinct-parent Leaves}, independently of any later exception deletion. The parents may themselves be free pins. The chosen leaves cannot be pins, cannot be on the connecting skeleton and are avoided by the same nonleaf rooting and pruning rule as in the S supply step. No two selected edges share a vertex, since the parents are distinct and the single-edge exception was removed. The remaining count exceeds \(\lceil\delta_S nN\rceil\). Choose exactly that many and use the S allocation and completion. There is \textbf{no second batching or loss of a fraction of these parents}.

\subsubsection{3. Core incidence gives the kernel margin separately from the path pool}\label{src-local:Direct-stock-both:core-incidence-gives-the-kernel-margin-separately-from-the-path-pool}

Otherwise (2) implies \FitDisplay{
                       B>\theta nN/50.                            \qquad\text{(3)}
} To verify the nonpin margin without imposing the old path-count threshold, in a guest with \(s\ge2\) take the induced tree on its nonleaves. It has exactly \(c\) edges. Every leaf of this tree is a leaf parent of the guest. In a tree with \(L\) leaves, the total \(\sum_v(\deg(v)-2)^+\) is \(L-2\). Hence the number of core edges incident to any hub is at most the sum of their core degrees, at most \textbf{twice the number of hubs plus the number of leaf parents}. For \(s\le1\) there are no such edges. Consequently, even ignoring every edge outside the cores, the number of edges with no hub endpoint exceeds \FitDisplay{
  1.049\theta nN-P-4N\cdot\theta N/10^6>\theta nN .            \qquad\text{(4)}
} All of these edges count toward the nonpin fraction \(S\) in the original joint law. Withholding parity leaves cannot increase the pin count, and the same original hubs are used before and after cropping. This proves \(S\ge\theta\), the bound actually used by the P kernel, tilt, weighted comparisons and subsequent exposures. The construction does not require (3) to give this bound by itself.

Mark the central 13-edge intervals of the paths in (3). Those guests with fewer than \(\theta N/4000\) marks account for at most \(\theta N^2/2000\) marks. Since \(n\ge N/3\) and a guest has at most \(N\) marks, more than \(\theta N/200\) guests remain. Choose the same pool of \(2\lambda_P N\) guests there (use the actual integer quotas). Outside it at least \(N-1-2\lambda_P N\) guests have two leaves, enough to choose the original \((1+\delta_P)N\) parity leaves with at most two per guest, for \(\delta_P\le .01\). Include their parents as the prescribed extra marks; the hub bound holds on the original trees and the margin (4) is independent of the choice.

After the sorted insertion at least \(\lambda_P N\) pool rows remain nonexceptional. In each, a mark cannot meet a free pin: the two neighbors of any vertex of its central interval lie inside the original degree-two path and are not hubs. The marks are vertex-disjoint within a guest, so removing all those meeting any skeleton position or new anchor loses at most \(\theta N/10^6\) marks per row. More than \(\lambda_P N\) remain. Use the same groups, path counts, collars, crops and uniform final transitions from \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir}. No exceptional row is introduced and no extra parity resource is needed.

Thus under the stated separate hypotheses the required split has divisor \(2.10\) in place of \(162\). The long-path count used here is (3), not a claim of \(\theta nN\) disjoint paths. \(\square\)


\subsection{Separate the shadow-slot scale from the sparse physical colors}\label{src:Separate-shadow}
This is a replacement \textbf{bulk} estimate for the P branch, using \emph{Short Local Pin Rounding and a Smaller Bulk Envelope} (SL), \hyperref[src:Atom-random-cutoff]{Quantitative Exposure for Ordinary Atoms} (AC) and the common \hyperref[src:Exposure-and-errors]{exposure proof} (EE). It supplies the full previous P interface, including the stronger raw (P3) tests of \emph{Smaller A-B Error Cost: Trim Within the Tested Support}. All physical edges and exact path counts keep their previous roles. This is not a new endpoint-completion lemma.

\subsubsection{1. Choices}\label{src-local:Separate-shadow:choices}

Retain the margin assumptions and kernel bounds of \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates} for P, including any separately justified improvement of \(\kappa\). Assume \FitDisplay{
 U=200/a,\qquad X=\max(10^{1000},200/\kappa^2),\qquad X\le U^{1/10}.
} Hence \(U\ge10^{10000}\). The one-site densities are at most 2 and the transitions at most \(2/\kappa^2\). The normal slot and physical probabilities are at least \(\kappa/20\) and \(.48S\), respectively. \textbf{Give the shadow slot probability \(\kappa/100\)}, rather than \(a/100\). This is affordable: the combined pin and ordinary-position ideal mass is at most \(1-\kappa/3\) in a slot, with further normal slack \(\kappa/20\), protection at most \(\kappa/50\), and only pin inflation, backup \(a/100\) and negligible geometric errors still to pay. The physical direct, secondary and backup probabilities and the backup slot probability remain \(a/100\). Thus only the physical direct tag \(D\) and the physical secondary tag \(C\) among the nonbackup tags used in ordinary placements can cost more than \(X\); each costs at most \(U\). The shadow tag is denoted \(U_i(y)\) as in \emph{Shared Partial Embedding}, but it costs at most \textbf{\(X\)}. Normal slot \(G_i\), normal physical \(E\), and transition densities each cost at most \(X\). The original global coefficient and range estimates in terms of \(U\) are retained for concentration, pin averaging and backups.

In SL and AC use \FitDisplay{
 b=\eta=U^{-5},\quad \zeta=10^4\eta,\quad \omega=U^{-35},
 \quad \rho=1/X,\quad L=\lceil150\log_2 U\rceil .
} In particular \(K=\lceil100/\eta^2\rceil,\ J=\lceil4000K^2/\eta\rceil\); all remaining definitions, including \(\nu,\xi,T,D,M\) (the last \(D\) a numerical bound, not a tag), are those of AC. Stop as in SL, \textbf{retaining} the increment that first reaches the cap. We keep (Q), verified in §5. SL §2 works without change: \(q=2^L\ge U^{150}\), \(\kappa\ge 200/X\) as \(\kappa\le1\), so \(1-\kappa/10\) still leaves the required \(10\rho\) margin after division by \(1-\rho\). Use \(\rho\) in the deletion and length formulas, never as an additive error. The averaged intensities are exact.

Keep all AC and EE geometric, martingale and small deterministic error estimates \textbf{except} the propagation of \(\eta,\zeta\), the cap-hit proof and the adaptive-set test, replaced below. For example the (A) weight sum before adaptive restrictions is \(1\pm\omega\) after division by \(N\), and any deterministic costs absorbed in \(\omega\) are still so by (Q). Whenever (A) is reached, it loses at most \(6\zeta N\) candidate labels: at most \(\eta N\) prior new slots, at most \(4\zeta N\) from direct neighborhoods, and \(R^2\) geometric and pair-cap exclusions. Already occupied pin and skeleton slots have shadow indicator zero. Consequently for \(j\le2\) earlier direct neighbors the relative denominator error is at most \FitDisplay{
                     e_j=20X U^j\zeta,\qquad e_2<.001.             \qquad\text{(1)}
} This gives conditional point probabilities at most \(3XU^2/N\). AC's bounds for all fixed tests at tolerance \(\omega N\) up to stopping still hold: the previous \(2U^4/N\) suffices there. We use the same at-most-\(10KT\) basic increments and at-most-\(10N\) per-guest totals, splitting a fixed number of classes when needed. All extra tests below are on the same lists, their restrictions by predecessor type, and the charges themselves.

\subsubsection{2. Charge control by a one-sided host estimate}\label{src-local:Separate-shadow:charge-control-by-a-one-sided-host-estimate}

We require \(O(\eta N)\), not \(O(U^4\eta N)\), new charges at a host. We prove this \textbf{before} using the absence of a stop. Here is the relevant upper estimate. Let \(b_a\ge0\) be a prescribed mass at a new anchor, at most \(10KT\) per anchor and with per-guest sum at most \(10N\); let \(W_i\) be either 1 or an extra \(G_i(z)\) for \(z\) far from the tested host \(y\). Put \(T_b=\sum b_a/N^2\). Including only new anchors sampled by the stopping time, one has \FitDisplay{
 \frac1N\sum_{a:\,a\mapsto y} b_a W_i
 \ \le\ (1+10e_2)\frac1{N^2}\sum_a b_a\,O_0(y)
              +10^5 U^{12}\omega .                              \qquad\text{(2)}
} Here \(O_0\) stands for that guest's own unrestricted or corrected marginal. In particular the right side is at most \(3T_b+10^5U^{12}\omega\). This estimate holds simultaneously for the finitely many mass classes used here and the usual polynomially many labels. If the guest is excluded from this role at \(y\), its nonnegative target may just be retained on the right.

Indeed EE §3(2) at this fixed host replaces the realized summands by conditional means through the first hit. Upper-bound their denominators using (1), and omit all adaptive restrictions except the following one. For any direct predecessor \(p\) which is not an old nonhub skeleton vertex, retain the requirement that \textbf{its} earlier direct neighbors be far from \(y\). This is required by (A) for \(a\) and known at the time of placing \(p\). Apart from the factor \(1+2e_2\) and the martingale error the resulting upper sum has terms \FitDisplay{
 N^{-2} b_a O_0(y) W_i U_i(y)
       \prod_{r\ {\rm earlier\ direct\ at}\ a}D(r,y).             \qquad\text{(3)}
} There is at most one nonskeleton predecessor in this product. Indeed a two-predecessor anchor must be the chosen meeting next to an old end of a two-old path; both old ends there are nonhub skeleton vertices. If the nearer link is direct its old endpoint is fixed. With two direct links the other predecessor is new or fixed. With just one direct link this assertion is immediate. Where a predecessor is not yet exposed, do \textbf{not} extend to its realized value: upper-bound by including all predetermined children of each already exposed predecessor, not just the children reached by the stop. For the terms with only fixed predecessors extend directly to the entire list. All these additions are nonnegative.

Group the terms using a nonskeleton predecessor at that predecessor, with the optional other (fixed) factor \(D(r,y)\) frozen. For a new predecessor use EE's all-guest scaled test: the grouped mass may be as large as \(10N\), but the coefficient after the basic mass is at most \(2X^2U^2\le U^6\). Its conditional mean for the factor \(D(p,y)\) is at most \(1+3e_2\): the full numerator has the extra direct tag to \(y\) and mean \(1\pm\omega\) by separated addresses exactly as in EE §5, all exclusions can only decrease it, and (1) bounds the denominator. On an omitted group use zero. The remaining coefficient is nonnegative, and the indicator of reaching this predecessor can now be removed for the upper bound. For a free-pin predecessor use the same grouped injection estimate and the corresponding normalized pin average with \(D(p,y)\), giving at most \(1+3e_2\). This argument uses the colors \textbf{already fixed}, not independence at a realized predecessor.

After these replacements only the fixed skeleton factors, slot \(U_i(y)\), and possible \(W_i\) remain. The guest and different fixed skeleton labels are mutually far. Nonzero factors involving \(y\) require it far from the corresponding names. Each address \(\{r,y\}\) is separated from \(\{i,z\}\) even if \(r\) is close to \(z\), by the two sums in EE §5. Two fixed factors at \(y\) are separated from each other by the skeleton-label distance. Use SL §2's tag averaging over the predetermined weighted groups, exactly the final step of EE §5; a fixed host occurs in at most \(2M\) skeleton placements. Geometric omissions may be dropped for this upper bound. The estimate is simultaneous before the stopped placement, and no coefficient depends on its future. This proves (2): \((1+2e_2)(1+3e_2)\le1+10e_2\). The additive allowance covers the two stopped replacements, pin normalization, and final tag test: at most two predecessor types, three direct counts, and two choices of a fixed older term, each with at most the \(4U^6\omega\) absolute-majorant error and \(U^6\) outside factors.

Apply (2) with \(W_i=1\) to new link-degree-plus-occurrence charges and separately to meeting-anchor \(K\)-weighted original degrees. Per guest these total at most \(5\eta N\) and \(\eta N\), respectively; there are at most \(2N\) guests. Both classes are below \(100\eta N\) at every host, through any first hit. The old skeleton charges are below the same bound by their \(4/N\) point estimate and the corresponding martingale, and the pin link charges by (B) and the fixed-host injection test. Check these earlier phases on completion, as all charges are nonnegative. Their sum is below \(\zeta N\). Thus there is no stop on simultaneous success. Nothing in (2) presumed this conclusion.

\subsubsection{3. Two scales for predecessor errors}\label{src-local:Separate-shadow:two-scales-for-predecessor-errors}

Use the same predetermined weight arrays grouped at either anchor of a role and at its predecessors to depth two, including \textbf{bridge} predecessors, as in EE §1. Split into a bounded number of such arrays of basic masses \(\le10N\) in total per guest. Two controls suffice.

\begin{itemize}
\tightlist
\item
  Every set of at most \(10\zeta N\) hosts captures at most \(10^6 X U^2\zeta N^2\) mass per array. For a fixed set the sum of compensators is at most \(1000 XU^2\zeta N^2\) using \(3XU^2/N\), the skeleton bound, or (B) summed over the set for the pin injections. For the latter use one independent contribution per hub; the fixed-host mean from (B) is below \(100N\) even for grouped masses. At increment scale \(10N\) the exponential-moment bound at 1 gives failure below \(\exp(-10^4 XU^2\zeta N)\). This beats the at most \(\exp(10\zeta N \log(\mathrm e/(10\zeta)))\) sets. The combined tests may be applied to a final direct neighborhood or other adaptive set.
\item
  For any single \textbf{prespecified} neighborhood of at most \(R\) names the captured mass is instead at most \(\omega N^2\) per array, with failure at most \(\exp(-\omega N/20)\). Indeed the same compensators now cost at most \(100XU^2 R N\ll\omega N^2\) by (Q), with no entropy to pay. Here and below such comparisons follow, for example, from \(U^{40K}R^{20}/N\le\omega^2/200\). Apply this specifically to the balls of prohibited distance about each possible \(y\) in the fixed hub graph, which is chosen before skeleton placement. For any tests whose weights are fixed only after skeleton placement, the skeleton part of this second claim follows directly from the multiplicity cap: at most \(2MR\) skeleton positions in the ball, each carrying at most \(10N\). The identical bound for delayed fixed weights on a small \emph{adaptive} set is not needed: as in EE, the grouped masses can be taken to be deterministic unweighted structural majorants.
\end{itemize}

For later use consider the \textbf{lower} estimate in (E) for \(b_a=m_a\), the primary-edge count at \(a\), with no extra slot factor. We need it only on nonexceptional primaries and for the full process. In particular a new such anchor has at most one earlier direct predecessor. In the derivation of (3), the fixed-host contribution lost by omitting eligibility at \(y\) is at most \FitDisplay{
                            10^9 X^2 U^3\zeta .                     \qquad\text{(2a)}
} Indeed EE §5 places the losses from earlier linked or distance constraints, direct-edge collisions and the linked-pair cap into the grouped sets above. For the last two types these are subsets of the final direct neighborhood and of the at-most-\(4N/T\) saturated partners respectively; distance losses use the small balls. Earlier new occupancy affects at most \(2\zeta N\) guests; pin/skeleton occupancy gives a zero shadow tag. Guests themselves or their skeletons near \(y\) cost at most \(10R^2/N\) normalized mass. There are at most two earlier linked neighbors and two earlier direct neighbors of each, so the sum before multiplying the factors is at most \(10^8 XU^2\zeta\) on the normalized scale. The multiplier \(O_0(y)U_i(y) D(p,y)\) costs at most \(2XU\), proving (2a).

For the replacement of \(D(p,y)\) itself, the conditional numerator omits at most \(6\zeta N\) values at a new predecessor \(p\), each costing at most \(2X U^3\) before division by \(N\) (two earlier direct factors and the extra one). By (1) and the raw product test the replacement thus costs at most \(100XU^3\zeta\) per unit of grouped mass, \textbf{before} multiplying by \(O_0(y)U_i(y)\le2X\). The groups omitted because an earlier direct neighbor of \(p\) is close to \(y\) are known at its exposure and paid using the depth-two ball estimate. The normalized total basic mass is at most 2; the change at the original denominator is covered by (1) or the direct upper bound \(1+\omega\) on that denominator for a lower estimate. Free-pin predecessors use (B) as in (2), with no exclusion loss of this kind. In the final slot and fixed-skeleton test the previously dropped geometrically inadmissible groups cost at most \(100U^4R^3/N\). The exceptional-primary count itself costs at most \(10^3\eta\) by the charge estimates and its ideal mass bound. Adding all these and the free-pin primary terms of (B), a two-sided normalized error of \FitDisplay{
                           10^{11}X^2 U^3\zeta                     \qquad\text{(3a)}
} suffices for the primary part of the incidence calculation (G). In using (2a) and then the conditional predecessor estimate, exclude a group near an earlier neighbor only once; the displayed upper bounds allow double charging. No adaptive set has been used as a constant in an earlier conditional expectation.

\subsubsection{4. Pressure and the finer endpoint scale}\label{src-local:Separate-shadow:pressure-and-the-finer-endpoint-scale}

The atom marginals from EE §4 still have AC's scaled fixed-position error \(U^{13}\omega\). In ordinary placements the fixed tags for one or two prescribed positions contain at most one secondary tag and \textbf{no} direct tag. Thus for a single specified position the point bound times \(N\) is at most \(2UX^3\): the transition or marginal, one normal slot and at most one normal primary factor besides the possible secondary. At two positions the bound times \(N^2\) is at most \(2UX^6\), paying two transition densities, two normal slots and at most two normal edge factors. For ordinary estimates continue to use the coarser global \(U^{4j}/N^j\) bound in AC when proving pair costs or handling backups.

Here is a detailed ledger; all site and edge errors are additive, and a row or column is divided by \(N\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{(C).} Exceptional-primary and special masses are at most \(7\eta N\) in a guest by AC; using \(2UX^3\) for their one-point cost is sufficient. For a different role at a new primary the earlier direct count is at most \textbf{one}. The (D) coefficient after multiplication by \(N\) with the final slot removed is at most \(X^2\). Omitting \(6\zeta N\) labels and changing the denominator of (A) costs at most \(100UX^3\zeta\) per role by (1). Multiply by the frozen slot at cost \(X\) and sum against at most \(3(n+1)\) basic mass, with the \(1/N\) restored. Free pins use the injection estimates without this adaptive loss. For the extra two-sided losses \(h_i(y)\) in EE §4 use only the \textbf{prespecified-ball} estimate of §3 here for a column and the \(R/N\) estimate for a row. Neither loss is required for the individual upper bound. This gives both the one-site upper estimate and the two-sided summed estimates with error at most \FitDisplay{
                            10^6 UX^4\zeta.                     \qquad\text{(4)}
  } This applies to degree coefficients, signed bounded endpoint coefficients and their products with the raw protections in (P3).
\item
  \textbf{Internal-edge upper pressure.} As in EE §6 separate exceptional-primary edges and edges incident to special positions, using \(2UX^6\) with their basic masses. On the other edges the signed orientation's conditional density costs at most \(X^2\), and the two slots, primary factor and tested edge factor cost at most \(X^4\) together. The nonmeeting primary integration again uses at most one direct factor at (A), so omission and normalization together cost at most \(100 U X\zeta\) times that bound. Sum the basic edge counts over all guests divided by \(N^2\), and use the two-slot test as before. Earlier-neighbor and later-secondary closeness restrictions may be dropped in this upper estimate as in EE §6. The error for both orders together is below \(10^7 U X^7\zeta\).
\item
  \textbf{Primary and secondary pressures.} For a normal pair in a primary direction take \(b_a=N\sum_v\Pr(v\mapsto z\mid a\mapsto y)\), over the relevant first children, omitting special first children. Apply (2) to \(b_a/X\le m_a\) with the extra slot, restoring \(X\) and the common physical factor (at most \(X\)). This costs at most \(10^4 X^3 U^2\zeta\) using (1) and the bounded total primary mass. Free-pin primary terms use (B) with this extra slot inside the test. Charges at an exceptional primary host are at most \(200\eta N\), and the number of special first children and of secondary attachments at a host are each at most \(2\zeta N\). Their costs are bounded by the one-point estimate, including the comparison with the ideal terms. Allow \(10^6 X^3 U^2\zeta\) for these pressures in both directions.
\item
  \textbf{Joining.} Combine (3a) and (4) for (G), with (4) used on the column sum of ordinary incidences. The remaining frozen normal slot is averaged as in EE. Missing direct and secondary edges and the skeleton count perturb the physical formula by at most \(100 X^2(\eta+R/N)\), since the ideal densities are bounded by \(X\) per specified site. For errors not explicitly displayed in steps 1--3, the fixed-tag, martingale, injection-normalization, geometric and final averaging terms as in AC are below \(10^6 U^{19}\omega\) in total: at most \(U^{13}\omega\) per normalized replacement before up to \(U^6\) frozen factors and bounded mass, with at most the two orientations, three predecessor types, two fixed-label tests, and the classes listed in steps 1--3. These costs are negligible even compared with \(\zeta\). In particular the first three steps are simultaneous without division by the mass of a possibly small support.
\end{enumerate}

Thus \(10^{13}X^7 U^3\zeta<a/1000\) bounds the entire pre-matching charge in the ordinary degree and pressure comparisons. The masks and the tested endpoint positions in (P3) use only step 1 and the existing raw tag tests, not (3a). Their error, including matching and backup, is at most \FitDisplay{
                10^{10}X^4U\zeta+10b+10^6 U^{19}\omega
                  < 2a/U^2.                                    \qquad\text{(5)}
} The strict inequalities follow from \(X\le U^{.1},\ \zeta=10^4 U^{-5}\) and \(U\ge10^{10000}\). In particular there is enough margin for AC's pair estimate, matching with its original \(\nu\), and the backup step with its original \(10b\) allowance. Their proofs use only the verified capacity bounds, the old global \(U^{4j}\) point bounds and the unchanged link-pair cap. Hence the original aggregate leftover degree comparison and (P2)--(P3) remain valid, with exactly the same path stocks and proposal prefactor formula, without replacing any full-order raw-mask tests by low marginals.

\subsubsection{5. Inversion, including the short-separator option}\label{src-local:Separate-shadow:inversion-including-the-short-separator-option}

With \emph{A Shorter First Separator Scale}, replace only the dyadic depth by \(J=\lceil4000K/\eta\rceil\). In particular we allow two fixed direct predecessors as in §2. A sufficient common condition is \FitDisplay{
                N\ge\left\lceil\exp(U^{21})\right\rceil,\qquad
                \log\Pi\le U^{20.3}.                          \qquad\text{(6)}
} The second inequality is a conclusion, with \(\Pi\) as in \hyperref[src:Path-AB]{Reserve and Parity Correction}. Without \emph{A Shorter First Separator Scale} replace \(21\) by \(26\).

Here \(K\le101U^{10}\), \(J\le 5\cdot10^5U^{15}\) in the short case or \(J\le10^8U^{25}\) otherwise, and \(\nu\ge U^{-75}\). Use \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} as in SL, with \(B,C\le U^{10.01}\) and \(\alpha=\nu\). Directly from its formula list: \FitDisplay{
\begin{aligned}
 \log L_0,\log L_{\rm PN},\log M_{\rm PN}&\le U^{10.03},&
 A_{\rm PN},\log(1/\lambda_{\rm PN})&\le U^{10.05},\\
 \log J_{\rm PN},\log(1/r_{\rm PN}),a_\star,\log(1/\nu_{\rm PN})&\le U^{10.07},&
 \log H_0,\log N_{\rm PN}&\le U^{10.10},\\
 \log F_{\rm PN}&\le U^{20.1},&
 \log(1/\kappa_{\rm PN}),\log(1/\xi),\log\Pi&\le U^{20.3}.
\end{aligned}
} For example \(10^4\log U<U^{.01}\), so \((B+1)\log(3C+3)+\log(100B^3)\le U^{10.03}\), \(\log F_{\rm PN}\le 2B(A_{\rm PN}+1)\), and the reciprocal pair threshold has log at most \(3\log F_{\rm PN}+U^{10.12}\). Thus \(\Pi^{20}\le N\) under (6).

Write \(s=20\) for the short case or \(25\) for the other and \(u=\log N\). Then \(\log(UM)\le U^{s+.4}+\log u\). Since \(L\le U^{.002},\ \log(16LX)\le U^{.002}\), we have \(\ell\le U^{.105},\ H\le U^{.11}\). Consequently \(\log R\le U^{.12}(U^{s+.4}+\log u)\). As in SL, (Q) follows from \(u\ge U^{.2}(U^{s+.4}+\log u)\); this holds at \(u=U^{s+1}\) and persists by monotonicity. The numerical hypotheses for the separator change follow immediately from (Q) and \(\xi\le1/[200(K+1)^4U^{12}]\). No other path-stage lower bounds on \(N\) are dropped.

\subsubsection{6. Use on the leaf branch}\label{src-local:Separate-shadow:use-on-the-leaf-branch}

An independent application of (6) works also in S for \FitDisplay{
 \delta_S=\theta/100,\quad \kappa=\delta_S/4,\quad
 \epsilon=10^{-24}\delta_S^9,\quad X=\max(10^{1000},200/\kappa),
 \qquad U\ge\max(X^{10},200/\epsilon),\qquad a=200/U .
} Keep \(\epsilon\) (not \(a\)) for the shift in the two physical probabilities and the error allowance in \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion}. Use \(a/100\) for the three auxiliary physical probabilities and backup slot, and \(\kappa/100\) for shadow slots. This only spends part of the physical slack. To check the \(X\) bounds, the preselection stock in \emph{Integration of Partial-Embedding Estimates} is at least \(10\delta_S nN\) before structural exclusions. Losses of eligible parents outside hubs, from skeleton/marks and exceptional guests, are below \(\delta_S nN\) by that same calculation and (Q). Each remaining such parent supplies a \textbf{different} edge to a leaf, none a free-pin edge; omit the possible one-edge guest. Hence \(S\ge 8\delta_S\), not merely \(\lambda\), while \(\lambda\le1.01\delta_S\). Thus the normal physical probability \((S-\lambda+\epsilon)J^*\) is at least \(.49\delta_S\). Transitions are bounded by \(10/\delta_S\), and the normal and shadow slot reciprocals are at most \(100/\kappa\). The total slot budget now includes a second \(\kappa/20\) for terminal slots already containing the protected fraction; the original \(\kappa/3\) margin still suffices for this and all revised colors.

Use the same estimates (1)--(4) for both primary types, with the original S kernel in place of tilted transitions. The tests (I), (J) and the three-address test use only raw bounded coefficients as in AC. Their bounds, including the physical comparison before the explicit \(\epsilon\)-shift, are within \(a/100\le\epsilon/100\). Thus all inputs of \emph{Quantitative Leaf Completion} hold; impose also its indicated single-power size threshold. For \(\theta=10^{-923}\), \(X=10^{1000},\ U=10^{10000}\) suffice; here (6) is below \(10^{10^{210000}}\). \(\square\)


\subsection{Price each hub at its own effective trial count}\label{src:Own-size}
This gives the \textbf{conditional geometry, activation and step estimates} of \emph{Direct Links Using Ordinary Edges} (ND), at \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad U^{11.15}\le N\le10^{8100},
 \quad v=\log N<\min(N^{.0016},U^{.020}),\\
 x=4.39,\quad w=2.42,\quad T=U^{-x}N/v,\quad
 \eta=U^{-w},\quad e=\eta/1000,\quad \zeta=10^4\eta,\\
 K=\lceil100/\eta\rceil<U^{2.429},\qquad
 X=8.5\cdot10^{41},\quad Y=10^{85},\quad Y_S=10^{46}.
 \end{gathered}
} Keep the ND laws, thresholds, slot floors, true pressure and vacancy hypotheses, including \(S\ge10^{-39}\), \(\kappa=10^{-39}/4\) and \(a_{\min}\ge10^{-477}\). Here \(Y_S\) is the actual S auxiliary price. The P secondary and backup prices are still \(Y\); its direct placements use normal edges. Keep all the genuine role, uniform-last, guard and entered-prefix conventions of ND and \emph{Stepwise Normalization of Legal Placements} (CS), including the separate losses from already spent direct addresses, which are \textbf{not} estimated by these preliminary prices. No matching, stopped scalar, chronological-pressure or terminal conclusion is inferred here.

\subsubsection{1. Active hubs and true sizes}\label{src-local:Own-size:active-hubs-and-true-sizes}

Use \FitDisplay{
 \begin{gathered}
 q_0=3U^x v,\quad B_0\le D=U^{6.829}v,\quad D'=U^5v,\\
 V_b=10 U^{.2}q_0,\qquad V=U^{6.846}v,\qquad R_h=U^{5.94}v .
 \end{gathered}
} Retain \textbf{all} original marks \(B(v)>T\), parity parents, the original hull, paired exits and the resulting old positions of \emph{Only the Original Hubs Need a Pin Law}. Do not require \(Dq_0<N\). A mark \(B(v)>T\) now acts as a hub only if it has at least \(.99 T/K\) neighbors off that original hull. Other such marks are old nonhubs. All their adjacent hull positions were made old by the mark, independently of this distinction. Thus genuine non-old attachments at such a mark start in the off-hull directions. These contribute under \(.99T\) to the effective mass, paying the \(3T\) basic bound of \emph{Charge Actual Atom Mass at Paired Exits} §2 even after all later cuts. Its original degree is at most \(q_0+.99T/K<T\). It is not a new meeting or exit. Its ordinary roles are averaged, as for other old nonhubs. No branch is lost: these offshoots are ordinary forest inputs, not pins. The size pruning (including the proportional P cut) uses the resulting actual pins and nonpin count. Keep the old supply tests, and do not select an extra parent, path or leaf. The two effective-mass thresholds \(T,eT\) remain above \(8K\).

For an active hub \(j\), with \(w_j\) free pins, we have \FitDisplay{
 w_j\ge .99T/K-2>2N/D,\qquad
 d_j=N/w_j\le1.02 K U^x v<U^{6.8391}.
} In this note \(d_j\) is an inverse size, not the denominator in the continuous kernels. Use the same hub sort, branch and parity rules as ND. For the branch-first nonhub trials order the induced forest of nonhub branches parent first, thus each has at most one earlier nonhub neighbor. Cap their cumulative one-plus-hull-degree at \(4U^{.2}q_0\) at each label, retaining the crossing. The \emph{Only the Original Hubs Need a Pin Law} chord divided by \(2q_0\) has compensator at most 16 and threshold \(2U^{.2}\); this cap and the hub degree cap (including overshoots) fit \(V_b\). Keep the \(100B_0\) nonbranch chord of \emph{Balancing Ordinary Slots and Two Pin Surpluses} (BO) also for proposals. They fit \(V/10\). In particular \FitDisplay{
 \begin{gathered}
 100(q_0+1)K^2<N,\quad B_0<N/(10K),\quad
 B_0/N<U^{-4.301},\quad K/T<U^{-4.314},\\
 V/N<U^{-4.286},\qquad 5V+q_0V_b<U^{-2.125}N,\\
 q_0+2U^{.2}q_0^2+2N/U^2+100/\kappa^3<3U^{-2}N.
 \end{gathered}
} Thus all conditional point and redraw bounds apply through the crossing trials.

Here is the \textbf{true} surplus above unit mean on hub \(j\): \FitDisplay{
 \begin{aligned}
 a_j&=\max(1,U^{-4.626}\min(d_j,D')),\\
 b_j&=\max(1,U^{-4.891}d_j),\\
 \mu_j&=U^{-3.11}(a_j+\sqrt{b_j}).
 \end{aligned}                                                    \qquad\text{(1)}
} Use \(1+\mu_j\), before all exposures. These parameters have no relation to the later matching clock. We have \(\mu_j<U^{-2.1355}\), so even \(2\max\mu_j<a_{\min}/4\). The temporary multiplier in \emph{A Provisional Size Floor for the Merged Matchings} (PF) is \(M_j=\max(1,d_j/D')\le U^{1.829}\). The extra incident load is at most \(20V_b/D'<\kappa^2/100\), directly from \(V_b/D'=30U^{-.41}\). Keep the full score and the separate final thinning.

Use \FitDisplay{
 \begin{gathered}
 \epsilon_{\rm initial}=U^{-5.85},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)
       =(U^{-3.09},U^{-5.54},U^{-2.465}/D')N^{-.0002},\\
 (A_p,A)=(U^{3.32},U^{5.77})N^{.0003},\qquad
 W=W_f=U^{2.70}D'N^{.0003}.
 \end{gathered}
} Indeed \(4U^{5.85}+A+2<R_h<V/10\), \(A_p D'/N<U^{-2.809}\), and \(W/N<U^{-3.427}\). Retain the finite pilot parameters \(L+3\le300,\ q<U^{.396}\), read factor \(U^{.227}\), the one-end comparison through four prescribed successes, and the directional and mate rules of ND. Here \(1000U^{20}N^{-8}<U^{-69}\).

\subsubsection{2. Individual counts rather than a common small-hub tolerance}\label{src-local:Own-size:individual-counts-rather-than-a-common-small-hub-tolerance}

For the unmodified count divided by its nominal size use per-stage deviations \(U^{-3.123}\sqrt{a_j}\) before the last thinning and \(U^{-3.111}\sqrt{b_j}\) at that thinning. These are literal finite tolerances, without a further power of \(N\). A count term after the raw stage is at most \(\min(d_j,D')/N\) before the thinning, and \(d_j/N\) at that thinning. Its mean is a one-address prediction. For the raw exposure the range per candidate is at most \(10/N\), with read at most \(24V_b\) by \emph{Reading a Coin in Its Own Paired Union}, so \(N/(U^{6.30}V_b)\) is already ample. At every subsequent exposure through first failure the sum of conditional means is below two, by the exact one-address forecasts and the preceding count errors. Thus the sum of variances is bounded by twice the relevant point cap. The read-Bernstein exponents are at least \FitDisplay{
 \frac{N}{50U^{6.246+.227+4.626}},\qquad
 \frac{N}{20U^{6.222+4.891}}
} respectively: the last coins for different count addresses are independent (variance sum at most twice the point cap, so the ordinary Bernstein denominator factor is below five). Both exceed \(10^3v\) (the tighter denominator has log to base \(U\) below \(11.121\)). The raw trial and initial omissions are separate. The deterministic and PF measurable charges together allow the smaller of \(2A_p d_j/N\) and \(8A_pD'/N\) on an individual count. In particular they cost at most \(8A_pU^{4.626}a_j/N
<10^{-6}U^{-3.11}a_j\). The weighted chord exponent \(A_p U^{-1.829}\) suffices. Use \(d_*=U^{-3.50}N^{-.001}\) and final threshold \(U^{-3.38}\) in \emph{Charge Erased Winners by Weight Rather Than the Largest Possible Weight}; \(20q U^{.2+1.829}q_0/N+40B_0/N<d_*/10\) and \(d_*N/D>N^{.04}\). Thus the individual count has error below \(.75\mu_j\), including lost candidates: \(300U^{-.013}<.37,\ U^{-.001}<.60\), and the other count costs are at most \(20 V/N+10^4U^{-3.38}\).

To count the actually unused winners, at a host with \(m\le2U^{.2}q_0\) hub occurrences we have \(\sum w_j/N\le1\) and \FitDisplay{
       \sum_j(w_j/N)(a_j+\sqrt{b_j})
          \le2+m(U^{-4.626}+U^{-4.891})<2.01.
} The same bound per guest uses \(m\le q_0\) and \(\sum_j w_j/N\le(n+1)/N\). On incoming terms prelist the positive sum with deterministic weights \(\mu_j\), dividing by \(\max_j\mu_j\) before using the unmodified bound (omit the test if empty). Its ideal forecast before the division is at most \(4.1U^{-3.11}N\): there are at most \(2N\) guests, each with \(\sum w_j/N\le(n+1)/N\) and density at most two, including the actual surplus. The additive error at the undivided scale is negligible. The combined intended outgoing and incoming allowances can thus use \(6.2U^{-3.11}N\). Conditional on the available winners, each is unused with probability at most \(1.75\mu_j\). The original independent injection chord gives the same \(20U^{-3.11}N\) bound: at one center use the deterministic unused count for outgoing pins and the independent single-hit indicators for incoming pins. A hub cannot hit its own center.

\subsubsection{3. Refine the last pin exposure}\label{src-local:Own-size:refine-the-last-pin-exposure}

Keep all ND one-arm, incoming, terminal, restricted and auxiliary lists, the positive versions, and the reciprocal \(\max(1,1/O_g)\) on its permitted support (first mean at most three). In particular separate the one-hub mixed comparison from the priced incoming first-child hit, and evaluate the fixed next transition outside the one-hub test. Up to and excluding the last thinning use per-stage tolerances \(U^{-2.32},U^{-2.25},U^{-2.15}\) respectively on the unmodified, direct and mixed terms, times \(N^{-.0002}\). The raw power before \(V_b\) is below \(6.40\): even at the \(U^{.59}/N\) raw ceiling with \(24 V_b\) reads, \(2(2.32+.59)+.1<6.40\). Individual counts were treated separately. At the merges \FitDisplay{
 \max(4.64+.06,4.50+.40,4.30+.85)+.227+.046
 < 5.44
} before \(D'\). The pilot, stopped auxiliary sums and exponents are as in ND. Keep full-score tests through the last step with zero final drift: no shared winner between a pin and the other address in its own separated test is permitted.

The following final deviations are \textbf{one-time} tolerances, again without a further power of \(N\): \FitDisplay{
\begin{array}{c|c}
 \text{test}&\text{tolerance}\\\hline
 \text{unmodified}&U^{-2.075}\\
 \text{one direct, either branch}&U^{-2.021}\\
 \text{auxiliary mixed}&U^{-1.833}\\
 \text{priced P mixed, either type}&U^{-1.995}.
\end{array}                                                     \qquad\text{(2)}
} Here are details of the exponents. At preassigned separated addresses the final conditional coins retain constant read (at most four in the one-pin lists), by the single winning slot/edge and the one adjacent color. Use the ND bounds, with \emph{Pin Tests After Freezing the Next Transition} §2 for the auxiliary range: the powers before \(D\) on the first three are at most \FitDisplay{
 4.15+.12,\quad 4.042+\log_U(400Y_S),\quad
 3.666+\log_U(100X^2)+\log_U(10^5X)+\log_U 100 .
} For the second bound use \(20\) on the positive sum at the previous stop, and the actual price \(\le Y_S\) also on the P direct and separate reciprocal tests. For the third, at most two varying conditional densities or one density and one tag beside the pin cost \(100X^2\); the old positive unpriced bound is \(10^5X\). All three exponents exceed \(10^3v\): the powers above are below \(4.271\), and \(v\le U^{.017}\) at the lower endpoint, with \(N/v^2\) increasing thereafter.

\textbf{One hub.} Use the P priced mixed tolerance in (2) at a nonexceptional hub. If the physical factor varies it is precisely the term \(F(y\mid p)E(p,y)\) at a first site, where \(p\) is the variable pin and \(F\) is the first conditional density. Put \(\bar E\) for the deterministic reciprocal on the eligible domain. Include the auxiliary nonnegative list with this factor replaced by \FitDisplay{
                   F(y\mid p)^2 E(p,y)^2/X .
} There is only \textbf{one} actual color indicator since its square is itself. All range bounds here concern the forecasts of this actual term, not squares of conditional means. The point multiplier \(X^3\) suffices. Use constant accuracy on this auxiliary before the last step: the raw and merge exponents already used with ranges \(100X^3\) and tolerance \(1/10^4\) suffice, and its drift is at most \(800X^3D'\epsilon_1\).

Its initial positive mean is at most \(10^4\). For \(t_*\le1\), \(O_g\ge .499\), so \(F\bar E\le41/S\), and the mean of \(F\) under the anchor law is at most two. For \(t_*>1\) use the maximizing prior load \(b>1/2\), and write \(w_*\) for the maximizing last insertion, with \(w_*\le b\). In the original notation \(\tau\) is the mean load. For a nonexceptional source \(d_g\ge b\). On \(t_p\le\tau+b/2\), \(O_g(p)\ge1/2\). Otherwise there are at most \FitDisplay{
 3N((\tau-b)_+/b+|F_{\rm exc}|/N)
} possibilities for \(p\), by summing \(t_p-b\): only the exceptional sites are below \(b\), and \(\tau-b\ge-\kappa/100\). If \(\tau\ge b\), then on this second part \(O_g(p)\ge S/2+(\tau-b)/(2b)\), since \(t_p\le b+w_*\). Always \(O_g(p)\ge1.30\kappa\) on permitted arguments. Consequently \(\sum_p 1/O_g(p)\le 20N\) there, using the allowed exceptional count. Now \(O_gF\le4\) and \(O_gF\bar E\le20/S\). Taking the unit upper on a normalized color in the initial admissible pin average therefore gives the claimed bound, since the extra squared-price factor leaves one \(\bar E\), not two. Thus the final conditional variance sum before the read factor is below \(10^5 X D/N\) for the original list; the point range is at most \(X^2 D/N\). If no first physical tag varies, the conditional marginal is bounded by \(X\), with positive mean at most two, so the same estimates hold. This covers the prescribed singles and adjacent pairs, including the uniform last step. The final exponent is at least \(N/(10^7 X U^{3.990}D)>10^3v\). The genuinely exceptional guest comparisons keep their separate aggregate allowance, not this kernel calculation.

\textbf{Incoming.} For a P priced first-child hit at a fixed anchor label \(y\), include the slot at the prescribed child \(z\) and the deterministic price \(\bar E(y,z)\) as in CS. Before restoring the physical indicator, the last conditional positive mass is at most 400. Indeed the initial charge is below 200 by ND §2, and the preceding comparison errors are smaller than one. In a fixed orientation at a true free pin there are at most \(T\) first-child edges, since this pin has \(B(v)\le T\). In particular use at most \(2Tw_j\) in the numerator for hub \(j\), not a separate \(10N\) bound for every single winning term. Repeated terms for the same initial guest slot are taken together. The true multiplier obeys \FitDisplay{
                F(z\mid y)\bar E(y,z)G_i(z)\le41X/S
} on the tested terms: for underload use \(O_g\ge.499\); in overload a high child costs \(150/S^2\), a low child at most \(9X/S\) by \emph{Use the Low-child Kernel and the High-child Slot Separately} §1. The bounded fallback has the same upper. After \(N^{-2}\) scaling this is a point bound \(82XT/(SN)\) in the last step, since the \(w_j\) cancels. Thus with read at most four the Bernstein exponent there is at least \FitDisplay{
         \frac{N S}{5000\cdot82XT U^{3.990}}>10^3 v;
} the remaining ratio to \(v\) has decimal log greater than \(3.05\), using \(S\ge10^{-39}\) and the actual \(X\). This is for the priced basic hit, not a newly asserted ceiling on an arbitrary grouped structural array.

The PF charges still apply. In particular \(10^6 X^2 A_pD'/N<U^{-2.40}\) for the mixed erasures, the direct bill is as in ND with the true direct prices, and the larger mixed drift is at most \(800U^{.402}D'\epsilon_1<U^{-2.049}\). For denominators use \(.75\max\mu_j\) on the individual counts. The priced normalizations therefore cost at most \(4\cdot10^4 U^{-2.1355}\), the unpriced ones at most \(4\cdot10^5 X U^{-2.1355}\); the direct uses \(40U^{-2.1355}\). With (2) these give \FitDisplay{
 \rho_0=U^{-2.07},\qquad \rho_D=U^{-2.015},
 \qquad \rho_E=U^{-1.994}\ (\text{priced P}),\quad
                      U^{-1.83}\ (\text{auxiliary}).
} For the unmodified numerator and the normalized primary count the same positive bound as ND holds; denominator corrections on a \(10^4\) upper fit this price. All activation estimates are on the preliminary admissible lists, with the same aggregate-only direct claims at erased terms as before.

\subsubsection{4. Variable means and restrictions}\label{src-local:Own-size:variable-means-and-restrictions}

Use \emph{Weight the Old Prohibitions Before Taking Suprema} (WOB) §3, with its five per-stage powers respectively \(4.43,3.38,4.35,3.10,4.08\), times \(N^{-.0002}\). The maximum of \FitDisplay{
 2(4.43+.564),\quad 2(3.38+1.94),\quad
 2(4.35+.54),\quad 2(3.10+2),\quad 2(4.08+1.22)
} is \(10.64\), before the \(.227\) reads. Thus \(N^{.998}/U^{11.05}>N^{.006}\) suffices for the raw and later exponents. Keep ND §3's P normal and S raw distinctions, including both masks, all weak and additional simultaneous probes, and \(\sum_t G_i(t) C_y(t)\le2N\) at nonhub centers. For ranges through \(U^{1.22}\), the initial \(10^5U^{1.22-5.85}\) and later \(800(L+1)U^{1.22}\epsilon_0\) fit \(U^{-4.28}\).

In the estimates against old omissions take the \textbf{scaled} deterministic coefficients. In a grouped release divide the varying densities or other evaluated coefficients by their own deterministic ceilings, to be included once in the caller's combined multiplier. Thus the positive total for each such preliminary variable-host or variable-guest list is at most \(10^3N\): the genuine varying slot and physical tags are left inside, and the scaled coefficients are bounded by one, apart from the original \(10N\) structural normalization within a guest and the constant role multiplicities. This is just the positive comparison with the same normalized tags and the bounded function replaced by one, or with both original slot factors still tested on the variable guest. It does not move a fixed tag into an unproved average. The regular transition and the individual direct column retain the old unscaled bounds \(10N,2N\). Accordingly WOB §3's \(100CV\) charges cost at most \(10^6V/N\) on the scaled lists. We have \FitDisplay{
 \begin{gathered}
 V/[(q_0+2)U^{1.22}]>10^6 v,\\
 10^5 U^{1.22}(R_h+V_b+1)/N<U^{-3.949},\\
 100Y(R_h+V_b+1)/N+10^5V/N<U^{-4.22}.
 \end{gathered}
} Use \(\omega_g=U^{-3.935}\) at this scaling and the separate \(U^{-4.18}\) pure-direct price. The full backup history costs \(100XY^3(K+20)V/N<.001\) at its true price. Keep the separate adaptive bills.

For the free-pin predecessor exceptions of ND §3 the two new comparisons are \FitDisplay{
 1600X^3\epsilon_p<U^{-2.51},\qquad
 10^7 X^2 \epsilon_p/S^2<U^{-2.33}.
} The second is before the two frozen slots in the same weighted comparison. The \(Q_1\) missing-role allowance uses the same counted \(W\), not the preliminary tag mean on missing guards. The uniform late auxiliary token probes in ND follow also with the smaller S auxiliary price.

Here are details for the weak or very small sublists. The \(U^{-1.00},U^{-1.64}\) score and incidence thresholds in ND still give the same \(U^{1.24}v\) constant-accuracy charge and \(U^{1.88}N^{.0003}\) supplementary degree, respectively. The two-guest comparison does not require disjoint hub families when the stated weak raw cut is used. Keep the true nonhub-center and distinct-address exclusions. On deterministic bad families of the stated size \(\le U^{-2.75}N\) use the restricted \textbf{upper} unmodified unary lists with error \(U^{-2.20}N\). Their initial mass on the unit scale is below \(10^4U^{-2.75}\), including the lists divided by the deterministic \(5\eta\) or meeting allowance. Before the last exposure the unmodified tolerances already suffice. At that exposure use the positive conditional sum, now below \(U^{-2.27}\), jump \(\le U^{.03}D/N\) and constant read. The upper tail at \(U^{-2.21}\) has exponent \(>N^{.1}\). In particular these estimates apply to the unweighted primary-count pretests on each fixed family of size \(3V_b+3\); no extra signed claim is required there.

For the supplementary bad names known only after the merges, fix their entire set at the entrance to the last thinning. The actual per-name conditional prediction before that thinning is at most \(100D'/N\) on an unmodified normalized incoming list: at most one selected entry at the slot, and the factor \(1/M_j\) is still in the predictor. Thus the conditional total at these names is at most \(100D'U^{1.88}N^{.0003}/N<U^{-4.20}\). The actual jump is at most \(100D/N\). The same positive conditional chord gives the even stronger \(U^{-2.80}\) bound with exponent \(>N^{.1}\). This retains the \(U^{-2.75}\) exceptional-family bill and its scaled version. Alternatively the deterministic last point estimate gives \(20D U^{1.88}N^{.0003}
<U^{-2.41}N\) in the corresponding ND list. In either case no such selected set is introduced into an earlier pilot comparison.

\subsubsection{5. The direct column on the actual old conflicts}\label{src-local:Own-size:the-direct-column-on-the-actual-old-conflicts}

The raw old rejection bound is \(2U^{-2.125}\). Use \(U^{-2.08}\) for preliminary tolerances. Basic old changes in one guest are at most \(U^{-4}N\) by the \(200V,3T\) compensator and jump of WOB §4. The separate exceptional term is \(3T|F_{\rm exc}|/N
<U^{-3.8}\), and \FitDisplay{
 [3(T/N)V_b+10^5 v](V+R_h)/N<U^{-4.06}.
} For regrouped old changes we sharpen the \textbf{single} direct term of WOB §4 as follows. Keep preliminary direct tags \(D_y(p)\ge0\) on their permitted support (\(E(p,y)\) on P and the raw direct tag on S). The maximum is \(10^{46}\) on either branch, and the whole column has sum at most \(2N\).

Before any old nonhub trials include the column sums over each of the following predetermined sets: already placed hub neighbors of a given hub \textbf{label} in the paid hub forest, and assigned hub neighbors of a given old nonhub branch. They have sizes at most \(V_b,q_0\), respectively. Their weighted sums are at most \(100V_b,100q_0\). For S this is a raw positive sum over distinct addresses. On P it is a single-address sum at each variable site, with unit initial upper and zero drift. In the raw oscillation proof of \emph{Direct Side Roots Instead of Small Auxiliary Hubs} §2 one sums only on the specified set of size at most \(m=V_b,q_0\), respectively: the maximum coordinate oscillation of the unscaled sum is at most \(10^3X\) and the sum of oscillations is at most \(10^3Xm\), by the same incidence row and column sums, including the paired-bit rule. Later the read bound \(U^{.227}\) applies. Even at tolerance \(m/1000\) per layer, \(m/(10^{14}X^2 U^{.227})\) suffices; \(q_0\) alone makes this larger than \(10^6v\).

Through the old branch stage, at every label \(z\) the already paid old partners have \(D_y\)-mass at most \(10^3 V_b\), simultaneously for every \(y\). Besides the sorted edges just handled, there are two chronological directions. * When the earlier endpoint is \(z\), expose each later endpoint with its actual point upper \(4/N\). There are at most \(V_b\) relevant attempted incidences by the forward degree cap, each step contributing at most one such partner for fixed \(z\) by guest injectivity. The compensator is at most \(8V_b\). * When \(z\) is the later endpoint the weight on the earlier endpoints is known. Its sum over all such attempts is at most \(V_b\sum_p D_y(p)\le2V_bN\), again by the earlier degree cap. Thus the compensator is at most \(8V_b\). The jump is at most \(100q_0+10^{46}\), by the second preliminary subset bound and the single earlier nonhub neighbor.

The chord at \(1/(100q_0+10^{46})\) in both directions gives each upper \(100V_b\) with room for the simultaneous unions. Counts include the crossing, or one additional attempted incidence of the same allowed size.

For any old trial let \(P\) be its independent proposal and \(P'\) its actual label after the possible redraw. For a branch, the rejected-proposal set is covered by at most \(q_0\) such partner lists and at most \(5V\) other names. For a nonbranch \(5V\) alone suffices. Thus, conditionally on the past, \FitDisplay{
 \mathbb E[(D_y(P)+D_y(P')){\bf1}_{P'\ne P}]
 \le \frac4N(10^3q_0V_b+5V\,10^{46})+16U^{-2.125}
       <U^{-2.10}.                                            \qquad\text{(3)}
} The redraw has conditional column mean at most eight. Using the entire preliminary column in (3) only increases the estimate; actual later erasures have their separate charges.

Now apply WOB §4 with the same deterministic grouped weights and known external slots, including the \(m_i U_i(y)G_i(z)\) version in CS. Formula (3) already includes the direct tag. In the weighted physical test the compensator is at most \(20S U^{-2.10}N^2\) per class by the actual \(2SN^2\) bound; in an unweighted version use \(30U^{-2.10}N^2\), by the \(3N\) slot bound. The jumps are at most \(20NX^2\cdot10^{46}\); the positive chord gives thresholds \(U^{-2.08}N^2\) times \(S\) or one, respectively. The same comparison allows the deterministic \(N/m_i\) prepayment on the optional slot. Consequently the physical order with \(O_0F\bar E\le20/S\) fits \(10^4U^{-2.065}\); the unpriced one-direct term can use \(10^4XU^{-2.065}\) when there is one more density.

On the two-old-direct term keep the nonbranch cost and independent smoothing with \(U^{-4.18}\): \(400V/N<U^{-4.26}\), and the lower exponent \(N/U^{10.60}\) suffices in \emph{Conditioning on the Direct Spoke Colors at Height 24} §5. With \(D_{\max}=10^{46}\) on both branches, \FitDisplay{
 10^4 X^3D_{\max}^2[4U^{-4.18}+10^6 Vv/N+V/N]
                   <U^{-3.15}.
} For the link-only version the additional \(10^5 X^3\eta D_{\max} U^{-2.08}\) still fits \(U^{-3.14}\) in total. The weighted terms in (3) were tested before the actual changes, not on a subfamily picked because a redraw occurred.

\subsubsection{6. Remaining step and integrated bounds}\label{src-local:Own-size:remaining-step-and-integrated-bounds}

Use the ND §4 stochastic telescoping and the same marked normalizations. The regular step cost is below \(U^{-4.21}\) by \FitDisplay{
 3U^{-4.39}+100U^{.385}(K+20(R_h+V_b+1))/N+10^5V/N .
} At exceptional steps allow \(U^{-2.31}\), since \(100U^{1.94}(K+20V)/N<U^{-2.33}\) and the remaining stochastic and drift charges fit. At the first pin entrance \(800U^{.752}\epsilon_p+100U^{.752}W/N<U^{-2.32}\). Thus use \(\Delta_0=U^{-2.27},\ \Delta_p=U^{-2.23}\) on the tested parts: \FitDisplay{
 10^{93}U^{-4.21}+100U^{-2.31}+100KX^2Y/N<U^{-2.27}.
} For S the corresponding unpriced raw-indicator tests alone have accuracy \(U^{-3}\). The actual shared erasures affecting the centered functions, denominators and earlier prescribed labels on P still require the separate chronological proof. Nothing here renormalizes a test by its success probability.

The already multiplied fixed-ball allowance is \FitDisplay{
 400X D_{\max}^2[10^6(R_h+1)v+100(V+1)]/N<U^{-3.64},
} or \(<U^{-3.70}\) with \(D_{\max}=X\) on P. Take late-secondary centering \(U^{-2.75}N\), since \(5.50+.76+2.256+2.429+6/224<.99(11.15)\) and \(2(3.935)+5/224\) is smaller. Then \(10^3YX^6 K/T<U^{-2.79}\) and \(10^4(2X^3)W/N+U^{-2.75}<U^{-2.74}\) for the (T2) term. Unweighted sparse counts fit \(10U^{-4}\) apart from the separate old, link and role-specific terms.

For the one-direction \textbf{physical} comparison on P use \FitDisplay{
 \begin{gathered}
 20U^2V/N+1/N<a_{\min}/4,\qquad
 C_*=\frac{10^3X(V_b+q_0)}{a_{\min}}+10W+100V
                            <U^{-3.40}N,\\
 W'=U^{1.60}D'N^{.0003}<U^{-4.52}N .
 \end{gathered}
} The comparison-only term is omitted on S. Keep the positive prelists, weak and same-index tests, entrance and slot distinctions of ND/CS, with the same weak threshold \(U^{-1.30}N^{-.0002}/D'\). The true normalized product on an adjacent prescription starting at the first position costs at most \(2X^5\): two slots, the first transition and normal tag, and one further ordinary transition \textbf{together with} its tag at cost \(\le100/S<X\) by \emph{Balanced Interior Corrections} (BI). There is no secondary on these two positions by \emph{Promotion of Short Bridges}. At another adjacent pair the starting conditional marginal costs at most \(X\), no fixed primary tag is present, the next transition together with its tag costs \(\le100/S\), and there are the two slots and at most one extra \(Y\). These are true prices before removing a tested common factor. Uniform last and exceptional internal transitions obey the same upper. Thus in the actual base charge of ND we may use \FitDisplay{
 \frac{10^{10}}N\big[
   (2YX^4+2X^5+X^3)V+
   X(V_b+q_0)/a_{\min}+W+XW_f+X^6W'\big]<U^{-3.10}.
} For example the \(2YX^4\) term has exponent below \(-3.112\), the \(XW_f\) term below \(-3.19\). Also \(100(V+C_*+W+|Z|+1)<U^{-3.085}N/16\). These bounds apply before the extra direct-contact effects. No assertion about the conditional law of a trial at a forbidden site, or about its subsequent matching or repair, is included. \(\square\)


\subsection{Pressure and Parity at Height 11.15}\label{src:Height-1115}
This is an update to \hyperref[src:Height-116]{\emph{Pressure and Receiver Estimates at Height 11.60}} (H116) and \hyperref[src:Shared-direct]{Direct Edges from the Shared Ordinary Colour} (SD), conditional on the actual geometric and exposure inputs below, the new ordinary clock and its entry and assignment tests, and the separate terminal arguments. Use the same ideal laws, menu, real tag chronology and stepwise prescriptions. Put \FitDisplay{
 U=10^{224},\quad U^{11.15}\le N\le10^{8100},\quad
 v=\log N<\min(N^{.0016},U^{.020}),\quad
 T=U^{-4.39}N/v,\quad q_0=3N/T,\quad
 \eta=U^{-2.42},\quad \zeta=10^4\eta,\quad e=\eta/1000.
} Then \(K=\lceil100/\eta\rceil<U^{2.429}\), \(B=2K+2<U^{2.431}\). Keep \(S\ge10^{-39}\), \(\kappa=10^{-39}/4,\ X=8.5\cdot10^{41},\
Y=10^{85}\). Use this \(Y\) for the P raw subcolors; use \textbf{\(Y_S=10^{46}\)} on S (each of the three actual auxiliary offers has probability \(1/Y_S\); \(3/Y_S<10^{-44}=\chi\)). Use the unrefined protection for the initial S terminal tests as before; no same-address independence is asserted. P directs still share the real normal color. Take the H116 rates \((\nu,d)\) on each branch, on the actual \hyperref[src:Orthogonal-clock]{Spectral Correction of the Ordinary Matching} process with its associated list, signed and weighted tests instead of the earlier matching. The estimates here are of entrance quantities and real repairs, not a stationary-weight assertion for surviving assignments.

\subsubsection{1. Stock and edits}\label{src-local:Height-1115:stock-and-edits}

Use the revised actual hull marking and winner estimates, not the old subtraction of \(q_0\) from \(T/K\). The mark/cut and incidence assertions needed in addition to the unchanged inputs are the active-pool bound \(N/w_j\le U^{6.8391}\), true old, primary and marked degree caps as in the earlier applications, and actual preliminary bounds \FitDisplay{
\begin{gathered}
 V_b=10U^{.2}q_0,\quad V=U^{6.846}v,\quad
 D=U^{6.829}v,\quad D'=U^5v,\quad
 V/N<U^{-4.286},\quad B_0/N<U^{-4.301},\quad K/T<U^{-4.314},
 \\ W/N<U^{-3.427},\quad C_*/N<U^{-3.38},\quad
 A_pD'/N<U^{-2.809},\quad \epsilon_p=U^{-3.09}.
\end{gathered}
} In H116 §1 use \(a=10^{-437},\ a_0=10^{-477}\) unchanged. For the size-dependent inflation \FitDisplay{
 \mu_j=U^{-3.11}\left[
 \max(1,U^{-4.626}\min(N/w_j,D'))+
 \sqrt{\max(1,U^{-4.891}N/w_j)}\right]
} one has \(2\mu_j<a_0/4\) even pointwise, and \(20U^2V/N+1/N<a_0/4\). Indeed the bracket is at most \(U^{.394}+U^{.97405}\). Use the separately tested actual unused-winner cost \(20U^{-3.11}N\). Thus the relative rebate and the raw graph comparison including all immutable witnesses use the unaltered H116 prices. For the adaptive raw tests set \(m_0=\lceil10^5Y\rceil\), even when using the smaller true S price. At the scaled grouped rate \(\omega_g=U^{-3.935}\), \FitDisplay{
 m_0\omega_g<10^{-230}\zeta,\quad
 12B_0Y^2/(\zeta p_-^2N)<10^{-80},\quad
 N/(4Y^4)>N^{.86},\quad
 10\log(\mathrm e/(10\zeta))<36000.
}

On old rejection probability at most \(2U^{-2.07}\) the H123 parity-parent chord at \(H=U^{-2.01}N\) has failure probability at most \(\exp(2(\mathrm e-1)U^{-2.07}N-H/2)\). With the same retained witness counts as in H116 one has \FitDisplay{
 P_0,P_1\le2U^2,\quad E_{\rm edit}\le V,\quad R_q\le8V,\quad
 P_0 E_{\rm edit}/N<U^{-2.28},\quad
 10^4(R_q+2)/\delta_-<N^{.64}.
} Thus \FitDisplay{R_q+2R_q/\delta_-\le N^{.65}} and \(H+P_0E_{\rm edit}+P_0<p_-\delta_-N/1000\). Also \(p_-\delta_-N/(1000\max(P_0,P_1,1))>N^{.5}\), \(P_1<10^{-1350}N/v\) and \((P_1+2)/(\delta_-N m_{\rm DE}^2)<(p_-\delta_-/100)^2\) at \(m_{\rm DE}=p_-\delta_-/2\). As in (DE) only real immutable deletions are used.

\subsubsection{2. Direct and small structural costs}\label{src-local:Height-1115:direct-and-small-structural-costs}

On P reapply SD with the same chronological tests, using the following changes. The deterministic groups there have size at most \(U^{9.20}\) (the indicated \textbf{weighted} cohub exclusion, not a blanket removal of all guests with any shared hub). Use \(U^{-3.70}N\) instead of \(U^{-3.90}N\) for the first DA bullet and the later two-direct charges, since, at \(R=3/S\), \FitDisplay{
 100XR^2(q_0+\eta U^{9.20})<10^{-10}U^{-3.70}N,\qquad
 20\eta D U^{1.88}N^{.0003}<10^{-10}U^{-3.70}N.
} The latter is on the supplementary postpilot group with the true point bound \(2D/N\), not a prelisted test on that realized group. Both \(2XYU^{-3.70}\) and \(6XR^2U^{-3.70}\) are below \(10^{-10}\zeta\). The same prefix proof actually gives \textbf{\(10^7\zeta N\)} in SD (2): its second compensator is at most \(3\cdot10^6\zeta N\), the first at most \(60\zeta N\), and the same-guest, exceptional and close contributions are below \(10^4\zeta N\) altogether. In particular the chord at that threshold with jump \(XY\) suffices. For SD (3) keep \(6T(1+U^{1.24}N^{.0003})XR^2
 <10^{-10}X\eta N\). In SD (5) keep \(10^{-300}N/(10^4KTX^2)>10^8v\) and \(16Kq_0XY<10^{-150}N\). Use the explicit primary prelist \(\max(1,1/O_g)\) on support.

Consequently in SD §4 only put \(W_{\rm loc}=10^7\zeta\) for its local variable-step loss. In (6) the coefficient \(3\cdot10^5 W_{\rm loc}/S^2\) times \(100/S\) and the weighted total \(10^4 S\) costs \(3\cdot10^{18}\zeta/S^2\) per order. Including (7) and the small classes, \(10^{19}\zeta/S^2\) suffices for both. All other SD estimates, in particular the true shared-tag upper and both reverse charges, apply with the same constants, not their old final decimal exponents. The additional bill is \FitDisplay{
 D_{\rm sh}=(10^{16}+10^{12})XR\zeta+
 10^{19}\zeta/S^2+10^4 X^2\zeta+10^5 W_{\rm loc}/S
 <3.0\cdot10^{-441}.                                      \qquad\text{(1)}
} It is already on the restored scale. No spent direct belongs to either the raw loss or a list of normal holes.

On S keep the H116 §2 positive physical and aggregate argument, but retain its \(X^4\) terms separately since now \(Y_S<X^2\). Specifically the bills there are covered by \FitDisplay{
 10^{11}X^2Y_S\zeta+10^4X^4\zeta<10^{-365},\qquad
 2\zeta+16Y_S X^2\eta+2\nu_S+2U^{-1.855}<10^{-410}.
} The latter is the measured charge, by LC at an individual secondary, not a charge for every offer made. No S individual lower is used.

\subsubsection{3. One release of each coefficient}\label{src-local:Height-1115:one-release-of-each-coefficient}

Use the H16 divisor convention also for the old omission lists: prelist with each evaluated modifier divided by its deterministic ceiling, then release the divisor and the remaining pointwise ceilings \textbf{once}. A product evaluated before the centered hit can be divided by the bound on that product; when a later factor is retained outside and has a deterministic price at the fixed arguments one can equivalently take its potential price into the modifier and leave the actual indicator outside. No raw slot or earlier direct is declared averaged by this convention. The geometric input used here supplies the divided comparisons at \(\omega_g\); on unscaled rows \(U^{-3.69}\) alone would not suffice for the largest coefficients.

On P release at most \FitDisplay{
        10^3\max(2X^7,2YX^6,4X^{10})<U^{1.89}.
} For the first two products use H116 §3. The last is its post-LS internal list: no later secondary remains; in the six ordinary factors use \(F(z\mid y)\bar E(y,z)\le100/S<X\) by BI (3) on the edge from the earlier prescribed site to its child. This edge is not a first attachment. If only one of those two factors is present, it is bounded by \(X\) already. Thus these factors cost at most \(X^5\) together, plus shadow, one direct and at most three additional evaluated ordinary factors as in H16. This gain is not needed at an actual first attachment, whose list is shorter. On S use \(10^3\max(2X^5Y_S^2,2Y_S X^6,4X^{10}Y_S)<U^{2.10}\). These comparisons retain the separate releases on predecessor lists, and the true old proposal classes and their stopped compensators.

On the unweighted link precursor and its two small subclasses use \(10^3(4X^2\max(X,Y_S)^2)<U^{.94}\): the two possible direct factors, one shadow and at most one further slot. There is no subsequent prescribed ordinary position. The link-only tests are rescaled by \(\eta\) within each guest, as in H16, before erasures. With the actual multiplied fixed-ball errors \(U^{-3.70},U^{-3.64}\) on P,S respectively and the single-direct and two-direct releases, the needed inequality is \FitDisplay{
 4\cdot10^{12}\left[
 U^{.94}(\omega_g+U^{-3.64})+
 100\eta U^{-2.07}+60\eta U^{-2.015}+U^{-2.64}
 +U^{-2.75}+1600X^3\epsilon_p\right]<\eta/100 .
} The last term is for the weaker free-pin predecessor on P. These are unweighted estimates; the \(10^5\zeta N\) optional-slot weighted cap in SD is required only afterwards. The centered LS tolerance \(U^{-2.75}N\) uses \(5.50+.76+2.256+2.429+6/224<.99(11.15)\); use also \(10^3YX^6K/T<U^{-2.79}\) and the separate (T2) bound \(U^{-2.74}\).

Keep the H116 §3 priced pin exteriors. In particular in a direct comparison apply \(O_0 F\bar E\le20/S\) before the weighted two-slot sum, in the incoming comparison put \(\bar E\) inside, and in a two-site propagation apply BI to the subsequent nonfirst edge. These give \(400\rho_D,200\rho_E\) per order on the actual orientation sums. Use \(\rho_D=U^{-2.015}\), \(\rho_E=U^{-1.994}\) on P and \(\rho_{E,\rm aux}=U^{-1.83}\). Allow \textbf{\(10^6\)} times each of the first two rates on P in total: the orientation sums are over the full primary lists with their actual weights, not a separate error for each possible earlier label. Even splitting into both orders, both signs, three source classes, two eligibility classes and two secondary statuses costs at most \(48\) instances of each; a comparison at a genuine two-direct meeting is already on the structural bill, not a free-pin direct average. Normalization on the actual positive total is separate. Similarly on S and the auxiliary tests use \(10^6(X^2\rho_D+X\rho_{E,\rm aux})\) by the actual unary and first-child argument of H116 §3, allowing the same splits at \(10^3,200\) per orientation sum. These are directly restored errors, \textbf{not} unpriced grouped precursors.

For the genuine old direct change use the weighted test with its direct tag included at \(U^{-2.065}\); the H116 first-child bound is now \(10^4 U^{-2.065}\), with at most one extra \(X\) on a propagated unary list. Indeed the optional slot is covered before that change by \(m_iG_i(z)
\le N\) and by the actual weighted orientation bounds; there is no second propagated density. Retain the old basic rejection separately. For per-guest basic, sparse and \(3T|F_{\rm exc}|/N\) costs each \(\le10U^{-3.40}\), the H116 old bracket is at most \FitDisplay{
 30\cdot10^8 X^6U^{-3.40}+
       20U^3(4|F_{\rm exc}|/\kappa)/N<U^{-2.21}.
} Use the actual weighted reversal at most \(U^{-3.30}\) separately.

For the local comparisons put \(\Delta=U^{-2.27}+U^{-2.23}\). On P use \(10^7\Delta/S\) as a \textbf{restored} expense for these, in addition to (1). Indeed at a variable-to-prescribed entrance use the \(S/10\) scaling, the next \(100/S\) of BI (3), and the actual two-slot sums with the S2 secondary weights from H17, at most \(50SN^2\). This costs at most \(8\cdot10\cdot100\cdot50\,\Delta/S\) per order. Single-position sums drop the next price. At a prescribed initial root the comparison is relative on the full positive mass. This last argument includes a prescribed physical attachment with its actual common edge; it does not estimate that edge by the averaged price of a later edge. On S and the auxiliary comparisons keep the previous \(10^5X^2\Delta\).

Consequently use \FitDisplay{
\begin{aligned}
 L_P={}&U^{1.89}\omega_g+U^{.94-3.70}
  +10^4U^{-2.065}+10U^{-2.07}+U^{-2.21}
  +U^{-2.75}+U^{-2.79}+U^{-2.74}+10^8X^3U^{-3.30}\\
 &+10^6X^2 U^{-2.809}/S+10U^{-2.24}
 <U^{-2.044}.
\end{aligned}
} The last terms include the \(A_p\)-erasures and the weaker pin entrance errors; no prelist is evaluated on a missing guard. Use \(\omega_b=U^{-2.15},\ h_*=1.985\). The basic and full hit variance gains are \(4.39-4.30=.09\) and \(4.39-3.970-.376=.044\); \(U^{.044}/4000>10^6\) for the actual \(10X^2T\) and \(10^3 X^2TN\) jump and variance. As in H116 retain \(10^4\) copies of the \textbf{last} centered full hit and the full older constant for the earlier releases. We obtain \FitDisplay{
 \begin{aligned}
 D_{\rm sh}+10^4U^{-1.985}+
 10^6(\rho_D+\rho_E)+10^7\Delta/S+
 4\cdot10^{12}(\omega_b+L_P)
   <8\cdot10^{-441}<a/1000,\\
 10^6(X^2\rho_D+X\rho_{E,\rm aux})+4\cdot10^{12}
 [L_P+U^{2.10}\omega_g+U^{.94-3.64}
 +10^3X^2\omega_b+10^4XU^{-2.065}
 +10^5X^2\Delta+2X^4U\omega_g]<10^{-359}.
 \end{aligned}
} The second line is for the required S and unary comparisons. The P uniform deficit including \(2a\) and rounding is below \(10^{-433}\). Use the separately proved integrated losses \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\) and the actual omission counts \(100(V+C_*+W+|Z|+1),20U^{-3.11}N\), each \(<U^{-3.085}N/16\) as in H116. The distinction between paid pairs and live tokens remains in force.

\subsubsection{4. Masked and marked costs}\label{src-local:Height-1115:masked-and-marked-costs}

Use H116 §4 and the same real WC comparisons with the actual classified, signed and receiver tests for the new clock. Now \(bN/Y^3>N^{.795}\), since \(b=p^h u\ge p_-^3\). For the deterministic \(3V_b+3\) guests the actual restricted positive unary bound \(U^{-2.20}N\) still gives \(10^5XY(3V_b+3)+U^{-2.20}N<10^{-492}N\) and \(K(3V_b+3)<10^{-500}N\). Use the \(10^{-490}N\) chord at jump \(10T\), not the unrestricted average with its larger absolute error. The larger groups are as in SD, not in this chord. Keep the four actual H116 compensators: \(192X\zeta<10^{-493}\), and all four remain below \(1.2\cdot10^{-432}\) after division by \(bN\). The conflicts involving a fixed secondary and ordinary parent are still charged by the \textbf{parent} trial, with normalized cost \(\le192XY^2\zeta/N<B_*/10^4\); \(6hKXY^2/N<B_*/10^4\) as well. Thus the same four chords and separate auxiliary chords, already paid skeleton and the independently proved accepted secondary bound \(B_*N/20\) suffice. For the receiver the exponent may be replaced by .52: \FitDisplay{
 .48(11.15)>1.965+2.429+.188+2(.38),\qquad
 .48(11.15)>1.935+2.431.
} The other four receiver comparisons of H116 §4, including \(2.2\cdot10^5\nu<.042U^{-d}\), still hold; on S use the smaller true price when appropriate.

For the marked tests use the same true preliminary lists and legal-address qualifications of H116 §5. Use specifically \(\sum_yG_i(y)C_x(y)\le2N\) on eligible nonhub \(x\), with the other endpoint probes on their stated supports. The two fractional errors of H116 §5 with \(U^{-3.38}\) in place of \(U^{-3.60}\) are below \(10^{-493}\) and \(10^{-709}\), respectively. In addition the marked SD (6) bill uses \(3\cdot10^{17}\zeta h_i/S^2\) per row, with its terminal slot kept for a column sum; the uniform last transition has no prescribed special price. Use \(h_i\le4\cdot10^{-42}\) and the \(2\lambda_+N\) slot total on each of \(J_0,J_2\), and for \(J_1\) use \(h_i\le4\cdot10^{-135}\) and \(2\cdot10^{-135}XN\). Thus including the smaller relative denominator correction the extra costs are below \(10^{-483}\) on rows and \(10^{-524},10^{-666}\) on columns, respectively. Keep the two independent-address raw means \(Q,Q^+\) separately until making the actual signed comparisons; their shifts are below \(4ah_i\le1.6\cdot10^{-478}\). No comparison here bounds the resulting post-repair row by an unfiltered degree estimate. Those actual weighted comparisons and the terminal proof remain separate. \(\square\)


\subsection{Debiting direct edges out of the normal stock}\label{src:Shared-direct}
This is a P-branch modification of \emph{Charge Paid Direct Addresses in Chronological Order} (DA), \hyperref[src:Balanced-interior]{Balanced Interior Corrections} (BI) and \emph{Stepwise Normalization of Legal Placements} (CS). Use the actual public and stopped estimates specified below, not conclusions about untested random sets. Put \FitDisplay{
 U=10^{224},\quad U^{11.6}\le N\le10^{8100},\quad v=\log N<U^{.020},
 \quad T=U^{-4.40}N/v,\quad\eta=U^{-2.43},\quad\zeta=10^4\eta,
\quad S\ge10^{-39},\quad X=8.5\cdot10^{41},\quad Y=10^{85}.
} Keep the old/new anchor, free-pin and whole-guest order of DA. On \textbf{P} only use \(D_x(t)=E_x(t)\) at a direct edge, the preliminary normalized normal color with maximum \(R=3/S\) on relevant arguments. This is the actual shared address, not an independent draw. Suppress all edges already played, before the direct choices and again in the ordinary step laws. No direct uses a protected edge; already paid normal tokens are removed from the matching problem and are not normal holes. Leave any unused raw direct subcolor inside the protected reserve. Nothing in this note changes the raw cost \(Y\) at a secondary \(C_q(t)\) or a backup contact. All the true arguments, early bans, hot pairs, slot/host separation and deferred crossings still have to be paid in their own classes. Here only the costs due to direct plays and new occupancies are at issue.

\subsubsection{1. Which neighborhoods may be read}\label{src-local:Shared-direct:which-neighborhoods-may-be-read}

Use the separated preliminary DA (1) lists with \(D=E\), including \FitDisplay{
 \sum_t H_i(t)U_j(t)E_r(t)P(t)\le10N,\qquad
 \sum_t U_i(t)E_r(t)E_y(t)E_z(t)\le10N,                    \qquad\text{(1)}
} and all subproducts, with \(H_i=U_i,G_i\) and \(P=1,E_y,C_q\) on the required lists. Here \(U_i\) is shadow and \(G_i\) ordinary. Use distinct physical centers not hubs of the indicated guests, the prescribed slot/address guards, and the supplementary weighted cohub score of \emph{Direct Links Using Ordinary Edges} (ND) on the first test. For a single \(C\) with one \(E\) a center equality gives zero; for two normal colors require center separation. Include the weaker full-score cut of degree \(U^{1.24}N^{.0003}\) for a third normal center in the single-shadow test. For links at a free pin use the actual weaker pin lists supplied separately, not unrestricted independence. In particular the ordinary entrance with predecessor a free pin has no secondary. All mixed uses below of a guest slot against the tested source require the corresponding guest-source guard (the pin version if appropriate); unsupported first comparisons are left in their original geometric omission class.

Use DA §1 and \emph{Relative Physical Reserve and the Split Scalar Handoff} §2 with these prices. Here are the details of the changes. Use the ND deterministic exceptional groups, including the specified weighted cohub exclusions, weak center-score exclusions and guests with a hub at a fixed center have size at most \(U^{9.20}\) since \(q_0=3N/T,\ V_b\le U^{4.65}N^{.0032}\). For these groups and for links into meetings, the first bullet of DA holds with \(U^{-3.90}N\), for both endpoints and the prospective earlier incidence. Indeed \FitDisplay{
 100XR^2(q_0+\eta U^{9.20})<10^{-10} U^{-3.90}N.
} Use the DA prelisted unary tests on these fixed families, normalizing by \(10q_0/N\) or \(5\eta\); the restricted upper error \(U^{-2}N\) before multiplying back suffices. The additional full-score cuts of degree \(U^{1.88}N^{.0003}\), once realized before placement, cost at most \(10\eta D U^{1.88}N^{.0003}\ll U^{-3.90}N\) for the pin compensator with \(D=U^{6.849}v\), by \(2D/N\), not a pre-pilot unary on the realized set. The old and new ceilings on that group cost less still. Use the positive chord with jump \(10T\). The second DA bullet is used with the same \(10^5\zeta N\) and its actual scaled link tests: earlier link incidence at \(t\) weighted by \(U_j(r)\) outside \(Q_0,Q_1\) at \(r\). Use the prelisted shadow in place of the optional slot, the separated three-tag upper and the normalized link-list upper in each class \(<10^3N\) before a centered hit. Jumps are at most \(10TX\); the exponents here exceed \(10^6v\). This uses the unweighted \(2\zeta N\) stop, not conversely.

Let \(A_r\) comprise partners already played at \(r\) by direct links. The following holds at every prefix, including the \textbf{end} of the whole direct phase, for the relevant lists: \FitDisplay{
 \sum_{t\in A_r} H_i(t) P(t)\le10^8\zeta N.                 \qquad\text{(2)}
} In particular take \(G_i C_q\), \(G_i\), \(U_i\), or \(U_i E_y\). If a version of \(H_i\) vanishes on banned addresses it can only decrease the sum. The same-guest part costs \(3TXY\) by actual injectivity. Omit the two-direct trials and excluded groups at price \(2XYU^{-3.90}N\). When \(r\) is earlier use the conditional point bound \(3U_j(t)E_r(t)/N\) and (1), paying at most 30 per attempted edge. When \(t\) is earlier use \(3U_j(r)E_r(t)/N\); sum first at \(t\) by the weighted link bound and then by (1) without \(U_j\). This costs at most \(3\cdot10^6\zeta N\). The two close relations cost at most \(6X^2 RY\zeta(|Q_0(r)|+|Q_1(r)|+1)\) by the unweighted count, negligible using a combined fraction below \(U^{-3}\). Apply the positive chord with jump \(XY\). This proves (2) without conditioning on future guests or the final ordinary tests.

For new occupancies \(B_i\) of the same guest DA (3) improves to \FitDisplay{
 \sum_{t\in B_i} U_i(t) E_r(t) P(t)\le10^4 X\eta N          \qquad\text{(3)}
} on its DA lists, allowing either or both physical tags to be omitted. The two-direct trials cost at most \(4q_0XY^2\). In a remaining trial with earlier center \(z\), if it coincides with or is weakly too close to a tested normal center, use the point maximum for the tested product on at most \(6T(1+U^{1.24}N^{.0003})\) trials, by injectivity of the earlier anchors. Use (3) only with normal factors, or a single raw \(C_q\) and no fixed \(E_r\). The latter has no weak-center charge. At \(XR^2\) per weakly close trial this is \(o(X\eta N)\), here and below meaning less than \(10^{-10}\) times the indicated scale. Otherwise the extra trial factor \(3U_i E_z/N\) costs at most \(30X\) in conditional expectation by \(U_i^2\le X U_i\) and the actual three-center test. With \(C_q\) and no other test tag only a single earlier normal center is needed. The positive chord at jump \(XY^2\) proves (3) on the full guest. Usual full denominators are legitimate through the stops: even the crude weighted loss of used addresses against one ordinary direct tag in a single-predecessor trial is at most \(4XR\zeta\); a two-direct normalization can use the crude \(8XR^2\zeta\) for its stand-alone positivity. For precision at a two-direct trial (2) uses the optional other tag, so the loss there is at most \(4\cdot10^8R\zeta+4\cdot10^4X\eta\), by (2),(3). The same guest's used edges are occupations. No estimate is assumed ahead of the hit at which its cap is tested.

\subsubsection{2. New anchor comparisons}\label{src-local:Shared-direct:new-anchor-comparisons}

Apply DA §§3--4 with \(Y\) in its direct factors replaced by \(R\). Use the same eligible (B) and predecessor lists with a normal direct factor; the tested predecessor centers for a single-site comparison must have the indicated separations. The conditional running-sum argument, first-occupation charge, and the two directions of exposure in DA depend only on (1)--(3) and those lists. In more detail the positive (4) there still costs \(10^4SN^2\), the per-guest tested incidence still costs \(10^4\eta N\) by the decreasing-weight injection bound (\(\eta N/(TR^2)>10^8 v\)), and the past and future losses in (4) cost respectively at most \(10^{11}R\zeta SN^2\) and \(10^7XR\zeta SN^2\). The latter uses the reverse mass \(M(t)\) with price \(10^5X^2R DvN\); two-direct trials there may use \(U^{-3.90}N\) instead of \(U^{-4.3}N\), since \(R U^{-3.90}\ll\zeta\). The occupancy charge is still \(10^{10}X\zeta SN^2+20X\zeta N^2\); its second term is \textbf{not} multiplied by \(R\) a second time. The cost in replacing the direct tag at a predecessor is at most \(2\cdot10^8R\zeta+2\cdot10^4 X\eta\) by (2),(3). On internal edges the same bound controls the missing primary numerator. Apply \(20/S\) or \(2000/S^2\) as in BI, the latter against the weighted two-slot total \(2SN^2\). Consequently both orders together, including the positive denominator changes on the tested classes, cost at most \(10^{16}XR\zeta<10^{-442}\). We used \(1/S<X\) and the new (3), \textbf{not} the old inequality \(X^2<Y\) for \(R\). No further generic exterior factor is charged to this bound.

\subsubsection{3. Cost of moving from an anchor}\label{src-local:Shared-direct:cost-of-moving-from-an-anchor}

Write \(L_a\) for the larger of one and \(1/O_g(p_a)\), where \(p_a\) is the actual primary label and \(O_g\) its actual allowed source marginal, using the corresponding restricted law or uniform fallback when required. Set it to one with no primary. It is at most \(X\). For any first edge \FitDisplay{
 F(u\mid p_a)\bar E(p_a,u)\le20L_a/S                         \qquad\text{(4)}
} by H19 (1), with \(\bar E\) the positive potential reciprocal. All subsequent such products are at most \(100/S\) by BI. For orientation counts use the following simultaneous bounds: \FitDisplay{
 \sum_{a}d_a L_a\le200(d+10^{-150}N),
 \qquad
 \sum_{\rm terms} L_a C_{\rm fixed}
                      \le 4000(d+10^{-150}N).                \qquad\text{(5)}
} Here a list in one guest has total \(d\) and counts incidences by the primary of the corresponding atom. Use the unweighted single-site, degree, oriented internal-edge and marked counts, allowing separate subclasses. A prescribed secondary, if present, contributes its actual \(C\) at its fixed target to \(C_{\rm fixed}\), otherwise 1. Use the true eligible lists, with absent terms set to zero.

For (5), first prelist the nonnegative test with \(L_a\) alone on each primary. On its support \(O_g L_a\le2\). For old roles the allowed proposal and its normalization have the corresponding density bound; for a pin use the unmodified unary test of this function; for a new anchor cancel the marginal in the upper point law and use the one-shadow sums with up to two direct tags. Thus conditional means, or the permutation-block means, cost at most \(40d\) in total. These are pretests on the actual source laws, not inverse weights chosen after later trials. At a primary at most \(3T\) incident atoms, of size at most \(K\), give a safe weight bound \(10KT\) including degrees. As in DA §3 use the within-block permutation exposure in decreasing order of those weights; individual old/new jumps are at most \(20KTX\), and a common squared-jump sum below \(10^4 KTX^2 N\) suffices by \(\sum d_a\le 10N\). Here \(10^{-300}N/(10^4 KTX^2)>10^8v\). For the second assertion use the two (S2) tests as in \emph{Summed Secondary Incidences at Height Seventeen}, with the already known \(L_a\) of the earlier primary included \textbf{before} the later anchor draw. Conditional mean per tag at most two, the first assertion, and jumps \(\le4KXY\) give the asserted cap by the positive chord, with the meeting-secondary exception bounded by \(16Kq_0XY<10^{-150}N\). If either earlier test fails one stops through its crossing; the proof doesn't condition on that test's success. For an internal orientation multiply (5) by the frozen slots \(G_i(y)G_i(z)\) and use the corresponding H19 weighted two-slot bound \(2SN^2\) and unweighted \(3N\). Its total is at most \(10^4SN^2\). For a marked row \(h_iN\) or a single guest with degree weights retain its own \(d\).

\subsubsection{4. Deleting direct edges in the local laws}\label{src-local:Shared-direct:deleting-direct-edges-in-the-local-laws}

Make these deletions inside the numerator and the step denominator, not as a posterior rejection of an entire atom. All prices in this section are \textbf{additional}, after the other local comparisons, and are released directly, without the grouped-test amplification. No support rule is dropped. At a prescribed ordinary physical address whose price is being tested we need the lower comparison only when the address survives. Thus the prescribed edge itself is not a new lower error. On the upper side a newly inadmissible prescription may be put back when estimating the positive density.

\textbf{Step denominator and variable steps.} Write \(W=10^8\zeta\) in this paragraph only. At any variable step a used normal address loses at most \(100L_a W/S\) of the local unnormalized mass, by (2), (4), and the optional \(C_q\) when special. The bound with \(L_a\) is needed only on the first step. There is also a uniform bound \(4X^2\zeta+100W/S\), using LC at the first (nonspecial) site. Hence the old upper and lower denominator comparisons give in particular a lower bound \(1/2\) after the deletion. At a prescribed site apply just this uniform denominator change to the positive full mass, at most twice, with relative error at most \(100X^2\zeta+10^3W/S\). Such estimates can always be made first on retained positive majorants, without summing a signed difference as if it were nonnegative.

In the CS §4 prefix comparison the variable parent \(u\) immediately before the first prescribed position \(y\) can also lose its edge to \(y\). Use (2) with \textbf{either} affected end as center, \(u\) variable. Both factors are then bounded using (4), BI (3), and the optional \(C\) in (2), after taking out the prescribed slot. The sum of the two unnormalized losses on the unscaled density is at most \(2\cdot10^4 L_a W/S^2\). There is no repeated \(L_a\) factor: the edge leaving \(u\) is not the first edge. Use the same estimate with a factor omitted at an unattached root. The comparison of its local denominators costs at most \(4000 L_a W/S^2\), since before the shared loss the integrated mass with connecting factor is at most \(20/S\). Equivalently subtract the old normalized mean inside the deleted terms before dividing by the new denominator.

For earlier variable steps use cancellation of the constant part exactly as in CS §4. On P the sum of ideal oscillations on the unscaled one-site chain is bounded by \(100/S\). Indeed the underloaded ordinary joints have entries at least .49 with row at most two, and after an exceptional first step the law is parent-independent. On the overloaded BI branch \(A/L'\ge.4\), \(H/R_{\rm BI}\ge.48/1.26\), and \(B\) has independent child law. A transposed \(J'_g\) occurs only into a leaf of the tree with designated tips stripped, hence at most once, and one may bound its oscillation multiplier simply by one. An initial prescribed source never needs contraction across sources. Summing the geometric decrease from a terminal function bounded by \(10/S\) proves the claim. At a uniform tip the ideal last function is 1. A connecting factor is tested at the immediately preceding variable as above, not retained in the earlier ideal oscillations. Extra future-prescription checks are still paid by the CS support estimates at the actual point ceilings. Using twice the removed mass times the oscillation, the immediate-parent estimate, and prefix masses below two, an additional \FitDisplay{
                         3\cdot10^5 L_a W/S^2               \qquad\text{(6)}
} on the \textbf{unscaled} density before fixed prices suffices. For an adjacent pair restore at most \(100/S\), the two frozen slots and the optional actual secondary. Thus (5) gives at most \(3\cdot10^{19}\zeta/S^2\) per order. A fixed primary attachment has no variable parent and does not pay (6). At a marked tip the extra row error including its slot is at most \(3\cdot10^{18}\zeta h_i/S^2\), since \(\sum_t G_i(t)\le2N\) and \(10^{-150}\le h_i/10\) on the nonempty marked groups. At a column sum over the actual marked rows, using their separate upper \(\sum_{i\in J}G_i(y)\le2\lambda_+N\) for \(J_0,J_2\); for \(J_1\) one may even use \(X |J_1|\). The same estimate with a larger constant and no small factor \(h_i\) suffices for a slot or degree. None of these estimates assumes the conditional distribution given a later successful repair.

\textbf{An attached first position prescribed at \(y\).} The other prescription, if any, is its child. Neither is a secondary, by \emph{Promotion of Short Bridges}. In an internal comparison the edge \(p_a y\) can also have been spent already. Here neither the unconditioned degree of \(y\) times a worst placement price, nor an independence assertion for \(p_a\), is appropriate. Put \(c_a=d_aG_i(y)G_i(z)\) for oriented internal edges beginning at this position, and allow \(c_a=d_aG_i(y)\) for single-site tests. The needed internal loss is bounded by \(2000/S^2\) times \FitDisplay{
             N^{-2}\sum_a c_a L_a {\bf1}_{p_a\in A_y}.      \qquad\text{(7)}
} The actual (4)--BI product justifies this bound. Discard the exceptional two-direct primaries by their separate estimate below, and use the same geometric omissions as in the unspent comparison.

For a new primary whose opposite address is spent \textbf{earlier}, the same guest cannot have hit \(y\) yet in a retained term. Inside the conditional \(p_a\) upper, the density \(O_g L_a\) is bounded by two; use (2) with \(U_i\) and the optional earlier direct factor. It costs at most \(4W\) per attempted unit. The earlier center is legitimate by the original eligibility checks; a failure is charged there, not to (7). Summing over \(\sum c_a\le 2SN^2\) and taking the positive chord costs at most \(30WS\) in (7). Unrestricted unattached positions need no (7).

If the play is \textbf{later}, maintain \(M(t)\), the running sum of \(c_a L_a\) at earlier primary label \(t\). On every prefix \(\sum_t M(t)\le10^4 S N^2\) by (5). For each nonmeeting play of \(yt\), if \(y\) is earlier the conditional point price is \(3U_j(t)E_y(t)/N\); if \(t\) is earlier it is \(3U_j(y)E_y(t)/N\). Sum at the earlier end with the weighted link cap, bounding each running \(M(t)\) by its final nonnegative total in this pathwise compensator inequality. Off the close relations the two sums cost at most \(6\cdot10^5 R\zeta \sum M(t)\). For close \(t\), the free-pin term is absent by the original entrance guard at \(y\). The old and new terms of \(M(t)\) are bounded by \(10^5X^3R^2vN\) at each host by their \(4/N\) and \(3XR^2/N\) point bounds, canceling \(O_g\) against \(L_a\) for new hits or just using its maximum on the old side. These are simultaneous positive chords with per-anchor count at most \(10N\). Thus even after an extra \(X\) the close part costs less than \(R\zeta S N^2\) by the combined close fraction \(<U^{-3}\). Meeting trials cost at most \(6XR^2 U^{-3.90}\sum M(t)\), still negligible. Including pins, \(\max M(t)\le10^5 X^3 D vN\) by the same argument as DA, with \(2D/N\) on one pin block and \(D>R^2\). This bound controls the jump, so the chord at \(10^{11}R\zeta S N^2\) gives exponent \(>10^6v\). These arguments also bound the single-position versions with \(S\) replaced by 1 in the coefficient totals and \(20/S\) in place of \(2000/S^2\). For a one-guest version one may simply use its actual bounded contact degree and the slot maximum for a positive slot upper: a missing fixed attachment never raises that upper. No marked tip is at the attached first position. In particular (7) costs less than \(10^{16}\zeta/S^2\) after restoring prices.

\subsubsection{5. Exceptional interior classes and totals}\label{src-local:Shared-direct:exceptional-interior-classes-and-totals}

For small lists at a primary, in particular a two-direct meeting or its charged child, keep the \textbf{structural} counts in their actual guest scale. In an internal comparison the weights have total at most \(6\eta N\) in a guest, with jump at most \(10N\) at one grouped site. Remove the later secondary as in LS, on the original positive upper (and omit the entire small list on the lower side). For a new source the conditional point bound before its hit is at most \FitDisplay{
             2 O_g(t) U_i(t) E_r(t) E_s(t)/N
} with missing tags suppressed and the two-direct guards. Apply BI propagation \textbf{including} the \(O_g\) here, at a cost of \(2000/S^2\), before summing the remaining tags by (1). The same argument with one or no direct tag covers the children; the corresponding positive source test for already exposed roles is the unmodified old or pin test. Therefore the compensator of this internal price is at most \(10^6\eta/S^2\) after the two-slot sum, using \(\sum_iG_i(y)G_i(z)\le3N\). A new grouped hit has normalized jump at most \(10X^5/N\), even using the LC first fixed-column bound \(F_1\bar E\le X^2\) before the slot sum. Its chord gives \(10^7\eta/S^2\) per order. First attachments instead cost \(400X^2\eta\) by their \(200\eta N\) incident count and the LC point upper, with no first secondary. Ideal list exceptions have the same or smaller ceilings. In comparing the later secondary at a new last anchor, occupancy in its own guest against a fixed \(C_q\) uses (3) with that tag alone; a spent earlier direct against it uses (2). Against a fixed secondary color at that same address the repeated normal tag is actually zero. The crude denominator corrections are paid on positive upper masses. Thus the LS replacement on a physical upper can include the adaptive loss \(10^4 X\eta+10^8 R\zeta\) at that average, with its actual fixed slot kept as in LS. These separate denominator and LS corrections cost less than \(10^{12}XR\zeta\) on the physical scale.

Combining §§2--5 gives the following additional expenses, on either sign where needed, for use with the unchanged \emph{other} ND, CS, old-role and geometric tests. On a physical test, allowing both orders, use \FitDisplay{
 10^{16}XR\zeta+10^{12}XR\zeta+10^{20}\zeta/S^2+
          10^4X^2\zeta+10^5W/S < 10^{-441} .
} For slot/degree upper and signed aggregate comparisons with one fewer normal factor the same bill suffices when averaged on the same scale (for a single-guest positive upper one may simply restore missing favorable terms and use the uniform denominator correction). On marked rows use \(10^{-484}\); on their columns use \(10^{-525}\) for \(J_0,J_2\) and \(10^{-667}\) for \(J_1\). These follow from (6) using \(h_i\le4\cdot10^{-42}\) on the former, \(h_i\le4\cdot10^{-135}\) on the latter, and the separate slot totals above. A tip has uniform final transition and no special fixed tag. These costs do not cover any raw spending by matching or repair, nor estimate the initial color or pilot system. \(\square\)


\subsection{Pair an entrance correction with a leaf in its own branch}\label{src:Balanced-interior}
Use the P stock and tilt margins of \emph{Paired Raw Slots: Stock, Tilt and Bulk Transfer} and \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir}, with the same unmodified pin laws and the actual slot floors of \emph{A Slot Floor for the Signed Loss at Height Fifteen} and \emph{Use the \emph{Use the Low-child Kernel and the High-child Slot Separately} Kernel and the High-child Slot Separately} (LC). Use the low-child sign correction in \emph{First Shorter Scalar and Endpoint Transfer}. This lemma changes the \textbf{interior law and size cuts on P only}. It is conditional on the actual scalar, public and chronological inputs at the caller's height; it does not supply them from an order bound. Write \(U=10^{224},X=8.5\cdot10^{41},Y=10^{85}\), \(K=\lceil100U^w\rceil,\ w\ge2.60,\ S\ge10^{-39}\). As before the positive physical reciprocal \(E\) must have denominator at least \(.98r\), with \(r/S=J^*\ge.49\); in particular \(E\le3/S\).

\subsubsection{1. Size and roles}\label{src-local:Balanced-interior:size-and-roles}

Keep the \textbf{global} \(K\) for the original \(B(v)\), hull, thresholds and hub tests. After the old marks and free pins are fixed, put \(m_i=\) guest order less free pins, as in \emph{A Slot Floor for the Signed Loss at Height Fifteen} in P. For size pruning in the remaining forest of guest \(i\) use \FitDisplay{
      K_i=\min(K,\max(100,\lceil3K m_i/N\rceil)).
} Only vertices outside the old marks and free pins are subject to this size test. If \(K_i<K\), the disjoint size charges give at most \(m_i/(K_i+1)\le N/(3K)\le(n+1)/(K+1)\) marks; if \(K_i=K\) the old bound applies directly. Thus all mark, branching and promotion counts of \emph{Promotion of Short Bridges} still hold with global \(K\), including the terminal supply and the budgets per guest. Meetings, direct-link ordering and structural weights are formed for the resulting forest. Each atom is bounded by \(K_i\) also after promotion and cropping. At any nonhub old or new anchor the offshoot sizes used in the original \(3T\) bound are still bounded by their own branch sizes and by global \(K\), and no hub demand was recomputed. The normal slot tag and its preliminary reciprocal have \FitDisplay{
 G_i(y)\le X,\qquad m_iG_i(y)\le N,\qquad K_iG_i(y)\le4K.
                                                               \qquad\text{(1)}
} Indeed \(K_i\le3Km_i/N+100\), and \(100X<K\). No factor \(m_i/N\) is claimed on the number of \textbf{new anchors}.

For \(t_*\le1\) use the original P tilt. If \(t_*>1\), make the changes below on nonexceptional guests, retaining the LC exceptional-guest convention and its separate ideal difference charge. Complete the following deterministic role choices after cropping but before any raw bits. Ignore the uniform designated tips when choosing the roles; they are ordinary leaves with a nondesignated neighbor. Root an unattached atom at a nondesignated vertex. An attached atom starts at its primary incident vertex; a secondary is an extra tag, not another parent. In particular no primary incident vertex is a designated tip.

Use \(O=O_g\) for the primary law (the same source as for the old alternating prescription) and \(L=L_g\) for its old first-child marginal. Write \FitDisplay{
 H=J^*+D,\quad R=\Theta+k,\quad L'=L+2k,\qquad
 A(y,z)=2H(y,z)-O(y)R(z),\qquad B(y,z)=R(y)O(z).
                                                               \qquad\text{(2)}
} Here \(D,k\) are the global tilt, \(R\) is the row mean of \(H\), and all means use the uniform measure. In particular \(2R-O=L'\), since \(J_g\) symmetrizes to \(J^*\). Use each joint as a transition by dividing by its \textbf{row} marginal. Make the following assignments on the nondesignated part of each atom.

\begin{itemize}
\tightlist
\item
  Without a primary use root \(R\) and joint \(H\) throughout.
\item
  With a primary retain the original \(J'_g\) on its first edge, giving child \(L'\). For each of this child's outgoing edges to a nondesignated leaf use \(J_g'{}^{\mathsf T}\). For each outgoing edge to a nonleaf \(z\), use \(A\) on that edge. Within the descendant subtree at \(z\), choose any one edge into a nondesignated leaf, using \(B\) there; use \(H\) everywhere else in that subtree.
\end{itemize}

A leaf in this rule is a leaf after stripping the designated tips. Each chosen \(B\)-edge exists since \(z\) is a nonleaf, and the subtrees are disjoint. The row and column means of \(A\) are \(L',R\), and those of \(B\) are \(R,O\); thus the rule is consistent at every vertex. An interior vertex of role \(O\) can now have only designated children. Restore the tips by the uniform last step. Choices of which leaf to use are fixed independently of labels sampled later.

\subsubsection{2. The identity and bounds}\label{src-local:Balanced-interior:the-identity-and-bounds}

For each designated edge take \(P_d\) to be its actual pre-tilt parent role \(O,L,\Theta\). Use \emph{Density Corrections for the Path Reservoir} §2 with \(e_L\) replaced throughout by \FitDisplay{
    \frac{\#L\text{ parents}+\tfrac12\#\Theta\text{ parents}}{nN},
} counting with edge multiplicity. Thus the altered parent marginals are respectively \(O,L+2k,\Theta+k\). The algebra giving row mean \(k\) of \(D\) is unchanged. The bounds of \emph{Paired Raw Slots: Stock, Tilt and Bulk Transfer} §1 still hold: \(|P_d-1|\le1\) and the new \(e_L\) lies between zero and \(e_P\). For a matrix \(C\) write \(\operatorname{sym}C=(C+C^{\mathsf T})/2\). Each \(A,B\) pair satisfies \FitDisplay{
         \operatorname{sym}A+\operatorname{sym}B=2H ,
} and every other nondesignated joint has symmetrization \(H\). Thus the \textbf{complete ideal sum} in (P1) is still \(r-p\), with precisely the old sparse structural and exceptional errors when using the actual counts and exceptional laws. This identity is taken before applying any local erasures. It is not asserted for a partial sum selected by a tag or by later success. It applies also to the ideal incidence column by summing the edge identity. The extra role has \(.74<R<1.26\), so the per-site margin and the H15 floors still apply. Use these actual new one-site forecasts and prelist the actual new coefficients; no change to placement of anchors or to the raw path quotas is made.

Indeed for \(t_*>1\), \(J^*(y,z)=1+(\tau-(t_y+t_z)/2)/2\), \(\Theta(y)=1+(\tau-t_y)/4\). By the maximizing-prefix bound \(t_*-\tau\le1+\kappa/100\); also \(\|D\|_\infty+2\|k\|_\infty<\kappa/100\) by \emph{Paired Raw Slots: Stock, Tilt and Bulk Transfer} §1. We have \(L'\ge.24\) by LC §2. Write \FitDisplay{
 A(y,z)=L'(y)+(2-O(y))(R(z)-1)+
                   2(D(y,z)-k(y)-k(z)).
} When \(t_y<\tau\), \(2-O(y)\le L'(y)+\kappa/50\). Otherwise \(O(y)\le1\), and \(L'(y)=2R(y)-O(y)\ge .48(2-O(y))\). Consequently \(A\) is positive, bounded by \(3.01\), and \(A/L'\le2\); all the other new transitions are positive and at most \(3\). In particular every interior step after the initial primary edge satisfies \FitDisplay{
                    F(z\mid y)E(y,z)\le100/S.                \qquad\text{(3)}
} This includes the reversed \(J'_g\) with row \(L'\) by LC §2, the uniform last transitions, and the exceptional internal product laws. For \(t_*\le1\) it holds because both old marginals are \(\ge.499\) and the joint times the physical price is at most \(20/S\) by \emph{Absorb the Incoming Transition at Height Nineteen} (1) in either direction. The unattached root has density at most two with no edge price. On the first primary edge keep the actual LC (1) bound \(FEG\le X^2\); in the overloaded low-child case \(d_h\le t_*\le2b\le2\tau+2h_*\le2-S\) gives \(J-O\le0\) before the tilt on permitted arguments. The secondary tag is absent at that first position.

For the signed propagation of LC (2), the altered marginal times its transition times the edge price is still \(\le20/S\) by (2) and \(E\le3/S\), with the same bound on unchanged edges. The domination of the first joint by \(20L'/S\) propagates by the actual nonnegative kernels into each subtree, since each sends its marginal to the next one. Thus the \(2000/S^2\) estimate still holds; no alternation hypothesis is needed beyond the correct marginals. Individual ideal position and edge tests must use the assigned law, not an assertion that each \(A\)-edge separately gives \(H\).

\subsubsection{3. A light pair before support deletion}\label{src-local:Balanced-interior:a-light-pair-before-support-deletion}

Assume the genuine prefix comparisons as in \emph{A Single Step-price Bound in Two Shorter Clocks}, or stepwise normalization with every full legal denominator at least \(1/2\) in the same scale. Then every actual conditional next price is bounded by twice the indicated ideal tagged price divided by \(N\), including the single possible extra \(Y\). For \(t\) prescriptions the upper bound \(2Y(Z/N)^t\), \(Z=2X^2<U^{.376}\), follows by iterating these point bounds; omit \(Y\) if the secondary is not prescribed. This argument does not need a unit normalizer product over future steps in a stepwise normalized law.

In the latest-name proof of \emph{A Weighted High Moment for Two Short Extensions} assume actual earlier token degrees at most two. For each fixed last ordinary label in a given guest, the sum of its conditional point \textbf{bounds} over possible steps is at most \FitDisplay{
             \frac{2}{N}\left[X^2+\frac{100}{S}
                              (4K+YX)\right].
} Indeed (1) sums the nonprimary costs from (3) within one atom, the extra tag occurs at most once, and each atom starts at most once on a primary. For the case of a last label in just one token, there are at most four choices of that label and containing token. For each possible step the other token is already manifested, so integrate against the probability of its actual presence in that atom, then sum over atoms by its initial degree. For a shared latest label the only light cases are slot plus internal edge and secondary plus internal edge. The former has \(\le2N\) ordered choices in the named guest, the latter at most \(3\zeta NK\) per choice of which token is secondary by actual link incidence and the fixed position of an attachment. Use \(2YZ^2/N^2\) here. Thus a common initial light ceiling is \FitDisplay{
 \frac1N\left\{16[X^2+100(4K+YX)/S]+
                 32(1+\zeta K)YZ^2\right\}
                     < U^{w+.202}/N .                       \qquad\text{(4)}
} Indeed the leading term \(6400 K/S\) has exponent less than \(w+.201\), and \(\zeta K<2\cdot10^6\). This is a bound before any later deletion, not an exposure conditional on a hit surviving the matching. \(\square\)


\subsection{Spectral Correction of the Ordinary Matching}\label{src:Orthogonal-clock}
This changes the \textbf{ordinary matching}, not either of the path matchings. We use a single event at a time. In addition to the ordinary survival inflation, give the assignments which escape an event a small, generally signed correction to their \emph{relative} weights. Its conditional mean on each surviving assignment is zero. The correction cancels the main linear fluctuation of a unit test along the large eigenspaces. It is not used to alter a chosen assignment, any realized label, or any availability test.

Use the actual vocabulary and entry/pressure hypotheses of \hyperref[src:Expanding-light]{\emph{Light-Pair Expansion}} (EL), including its global heavy pairs (at most two per assignment), and the usual actual preliminary deletions and genuine backup conditions. The initialization, propagation of the new thresholds, signed tests and terminal inputs are separate obligations. We give here the stochastic rule and the estimates needed to propagate them.

Use \(U=10^{224}, U^{11.15}\le N\le10^{8100}, v=\log N<U^{.020}\), \(B\le U^{2.431}\), with rows and clock \FitDisplay{
\begin{array}{c|ccc}
 &b&l&c\\\hline
 P&4.008&8.50&1.980\\
 S&3.848&8.30&1.900
\end{array}
\quad
 \tau=N^{-6},\quad J=\lceil c\log U/\tau\rceil,\quad
 S_0=1,\quad\beta_j=U^{-c} S_j^{-.82},\quad
 S_{j+1}=s_j S_j,\quad s_j=1-\tau(1+\beta_j).
} Thus \(U^c\le S_J^{-1}<U^{c+.001},\ \beta_j<U^{-.34}\), \(s_j^{-B}<1.001,\ J\tau<3\log U,\ J<N^7\), by EL's first-crossing calculation. Write \FitDisplay{
 b_H=U^{-b}/v,\qquad b_L=U^{-l}/v,\qquad
 H=b_H/S_j,\quad L=b_L/S_j^{5/4},\qquad
 \Lambda=U^{1.80}S_j^{-.32}.
} \(H,L,\Lambda\) are evaluated at each entrance. Require on entry degree at most \(1+\beta_j/8\), heavy/light pair mass at most \(H,L\), and the stated more specific unit and list bounds in use. Stop with the first step violating any of them, \textbf{including} this entered step in every relevant martingale. No distribution conditional on future success is used.

\subsubsection{1. Projection estimates}\label{src-local:Orthogonal-clock:projection-estimates}

Let \(a_f\) be the token incidence column of an active assignment, of size at most \(B\), \(w_f\ge0\) its actual current weight. Form the real symmetric matrix \FitDisplay{
 C=\sum_f w_f a_fa_f^{\mathsf T}
} on active tokens, and let \(P\) be its orthogonal spectral projection onto eigenvalues at least \(\Lambda\). This is a function of the entered weights. Write \(\phi_{fg}=a_f^{\mathsf T}P a_g\). Then \FitDisplay{
\begin{aligned}
 |\phi_{fg}|&\le D:=8 B^3 L/\Lambda^2 <U^{-3.43},\\
 \sum_g w_g \phi_{fg}^2&\le V:=8 B^3L/\Lambda<U^{-1.02}.
                                                               \qquad\text{(1)}
\end{aligned}
} Indeed \(\|C\|_2\le2B\) by row sums. Split \(C=C_0+C_1\) into the diagonal and global heavy entries, and the light entries. Each absolute row sum of \(C_0\) is at most 6 since an assignment containing a given token can have at most two heavy partners there. Each column of \(C_1\) has squared norm at most \(2BL\). With \(e_u\) a coordinate vector, put \(M=\max_u\|PCe_u\|_2\). On the projected space \(\|Pe_u\|_2\le M/\Lambda\), so \(M\le\sqrt{2BL}+6M/\Lambda\). Hence \FitDisplay{
 \|Pe_u\|_2^2\le8BL/\Lambda^2,\qquad
 \|C^{1/2}Pe_u\|_2^2\le 8BL/\Lambda .
} Summing over the at most \(B\) names of \(f\) and using Cauchy--Schwarz proves (1). The worse row in (1) is S: \(3(2.431)-8.30-3.60+.61(1.901)<-3.447\) and \(3(2.431)-8.30-1.80+.93(1.901)<-1.039\).

\subsubsection{2. A centered update on disjoint assignments}\label{src-local:Orthogonal-clock:a-centered-update-on-disjoint-assignments}

In an entered step choose \textbf{one} of the following mutually exclusive outcomes: * assignment \(g\) with probability \(\tau w_g\); * a singleton at token \(u\) with probability \(\tau(1+\beta_j-d_u)\), where \(d_u=\sum_{g\ni u}w_g\); * no event with the remaining probability \(p_0\).

The total number of tokens is at most \(10N^2\) by the physical, guest-slot and atom counts, so \(p_0\ge1-20N^2\tau>1/2\). Retire the tokens hit. An assignment outcome is always accepted; it meets no other selected assignment. A singleton is a retirement without acceptance. Each active token has survival \(s_j\).

Delete active assignments meeting retired tokens. For every surviving assignment \(f\) of size \(k\) multiply its weight by \FitDisplay{
            s_j^{-(k-1)}(1+\Delta_f),\qquad
 \Delta_f=
 \begin{cases}
  \phi_{fg}&\text{assignment }g\text{ disjoint from }f,\\
  -(\tau/p_0)\sum_{g:\ g\cap f=\varnothing}w_g\phi_{fg}
                         &\text{no event},\\
  0&\text{otherwise}.
 \end{cases}                                                \qquad\text{(2)}
} The weights remain nonnegative. This uses no estimate on the number of distinct assignment columns. In particular \(|\Delta_f|\le D\) and the no-event correction is at most \(40\tau N^2D\) in absolute value. For any subset of tokens of \(f\), the event that all in this subset survive contains every nonzero correction event. Thus the correction has mean zero times that survival indicator, including for tests which ignore the loss of specified tokens.

For a set of \(k'\le B\) tokens in \(f\) the survival probability is exactly \FitDisplay{
  1-k'(1-s_j)+\tau\sum_g w_g (|g\cap\mathrm{set}|-1)_+ .
} The correction sum after \(\tau\) is at most \(2H+B^2L\) by the global pair count. Consequently, after multiplying by \(s_j^{-k'}\) the absolute difference from one is at most \FitDisplay{
             d_j^*=8\tau(2H+B^2 L+B^2\tau).                 \qquad\text{(3)}
} In particular the small negative error from having at most one outcome is covered. Equations (2)--(3) replace the independent-bit survival identity. For a normalized list use the ignored update of \hyperref[src:Moving-ceiling]{\emph{Status Lists with Moving Ceilings}} (MC), continuing a term when no \textbf{outside} token was lost. Use \(\Delta_f=0\) for a hit on \(f\) even if this hit is ignored. The update is nonnegative and dominates the true new mass; it agrees while the list survives. For single-unit credits use equality only through the surviving prefix. For list ceilings which grow, multiply the estimate by the deterministic ratio \(C_j^{\rm list}/C_{j+1}^{\rm list}\).

\subsubsection{3. An arbitrary upper test}\label{src-local:Orthogonal-clock:an-arbitrary-upper-test}

Let \(r_f\) be the entered nonnegative test weights, in units of the entered ceiling and before the step inflation, with \(Z=\sum_f r_f\le1\). For a list of length \(a\) the inflation of each term is \(s_j^{-(|f|-a)}\) times the ceiling ratio. For a unit test one also uses sets of these weights with \(Z\le1.1\); for the variance estimates on upper tests below we take \(Z\le1\). Write \(z_u=\sum_{f:\,u\in f\text{ outside}}r_f\). The uncorrected ignored step has the same direct-loss bound as MC: compare each outcome with the common value on no hit before correction. For a chosen \(g\) its loss is at most \(2\sum_{u\in g}z_u\), and similarly for a singleton. Using the one-event probabilities, inequality (M) of \emph{Charge by the Pairs Inside a Marked Assignment} bounds this second moment by \FitDisplay{
                 \tau(48\|z\|_1\|z\|_\infty+4 L\|z\|_1^2).
} It can be split into status classes before squaring as in MC. On an assignment outcome the added correction sum has squared norm under the weights \(w_g\) at most \(4V\), by applying (1) separately to every contributing \(f\), restricting its row to disjoint \(g\), then using the triangle inequality in weighted Euclidean space. The no-event second moment costs no more by centering and \(1-p_0\le p_0\). Thus \textbf{twice} the old variance plus \(16\tau V\) suffices. The largest positive centered jump is at most \(5D+10\tau B\): any ordinary loss is nonnegative, its mean is at most \(4\tau B\) and the added correction is centered. A large negative jump is harmless for the upper tests by MC §3.

\subsubsection{4. Cancellation on unit tests}\label{src-local:Orthogonal-clock:cancellation-on-unit-tests}

For a unit \(u\), take \(r_f\) to be the entire incident weight, or a prescribed subset such as the genuine secondary spending at a physical token. For an actual designated slot test use the classified subset divided by \(q_y=b_y+10^{-43}\), as in \emph{Rare Unit Credits on the Actual Designated Positions} (RE), where \(b_y\) is the fixed initial classified degree. In each case the entered normalized sum is at most \(1.1\). In this section absorb the factor \(s_j^{-(|f|-1)}\) into \(r_f\); their sum is still at most \(1.2\). All such \(f\) contain \(u\). Let \(z\) be the outside mass, zero at \(u\), and \(z_H,z_L\) its heavy/light partners \textbf{of \(u\)}. Then \FitDisplay{
 \begin{gathered}
 \|z_H\|_1\le2.4,\quad\|z_H\|_\infty\le1.01H,\qquad
 \|z_L\|_1\le1.2B,\quad \|z_L\|_\infty\le1.01L/q,
 \end{gathered}
} where \(q=q_y\) for the classified test, 1 otherwise. There is no heavy part on that classified support by RE. Take as an additional entrance requirement \(\sum_{x\in g}z_x\le U^{.50}H\) on every proposed assignment \(g\), from the weighted heavy deletion below. We prove the following per-step variance and full jump bounds: \FitDisplay{
       450\tau\, b_H S_j^{-1.57},\qquad
                  10(U^{.50}H+D).                          \qquad\text{(4)}
}

For an assignment event \(g\), define the actual uncorrected loss \(D_g=\sum_{f:\ g\cap(f\setminus\{u\})\ne\varnothing} r_f\). The change from the common value before losses is \FitDisplay{
 -D_g+\sum_{f:g\cap f=\varnothing} r_f\phi_{fg}.
} With \(\|\xi\|_w^2=\sum_g w_g \xi_g^2\), its linear part is \(-a_g^{\mathsf T}(I-P)z\). Indeed the untruncated correction sums to \(a_g^{\mathsf T}P(z+e_u\sum_f r_f)\). There are precisely three errors: 1. \(a_g^{\mathsf T}z-D_g\) is nonnegative, bounded by \(U^{.50}H\), and its weighted first moment is at most \(1.2(2H+B^2L)\) by counting outside pairs \textbf{inside \(f\)}. 2. The extra \(e_u\) term has squared norm at most \(12BL/\Lambda\) by §1. 3. Suppressing the terms \(f\) hit by \(g\) costs in absolute value at most \(D(D_g+1.2\,{\bf1}_{u\in g})\), of squared norm at most \(10D^2(1+B U^{.50}H)\), since \(\sum_g w_gD_g\le2.4B\).

Each of these three squared norms is below \(.01\, b_H S_j^{-1.57}\). For the first use \(1.2U^{.50}H(2H+B^2L)\); for the third keep the extra \(BH\) factor if it exceeds one. In the worse S row \(2(2.431)-8.30+.50+
.68(1.901)<-1.62\), and even \(D^2(1+B U^{.50}H)<10^{-3}b_H\). For the linear part, \FitDisplay{
 \sum_gw_g(a_g^{\mathsf T}(I-P)z)^2
 \le2\,z_H^{\mathsf T} C z_H+2\Lambda\|z_L\|_2^2.
} The first quadratic form before the factor two is at most \(2\|z_H\|_2^2+H\|z_H\|_1^2<11H\) by the pair and diagonal bounds. In the second term \(\Lambda B L/q\le10^{-3} b_H S_j^{-1.57}\): on P use \(1.8+2.431+.192+4.008-8.50=-.069\), and on S there is no \(q\) loss. This is the variance saving; there is \textbf{no} assumption \(B^2b_L\le b_H\). The singleton events add at most \(2\tau\|z\|_2^2\le6\tau H\); the no-event squared change from the common value is below \(10^4(\tau N^2D)^2\), negligible compared with \(\tau b_H\). Squaring the four summands with factor four therefore gives (4), with room for the direct and correction jump bounds. More explicitly the centered jump is no larger than twice the maximum of the absolute changes, and the changes on mark and singleton outcomes are bounded by \(U^{.50}H+1.2D\).

For each fixed prefix \(k\), sum the variances in (4) to get \(450 b_H S_k^{-1.57}\) by the reciprocal telescope. The drift through that prefix is at most \(20(2b_H+B^2b_L+B^2\tau)S_k^{-1.25}\) by (3), which is below \(\beta_k/64\) in both rows (use \(l-2(2.431)-c-.43(c+.001)>.7\) on P and \(>.70\) on S). At \(\beta_k/64\) the variance ratio is at least \(v U^{.048}/(4096\cdot450)\). The jump ratio divided by \(v\) exceeds \(10^6\): for the heavy part use \(b-.50-c-.18(c+.001)>1\), and for \(D\) use (1) and \(\beta_k\ge U^{-1.98}\). The variance ratio divided by four exceeds \(1000v\). Thus the two-sided unit credit bound \(\beta_k/8\) holds at every active prefix except for the original negligible union, even allowing \(N^7\) prefixes. All these estimates are conditional on the stated inputs and concern entered steps through the first failure. \(\square\)


\subsection{List Estimates for the Spectrally Corrected Matching}\label{src:Projected-lists}
Use \hyperref[src:Orthogonal-clock]{Spectral Correction of the Ordinary Matching} (OC) in place of the ordinary marked rounds in \hyperref[src:Expanding-light]{\emph{Light-Pair Expansion}} (EL). Keep the actual legal-law, entrance, global heavy and genuine (S) hypotheses there, with \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{11.15}\le N\le10^{8100},\quad
 R=11.15,\quad v=\log N<\min(U^{.020},N^{.0016}),\\
 T=U^{-4.39}N/v,\quad \eta=U^{-2.42},\quad
 \zeta=10^4\eta,\qquad
 K=\lceil100/\eta\rceil<U^{2.429},\quad B=2K+2<U^{2.431},\\
 X=8.5\cdot10^{41},\qquad Z=2X^2<U^{.376},\qquad
 Y_P=10^{85},\quad Y_S\le10^{85}.
\end{gathered}
} In the ordinary-matching upper estimates use \(Y=10^{85}\) for both. In particular the bound on \(t\) prescribed positions before support deletion is \(2(Z/N)^t\) times the actual secondary tag when its position is among them. Require the actual \hyperref[src:Balanced-interior]{Balanced Interior Corrections} (BI) size cuts, price bounds and stepwise law on P. The statements concern the weights updated by OC (2); there is no deterministic ratio to the initial weights assumed after the start. They do not supply the exposure hypotheses, physical pressures or backup comparisons.

\subsubsection{1. Pairs and unit jumps}\label{src-local:Projected-lists:pairs-and-unit-jumps}

Use the OC rows and the same pair types as EL, and \(b_{\rm des}=U^{2.20}/N\). The localized heavy floor is now \(U^{-1.96}\). At host \(z\) the factor is therefore \(\min(1,m_i(z)/T+U^{-1.96})\), where \(m_i(z)\) counts the actual attachments of guest \(i\) there. The heavy start holds since \(8Z<U^{.381}\), \(4.39-b\ge.382\), \(2Y/T\ll U^{-1.96}\). The light pre-deletion bounds are \(U^{2.622}/N\) on P by BI (4), and \(U^{2.818}/N\) on S by EL's \(512[(K+Y)Z+(1+\zeta K)YZ^2]\) numerator. Indeed \(6400K/S<U^{2.621}\) at \(S\ge10^{-39}\); the true size-cut argument still has \(100X<K\). Thus \FitDisplay{
 2.622+8.50+.020+\log_U8<11.15,\qquad
 2.818+8.30+.020+\log_U8<11.15.
} Also \(2YZ/N<b_{\rm des}/4\).

Keep the actual fractional deletion of \hyperref[src:Local-heavy-credits]{\emph{Local Attachment-Weighted Credits}} §2. The all-order expansion there uses \(KZ/T\ll1\); the surviving weighted cap is \(500v+2\) with the two anchors included. We need \textbf{not} have \(BU^{-1.96}<1\). Instead, through every good entrance, for the OC unit weights with inflation, \FitDisplay{
 \sum_{x\in g}z_x\le
  1.01(500v+2+BU^{-1.96})H+1.01 B L/q
                       <U^{.50}H .
} For the classified slot all partners are light and \(q^{-1}\le10^{43}\); otherwise \(q=1\). For physical or atom tokens the original count of at most two heavy slot partners in any one assignment suffices. Thus OC (4) applies to \emph{all} the indicated unit tests. At a heavy extension the unexpanded leading ratio obeys \(b_L/(b_H U^{-1.96})\le U^{-2.492}\).

\subsubsection{2. Low tests at the initial time}\label{src-local:Projected-lists:low-tests-at-the-initial-time}

Keep the actual statuses, all lists through length 99, and notation \(d=t-i\) (restricted \(i=0\)) of \hyperref[src:Moving-ceiling]{\emph{Status Lists with Moving Ceilings}} (MC). For pairs normalize as in EL, keeping only the ordinary light pair at the growing \(b_L S_j^{-1/4}\). From length \(a=3\) onward through 99 use the leading scales \(b_L,b_{\rm des}\) times \(N^{-\alpha}\) with \FitDisplay{
   \alpha=.1875(a-2)+.219(d-1)\le .594d-.219 .
} The two exceptional ordinary \(d=1\) triples are exactly those of EL, still with \(\alpha=.15\). All low tests on lists have the normalization \(S_j^{a-1}\).

The generic starting ratios are \FitDisplay{
 U^{P_t}v N^{-d+\alpha},\qquad
 U^{2.812t-4.24}N^{-(t-1-\alpha)},\qquad P_t=8.89+2.812t
} by \(16KZ<U^{2.812},\ 32Y/(K U^{2.20})<U^{-4.24}\). Here are the actual comparisons, with the same choice counts as in EL and \emph{Two Ordinary Rates with a Common Height}. * At \(d=1\) the two exceptions use \(2YZ/N,404Z^2/N\). Compare \(R(.85)>8.50+.756+.020+\log_U(4\cdot404)\). The other fixed-attachment counts use \(R(.625)>8.50+.380+.752-4.39+\log_U(4\cdot2^{10})\). * For \(d=2,i=1\) use \(R(1.5935)>P_3+.020\) at three, \(R(1.2185)>P_3-4.84+.020\) at four and five by the \(O(NK)\) counts, and \(R(1.031)>P_3-4.84-4.39\) at six by \(6KT\). For \(i=0\) there is no sextuple; an attachment fixes a position at five, giving \(R(1.2185)>P_2-2.42+.020\), while \(R(1.406)>P_2+.020\) below five. For \(i=2\) use the ordered edge in the triple: \(R(1.5935)>P_4-2.42+.020\). * At \(d=3,i=0\) use \(R(1.6245)>P_3+.020\) through seven, and \(R(1.437)>P_3-2.42+.020\) at eight by an attachment. For \(i=1\), \(R(1.812)>P_4+.020\) through six; above six the compulsory slot and ordered edge give \(R(1.437)>P_4-4.84+.020\). * At \(d=4,i\le1\) use \(R(2.218)>P_5+.020\) through eight, and \(R(1.843)>\max(P_4,P_5-4.84)+.020\) at nine and ten. Indeed for \(i=1,t=5\) at least one slot and an internal edge are necessary: without the slot there are at most six physical tokens, and without the edge at most five slots and one attachment. With a fixed guest, the ordered edge and other positions thus cost at most \(2NK^{t-2}\). * At \(d=5,i\le1\), \(R(2.4365)>P_6+.020\) through eleven and \(R(2.249)>P_6-2.42+.020\) at twelve (for \(i=1\) a slot is compulsory; sum \(\sum |A|^t\le NK^{t-1}\) in its guest). From \(d=6\) use \(R(2.655)>P_7+.020\) and \(.406R>2.812\). For \(d\ge3,i=2\) use \(a\le d+1\) and \(R(.5935d+.4065)>P_{d+2}+.020\). * Restricted: use \(R(.2185)>2(2.812)-4.24\) at two names and \(R(.406t-.781)>2.812t-4.24\) from three.

These leave the usual factor-four starting margins.

\subsubsection{3. Propagation on the entered clock}\label{src-local:Projected-lists:propagation-on-the-entered-clock}

Use OC §§2--3 with the entire actual history and unpadded inflation. For a list through length 98 the ordinary new-name and same-name gains are \(.4065,.1875\). The two exceptions have the same no-new-name entry proof as in EL, hence maximum coefficient \(27S_j^{-3/4}N^{-.15}\) when entered from a light pair, sum at most 500. Their heavy entry has maximum \(27U^{-2.492}S_j^{-1}N^{-.15}\) and the same sum cap. All other heavy entries have maximum \(27U^{-2.492}S_j^{-1}N^{-.1875}\), sum at most \(B\). Exits from an exceptional triple only gain extra decay. With \(H,L,V,D\) as in OC the cumulative variance is below \FitDisplay{
   10^9(U^{-.120}+U^{-.109}+U^{-.186}+U^{-.170}
                   +U^{-2.18}+U^{-1.06})
           +16J\tau U^{-1.02}.
} Indeed use OC's square split and reciprocal sums as in EL, \FitDisplay{
\begin{array}{ll}
 .4065R-2.431-1.981>.120,&.1875R-1.981>.109,\\
 .15R-.75(1.981)>.186,&.1875R+2.492-2.431-1.981>.170,\\
 .15R+2.492-1.981>2.18,&l-2(2.431)-1.25(c+.001)>1.06 .
\end{array}
} The constant covers the five parts with the 27 choices, sum 500 on no-new-name parts, and factor \(4/3\) on the special growing pair. The total upward drift is below \(1/8\) by OC (3); the positive jump from OC §3 is below \(U^{-3.42}\). The one-sided exponent at tolerance \(1/4\) is greater than \(10^4v\).

Above length 99 use the induced tests and actual positions as in MC §4, with \FitDisplay{
                   \alpha_j=.181a+(.53-.02j/J)(t+u).
} Here \(K<N^{.218}\), and \(t\ge49\) gives \(R(.108t-1.892)>1+.376t\) for the weaker restricted initial comparison. Each additional survival factor is paid by \(S_J^{-1}N^{-.181}<U^{-.037}\). A new position gives gain at least \(.181+.51-.218=.473\). At length 99 the full charge of atom and positions fits too, since \(2+.1875(97)-18.1-49(.51-.218-.219)<-1.48\). Thus the coefficient bound \(2S_j^{-1}N^{-.473}\) also treats the boundary in the low estimate. As in MC the contraction on each high test is \(1-.05\tau t\): \(v\ge R\log U,\ J\tau<3\log U\) and (3) costs less than \(.001\tau\). At each fixed endpoint the discounted predictive variance is at most \FitDisplay{
 \frac{20}{t}
 \left(192 B S_J^{-1}N^{-.473}
         +8B^2 b_L/S_J^{5/4}+16U^{-1.02}\right)<U^{-.80}/t .
} The centered positive jump is still below \(U^{-3.42}\). The exponent exceeds \(100t v\), paying the union grouped by \(t\), including \(N^7\) time indices. All status and induced tests are for the actual reweighted assignments; none uses a fresh copy of the initial law.

Together with the OC unit proof these entered estimates exclude a first failure except on the stated negligible union. The actual signed comparisons and proposal/repair tests on this same clock are still required. \(\square\)


\subsection{Signed Tests under Single-Event Sampling}\label{src:Single-event-tests}
Use exactly the ordinary rule, weight correction and entry estimates of \hyperref[src:Orthogonal-clock]{Spectral Correction of the Ordinary Matching} (OC) and \hyperref[src:Projected-lists]{List Estimates for the Spectrally Corrected Matching} (PL). This replaces the ordinary \emph{two} marked exposures; it does not change any fractional input, deterministic support or actual repair law. Assume the separately required legal-law, preliminary, signed fractional, backup conditional and orientation estimates. The clocks have \FitDisplay{
  (c,\nu_0,d)=(1.980,1.965,1.935)\ {\rm P},\qquad
             (1.900,1.885,1.855)\ {\rm S},\qquad
  \nu=U^{-\nu_0}.
} In this note \(H,L,D,P\) in matrix expressions have the step-local meanings of OC. In particular \(D\) is the entrywise correction bound, not the pin reciprocal.

\subsubsection{1. Token states, signed tests and products}\label{src-local:Single-event-tests:token-states-signed-tests-and-products}

In the support convention of \emph{Weight the Two Matching Exposures by Their Actual Test Support} §1 let \(c_u\) be the nonnegative coefficient bound at token \(u\), \(M=\sum c_u\) on the full support, and \(\sum_{u\in g}c_u\le B,\ c_u\le B\). The allowed change from a set of \textbf{retirements} is at most four times its coefficient sum. This covers the original bounded token tests, their fixed entry references while active, active coefficient sums, translated subsets and the product payments after the same division for repeated coordinates. Deterministic shifts to next active references do not contribute to centered fluctuations. In particular this estimate does not apply to the \emph{current sum of assignment weights}, treated in §2.

There is only one event: on every history at most one assignment, or one singleton, can determine retirements. The assignment event is accepted. Compare the resulting value with the value if every active token stays active. Each entered centered increment has jump at most \(8B\); its conditional variance is at most \FitDisplay{
       16B\tau(1+\beta_j)\sum_{u\ {\rm active}}c_u
                                       \le 100\tau BM.       \qquad\text{(1)}
} This also holds on any initial segment of the stopped proof, through the first failed step, with deterministic discounts in \([0,1]\). In particular there is no condition involving \(\tau M/B\) and no support-truncation bit. For \(M\le4N\) the whole variance is below \(U^{2.46}N\). At \(U^{-2.45}N\) the two-sided exponent exceeds \(N^{.30}\), sufficient even with the \(N^7\) endpoints.

A token's survival is exactly \(s_j\), and the conditional probability of accepting a specified subset at it is \(\tau\) times that subset's actual current mass. Thus \emph{A Deterministic Survival-dependent Credit Tolerance} §3 applies with its entered unit estimates: the support martingale with multipliers \(S_k/S_{j+1}\) gives \(M_k\le5S_kN\) for \(M\le4N\). In the vacancy expansion a simultaneous retirement of distinct active tokens needs the one common assignment, of probability at most \(\tau H\), or \(\tau L\) for an actual light pair. The previous singleton and higher-product drift bounds therefore still apply, including the factors already settled and the order-four tests: \FitDisplay{
  15U^{-c}/.18+40B\tau+11b_H/S_J+176J\tau^2<\nu/10,
  \qquad 10U^{-c}<\nu/10 .
} This supplies the signed, vacancy and missed-mass conclusions at \(\nu N\), including simultaneous support and atom-offset tests as before.

For a pair of bounded payments having fixed next active values, subtract those active values separately before computing covariance. In the light case the absolute covariance is at most \(\tau L+4\tau^2\): use joint retirement for the first part and the product of the two marginal retirement probabilities for the second. On P retain the hypotheses of \emph{One- and Two-hole Tests Via a Backward Payment} at the EL scales, namely \(Q_{\rm def}=10^{-433}\), and integrated exceptional and omitted allowances each \(2U^{-3.085}N\). The backward initial payment is below \(1.01\cdot10^{-433}\) by \(Q_{\rm def}+S_J+2U^{-c}/.18+4B\tau\). The total covariance per pair is at most \(b_L/S_J^{5/4}+4J\tau^2\). With (1) at \(10^{-688}N/2\) the exponent exceeds \(10^{500}\), since \(11.15(224)-2.46(224)-1376-\log_{10}32>500\). Thus the actual one-hole upper on a qualified list of size \(m'\) remains \(10^{-432}m'+10^{-683}N\). The two-hole and separate deterministic omission bounds remain \(10^{-683}N\) each. This requires the fixed raw masked and bare lists themselves; it is not a uniform estimate on arbitrary later subsets.

\subsubsection{2. The actual active weight of a rare class}\label{src-local:Single-event-tests:the-actual-active-weight-of-a-rare-class}

Fix assignment coefficients \(c_f\in[0,1]\) and \(M_j=\sum_f w_f(j)c_f\) on active assignments. These tests include the genuine classified physical spends and marked-column predictions with \textbf{at most one occurrence per proposal}. The mean accepted increment is \(\tau M_j\) and its variance is at most \(\tau M_j\). By the centered update and OC (3), \FitDisplay{
 \left|\mathbb E_j M_{j+1}-s_j M_j\right|
              \le d_j^* M_j,\qquad
 d_j^*=8\tau(2H+B^2L+B^2\tau).                              \qquad\text{(2)}
} Thus there is no first-order charge for the matrix correction in either drift. In particular \(d_j^*<\tau/2\).

For a direct check of the fluctuation let \(r_f=w_fc_f s_j^{-(|f|-1)}\) and \(z=\sum_f r_f a_f\). Then \(0\le z_u\le2\), \(\sum z_u\le2 B M_j\) and \(\|z\|_2^2\le4 B M_j\). At an assignment event \(g\) the uncorrected loss from the common inflated value is at most \(a_g^{\mathsf T}z\), whose squared norm with weights \(w_g\) is at most \(2B\|z\|_2^2\le8 B^2M_j\). The correction \emph{without} the restriction to disjoint \(f\) has squared norm \(z^{\mathsf T}PCPz\le8B^2M_j\). Its difference from the actual correction is bounded by \(D a_g^{\mathsf T} z\) in absolute value. Hence the second moment on assignment events is at most \(3(16+8D^2)\tau B^2 M_j\). The no-event compensator has second moment at most that of the correction on assignment events by centering and \(1-p_0\le p_0\), hence at most \(16(1+D^2)\tau B^2 M_j\). The singleton events add at most \(8\tau B M_j\). The full conditional variance and centered jump therefore fit \FitDisplay{
             128\tau B^2M_j,\qquad 8(B+D M_j).               \qquad\text{(3)}
} Here for jumps one may use \(2B\) for the direct loss and \(2D M_j\) for the actual relative correction summed over the surviving terms, then double.

Even with \(M_j\le2N\) throughout an entered proof, the whole variance is below \(U^{4.90}N\), the jump is \(<U^{-3.42}N\) and the exponent at \(10^{-684}N\) exceeds \(10^{30}\): \(11.15(224)-4.90(224)-1368-\log_{10}8>30\). Use this both with and without deterministic discounts. When the cap on \(M_j\) is itself required, stop through its first crossing; in the intended applications the cap also follows from the degree bound summed over a support of at most \(N\) tokens.

\subsubsection{3. Surviving proposals and repairs}\label{src-local:Single-event-tests:surviving-proposals-and-repairs}

The \emph{Count Only Proposals Whose Atom Survived} argument must not be justified by same-tick independence here. For a fixed list of \(p\) prescriptions in distinct atoms, with \(p\le N^2\), prescribe their allocation to backup or to indicated ordinary ticks. In a tick requiring \(k\) specified atoms to survive for later ordinary proposals and no current prescribed mark, the conditional survival probability is at most \(1-k(1-s_j)\le s_j^k\), because each outcome touches at most one atom. A tick with two prescribed marks is impossible. At a tick with one prescribed mark use simply \(\tau S_j^{-1} U^{2.20}/N\) by the actual restricted pair test, and omit the \(k\) survival factors there. Over all such ticks the omitted factors cost at most \((1-2\tau)^{-p^2}\le1.01\) for \(p\ge1\). Multiplying the entered bounds thus cancels all earlier survival powers with the restricted-pair inflation up to this factor. Failure histories have zero contribution to the tested success event; there is no conditioning on success.

Use the original conditional backup estimates with \(2XU^2/N\) for each required backup image. Summing the allocations and ticks gives the same per-prescription upper \FitDisplay{
       \Pi/N,\qquad
       \Pi\le1.01(J\tau U^{2.20}+2XU^2)<U^{2.22}.
} The chronological opportunities, public and companion charges must still be supplied independently. With them the receiver arithmetic is \(2.2\cdot10^5\nu<.042U^{-d}\); the actual entered chord yields the same \(2U^{-d}N\) repair cap. No additional factor is imposed on backup witnesses, path tests or main pressures by (2) of OC. \(\square\)


\subsection{Marked-Path Transfer at Height 11.15}\label{src:Ticks-path-1115}
This is a conditional P terminal transfer for the same thicker paired stock as \hyperref[src:Height-116-path]{\emph{Marked-Path Transfer at Height 11.60}}. Take \(U=10^{224}\), \(U^{11.15}\le N=2n+1\le10^{8100}\), \(m=N-1\), \(T=U^{-4.39}N/\log N\), \(K<U^{2.429}\), \(B<U^{2.431}\), \(\zeta=10^{-538.08}\), \(X=8.5\cdot10^{41}\), \(Y=10^{85}\) \textbf{on P}, \(\nu=U^{-1.965}\), \(d=1.935\), \(a_A=10^{-437}\). Keep the genuine raw/geometry, real parity witnesses, relative comparison and paired slot laws; none of them is inferred from this note. Use \(v=\log N<N^{.0016}\) at this height; the older \(N^{.0015}\) proxy does not suffice there.

Use the actual ordinary one-event rule of \hyperref[src:Orthogonal-clock]{Spectral Correction of the Ordinary Matching} with \(\ell=N^{-6}\), \(c=1.980\), \(\beta_j=U^{-c}S_j^{-.82}\), \(s_j=1-\ell(1+\beta_j)\), \(S_{j+1}=s_j S_j\), and \(U^c\le S_J^{-1}<U^{c+.001}\), \(J\ell<3\log U\). At a tick an assignment of weight \(w_f\) is selected with probability \(\ell w_f\), or one singleton at token \(z\) with probability \(\ell(1+\beta_j-d_z)\) where \(d_z\) is its entered degree, or nothing. All outcomes are mutually exclusive. The selected assignment is accepted and every active token has exact marginal survival \(s_j\). Surviving assignment weights change as in \emph{Spectral Correction of the Ordinary Matching} and the ignored-test correction has mean zero on its supporting survival event. Require the true entered degree and class-unit tests (including the designated class divided by \(q_y=b_y+10^{-43}\), and the fixed secondary class with absolute error \(\beta_j/8\)), and the true physical/slot light bound \(b_L S_j^{-5/4}\) or smaller at the rates that pay the covariance as previously. Require actual ordinary support, correction, weighted missed and recovery inputs.

\subsubsection{1. Keep the conditional zero/one-tick law}\label{src-local:Ticks-path-1115:keep-the-conditional-zeroone-tick-law}

The covariance for frozen observations at distinct active light tokens still has upper absolute bound \(\ell b_L S_j^{-5/4}+32\ell^2\). Indeed joint retirement requires that the single chosen assignment contain both tokens; a singleton cannot retire both. The product of their marginal retirement probabilities is at most \(4\ell^2\). This gives the displayed bound even after subtracting the product of the two conditional means. Compare each frozen credit to its own deterministic next active value, as before. No independence of distinct categorical marks is asserted.

For a test supported on \(L\) fixed real tokens, suppose each token change alters the test by at most two. The difference from the no-hit value due to a draw \(f\) is at most \(2|f\cap L|\) in absolute value. Its conditional second moment is at most \(4B\ell\sum_{z\in L}\mathrm{deg}_j(z)\le8\ell B L\). The singleton contributions add at most \(8\ell L\). The conditional variance is below \(100\ell B L\) and the centered jumps below \(4B\). These tests depend on actual retirements/covers, not on the corrections to surviving weights. The same inequalities hold with deterministic prefix discounts of absolute value at most one. Stop through the first entered failure. There is no accumulated multi-mark event or intensity truncation to condition on in this argument.

For the endpoint multiplicity, use the chronological \emph{Count Only Proposals Whose Atom Survived} calculation with its following categorical correction. In a tick with no prescribed selection requirement, retirement events for distinct atom tokens are disjoint (each assignment has exactly one atom). The no-hit probability for \(k\) required survivors is \(1-k(1-s_j)\le s_j^k\). In a tick with a prescribed selection there can be at most one such outcome, and every other required atom token survives. Relative to the \(s_j\) factor this costs at most \(1/s_j\le1+4\ell\) for each such token. For \(q\) prescribed endpoint images in distinct atoms this costs at most \(\exp(4\ell q^2)\) in the round multiplication; \(q\le N^2\) suffices throughout. Thus the active proposal bound \(b_{\rm des}=U^{2.20}/N\) and the actual backup point bound imply \(\Pi<U^{2.22}\) by the same sum over placement rounds, with the negligible categorical correction absorbed. Require the genuinely prelisted backup point bound (as in the original calculation), not a bound conditioned on success.

\subsubsection{2. Reprice only the terminal stochastic tolerances}\label{src-local:Ticks-path-1115:reprice-only-the-terminal-stochastic-tolerances}

Keep the relative A1/B.v entrance and the enlarged \(a_A\) shift, the qualified lower \(\Gamma p^k uN/1000\) per factor, the one-hole \(10^{-432}m'+10^{-683}N\) on its actual qualified support, and both \(10^{-683}N\) two-hole and omission allowances. These are true matching/pressure inputs; the backward payments use the same covariance and the actual degree lower.

In \emph{Integrate the Excess Survival Against the Active Mass} the initial qualified secondary bound is now \(96b'Z\zeta<10^{-451}b'<10^{-21}B_*\), where \(Z=2X^2,\ b'=p^h u,\ B_*=\Gamma p b'/10^3\). Here is the matched comparison on the unchanged qualified and marked lists. Let \(H_j=\sum_f w_fc_f\) for their fixed nonnegative flags \(0\le c_f\le1\), and let \(A_j\) count the retired accepted contribution. \emph{Spectral Correction of the Ordinary Matching} gives \(\mathbb E H_{j+1}=s_j H_j(1\pm d_j^*)\) and \(\mathbb E(A_{j+1}-A_j)=\ell H_j\). For the variance of \(H\), include the rank inflation in \(r_f=w_fc_fs_j^{-(|f|-1)}\) and set \(z=\sum r_f a_f\). Then \(\|z\|_\infty\le2\), \(\|z\|_1\le2BH_j\). The untruncated orthogonal correction on assignment outcomes has weighted squared norm \(z^{\mathsf T}PCPz\le2B\|z\|_2^2\). The difference due to deleting intersecting assignments is at most \(D\) times the ordinary mass lost, with weighted squared norm of that loss \(\le 8B^2H_j\). The no-event correction is bounded in second moment by the included assignment outcome correction by Jensen and \(p_0>1/2\); a singleton affects only its own incidence. Thus \(128\ell B^2H_j\) and jump \(8(B+D H_j)\) suffice for \(H\); use \(512\ell B^2H_j\) and \(16(B+D H_j)\) for \(H+A\). These bounds do not use an independence assumption for the conditional class-weights at the end of the process.

With the true \(b,b_L\) rates of \emph{Spectral Correction of the Ordinary Matching} put \FitDisplay{
 D_{\mathrm{act}}=\sum_j d_j^*/s_j<U^{-1.14},\qquad
 D_*^{\mathrm{act}}=\sum_j S_jd_j^*<U^{-3.12}.
} Indeed in the second sum use \(8J\ell(2b_H+B^2b_LS_J^{-1/4}+B^2\ell)\), rather than discarding the active factor. The corresponding first sum is bounded by \(16(2b_H+B^2b_L+B^2\ell)S_J^{-5/4}\). For a qualified secondary flag stop at \(H_j>2N\), with centered tolerance \(t_0=B_*N/100>10^{-684}N\) on \(H\) and \(H+A\). The two variance ratios exceed \(10^{30}\) even at \(H_j\le2N\), and the linear ratio exceeds \(10^{81}\) using \(D<U^{-3.43}\). The active expectation contracts, so \(H_j\le H_0+t_0<2t_0\) on the good prefixes. The positive drift of \(H+A\) is at most \(d_j^*H_j\), with sum \(\ll t_0\). Thus \(A_J\le H_0+3t_0<B_*N/20\), simultaneously. This is an actual matched test, not a bare degree bound.

For A4 keep the original column forecasts \(H_*=2\cdot10^{-83},10^{-225}\), centered tolerances \(\epsilon N=10^{-540}N,10^{-670}N\), and actual repair unit tests. The same centered variance and jump bounds (both for active and accepted comparisons) pay the unions. The active expectation and deterministic discounts give \(H_j\le2S_j(H_*+\epsilon/S_J)N\). Thus the same signed comparison as in \emph{Integrate the Excess Survival Against the Active Mass} uses \(D_*^{\mathrm{act}}\) rather than the loose unweighted sum, and still gives \(10^{-521}N,10^{-660}N\) on the large groups and \(J_1\), respectively. The unchanged true backup compensator \(8\nu H_*N\) fits their separate repair budgets. Keep the positive column and genuine future-mate tests separately.

Use the same initial fractional A3 forecasts and genuine public \(G_i C_x\le2N\) and \(G_y\)-class inputs. At tolerance \(10^{-488}N\) the variance of the fixed active, signed and two-credit products is at most \(400J\ell B N\), even allowing four times the base support. The centered exponent is greater than \(10^{965}\) at \(N\ge10^{2497.6}\) and the linear jump comparison is larger. The drift, end conversion and true omission bounds from \emph{Integrate the Excess Survival Against the Active Mass} stay at the same rates. For the missed atom sets use support \(L=h_*N/K+2\) and \(t=10^{-480}N/K\), \(h_*=4\cdot10^{-42}\). The centered variance \(100J\ell B L\) gives the conservative ratio \FitDisplay{
          \frac{10^{-960}N}{800J\ell B K h_*}>10^{484}.
} The linear jump exponent exceeds \(10^{927}\). No lower bound on \(\ell L\) is required. The stopped discounted support and undiscounted missed tests used in the old estimate are the same observables, so the final missed debit still gives \(4\cdot10^{-480}N\) new endpoints, \(5\cdot10^{-480}N\) actual-to-fractional raw test error and the prior \(10^{-474}N\) actual upper loss.

In \emph{Price Pre-repair Secondary Spend Only at Accepted Path Endpoints} the actual initial product bound is now \(48h_*Z\zeta N<10^{-493}N\), with the same two orientations. The backward secondary supermartingale, the light covariance and the support discount on the designation side give the same \(10^{-483}N\) actual pre-repair secondary loss on the marked set. The separate earlier raw incidence allowance \(10^{-486}N\) and direct/secondary resource classifications are unchanged requirements. In the real A3 lower proof of \emph{Marked-Path Transfer at Height 11.60} the earlier secondary term with one true \(Z^0\) factor on accepted endpoints now costs \(120X\zeta h_*N<10^{-535}N\). The other compensators still take the old printed thresholds with the same \(\nu,d\) and the actual prelisted offsets; a given receiver estimate using the older \(N^{.53}\) proxy can instead use \(N^{.52}\) in the raw-spending argument, since \(.48(11.15)>1.965+2.429+.188+2(.38)\), with the actual corresponding tests. The sum still gives \(10^{-473}N\) genuine lower loss. In particular no total unfiltered secondary loss has been inferred.

\subsubsection{3. The exact old suffix at these orders}\label{src-local:Ticks-path-1115:the-exact-old-suffix-at-these-orders}

Require the actual (DE) closure \(R_q+2R_q/\delta_-\le N^{.65}\) (or the same separate achieved edit bounds) and the other five (DE) conditions, the genuine reported witness leaves and \(c_{\rm path}=\xi_{\rm path}=10^{-1350}\). Use \hyperref[src:Path-2340-AF]{Outer Path Completion with Order-Four Supports} and \hyperref[src:Actual-projection-G-2240]{Actual Two-Mask Projection for Final Completion} on their own true inputs. At this height \(m>10^{2340}\), \(K<U^{2.789}\), and \(\Pi<U^{2.37}\). The unchanged finite \(10^{-1030}N\) independent and qualified-support deviations, proportional row trim with this \(a_A\), terminal pair supports, ranked reserve law, F tolerances and G projections/fibres give the same exact requests, leaves, physical edges and guest slots. No class C or class S, bulk law or common global threshold is proved by this conditional terminal comparison. \(\square\)


\section{Marked leaf-parent completion}

\subsection{S: arbitrary interiors with many distinct leaf parents}\label{src:Atoms}
\textbf{Proposed theorem.} Fix \(0<\theta\le .1\). For sufficiently large \(N=2n+1\), every family of trees with at most \(n\) edges each, total at most \(nN\), and at least \(\theta nN\) distinct vertices adjacent to leaves (counting separate vertices in different guests separately), packs into \(K_N\). No degree bounds. As a corollary, for each fixed \(0<\alpha<1\), every such family with at most \((1-\alpha)nN\) total edges packs for all sufficiently large \(N\) depending on \(\alpha\), without a leaf-parent assumption. Indeed pad to \(nN\) with one-edge guests, which contribute at least \(2\alpha nN\) distinct leaf parents in the padded list; apply the theorem with \(\theta\le\min(.1,2\alpha)\) and then discard the padding. This corollary does not give a threshold uniform as \(\alpha\) tends to zero.

\subsubsection{Preparation and handoff}\label{src-local:Atoms:preparation-and-handoff}

Apply \hyperref[src:Atom-bulk]{\emph{Shared Partial Embedding} §§1--7}, with its \textbf{S} choices. In particular select at least \(\delta nN\) leaves with distinct eligible parents, outside the exceptional guests as permitted by bulk §2, where \(\delta=\theta/100\); this is a distinctness condition within each guest, not across guests. Pad to an exact edge count before batching. Keep both the exact host residual graph \(R\) and the reserved slot masks \(M_i\), with a tip in \(M_i\) unused by guest \(i\). The ordinary matching and backup do not use these reserved slots or the reserved physical graph \(R^0\). The remaining work is precisely the withheld leaf edges, and (H) gives the exact count \(e(R)=\lambda nN\). Use the fixed-array and adaptive estimates in \hyperref[src:Exposure-and-errors]{Exposure and Qualified Errors} for the preliminary placement tests; the shared bulk proof does not conclude terminal feasibility.

Section 8 verifies the hypotheses of \hyperref[src:Binary-terminal]{Binary Leaf Completion} and uses it to place every withheld leaf. Its numbering matches the quantitative \hyperref[src:Effective-S-terminal]{S terminal supplement}, whose stronger numerical tests are separate. Any reference below to §§1--7 is to the correspondingly numbered section of \hyperref[src:Atom-bulk]{Shared Partial Embedding}. For the stock parameter of the joined numerical proof use the \emph{current numerical recipe}. The quantitative terminal supplement consumes the explicit S inputs; it does not reduce the size requirement for the preceding bulk construction.

\subsubsection{8. Terminal assignment on one common ledger}\label{src-local:Atoms:terminal-assignment-on-one-common-ledger}

Index the selected leaf edges by \(d\). Write \(i(d)\) for the guest, \(g_d(y)\) for its ideal \textbf{parent} density, \(J_d(y,z)\) for its joint parent-to-leaf density and \(\ell_d(z)\) for its leaf density. These are the appropriate orientations of §2, with \(J_d=J_h\) at a free-pin parent; otherwise a reversal may be needed. Thus \FitDisplay{
   \Gamma_i(z)=B_i^*(z)+\kappa/20
      =\sum_{d:\,i(d)=i}\ell_d(z)/N+\kappa/20,\qquad
   \Lambda(y,z)=\lambda J^*(y,z),
} and \FitDisplay{
             \sum_d (J_d(y,z)+J_d(z,y))/N^2=(1-1/N)\Lambda(y,z).
} If the final parent image is \(y\), put \(w_{dy}=1\), otherwise zero. Write \(w_{yi}=\sum_{d:\,i(d)=i}w_{dy}\in\{0,1\}\) (indices distinguish the two notations). Forbid every tip outside \(M_i\). Every permitted tip is genuinely unused by this guest, even if it has several hubs. No \(w_{yi}=1\) has \(i\) close to \(y\). All \(g_d,\ell_d,J_d,\Lambda,\Gamma_i\) are bounded above and below by positive constants in terms of \(\delta\).

Here are the required tests, with error \(O_{\delta,\chi}(\epsilon N)\) for equalities. We may use polynomially many bounded deterministic coefficients \(f\), of size at most one after rescaling. Write \(\simeq\) for equality to that precision. \FitDisplay{
\begin{array}{ll}
 \displaystyle\sum_z R_{yz} M_i(z)f_z
   \simeq\sum_z\Lambda(y,z)\Gamma_i(z)f_z & (i,y\text{ far}),\\[2mm]
 \displaystyle\sum_d w_{dy}M_{i(d)}(z) f_d
   \simeq\sum_d g_d(y)\Gamma_{i(d)}(z) f_d/N & (y,z\text{ far}),\\[2mm]
 \displaystyle\sum_{d:\,i(d)=i}\sum_y w_{dy} R_{yz} f_{dy}
   \simeq\sum_{d:\,i(d)=i}\sum_y g_d(y)\Lambda(y,z) f_{dy}/N
                                            &(i,z\text{ far}).
\end{array}                                                             \qquad\text{(I)}
} For some fixed \(d_0>0\) depending only on \(\delta,\chi\) we also require \FitDisplay{
 \sum_i w_{yi} M_i(x)M_i(z)\ge d_0N\quad(x,z\ne y),\qquad
 \sum_z R_{yz}M_i(z)M_j(z)\ge d_0N,\qquad
 \sum_z R_{yz}R_{xz}\ge d_0N\quad(y\ne x).                              \qquad\text{(J)}
}

To prove (I), first work with \(R^0\) instead of \(R\). Replacing it later costs at most the row bound (H) since the parent weights for one guest are at most one per host. The first line now follows from §3a, with variable \(z\) and the separation of \(i,y\). For the second line the terms at free pins follow by the given-host argument (B) with extra factor \(M_i(z)\) instead of \(G_i(z)\); the coefficients \(f_d\) may vary among the actual pins, so use §4a(2) to first average their injection. For ordinary parents take the marked-slot test of §7 and use (C) at \(y\) in each guest. This gives \FitDisplay{
          \sum_i G_i(y) M_i(z)
                 \sum_{\substack{d\ {\rm ordinary\ parent}\\ i(d)=i}}
                       g_d(y) f_d/N
} up to a small multiple of \(N\). Replace the tag product by \(\Gamma_i(z)\) by §3a with variable \(i\); the coefficients per guest are bounded and at most \(N^{o(1)}\) slots are inadmissible. In the third line use §4a(2) for free pins in guest \(i\) and average \(I_h(y)R^0_{yz}\) over \(y\) by §3a, since \(i,z\) are far. The ordinary marked-slot test and (C) similarly give a sum with \(G_i(y)R^0_{yz}\), which is replaced in this average by \((\lambda-2\epsilon)J^*(y,z)\). These estimates give (I), with the \(2\epsilon\) discrepancy included.

For the first inequality of (J) use only originally protected slots at \(x,z\). In the argument for the second line of (I) replace the mask factor by their protection indicators. These average independently of the pin or normal slot intensity at \(y\) even if \(x,z\) are close, by the specific protection-bit observation of §3a, giving a lower bound \(\chi^2\sum_d g_d(y)/N\) up to small errors; equality \(x=z\) only helps. Omission of inadmissible guests costs \(o(N)\). This lower bound is linear. For the last two inequalities use the original independent protections, omitting inadmissible labels. The expected counts are at least \((\chi^3-o(1))N\), and concentration over the variable label proves the claims. This proves all the terminal tests with positive margins independent of \(\epsilon\).

For each positive row \(w_{yi}\), with its actual request \(d\), the legal tips have \(R_{yz}M_i(z)=1\). On legal triples for far \(y,z\) use the preliminary probabilities \FitDisplay{
           P_{yiz}=\frac{J_d(y,z)}
                          {N g_d(y)\Lambda(y,z)\Gamma_i(z)} .
} For close pairs instead use \(P_{yiz}=1/(2\sum_j w_{yj}M_j(z))\). Put zero on illegal triples. The legal probabilities are bounded above and below by positive multiples of \(1/N\) by (J). Their row sums are \(1+O_{\delta,\chi}(\epsilon)\) by the first line of (I) and the row mean of \(J_d\); the \(N^{o(1)}\) close pairs per row cost \(o(1)\). By the second line of (I) the two directional column sums on a far residual edge add to \(1+O_{\delta,\chi}(\epsilon)\), using the symmetrization identity above. On a close edge the two directions are exactly half each. Finally by the last line of (I) the load in guest \(i\) at an allowed tip \(z\) is at most \FitDisplay{
                \frac{\sum_{d:\,i(d)=i}\ell_d(z)}
                     {N\Gamma_i(z)}
                     +O_{\delta,\chi}(\epsilon).
} Here close \(y\)'s again cost \(o(1)\) since \(w_{yi}\le1\). The displayed ratio has a uniform strict gap below one, and a forbidden tip has load zero. All coefficients in these tests are deterministic once the hubs and roles are known.

\paragraph{Exact completion}\label{src-local:Atoms:exact-completion}

Apply \hyperref[src:Binary-terminal]{Binary Leaf Completion} to the displayed array. Here is the hypothesis check, including support and choice order.

\begin{itemize}
\tightlist
\item
  There are at most \(2N\) batched guests and \(R\) is simple. A guest has at most one request at any \(y\), because the selected parents were distinct in that guest and the existing embedding is injective. Its possible tips \(M_i\) are unused by it. The total number of requests equals \(e(R)=\lambda nN\) by (H).
\item
  The three neighborhood conditions of the binary lemma are (J): take \(x=z\) in its first inequality for the number of requesting guests at \(y\) allowing a fixed \(x\in N_R(y)\). Take its second inequality for \(N_R(y)\cap M_i\cap M_j\), including \(i=j\), and its third for common physical neighbors.
\item
  On far legal triples the density bounds give positive lower and upper multiples of \(1/N\), depending on the fixed kernel and terminal mass. For a close residual edge, the same lower guest count and the upper bound \(2N\) give \(1/(4N)\le P_{yiz}\le1/(2d_0 N)\). All nonlegal entries are zero.
\item
  Equation (I), the ideal row means and the edge symmetrization give the stated \(1+O_{\delta,\chi}(\epsilon)+o(1)\) row and undirected edge sums. For slots put \(B=B_i^*(z)\le1\) on the allowed domain. The ideal upper load is \(B/(B+\kappa/20)\le1/(1+\kappa/20)\). Its gap from one, as well as the bounds in the preceding two bullets, is fixed before \(\epsilon\).
\end{itemize}

Choose the binary lemma's \(d>0\) below half the minimum of those positive neighborhood and legality margins (using the reciprocal upper bound for \(NP_{yiz}\)) and the slot gap. Choose \(\epsilon\) small enough that the row and edge errors meet its tolerance for this \(d\) and the slot error is below half the gap. This precedes the choices of \(\sigma,\zeta,\eta,K,\nu,N\) in the bulk proof. The binary switches assign every requested leaf and use every residual edge exactly once. Restrict to the original guests and discard padding. \(\square\)

The same estimates also give the older completion by \emph{Local Transport from Approximate Masked Laws to Exact Completion} §1 and \emph{From Masked Fractional Endpoint Loads to Exact Assignment}, with precision chosen for that route instead. Those reusable results remain available; the S argument above does not need either for terminal completion.


\subsection{Exact completion with at most one marked leaf per parent and guest}\label{src:Binary-terminal}
This is the exact completion used by \hyperref[src:Atoms]{the distinct-parent case}. It goes directly from approximate probabilities to exact assignments, using only \hyperref[src:Potential-nibble]{Matching with Tracked Potentials} and concentration for independent bounded differences. The restriction to one request per host and guest is essential to this version of the proof.

\subsubsection{Statement}\label{src-local:Binary-terminal:statement}

Fix \(0<d<1\). For all sufficiently small \(\eta>0\) depending on \(d\), and all sufficiently large \(N\), suppose the following. There are at most \(2N\) guests; the residual graph \(R\) is simple on \(N\) hosts. Guest \(i\) is allowed tips only in \(M_i\), disjoint from its already occupied sites. Write \(w_{yi}\in\{0,1\}\) for whether it requests a leaf at host \(y\), \(D_y=\sum_i w_{yi}\), and require \(\sum_y D_y=e(R)\). Assume:

\begin{itemize}
\tightlist
\item
  Any two distinct hosts have at least \(dN\) common neighbors. Every \(N_R(y)\cap M_i\cap M_j\) has size at least \(dN\), including \(i=j\).
\item
  For every \(x\in N_R(y)\), at least \(dN\) guests \(j\) have \(w_{yj}=1\) and \(x\in M_j\).
\end{itemize}

Let \(P_{yix}\) vanish except on legal triples \(w_{yi}=1,\ yx\in R,\ x\in M_i\), where \(d/N\le P_{yix}\le1/(dN)\). Put \(b_{yx}=\sum_i P_{yix}\), and assume \FitDisplay{
 \sum_x P_{yix}=1\pm\eta \quad(w_{yi}=1),\qquad
 b_{yx}+b_{xy}=1\pm\eta\quad(yx\in R),\qquad
 \sum_y P_{yix}\le1-d\quad(i,x).
} Then each request can be assigned a legal tip, all tips in each guest distinct, using every edge of \(R\) exactly once. In particular this applies to the array at the end of Atoms §8, decreasing \(d\) and then decreasing its error parameter if necessary: in (J) one needs only its case \(x=z\) for the guest count.

\subsubsection{Proof}\label{src-local:Binary-terminal:proof}

Orient each edge \(yx\) independently with probability \(r_{yx}=b_{yx}/(b_{yx}+b_{xy})\) for direction \(y\to x\). Both probabilities exceed \(d^2/2\) for \(\eta<1/2\). Independently mark each allowed guest-tip slot reserved with probability \(\rho=d/4\).

Take a hypergraph on three kinds of tokens: requests, physical edges, and allowed slots. For each legal triple with orientation \(y\to x\) and unreserved slot \((i,x)\) include an assignment edge on those three tokens with weight \FitDisplay{
                 a_{yix}=\frac{P_{yix}}{r_{yx}(1-\rho)}=O_d(1/N).
} All other weights are zero. Initially consider these sums before correcting the orientation. Their expectations at a request or physical edge equal \(1\pm\eta\). At an unreserved slot, conditional on its own bit, the expected sum is at most \((1-d)/(1-\rho)\). For each possible task \((y,i,x)\), meaning \(w_{yi}=1,\ yx\in R\) whether or not \(x\in M_i\), call an assignment \((y,j,z)\) a witness if \FitDisplay{
      i\ne j,\qquad z\ne x,\qquad
      (i,z)\text{ and }(j,x)\text{ are both allowed and reserved}.
} Its own slot is unreserved. The expected witness weight sum is at least \(\rho^2(dN-1)^2 d/N\): one can take at least \(dN-1\) choices of \(j\) using the second hypothesis, and for each at least \(dN-1\) common legal neighbors \(z\ne x\). The three relevant slot bits are distinct. In particular this sum has expectation at least \(4aN\) for large \(N\), where \(a=\rho^2d^3/10\).

With probability tending to one, simultaneously:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  All token sums differ from the indicated means by \(o(1)\) (zero for a reserved slot), and witness sums by \(o(N)\).
\item
  Outdegrees equal \(D_y+O(\eta N)\), and for every ordered pair \(u\ne v\) there are at least \(d^5N/8\) directed two-edge paths \(u\to t\to v\).
\end{enumerate}

For item 1, condition on the physical edge direction when testing that edge: its directional expected sum is \(b_{yx}/r_{yx}=b_{yx}+b_{xy}\), independent of which direction won. Condition likewise on a slot's own bit for that token. Each remaining token sum has \(O(N)\) independent input bits of effect \(O_d(1/N)\). In a witness sum, the \(O(N)\) orientation bits at \(y\) and the \(O(N)\) bits of types \((i,z),(j,x)\) have effect \(O_d(1)\) each; the \(O(N^2)\) bits \((j,z)\) have effect \(O_d(1/N)\). Bounded differences with deviations \(N^{-1/4}\) and \(N^{3/4}\), respectively, suffice. For item 2, the expected outdegree is \(D_y+O(\eta N)\) since \(\sum_x b_{yx}=(1\pm\eta)D_y\); the two-path events for distinct intermediates are independent with probabilities at least \(d^4/4\). Use Hoeffding and a union bound.

Correct the outdegrees exactly. Pair all unit surpluses with unit deficits. For each pair \(u,v\), reverse an originally directed two-edge path \(u\to t\to v\) not previously touched, avoiding intermediates already used \(\lceil\sqrt\eta N\rceil\) times. There are \(O(\eta N^2)\) pairs by item 2, so only \(O(\sqrt\eta N)\) saturated intermediates, and only \(O(\sqrt\eta N)\) touched edges at either endpoint. This leaves choices. Retain the \textbf{original} weight formula with the corrected directions. Each changed edge alters request and slot sums by \(O_d(1/N)\) and affects only those at its endpoints or with tips there; each physical edge sum in its \emph{new} direction is still \(1\pm\eta+o(1)\) by applying item 1 to both possible directions in advance. A witness test at \(y\) loses at most \(O_d(1)\) per changed edge incident to \(y\). Thus the corrected token sums are at most \(1+O_d(\sqrt\eta)\), and the request and physical sums at least \(1-O_d(\sqrt\eta)\); each witness test still has weight at least \(3aN\). Divide all weights by a common \(1+O_d(\sqrt\eta)\) so all sums are at most one and every witness test has weight at least \(2aN\). Any pair of tokens occurs in at most one assignment since the orientation is now fixed, giving pair mass \(O_d(1/N)\).

Apply \hyperref[src:Potential-nibble]{Matching with Tracked Potentials} with fixed sufficiently small error \(\xi N\). Include, as single-vertex observables summed on the indicated tokens, the number of unmatched requests at each host and in each guest, the number of unused incoming physical edges at each tip, and the number of assigned witnesses per task (the witness indicator on each outgoing physical token at that tail). Thus for any prescribed sufficiently small \(\varepsilon>0\) the first three counts are at most \(\varepsilon N\) apiece and the last is at least \(aN\), taking \(\xi\) and then \(\eta\) sufficiently small. These tests may use the now fixed orientation and reserved bits.

Apply the deterministic repair below with unmatched bound \(h=\varepsilon\). The orientation supplies exact outdegrees, the original matching did not use any reserved slot, and a sufficiently small \(\varepsilon\), then sufficiently large \(N\), ensures \((3h+6\sqrt h)N+2<aN\). This completes the proof. \(\square\)

\subsubsection{Deterministic repair}\label{src-local:Binary-terminal:deterministic-repair}

This step also applies to the \hyperref[src:Effective-S-terminal]{effective S endgame}. Suppose there is at most one request for each pair of a tail \(y\) and guest \(i\). Write \(D_y\) for the count of requests at \(y\). The fixed orientation has outdegree \(D_y\) at every tail, and a matching of legal assignments uses no reserved guest-tip slot. There are at most \(hN\) unmatched requests at each tail and in each guest, and at most \(hN\) unused incoming edges at each tip. For every task \((y,i,x)\) consisting of a request at \(y\) and an outgoing edge \(y\to x\), require at least \(aN\) assigned witnesses \((y,j,z)\): \(j\ne i,\ z\ne x\), and \((i,z),(j,x)\) allowed and reserved. Require this also when \((i,x)\) itself is not allowed. If \((3h+6\sqrt h)N+2<aN\), all outstanding edges and requests can be paid.

At each tail pair the unused outgoing edges with the unmatched requests arbitrarily; their counts coincide by the exact outdegree and by the matching. Process these tasks in any fixed order. For \((y,i,x)\), replace an untouched original witness \((y,j,z)\) by \((y,i,z),(y,j,x)\), provided both reserved slots are still vacant. The requests and outgoing edges are then paid exactly as required, and the two new tips are distinct.

To keep finding such witnesses, let \(R_i\) count used reserved slots of guest \(i\), and \(H_z\) used reserved slots at tip \(z\). Require the flexible partner guest \(j\) and tip \(z\) to have \(R_j,H_z<\sqrt hN\) when chosen. Forced gains (the times a guest or a tip occurs as the original missing request \(i\) or unused edge target \(x\)) are at most \(hN\) per guest or tip over the whole process. Thus no count exceeds \((\sqrt h+h)N+1\). At most \(2\sqrt hN\) guests and equally many tips can be at the threshold, since there are at most \(hN^2\) tasks and two new slots per switch. At a fixed tail, original witnesses have separately distinct partner guests and original tips: requests are binary and physical edges were matched. For our task, prior switches at that tail remove at most \(hN\) witnesses; already-used reserved slots remove at most \(R_i+H_x\); and threshold exclusions remove at most \(4\sqrt hN\). Together these rule out at most \((3h+6\sqrt h)N+2<aN\) candidates. An untouched witness exists, and induction finishes all tasks. \(\square\)


\subsection{Effective leaf-end calculation for the distinct-parent case}\label{src:Effective-S-terminal}
This isolates numerical choices for the \textbf{nonuniform S} construction of \hyperref[src:Atoms]{Ordinary Atoms and the Leaf Reservoir}. It uses the ordinary matching result \hyperref[src:Potential-nibble]{Matching with Tracked Potentials} a second time at rank three. Its last integral step is the switch in \hyperref[src:Binary-terminal]{Binary Leaf Completion}, preceded by one flow between adjacent physical edges. No bound on a different terminal regime follows from this calculation.

\subsubsection{1. \emph{Joint Laws for Pins and Ordinary Vertices} margin and inputs to the bulk placement}\label{src-local:Effective-S-terminal:joint-pins-margin-and-inputs-to-the-bulk-placement}

Let \(\delta=\theta/100\in(0,10^{-3}]\) as in \hyperref[src:Atom-bulk]{Shared Partial Embedding} and let \(N=2n+1\). Select exactly \(\lceil\delta nN\rceil\) terminal leaves with distinct eligible parents outside exceptional guests, using the supply in \emph{Shared Partial Embedding} §§1--2; thus \(\delta\le\lambda\le1.01\delta\) for the range of \(N\) below. Write \(S=1-\tau\ge\lambda\). Use the actual value \FitDisplay{
           a_{\rm law}=1-S/2
} in place of \(a\) in the formulas of \hyperref[src:Joint-pins]{Joint Laws for Pins and Ordinary Vertices} §1. In its load placement require that at each insertion at most \((\delta^2/100)N\) hosts are excluded. For permitted arguments the bounds are \FitDisplay{
 S/3\le O_g,L_g\le 2-S/3,\quad S/3\le J_g\le2/S,\quad
 J_g/O_g, J_g/L_g\le8/S,\quad
 .49\le J^*=r/S\le1/S,\quad S/5\le J_g/J^*\le 2.             \qquad\text{(1)}
} The upper ratio uses the symmetrization. In the underloaded case \(O_g,L_g\ge1/2\), \(J_g\in[1/2,1/S]\): the affine function of \(t_z\) has endpoints \((1-a_{\rm law}t_y)/S,a_{\rm law}\). The upper marginal bound follows from \(O_g\le1+\tau\), \(L_g\le1+\tau/2\).

In the overloaded case write \(h=\delta^2/100\). As in \emph{Joint Laws for Pins and Ordinary Vertices}, \(b\le\tau+h\), \(w\ge S-h\), \(b\ge w\), \(t_*=b+w\). Every allowed load interval has length at most \(d_g\); the distance of \(\tau\) from it is at most \(h\), and \(d_g\ge S-h\). Thus \(|O_g-1|\le a_{\rm law}(1+h/d_g)\le1-S/3\); for \(L_g\) use slope \(a_{\rm law}/d_g-1/2\), whose absolute value times \(d_g\) is at most \(a_{\rm law}\) since \(d_g\le2\). For \(J_g\), minimize in its first load by taking the maximum \(t_*\); for the second load take either endpoint, giving minimum at least \(\min(S/2-h/2,1-(w+h)/2)\). For the maximum first take the minimum allowed first load; the other argument at its minimum gives at most \(1+\tau/2\), and at its maximum gives at most \(1+a_{\rm law}\). Here \(J^*=1+\tfrac12(\tau-(t_y+t_z)/2)\in[.49,1.5]\), with \(J^*\le 1/S\) also following from \(r\le1\) on the full domain by its formula. This proves (1). Formally unused values of \(O,L,J\) have absolute values at most \(4/\delta\). These bounds are uniform in the number of hubs. In particular choose \FitDisplay{
 \kappa=\delta/4,\qquad \chi=\delta/1000,\qquad
 \epsilon=10^{-24}\delta^{9}.                                \qquad\text{(2)}
} The slack from \(S/3\) to \(\kappa\) permits the exceptional-source restrictions and renormalizations of \emph{Shared Partial Embedding} §2 whenever their errors are at most \(\epsilon\). The original matching capacities before protection have slack at least \(\delta/10\), by \(r\ge.49S\), the slot count and (1). At a pair of exceptional hosts both directions are suppressed; at a mixed pair the formal densities are positive in both directions. Thus inflation by \((1+\eta)/(1-\chi)^2\) fits for \(\eta\le\epsilon\).

\subsubsection{2. Required precision at the terminal interface}\label{src-local:Effective-S-terminal:required-precision-at-the-terminal-interface}

Use (H)--(J) of Atoms, first with the original physical terminal color \(R^0\) and its prescribed probability \(\Lambda^0=(\lambda-2\epsilon)J^*\), leaving \(M_i,\Gamma_i\) unchanged. For clarity the following are \textbf{inputs} from the preceding estimates, not conclusions of the switching argument:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  All absolute errors in the three unnormalized tests (I) for coefficients of modulus at most one, before replacing \(R^0,\Lambda^0\) by \(R,\Lambda\), are at most \(\epsilon N\). Here \(\Lambda=\lambda J^*\). As always only the particular polynomially many deterministic coefficients used below are needed. The exact residual satisfies \(e(R)=\lambda nN,\ R^0\subset R,\ \Delta(R\setminus R^0)\le20\epsilon N\). For the latter comparison it suffices that the normalized pre-pin accounting, ordinary counts and terminal-color degree counts in (H) each have error at most \(\epsilon\): the deterministic difference contributes \(2\epsilon\sum_z J^*(y,z)\le4\epsilon N\) by the two marginal bounds. Use ``far'' as in Atoms, and suppose at most \(\epsilon N\) names are nonfar from each name.
\item
  In (J) keep the first test, initially with \(x=z\ne y\). The original protected slots suffice: its main term is \(\chi\sum_d g_d(y)/N\ge\chi\lambda n S/3\), so with error at most \(\epsilon N\) the count is at least \(\delta^3N/10^4\). For distinct \(x,z\ne y\), using both protected slots instead gives at least \(\chi^2\lambda nS/3-\epsilon N\ge\delta^4N/(8\cdot10^6)\) such rows. Every two hosts have at least \(\chi^2 N/2\) common neighbors for distinct hosts, using just the independent protected physical pairs, with the same tolerance.
\item
  Add one ordinary tag test: for \(y,i,j\) pairwise far and \(d\) a terminal leaf in guest \(j\), require \FitDisplay{
   \sum_z R^0_{yz} M_i(z)M_j(z) f_z
  =\sum_z\Lambda^0(y,z)\Gamma_i(z)\Gamma_j(z)f_z\ \pm\epsilon N,
   \quad f_z=\frac{\delta^3 J_d(y,z)}
         {500\, g_d(y)\Lambda(y,z)\Gamma_j(z)}.                  \qquad\text{(3)}
  } Its coefficients are deterministic before the colors and at most one by (1), \(\Gamma_j\ge\delta/80\). There are \(O(N^4)\) tests. This is directly the averaging rule of \emph{Shared Partial Embedding} §3a, on separated addresses \(\{y,z\},(i,z),(j,z)\); the weighted sum over \(z\) needs no endpoint matching or conditioning on parent positions.
\end{enumerate}

All three requirements fit the precision convention of Atoms by taking its smaller errors below the indicated bounds. The first test after replacements has error at most \(25\epsilon N\), and so does the third: at most one parent occurs per guest and host, \(\sum_{d\in i}g_d(y)/N\le1\), and \(\sum_y J^*(y,z)\le2N\). The second needs no replacement.

\subsubsection{3. Quantitative preliminary array}\label{src-local:Effective-S-terminal:quantitative-preliminary-array}

Use the array \(P_{yix}\) of Atoms §8. Write \(w_{yi}\in\{0,1\}\) for the request, \(b_{yx}=\sum_i P_{yix}\) and \(D_y=\sum_i w_{yi}\). In the calculation all positive parent positions are far from their own guest. The preliminary array is zero on illegal triples, and for legal triples it is \FitDisplay{
 P_{yix}=\begin{cases}
 J_d(y,x)/(N g_d(y)\Lambda(y,x)\Gamma_i(x)),& y,x\text{ far},\\
 (2\sum_j w_{yj} M_j(x))^{-1},&\text{otherwise}.
 \end{cases}
} Set \(E=10^6\epsilon\delta^{-3}\). Then \FitDisplay{
 \begin{gathered}
  P_{yix}\le 5000\delta^{-3}/N,\qquad
  \sum_x P_{yix}=1\pm E\quad (w_{yi}=1),\\
  b_{yx}+b_{xy}=1\pm E,\qquad b_{yx}\ge\delta/20\quad(yx\in R),\\
  \sum_y P_{yix}\le 1-\delta/80+E.                             \qquad\text{(4)}
 \end{gathered}
} Indeed the far multiplier \(N P\) is at most \(500\delta^{-3}\) by (1), and the close case uses §2 item 2. Apply (I) divided by \(N\) with the corresponding scaled multipliers: in its three lines use respectively \(J_d/(g_d\Lambda\Gamma_i), J_d/(g_d\Lambda\Gamma_{i(d)}), J_d/(g_d\Lambda\Gamma_i)\) at the appropriate arguments. In the first and third lines use the far formula as a formal multiplier even on close arguments; the discrepancy for at most \(\epsilon N\) close labels costs at most \(5500\epsilon\delta^{-3}\) per test. The ideal row on a request is one. The ideal directed physical column on a far residual edge is \(\sum_d J_d(y,x)/(N^2\Lambda(y,x))\), which is at least \((n/N)S/5\) by (1); the two columns together give \(1-1/N\). Close columns give exactly \(1/2\) each. The ideal tip sum is \(B_i^*(x)/\Gamma_i(x)\le1-\delta/80\). These errors give (4) with room.

For a possible task \((y,i,x)\), meaning \(w_{yi}=1,\ yx\in R\), even if \(M_i(x)=0\), put \FitDisplay{
 W_{yix}=\sum_{\substack{j\ne i\\M_j(x)=1}}
                 \sum_{z\ne x}M_i(z)P_{yjz}.
} There are at least \(\delta^3N/(2\cdot10^4)\) eligible \(j\)'s with \(w_{yj}=1\) and \(j\) far from \(i\), by §2. For each, (3) and \(R\supset R^0\) give the inner sum at least \FitDisplay{
 \frac{1-2\epsilon/\lambda}{N}
       \sum_z \Gamma_i(z)J_d(y,z)/g_d(y)
        -500\delta^{-3}(2\epsilon+1/N)\ \ge\ \delta/100.
} Here we drop \(z=x\) and close labels, and \(d\) is the leaf at \(y\) of guest \(j\). In particular \FitDisplay{
                          W_{yix}\ge\delta^4 N/(3\cdot10^6).    \qquad\text{(5)}
}

\subsubsection{4. Accurate integral orientation}\label{src-local:Effective-S-terminal:accurate-integral-orientation}

Normalize each requested row to sum one to obtain \(\hat P\), with directed column sums \(B_{yx}\). By (4), each entry changes by a factor \(1\pm2E\), \(B_{yx}\ge\delta/21\), and \(B_{yx}+B_{xy}=1\pm3E\). The raw degree estimate and \(\Delta(R\setminus R^0)\) in §2 give \(\Delta(R)\le(2\lambda+21\epsilon)N\le2.1\delta N\).

\textbf{Repair physical edge loads in one transport.} Pair the excesses and deficits of the \emph{unoriented} edge totals \(B_{yx}+B_{xy}\) by a nonnegative real transport. The total excess equals the total deficit because the requested rows have sum one and their number is \(e(R)\). Each sending or receiving edge handles at most \(3E\).

To carry any mass from edge \(e\) to edge \(f\), fix one endpoint \(x\) of \(e\) and one endpoint \(y\) of \(f\). If \(x=y\), transfer directly between the two edges. Otherwise split the mass equally over common neighbors \(t\) of \(x,y\), excluding the other endpoints of \(e,f\); there are at least \(\chi^2N/3\) by §2 and the size assumption below. Each such portion travels through the distinct physical edges \FitDisplay{
             e,\quad \{x,t\},\quad \{t,y\},\quad f .
} A transfer between successive edges \(\{v,z\}\) and \(\{v,z'\}\) changes only assignments at their common tail \(v\): subtract the mass from tip \(z\) and add it to tip \(z'\), in equal shares over the requested rows at \(v\) allowing both distinct tips. There are at least \(\delta^4N/(8\cdot10^6)\) such rows by §2. Each request row is unchanged in sum. Each physical edge has net change exactly its desired change; the intermediate changes telescope even though the rows used for the incoming and outgoing transfers may differ.

For the load bound at a fixed directed incidence \(v\to z\), its physical edge can be a source or a destination for at most \(3E\) of mass. As a first intermediate edge it has at most two choices for the endpoint \(x\) of that role. For each choice the total source mass charged to \(x\) is at most \(3E\Delta(R)\), and each portion uses this particular intermediate edge with fraction at most \(3/(\chi^2N)\). The same bound applies to the second intermediate edge, charging to \(y\) and the target. Each such appearance contributes just once to a given directed incidence, since the two adjacent transfers at an intermediate edge have different tails. Therefore the total mass changing that incidence, before taking signs, is at most \FitDisplay{
   3E+\frac{36E\Delta(R)}{\chi^2N}<\frac{8\cdot10^7 E}{\delta}.
} An individual entry changes by at most this bound divided by the minimum number of shared rows, hence by at most \(6.4\cdot10^{20}\epsilon\delta^{-8}/N<\delta/(1500N)\). Make the transfers as a signed sum and use this bound on the \textbf{final} array; intermediate nonnegativity is not required. Original legal entries have \(P_{yix}\ge1/(11N)\) by (1) and the close formula, so the new \(p\) is positive on the same support and \(p=(1\pm\delta/100)P\). Its guest-tip totals are at most \(1-\delta/80+4E+\delta/1500\le1-\delta/100\).

Put \(r_{yx}=\sum_i p_{yix}\). We have \(r_{yx}+r_{xy}=1\) exactly by the edge repairs, and \(\sum_x r_{yx}=D_y\) exactly by the preserved request rows. The directed incidence bound gives \(r_{yx}\ge\delta/21-8\cdot10^7 E/\delta\ge\delta/30\). Thus orientation probabilities and corrected assignment weights are obtained in the same flow.

Round the probabilities \(r\) around cycles, exactly as follows. The subgraph of fractional edges has minimum nonzero degree at least two by the integral row sums. On a cycle vary all probabilities equally in cyclic order (reverse probabilities oppositely) until the first constraint binds at either end of the feasible interval. Choose the two ends with probabilities preserving the current means. At least one further edge is now integral. For any product of specified outgoing indicators at one vertex its conditional expectation cannot increase since at most two factors vary and their slopes are opposite if both vary. The same holds for the complements and for incoming indicators. Expanding the exponential as a product thus gives the independent Bernoulli upper-tail bound, and factoring out the exponential of the sum of all coefficients and using the complements gives its lower-tail counterpart: for nonnegative summands each bounded by \(B\), mean \(\mu\), threshold \(u>0\), failure probability is at most \(2\exp(-u^2/(2B(\mu+u)))\). The bound follows by the chord estimate for the independent Bernoulli exponential moment.

Take \FitDisplay{
  a=10^{-12}\delta^6,\quad h=a^2/100,\quad
  \xi=h/100=10^{-28}\delta^{12},\quad \rho=\delta/320 .
} For orientation \(y\to x\) use \(Q_{yix}=p_{yix}/r_{yx}\), with zero in the other direction. Thus \(Q\le2\cdot10^5\delta^{-4}/N\). Each physical token has total exactly one. By the incident-indicator bound, simultaneously all request sums are \(1\pm\xi/5\), guest-tip sums are at most \(1-\delta/100+\xi/5\), and (5) computed with \(Q\) is at least \(\delta^4 N/(4\cdot10^6)\). Use deviations \(\xi/10\) on the first two tests, and \(\xi N/10\) on the last. The last test groups summands by outgoing edge, with maximum \(2\) and total mean at most \(2N\).

\subsubsection{5. Short binary completion and the cutoff interface}\label{src-local:Effective-S-terminal:short-binary-completion-and-the-cutoff-interface}

Reserve each allowed slot independently with probability \(\rho\) and use weights \(Q/(1-\rho)\) on assignments surviving the reservation, making a hyperedge on request, physical edge and slot. A witness to \((y,i,x)\) is one of the alternatives in (5) for which both slots \((i,z),(j,x)\) are reserved while its own \((j,z)\) is not. Each assignment uses three distinct slot bits in this test. Thus the expected witness weight is at least \(\rho^2\delta^4 N/(4\cdot10^6)>2.4aN\). The sum of effects of changing individual bits is at most \(6N\) and each effect at most \(2\): sum weights \(Q/(1-\rho)\) over the three possible altered bits of each witness, using the previous physical-edge or request bound for the maximum. Hence the squared effects sum to at most \(12N\). With simultaneous positive probability all witnesses have weight at least \(2.2aN\), by bounded differences. Also the request and physical sums are \(1\pm\xi/2\) by the independent-slot bound at deviation \(\xi/5\), using maximum \(3\cdot10^5\delta^{-4}/N\), and the surviving slot sums are at most one by the guest-tip slack.

For the two probability arguments in §§4--5, there are fewer than \(N^5\) tests apiece for large \(N\); all individual failure bounds are at most \(2\exp(-\xi^2\delta^4N/10^{10})\). Both union bounds are less than \(1/2\) when \(N\ge10^{80}\delta^{-40}\), which also suffices for the \(1/N\) errors above.

Scale weights by \(1/(1+\xi)\). All token sums are at most one, request and physical token sums at least \(1-2\xi\), and every witness test has weight at least \(2aN\). A pair of tokens determines at most one assignment because requests are binary and the edge orientation fixed. Thus the pair sum is at most \(3\cdot10^5\delta^{-4}/N\).

Apply \emph{Matching with Tracked Potentials} with rank \(3\), size/test constant \(5\), and accuracy \(\xi\). As in \emph{Binary Leaf Completion}, count unmatched requests by host and guest, unused incoming physical edges by tip, and matched witnesses for each task by physical token. The first three counts are at most \(hN\) each, and each witness count is at least \(aN\). Indeed the first three tests have at most \(2N\) terms and each uncovered prediction is at most \(2\xi\). The \hyperref[src:Binary-terminal]{binary witness repair} now applies with the same \(h,a\), since \((3h+6\sqrt h)N+2<aN\). It pays every outstanding request and edge without any reused guest-tip slot.

For an explicit bound put \(X=1/\xi=10^{28}\delta^{-12}\ge10^{64}\). A sufficient \textbf{terminal-only} threshold is \FitDisplay{
 \boxed{\quad N\ge X^{12}=10^{336}\delta^{-144}.\quad}            \qquad\text{(7)}
}

Here is the substitution in \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} at \((B,C,\alpha)=(3,5,1/X)\); parameters in this paragraph refer to that lemma, not the present proof. It gives \(L_0=1250,L=18750,M=283435200\) and \FitDisplay{
 \begin{gathered}
 A\le1.1\log X,\quad X^{-1.21}\le\lambda=\beta\le X^{-1},
 \quad J\le X^{1.25},\quad F\le X^{2.2},\\
 r\ge X^{-2.5},\quad a_\star\le X^{.05},\quad
 V_0\le X^{3.46},\quad B_0\le X^{2.22},
 \quad \nu\ge X^{-2.32},\quad H_0\le X^5 .
 \end{gathered}
} For the \(F\) estimate, use \(A\le1.09\log X\), \(-\log s\le1.001\lambda\) and \(J\lambda\le A+\lambda\). The constant and logarithm comparisons hold already at \(X=10^{64}\), with positive powers dominating the logarithms thereafter. Thus the pair constant is at least \(X^{-10.8}\), and the lemma's order condition holds at (7). At \(N=X^{12}\), use \(3\cdot10^5\delta^{-4}\le X^{1/3}\) and \(\log N=12\log X\le X^{.06}\) to get \(3\cdot10^5\delta^{-4}\log N\le X^{-10.8}N\). This persists because \(N/\log N\) increases.

This is an interface with the \textbf{prior} bulk bounds, not an independent proof of them. The full S threshold takes their maximum as well. The weighted-request matching and its nested threshold tests are unnecessary here.


\subsection{Effective S at unchanged stock: whole-run terminal matching}\label{src:S-whole-run}
Keep the original S bulk estimates, raw graph and slots of \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} §§1--4, with \(\delta=10^{-41}\), \(\chi=10^{-44}\), \(\epsilon=10^{-354}\). This note changes \textbf{only the matching threshold inside the terminal S endgame}. In particular it still asks for the actual binary requests, exact residual graph, (I), (J), extra witness and prespecified-ball tests. It does not prove any of these from the order.

Apply the same exact edge-load transport, dependent orientation, independent reservation of the witness slots, and weight normalization of \emph{Quantitative Leaf Completion} §§3--5. In its notation the accuracy parameter is \FitDisplay{
      \mu=\xi=10^{-28}\delta^{12}=10^{-520},
      \quad a=10^{-12}\delta^6,\quad h=a^2/100=100\mu .
} Keep the same oriented request, physical and guest-tip slot tokens, three per assignment. Every pair determines at most one assignment, and the initial pair mass is at most \(3\cdot10^5\delta^{-4}/N
=3\cdot10^{169}/N\). Token sums are at most one, essential request and physical sums are at least \(1-2\mu\), and every reserved-slot witness test has initial weight at least \(2aN\). The tests, including the unused-request and unused-physical tests, are the original rank-three \(B=3,C=5\) tests with scale \(N\). Their coefficients, copies and values are unchanged. The orientation and witness reservation bounds there need only \(N\ge10^{80}\delta^{-40}=10^{1720}\).

We show that \(N\ge10^{2400}\) now suffices instead of \(10^{6240}\). Use the whole-run argument of \hyperref[src:Whole-paths]{Whole-Run Matching for Path Completion} §§2--4 with its general rank and test-constant formulas specialized as follows; no path-stock inequality is invoked.

\subsubsection{1. Entered rounds and one-token credits}\label{src-local:S-whole-run:entered-rounds-and-one-token-credits}

Write \(L_0=2C^{B+1}=1250\), and set \FitDisplay{
 A=1+\log(10^{10}(L_0+1)/\mu),\qquad
 \lambda=\mu/(10^{20}(A+1)),\quad
 s=1-\lambda(1+\lambda),\quad J=\lceil A/\lambda\rceil .
} Then \(A+1<1231\), \(\lambda/32>10^{-545}\), \(J<10^{548}\), and \(s^{-2J}<10^{1080}\), using \(-\log s\le1.01\lambda\) and \(J\lambda<A+1\). In round \(j\) the current weights are the surviving initial weights inflated by \(s^{-2j}\). Mark them independently at rate \(\lambda\); accept only isolated marks, remove all touched tokens, and supplement at each untouched token by an independent coin with the probability that makes its conditional survival marginal exactly \(s\). The extra coin exists before any failure: we enter a round only when the weighted degrees are at most \(1+\lambda/8\), so the no-mark probability is at least \(1-\lambda(1+\lambda/8)>s\). The actual active pair bound is deterministically \FitDisplay{
                           \bar b=10^{1250}/N
} in every round. The proof does not estimate this bound from accepted choices or condition their law on success.

Compute the next directed credit (or the degree) for a token \(u\) without requiring the survival of \(u\) itself. When it survives the auxiliary credit equals the actual next credit. For fixed \(|f|\le C\) at its incident assignments, the survival ratio argument in \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} gives drift at most \(4CB^2\lambda\bar b\) in an entered round. As in \emph{Whole-Run Matching for Path Completion}, a change to one bit affects this credit by at most \(2C\) times the sum of the active pairs at \(u\) through the mark's affected tokens. Thus the jump is at most \(2CB\bar b\), and the sum of probabilities times these change bounds is at most \(16CB\lambda\) from the incidence probability bound \(4\lambda\) per affected token. The conditional variance is at most \(32 C^2B^2\lambda\bar b\). Concatenate the Doob differences on all entered rounds including the first failed round, with zero increments after its end or loss of \(u\). On a surviving prefix the auxiliary increments telescope to the actual credit changes. No conditioning on survival is used to define the centered differences.

The total drift is \(<3\cdot10^5\bar b<\lambda/64\), the accumulated variance \(<10^7\bar b\), and the jump \(\le30\bar b\). At tolerance \(\lambda/32\) the Bernstein exponent is \(>N/10^{2348}\). A union over prefix lengths and degree and credit functions rules out a first failure; at the stated floor the exponent is already greater than \(10^{52}\). This establishes the same degree and credit windows required by the potential calculation.

\subsubsection{2. Whole-run potential and final active support}\label{src-local:S-whole-run:whole-run-potential-and-final-active-support}

Use the original potentials and per-term drift bound, with \(\beta=\lambda\) and credit error at most \(\lambda/8\). The drift over all entered rounds at scale \(N\) is at most \FitDisplay{
 M N (J\lambda)(\lambda+\lambda/8+\lambda+\bar b)<\mu N/10,
       \qquad M=100 B^3(3C+3)^{B+1}<3\cdot10^8 ,
} since \(\bar b<\lambda\) and \(\lambda=\mu/[10^{20}(A+1)]\).

In each test first expose the marks and coins meeting its at most \(BCN\) support tokens, then only the outside marks touching the provisional isolated edges from the first exposure. The sum of bit probabilities in these two exposures is bounded by \(4BC\lambda N\) and \(2B^2C\lambda N\), respectively. For the latter bound use disjointness of the provisional edges; their number is at most the number of support tokens, and the unexposed marks are still independent conditional on the first exposure. One bit's Lipschitz bound is \(L=L_0(B^2+2B)=18750\). The whole-run jump is at most \(L\), and the accumulated variance is at most \(150 L^2 (A+1)N<10^{14}N\). At tolerance \(\mu N/8\) the centered exponent exceeds \(N/10^{1060}\).

For the count \(Z_j\) of still-active support tokens use only the first exposure and the exact conditional mean \(\mathbb E_j Z_{j+1}=s Z_j\). Weight its centered differences by \(s^{J-1-j}\); on a successful run this telescopes to \(Z_J-s^J Z_0\). The same variance and jump bounds suffice at tolerance \(\mu N/(100 L_0)\), giving exponent \(>N/10^{1067}\). All these centered comparisons are zero after a first failed round and are unions over the same finite prelisted families as the original potential nibble. Their polynomial size, and \(J<N\), are paid at \(N\ge10^{2400}\); the exponential comparisons improve with \(N\). Thus \FitDisplay{
 L_0 Z_J\le L_0BCN e^{-A}+\mu N/100<\mu N/50 .
} Converting each remaining active outcome to uncovered costs at most this. Together drift, centered fluctuations and conversion give the desired error below \(\mu N\) for all original tests on the same matching.

Finally apply the \textbf{unchanged} deterministic witness repair of \hyperref[src:Binary-terminal]{Binary Leaf Completion}, as in \emph{Quantitative Leaf Completion} §5. The three unmatched counts are at most \(hN\) and the images of the witness tests at least \(aN\); \((3h+6\sqrt h)N+2<aN\) already holds at the new order. All observed witness slots were genuinely reserved; each remaining request and physical edge is paid exactly once, and no new guest slot can collide. Only the local S terminal matching size was lowered. \(\square\)


\subsection{Whole-run path matching and a shorter terminal-index size test}\label{src:Whole-paths}
Use the stocks, rounding, tolerances, and support parameters of \emph{Direct Path-size Comparison for Smaller Stocks}, with \(96\le t\le537\), \(u=t+17\), \(N=2n+1\), \(m=N-1\). Keep \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}, the order-four list of \emph{Carry Only the Index and Guest Tests That G Consumes}, \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement}, and the reservation, local vacancy and exact repair constructions of \emph{Smaller Path Scales by Sequential Backup and Relative Tests} (SP). The only changes below are the (TD-size) comparison and the use of an explicit whole-run matching analysis in the \textbf{two bounded path calls}. Neither the bulk nor \(B_*^{20}\) is included. We obtain the A--F nonbulk conditions at \FitDisplay{
                            m\ge10^{2500u}.                        \qquad\text{(WP)}
} For G keep its own threshold. If using \emph{Stage G at a Smaller Size by Local Vacancy Observations}, its threshold is also covered by (WP), under exactly that note's stated input. No new stock is asserted.

\subsubsection{1. Concentrate the D-terminal selection at its required accuracy}\label{src-local:Whole-paths:concentrate-the-d-terminal-selection-at-its-required-accuracy}

Use \(\zeta_D=(\sigma_{1,-}/10)^{40}\) and the same retained support comparisons in \emph{Direct Path-size Comparison for Smaller Stocks} §1. In particular each positive target used for the D finite error is at least \(2\zeta_D N\). In the tuned D proof replace \(N^{.9}\) by the allowed additive deviation \(\Gamma\zeta_D N\) \textbf{for the terminal-index selection only}, and replace (TD-size) by \FitDisplay{
      N\ \ge\ \left[\frac{10^{10}(D_{\rm path}+1)^4}
                           {\Gamma\zeta_D}\right]^3 .              \qquad\text{(W-D)}
} The permutation martingales of \emph{Embedding the Outer Segments} §2 have jump at most two at each of at most \(3k_D N\) exposures. Thus the failure over the already specified lists is at most \FitDisplay{
   2(4N)^{8k_D+20}\exp\bigl(-\Gamma^2\zeta_D^2N/(100k_D)\bigr)<1/10
} by (W-D). The frozen-row tests and the hypergeometric star counts fit the same estimate. Already fixed C data are held fixed during this experiment; \textbf{no} improvement of the preceding C random labeling, its pair-multiplicity transposition bounds, or (TA-size) is claimed.

Here are the finite-error uses of the replaced comparison. The preceding C changes affect at most \(O(D_{\rm path}\lceil\sqrt N\rceil)\) old status counts in any of the D tests. A change by one in the full versus active counting order produces additive error at most \(100(D_{\rm path}+k_D+1)\) after telescoping the retained positive products, all factors being in \([0,1]\); the change from \(\delta+10\lambda\) to \(F=\delta+10(\lambda-1/N)\) has the same bound. All these are below \(\Gamma\zeta_D N\) by (W-D). In the falling-factorial comparisons, the denominators are at least \(\min(\lambda_-/2,\delta_-^2/5)N\); \(\zeta_D\) is smaller than both positive fractions and \(O(k_D^2)\) numerator errors are negligible at relative \(\Gamma\). Likewise changes \(O(1/N)\) in the pressure denominator or the density drop cost less than \(\Gamma\) relatively: the vacancy denominator is at least \(\delta_- N/2\) and the D density drop is at least \(\lambda_-\sigma_{0,-}/2\), both with \(\zeta_D\) smaller than the associated fraction. Thus the relative index, star, and guest-pattern conclusions have the same ample allowance \(\eta_D=10^5(D_{\rm path}+1)k_D2^{2k_D}\Gamma\). The support counts, all exact quotas, and the relative pressure windows are unchanged. The comparison applies to the old equivalent status enumeration or to the later signed free-site expansion, whose monomials only require the same old free/status counts. It pays only finite comparison errors, not a weakening of their input tests.

Since \(\Gamma\ge10^{-18u}\) and \(\zeta_D\ge10^{-360u}\), (W-D) fits the scale (WP).

\subsubsection{2. Input hypergraph and matching parameters}\label{src-local:Whole-paths:input-hypergraph-and-matching-parameters}

After the SP reserved split in each call, the ordinary fractional law is normalized at the path tokens. The largest weight total at any token is one, and pair mass is at most \(4Q/m\); the exact pressure and vacancy comparisons before rounding are as in SP. Each candidate assignment is a hyperedge of rank at most 14, consisting of its path token, physical edges, and vacant guest slots. Use private padding to rank \(B=14\) if needed. The padded pair bound is unchanged: any pair involving a private token is bounded by the initial weight of its edge, and each edge has at least two original tokens. Degree bounds also extend to the private tokens.

For this matching use the tests after the level-set reductions in SP, including its auxiliary unmatched-path tests. They have at most \(Ct\) terms and \(BCt\) supported tokens at their scale \(t\), with \(C=260\). In this section \(t\) in a single-test formula denotes that test's scale, not the stock index. The matching tolerance is \(\mu=\mu_{\rm path}\) of SP. The local scales are at least \(\zeta'm\), with \(\zeta'\) the truncated support in SP. The ambient unmatched tests use scale \(m\). The test incidences and observed values obey PN's bounds. The number of tests and active credit functions is bounded by the same polynomial envelope of \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} (PN) with this \(B,C\).

Use PN's proposal and removal algorithm and its same initial test potentials, but not its per-round sufficient pair threshold. Put \FitDisplay{
 L_0=2C^{B+1},\quad
 A=1+\log(10^{10}(L_0+1)/\mu),\quad
 \lambda=\frac{\mu}{10^{100}(A+1)},\quad
 s_{\rm PN}=1-\lambda(1+\lambda),\quad J=\lceil A/\lambda\rceil .
} In round \(j\), the weight of each active edge is its initial weight times \(s_{\rm PN}^{-(B-1)j}\). Mark each independently with probability \(\lambda\) times its current weight, accept isolated marks, remove all touched tokens, and use the additional independent removal coin at untouched tokens to make their survival probability exactly \(s_{\rm PN}\). This coin exists if their current weighted degree is at most \(1+\lambda/8\), as the probability of no incident mark is then at least \(1-\lambda(1+\lambda/8)\). We will stop if this or the same active credit bound first fails.

From \emph{Direct Path-size Comparison for Smaller Stocks} §2 we have \(\mu\ge10^{-153u}\), \(Q\le10^{41u}\), and \(\zeta'\ge10^{-379u}\). The displayed choices give \FitDisplay{
 A/\log 10\le155u,\qquad \lambda\ge10^{-155u},\qquad
 J\le10^{156u},\qquad F=s_{\rm PN}^{-13J}\le10^{2040u}.
} For the last inequality use \(-\log s_{\rm PN}\le1.01\lambda\) and \(J\lambda\le A+1\). In particular every active pair mass is deterministically at most \FitDisplay{
               \bar b=4QF/m\le10^{2082u}/m,                     \qquad\text{(W-Pair)}
} by restriction to live edges and the maximal inflation. The per-step inflation is at most two.

\subsubsection{3. Whole-run active-degree and credit bounds}\label{src-local:Whole-paths:whole-run-active-degree-and-credit-bounds}

Enter a round only before any failure, and consider a token \(v\) still active. For a fixed function of its incident assignments (including the degree function one) compute the next one-token weighted sum \textbf{ignoring the removal of \(v\) itself}. On a history where \(v\) survives this equals the actual next sum. PN's joint-survival computation gives absolute drift at most \(4CB^2\lambda\bar b\) in an entered round. A single mark or extra coin changes this auxiliary sum by at most twice \(C\) times the sum of the current \((v,x)\) pair masses over its affected tokens \(x\ne v\), hence by at most \(2CB\bar b\). Using \(4\lambda\) for the sum of mark and coin probabilities touching any such \(x\), the sum of bit probabilities times change bounds is at most \(16CB\lambda\); the variance proxy is therefore at most \(32C^2B^2\lambda\bar b\).

Concatenate the centered Doob differences over all entered rounds, including the whole first failed round and using zeros after its end or after \(v\) ceases to be active. The entry indicators are predictable. A prefix ending where \(v\) is still active is exactly a prefix of its actual weighted sums. By (W-Pair) the total drift is below \(\lambda/64\), the variance sum at most \(10^{15}\bar b\), and the largest jump at most \(10^4\bar b\). At tolerance \(\lambda/32\) the martingale Bernstein exponent exceeds \(m/10^{2395u}\), using \(\lambda/32\ge10^{-156u}\). This exceeds \(1000\log m\) at (WP) and all larger orders. The union over all token-credit functions and round ends succeeds with failure below \(m^{-10}\). It excludes a first failure of the continued active-degree and credit bounds; a token that is lost needs no later degree or credit property. Neither the drift argument nor the union conditions on its surviving to the end.

\subsubsection{4. Local test potentials over the whole run}\label{src-local:Whole-paths:local-test-potentials-over-the-whole-run}

Retain PN's initial potentials and its per-term drift estimate. With the current pair bound \(\bar b\), the error parameters for that calculation are \(\beta=\lambda,\xi=\lambda/8\). At a given test scale \(t\) the absolute drift over the whole run is at most \FitDisplay{
  M_{\rm PN}\,t(J\lambda)(\lambda+\lambda/8+\lambda+\bar b)
       <\mu t/10,
} since \(M_{\rm PN}=100B^3(3C+3)^{B+1}<10^{60}\), \(\bar b<\lambda\) at (WP), and \(J\lambda\le A+1\).

In the two-stage exposure for this test use the actual bit probabilities. The support has at most \(BCt\) tokens, so the marks and coins incident with that support have probability sum at most \(4BC\lambda t\). The provisional isolated matching edges are disjoint and each meets that support, so the remaining marks touching their tokens have conditional sum at most \(2B^2C\lambda t\). In PN's notation, the unchanged per-bit Lipschitz bound \(L_0(B^2+2B)\) is below \(10^{41}\). Concatenating the two conditional Doob comparisons across the entered rounds gives variance sum at most \(10^{100}t\), since \(J\lambda\le A+1<10^6\). Centered increments are zero in rounds not entered, as above. At tolerance \(\mu t/8\) the Bernstein exponent is at least \(\mu^2t/10^{105}\).

For the final still-active support count use an analogous comparison with just the first exposure. If \(Z_j\) is the size of the active support at entry, then \(\mathbb E_j Z_{j+1}=s_{\rm PN}Z_j\). Weight the centered differences of round \(j\) by \(s_{\rm PN}^{J-1-j}\), so on a successful run they telescope to \(Z_J-s_{\rm PN}^J Z_0\). These weights are in \([0,1]\); the variance and jump bounds just proved still apply. Thus at tolerance \(\mu t/(100L_0)\) the Bernstein exponent is at least \(\mu^2t/10^{185}\). Both test exponents exceed \(m/10^{690u}\) since \(t\ge\zeta'm,\ \mu\ge10^{-153u}\). They beat the polynomial test and round count at (WP). On simultaneous success, \FitDisplay{
 L_0 Z_J\le L_0 BCt\,e^{-A}+\mu t/100<\mu t/50.
} Converting the remaining active potentials to their uncovered outcomes costs at most this quantity. The drift, centered fluctuation and conversion together cost less than \(\mu t\), which gives exactly SP's input for its local vacancy tests and deterministic missing-path caps. There is a single matching for all the tests. Continue with SP's unchanged conditional legal repairs, integer demands, and exact edge and site protections.

\subsubsection{5. Final comparison}\label{src-local:Whole-paths:final-comparison}

The reserve concentration, level-set truncation, repeated-token and repair-union checks of SP and \emph{Direct Path-size Comparison for Smaller Stocks} still hold: their exponents use \(\sigma\ge10^{-18u},\tau\ge10^{-4u},\zeta'\ge10^{-379u},Q\le10^{41u}\), and \(m\ge10^{2500u}\). In particular the discarded supports and restored terms still fit the same relative allowance; no small coefficient is divided out. The unchanged checks (TA-size), (RP-size), (CF), (F1), and the rounding inequalities of \emph{Direct Path-size Comparison for Smaller Stocks} fit (WP). The exact path matching, quota and parity conclusions, and F output, are therefore the same. For G, (LG) in \emph{Stage G at a Smaller Size by Local Vacancy Observations} is available since \(10^{-2u}\le s\le10^{-100}\) for this stock family and its threshold is at most \(10^{741u}\). If using older G instead, check its larger size separately. The \(B_*^{20}\) input and ordinary bulk conditions were not used to bound the two later path-matchings here. \(\square\)


\section{Prescribed bare-path completion and quantitative interfaces}

\subsection{P: pack a family with many long bare paths}\label{src:Path-case}
\textbf{Claim.} Fix \(\theta>0\). For all sufficiently large \(N=2n+1\), any finite family of trees of at most \(n\) edges each and at most \(nN\) edges in total packs into \(K_N\), provided the family contains at least \(\theta nN\) bare 17-edge paths, vertex-disjoint within each guest. A bare path has degree two at each of its internal vertices in its own tree. The other trees are arbitrary. This condition is weaker than the \emph{stock lemma}, which counts only paths whose endpoints also have degree two. The construction covers every edge when the total is \(nN\).

This is the P branch of the \emph{joined argument}. Its lettered packing stages A--G are not the three alternative branches C, S and P. The \emph{numerical proof index} tracks the compatible constant choices for the joined argument. For any fixed positive P stock the same order of choices works, shrinking \(\theta\) if necessary. Read the mathematics below and the linked lemmas without starting from its numerical substitution.

\subsubsection{1. Produce a genuine terminal reserve}\label{src-local:Path-case:produce-a-genuine-terminal-reserve}

Pad to exact edge total, batch by joining at leaves, and crop buffered paths as in \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} §1. The padding and batching are undone by restriction. The original 17-edge paths supply central 13-edge paths untouched by a leaf merger. A crop leaves both endpoints already in the guest; it removes only its interiors. Keeping the collars makes each retained endpoint an ordinary atom leaf with an ordinary parent. Separately reserve at most two real pendant leaves per parity guest, keeping their actual parents. These two classes of guests are disjoint.

Use the \hyperref[src:Atom-bulk]{shared atom construction}, with the P law and allocation in \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} §§2--4. A uniform last transition at each designated endpoint makes marked tests possible, but it changes the earlier ordinary edge density. The tilt restores the combined density to \(r(y,z)-p\), where \(p\) is the density earmarked for the paths. Independently protect raw physical edges and raw guest slots before ordinary placement. Use the \hyperref[src:Bulk-integration]{quantitative bulk integration} for the baseline inputs and the \emph{bulk replacement} in \CalRef{8}, with the \emph{realized-layer refinement} in \CalRef{10}; both supply the reserve and marked estimates needed below. \hyperref[src:Path-AB]{Reserve and Parity Correction} §§2--4 trims the masks and gives the exact A-state below. An arbitrary remainder of the same size would not suffice.

\subsubsection{2. The prescribed-path interface}\label{src-local:Path-case:the-prescribed-path-interface}

The rows \(J=J_0\dot\cup J_1\dot\cup J_2\) have fixed ordered path requests; the unordered endpoint pairs in each row form a matching. Put \(A_i\) for the union of their endpoint labels, \(C_i\supseteq A_i\) for the row's forbidden set, and \(h_j=|A_i|/N\) for a row \(i\in J_j\). Each forbidden set contains \textbf{all} sites of the earlier embedding in that row; it can also forbid unoccupied sites. Here ``free'' means outside the maintained forbidden set, not just physically unoccupied in that guest. The path interiors must be distinct within the whole row and avoid \(C_i\), even though labels may be reused across different guests. Use integer quotas, with the rounded fractions of the later-stage parameter choices.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Group
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Rows
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Requests per row
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Edges per request
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Free fraction \(u_j\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(J_0\) & \(\sigma_0N\) & \(\lambda N\) & 11 & \(\delta+10\lambda\) \\
\(J_1\) & \(\sigma_1N\) & \(\sigma_1N\) & 11 & \(\delta+10\sigma_1\) \\
\(J_2\) & \((\lambda-\sigma_0-\sigma_1)N\) & \(\lambda N\) & 7 & \(\delta+6\lambda\) \\
\end{longtable}

Here \(h_j\) is respectively \(2\lambda,2\sigma_1,2\lambda\). For real parity leaves also use rows \(K\) disjoint from \(J\). In row \(i\in K\) there are \(k_i\) leaves and \(|C_i|=(1-\delta)N-k_i\), including every parent label. The earlier map sends distinct parent vertices to distinct labels within their guest. Several leaves may have the same parent. Let \(m_{ix}\) count requests with parent at \(x\), zero at other labels. Put \(W=\sum_{i\in K}k_i\); if parity has already been supplied and no such rows are used, set \(K=\varnothing,W=0\).

The residual graph \(R\) of the partial packing has the exact edge budget \FitDisplay{
 P=N^2\big[11\lambda\sigma_0+11\sigma_1^2+
                      7\lambda(\lambda-\sigma_0-\sigma_1)\big],\qquad
 e(R)=P+W .
} Write \(q=e(R)/\binom N2\) for the density including parity leaves and \(p=P/\binom N2\) for the density after their payment. Write \(u_i=1-|C_i|/N\) for any row. The following are the \textbf{full five A tests}, with relative error \(\eta=\gamma_A/10\) in tests 1--4; if \(S=\varnothing\), its common neighborhood in test 1 is all \(N\) labels.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(|S|\le 2D\) host labels and \(|T|\le D\) rows from the \textbf{mixed union} \(J\cup K\), the common neighbors of \(S\) in \(R\) outside all \(C_i\), \(i\in T\), number \FitDisplay{
      (1\pm\eta)q^{|S|}N\prod_{i\in T}u_i .
  }
\item
  For disjoint \(S_1,S_2\) of at most \(D\) labels each, the number of rows in \(J_j\) in which \(S_1\) is entirely free and \(S_2\) entirely forbidden is \FitDisplay{
      (1\pm\eta)|J_j|u_j^{|S_1|}(1-u_j)^{|S_2|}.
  } This is a test on arbitrary label sets before the host is paired.
\item
  For \(i\in J\) and \(v\notin C_i\), the number of neighbors of \(v\) in \(A_i\) is \((1\pm\eta)q|A_i|\).
\item
  For \(v\notin B\) the number of rows in \(J_j\) with \(v\in A_i\) and every label of \(B\) free is \((1\pm\eta)|J_j|h_ju_j^{|B|}\). Use \(|B|=0,1\) in all groups, also \(|B|=2\) in \(J_0\).
\item
  Each unordered label pair occurs in at most \(N^{0.3}\) requests \textbf{in total} over the path rows.
\end{enumerate}

The \emph{current numerical version} uses \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests} with \(l=4,D=8\): in test 1 retain \(|S|+|T|\le4\), still allowing mixed rows; in test 3 retain only \(J_0,J_2\). Tests 2, 4 and 5 remain on the displayed domains. The direct C--G proof carries this restriction, not an implication to the unabridged external extension theorem.

Write \(\mathrm{PathTerm}(v)=|\{i\in J:v\in A_i\}|\). Rowwise injectivity makes this the count of unfinished endpoint occurrences at \(v\), not the number of different labels in other guests. A path-only remainder must satisfy \(\deg_R(v)\equiv\mathrm{PathTerm}(v)\pmod2\).

\subsubsection{3. From the A-state to an exact extension}\label{src-local:Path-case:from-the-a-state-to-an-exact-extension}

In this branch the parity rows are real, with \(k_i\le2\) and \(W=(1+\delta)N\). The bulk exposure controls parent load and supplies feasible parents in nearly all the required proportions; the exact inequalities for the direct parity assignment are in \hyperref[src:Path-AB]{Reserve and Parity Correction} §§4--5. Its Hall assignment and paired repairs give the same path requests and masks, a graph \(H_B\) of exactly \(P\) edges, the parity equality, the bounded per-site deletion and the mixed-neighbor test B.v on path rows at density \(p\). Keep the original A endpoint tests as well. All real guest exteriors remain fixed.

\textbf{The direct chain does not need an auxiliary earlier packing.} Its C lemma routes paths in \(H_B\) from the specified pairs, consulting only its mask and edge tests and the original A data. The later stages continue those actual requests. The earlier external extension argument constructs virtual guests to meet a different theorem's premises; the direct construction below has no such premise. In particular, for a path-only input satisfying the five tests and parity in §2, take \(R=H_A=H_B\) and enter the same suffix directly whenever its explicit parameter bounds hold. Then the retained test 1 supplies B.v at the unchanged density and the deletion bound is zero.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Input to audit
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact change
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hyperref[src:Stage-C]{C: label the active host} & B's parity and mixed-neighbor counts, A's mask/endpoint spread and pair cap & Pay all unused edges at a special host \(o\), then all same-index crossings in the paired host. Complete exactly one \(J_0\) request per row; other losses are counted by guest. \\
\hyperref[src:Stage-D]{D: fix terminal pairs} & The paired tests and both C.v counts, including the actual available index sets & Choose a distinct free pair for every surviving \(J_0\) request in its guest. Pay its two four-edge outer pieces using \hyperref[src:Path-PN]{Matching for Prescribed Paths}; the remaining three edges now have those paired endpoints. \\
\hyperref[src:Stage-E]{E: fix the three edge counts} & D's setup, surviving requests, anchor parity and no same-index crossing & Choose seven-edge side patterns with exact counts, then pay \(J_2\) using \hyperref[src:Path-PN]{Matching for Prescribed Paths}. \\
\hyperref[src:Stage-F]{F: fix per-site degrees}, with \hyperref[src:Crossing-F]{crossing corrections} in the current version & E's exact counts and spread & Pay \(J_1\); impose exactly \(\deg_{\rm same}(v)-\deg_{\rm cross}(v)=t(v)\), where \(t(v)\) counts still-pending \(J_0\) anchors at \(v\). Preserve the required index and guest tests. \\
\hyperref[src:Smooth-G]{G: spend the rest} in the current version, using the \hyperref[src:Effective-G]{chest translation} and (S1) & F's three exact counts, degree equalities and joint tests & Map the remainder to a six-color chest; decompose the physical colors into triangles and assign a guest to each triangle. Each pending request is used once. \\
\end{longtable}

After C the membership tests are on the active \(N-1\) sites. Keep the full embedding record, the full forbidden sets and full order \(N\) for exact budgets. Dropping \(o\) from a forbidden set for testing changes no active decision; a new interior cannot occupy \(o\) because every new vertex needs a fresh edge and none remains there. The normalized tests account for the difference of one in the order. They never replace a count of free pairs by the product of two measured marginals.

For the exact edge count, put \(B_0=\sigma_0(\lambda-1/N)N^2\), the number of \(J_0\) requests surviving C, and let \(r_1,r_2\) be the actual surviving \(J_1,J_2\) counts. The edge budgets after B, C, D, E, F and G are, respectively, \FitDisplay{
 P,\quad 11B_0+11r_1+7r_2,\quad 3B_0+11r_1+7r_2,\quad
 3B_0+11r_1,\quad 3B_0,\quad 0.
} If \(r_1=j_{--}+j_{++}+j_{-+}\) is split by endpoint types, the counts after E of minus, plus and crossing edges are \(B_0+3r_1-j_{--}\), \(B_0+3r_1-j_{++}\), \(B_0+6r_1-j_{-+}\). F leaves exactly \(B_0\) in each block. These are integer identities, not error estimates.

\hyperref[src:Smooth-G]{Preservation of Triangle Projection Estimates} uses the chest translation, its adapted physical triangle engine, and sequential guest matching with controlled deletion. Earlier G versions used a separate \hyperref[src:Fourth-role]{fourth-role nibble and repair}. A selected diamond with indices \(x,y,z\) and guest \(s\) pays the path \(-z,-x,+y,+z\) in that guest. The three physical colors are covered exactly. The terminal color selects a unique actual path, and the two availability colors prevent repeating either kind of internal site in a guest. A degree balance or triangle decomposition alone would not guarantee this last condition.

All new labels avoid the previous image in their guest and each physical edge is used at most once. The exact budget leaves no edge unpaid. Undo the reversible preparation of §1. This proves the P claim under the displayed compatible parameters of the linked stages.

Choose tolerances backwards from the terminal step and extend
the actual guest maps forwards. The quantitative ranges are supplied
by the finite-window and large-order calibrations in
Appendices~\ref{src:Lower56} and~\ref{src:Lower34}.
The direct terminal chest does not invoke an external
design threshold.


\subsection{Crop the paths and tilt the shared atom law}\label{src:Path-tilt}
\textbf{Output.} These are the changes to the \hyperref[src:Atom-bulk]{shared atom construction} that produce the raw reserve for \hyperref[src:Path-case]{Case P}: real parity parents and cropped anchored paths, the adjusted transition law, independent raw protections, and marked tests (P2)--(P3). We use the shared construction and estimates of \emph{Shared Partial Embedding} §§1--7, not the distinct-leaf-parent completion. For the shared adaptive estimates see \hyperref[src:Exposure-and-errors]{Exposure and Qualified Errors}; for explicit compatible margins see \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates}. \hyperref[src:Path-AB]{Reserve and Parity Correction} verifies the final spread and pays the real parity leaves.

\subsubsection{1. Supply, endpoints and real parity leaves}\label{src-local:Path-tilt:supply-endpoints-and-real-parity-leaves}

Start with the P stock of \hyperref[src:Path-case]{Case P}, reducing \(\theta\) to at most \(.01\) if necessary. Pad to equality with ordinary paths, discard trivial guests and batch as in \emph{Shared Partial Embedding} §1. A merger at leaves does not meet the internal positions of a marked path. In each batch the central 13-edge subpaths therefore remain vertex-disjoint even if some original paths share an extreme vertex after the merger. There are at most \(2N\) merged guests and at least \(N-1\) have at least two edges: the budget is \(nN\), each guest has at most \(n\) edges, and at most one is a singleton edge.

The central 13-edge subpaths retain at least \(\theta nN\ge\theta N^2/3\) distinct marks. The original extreme vertices are not needed in this count. Guests with fewer than \(\theta N/12\) marks account for at most \(\theta N^2/6\). Every guest has at most \(N\) marks, so at least \(\theta N/6\) guests qualify for the pool; reserve \(2\lambda N\) of them. The central 13 edges of each marked path have no hub endpoint, so the non-pin fraction \(S\) in \emph{Joint Laws for Pins and Ordinary Vertices} is at least \(\theta\). Use this lower bound, not the much smaller path-stage \(\delta\), to choose the kernel margin. The rounding intervals and parameter requirements are in \hyperref[src:Path-AB]{Reserve and Parity Correction} §1 and the \emph{path ledger}.

Outside the pool there are at least \(N-1-2\lambda N\) guests with at least two edges, each with at least two leaves. This supplies \(2(N-1-2\lambda N)\ge(1+\delta)N\) leaf positions by the displayed hierarchy and size conditions. Since \(\delta N\) is integral, choose exactly \((1+\delta)N\) actual leaves there, at most two per guest, using no other parity guests. Call the resulting group of guests \(F\) (called \(K\) in the path interface). Put these \textbf{parents}, not necessarily distinct in one guest, into the old skeleton and withhold the leaves. One can do this during the construction in \emph{Shared Partial Embedding} §1: use the designated parents as up to two extra old marks, adjoining them to the minimal connecting subtree before subdividing its segments. Include all hubs as before, choosing the degree threshold in the original tree before the removal of at most two leaves. This replaces \(|H_i|\) by \(|H_i|+2\) in the size bound on the old skeleton; its extra \(O(K^2T_i)=o(N)\) cost is covered by the shared bulk bounds. If a parent is a hub, withhold its selected leaves also from its pin count. The distinguished parents do not become artificial hubs. They are all embedded in the old skeleton, which has polylogarithmic multiplicity per host. Consequently the total number of withheld leaf incidences at any host is polylogarithmic.

In the remaining trees take the anchor and atom decomposition of \emph{Shared Partial Embedding} §1. Select the actual \(J_0,J_1,J_2\) among the pool \textbf{after} placing the hubs; exclude exceptional guests from these groups. Only polylogarithmically many guests are exceptional. In any chosen guest discard marked paths whose central 13-edge subpath meets an anchor or skeleton vertex. The central subpaths cannot meet a free pin: a pin there would have a neighboring hub among the internal degree-two positions of the original path. In the quantitative construction at most \(R_*\) guests are exceptional, and in a remaining row at most \(R_*+\eta N<\theta N/50\) marks are spoiled by the skeleton or new anchors, where \(R_*\) is the incidence cap and \(\eta\) the atom separation parameter. Thus the pool still supplies \(\lambda N\) rows, each with at least \(\lambda N\) usable paths.

Use exactly the groups and path quotas in the \hyperref[src:Path-case]{prescribed-path interface}. Take the middle \(\ell=11\) or \(\ell=7\) edges of the corresponding length-17 paths as unfinished paths, removing their \textbf{interior} vertices, not endpoints. Each such endpoint has precisely one remaining neighbor, an ordinary atom position, not an anchor. All these endpoints are distinct in their guest. Split the old atoms at the removed intervals into their connected pieces and recompute their primary and secondary incidences as in \emph{Shared Partial Embedding}. No piece has gained any attachments. The anchor link forest may split, which is harmless: each new component has no more old anchors than before, and only components still containing two old anchors require an exceptional meeting anchor. An unattached atom carrying a designated endpoint can be rooted at its ordinary neighbor (or another nondesignated position); this works for multiple endpoints since each mandated endpoint has an ordinary nondesignated neighbor. Indeed the two exterior neighbors in question also lie inside the central 13-edge subpath, and subpaths are disjoint. No designated endpoint is on a primary or secondary edge. The two endpoints of a single unfinished path now belong to different connected components since the original guest is a tree.

\subsubsection{2. An exact global tilt}\label{src-local:Path-tilt:an-exact-global-tilt}

Use the following fractions, normalized by nN rather than N²: * p is the total \textbf{edge} count of unfinished paths divided by nN, excluding the O(N) individual parity leaves; * e is the number of their endpoints divided by nN. Each endpoint has one incoming ordinary edge in the rooted atom; * m=S−p−e.

Thus p,e=O(λ²) and p is bounded below by a positive constant in the hierarchy. In particular m≥S/2. The small structural cost of skeleton edges, direct links, secondary edges and parity leaves makes the actual number of ordinary edges \textbf{other than the endpoint edges} equal to \((m+O(\eta)+o(1))nN\). These errors do not enter the ideal identity below.

Let \(J^*=r/S\), \(\Theta(y)=N^{-1}\sum_z J^*(y,z)\). For each designated endpoint incoming edge d, the \textbf{parent} has a pre-tilt ideal density \(P_d=O_g\) or \(L_g\) according to its ordinary position and source. Put \FitDisplay{
 B(y)=\frac{\sum_d(P_d(y)-1)}{2nN},\qquad
 e_L=\frac{\#\{d:P_d\text{ has role }L\}}{nN},
 \qquad
 k(y)=\frac{(p+e)(\Theta(y)-1)-B(y)}{m+e_L}.
} Both B and k have mean zero. Define the symmetric function \FitDisplay{
 D(y,z)=\frac{(p+e)(J^*(y,z)-1)-B(y)-B(z)-e_L(k(y)+k(z))}{m}.
} Its row mean is k(y), directly from the definition. Replace the ordinary transition joint laws by \FitDisplay{
             J'_g(y,z)=J_g(y,z)+D(y,z)-k(y)+k(z).
} Their row means are still \(O_g(y)\), so the existing anchor law is unchanged. Their column means are \(L'_g(z)=L_g(z)+2k(z)\). Their symmetrization is \(J^*+D\). These changes have size \(O_\theta(p+e)\), and hence preserve all required strict positive margins for sufficiently small λ. Alternate the new laws along the rooted atoms just as in \emph{Shared Partial Embedding} §2. At the last step into a designated endpoint instead choose the independent uniform law \(1/N\), with no children to consider. Its parent density is P\_d if of role O and \(P_d+2k\) otherwise. Thus the \textbf{combined} ordinary physical density, including both orientations and all endpoint edges, is \FitDisplay{
 m(J^*+D)+e+B(y)+B(z)+e_L(k(y)+k(z))
       =S J^*(y,z)-p=r(y,z)-p.                               \qquad\text{(P1)}
} The correction uses the \textbf{orientation of the parent role}, not its actual image. The roles, chosen after cropping but before any raw color is exposed, are deterministic given the hub placements. Use the formal full-domain arrays in the ideal identity; at exceptional guests restrict and renormalize precisely as in \emph{Shared Partial Embedding} §2. These are not path guests. Their number is polylogarithmic, and an edge's prescribed two-image probability is \(O_\theta(N^{-2})\) under the ideal bounded-density transitions. They therefore contribute \(o(1)\) to each normalized edge count and \(o(N)\) to each ideal host degree. The endpoint correction is important: replacing the last transitions by uniform ones without recompensating their parents would generally fail. As before O(η)+o(1) aggregate errors are allowed in (P1).

\subsubsection{3. The reserve and its marks}\label{src-local:Path-tilt:the-reserve-and-its-marks}

Fix the physical slack \(a>0\) after the path-stage tolerances as in \emph{Reserve and Parity Correction}. Choose the later atom errors small enough in terms of \(a\). Use a uniform physical terminal color Q of probability p−2a, sampled independently over unordered physical pairs. Mark an independent half of Q as immutable. At guests i in the three J groups or F take a uniform protected slot color Z\_i with probability \FitDisplay{
       u_i+a,\qquad
       u_i=\begin{cases}
       \delta+10\lambda&i\in J_0,\\
       \delta+10\sigma_1&i\in J_1,\\
       \delta+6\lambda&i\in J_2,\\
       \delta+k_i/N&i\in F ,
       \end{cases}
} where k\_i=1 or 2 is its number of withheld parity leaves. Use independent bits per slot and independent of Q. Neither Q nor Z is available to the preceding assignments. Always exclude occupied skeleton sites and existing skeleton edges from these raw colors, and in Z also exclude the Q-incidence-graph neighborhood of the guest required by Atoms (the incidence graph is denoted \(\mathcal Q\), not the edge reserve Q). Such exclusions change only \(N^{o(1)}\) entries per row and column, since incidence balls are subpolynomial. At F the actual parents are now outside Z\_i. In dealing with the polylogarithmically many exceptional guests also exclude any forbidden exceptional hosts, at the same cost. This exclusion is needed only where a guest has exceptional-source restrictions.

As in the atom allocation, use normal edge density \(r(y,z)-p+a\) on good pairs, relative to the law (P1), with the unused small capacity reserved for auxiliary colors; use normal site density \(F_i(y)+\kappa/20\), with F\_i summing the new ordinary position probabilities. Leave room for the requested small other colors. The slot slack permitting this follows from the margin below two on the location densities and the n+1 vertex bound, choosing δ sufficiently small. A precise use of independent protected colors is to draw Q and Z first, scale the pin-matching base weights at surviving physical and slot resources by the inverse survival probabilities as in \emph{Joint Laws for Pins and Ordinary Vertices} §4, and allocate other colors conditionally on unused resources to attain their unconditional target intensities. Precisely, if \(v_f\) is the vacancy intensity of \emph{Shared Partial Embedding} §3 (ignoring its \(o(1)\) rounding error) and \(\rho_f\) the raw protection probability, divide the desired other intensities by \(v_f-\rho_f\) on the vacant unprotected resources. This is an \textbf{unconditional} denominator, not the vacancy probability conditional on all raw bits. For guests outside the terminal groups use no extra slot protection, or a tiny common dummy probability. Keep the raw protection independent even at inadmissible pairs, using there only its exclusion from ordinary use. If aggregate normals need extra tiny slack, use the same charge bounds as in \emph{Shared Partial Embedding} and take its structural error η much smaller than a. All tests below for Q or Z may employ the raw Bernoulli colors before deterministic exclusions.

\subsubsection{4. Transferring the atom estimates and testing endpoints}\label{src-local:Path-tilt:transferring-the-atom-estimates-and-testing-endpoints}

Choose the color probability \(\sigma\ll a,\kappa\) for secondary, direct, backup and shadow resources, then \(\zeta\ll\sigma\), \(\eta\ll\zeta\), \(K\) as in \emph{Shared Partial Embedding} §1, and the matching error \(\nu\) after these. Use \emph{Shared Partial Embedding}'s precision convention with the path hierarchy fixed first: errors in §§4--6 there, in normalized units, are bounded by a constant depending only on the fixed path and color parameters times \(\sqrt\zeta+\eta/\zeta\), plus \(o(1)\). They can therefore be made smaller than any fixed multiple of a. The constants in one-, two- and three-position estimates before the choice of \(\nu\) stay independent of K. For this paragraph \(D\) in (P1) is the tilt, not the direct-edge tag in \emph{Shared Partial Embedding}.

Here are the changes when applying Atoms:

\begin{itemize}
\tightlist
\item
  \textbf{Exposures and anchors (§§3--4a there).} The minimum free pin count, polylogarithmic skeleton bounds and link degree estimates are unchanged by §1 above. Put independent protection bits of the indicated probabilities on \textbf{all} resources used in the pin matching. For a surviving entry joining f to g, multiply the base weight by \((1+\eta)/((1-\rho_f)(1-\rho_g))\). The base loads have a uniform margin from one, and \(\max\rho_f\le \delta+10\lambda+2a+O(1/N)\) for large N; take δ small enough compared with that margin. Thus even before rounding and for every protection outcome the weighted pin degrees are at most one. The merge proof is unaffected: the averaged entry intensity is \((1+\eta)A_{hy}\) up to relative \(o(1)\), and the conditional intensity still uses just its endpoint bits. On an admissible physical pair we have \(v_f\ge r-O_\theta(\eta)-o(1)\), whereas Q, normal and the three auxiliary colors total \(r-a+3\sigma\). On admissible slots the corresponding bound is \(v_f\ge1-\sum_{h\in i}A_{hy}-O(\eta)\); the sum \(\sum_{h\in i}A_{hy}+F_i(y)\le1-\kappa/3\) follows from the marginal gap and the combined number of positions at most \(n+1\), decreasing κ if necessary. This leaves room for \(Z_i\), the normal slack and both auxiliary colors by our choices. Consequently the tag averaging argument in §3a there works verbatim (the normalized tags are still bounded as stipulated), and the actual pin injections, anchor trials, exceptional meeting estimates and adaptive small-set controls use the same \(O_g\) as before. No changes to the kernel in (P1) affect these placements.
\item
  \textbf{Ordinary assignments (§§5--6 there).} The new conditional joint laws are tree-indexed laws with bounded point densities, the same primary marginals, and the same count of physical and slot tags per fixed set of positions. The exceptional bound, link budget, separation, and averaging over primary names in (C)--(F) there use these properties, not the common edge symmetrization. The averaged joint on any ordinary edge is now its own oriented kernel. Specifically, before the normal edge tag is multiplied in, combine the two orientations and sum the ideal pair probabilities over all ordinary edges: on the \(m nN+O(\eta nN)+o(N^2)\) unmarked ones the pair contribution is \(2(J^*+D)/N^2\) per edge; on endpoint edge d it is \FitDisplay{
   [P_d(y)+P_d(z)+2{\bf1}_{d\text{ has }L\text{ parent}}(k(y)+k(z))]/N^2 .
  } Thus in the final pressure in §6 of Atoms, replace \(2M J^*/N^2\) by \((1-1/N)(r-p)+O_\theta(\eta)+o(1)\) by (P1), and use normal edge probability \(r-p+a\). This gives load strictly below one at each normal edge. The slot and secondary estimates are unchanged. In (G) there the ideal degree at each y similarly becomes \(\sum_z (r(y,z)-p)\), up to arbitrarily small fixed multiples of N. This is exactly the same sum of the ideal endpoint marginals, \textbf{not} a lower bound inferred from upper edge pressures.
\item
  \textbf{Rounding and local remainder (§7 there).} The rank and pair costs are unchanged: the law still has uniformly bounded one-, two- and three-position densities; the count of attachments at one host follows from the edge capacities, and the two-attachment single-label case uses the link multiplicity cap. Apply \emph{Matching with Tracked Potentials} with the marked tests below in addition to the unmatched and degree tests. Backup uses the same corrected laws and its disjoint resource colors. Its maximum changes to slot counts are \(O_K(\sqrt\nu N)\) per row and column, and each specific new position still has conditional probability \(O_K(1/N)\). The post-pin unused degrees are at most \(\sum_z r(y,z)\) plus small error, and normal usage at least \(\sum_z(r(y,z)-p)\) less small error. Therefore the leftover graph R has maximum degree at most \(pN+aN\) for suitably small errors. It contains Q except for skeleton edges, and all Q-degrees are \((p-2a)N+o(N)\) by concentration. This proves the required degree comparison to Q without assuming independent leftovers.
\end{itemize}

The resulting properties are as follows:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  All nonterminal material is embedded, including the retained endpoints, avoiding the specified protected colors. The final physical graph R differs from Q by at most O(a)N incidences per host, and the immutable half of Q remains (apart from the initial skeleton exclusions). Exact edge accounting, not an approximate identity, gives \(e(R)=pnN+(1+\delta)N\).
\item
  For an ordinary slot (i,y) at a J guest, summing fractional atom weights assigning a designated endpoint there gives \FitDisplay{
            h_j\, \frac{\mathbf1_{\mathrm{normal}(i,y)}}{F_i(y)+\kappa/20}
  \quad\text{up to errors},\qquad h_j=|A_i|/N,\ i\in J_j,              \qquad\text{(P2)}
  } where A\_i is the set of its prescribed endpoint images. Errors need only sum in absolute value to o(1)N, or to an arbitrarily small fixed multiple of N, over each row or each column of (P2). Here h\_j counts \textbf{both} ends, and \(F_i\) is an ordinary slot density, not the parity group F. This is the marked-slot version of the placement estimate: the last transition is identically uniform, and both endpoint and parent are ordinary positions. Thus before exceptional deletions every designated position contributes exactly \(1/N\), even conditional on its primary image. A proximity exclusion at its primary can lose only a small total: in a row only \(N^{o(1)}\) labels per position are close, and in a column the nearby anchors and their predecessors carry \(O(\sqrt\zeta N^2)+o(N^2)\) relevant positions by the small-set bound of \emph{Shared Partial Embedding} §4a(1); divide by N and take \(\zeta\) sufficiently small. More directly, take the indicator of designated endpoints in (C) of \emph{Shared Partial Embedding} §5. A direct neighbor of a prescribed anchor would need a different argument, which is why the extra collars were retained.
\item
  The use of a slot for a designated endpoint is a bounded observable at that slot in \emph{Matching with Tracked Potentials}. Include the tests in (P3) below. Unfinished atoms repaired after the matching change only a small multiple of N assigned positions per guest and per host, and at those repairs each specified new position has conditional probability at most \(C_K/N\) of any fixed image, with C\_K independent of N. Fractional assignment weights have the analogous one-position bound. In particular any fixed linear tolerance for the following tests is available.
\end{enumerate}

The two marked tests needed beyond the unmarked estimates are \FitDisplay{
 \begin{aligned}
  &\sum_y {\bf1}_{y\in A_i} {\bf1}_{vy\in Q}
       =(p-2a) h_jN\pm O(a)N
         &&(i\in J_j,\ \mathrm{dist}_{\mathcal Q}(i,v)>10H),\\
  &\sum_{i\in J_j}{\bf1}_{v\in A_i}\prod_{z\in B}{\bf1}_{z\in Z_i}
       =h_j |J_j|(u_i+a)^{|B|}\pm O(a)N
         &&(v\notin B,\ |B|\le2).
 \end{aligned}                                                     \qquad\text{(P3)}
} For the second test \(u_i\) is constant on its group. In the matching lemma, all Q,Z indicators are already fixed coefficients. In the fractional calculation insert (P2) and use the normal-color intensity tests. Specifically the required normal slot tests are the weighted sums of \({\bf1}_{\mathrm{normal}(i,y)}/(F_i(y)+\kappa/20)\) with the Q- or Z-coefficients from (P3), replacing this ratio by one. For the first row test every deterministic i,v satisfying the distance condition, rather than conditioning on membership in the protected set. The physical protection bit vy and that slot's pin intensity involve disjoint resources since v is not any hub of guest i. For the second, every protected slot \((i,z)\) is different from \((i,v)\); its bit is not an endpoint bit of an assignment to \((i,v)\). Thus in both cases conditioning on protections and then averaging the conditional intensities as in \emph{Joint Laws for Pins and Ordinary Vertices} §5 gives the stated replacements; independence of the \textbf{final} pin matching from all protections is not needed. Each tested resource occurs only polylogarithmically often in any one sum, so the same dependency-graph bounds apply. Ordinary slot coloring conditional on available resources has independent bounded fluctuations. The full pin matching, including unused provisional entries, stays excluded from the normal-color tags. Ordinary corrections at the specified small row and column bounds preserve the conclusions. This gives (P3).

\subsubsection{5. Handoff to the exact completion}\label{src-local:Path-tilt:handoff-to-the-exact-completion}

The restricted masks and raw graph are now ready for \hyperref[src:Path-AB]{Reserve and Parity Correction} §§3--5. That note has the single proof of trimming, repeated prescribed-pair control, the parity witnesses and their exact payment. In particular the protection bits in (P3) are not the final vacancies, and a one-position estimate alone does not control repeated pairs. The path and parity requests are distinct parts of the exact remaining edge budget, not requests to be matched against independently constructed remainders.


\subsection{Validate the path reserve and pay the parity leaves}\label{src:Path-AB}
\textbf{Local result.} \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} and \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates} supply the raw data. Below we verify the A tests in the \hyperref[src:Path-case]{path interface}, pay the real parity leaves, and obtain the actual input of \hyperref[src:Stage-C]{Stage C}. The parity calculation replaces Allen et al.~\href{https://arxiv.org/html/2106.11720v3}{A, v3}, Lemma 31 in this application; it does not invoke their earlier embedding algorithm or construct a virtual family. Use \(N=2n+1\) for the host size (called \(n\) in {[}A{]}) and natural logs unless indicated.

\subsubsection{1. Baseline constants and an all-larger-orders recipe}\label{src-local:Path-AB:baseline-constants-and-an-all-larger-orders-recipe}

The explicit parameters in this section are the \textbf{baseline}. A numerical replacement must supply each affected input again. In particular \CalRef{8} uses the kernel margin from \CalRef{3}, the A-test restriction of \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}, and \emph{Common Polynomial Ledger with Exact Short Pin Intensities} in place of the bulk threshold and \(\Pi\) in (1). Its separate \(B_*^{20}\) requirement stays.

Decrease the positive aggregate path fraction \(\theta\) if necessary so \(\theta\le .01\). Take \(\kappa=\theta^3/10^5\). Let \(D,\delta,\lambda,\sigma_0,\sigma_1,\gamma_A,c,\xi\) be the path-stage parameters, with the rounding intervals of A §6.1. Require \FitDisplay{
 0<\delta\le\kappa/1000,\quad 0<\lambda\le\delta/100,\quad
 0<\sigma_0\le\lambda/10^4,\quad 0<\sigma_1\le\sigma_0/10,\quad D\ge 5 .
} Take fixed positive lower bounds \(\delta_-,\lambda_-,\sigma_{0,-},\sigma_{1,-}\) for these intervals, at most half their unrounded upper endpoints. For all sufficiently large \(N\) in the explicit range below use integer counts by rounding down the upper endpoints times \(N\). All earlier inequalities may conservatively be required with upper bounds on the left and lower bounds on the right. Set \FitDisplay{
 p_-=7\lambda_-^2,\quad \beta=p_-\delta_-/100,\quad
 \epsilon=\beta/100,\qquad
 b_* =p_-^{2D}\delta_-^{2D}\sigma_{1,-}^2 .
} Choose \(0<\gamma_A\le\epsilon/100\) also satisfying the later-stage requirements. Choose \FitDisplay{
 0<a\le\min\left\{\frac\kappa{100},\frac\theta{10^4},\lambda_-^2,
 \frac{\gamma_A b_* \delta_-^2}{10^9(D+1)^2},
 \frac{\beta^4\delta_-}{10^9}\right\},\qquad 0<c,\xi\le a/100 .
} Here \(a\) is the physical slack in \emph{Density Corrections for the Path Reservoir}; \(c,\xi\) do not denote the atom parameters. Set \(U=\max(10^5,200/a,100/\kappa^4)\), increasing it if required by \hyperref[src:Atom-random-cutoff]{Quantitative Exposure for Ordinary Atoms}. Apply that note's constants, its sufficient all-larger-\(N\) inversion and \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials}, abbreviated PN. For clarity, write \(R_*\) for the atom note's deterministic incidence cap. Its (Q) implies \(R_*\le N^{1/20}\). In addition impose \FitDisplay{
 \Pi=U^4(J_{\rm PN}\lambda_{\rm PN} F_{\rm PN}+2),\qquad
 B_*=\max\{10^5,1/c,1/\xi,U,D+1,1/\delta_-,1/\lambda_-,1/\sigma_{0,-},1/\sigma_{1,-},1/a,\Pi\},
 \qquad N\ge\max\{\lceil\exp(U^{1500})\rceil,B_*^{20}\}.                                             \qquad\text{(1)}
} In particular for each upper endpoint x used for rounding we have \(N\ge 2/x\), so \(\lfloor xN\rfloor/N\in[x/2,x]\). This isolates the extra requirements; \(B_*^{20}\) alone is not the atom bound. For example (1) implies \(R_*^2\le aN/100,\ R_*\le cN/\log N,\ (4D+3)/N\le\xi\), and \(3/N\le a/100\). The estimates on failure probabilities below follow from these bounds and \(\log(4N)\le 2\sqrt N\), so they persist for every larger order.

\subsubsection{2. Exact size identities}\label{src-local:Path-AB:exact-size-identities}

The supply and crop are proved in \hyperref[src:Path-tilt]{Density Corrections for the Path Reservoir} §1. They produce \(\lambda N\) path rows with the prescribed lengths and collars, and choose \(W=(1+\delta)N\) actual leaves, at most two per row outside the path pool. The edge budget in the path interface gives, for \(p\) the density excluding parity leaves and \(e\) the corresponding endpoint fraction, \FitDisplay{
 p=\frac Nn\big[11\sigma_0\lambda+11\sigma_1^2+
                  7(\lambda-\sigma_0-\sigma_1)\lambda\big],
 \quad p_-\le p\le33\lambda^2,\qquad e\le6\lambda^2 .
} In particular \(d_A=p+(1+\delta)/n\), \(d_B=p\); the parameter and size bounds also give \(d_A=(14\pm0.1)\lambda^2\) as in A (15), by expanding the bracket as \(7\lambda^2+4\sigma_0\lambda-7\sigma_1\lambda+11\sigma_1^2\).

\subsubsection{3. Raw colours, masks and paired endpoints}\label{src-local:Path-AB:raw-colours-masks-and-paired-endpoints}

Use the atom exposure through (P3). Its terminal degree upper bound is \((p+a/100)N\). Its errors in (P3) are at most \(aN/100\) before mask trimming or replacing \(Q\). The raw graph \(Q\) of edge probability \(p-2a\) is left intact except for the deterministic skeleton deletions, and raw masks \(Z_i\) of site probabilities \(u_i+a\) likewise have deterministic deletions of at most \(R_*\) per row or column. Their probabilities and group sizes are as in \emph{Density Corrections for the Path Reservoir} §3.

Take raw-bit and parity availability tests on the original draws, before conditioning on any later success. We need simultaneous success only; add their unconditional failure bounds to the previous failure budgets, with no independence between these events assumed. Apply Hoeffding to each raw degree, mask row size, and the common-neighbour and pattern counts in path-interface tests 1 and 2, tolerating \(aN/10\) from its expectation. In the common-neighbour count omit the at most \(2D\) fixed host labels; the other summands involve disjoint edge and slot bits. For the pattern count use independent guest rows. Total failure is at most \(20(4N)^{4D+8}\exp(-a^2N/1000)<.01\). Trim each surviving mask uniformly to \(u_iN\) sites: each row has surplus between \(aN/2\) and \(2aN\). Conditional on these masks the deletions are independent across rows and for each column have mean at most \(4aN/\delta_-\), since there are at most \(2N\) rows. Thus one can limit total changes from the raw masks to \(10aN/\delta_-\) per row and per column, by Chernoff and (1). The physical remainder \(H_A\) differs from raw \(Q\) in at most \(4aN\) incidences per host by its upper degree, raw degree and skeleton bound.

Replace \(p-2a,u_i+a\) by \(d_A,u_i\); the changes in individual probabilities are at most \(3a\). Products of probabilities in \([0,1]\) change by at most the sum of the factor changes. For tests 1--4 the total additive error, including the changes of incidences, omitted labels, (P3) and the raw fluctuations, is at most \(100(D+1)aN/\delta_-\). In test 3 the required \(v\) lies in the trimmed mask, hence is far by the deterministic exclusions, as required by (P3). Each target is at least \(b_*N\): tests 1 and 2 use at most \(2D\) edge and \(2D\) mask factors bounded below respectively by \(p_-\) and \(\delta_-\); every group has size at least \(\sigma_{1,-}N\), and each endpoint fraction \(h_j\) is at least \(2\sigma_{1,-}\). The errors are therefore smaller than \(\gamma_A/10\) relatively.

For test 5 set \(r_0=\lceil N^{0.3}\rceil\). For fixed host labels and \(r_0\) chosen paths realizing that pair, the paths belong to distinct guests by injectivity. Their two endpoints each lie in different atoms by \hyperref[src:Path-tilt]{the crop}, so all \(2r_0\) endpoint positions are in distinct atoms. For any prescribed labels on \(j\) such positions we need the joint bound \((\Pi/N)^j\) for a \textbf{successful experiment that realizes the labels}, not a probability conditional on success.

In the baseline, generate an independent proposal uniform for every potential assignment in every round, ignoring the draws for assignments which are no longer active. The event of being proposed at some round with the given label is dominated by the corresponding event using all those uniforms and the deterministic maximal rescaling \(F_{\rm PN}\). Its probability is at most \(U^4J_{\rm PN}\lambda_{\rm PN}F_{\rm PN}/N\) per prescribed label, with these dominating events independent across distinct atoms. For any subset instead covered at backup, each conditional placement costs at most \(2U^4/N\) given the prior draws and earlier backup placements; a failed history contributes zero. Summing over which atoms use backup gives \((\Pi/N)^j\). In the \emph{current ordinary matching} the same bound instead follows by conditional independence of proposals across distinct atoms \textbf{in a round}, followed by multiplying bounds in chronological order and summing the round choices. That proof uses \(\Pi=U^{248}\), not the baseline deterministic \(F_{\rm PN}\) bound. No independence of accepted placements is assumed in either version.

There are at most \(\binom{N^2}{r_0}\) choices of paths and \(2^{r_0}\) orientations of their endpoint pairs. The joint bound in either version gives \FitDisplay{
 \Pr(\text{success and overload})\le
 N^2(2\Pi^2)^{r_0}/r_0!\le N^2 2^{-r_0}<.01
} by \(r_0\ge 4\mathrm e\Pi^2\) and at most \(N^2\) candidate paths. The PN failure estimates, separately from the atom estimates, permit this union bound: their sum is below \(1/10\) by the \(a_\star\) choice and \(N\ge10^5\).

\subsubsection{4. Real parity witnesses}\label{src-local:Path-AB:real-parity-witnesses}

Let \(w_x\le R_*\) count the withheld parity leaves whose parent image is \(x\), summing to \((1+\delta)N\). These images are fixed before drawing the raw colours. For each target \(y\), put aside the diagonal and any skeleton edges at \(y\); this costs at most \(R_*+R_*^2\) in total weight. The immutable half of \(Q\) has independent edge probability \((p-2a)/2\), and gives expected surviving weight at least \(0.47pN\). Chernoff for independent variables scaled into \([0,1]\) by \(R_*\) gives at least \(pN/4\), except with probability at most \(\exp(-pN/(100R_*))\). For a fixed \(y\), filter these leaves by their guests' independent raw \(Z_i\)-bits at \(y\), of probability at least \(\delta\). At most two leaves come from one guest. The result is at least \(\delta pN/8\) except with probability at most \(\exp(-\delta pN/100)\), by the same bound after scaling by two. These failures sum to less than .01 over all hosts by (1). Trimming and exclusions cost at most \(20aN/\delta_-\) leaf incidences per target. Thus each target has at least \(\delta pN/10\) incident feasible leaves. The per-guest and total parent caps needed below follow from §2 and (1). This completes the A-state on the actual remainder, without invoking the auxiliary map construction of the external extension.

\subsubsection{5. Pay the real parity leaves}\label{src-local:Path-AB:pay-the-real-parity-leaves}

Let \(X\) be the \((1+\delta)N\) withheld leaves and \(Y\) the \(N\) targets. Write \(m=d_A\delta/2\). Orient every physical edge of \(H_A\) independently with equal probabilities. A leaf is joined to a target if its parent's edge is oriented to the target and that target is in the leaf guest's trimmed mask. With positive probability the following hold: * Each leaf has at least \((1-\epsilon)mN\) neighbours. Each pair of leaves \textbf{of different guests and with distinct parent labels} has at most \((1+\epsilon)m^2N\) common neighbours. * Each target has at least \(\beta N\) neighbours.

Indeed test 1 gives the first expectations within relative \(\epsilon/4\) of \(mN,m^2N\): masks at parity guests have size \(\delta N+1\) or \(\delta N+2\); orientation costs \(1/2\) or \(1/4\) respectively. Distinct trial targets in the two-parent count use disjoint edges, since neither fixed parent is a candidate. Hoeffding gives failure for this first bullet at most \(10N^2\exp(-\epsilon^2m^4N/10)\). The second uses §4 and a weighted sum of orientation bits of maximum weight \(R_*\), with expectation at least \(\delta pN/20\), giving failure at most \(N\exp(-\delta pN/(200R_*))\) by Chernoff. Both are below .01 by (1).

Hall's condition from \(Y\) to \(X\) holds. Sets of up to \(\beta N\) targets are immediate. For \(W\subseteq X\) of size at least \(\delta N\), let \(d_W(y)\) count neighbours in \(W\). At most \(R_*+2\) leaves per leaf, including itself, are exceptional for the codegree bound. Cauchy--Schwarz gives \FitDisplay{
 |N(W)|\ge\frac{(\sum_y d_W(y))^2}{\sum_y d_W(y)^2}
 \ge N\frac{(1-\epsilon)^2}{1+\epsilon+(R_*+2)/(\delta N m^2)}
 >(1-\beta)N .
} Here \(m\ge50\beta\) and (1) imply \((R_*+2)/(\delta N m^2)\le\epsilon\). If a set of more than \(\beta N\) targets failed Hall, its nonneighbours in \(X\) would give just such a \(W\) avoiding that whole set, a contradiction.

Match all targets injectively to leaves. Use the match only for targets with odd discrepancy \(\deg_{H_A}(y)-w_y-\mathrm{PathTerm}(y)\). These placements never reuse an edge by orientation and distinct targets. The number of leaves still to place is even, by summing discrepancies, and at least \(\delta N\). Pair them so each pair comes from different guests and distinct parent labels: the permissible graph misses at most \(R_*+2\) neighbours per vertex, so minimum degree is at least half its order and Dirac's theorem gives a perfect matching.

For each remaining pair choose one common target for both. Test 1 supplies at least \(0.9p^2\delta^2N\) candidates before starting the placements, ignoring the now unnecessary orientations. Avoid sites already used by the two guests' new leaves, used edges at either parent, and sites previously chosen for at least \(cN\) such pairs. Throughout, the number of used edges at any site is at most \(R_*+1+2(cN+1)\le4cN\). Thus the total exclusions are at most \(4+8cN+2/c<0.9p^2\delta^2N\) by (1) and \(c\le a/100\). Every step succeeds with no guest collision. Each paired placement contributes even tip count. This gives B.i--iv and the correct parity exactly. Finally up to \(2D\) neighbourhood factors lose at most \(8DcN\) labels in all, and the density replacement costs at most \(2D(d_A-p)N\le 8D\); these are below \(\gamma_A b_*N\) together. Thus B.v holds for density \(p\) to relative \(2\gamma_A\).

The only added vertices are the real parity leaves. The unchanged path requests and forbidden sets, the original A tests, and this \(H_B\) with its exact parity and B.v counts are the complete inputs of \hyperref[src:Stage-C]{the direct Stage C}.


\subsection{Restrict A–B to the tests used downstream}\label{src:Restricted-AB}
Use this supplement \textbf{with} \emph{Smaller A-B Error Cost: Trim Within the Tested Support} and \emph{Carry Only the Index and Guest Tests That G Consumes} at \(l=4\) or \(5\). In particular \(D=2l\). We take \(p_-=7\lambda_-^2\le\min(\lambda_-,\delta_-)\), \(\Gamma\le\sigma_{1,-}\). Keep every parameter and numerical condition of those two notes, except for the fourth entry in (TA). Replace that entry by \FitDisplay{
                         a\le\frac{\Gamma p_-^l}{10^5(D+1)}.         \qquad\text{(RA)}
} In particular (TA-size), \(b_*\), \(c,\xi\) and the full test 2 allowance for up to \(D\) free and \(D\) occupied labels are unchanged. This trade is possible because the eleven-edge correction paths need no guest-by-guest anchor neighbourhood estimates; the \textbf{number of their anchors at each host} still matters.

\subsubsection{1. Reduced tests and their costs}\label{src-local:Restricted-AB:reduced-tests-and-their-costs}

In \emph{External Fallback: Exact Completion of Prescribed Bare Paths} test 1 impose \(|S|+|T|\le l\) and include the mixed parity tests. In test 3 keep \(J_0,J_2\) only. Keep tests 2, 4 and 5 on their original domains. Correspondingly, after B retain B.v on the smaller test 1 lists; after C, D and E do \textbf{not} request Quasi 5 on \(J_1\). All other tests are as in \emph{Carry Only the Index and Guest Tests That G Consumes}.

Test 1 now has reference count at least \(p_-^l N\), since every physical factor is at least \(p_-\) and every free fraction is at least \(\delta_-\). Thus the \(14DaN\) loss in \emph{Smaller A-B Error Cost: Trim Within the Tested Support} §3 costs less than \(\Gamma/100\) relatively by (RA); the independent intersection errors are still paid by (TA-size). Test 3 has reference at least \(2p_-\lambda_-N\ge p_-^l N\) on both retained groups, so its \(8aN\) loss also costs below \(\Gamma/100\). The \(4cN\) loss before C and the loss \(8DcN+8D\) for B.v are covered by the unchanged choices of \(c\) and (TA-size).

In test 4, including \(J_1\), use the same stronger raw (P3) allowance of \emph{Smaller A-B Error Cost: Trim Within the Tested Support} §1. Since \(a\le\Gamma\delta_-^2/[10^5(D+1)]\) and \(\Gamma\le\sigma_{1,-}\), \FitDisplay{
 2aN/U^2\le a^3N/20000
      <(\Gamma/100)\, 2\sigma_{1,-}^2\delta_-^2 N\le \Gamma M_0/100.
} The remaining relative losses of at most \(12a/\delta_-\) from qualified rows and the replacement of the forecast are below \(\Gamma/100\), and all finite errors remain as in \emph{Smaller A-B Error Cost: Trim Within the Tested Support}. This does not discard the small group in the column count. Tests 2 and 5 and the parity witnesses use no changed comparison.

\subsubsection{2. Closure of this smaller system}\label{src-local:Restricted-AB:closure-of-this-smaller-system}

Use the explicit construction, not a black-box invocation of an extension theorem with the full test list. All degrees, leaf assignments, endpoint demands, available positions, parity and edge counts are identical.

\begin{itemize}
\tightlist
\item
  In \hyperref[src:Path-AB]{Reserve and Parity Correction} §§4--5 the scaffold only needs the one-host degree bound. The leaf orientation and pair embedding use at most two host labels and two parity masks, total four. No per-row adjacency to the path anchors is used. This proves the retained B tests directly, not the unabridged A and B test lists.
\item
  In \hyperref[src:Stage-C]{Pairing the Host Vertices} §§1--3 the special-host assignment uses one host and up to two masks; the segments use up to two hosts and one mask. In the paired-index product, each side uses \(|S_i|+|T_i\cup T_3|\le l\). For the sides of anchored paths keep the entire row counts and the opposite-side counts at any fixed host, also on \(J_1\); the latter use test 4 with no further label and test 5 for the transposition bound. Omit just the adjacency subcount on \(J_1\) in §2 item 2 and its ratio in §4. In particular Quasi 2 and 3 still hold. The other losses and supports are unchanged.
\item
  In \emph{A Smaller Stage D Interface} the paths being placed and the old and newly selected anchor classes in the pressure computation all belong to \(J_0\). For output, omit the single-star tests with \(J_1\) anchor supports. The retained index tests on all groups use the same standard vacancy products. In \hyperref[src:Stage-E]{Embedding the Seven-Edge Requests} the \(J_1\) contributions to the integer targets are side \textbf{counts}, not adjacencies. The grouped endpoint adjacency used in §3 is needed on \(J_2\) only. Again omit the single-star outputs concerning \(J_1\) anchors in §4; \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss} still applies to each retained test. In particular nothing changes for Quasi 1 on \(J_1\) masks.
\item
  In \hyperref[src:Stage-F]{Balancing the Three Physical Blocks} and \emph{A Larger Correction Stock at F} the initial \(j(v),k(v)\) and the fixed-position bound at a host use Quasi 3. The other initial terms use one-host degrees and \(J_0\) terminal counts. To choose a correction guest use the two-free-label pattern in \(J_1\). To extend its path use a side neighbourhood test with one such mask and at most two fixed labels, even if one of them is a prescribed anchor. This counts available \textbf{internal} sites adjacent to named labels, not anchors adjacent to a named site. The final neighbourhood tests concern \(J_0\) only, and \(J_1\) disappears when the eleven-edge paths are paid.
\end{itemize}

Consequently the same restricted chest at G is obtained, with the same order and tolerance as in \emph{Carry Only the Index and Guest Tests That G Consumes}. The small-group factor still enters the finite size and the accuracy needed for the correction stock; it is no longer a separate multiplier on \(a\). \(\square\)


\subsection{Pairing the Host Vertices}\label{src:Stage-C}
\textbf{Local conclusion.} Under \hyperref[src:Path-AB]{Reserve and Parity Correction}, put \(L=L_C\), \(D\ge3L,\ L\ge 5,\ \Gamma=\gamma_A\le10^{-5}/D\). No additional large-\(N\) threshold is needed to supply the conclusions of \href{https://arxiv.org/html/2106.11720v3}{A, Lemma 33 and (22)} on \(N=2n+1\) vertices. The proof specializes A §10, using the actual stronger input, a single permutation experiment and explicit collision counters. It uses only the prescribed-path state and the A/B tests, not any earlier virtual embedding of exterior guests. Retain the symbols of \emph{Reserve and Parity Correction}. In particular \(p=d_B\), \(u_s\) is the available fraction at guest \(s\), and \(h_j N\) is its original endpoint count for \(s\in J_j\).

We use three numerical consequences of (1) there, uniform for all larger \(N\): \FitDisplay{
\begin{aligned}
10^4(D+1)(N^{0.9}+1)&<\Gamma b_* N/100,\\
 2(4N)^{5D+20}\exp(-N^{0.2}/32)&<1/10,\\
 N\exp(-\delta\lambda^2 N/10)&<1/10 .
\end{aligned}                                                     \qquad\text{(C0)}
} Indeed \(N^{0.1}\ge B_*^2,\ \Gamma b_*\ge10^9(D+1)^2/B_*\), and \(B_*\ge D+1,1/a\), with \(\delta\lambda^2\ge a\). For the second inequality use monotonicity of \(N^{0.2}/\log(4N)\) in this range and check at \(B_*^{20}\). In particular \(100\sqrt N\) is smaller than each of \(\sigma_1 N,\delta^2\lambda N/10,p^2\delta N/10\).

\subsubsection{1. Cover a special point}\label{src-local:Stage-C:cover-a-special-point}

Take any host \(o\) and let \(M=\deg_{H_B}(o)\). Let \(J_o\) consist of guests having an unfinished path anchored at \(o\), unique within that guest. By B.v and test 4 of \emph{External Fallback: Exact Completion of Prescribed Bare Paths}, \FitDisplay{
 M=(14\pm .2)\lambda^2 N,\quad |J_o|=(2\pm .1)\lambda^2 N,\quad
 q=(M-|J_o|)/2=(6\pm .3)\lambda^2N .
} Here \(q\) is integral by B.iii. Let \(Z\) be the guests in \(J\) whose available sets contain \(o\). By test 2 and \(\delta\le u_s\le1.1\delta\), its size is between \(0.9\delta\lambda N\) and \(2\delta\lambda N\), in particular at least \(q\). For every \(v\ne o\), at least \(0.9\delta^2\lambda N\) of them also allow \(v\). A uniform \(q\)-subset of \(Z\) therefore has, for each \(v\), expected count at least \(2.5\delta\lambda^2N\) allowing \(v\). Hypergeometric Chernoff and (C0) give one choice with at least \(\delta\lambda^2 N\) for all \(v\).

Make one request for each member of \(J_o\) and two for each chosen guest. Match these \(M\) requests bijectively to neighbours of \(o\), with each target available to its guest. To verify Hall, requests of guest \(s\) have degree \((1\pm2\Gamma)pNu_s\) and requests of different guests have codegree \((1\pm2\Gamma)pNu_su_{s'}\) by B.v. Each target has degree at least \(2\delta\lambda^2N\) by the choice just made. For a set of \(r\) requests, \(r<pN\delta/2\) is immediate. Otherwise write \(W\) for the sum of their \(u_s\), with multiplicity. Cauchy--Schwarz gives at least \FitDisplay{
 \frac{(1-2\Gamma)^2p^2N^2 W^2}{(1+2\Gamma)pNW^2+3rN}
 \ge (1-8\Gamma)pN
} neighbours, since at most \(3r\) ordered pairs are exceptional and \(3r/(pW^2)\le\Gamma\) by \(W\ge r\delta\) and (C0). This pays all sets of size at most \((1-8\Gamma)pN\). A larger set omits fewer than \(10\Gamma pN\) requests, less than every target degree, so reaches all \(M\) targets.

In each \(J_o\) guest use its assigned edge out of \(o\) on its anchored path. For each chosen guest use its two assigned edges on a single path through \(o\); split the remaining length \(7-2\) or \(11-2\) into two portions differing by one, each of length at least two. Also choose one whole path in every \(J_0\) guest not already treated. All chosen paths are in distinct guests. This last type need not meet \(o\). In any case never add \(o\) in another position.

Here and in §3 we count all host occurrences on chosen paths, including their anchors. Initially count all prescribed non-\(o\) endpoints of the paths anchored at \(o\) and the matched neighbours of \(o\). At any host this costs at most \(N^{0.3}+1\) by paired multiplicity. Use a cap \(r_*=\lceil\sqrt N\rceil\) for each non-\(o\) host. For choices of remaining paths avoid saturated endpoints: at most \(12N/r_*\) hosts can be saturated since there are at most \(N\) paths of order at most 12. Each guest has at least \(\sigma_1N\) disjoint paths before its choice. Count their selected endpoints before routing. Matched neighbours are in the available set of their own guest, so cannot coincide with that guest's anchors.

Complete each prescribed segment greedily. At an internal step require an available common neighbour in \(H_B\) of the current label and the far endpoint (only at closure is the second adjacency used). There are at least \((1-2\Gamma)p^2\delta N\) by B.v. Avoid \(o\), all labels already used on that guest's path including any reserved interior points, saturated sites, and spent edges at the two labels; the exclusions total below \(100\sqrt N\), since spent degree is at most \(2r_*\) outside \(o\). Count each new label once. There is no segment with a required edge between two fixed labels left unaccounted for. This covers every incident edge of \(o\) exactly once.

Delete \(o\) and let \(H^-\) be the residual on \(N-1\) hosts. Each guest has lost at most one path, exactly one in \(J_0\). Each other label has lost at most \(2r_*\) incident edges and been used in at most \(r_*\) chosen paths.

\subsubsection{2. Random paired labelling}\label{src-local:Stage-C:random-paired-labelling}

Assign the remaining labels uniformly to the \(N-1\) slots \(-i,+i\) by a single permutation. Denote by \(U_s,A_s\) the maintained forbidden set and remaining anchors after §1. Thus \(U_s\) is the original forbidden set enlarged by the newly used sites; it need not equal the actual image of the guest. ``Occupied'' in the setup tests below means membership in \(U_s\). Write \(I_s=\{i:-i,+i\notin U_s\}\) for \(s\in J_0\). Use the same convention as A for the original host order \(N\) versus the current \(N-1\): including or ignoring \(o\) in \(U_s\) and changing denominators by one both cost at most \(2/N\) per normalized factor.

For the following tests use the original \(p,u_s,h_j\) as baselines. All deterministic unlabelled counts from B.v and \hyperref[src:Path-case]{path-interface tests 2--4} used below hold to relative \(3\Gamma\) on \(H^-\): deleting \(o\), its routed paths, and their used sites changes the counts by at most \(100(D+1)r_*\). For example, a common-neighbour count loses at most \(2r_*\) per fixed label and ten sites per guest; a guest count constrained at a label can change for at most \(r_*\) guests per label because the change comes from paths using it. Test 3, which starts at \(H_A\), additionally loses at most \(4cN\) from \emph{Reserve and Parity Correction} §5 and replacing \(d_A\) by \(p\) costs at most four. Its test only concerns sites still available. Every baseline needed below, including the products in a paired index count, is at least \(b_*N/10\): at most \(2D\) powers each of \(p,\delta\), and at most two factors as small as \(\sigma_1\), suffice; for tests with side fractions allow the factor \(1/10\). The losses above are negligible on the explicit scale (C0) and the bound on \(c\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Index tests (Definition 28).} For sets \(S_1,S_2,T_1,T_2,T_3\) as there, each of size at most \(L\), let \(Y_i\) be the common neighbours of \(S_i\) outside the occupied sets of \(T_i\cup T_3\) for \(i=1,2\). Then \(|Y_i|=(1\pm3\Gamma)p^{|S_i|}N\prod_{s\in T_i\cup T_3}u_s\). The number of pairs with minus in \(Y_1\) and plus in \(Y_2\) has expectation \FitDisplay{
   (|Y_1||Y_2|-|Y_1\cap Y_2|)/(2(N-2)).
  } This is within relative \(7\Gamma\) of \FitDisplay{
   (N/2)p^{|S_1|+|S_2|}\prod_{s\in T_1\cup T_2}u_s
                      \prod_{s\in T_3}u_s^2 .
  } In particular these tests include \(|I_s|\) and counts of the minus or plus labels of \(I_s\) adjacent to any specified host.
\item
  \textbf{Sides of anchored paths.} For every guest, count anchors whose own and opposite anchor lie on two specified sides, and the subcount adjacent to any specified available host. The probability of two specified sides for distinct labels is \((1\pm 2/(N-2))/4\). Thus the expectations are within relative \(4\Gamma\) of \(h_jN/4\) and \(ph_jN/4\), respectively. For a fixed host \(v\) and group \(J_j,\ j=1,2\), count paths anchored at \(v\) with opposite anchor in a specified side. Expectation is within relative \(3\Gamma\) of \(h_j|J_j|/2\).
\item
  \textbf{Tests defined directly by labels.} For the free/occupied pattern count in Definition 32(6) replace each \(I_s\) test by two free labels. The number of labels required free is at most \(3L\le D\), and at most \(L\) are required occupied, all disjoint by that definition. Thus test 2 applies uniformly in the realized labels. For Definition 32(7)--(8) and the second count in C.v, use test 4 with zero, one, or two further free labels, respectively. The latter two-label use is only in \(J_0\), for a specified anchor and a disjoint pair of slots.
\end{enumerate}

For the random counts in 1 and 2, a transposition changes at most \(4N^{0.3}\) units: at most two index pairs or two paths in one guest, or at most \(2N^{0.3}\) opposite incidences at a fixed host by test 5. Revealing the permutation successively bounds the corresponding Doob increments by the same quantity (couple completions by the transposition). The probability of a deviation exceeding \(N^{0.9}\) is at most \(2\exp(-N^{0.2}/32)\) by Azuma. There are fewer than \((4N)^{5D+20}\) choices. Fix simultaneous success by (C0). In particular \(|I_s|=(1\pm8\Gamma)Nu_s^2/2\).

\subsubsection{3. Consume the surviving same-index edges}\label{src-local:Stage-C:consume-the-surviving-same-index-edges}

Reserve all remaining edges of the form \(-i,+i\) for this step. For each such edge successively choose a \(J_2\) guest in which both labels are \textbf{currently} free, and use them as the third and fourth vertices of a remaining length-seven path. This checks current availability even if another path in the same guest was previously routed. Keep the per-guest number of paths in this step at most \(r_*\). For this step start a fresh occurrence counter of cap \(r_*\) at each host, precharging one occurrence at each endpoint of a reserved edge. The precharge is spent, not counted again, when its edge is used.

By test 2, initially at least \(\delta^2\lambda N/2\) such guests allow the two labels. Later changes in their availability remove at most \(2r_*\) more. At most \(N/(2r_*)\) guests have hit their per-guest cap. Choose the path avoiding saturated anchors and previously routed paths in that guest. At most \(5N/r_*\) labels can be saturated because at most \(N/2\) paths are used, each of order eight. There are \(\lambda N-1\) or more candidate paths originally in this step and the anchors are disjoint. Route the two remaining segments of lengths two and four as in §1. The exclusions for used edges and labels, occupied or saturated new sites, \(o\), and reserved same-index edges remain below \(100\sqrt N\): in the two steps together each label other than \(o\) has spent degree at most \(4r_*\), a single guest has acquired at most \(10+6r_*\) new positions, and the reserved edges form a matching. Require used-edge avoidance for the actual new edges, not for edges between two labels fixed at earlier steps. The common-neighbour count from B.v again suffices. This ensures C.i--iii since \(1+r_*\le N^{0.6}\).

\subsubsection{4. Accounting for all setup tests}\label{src-local:Stage-C:accounting-for-all-setup-tests}

The final density \(d_C\) differs from \(p\) by at most \(100/N\), since fewer than \(2N\) paths of length at most eleven were used and the deletion of \(o\) changes the denominator by \(N-1\). From the initial baselines, the actual occupied fraction and anchor fraction of each guest have changed by at most \(20r_*/N\). Since §3 did not touch \(J_0\), the \(I_s\) there are unchanged. A counted set of paired slots in item 1 changes in §3 by at most \(100(D+1)r_*\) indices, charging deleted edges per specified label or new occupied sites per specified guest. A count in item 2 or 3 changes by at most that many too, by the row and column occurrence caps. Replacing the original probabilities and orders by the final ones, except the \(I_s\) factors, costs at most \(1000(D+1)r_*\) in any displayed target (telescope the products in \([0,1]\) and sum at most \(N\) terms). With (C0) these changes together cost below \(\Gamma\) relatively. Thus C.v's first equation holds to \(10\Gamma\), and pre-replacement estimates relative to the final ordinary factors hold to \(10\Gamma\).

To substitute \(2|I_s|/N\) for \(u_s^2\) or the corresponding final free proportion squared in any product, each factor and its inverse have relative error at most \(12\Gamma\). With at most \(L\) substitutions the total error is at most \(25L\Gamma\) by \(D\Gamma\le10^{-5}\). This proves Definition 32(1), (4), (6) and C.v, including the required disjointness restrictions. For (2)--(3) the side counts in item 2 already suffice; for (5) divide the adjacency count by the corresponding anchor-side count, costing at most \(25\Gamma\) relatively. For (7)--(8) use item 3 without further substitutions. All bounds are within the allowed \(100L\Gamma\) for C.iv and the second C.v estimate. Every remaining anchor lies in the \(N-1\) paired hosts. The size of the remaining path stock in every \(J_0\) guest is exactly \(\lambda N-1\), so \(\lambda^*=\lambda-1/N\) as required. No separate sufficiently-large-order condition for A Lemmas 53--55 remains.


\subsection{Embedding the Outer Segments}\label{src:Stage-D}
\textbf{Local conclusion.} Under \hyperref[src:Path-AB]{Reserve and Parity Correction} and \hyperref[src:Stage-C]{Pairing the Host Vertices}, we obtain all the outputs of \href{https://arxiv.org/html/2106.11720v3}{Allen et al., v3} (A), Lemma 34 and equation (23), with the explicit requirements below. This replaces A §11, including Lemma 56 and the use of Lemma 42 there. It does not constrain which quantitative completion is used after E and F.

Use the fixed labelled host of order \(N=2n+1\), and its active part \(V\) of even order \(m=N-1\), excluding the spent host \(o\). The \(N/2\) in normalization formulae is not the number of matched pairs; the actual count is \(m/2\). For a guest image use its full size for budgets and project to \(V\) for all membership tests. We use full-\(N\) normalized test targets below and verify the actual active-\(m\) targets as well. All physical densities \(d_C,d_D\) are computed on the active host.

\subsubsection{1. Parameters and output}\label{src-local:Stage-D:parameters-and-output}

Use the same rounded values, fixed lower endpoints and \(B_*\) as in \emph{Reserve and Parity Correction}. Strengthen the hierarchy by requiring \(L_D\ge5\), \(k=2L_D\), \(L_C\ge3k\), \(D\ge3L_C\), \(\lambda\le\delta_-^2/100\), and \(0<\gamma_D\le .01\). Set \FitDisplay{
 \rho=\lambda^*=\lambda-1/N,\qquad
 \tau=\min(.01,\delta_-/10,\lambda_-^2/2),\qquad
 b=(\delta_-\lambda_-\sigma_{0,-}\sigma_{1,-}/100)^{10k},\qquad
 Q=(100k/\tau)^{10}.
} Use any \FitDisplay{
 0<h\le\min\!\left(\frac{\tau}{Q^3},
             \frac{\gamma_Db}{10^6 k2^{2k}Q^2}\right),\qquad
 0<\Gamma=\gamma_A\le
 \min\!\left(\frac{10^{-5}}D,
         \frac{hb}{10^{10}(D+1)^3\,2^{20k}}\right).
 \qquad\text{(D0)}
} These conditions precede the choices of \(a,c,\xi\) in \emph{Reserve and Parity Correction}. In addition to its \(N\)-requirements require \(m\) at least (D1) of \hyperref[src:Path-PN]{Matching for Prescribed Paths}, using \(k,\tau,h,Q\) here. This is a condition on \(N\) through fixed constants; the rounded choices within their intervals do not increase the bound.

The maps extend C. Each surviving \(J_0\) path has its fifth and eighth vertices mapped to a matched pair; both outer four-edge pieces are paid. All other maps are unchanged. The exact density is \FitDisplay{
 d_D=d_C-\frac{8\rho N|J_0|}{\binom m2}.
 \qquad\text{(D-edges)}
} There are exactly \(\rho N\) remaining paths of length three in each \(J_0\) guest. We obtain Definition 32 at order \(L_D\) with both densities \(d_D\), relative tolerance at most \(\gamma_D/10\) (hence also \(\gamma_D\)), and the required sets of forbidden and anchored labels. In particular no unused edge joins the two sites of an index.

The following slack estimates are used throughout. From \emph{Reserve and Parity Correction} and (C0), \(\rho\ge\lambda_-/2\), \(d_C\ge13\lambda^2\), and \(d_D\ge12\lambda^2\): indeed \(|d_C-p|\le100/N\) in \emph{Pairing the Host Vertices} and the subtraction in (D-edges) is at most \(17\lambda\sigma_0\). There are at least \(\sigma_{1,-}N/2\) remaining paths per guest in \(J_1,J_2\), since their loss is at most \(N^{0.6}\). Any positive reference count used below, for the one- or two-label path assumptions or any of the setup tests through order \(k\), is at least \(bN\). For example an index test has at most \(2k\) edge factors, each at least \(\lambda_-^2\), and at most \(3k\) row or terminal factors, each at least \(\min(\delta_-/2,\lambda_-/2)\); the order factor exceeds \(N/3\). Guest tests cost at most \(2k\) free or used proportions, \(k\) terminal proportions and the group proportion \(\sigma_{1,-}\) or \(\sigma_{0,-}\). Nonempty anchor side classes in \(J_1,J_2\) have size at least \(\sigma_{1,-}N/8\) by C's Quasi 2. For empty prescribed classes their adjacency count stays exactly zero. All finite-size errors below, including \(36k^2/(\delta_-^2 N)\), are below \(N^{-0.1}\) for the latter expression and negligible compared with \(\Gamma\): use \(N\ge B_*^{20}\), \(B_*\ge D+1,1/a\ge 1/\delta_-\), and \(N^{-0.1}\le10^{-6}\Gamma b_* /(D+1)\) from (C0).

\subsubsection{2. Sampling the new terminal indices}\label{src-local:Stage-D:sampling-the-new-terminal-indices}

Let \(U_s^C,A_s^C,I_s^C\) denote the sets at C (full image for sizes). For \(s\in J_0\) put \(F=\delta+10\rho\), its exact full-host free fraction. Independently for each such row choose \(I_s^-\) uniformly among the \(\rho N\)-subsets of \(I_s^C\). C.v gives \(|I_s^C|=(1\pm 10L_C\Gamma)F^2N/2\ge\delta_-^2N/4>\rho N\). Pair the selected indices arbitrarily with the remaining paths of that row. On each path map its fifth vertex to the minus site and its eighth to the plus site of the selected pair. These labels were free in the row. Denote the augmented forbidden set by \(U_s^-\), the new anchors by \(A_s^-\), and leave the other groups' sets unchanged. Write \(w=F-2\rho=\delta+8\rho\). The full-host free fraction of every affected row is now \(w\).

We show that one selection gives the following tests with absolute error at most \(E_0N\), where \(E_0=10^4(D+1)^2 2^{10k}\Gamma\). This error bound applies to the new counts; the unchanged tests already hold at C. Define the test targets as in Definition 32 with order \(k\), physical density \(d_C\) and the sets just specified. In addition, for two labels \(u,v\) of different indices the old-anchor count \FitDisplay{
  \#\{s\in J_0:u\in A_s^C,\ v\notin U_s^-\}
      = |J_0|\,2\rho w \ \pm E_0N
 \qquad\text{(D-old)}
} holds.

\textbf{Paired-index tests.} Fix the five test sets \(S_1,S_2,T_1,T_2,T_3\) of A Definition 28. Before choosing \(I_s^-\), require the corresponding free sites in \(U_s^C\) and terminal membership in \(I_s^C\). In addition require inclusion in each \(I_s^-\) for \(s\in T_3\), and exclusion from it for \(s\in (T_1\cup T_2)\cap J_0\). Expand the latter exclusions by inclusion--exclusion. For each chosen subset \(T'\subseteq(T_1\cup T_2)\cap J_0\), move its rows from their old veto lists into the old \(I^C\) list: this preserves the event because \(I_s^C\) means both sites are free. The union of these new terminal tests has size at most \(3k\le L_C\); the three row lists remain disjoint. Its expected count is the C count times \(\prod_{s\in T_3\cup T'}\rho N/|I_s^C|\), by independence across rows. Each old factor \(2|I_s^C|/N\) cancels to \(2\rho\). Summing the main terms replaces \(F\) by \(F-2\rho=w\) for the relevant ordinary \(J_0\) rows and leaves the other factors unchanged. Bound the errors by their \textbf{sum of absolute values}, at most \(2^{2k}200(D+1)\Gamma N\) using C and the full-host convention. No common signed relative factor is extracted.

\textbf{Fixed-label tests in \(J_0\).} Consider at most \(3k\) specified indices, testing at most one ordinary free-or-occupied label at each, or testing terminal membership of that index, not both. For the at most \(6k\) labels of these indices, the old free-or-occupied patterns over the \(J_0\) rows agree with the independent Bernoulli-\(F\) model up to \(200(D+1)\Gamma N\) per pattern. This uses \hyperref[src:Path-case]{path-interface test 2} with its unrestricted label sets (their sizes are at most \(6k\le D\)), not the weaker post-pairing Quasi 6. Passage through C changes membership incidences at any fixed active label in at most \(r_*=\lceil\sqrt N\rceil\) such rows, by \emph{Pairing the Host Vertices} §1 and the fact its §3 leaves \(J_0\) unchanged. The baseline free fraction changes from \(\delta+10\lambda\) to \(F\), a loss of \(10/N\); (C0) covers these changes.

For a fixed row with known old statuses, only eligible indices can be chosen. The joint law on its at most \(3k\) tested eligible indices is sampling without replacement from a binary population of size \(|I_s^C|\) with \(\rho N\) ones. Its distance in total variation from sampling with replacement is at most \(\binom{3k}{2}/|I_s^C|\), by coupling the sampled positions up to their first repeat. Replacing the resulting Bernoulli parameter \(\rho N/|I_s^C|\) by \(2\rho/F^2\) costs in total variation at most \(60k L_C\Gamma\), by the row estimate and a coordinatewise coupling. Summing over the at most \(2^{6k}\) old patterns thus compares the expected test count, in absolute error, to the ideal law in which the old statuses are independent and a pair is chosen independently with probability \(2\rho/F^2\) if its two sites are free. In this law a single site's new free and occupied probabilities are \(w,1-w\), respectively, and the terminal probability is \(2\rho\). Test factors on distinct indices are independent. This gives the claimed targets for Quasi 6--8 in \(J_0\), including the two-free-label test for different indices. No assertion of independence for the two active sites of a single index is needed. In \(J_1,J_2\) nothing changes in these tests.

\textbf{Old and new anchor counts.} For (D-old), start with C's count of \(u\) old anchored and \(v\) free, of target \(|J_0|2\rho F\). Subtract the count of those rows with the index \(j\) of \(v\) in \(I_s^-\). C.v bounds the initial \(j\in I_s^C\) count with \(u\) old anchored against \(\sum_{s\in J_0}2|A_s^C||I_s^C|/N^2\), whose summands have a common value up to relative \(10L_C\Gamma\) by the first C.v estimate and \(|A_s^C|=2\rho N\). Thinning each by \(\rho N/|I_s^C|\) gives expected subtraction \(|J_0|(2\rho)^2\) up to relative \(300(D+1)\Gamma\); the difference of main terms is (D-old). For Quasi 4 and 5 in \(J_0\), and each \(v\) still free in that row, use C's Quasi 4 to count either side of \(I_s^C\) in \(N_{H_C}(v)\), then sample uniformly. The expectations differ from \(d_C|I_s^-|\) by at most \(100L_C\Gamma N\). If the other anchor has the same side as the one under test, the count in this group is zero; otherwise the class is exactly the corresponding side of \(I_s^-\). Quasi 2 holds exactly in \(J_0\); Quasi 3 is unchanged, involving only \(J_1,J_2\).

For concentration of the paired-index count expose independent uniform permutations of \(I_s^C\), taking the specified initial segment for each selection. At most \(3kN\) positions are relevant in any test, and a transposition changes the count by at most two. Couple completions by that transposition to bound the successive Doob differences; the deviation \(N^{0.9}\) has probability at most \(2\exp(-N^{0.8}/(100k))\) by Azuma. For the fixed-label and old-anchor tests sum independent row indicators; for a row's new neighbor count use hypergeometric concentration or the same permutation exposure. These estimates also fit the displayed probability. The count of tests is at most \((4N)^{8k+20}\). By (C0) this all succeeds simultaneously or better, since \(8k\le5D\) and \(N^{0.8}/(100k)\ge N^{0.2}/32\). Each accumulated error above, including this last \(N^{0.9}\), is smaller than \(E_0N\). Fix these choices and the new anchor assignments.

\subsubsection{3. Pay all outer pieces in one block}\label{src-local:Stage-D:pay-all-outer-pieces-in-one-block}

For each \(s\in J_0\) form the path forest of the outer four-edge paths, two per surviving path, with the old and new anchors as their prescribed endpoints. The anchors are all distinct within a row. There are exactly \(6\rho N\) positions to fill in that row. Use \emph{Matching for Prescribed Paths}'s one-block option with \(H=H_C\), \(d=d_C\), \(d'=d_D\), and \(W_s=V\setminus U_s^-\); then \(w_s=|W_s|=wN+O(1)\) with the error at most one. Both \(d'\) and \((w_s-6\rho N)/m\) exceed \(\tau\).

We check \emph{Matching for Prescribed Paths}'s three hypotheses.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Count common neighbors of one or two distinct labels in \(W_s\) by summing the two side counts from the paired-index test using only this row as a mask. This gives \(d_C^{j}w_s\) within absolute \(3E_0N\), so relative error at most \(h\) by (D0) and the lower bound \(bN\).
\item
  Every outer anchor is either old or new. For \(v\in W_s\), its degree into the old set is \(d_C(2\rho N)\pm200(D+1)\Gamma N\), by C's Quasi 5 summed over the relevant sides. For the new set the side tests in §2 give \(d_C(2\rho N)\pm 2E_0N\). Their sum differs from \(d_C(4\rho N)\) by less than \(hm\). There are no other anchor classes in the one-block law.
\item
  Fix a physical edge \(uv\in H_C\); its ends have distinct indices by C. If both are free in \(s\), the prescribed ordered internal-edge weight is \(8\rho N/w_s^2\) (four internal edges per complete original path's two outer pieces, counted in both orders). If one end is a prescribed outer anchor and the other is free, the weight is \(1/w_s\). Otherwise it is zero. The eligible row counts for these cases are \(w^2|J_0|\pm E_0N\) and, for each anchor-free orientation, \(4\rho w |J_0|\pm2E_0N\), by §2 and (D-old). Thus the total weight is \(16\rho |J_0|/N\) up to \(10^3(E_0+1/N)/\delta_-^2\), accounting for both \(w_s\) denominators. The main term differs from \(d_C-d_D\) by at most \(100/N\), by (D-edges) and \(m=N-1\). All these absolute errors together are below \(h\) by (D0).
\end{enumerate}

\emph{Matching for Prescribed Paths} supplies one simultaneous packing with all the vacancy tests listed next. The exact physical density drops by (D-edges). Each affected row acquires its \(6\rho N\) distinct interior labels within \(W_s\). Apart from quota bookkeeping, the old and new anchor positions are not moved.

\subsubsection{4. Carrying every test through the outer packing}\label{src-local:Stage-D:carrying-every-test-through-the-outer-packing}

For the \emph{Matching for Prescribed Paths} tests all restrictions before the outer packing, including the new terminal indices, are now deterministic. Physical edge survival has target ratio \(d_D/d_C\); for each tested free slot in \(J_0\) the target ratio is \(1-6\rho N/w_s\). This differs from \(w'/w\) by at most \(2/(\delta_- N)\), where \(w'=\delta+2\rho\) is the new full-host free fraction. A deterministic unchanged constraint is not charged a vacancy factor.

\begin{itemize}
\tightlist
\item
  \textbf{Quasi 1.} In the paired-index count restrict to indices admitted before the outer packing, including every terminal-index test. Multiply their predicted survival by the physical ratio for each edge and by the slot ratio for each tested free label in an affected row. If both labels of the candidate index are among fixed neighborhood labels, drop that term before calling \emph{Matching for Prescribed Paths} and restore it at cost within its stated additive error. This is exactly the paired-index test of \emph{Matching for Prescribed Paths} §4. Substituting \(w'/w\) makes the leading \(w\)-factors become \(w'\); substituting \(d_D/d_C\) gives the desired \(d_D\).
\item
  \textbf{Quasi 2--3.} The anchor classes and their pair types are unchanged by the outer placements.
\item
  \textbf{Quasi 4--5.} At a still-free vertex, thin its early-\(D\) neighbor counts into each specified index side or anchor side using its physical star, restricted to the fixed target class. The ratio converts \(d_C |I_s^-|\) and \(d_C|A_s^a\cap V_b|\) into their \(d_D\) targets. A zero anchor class remains empty.
\item
  \textbf{Quasi 6.} For \(J_0\), first count each all-free test (with the indicated terminal conditions) by \emph{Matching for Prescribed Paths}'s row-slot test. It multiplies the old target free fraction \(w\) by \(w'/w\) for each tested label. To request occupied labels as well, expand their complementary free indicators by inclusion--exclusion. There are at most \(2^{L_D}\) terms, each testing at most \(k\) sites and the original terminal restrictions. The main terms sum to \(|J_0|(w')^{|S_1|}(1-w')^{|S_2|}(2\rho)^{|T|}\), and sum the absolute errors. In the other groups all these counts are unchanged.
\item
  \textbf{Quasi 7--8.} Anchor counts do not change. Its \(J_0\) anchor-free count thins the \(2\rho w|J_0|\) test of §2, by the same row-slot test with one free label; it becomes \(2\rho w'|J_0|\). In other groups the anchor-free counts do not change.
\end{itemize}

Each direct test here differs from its target by at most \((2Q^2h+10E_0)N\): use \emph{Matching for Prescribed Paths} §4, the additive sampling errors above, and telescope at most \(4k\) normalized factors for the \(O(1/N)\) corrections. The expansion in Quasi 6 multiplies this error by at most \(2^{L_D}\). The switch to active sizes and denominators in Definitions 28 and 32 costs at most \(20(k+1)\) more in a target count: the sets themselves do not change upon removing \(o\), each normalized factor changes by at most \(2/N\), and at most \(3k\) such factors occur. These errors divided by \(bN\) are below \(\gamma_D/10\) by (D0). In particular the joint guest tests match the actual surviving sets and not independent fixed marginals inferred from degree. The collection is within the factor, star, and test-count bounds of \emph{Matching for Prescribed Paths} §4.

Finally let \(r_s\) denote surviving post-C requests in \(J_1,J_2\). The edge count is exactly \(3\rho N|J_0|+11\sum_{J_1}r_s+7\sum_{J_2}r_s\). For A (23) substitute \(\rho=\lambda-1/N\), \(|r_s-\sigma_1N|\le N^{0.6}\) in \(J_1\) and \(|r_s-\lambda N|\le N^{0.6}\) in \(J_2\). Replacing \(m(m-1)\) by \(N^2\) and doing these substitutions costs at most \(100\lambda_-^{-2}N^{-0.4}\) relatively, below \(\xi\) by \(N\ge B_*^{20}\). This proves the exact and estimated density statements with no use of A's sufficiently-large-order threshold for D.


\subsection{Embedding the Seven-Edge Requests}\label{src:Stage-E}
This replaces the side-allocation and packing arguments for \href{https://arxiv.org/html/2106.11720v3}{Allen et al., v3, Lemma 36} (A). Only the two central side bits of each seven-edge path have a nonuniform joint law. One of those bits can repair both quotas while preserving every sampled anchor type.

\subsubsection{1. Constants, data and projection}\label{src-local:Stage-E:constants-data-and-projection}

Use the \hyperref[src:Path-AB]{Reserve and Parity Correction} parameters and their fixed positive lower bounds. In particular \(N=2n+1\), \(m=N-1\) is the active order with two equal parts \(V_-,V_+\), \(0<\delta\le .01,\ \lambda\le\delta/100,\ \sigma_0\le\lambda/10^4,\ \sigma_1\le\sigma_0/10\). Take \(L_D\ge L_E\ge20\) and \(0<\gamma_E\le .01\), and set \FitDisplay{
 k=2L_E,\quad \tau=\min(.001,\sigma_{1,-},\sigma_{0,-}\lambda_-,\delta_-)/10,
 \qquad Q=(100k/\tau)^{10}.
} In addition to \hyperref[src:Path-PN]{Matching for Prescribed Paths}, condition (D1) at \(k,\tau,h\), require \FitDisplay{
 0<\gamma=\gamma_D\le 10^{-20}\gamma_E\tau^{20k+30}Q^{-5},
 \quad h=10^6\gamma/\tau^3,\quad
 m\ge (10^5/\gamma)^{20}
  .                 \qquad\text{(E1)}
} In particular \(h\le\tau/Q^3\), \(k m^{-.4}\le\gamma^2\). All displayed size requirements persist at larger orders. These are sufficient bounds, not estimates of the smallest feasible choice.

Suppose D gives A Definition 32, parameters \((\gamma_D,L_D,d_D,d_D)\) on the active host \(H_D\) with density \(d_D\). There is no same-index crossing edge. Retain the exact counts in \textbf{original} order \(N\):

\begin{itemize}
\tightlist
\item
  \(J_0\): \(\sigma_0N\) guests each with \(\lambda^*N=\lambda N-1\) paths of length three, anchored at matched pairs indexed by \(I_s\); total \(r_0=\sigma_0\lambda^*N^2\).
\item
  \(J_1\): \(\sigma_1N\) guests each with between \(\sigma_1N-N^{.6}\) and \(\sigma_1N\) length-eleven paths; total \(r_1=j_{--}+j_{++}+j_{-+}\), classified by anchor sides.
\item
  \(J_2\): \(f=(\lambda-\sigma_0-\sigma_1)N\) guests, with \(q_s\in[\lambda N-N^{.6},\lambda N]\) length-seven paths each, \(q=\sum_s q_s\).
\end{itemize}

Thus \(e(H_D)=7q+3r_0+11r_1\), and the degree parity at each vertex equals the parity of its outstanding anchors. For each guest with \(q'_s\) paths of length \(\ell_s\), the full image mask has complement of size \(\delta N+(\ell_s-1)q'_s\). Write \(U_s\) for its intersection with the active host. The active complement loses zero or one label. A full versus active normalized mask or complement changes by at most \(2/N\); both alternatives have size fraction at least \(\delta_-/2\). The ratio for any nonempty anchor or index fraction is \(N/m\) or its inverse. Thus conversion of a product with up to \(3L_E\) mask/index or anchor factors, including an outside cardinality, costs at most \(\exp(30L_E/(\delta_- N))-1\le\gamma\) relatively, by (E1). This also applies termwise to positive sums. Hence we use active-order tests of orders through \(L_E\) with error at most \(3\gamma\) if input is in either convention. No projection modifies \(r_0,r_1,q,j_{ab}\).

\subsubsection{2. Expected counts and exact repair}\label{src-local:Stage-E:expected-counts-and-exact-repair}

For \(a\in\{-,+\}\) set the target residual counts \FitDisplay{
 T_{aa}=r_0+3r_1-j_{aa},\qquad T_{-+}=r_0+6r_1-j_{-+}.
} Let \(D_{ab}\) be the actual initial block count minus \(T_{ab}\); \(d_{ab},d'_{ab}\) are the corresponding initial and target residual densities with denominators from \emph{Matching for Prescribed Paths}. Write \FitDisplay{
 d^*_{aa}=8\lambda^*\sigma_0+22\sigma_1^2,\qquad
 d^*_{-+}=4\lambda^*\sigma_0+22\sigma_1^2 .
} By the one-label index counts, averaging degrees into each part gives \(d_{ab}=(1\pm5\gamma)d_D\) (the diagonal denominator loses one neighbor). By Quasi2, \(j_{aa}=(1\pm3\gamma)r_1/4\), \(j_{-+}=(1\pm3\gamma)r_1/2\), and \(|r_1-\sigma_1^2 N^2|\le N^{1.6}\). Hence \(|d'_{ab}-d^*_{ab}|\le100\gamma\), with \(d'_{ab}\ge\tau\). Indeed \(N^{1.6}/m^2\le 3m^{-.4}\) and both denominators differ from \(N^2/8,N^2/4\) respectively by at most \(N\). We have \(q\ge .99\lambda^2N^2,\ r_0\le .00011q,\ r_1\le10^{-9}q\). Since an initial diagonal count equals \((1\pm10\gamma)e(H_D)/4\), it follows that \FitDisplay{
 D_{aa}=(1.75\pm .01)q,\qquad D_{--}+D_{++}+D_{-+}=7q.
} In particular all three demands are positive. Summing degree parity over \(V_-\), the initial crossing count is congruent to \(r_0+j_{-+}\) plus the number of \(J_2\) paths anchored across the parts. Thus \(D_{-+}\) has exactly the parity forced by the latter paths.

Fix an arbitrary direction of every \(J_2\) path, numbering positions 0 through 7. Put \(A_a\) equal to the number of its group's anchors on side \(a\), so \(A_a=(1\pm3\gamma)q\). Independently across paths choose sides at positions \(1,2,5,6\) by independent fair bits. Independently of them use the following law on positions \(3,4\): \FitDisplay{
 F_a=\frac{D_{aa}-A_a/2}{q}=1.25\pm .02,\quad
 p_{aa}=\tfrac34(F_a-1)+\tfrac14(F_{\bar a}-1),\qquad
 p_{-+}=p_{+-}=(1-p_{--}-p_{++})/2 ,
} where \(\bar a\) is the other side. These four probabilities lie in \([.2,.3]\). The five interior edges have expected diagonal count \(1+\tfrac32 p_{aa}-\tfrac12 p_{\bar a\bar a}=F_a\): the two outside pairs contribute \(1/2\), the two joins contribute the marginal at 3, and the central pair contributes \(p_{aa}\). The two anchor edges add \(A_a/2\) in aggregate. Both diagonal demands are therefore attained in expectation. For the \textbf{ordered} interior edges put \FitDisplay{
 \pi_{aa}=2F_a,\qquad \pi_{-+}=\pi_{+-}=5-F_--F_+ .
} Adding anchor edges, the ordered demand in block \(a,b\) is \((\pi_{ab}+1)q\pm3\gamma q\): the extra term is \(A_a\) on a diagonal and \(q\) off it.

Choose a simultaneous realization as follows.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each guest's ordered interior counts are within \(\gamma m\) of \(\pi_{ab}q_s\).
\item
  Group endpoints per guest by their own side \(a\) and the next two prescribed sides \(b,c\) measured from that end. Both the group size and its count adjacent to any specified \(v\in V_b\setminus U_s\) differ by at most \(\gamma m\) from one quarter of the corresponding counts for all endpoints of that guest on side \(a\).
\item
  For each ordered pair of labels \(u,v\), among guests with \(u\) an anchor and \(v\notin U_s\), the number prescribing side \(b(v)\) next to \(u\) differs from one half the eligible count by at most \(\gamma m\).
\item
  Each total diagonal count differs from \(D_{aa}\) by at most \(\gamma^2m^2\).
\item
  Each specified triple of sides at positions \(2,3,4\) occurs on at least \(q/50\) paths.
\end{enumerate}

Indeed the first three use at most \(m\) independent path trials per test with range at most ten (a guest has distinct anchors). The last two use \(q\le m^2\) trials, and every indicated triple has probability at least \(1/10\). Hoeffding and the union bound give failure probability at most \(100m^3\exp(-\gamma^4m/10^4)<1\); for the last estimate use \(q\ge .99\lambda^2 N^2\), \(\tau\le\lambda\), and for the strict inequality use (E1) and \(\log m\le\sqrt m\).

The two signed diagonal deficits have the same parity by the crossing congruence. Flip position 3 on a path whose positions 2 and 4 differ to change the two counts by \((1,-1)\) or its negative if both deficits are odd. Then flips with 2 and 4 equal can change exactly one diagonal count by \(+2\) or \(-2\) until both deficits vanish. Use each path at most once and at most \(\lceil\gamma m\rceil\) paths in a guest. Fewer than \(3\gamma^2m^2\) flips suffice; already saturated guests exclude at most \(3\gamma m^2\) paths, and these and the used paths together are fewer than \(q/50\). Property 5 therefore supplies every desired triple. Properties 2--3 are unchanged, and the error in property 1 grows to at most \(25\gamma m\) since a flip affects two edges. The remaining crossing count is exact by subtraction.

\subsubsection{3. Verify the \emph{Matching for Prescribed Paths} inputs}\label{src-local:Stage-E:verify-the-path-pn-inputs}

Write \(z=\delta+6\lambda\). For a \(J_2\) guest \(s\), Quasi1 with its mask gives \FitDisplay{
 w_{sa}=|V_a\setminus U_s|=(z\pm 10\gamma)m/2 .
} Indeed the active complement is \(\delta N+6q_s\) up to one. Its slack after the prescribed interiors is at least \(\delta m/4\), since even \(6\lambda N\) interiors all in the same part cost less than \(.07\delta m\). The same masked index test with one or two specified labels and division by the empty-label count gives the product of the appropriate \(d_{ab}\) times \(w_{sa}\), to relative \(30\gamma\). For assumption 2, sum Quasi5 for the two opposite-end sides and use property 2 above for the prescribed groups and their neighbor counts. Substituting \(d_{ab}\) for \(d_D\) costs at most \(5\gamma m\). The total absolute error is below \(20\gamma m\).

For distinct \(u\in V_a,v\in V_b\) put \FitDisplay{
 Y_{uv}=\#\{s\in J_2:u,v\notin U_s\},\qquad
 Z_{uv}=\#\{s\in J_2:u\in A_s,\ v\notin U_s\}.
} Quasi6 and Quasi8 give \(Y_{uv}=fz^2\pm 10\gamma f,\ Z_{uv}=2\lambda z f\pm 10\gamma f\) using \(|A_s|=2q_s\). The interior contribution to the sum in assumption 3 is \FitDisplay{
 \sum_{s:\ u,v\notin U_s}
 \frac{\pi_{ab}\lambda m\pm40\gamma m}{((z\pm10\gamma)m/2)^2}
 =4\pi_{ab}\lambda f/m\ \pm\ 10^4\gamma/\tau^2 ,
} with the sum restricted to \(J_2\). Here the two denominator factors may differ; factoring out \(z^2\) costs relative \(50\gamma/z\) in their reciprocal, and \(0\le\pi_{ab}\le10\). By property 3 the anchor contribution from \(u\) counts \(Z_{uv}/2\pm\gamma m\) roles with weight \(2/((z\pm10\gamma)m)\), hence equals \(2\lambda f/m\pm100\gamma/\tau^2\). The same bound holds at \(v\). The sum is consequently \(4(\pi_{ab}+1)\lambda f/m\pm 2\cdot10^4\gamma/\tau^2\). For comparison, divide the ordered demand from §2 by \(m^2/4\) and use \(|q-\lambda m f|\le 3m^{1.6}\). This differs from \(d_{ab}-d'_{ab}\) by at most \(2/m\) from diagonal normalization, and from \(4(\pi_{ab}+1)\lambda f/m\) by at most \(200\gamma\). The total error is below \(h\). Thus the path lemma applies.

\subsubsection{4. Transfer all tests and exact counts}\label{src-local:Stage-E:transfer-all-tests-and-exact-counts}

Only \(J_2\) is packed. The two surviving groups keep their old \(U_s,A_s,I_s\) and anchored paths. For Quasi1 take every initial admissible index set of A Definition 28 for those groups, with the five specified sets each of size at most \(L_E\). Its membership restrictions remain fixed, while each required physical edge must survive. The paired-index test of \emph{Matching for Prescribed Paths} §4 predicts the old count times one factor \(d'_{ab}/d_{ab}\) per required edge, to additive \(2Q^2hm\). The same bound holds for Quasi4 and Quasi5 by the single-star tests with the prescribed index-side or anchor-side support. Empty supports give exact zero. In Quasi5 on \(J_0\), the only nonempty supports are whole index sides. In \(J_1\) every support has at least \(\sigma_{1,-}m/8\) vertices by Quasi2. Thus no relative guarantee on arbitrary tiny weights is being used.

The new reference counts substitute \(d^*_{ab}\) for the initial density factors \(d_D\). Each ratio \(d_Dd'_{ab}/(d_{ab}d^*_{ab})\) differs from one by at most \(300\gamma/\tau\). There are at most \(2L_E\) such factors, so the multiplicative error including the initial \(3\gamma\) is at most \(1000 k\gamma/\tau\). All positive reference counts in these tests are at least \(\tau^{10k}m\): in the paired-index formula the outside factor is \(m/2\), with at most \(2L_E\) density, \(2L_E\) free-mask and \(L_E\) index factors, each at least \(\tau\). The single-star counts use the support sizes just checked. By (E1) \FitDisplay{
 1000k\gamma/\tau+2Q^2h/\tau^{10k}<\gamma_E/10 .
} Quasi2,3,6,7,8 are unchanged on the retained groups. This gives the complete setup through order \(L_E\), with room for the projection at either end of the step. All paths respect prescribed anchors and avoid occupied sites, and exact side counts leave \(T_{--},T_{++},T_{-+}\). Each completed path changes the degree parity at just its anchors and removes exactly those two outstanding incidences. The same-index crossing edges stay absent. These are the inputs to \hyperref[src:Stage-F]{Balancing the Three Physical Blocks}.


\subsection{Balancing the Three Physical Blocks}\label{src:Stage-F}
This is conditional on the calibrated Stage E output, \textbf{not} a bound for achieving that output. It proves the conclusion of \href{https://arxiv.org/html/2106.11720v3}{Allen et al., v3} (A), Lemma 37, by the side patterns of A §13 with an additional random choice. This avoids charging a worst-case additive degree loss against the smallest high-order test: that loss would force an extra exponential dependence on the test order in choosing \(\sigma_1\).

\subsubsection{1. Parameters and input}\label{src-local:Stage-F:parameters-and-input}

Use host order \(N\) (A's \(n\)), active order \(M=2\lfloor N/2\rfloor\), and the rounded fractions of \hyperref[src:Path-AB]{Reserve and Parity Correction}, with \(0<\delta\le .01,\ \lambda\le\delta/100,\ \sigma_0\le\lambda/10^4,\ \sigma_1\le\sigma_0/10\). Subscripts minus denote fixed positive lower endpoints for the rounding intervals. Set \FitDisplay{
 L=L_F\le L_E,\quad L\ge 20,\quad
 \alpha=\sigma_{0,-}\lambda_-/2,\quad
 \chi=\alpha^2\delta_-,\quad
 B=(4\alpha)^{2L}\delta_-^{2L}\lambda_-^L.
} Given \(0<\gamma_F\le .01\), require \FitDisplay{
 \sigma_1\le \frac{\chi\gamma_F}{10^5 L},\qquad
 0<\mu=\gamma_E\le
 \min\left(\frac{\gamma_F}{100},\frac{\chi\delta_-^2\sigma_{1,-}^2}{10^4}\right).
} Impose the first condition on the \textbf{upper} endpoint before fixing \(\mu\). A sufficient additional threshold is \FitDisplay{
 N\ge N_F=\left\lceil\max\left\{\frac{100L}{\mu\delta_-},
       \left(\frac{2}{\sigma_{1,-}}\right)^3,
       \left(\frac{10^5 L^2}{\gamma_F B}\right)^2\right\}\right\rceil . \qquad\text{(F1)}
} No unspecified sufficiently-large-order proviso will be used inside this step.

Assume A Lemma 36's output with the earlier counts and parity, as follows. Two equal active sides are labelled by paired indices; \(J_0\) has \(\sigma_0N\) guests each with \(\lambda^*N\) terminal-pair paths of length three, where \(\lambda^*=\lambda-(N-M)/N\). Guest images in this group are unchanged throughout F. The \(\sigma_1N\) guests in \(J_1\) each still need between \(\sigma_1N-N^{.6}\) and \(\sigma_1N\) disjoint anchored paths of length eleven. The lower bound is at least \(\sigma_1N/2\) by (F1). In every such guest at least \(\delta N\) positions remain unoccupied. The unused graph \(H_E\) has no matching-index crossing edge and satisfies A (25)'s exact counts. Its degree at each vertex equals the number of outstanding anchors there modulo two: this follows from Stage B, since adding a complete path or either outer piece of a path changes both parities at the endpoints, and neither at internal vertices.

Write \(a=\lambda^*\sigma_0\ge\alpha\). Require the A Definition 32 setup with error \(\mu\), order \(L_E\), and within- and cross-density parameters \(8a+22\sigma_1^2,\ 4a+22\sigma_1^2\). In the tests on the active graph use \(M\) and the active images, with the optional extra host removed. Equivalently the \(N\)-normalized convention of A §13 may be used throughout. For comparison, each mask cardinality changes by at most one, and each tested mask fraction or its complement by at most \(2/N\). All nonzero mask factors here are at least \(\delta_-/2\); the anchor factors involving \(I_s\) change by the common ratio \(N/M\). In products with at most \(3L\) such factors plus the outside cardinality, the ratio changes by at most \(\exp(30L/(N\delta_-))-1<\mu\) under (F1). Thus either input convention gives the tests below with error at most \(3\mu\) in the \(N\)-normalization, and the final argument has slack for either output convention.

\subsubsection{2. Deterministic path choices}\label{src-local:Stage-F:deterministic-path-choices}

At \(v\) let \(t(v)\) count the anchors of the length-three paths, and \(j(v),k(v)\) the pending eleven-edge paths anchored at \(v\) with other end respectively on the same and opposite side. Track \FitDisplay{
 D(v)=\deg_{\rm same}(v)-\deg_{\rm cross}(v)-t(v)+j(v)-k(v)
} in the current unused graph. Initially \(D(v)\) is even and its sum on each side is zero. In fact on the minus side the edge part of the sum is \(aN^2-2j_{--}+j_{-+}\) by (25), where \(j_{bc}\) counts paths by endpoint sides. Subtract \(aN^2\) and add \(2j_{--}-j_{-+}\); the other side is symmetric. Moreover \(|D(v)|\le4\mu N\). The two degree centers differ by \(2aN\), the center of \(t(v)\). The two counts \(j(v),k(v)\) have the \textbf{same} center \(\sum_{s\in J_1}|A_s|/(2N)\le\sigma_1^2N\), using the actual surviving path counts. The sum of all five centers is at most \((8a+24\sigma_1^2)N<N\), giving the bound from the setup errors.

While some discrepancy is nonzero, choose \(u,w\) on one side with positive and negative discrepancy. Spend a path of a guest avoiding both in its \textbf{current} image. Use the table below, numbering vertices from 1 through 12. In a correction call the side of \(u,w\) is called minus; in an ordinary call the signs may be interchanged. Reverse the path if needed. The two endpoints were already fixed.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2143}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2143}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2857}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2857}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Type
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sides in order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Positions of \(u,w\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Counts within minus, within plus, across
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
correction & ``--++-++---++'' & 9,5 & 3,3,5 \\
correction & ``-++-++---++-'' & 8,4 & 2,3,6 \\
correction & ``+---++-++--+'' & 3,7 & 3,2,6 \\
ordinary & ``--++--++--++'' & none & 3,3,5 \\
ordinary & ``-++--++--++-'' & none & 2,3,6 \\
\end{longtable}

The end edges cross exactly when the two anchors are on the same side, cancelling the update to \(j-k\). Each free internal vertex has one edge of each kind. Vertex \(u\) uses two same-side edges, \(w\) two crossing edges. Thus the sum of absolute discrepancies decreases by four per correction and reaches zero in at most \(\mu N^2\) steps. Spend remaining paths ordinarily with no discrepancy change. Subtraction from (25) leaves exactly \(aN^2\) edges in each of the three pools, with \(D=0\) giving A (27).

Here is why the choices can always be made. Expose the free internal positions in path order, using \textbf{uniform random} choices amongst the permissible vertices. A specified side intersected with the unused positions of the guest and the required one or two previously fixed neighbour constraints has at least \(4\chi N\) initial candidates by index quasirandomness: use a single guest mask, and the two edge factors are each at least \(4\alpha\). Prior steps remove at most \(4\sigma_1N\) by edge use (at most two incident edges per guest) and \(10\sigma_1N\) by that guest's new positions. Omit the at most twelve current path positions, including both prescribed internal ones if present. During correction only, avoid vertices already used as free internal positions at least \(20\mu N/\chi\) times. There are at most \(\chi N/2\) such vertices by the correction count. This always leaves at least \(\chi N\) choices by (F1). The table has no adjacent fixed positions, so each edge is checked, and vertex injectivity makes the path itself edge-simple.

A site is prescribed for discrepancy correction at most \(2\mu N\) times, and used freely during correction at most \(20\mu N/\chi+1\) times. Hence it belongs to at most \(24\mu N/\chi\) newly expanded guest images during correction, \textbf{not counting} appearances that already were anchors. Initially at least \(\delta^2\sigma_1N/2\) guests of \(J_1\) avoid any proposed \(u,w\) by Definition 32's image-pattern test. At least \(.4\delta^2\sigma_1 N\) still avoid both after subtracting \(48\mu N/\chi\). These guests began with at least \(.2\delta^2\sigma_1^2N^2\) paths between them; fewer than this have been spent. This proves availability inductively. All path and discrepancy selections before exposing the free positions at a step can follow fixed tie-breaking rules.

\subsubsection{3. Simultaneous preservation without exponentially small deletion rates}\label{src-local:Stage-F:simultaneous-preservation-without-exponentially-small-deletion-rates}

Use the Stage E sets for the following tests on \(J_0\) only, frozen before making any choices. For each A Definition 28 index test with five sets of size at most \(L\), let \(Y\) be the sites on either one of the two sides at the indices counted by that test. Also include the sets actually counted in Definition 32's fourth and fifth conditions (neighbours in the prescribed anchors or indexed positions). Omit identically empty targets. Each \(Y\) has size at least \(BN/4\): the index expectation uses at most \(2L\) density factors at least \(4\alpha\), \(2L\) free-mask factors at least \(\delta_-\), and \(L\) index factors at least \(\lambda_-\), times \(N/2\) in the full-order convention. The single-neighbourhood expectations use either zero or the full \(\lambda^*N\) anchors on the designated side since every terminal pair crosses. In all, there are fewer than \((4N)^{9L}\) pairs of a host \(x\) and a test set \(Y\), since each of the five sets has at most \((2N)^L\) choices and the single-neighbourhood tests add at most \(16N^3\) sets.

For such a pair \(x,Y\) let \(X_i\) indicate that path \(i\) consumes an edge \(xy\) for some \(y\in Y\). Conditional on the past just before its free choices, the fixed positions (anchors and any two prescribed internal sites) are known. Each prescribed label on a free position has conditional probability at most \(1/(\chi N)\), and two prescribed labels on two free positions cost at most \(1/(\chi N)^2\) by successive conditioning. A host is fixed on at most \((\sigma_1+2\mu)N\le2\sigma_1N\) paths overall, as it is an anchor at most once per guest. Sum the conditional hit probabilities along any history. Edges with \(x\) fixed have at most two neighbours per such path; edges with the other end fixed use at most \(2\sigma_1N|Y|\) such fixed positions, each of degree at most two. There are at most \(\sigma_1^2N^2\) paths with eleven edges each and two possible orientations. Hence \FitDisplay{
 \sum_i {\mathbb E}_{i-1}X_i
 \le \left(8\sigma_1/\chi+22\sigma_1^2/\chi^2\right)|Y|
 \le \gamma_F |Y|/(1000L).
} For adapted indicators with conditional means summing to at most \(A_0\), the exponential supermartingale bound is \(\Pr(\sum X_i\ge b)\le\exp((\mathrm e-1)A_0-b)\), obtained by multiplying conditional moment bounds. Taking \(b=\gamma_F|Y|/(100L)\) gives failure at most \(\exp(-\gamma_F BN/(800L))\). The union bound is less than one by (F1) and \(\log(4N)\le2\sqrt N\). Fix a simultaneous success.

Each hit costs at most two edges. Thus any index test loses at most \(2L\cdot2\gamma_F/(100L)\) times its initial count; a single-neighbourhood test loses still less. The corresponding target changes only by replacing the density factors with \(8a,4a\). Its old-to-new ratio lies between one and \FitDisplay{
 (1+22\sigma_1^2/(4\alpha))^{2L}
 \le\exp(11L\sigma_1^2/\alpha)\le1+\gamma_F/100.
} Combining the original relative error at most \(3\mu\), this target change and the deletion loss gives relative error below \(\gamma_F/2\). The remaining conditions are unchanged on \(J_0\) or vacuous after removing \(J_1\). This leaves room for the normalization comparison in §1 and proves A Lemma 37 with the stated host threshold. The next input is the chest construction of A §14, not a claim that the design theorem itself has been made numerical.


\subsection{A quantitative substitute for the path-packing step in D and E}\label{src:Path-PN}
This replaces the \textbf{uses} of Lemma 42 of \href{https://arxiv.org/html/2106.11720v3}{Allen et al., v3} (A) in Stages D and E. We give a simultaneous existence result for predetermined tests, not a distributional claim about their sequential algorithm. In particular we require \textbf{additive} accuracy for arbitrary neighborhood weights; relative accuracy will only be used at large baseline counts. A single matching call suffices. No constant of A's Lemmas 40 or 42 is an input.

\subsubsection{1. Interface}\label{src-local:Path-PN:interface}

Use even order \(m\), two equal parts \(V_-,V_+\), at most \(m\) path forests indexed by \(s\). Each consists of disjoint paths on 5 to \(k\) vertices, \(k\ge5\). For each forest both endpoints of each path are prescribed at distinct host labels in \(U_s\) (distinct throughout that forest); all other positions, called interior, have prescribed parts and must avoid \(U_s\). Write \(W_{sa}=V_a\setminus U_s,\ w_{sa}=|W_{sa}|\), and \(g_{sa}\) for the number of interior positions prescribed to part \(a\). Write \(d_{ab}\) for the density of the host graph \(H\) in block \(ab\), and \(d'_{ab}\) for the density after subtracting all prescribed edge counts in this block. For \(a=b\) divide by \(\binom{m/2}2\), and for \(a\ne b\) by \(m^2/4\). Assume \FitDisplay{
  0<\tau\le .01,\quad d'_{ab}\ge\tau,\quad w_{sa}-g_{sa}\ge\tau m,\qquad
  Q=(100k/\tau)^{10},\quad 0<h\le\tau/Q^3.
} We use three distribution assumptions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The number of common neighbors in \(W_{sa}\) of one or two distinct labels is \((1\pm h)w_{sa}\prod_x d_{a,b(x)}\), with \(b(x)\) the part of label \(x\).
\item
  In one forest group its endpoints by the prescribed parts \(a,b,c\) of the endpoint, next and second-next positions. For any \(v\in W_{sb}\), the number of endpoints of such a group adjacent to \(v\) equals \(d_{ab}\) times its size, with absolute error at most \(hm\). This is the additive form of A Definition 39.
\item
  Use the \(w_{uv;s}\) in A Definition 41: if \(u\in W_{sa},v\in W_{sb}\), use the number of ordered interior edge roles \(a,b\) divided by \(w_{sa}w_{sb}\). If \(u\) is an endpoint with next position on side \(b\) and \(v\in W_{sb}\), use \(1/w_{sb}\), and symmetrically with \(u,v\) interchanged. Otherwise use zero. For \(uv\in E(H)\) require \FitDisplay{
   \left|\sum_s w_{uv;s}-(d_{ab}-d'_{ab})\right|\le h.
  } The ordered-edge main term of A (31) differs from this target by at most \(2/m\) in a diagonal block, and is equal off diagonal.
\end{enumerate}

Define a \textbf{vacancy} to be the indicator that an edge of \(H\) is not used, or that a slot \((s,y)\), \(y\in W_{sa}\), is not used. The target values are \(d'_{ab}/d_{ab}\) and \(1-g_{sa}/w_{sa}\), respectively. Permit at most \(m^{10k+20}\) predetermined tests; each sums at most \(m\) products of at most \(4k\) distinct vacancy indicators with coefficients of modulus at most one. A token occurs in at most \(4k\) terms per test. In any one test its tokens are covered by at most \(4k\) stars: physical edges incident at one label, slots of one forest, or slots at one label.

Put \FitDisplay{
 Z=Qh^{-2k},\qquad \mu=(h/(100kZ))^4 .
} Use \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} with \(B=4k+4,C=20k+100,\alpha=\mu\), returning \(\kappa_{\rm PN},m_{\rm PN}\). Require \FitDisplay{
 m\ge\max\{(Z/h)^{10},m_{\rm PN},(8Q/\kappa_{\rm PN})^2\}.      \qquad\text{(D1)}
} \textbf{Conclusion.} The paths can be packed, extending all prescribed placements with the required parts and injectivity, and every test differs by at most \(Q^2hm\) from the sum of the products of its target values.

\subsubsection{2. Fractional path laws}\label{src-local:Path-PN:fractional-path-laws}

For each path use the uniform law on all its legal embeddings, ignoring other paths. The count is positive. Indeed expose the interior positions one at a time. Each step has zero, one or two prescribed earlier neighbors; their labels are distinct. Its number of choices is the appropriate free-set size times the product of the corresponding densities, within relative error \(2h\), since deleting previously used labels costs at most \(k\) out of a reference count at least \(\tau^3 m\). The same calculation after fixing \(j\le3\) distinct interior positions at permitted distinct labels gives their probability \FitDisplay{
  (1\pm10kh)\prod_{x\ \rm fixed} w_{s,b(x)}^{-1}
       \prod_{e\ \rm already\ forced}d_{b(e)}^{-1}.                 \qquad\text{(D2)}
} The second product accounts for edges with both labels specified, including fixed endpoints, and \(b(e)\) is the corresponding block. A missing forced edge gives probability zero. Indeed these factors remain when dividing the two counts, with at most \(k\) multiplicative errors in each. In particular the bound is \(2\tau^{-3j}m^{-j}\). Here endpoints are not included in the first product.

For a slot \((s,u)\) the sum of the probabilities of using it is \(g_{sa}/w_{sa}\pm Qh\). In (D2) a position not next to an anchor contributes \(1/w_{sa}\) before the relative error. At a position next to an anchor, the extra factor is adjacency divided by its block density. Summing this factor over the at most four endpoint types with that next side costs at most \(4hm/\tau\) in additive count error, by assumption 2, then divide by \(w_{sa}\).

At a fixed edge \(uv\in H\), the contribution of forest \(s\) is \FitDisplay{
 w_{uv;s}/d_{ab}\ \pm\ 200 k h/(\tau^4m).
} For an endpoint edge apply (D2) to its neighbor; for an interior edge fix the two positions in order, counting both orders in a diagonal block. There is at most \textbf{one} adjacent endpoint since each path has at least four edges. In that case the extra adjacency factor averages to one up to assumption 2: the ordered edge also specifies the second-next side. Summing the adjacency errors before division by \(d_{ab}w_{sa}w_{sb}\) costs at most \(4hm/\tau\) over the two directions and two endpoint sides. The relative \(10kh\) errors in (D2) fit the displayed bound since there are at most \(2m\) ordered edge roles. Summing over forests and applying assumption 3 gives physical usage \(1-d'_{ab}/d_{ab}\pm Qh\). Thus every physical and slot token has total at most \(1-\tau+Qh\).

Make a path token for each path, of mass one; an embedding uses that token, its interior slots and all its edges. Every two distinct tokens have mass at most \(Q/m\) in common. With a path token this follows from (D2). Two slots require two distinct labels in the same forest with at most \(m\) paths. A slot and an edge similarly require two labels unless it is an attachment at a prescribed endpoint of that forest (at most two such paths). Two physical edges with three or more interior labels cost the three-position bound over at most \(m^2\) paths. If at most two labels are interior an endpoint must be among the four given labels, leaving at most \(4m\) paths, and a single interior label cannot suffice since no interior vertex touches both endpoints. At most \(4k^2\) choices of roles and directions are needed in each calculation, giving the claimed cap.

\subsubsection{3. Reserving repairs, rounding and filling}\label{src-local:Path-PN:reserving-repairs-rounding-and-filling}

Independently reserve each physical and slot token with probability \(h\), not the path tokens. Give each embedding its old weight times the product over its resources of \(\mathbf1_{\rm unreserved}/(1-h)\). Also make a separate backup weight using \(\mathbf1_{\rm reserved}/h\). The predictions of the two total masses for each path are both one. The ordinary mass on a resource, conditional on its not being reserved, has expectation equal to its original load divided by \(1-h\).

All these totals can be attained within \(h\), with at most \(2hm\) reserved tokens in each star. To see this, in a mass calculation fix the path token or condition on the tested resource bit. Changing one other resource bit changes the mass by at most \(Z/m\) by the pair cap, since each assignment has at most \(2k\) resources. The sum of all these change bounds is at most \(2kh^{-2k}\), by summing over the incident assignments of original total at most one. The sum of their squares is at most \(Z^3/m\). Bounded differences at tolerance \(h\) gives failure at most \(2\exp(-h^2m/(2Z^3))\) per total. For star sizes, Hoeffding gives failure at most \(\exp(-2h^2m)\) per star. There are fewer than \(20m^2\) tests here, so (D1) suffices.

Normalize both path laws separately. Ordinary weights have total one per path, each resource load at most one (on an unreserved resource within \(4Qh\) of the target \textbf{usage}), and pair cap \(4Q/m\), by \((1-h)^{-2k}/(1-h)\le 2\). Apply PN to the ordinary law. The pair requirement follows from (D1) and \(\log m\le\sqrt m\). Assignment rank is at most \(2k\), each edge has at least two tokens, and the hypergraph has at most \(m^{k+2}\) assignments. Include the vacancy tests, with isolated reserved tokens constantly vacant. Also test unmatched paths within each forest and at each prescribed endpoint label, at most \(m\) summands per test. The PN sizes above cover these counts. We obtain at most \(\mu m\) unplaced paths in each forest and at each endpoint label. For a vacancy test, terms using any reserved token number at most \(32k^2hm\) by the star and incidence conditions. Other terms have total prediction change at most \(16k Qhm\) by telescoping products, plus \(\mu m\) for the PN error.

Place the missed paths successively under their backup laws. Avoid all prior backup slots and edges and any host used at least \(\lceil\sqrt\mu m\rceil\) times as a backup interior site. Under the normalized backup law, any prescribed one- or two-position probability is at most \(2Z/m^j\) for \(j=1,2\), by (D2) and the denominator bound. There are at most \(k\sqrt\mu m\) saturated hosts, at most \(k\mu m\) previously used backup slots in the current forest, at most \(k\mu m^2\) used backup edges, and at most \(\mu m+2\lceil\sqrt\mu m\rceil\) such edges at any one endpoint. A union bound over the interior positions, the two attachment edges and the at most \(k\) internal edges gives collision probability at most \(100 Z k^2\sqrt\mu<1/2\). Thus all repairs are possible. In any given star fewer than \(6k\sqrt\mu m\) tokens have changed, perturbing a test by at most \(96 k^3\sqrt\mu m\). This proves the claimed error \(Q^2 h m\), and the actual agreement of the block densities with \(d'\) follows from the prescribed sides.

\subsubsection{4. Exact tests needed from A Lemma 42}\label{src-local:Path-PN:exact-tests-needed-from-a-lemma-42}

For the simultaneous collection in D or E, all sets and the pairing are fixed before this packing. Retain an additive \(2Q^2hm\) error in the following formulas; relative error at a baseline of at least \(t m\) is therefore at most \(2Q^2 h/t\).

\begin{itemize}
\tightlist
\item
  Block common-neighbor counts are products of physical vacancies, for each candidate starting label. Weight sums at \(N_H(u)\cap V_a\) use just the star at \(u\), with the indicator of the prescribed anchor subset as coefficient. The predicted ratio on that block is \(d'_{b(u)a}/d_{b(u)a}\). These are the only weight functions needed in A Claims 34.8 and 36.8; no concentration for arbitrarily small local weights is asserted.
\item
  For A's paired-index test, start with the initial admissible indices \(X\), incorporating any unchanged label, forbidden-set and index restrictions. At each index multiply the appropriate \(H\)-edge vacancies and the still-free slot indicators at the two labels, for the forests being embedded. Each physical token can occur for at most two indices. If both labels of the pair are among the fixed neighborhood names, a physical edge could occur twice in that term: drop at most \(2k\) such indices before applying PN, and restore them with additive cost at most \(2k\). Repeated use of a slot is unnecessary. Thus the prediction is \(|X|\) times precisely the appropriate block-density ratios per edge and the free-site ratios \(1-g_{sa}/w_{sa}\) per slot.
\item
  For a set \(Y\) of eligible forests count those in which a fixed set of labels remains free by multiplying their slot vacancies. Restrict \(Y\) to the initially free forests as in the applications. The prediction is the sum over \(s\in Y\) of the products of the corresponding free-site ratios. This works with additional deterministic restrictions on \(Y\), in particular the index conditions of A (87).
\end{itemize}

For these counts use \(k\) at least twice the setup order and at least the maximum path order. At most \(4k\) factors and \(4k\) stars occur in a test. Even including all the fixed sets of names and group choices in A Claims 34.6--10 and 36.6--9, the counts need no more than \(m^{10k+20}\) tests (at most five sets of at most \(k\) labels, plus a forest or two host indices). There is no union bound over all pairings or arbitrary subsets of positive density. The three bullets give the relevant simultaneous post-packing conclusions without interpreting A's algorithmic probability as an independent hypothesis.

\textbf{One-block option for D.} The same proof works with just one part of size \(m\), ignoring side prescriptions. Use its density \(d\), residual density \(d'\), global free sets and the corresponding one-part anchor and ordered-role counts. The diagonal ordered main term is then \((1-1/m)(d-d')\). Paired-index tests still use the given two labels of each index, with target \(d'/d\) for all physical vacancies and the global \(1-g_s/w_s\) for each free-site test. Side-subset counts are recovered by restricting the initial summands deterministically. This variant removes the need for random side assignment when the target is block-symmetric.


\subsection{Relative correction at F using crossing paths}\label{src:Crossing-F}
This supplement replaces the tolerance window and the choices for filling the paths in \hyperref[src:Stage-F]{Balancing the Three Physical Blocks}, not the discrepancy identity or exact targets. Use \emph{Carry Only the Index and Guest Tests That G Consumes} with \(L=l=4\) or \(5\). The input tests need not include anchor-set adjacency (Quasi 5) on \(J_1\), as in \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}.

Write \(d=\lambda_-\sigma_{0,-}\), \(\chi=d^2\delta_-/4\) as in F, \(a=\lambda^*\sigma_0\) here. Assume \(d\le\delta_-^2/100\) and keep the old input sizes with half-endpoint rounding. Thus \(d/2\le a\le4d\). Use \FitDisplay{
 \sigma_{1,+}\le10^{-6}d^2\delta_-,
 \qquad
 \sigma_{1,+}^2\le10^{-60}\gamma_F d\delta_-^2,
 \qquad
 0<\mu=\gamma_E\le10^{-6}\sigma_{1,-}^2.                  \qquad\text{(CF)}
} Keep (F1), also requiring \(N\ge 10^{10}/(\mu d^2\delta_-)\). These conditions replace (TF) and the two smallness restrictions on \(\sigma_1,\mu\) in Stage F §1. In particular \(\mu<\gamma_F/100\). The convention and projection estimates in F still hold.

\subsubsection{1. Use only crossing paths for discrepancy correction}\label{src-local:Crossing-F:use-only-crossing-paths-for-discrepancy-correction}

In Stage F §2 the sum of the five centers used to bound \(|D(v)|\) is at most \((8a+24\sigma_1^2)N\le56dN\). Thus \(|D(v)|\le200\mu dN\) by the same relative-error calculation. Set \(r=100\mu d\). Summing the absolute discrepancies and using the decrease by four gives at most \(rN^2\) correction paths. A site is prescribed for correction at most \(rN\) times. Initially each site is an anchor on at most \(3\sigma_1^2N\) paths by the \(j,k\) count of \emph{A Larger Correction Stock at F}. Thus the total number of paths with a site in \emph{any fixed position} (anchor or prescribed correction) is at most \(4\sigma_1^2N\).

Every correction uses the \textbf{first} correction row of F's table. Interchange signs of the sides as needed and reverse the crossing path so its anchor in the correction side is first. The prescribed positions in path order are \(1,5,9,12\), with consecutive gaps \(4,4,3\). After corrections use the same two ordinary rows for all remaining paths, with prescribed positions \(1,12\). In particular no gap is two, and any gap of three involves a discrepancy site. The edge counts and changes to \(D\) are exactly those checked in F.

During correction impose a cap of \(20rN/\chi\) prior free-interior uses: a new free site must have fewer such uses. There are at most \(\chi N/2\) saturated sites, and at most \(24rN/\chi\) newly expanded guest images at any host, allowing one-step overshoot. The availability estimate for selecting a guest avoiding the two discrepancy sites still holds. Indeed \FitDisplay{
          48r/\chi\le .0192\,\sigma_1^2/(d\delta_-)
                     <.01\delta_-^2\sigma_1,
} by (CF) and \(d\le\delta_-^2/100\). Thus there are still \(.4\delta_-^2\sigma_1N\) or more admissible guests, by the two-label guest test. Every such guest started with at least \(\sigma_1N/6\) \textbf{crossing} paths: at least \(\sigma_1N/2\) paths and a crossing proportion at least \(1/3\) by Quasi 2 at this guest. These stocks exceed the number used so far since \(r\le10^{-4}\sigma_1^2d\). Therefore a crossing path is available at every correction. The selection can use any fixed tie break.

\subsubsection{2. Jointly sample the free sites of one path}\label{src-local:Crossing-F:jointly-sample-the-free-sites-of-one-path}

Choose uniformly among all its legal ordered completions, given the current history, before moving on. This law is on the whole path, not the product of sequential uniform choices. The cap when used applies to the free positions, not to the already prescribed images. Let \(b\) be the number of free positions. Counting the completions by exposing free sites in order, at any step let \(j\in\{0,1,2\}\) count the already specified neighbours, including any fixed positions.

Initially the number of choices before deletions in the given side and guest mask lies between \((\delta_-N/4)(2d)^j\) and \((4\delta_- N)(40d)^j\). Indeed the free fraction is between \(\delta_-\) and \(2\delta_-+10\sigma_1\), the physical factors are between \(4a\ge2d\) and \(8a+22\sigma_1^2\le40d\), and these one-mask zero-, one- or two-neighbour tests use at most three constraints. For the lower bound delete at most \(14\sigma_1N+12+\chi N/2\) choices, exactly as in Stage F: prior incidence losses at both labels, earlier new guest positions, current path and the correction cap. This leaves at least \((\delta_-N/10)d^j\) by (CF). Hence there are at least \((\delta_- N/10)^b d^{11}\) completions: there is no edge between fixed sites, and a path with distinct labels cannot reuse an edge.

For any further specification of \(h=1,2\) distinct free positions, let \(q\) count path edges whose sites are both now specified. If compatible, count the remaining possibilities by the \emph{initial upper bounds} in any order, without current deletions. There are at most \((4\delta_- N)^{b-h}(40d)^{11-q}\) such completions. Consequently \FitDisplay{
         \Pr(\text{specification}\mid\text{past})
                \le 10^{40}(\delta_- N)^{-h}d^{-q}.               \qquad\text{(1)}
} Incompatible specifications have zero probability. This uses \(b\le10\) and \(40^{21}<10^{40}\). It requires no distributional assumption on the chosen discrepancy sites.

\subsubsection{3. Hit bound per edge, not a worst-case two-site estimate}\label{src-local:Crossing-F:hit-bound-per-edge-not-a-worst-case-two-site-estimate}

Fix one original physical edge \(xy\in H_E\). The maximum degree of \(H_E\) is at most \(40dN\) by its one-label census and the two densities above. For each step use (1) in both orders at every path edge, always conditioning \emph{before} the free completion but after choosing the path and its fixed positions. Sum the resulting predictable upper bounds along \textbf{any} history, using \(11\cdot2\) choices of position and order.

\begin{itemize}
\tightlist
\item
  If one member of the edge is fixed, the other is free and \(q=1\) by the gaps. At most \(4\sigma_1^2N\) paths have that prescribed fixed site.
\item
  For two free positions with \(q=1\), use the full \(\sigma_1^2 N^2\) paths.
\item
  For \(q=2\) one of the positions has another fixed neighbour. Its image must belong to the initial \(H_E\)-neighbourhood of the corresponding target. At most \(2(40dN)(4\sigma_1^2N)\) paths have such a fixed site, allowing either target.
\item
  For \(q=3\), the free edge lies in a gap of length three. In particular one adjacent fixed neighbour is a discrepancy site. Use \textbf{only its} incidence bound, giving at most \(2(40dN)(rN)\le 80d^2\sigma_1^2N^2\) paths. No unproved product of two neighbourhood frequencies is used.
\end{itemize}

These cases exhaust all edges. The sum of the conditional probabilities of using a particular \(xy\) is at most \(10^{46}\sigma_1^2/(d\delta_-^2)\). The estimates use the fixed initial graph and deterministic capacities, not independence across steps or conditioning on later success. For a frozen \(x,Y\) test of Stage F §3, sum over \(y\in Y\). The resulting predictable budget is below \(\gamma_F|Y|/(1000 L)\) by (CF). Stage F's exponential supermartingale bound, the \((4N)^{9L}\) union under (F1), and its target-change comparison apply, the latter because \(11L\sigma_1^2/(d/2)<\gamma_F/100\). Thus all required tests at G hold simultaneously, with the same degree equality, exact edge counts, and guest sets as before. \(\square\)


\subsection{Quantitative Triangle Completion}\label{src:Effective-G}
This note \textbf{replaces}, rather than numerically evaluating, \href{https://arxiv.org/pdf/2106.11720v3\#page=14}{Allen et al.~(A), Proposition 14 and Lemma 38} in the path-rich argument. We use their definitions of a chest and a diamond, not an external design threshold. The only large-order conditions here are those explicitly displayed below and the input of \hyperref[src:Stage-F]{Stage F}.

\subsubsection{1. Interface and size}\label{src-local:Effective-G:interface-and-size}

Use the rounded parameters and their fixed lower bounds from \hyperref[src:Path-AB]{Reserve and Parity Correction}. The full host has odd order \(N\); the active labels are \(-i,+i\) for \(i\in[t]\), where \(t=(N-1)/2\). Set \FitDisplay{
 \rho=\lambda^*=\lambda-1/N,\qquad
 \sigma=\sigma_{0,-},\qquad d=\lambda_-\sigma_{0,-},
 \qquad r=d\sigma=\lambda_-\sigma_{0,-}^2 .
} In particular \(0<r\le1/4\). The following choices suffice: \FitDisplay{
 \boxed{\quad L_F=20,\quad 0<\gamma_F\le r^{1040},\qquad
 N\ \ge\ N_G=\left\lceil\max\left\{
   2r^{-700000}+2,\;1000 L_F/(\gamma_F\delta_-),\; 2/\lambda_-
               \right\}\right\rceil .\quad}                                   \qquad\text{(G1)}
} Larger test orders are harmless, using just the first 20 orders in (G1). Assume the output of Stage F at this tolerance, in particular its three exact edge counts, vertex identities (A (27)), paired-index tests (A Definition 28) and guest tests (A Definition 32(6)). We show \textbf{every} pending path can be completed with the prescribed endpoints, not just a packing of a new family with the same size distribution.

Use \(V=[t]\), \(U=J_0\), \(m=t+\sigma_0N\), taking the index set and the guests to be disjoint. Since \(\sigma_0N\) is a positive integer and \(\sigma_0<1/4\), \(N/2<m<N\); both parts exceed \(\sigma m\), and \(m\ge r^{-700000}\). In particular \(\rho\ge\lambda_-/2\). Put \(\gamma=20 L_F\gamma_F\); then \FitDisplay{
    \gamma\le400r^{1040}\le r^{1032}
} since \(400r^8<1\). The chest will only need common-neighbour tests of total order eight.

\subsubsection{2. The actual chest}\label{src-local:Effective-G:the-actual-chest}

For each unused host edge \((-i,+j)\) take the arc \(i\to j\) of colour 1. The unused minus-minus and plus-plus edges give the unordered pairs of colours 2 and 3 respectively. In guest \(s\in U\) put \(is\) in colour 4 if \(-i\) is free and in colour 5 if \(+i\) is free. Put \(is\) in colour 6 for the terminal indices \(i\in I_s\) chosen in Stage D. Thus \textbf{one} remaining three-edge path is recorded by each such incidence, with terminals \(-i,+i\) already in its guest image. There are no loops by Stage C's removal of same-index crossings. Colours are separate resources; the same underlying pair may occur in more than one colour.

In each guest there are \(\rho N\) pending paths. Write \(w=\delta+2\rho\). On the full host its free count is \(wN\) by the common padding and two missing internal vertices per path. On the active \(2t\) sites its free fraction \(w_s\) satisfies \FitDisplay{
       |w_s-w|\le 1/(N-1),
} because the spent odd site is omitted from membership tests whether or not it was used in that guest. The actual terminal fraction is \(|I_s|/t=\rho N/t\). The sizes of colours 1,2,3,6 are \textbf{exactly} \(B=\sigma_0\rho N^2\). Their densities in A Definition 12 are \FitDisplay{
 d_1=B/t^2,\qquad d_2=d_3=2B/[t(t-1)],\qquad d_6=\rho N/t .
} Thus their ratios to \(4\sigma_0\rho,\ 8\sigma_0\rho,\ 8\sigma_0\rho,\ 2\rho\), respectively, lie in \(1\pm10/N\). For example for colour 2 the ratio is \(N^2/((N-1)(N-3))\). The one-mask paired-index tests count the free labels on each side of every guest as \((1\pm2\gamma_F)wt\): in the active convention the target is \(w_s t\), and for a full-order test it is \(wN/2\). This proves \FitDisplay{
              d_4,d_5=(1\pm2\gamma_F)w .
} All six densities exceed \(d\): \(d_1\ge2d\), \(d_6\ge\lambda_->d\), \(d_2,d_3>d_1\), and \(w\ge\delta\ge100\lambda\).

At every index the degree identities from Stage F are exactly \FitDisplay{
      \deg_2=\deg_1^++\deg_6,\qquad
      \deg_3=\deg_1^-+\deg_6.
} Indeed the colour-6 incidences count the same pending paths at the two paired endpoints. Each directional degree is at most \(3\lambda |U|\) by a single crossing test with density parameter \(4\sigma_0\rho\) and side order \(t\) or \(N/2\). The colour-4 and colour-5 degrees at any index are at least \(\delta |U|/2\) by the single-label guest test. At a guest the corresponding lower bounds are \(\delta t/2\); its colour-6 degree is \(\rho N\le3\lambda t\). The slack in each requested inequality is at least \(\delta/4\) times the opposite part size, larger than \(d^5\sigma^2\) times that size. This uses only \(\lambda\le\delta/100\) and \(d\le\lambda\).

\subsubsection{3. Common-neighbour tests at the required order}\label{src-local:Effective-G:common-neighbour-tests-at-the-required-order}

For a variable \(i\in V\), the following constraints translate into a \textbf{single} paired-index test. A required arc \(j\to i\) asks \(+i\) to be adjacent to \(-j\); \(i\to j\) asks \(-i\) to be adjacent to \(+j\). A colour-2 or colour-3 incidence asks for adjacency on the corresponding same side. For fixed guests incident in colours 4, 5 or 6, respectively, ask for a free minus label, free plus label or membership of \(i\) in the terminal-index set. The three lists of guests are disjoint.

For a variable guest \(s\in U\) require all specified colour-4 minus and colour-5 plus labels free, and the prescribed colour-6 indices in \(I_s\). The fixed indices belong to mutually disjoint lists. Thus no free-label test asks for both sites of an index, and no terminal-index test overlaps a tested ordinary site. These are precisely admissible instances of the guest test, with no additional occupied labels. In the active convention its target sums the products of \(w_s\) for each required free label and \(\rho N/t\) for each terminal index, over \(s\in U\); the full convention uses \(w,2\rho\).

In either translation each model factor divided by its actual chest density lies in \(1\pm4\gamma_F\). This follows from §2 and \(10/(\delta_- N)\le\gamma_F/100\) in (G1), including the difference between \(w_s\) and \(w\). The outside normalization and original test error together lie in \(1\pm3\gamma_F\) relative to their desired normalization. With at most \(L_F\) factors their total multiplicative change is within \(1\pm20L_F\gamma_F\): use \((1+4\gamma_F)^{L_F}(1+3\gamma_F)\le\exp((4L_F+3)\gamma_F)\) and the additive bound for losses. The same bounds apply termwise to a sum of nonnegative predictions. This gives the chest tests of A Definition 12 with parameters \((\gamma,8)\). It does not infer joint tests from marginal densities.

\subsubsection{4. Payment and injectivity}\label{src-local:Effective-G:payment-and-injectivity}

Apply \hyperref[src:Orientation]{Orientation of the Physical Blocks} with \(q=1000\). Its required size exponent \(3(q+50)=3150\) is smaller than \(700000\), and the other two bounds follow from (G1). Apply \hyperref[src:Vortex]{Nested Triangle Completion}: its balanced cyclic triangle decomposition covers precisely colours 1, 2 and 3 once each. At each role-vertex and each guest the two other colour conditions have counts within \(r^{160}m\) of the required products. In particular these are all three conditional projection tests (1) in \hyperref[src:Fourth-role]{Assignment of the Guest Role}, whose remaining requirements are weaker (\(m\ge r^{-1400}\), \(\gamma\le r^{160}\), order five). That lemma assigns a guest to each triangle, exhausting colour 6 exactly and using each pair in colours 4 and 5 at most once in its own colour. These three steps do not invoke a further asymptotic threshold.

For such a diamond \((x,y,z,s)\) use the ordered path \FitDisplay{
                        -z,\ -x,\ +y,\ +z
} in \(s\), reversing it if necessary. The triangle's labels are distinct. The internal labels are available in that guest and cannot be repeated in another one of its new paths, by the colour-4 and colour-5 restrictions. They also cannot equal any prescribed endpoint in the guest. Every unused physical edge is paid exactly once because of the three exact physical colour decompositions, and every requested path is paid once because of colour 6. This proves effective Stage G. \(\square\)

\textbf{Scope.} (G1) is the threshold for the transfer \textbf{after} the quantified preceding stages deliver their inputs. It is not by itself a cutoff on the size of the original packing problem.


\subsection{Exact role orientation and raw triangle counts}\label{src:Orientation}
This is a numerical front end for the diamond problem in \href{https://arxiv.org/pdf/2106.11720v3\#page=14}{Allen et al., Definitions 11--13 and Proposition 14}. It does \textbf{not} assume their diamond conclusion. Let \(m=|U|+|V|,\ b=|V|,\ r=d\sigma\le1/4\), with the same chest, densities and hypotheses as there. Write \FitDisplay{
 p=d_1,\quad a_v=\deg_6(v),\quad b_v=\deg_1^+(v),\quad c_v=\deg_1^-(v).
} Then \(b,|U|\ge rm,\ p,d_4,d_5,d_6\ge r\), and \FitDisplay{
 d_2=d_3=2pb/(b-1),\quad d_6|U|=pb,\quad
 \deg_2(v)=a_v+b_v,\quad \deg_3(v)=a_v+c_v .
} For a parameter \(q\ge100\) it suffices that \FitDisplay{
 L\ge8,\qquad \gamma\le r^{q+32},\qquad m\ge r^{-3(q+50)}.        \qquad\text{(1)}
} In particular \(q=1000\) works under \(L\ge10,\gamma\le r^{2000},m\ge r^{-1000000}\).

\textbf{Output.} On three labelled copies \(X,Y,Z\) of \(V\), use the existing arcs \(X\to Y\) of colour 1. Orient colour 2 as \(Z\to X\), colour 3 as \(Y\to Z\), using each underlying unordered edge once in its colour. We can make every vertex balanced: the cyclic in- and outdegrees on \(X_v,Y_v,Z_v\) are \(b_v,c_v,a_v\), respectively. A directed cyclic triangle uses three different physical labels since loops are absent.

All common-neighbour tests of order at most eight with distinct fixed \textbf{physical} labels, as in Definition 12, hold with relative error at most \(r^{q+4}\), replacing each density of colour 2 or 3 by \(p\) and specifying either direction. The density of colour 1 is \(p\) as before, and 4--6 retain their densities. This includes tests on the original directed copies over \(V\) with arbitrary directions, not only cyclically consistent ones. No independence on repeated physical labels across different roles is asserted.

\subsubsection{1. Balancing without losing typicality}\label{src-local:Orientation:balancing-without-losing-typicality}

Initially choose the direction of every unordered edge in each of colours 2 and 3 independently and fairly, independently even if both colours use the same physical pair. For any one common-neighbour test over \(V\), the preorientation count times \(2^{-k}\) is its expectation, where \(k\) directed incidences of these two colours are required. Different candidate labels that survive the preorientation test use disjoint random bits: no candidate can equal a fixed label in \(V\) because of the missing loop. Tests over \(U\) are unchanged.

Put \(e=r^{q+28}\). By Hoeffding the probability that any deviation exceeds \(eb\) is at most \(4(20m)^{10}\exp(-2e^2 b)<1\). Indeed \(b\ge rm\); at the lower endpoint of (1), \(e^2rm\ge r^{-q-93}\), which exceeds \(100\log(20m)\) there, and \(m/\log(20m)\) increases. Fix a successful outcome. The resulting counts over \(V\) differ by at most \(2eb\) from their target products times \(b\), using \((b/(b-1))^8\le1+20/b\) and (1).

The required outdegrees at each physical vertex for colours 2 and 3 are \(a_v\) and \(c_v\), respectively. Both are \((1\pm\gamma)pb\) by the original tests. Their totals are the respective edge counts, so in each colour separately we may pair all units of outdegree excess to all units of outdegree deficit. No label occurs as such an endpoint more than \(4eb\) times. For a pair \(u,v\) (excess, deficit) reverse a still untouched directed two-path \(u\to w\to v\). This corrects one unit at both ends without altering the score at \(w\).

Here is a greedy guarantee in that colour. Limit the use of each label as intermediate to \(\lceil tb\rceil\), \(t=r^{q+16}\). At most \(4eb/t=4r^{12}b\) labels are full. Each label has had at most \(4eb+2\lceil tb\rceil\le3tb\) incident arcs reversed, counting its uses in both capacities. Initially at least \((p^2-2e)b\) choices of intermediate existed for this ordered pair, by the two-label test. The excluded choices number at most \((4r^{12}+6t)b<(p^2-2e)b\). This proves the claim and gives the exact outdegrees. The degree identities give the in-degrees as well.

A test of up to eight incidences loses or gains at most \(24tb\) candidates. Its ideal count is at least \(r^8 b\) when the variable is in \(V\), so its relative error is at most \((2e+24t)/r^8\le r^{q+4}\). This proves the output.

\subsubsection{2. Raw triangle observables}\label{src-local:Orientation:raw-triangle-observables}

In the resulting oriented graph, every fixed arc extends to \((1\pm r^{q+4})p^2b\) cyclic triangles. Let \(T_v(s)\) count all cyclic triangles through a fixed vertex \(v\) of one role, requiring the other two labels to be adjacent to \(s\in U\) in their designated colours \(4,5,6\) for \(X,Y,Z\), respectively. Then \FitDisplay{
\begin{array}{ll}
 T_{Z_z}(s)=(1\pm r^q)b^2 p^3d_4d_5,&
 T_{X_x}(s)=(1\pm r^q)b^2 p^3d_5d_6,\\
 T_{Y_y}(s)=(1\pm r^q)b^2 p^3d_4d_6.&
\end{array}
} For example, from \(Z_z\) first count \(x\) with arc \(Z_zX_x\) and \(E_4(x,s)\). For each, count \(y\) with arcs \(X_xY_y,Y_yZ_z\) and \(E_5(y,s)\). The fixed labels \(x,z\) differ and \(s\in U\); both estimates are legitimate tests. Multiply their bounds, and rotate the roles for the other formulas.

Consequently with constant weight \(1/(bp^2)\) on every raw cyclic triangle, each of the three weighted sums differs from the corresponding target \(a_zd_4d_5,b_xd_5d_6,c_yd_4d_6\) by at most \(2r^q b\). These are predictions, not a rounded decomposition. If a matching of triangles is later altered, the change in any such count is at most the number removed plus the number added at the fixed role-vertex.


\subsection{A polynomial-order triangle engine for the directed chest}\label{src:Vortex}
We prove the triangle step, not the whole tree theorem. Use the output of \hyperref[src:Orientation]{Orientation of the Physical Blocks} with its parameter \(q=1000\), in particular a balanced cyclic tripartite graph on three \(b=|V|\) element role classes \(X,Y,Z\), all directed edges between successive classes, and densities \(p=d_1\ge r=d\sigma\), \(0<r\le1/4\). Distinct-role vertices may have the same physical label, but edges between such vertices are absent. Balance means that each vertex has equal in- and outdegree. Assume \FitDisplay{
       m=|V|+|U|\ge r^{-700000},\quad L\ge 8,\quad
                          \gamma\le r^{1032}.                         \qquad\text{(1)}
} All common-neighbor tests in one class, with at most eight fixed \textbf{distinct physical labels} in the other two classes, thus have relative error at most \(r^{1004}\) and density product \(p^k\) at order \(k\).

\textbf{Conclusion.} There is an exact edge-decomposition into directed triangles. For each fixed role-vertex and each guest \(s\in U\), the count of its triangles whose other two vertices meet \(s\) in their respective colours \(4,5,6\) differs by at most \(r^{160}m\) from respectively \(b_xd_5d_6,\ c_yd_4d_6,\ a_zd_4d_5\) in the notation of Orientation. These are the tests needed for the fourth role. The numerical bound here depends only polynomially on \(1/r\); it is \textbf{not} a polynomial bound on the other packing stages.

There is one external input beyond standard elementary concentration, bipartite flow/matching and \hyperref[src:Orientation]{Orientation of the Physical Blocks}: we use the proved parameter ledger \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials}, with its underlying \hyperref[src:Potential-nibble]{Matching with Tracked Potentials}. No asymptotic design theorem is an input.

\subsubsection{1. Nested sets and a common final absorber}\label{src-local:Vortex:nested-sets-and-a-common-final-absorber}

Use \FitDisplay{
 \alpha=r^{180},\quad \rho=r^{670},\quad \nu=r^{3600},\quad M=\lceil r^{-160000}\rceil .
} Start with the three whole classes as \(V_0\). The symbol \(V_j\) denotes \textbf{three} nested sets, one per class, each of size \(n_j\). Continue with \(n_{j+1}=\lfloor\alpha n_j\rfloor\) until this would fall below \(M\). Thus \(n_0=b\), and the last size \(v=n_\ell\) is in \([M,2M/\alpha]\). Choose the first three smaller sets uniformly disjoint in their physical labels, and thereafter nest uniformly within each class. For each \(j\) retain the original graph's common-neighbor tests \textbf{inside} each set and its difference from the next set, for all fixed labels in \(V_j\), to relative error \(r^{900}\). Here and below tests on differences are required only when there is a next set. This is possible by hypergeometric concentration. Indeed condition on the current sets and the inherited counts; after the first step all samples are ordinary restrictions within the current role. At the first step each of the three is marginally uniform. Ask additive error at most \(n_{j+1}^{2/3}\) in each sample count from its conditional mean. At most \(10(4n_j)^8\) choices at each step and failure at most \(2\exp(-2n_{j+1}^{1/3})\) per sample suffice by the union bound (or choose a successful step sequentially). The sum of normalized losses is at most \(4M^{-1/3}\), since sizes grow by a factor at least \(\alpha^{-1}\ge8\) backwards. The density product is at least \(r^8\). Throughout the proof the directions are those of the role classes; we often leave them implicit.

We now set aside a balanced graph \(A\) on edges outside the pairs internal to \(V_1\). For \textbf{every} balanced subgraph \(H\) on the final \(V_\ell\) using original edges, \(A\cup H\) will have a triangle decomposition. We use a single auxiliary hub \(h\) in class \(X\), outside \(V_1\). At each vertex \(x\) of the final three sets prepare \(v\) slots. Each slot comprises a directed path \(x\to h\) and another \(h\to x\), with lengths chosen from \(2,3,4\) according to their role-classes modulo three. All internal positions are fresh, distinct even in physical label, avoiding \(V_1\) and \(h\). For a given \(H\), allocate the first \(d_H^+(x)=d_H^-(x)\) slots at \(x\) to its outgoing and incoming edges using arbitrary bijections in the two directions. An edge \(x\to y\) closes the simple directed cycle \(x\to y\to h\to x\) via the designated paths; the two paths of each unallocated slot form one further cycle. Thus all slot edges and \(H\) decompose into cycles of length six or nine. The menu has at most \(3v^2+3v^4\) possible cycles, including all slot choices. We do not require possible cycles to have disjoint edges, only those selected in a particular decomposition.

For \textbf{each} cycle in this menu preplant its own absorber. If the cyclic vertices are \(z_1,\ldots,z_k\), use a fresh opposite-role vertex \(w_i\) for each side \(z_i z_{i+1}\), subscripts cyclic. Add the incidences from \(w_i\) to both ends of its side and the ring edges \(w_iw_{i+1}\). Put \(+1\) on triangles \(z_i z_{i+1} w_i\) and \(-1\) on \(w_{i-1} z_i w_i\). On the ring, in its cyclic role order, add a triangulation with signed boundary the positive ring: for five successive vertices numbered \(1,\ldots,5\), add \(+123,+345,-135\) and shorten the ring to \(1,5,6,\ldots\), repeating until the last positive triangle. Include all diagonals used. All triangles have the three distinct roles. Each shortened ring has three successive roles in order at the new edge; the new diagonals \(13,35,15\) are distinct and each is paid once with each sign in the full triangulation. In particular, every auxiliary edge has \textbf{one} triangle of each sign, and each original side one positive triangle only. Therefore the negative triangles decompose the auxiliary edges alone and the positive triangles decompose those edges with the original cycle. This is an integral switch, not merely span in a signed lattice.

All positions can be chosen in the given graph. The hub is fresh; grow the paths one by one using a common-neighbor step at the last new vertex. For each ring use order \(w_1,\ldots,w_k\), always shortening from 1. No new position has more than five earlier prescribed neighbors (two original endpoints and at most three earlier ring neighbors). Their physical labels are distinct because the final three sets are disjoint and all auxiliary positions are globally fresh. Each step has at least \(r^5 b/2\) candidates; fewer than \(3\alpha b+10^4v^4\) are excluded by label usage and \(V_1\), less than this by (1). Distinct absorbers use disjoint auxiliary edges, since each such edge has a fresh ring endpoint. All slot paths are edge-disjoint. Removed edges are the slot paths and all auxiliary edges, \textbf{not} the hypothetical core sides. These edges form \(A\), with \(\Delta(A)\le e(A)\le10^4v^4<r^{1000}n_1\); every edge has at least one endpoint outside \(V_1\). For unused cycles use their negative decompositions, for chosen ones their positive decompositions. This proves the asserted universal property and, with empty \(H\), balance of \(A\).

\subsubsection{2. A level and its exact fractional correction}\label{src-local:Vortex:a-level-and-its-exact-fractional-correction}

At level \(j<\ell\) let \(n=n_j\), let \(I=V_{j+1}\) have class size \(u\) and \(O=V_j\setminus I\) have class size \(w=n-u\). Thus \(\alpha n/2\le u\le\alpha n\). In this paragraph all class references are role-respecting. We start with a balanced graph \(G\) obtained from the original graph on \(V_j\) by deletions of maximum degree at most \(10\rho n/\alpha\), and with no deletion internal to \(I\). At \(j=0\) use the complement of \(A\) in the original graph. We aim to cover every edge touching \(O\) by triangles, using at most \(4\rho n\) edges at each vertex within \(I\), and using \textbf{no} edge internal to \(V_{j+2}\) when it exists. This gives the inductive hypothesis at the next level.

In \(G\), common-neighbor counts of orders at most eight into any class of \(I\) or \(O\), for distinct physical labels in the other classes, differ from the corresponding \(p^k\) times the class size by at most \(r^{290}\) times the class size. This uses \(8\cdot10\rho n/\alpha\le160r^{310}u\) and §1. Within \(I\) alone we still have the stronger original relative \(r^{900}\) tests because there have been no internal deletions.

\paragraph{2a. A transport observation}\label{src-local:Vortex:a.-a-transport-observation}

We use the following elementary signed transport on a bipartite graph with classes of sizes \(s,t\). Suppose both are at least 10, and between each \emph{nonadjacent} opposite pair there are at least \(r^{10}st\) paths of three edges. For signed row and column demands of equal total, of modulus at most \(\epsilon t,\epsilon s\) respectively, there is a matrix supported on its edges of modulus at most \(r^{-14}\epsilon\) with precisely these margins. Indeed on the complete rectangle take row demand divided by \(t\), plus column demand divided by \(s\), minus total divided by \(st\). This has entries of modulus at most \(3\epsilon\). Replace every missing entry by a \(+,-,+\) transport along each available three-path in equal shares. At an edge in each of the three positions, at most \(st\) choices of the other two vertices contribute, so the absolute mass is at most \(3\epsilon+9r^{-10}\epsilon\le r^{-14}\epsilon\).

The observation applies to each crossing rectangle \(O_X,I_Y\) and its analogues: from the first vertex choose its neighbor other than the specified last vertex, then a common neighbor of the two vertices on that side. The choices are at least \(pt/2,p^2s/2\) by the tests. It also applies to the link of a fixed vertex \(v_0\) in one class on its neighbors in the \textbf{other two outer classes}, with the edges between them. For a missing entry there, first choose a neighbor in the other link class using a two-label test, excluding the specified last vertex. Then choose an element of the starting class adjacent to the two vertices in the other class and to \(v_0\), by a three-label test. The choices are at least \(p^2w/2,p^3w/2\), enough as \(s,t\le w\). The two labels in that class are different and neither equals \(v_0\)'s physical label because both are its neighbors. We never require a distinct-label test on the endpoints of a missing entry across two classes.

\paragraph{2b. Balance the expected crossing remainder}\label{src-local:Vortex:b.-balance-the-expected-crossing-remainder}

Do \textbf{not} hold back an arbitrary set of crossing edges before applying fractional correction. We choose fractional vacancy probabilities \(B_e\) on crossing edges, with \FitDisplay{
               B_e=\rho(1\pm r^{250}).
} They make the internal edges of \(I\) together with these fractional crossing edges balanced, so the complementary matching target is balanced as well. Put \(e_{XY}=e_G(I_X,I_Y)\) and cyclically, and \FitDisplay{
             s_X=\rho p u w+e_{YZ}-pu^2
} and cyclically. Require the outgoing and incoming crossing sums at every vertex in \(O_X\) both to equal \(s_X/w\). At \(x\in I_X\) let \FitDisplay{
  D_x=\deg^-_{G[I]}(x)-\deg^+_{G[I]}(x)-(s_Y-s_Z)/u.
} Require its outgoing crossing sum to be \(s_Y/u+D_x/2\) and its incoming one \(s_Z/u-D_x/2\). The \(D_x\) sum to zero on this class because \(s_Y-s_Z=e_{ZX}-e_{XY}\). These demands agree in total on each rectangle and give the required balance. Starting with constant \(\rho\), the needed changes in each row and column have modulus at most \(r^{280}\rho\) times the opposite class size: the original crossing degrees have the \(r^{290}\) additive tests, and within \(I\) we have \(|e_{YZ}-pu^2|\le r^{900}u^2,\ |D_x|\le4r^{900}u\). Apply §2a in each rectangle, proving the stated vacancy bounds. In particular these numbers are strictly between zero and one.

\paragraph{2c. Correct the first triangle weights exactly}\label{src-local:Vortex:c.-correct-the-first-triangle-weights-exactly}

The target is now 1 on every outer--outer edge, \(1-B_e\) on crossing edges, and 0 on internal edges of \(I\). Start with triangles having at most one inner vertex. A triangle with one inner vertex receives weight \(w_1\); an all-outer triangle receives \(w_0\), where \FitDisplay{
    w_1=(1-\rho)/(p^2 w),\qquad
    w_0=(1-(1-\rho)u/w)/(p^2w).
} On a crossing edge there are \((p^2\pm r^{290})w\) possible outer completions; on an outer--outer edge there are the corresponding counts with \(w\) and \(u\). Thus every edge deficit (target minus current load) has modulus at most \(r^{245}\). The deficit is a balanced signed array.

First correct all edges at each inner vertex by using §2a in its link on outer neighbors, assigning the resulting signed entries to the corresponding triangles. The two demanded margins have equal total by balance and link class sizes at least \(p w/2\). Each correction has modulus at most \(r^{225}/n\). This repairs the crossing edges and leaves a balanced signed array on outer--outer edges of modulus at most \(r^{223}\). Next correct all edges at every vertex in \(O_Z\) in the same way using their outer links. The triangle corrections have modulus at most \(r^{203}/n\). Only a signed \(O_X,O_Y\) matrix \(R\) of modulus at most \(r^{201}\) remains; its row and column sums are all zero.

Here is a bounded-load four-cycle expansion of \(R\). Set \(q_0=r^{201}\). In each row \(x\), pair positive entries with negative ones by any transport, obtaining row wedges of mass \(t\) on \(+xy,-xy'\), with distinct \(y,y'\) and total absolute usage at each entry at most \(q_0\). Average the following construction uniformly over a common pivot \(y_0\in O_Y\). For each wedge transfer it, in equal fractions, to rows \(x'\) adjacent to all of \(y,y',y_0\) (duplicates counted once); there are at least \(p^3 w/2\) such choices. Its difference from the transferred wedge is an alternating four-cycle or zero. Split each transferred wedge into two wedges using \(y_0\) as the intermediate column, ignoring zero wedges. For each \(y\ne y_0\) the total positive and negative wedge masses between \(y\) and the pivot agree, by column balance. Pair them, giving further alternating four-cycles or cancellations.

For any edge the total absolute four-cycle usage, after averaging pivots, is at most \(20q_0/p^3\). Indeed the original wedges cost at most \(q_0\) there. Transfers to any given row at a fixed nonpivot column cost at most \(wq_0\cdot2/(p^3w)\), both in the transfer and in the final pairing; this bound also counts endpoints coinciding with the pivot before splitting. At the pivot column the additional split-entry charge uses total original absolute mass at most \(w^2q_0\), the same \(2/(p^3w)\) factor and probability \(1/w\) of being that pivot. This proves the bound with room.

Cone each alternating four-cycle uniformly over its common neighbors in \(O_Z\), using its four signed triangles. Each cycle uses four distinct physical labels, since every pair across its sides is adjacent. Thus there are at least \(p^4w/2\) choices; spokes cancel and the maximum extra absolute weight at a triangle is at most \(r^{190}/n\). We have achieved the exact target on every edge by triangle weights differing from the initial weights by at most \(r^{188}/n\). In particular all are positive and at most \(2/(p^2n)\). This step is why a fixed initial typicality tolerance suffices even when the later uncovered degree must be much smaller than that tolerance.

\subsubsection{3. A matching controlling both uncovered edges and projections}\label{src-local:Vortex:a-matching-controlling-both-uncovered-edges-and-projections}

Use the rank-three hypergraph on the edges of \(G\) not internal to \(I\), with one hyperedge per triangle considered in §2c, weighted by its exact corrected weight. Distinct graph edges determine at most one triangle, so the pair mass is at most \(2/(p^2n)\). Apply \hyperref[src:Quantitative-potential-nibble]{Quantitative Matching with Tracked Potentials} with \(B=3,C=8,N=n\) and error \(\nu n\) per test.

For clarity, the following bounds check that parameter recipe. In this paragraph the letters with subscript ``PN'' are from that recipe, not the vertex sets or graph parameters here. We have \(L_0=8192,L_{\rm PN}=122880,M_{\rm PN}=1434890700\). In the displayed order of that calculation, \FitDisplay{
\begin{array}{lll}
 A_{\rm PN}\le3650\log(1/r), &\lambda_{\rm PN}=\beta_{\rm PN}\ge r^{3700},&
 J_{\rm PN}\le r^{-3750},\\
 F_{\rm PN}\le r^{-18300},& B_0\le r^{-18303},&V_0\le r^{-36700},\\
 r_{\rm PN}\ge r^{7500},& a_\star\le r^{-30},&
 \nu_{\rm PN}\ge r^{7400},\\
 H_0\le r^{-14900},&\kappa_{\rm PN}\ge r^{72000}.&
\end{array}
} These follow by substitution using \(\log(1/r)\le1/r\) and \(-2J_{\rm PN}\log s_{\rm PN}\le4(A_{\rm PN}+\lambda_{\rm PN})\). In particular \(n\ge M\) suffices for its size threshold and \(2/(r^2n)\le r^{72000}/\log n\) by \(\log n\le\sqrt n\).

Let \(B(v,J)\) denote the set of still vacant neighbors after this matching of an outer vertex \(v\) in inner class \(J\), for the two opposite classes. The following conditions may be imposed simultaneously; all edges and adjacencies refer to the current level. Denote \(D_*=p\rho u\) and \(\delta_*=r^{40}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each outer vertex has at most \(\nu n\) vacant outer--outer incidences, and each inner vertex has at most \(3\rho n\) vacant crossing incidences.
\item
  For each \(v,J\) and \(k=0,1,2\) distinct specified vertices \(y_1,\ldots,y_k\) in the \textbf{other} opposite inner class with physical labels different from \(v\), the number of elements of \(B(v,J)\) adjacent to them all in \(G[I]\) is \FitDisplay{
                  (1\pm\delta_*)p^k D_* .
  } Also, where \(V_{j+2}\) exists, \(|B(v,J)\cap V_{j+2}|\le 2\rho\alpha u\), using the corresponding role of the inner set.
\item
  For distinct outer vertices \(v,v'\) in the same class, in either opposite inner class \(J\), \FitDisplay{
            |B(v,J)\cap B(v',J)|\le 2\rho^2u.
  } For any outer edge \(vv'\) with third inner class \(J\), the same intersection has size at least \(p^2\rho^2u/2\).
\item
  \textbf{At the first level only}, for each fixed role-vertex and guest in the question of §1, count selected triangles satisfying the two colour tests through that role-vertex. The count is within \(\nu n\) of its fractional prediction.
\end{enumerate}

Indeed conditions 1--2 are sums of observations of single vacant edges, with fixed zero-one coefficients. Use the target vacancy \(B_e\) of §2b on crossing edges, zero on outer--outer edges, and the \(r^{290}\) tests. For the \(V_{j+2}\) bound the deterministic upper bound on the sum of vacancy probabilities suffices. Condition 3 uses a product of two vacancies at distinct graph edges for each potential common neighbor. Its target uses their product \(B_eB_f\) whenever the two edges are present. The two fixed physical labels differ in all these tests. For instance, the lower prediction in 3 is at least \((1-r^{250})^2\rho^2(p^2-r^{290})u\). In every case \(\nu n\) is smaller than the spare tolerance, since \(u\ge\alpha n/2\). Condition 4 counts through the outgoing edge of each candidate triangle at the constrained vertex, using its assigned triangle as the observable, zero if vacant. Thus each test uses at most \(2n\) terms and each graph edge at most once per test. There are fewer than \(n^8\) tests (at the first level \(m\le n/r\)); the vertex, edge and value bounds in the nibble also hold.

\paragraph{3a. Preserving the three projections}\label{src-local:Vortex:a.-preserving-the-three-projections}

At the first level \(n=b\), the raw constant weights \(1/(p^2n)\) on \textbf{all} triangles of the original graph have errors at most \(2r^{1000}n\) in these tests by \hyperref[src:Orientation]{Orientation of the Physical Blocks} §2. At a fixed role-vertex the lost triangles containing an edge of \(A\) number at most \(3n\Delta(A)\); the ones with an inner--inner edge number at most \(2un\), \textbf{including} when that vertex itself lies in \(I\). The other triangle weights change by at most \(5\alpha/(p^2n)+r^{188}/n\) each. Hence the fractional predictions differ from the raw ones by at most \(15\alpha n/p^2+r^{188}n\). After the first nibble, all further triangles through the vertex, in all later stages together including the final absorber, number at most \FitDisplay{
              \Delta(A)+3\rho n+2u+\nu n.
} This follows by counting remaining incidences: for outer vertices use conditions 1--2, for inner vertices condition 1 and all inner--inner edges. The resulting total change including the nibble error and raw error is less than \(r^{160}m\). There is no requirement on colour tests inside the later levels.

\subsubsection{4. Exact cover-down with controlled losses}\label{src-local:Vortex:exact-cover-down-with-controlled-losses}

For each vacant outer--outer edge \(vv'\), complete a triangle greedily via an element of \(B(v,J)\cap B(v',J)\) using two still vacant edges. Initially there are at least \(p^2\rho^2u/2\) choices, and at most \(2\nu n\) have been barred at its ends by previous choices. Call the remaining crossing neighbor sets \(B'(v,J)\). They have lost at most \(\nu n\) each. Every remaining outer vertex has equally many outgoing and incoming vacant edges, all crossing, by balance and removal of directed triangles.

Fix one such vertex \(v\), with its two remaining neighbor sets \(P_v,Q_v\), of the same size \(t_v\). We need a perfect matching between them using still unused edges of \(G[I]\); then each matched pair with \(v\) is a directed triangle. Their original bipartite graph \(F_v\) in \(G[I]\), before previous outer vertices spend any of its edges, satisfies \FitDisplay{
   t_v=(1\pm r^{35})D_*,\qquad
   \deg_{F_v}=(1\pm r^{32})p t_v,\qquad
   \text{same-side pair codegrees}\le(1+r^{32})p^2 t_v.
                                                                  \qquad\text{(2)}
} These follow from condition 2 of §3, subtracting at most \(\nu n\) labels for previous greedy payments. Every required label differs physically from \(v\), by the crossing edge at which it appears.

We need a small elementary matching fact. For \(t=t_v\), after deleting at most \(r^{15}t\) incident edges per vertex from \(F_v\), the remainder contains a spanning \(\lfloor pt/8\rfloor\)-regular graph. To verify the integral flow criterion, consider subsets \(P,Q\) of the opposite sides of sizes \(i,j\) with \(i+j>t\). If \(i\le pt/4\), each vertex of \(P\) has at least \(pt/2\) neighbors in \(Q\) after deletions, sufficient for \(\lfloor pt/8\rfloor(i+j-t)\) edges. The same argument applies if \(j\le pt/4\). Otherwise in the original \(F_v\), using (2), \FitDisplay{
 \sum_z(\deg(z,P)-pi)^2
       \le t^2+3 r^{32} p^2t^3.
} Indeed expand, using the pair-codegree bound above and the degree lower bound for the negative linear term. By Cauchy--Schwarz the edge count is at least \(pij-3r^{15}pt^2\), since \(t\ge r^{-100}\). After at most \(r^{15}t^2\) further deletions this is at least \(pij/2\), sufficient as \(ij\ge t(i+j-t)\). This proves the criterion, by putting capacity \(\lfloor pt/8\rfloor\) from the source to each left vertex and from each right vertex to the sink and unit capacities on edges. Decomposing this factor into perfect matchings and choosing one uniformly gives edge probabilities at most \(16/(pt)\).

Forbid edges with both ends in \(V_{j+2}\) when this set exists; by condition 2 this costs at most \(2\rho\alpha u<r^{15}t_v/4\) choices at each vertex. Process the outer vertices in any fixed order, choosing such a random perfect matching among their currently permitted edges. Stop at the first failure of the deletion budget. We show that with positive probability there is no failure.

Fix a future \(v\) and \(y\in P_v\), and count previously chosen edges from \(y\) into \(Q_v\). Only vertices \(v'\) in the same role as \(v\) with \(y\in P_{v'}\) can be responsible. There are at most \(3\rho n\) such vertices by condition 1 (index \(P\) by role consistently). At each such step the conditional probability of an edge counted is at most \FitDisplay{
       |Q_v\cap Q_{v'}|\,16/(p t_{v'})
                        \le 64\rho/p^2
} by condition 3. The same holds with sides interchanged. With zero increments after stopping, the sum of conditional expectations is at most \(192\rho^2 n/p^2\), less than \(r^{15}t_v/100\) since \(t_v\ge p\rho\alpha n/4\). The exponential moment at parameter 1 of each indicator is at most the exponential of \((\mathrm e-1)\) times its conditional mean. Consequently the probability the count ever exceeds \(r^{15}t_v/2\) before this turn is at most \(\exp(-r^{15}t_v/4)\). The union bound over at most \(6n^2\) choices is below one. On success a first failure is impossible, proving the claimed simultaneous payment.

After these triangles, every edge touching \(O\) is paid. Each inner vertex has spent at most \(3\rho n\) incident inner--inner edges, since each one required an incident crossing vacancy. None of the edges internal to \(V_{j+2}\) was spent. The leftover is balanced, so it meets the inductive conditions for the next step, using \(n_{j+1}\ge\alpha n/2\). Perform all levels. No probabilistic assertion over an unbounded number of levels is needed: conditional on every admissible earlier graph the next choice exists. On the final sets the leftover \(H\) is balanced. Decompose \(A\cup H\) by §1. Every edge has now been used exactly once, every triangle has the three different roles and physical labels, and §3a gives the requested projection counts. \(\square\)

\textbf{Numerical scope.} This covers a balanced tripartite core arising from the chest. It does not prove that the fourth-role assignment can always be made without its extra hypotheses. When combined with that separate lemma under its stated hypotheses, it replaces the general design step for this application only.


\subsection{\emph{Assignment of the Guest Role} lemma for a quasirandom chest}\label{src:Fourth-role}
\textbf{Scope.} This addresses the last role of the diamond core-decomposition in \href{https://arxiv.org/pdf/2106.11720v3\#page=13}{Allen--Böttcher--Clemens--Hladký--Piguet--Taraz, Definitions 11--13 and Proposition 14}. It assumes a triangle decomposition with three local estimates specified below. It neither assumes nor invokes any asymptotic design theorem. All bounds are sufficient, not optimized.

\subsubsection{1. Inputs and conclusion}\label{src-local:Fourth-role:inputs-and-conclusion}

Let \(m=|V|+|U|\), where \(\min(|V|,|U|)\ge\sigma m\). The directed simple edge set \(\vec E_1\) on \(V\) and undirected simple edge sets \(E_2,E_3\) on \(V\) must be covered exactly. The simple bipartite edge sets \(E_4,E_5,E_6\) between \(V\) and \(U\) are distinct \textbf{colours}, possibly overlapping as sets of pairs. Write \(d_i=|E_i|/(|V||U|)\) for \(i=4,5,6\) and \FitDisplay{
 a_z=\deg_6(z),\qquad b_x=\deg_1^+(x),\qquad c_y=\deg_1^-(y).
} Assume the chest hypotheses of Proposition 14, with density lower bound \(d\) (we may take \(d\le1/2\)) and quasirandomness sufficient for tests of at most five vertices. In particular \FitDisplay{
 \deg_4(x)\ge b_x+d^5\sigma^2|U|,\qquad
 \deg_5(y)\ge c_y+d^5\sigma^2|U|.
} For distinct labels from \(V\) prescribing colours among \(4,5,6\), the number of common neighbours in \(U\) is \((1\pm\gamma)|U|\) times the product of the prescribed densities, for all tests used below. Set \FitDisplay{
   r=d\sigma\le1/4,\qquad
   \xi=r^{160},\qquad \gamma\le\xi,\qquad m\ge r^{-1400}.
}

Suppose \(\mathcal T\) consists of triples \(t=(x,y,z)\) of distinct vertices of \(V\), covering every directed edge \(xy\in\vec E_1\) and each unordered edge \(xz\in E_2,\ yz\in E_3\) exactly once, with no nonedges used. In particular the fibres at \(x,y,z\) in the respective roles have sizes \(b_x,c_y,a_z\), the last by the degree equation in Proposition 14. For fixed \(z\) write \(\mathcal T_z\) for its fibre and \(U_z=N_6(z)\). In that fibre the \(x\) labels are all distinct, as are the \(y\) labels, though a label may occur in both roles. For each indicated edge assume the following tests. In each count use triples of \(\mathcal T\) and keep the role displayed on the left fixed. \FitDisplay{
\begin{array}{ll}
 zs\in E_6: & \#\{(x,y,z):xs\in E_4,\ ys\in E_5\}
      =a_zd_4d_5\ \pm\xi m,\\
 xs\in E_4: & \#\{(x,y,z):ys\in E_5,\ zs\in E_6\}
      \le b_xd_5d_6+\xi m,\\
 ys\in E_5: & \#\{(x,y,z):xs\in E_4,\ zs\in E_6\}
      \le c_yd_4d_6+\xi m.
\end{array}                                                    \qquad\text{(1)}
} \textbf{Conclusion.} Each \(t\) can be assigned a fourth vertex \(s\in U_z\), bijectively on each fibre, with \(xs\in E_4\), \(ys\in E_5\) and no repetition of a pair in either colour. Hence there is a diamond core-decomposition.

\subsubsection{2. Main and reserve links}\label{src-local:Fourth-role:main-and-reserve-links}

Independently reserve each edge of each of \(E_4,E_5\) with probability \(q=r^6\), treating the two colours independently even on the same pair. All other edges of those colours are main edges. Use the four-partite hypergraph with parts \FitDisplay{
           \mathcal T,\quad E_6,\quad E_4^{\rm main},\quad E_5^{\rm main}.
} Its edges are \(\{t,zs,xs,ys\}\) respecting the roles above. It is linear: two vertices determine at most one edge, by uniqueness of the relevant ordered \(xy\) or unordered \(xz,yz\) or by fixing \(t,s\). Call the first two parts essential. For each \(z\) also construct a bipartite graph \(R_z\) between \(\mathcal T_z\) and \(U_z\), joining \(t\) to \(s\) when \textbf{both} \(xs,ys\) are reserved, in their own colours.

Put \FitDisplay{
    D=(1-q)^2d_4d_5d_6|U|,\quad \pi=q^2d_4d_5,\quad \lambda=r^{16}.
} We can fix the split so that:

\begin{itemize}
\tightlist
\item
  Every hypergraph degree is at most \((1+r^{130})D\) and each essential degree is at least \((1-r^{130})D\), with \(r^4m\le D\le m\).
\item
  Each \(R_z\) has both minimum degrees at least \(\lambda m\), and any \(A\subseteq\mathcal T_z\), \(B\subseteq U_z\) of sizes at least \(\lambda m/4\) satisfy \FitDisplay{
                       e_{R_z}(A,B)\ge\lambda |A||B| .             \qquad\text{(2)}
  }
\end{itemize}

Indeed for a fixed \(t\) the eligible count before splitting is \((1\pm\gamma)d_4d_5d_6|U|\) by quasirandomness. For \(zs\in E_6\) the count is \(a_zd_4d_5\pm\xi m\) by (1), with \(a_z=(1\pm\gamma)d_6|U|\). Each count thins independently across its choices with probability \((1-q)^2\) for main or \(q^2\) for reserve. For an edge \(xs\in E_4\), conditional on its being main, the count in (1) thins independently with probability \(1-q\) because the \(y\) labels in this fibre are distinct. Its mean is at most \FitDisplay{
 (1-q)[((1+\gamma)d_4-d^5\sigma^2)|U|d_5d_6+\xi m]\le D+\xi m
} as \(d^5\sigma^2\ge r^5>q+\gamma\). Likewise for \(ys\in E_5\). These are conditional tests only if the edge is main, so each joint event of being main and failing is bounded by the conditional failure probability.

For two rows of \(R_z\) having disjoint pairs of \(x,y\) labels, the unsplit common-neighbour count in \(U_z\) is \((1\pm\gamma)d_4^2d_5^2d_6|U|\) by the five-label test. Its independent thinning factor is \(q^4\). All tests in this section may be taken within additive \(\xi m\) of their indicated means by Hoeffding; the total failure probability is at most \(40m^3\exp(-2\xi^2m)<1\). This proves the degree claims since the essential additive errors are at most \(3\xi m\) and \(q^2d_4d_5d_6|U|\ge r^{15}m\). Row degrees in \(R_z\) are \(\pi |U_z|\pm3\xi m\), and the tested row codegrees are \(\pi^2|U_z|\pm3\xi m\). Each row has at most three untested partners, including itself. Writing \(d_A(s)=|N_{R_z}(s)\cap A|\), expand the square and bound the untested codegrees by \(m\): \FitDisplay{
 \sum_{s\in U_z}(d_A(s)-\pi|A|)^2\le10\xi m|A|^2+3m|A|.
} By Cauchy--Schwarz the error in edge density on \(A,B\) is at most \(\sqrt{40\xi/\lambda+48/(\lambda^2m)}<\lambda\). Since \(\pi\ge r^{14}\ge 2\lambda\), this proves (2).

\subsubsection{3. Explicit matching with local leftovers}\label{src-local:Fourth-role:explicit-matching-with-local-leftovers}

We show the main hypergraph has a matching with at most \(\nu m\) unmatched essential vertices in \textbf{each} of the following groups, where \(\nu=r^{70}\):

\begin{itemize}
\tightlist
\item
  triples with one of their three roles fixed;
\item
  edges \(zs\in E_6\) with either endpoint fixed.
\end{itemize}

There are at most \(5m\) groups of size at most \(m\). Each lies in one hypergraph part, and hence every edge meets it at most once.

We use the following elementary concentration bound. For a function \(f\) of independent Bernoulli trials of probabilities \(p_j\), if each trial can change it by at most \(L\), then \FitDisplay{
 \Pr(|f-\mathbb Ef|\ge w)\le
 2\exp\left(\frac{-w^2}{4(L^2\sum p_j+Lw)}\right).                \qquad\text{(3)}
} Indeed the Doob differences have absolute value at most \(L\) and conditional variance at most \(L^2p_j\), by averaging over the future trials. For \(|v|L\le1\) their conditional exponential moments are bounded by \(\exp(v^2L^2p_j)\) from \(e^u\le1+u+u^2\) on \([-1,1]\). Use both signs of \(v=w/(2(L^2\sum p_j+Lw))\).

Set \FitDisplay{
 \tau=r^{100},\quad B=1-\tau,\quad
 k=\lceil80\log(1/r)/\tau\rceil,\quad
 D_i=D B^{3i},\quad e_i=r^{130}+4i r^{230}.
} Thus \(k\le r^{-105}\), \(r^{81}\le B^k\le r^{80}\) by \(\tau\le-\log B\le\tau/B\), \(D_i\ge r^{250}m\) and \(e_i\le \tau/10\) for \(0\le i\le k\). At the start of round \(i\) require maximum degree at most \((1+e_i)D_i\) and minimum degree on surviving essential vertices at least \((1-e_i)D_i\). The hypergraph is induced on the survivors.

Select each live edge independently with probability \(p=B\tau/D_i\). Add to the matching each selected edge meeting no other selected edge. Remove \textbf{all} vertices incident to any selected edge, isolated or not. Use additional independent vertex coins to remove further vertices so the marginal survival probability of every vertex is exactly \(B\). These coins exist with removal probabilities at most \(\tau\) since \((1-p)^{d(v)}\ge1-pd(v)\ge B\). Removed essential vertices that were not matched count as waste.

\textbf{Degrees.} Conditional on a particular \(v\) surviving, the trials touching it and its own removal coin are forced negative; all other trials remain independent. For an edge through \(v\) the three other vertices then survive jointly with probability \((B/(1-p))^3\): by linearity their remaining incident trial sets are disjoint, and each lost exactly the one edge trial now forced negative. The conditional expected new degree is thus \(d(v)(B/(1-p))^3\), within \(r^{230}D_i\) of \(d(v)B^3\) since \(p\le\tau/(r^{250}m)\). Only the at most \(3d(v)\) other vertices on edges through \(v\) matter. Their incident trials and coins have sum of probabilities at most \(3d(v)(2D_i p+\tau)\le18m\). Changing one trial affects at most four of these vertices and hence at most four edges through \(v\), by linearity. By (3) we may keep the deviation within \(r^{230}D_i\). This implies the next degree bounds since \(2r^{230}D_i\le4r^{230}D_{i+1}\). As before, the probability that \(v\) survives but violates the bound is no more than the conditional failure probability.

\textbf{Group losses.} Fix a current group \(S\), retaining only its live vertices, and put \(w=r^{230}m\). Survival indicators within \(S\) are independent because their incident edges are disjoint as sets of trials. Keep the next size within \(w\) of \(B|S|\).

For the matching lower bound, expose first just the trials for edges meeting \(S\). Write \(I\) for the number selected and isolated among these trials. Its mean lies between \FitDisplay{
  |S|\tau(1-10\tau)\quad\text{and}\quad |S|\tau.
} Indeed there are between \(|S|(1-e_i)D_i\) and \(|S|(1+e_i)D_i\) trials, each selected edge facing at most \(8D_i\) possible conflicts, each of probability \(p\). One trial changes \(I\) by at most five: the edge itself and at most four disjoint isolated neighbours. These trials have total probability at most \(m\), so (3) gives deviation at most \(w\) except on a small event; in particular \(I\le2\tau m\). Now expose the remaining edge trials touching these \(I\) isolated edges. The conditional mean of the number selected is at most \(8D_i I p\le16\tau^2m\). Keep their count within \(w\) of this mean. Each destroys at most four of the isolated edges. The number matched in \(S\) is thus at least \FitDisplay{
         |S|\tau-74\tau^2m-5w.
} It follows that this round wastes at most \(74\tau^2m+6w\) members of \(S\). This exposure is only for estimating a fixed group; no simultaneous ordering of the exposures for different groups is needed.

\textbf{Simultaneity and iteration.} Every deviation estimate above uses (3) with \(L\le5\), \(\sum p_j\le18m\) and requested deviation between \(r^{480}m\) and \(m\). The conditional second-exposure estimate on \(I\) is used only after its first estimate succeeds. Thus the union bound per round is at most \FitDisplay{
           40m^2\exp(-r^{960}m/2000)<1
} by \(m\ge r^{-1400}\), also allowing all four vertex parts. Fix a successful round before proceeding. Each group's final survivor count is at most \(B^k m+kw\); including all waste leaves at most \FitDisplay{
      [r^{80}+k(74\tau^2+7r^{230})]m<\nu m
} unmatched, as asserted.

\subsubsection{4. Exact repair by five-edge augmentations}\label{src-local:Fourth-role:exact-repair-by-five-edge-augmentations}

Read the main matching in each fibre as a partial bijection from \(\mathcal T_z\) to \(U_z\). The two unmatched counts in a fibre are equal and at most \(\nu m\). Pair the unmatched rows with the unmatched columns within each fibre arbitrarily and process these pairs in any order. We never reuse a reserve pair in either colour. The number of repairs is at most \(\nu m^2\).

Set \(J=r^{40}m\). Keep separate counters at each \(x\) in role one, at each \(y\) in role two, and at each \(s\), recording the total number of new reserve assignments made at that label in that role. Each repair makes three assignments. For intermediate matched row-column pairs use only untouched pairs of the initial main matching; require all three of their labels \(x,y,s\) to have counters less than \(J/2\). Every counter stays below \(J\): an assignment associated with an originally unmatched row or column charges the corresponding original defect, at most \(\nu m\) per label over the entire process; an intermediate label starts that step below \(J/2\) and increases by at most one. Here rows have distinct \(x\) and distinct \(y\) within a fibre, and columns have distinct \(s\). The total number of labels over the three roles with counters at least \(J/2\) is at most \(18\nu m^2/J\), as each assignment adds one to each role counter.

For the current pair \(t,s\) in fibre \(z\), retain only the eligible intermediate main pairs. Each side of that fibre loses at most \FitDisplay{
     3\nu m+18\nu m^2/J
} positions: initially unmatched, previously used intermediates, and those excluded by counters. A high-counter label excludes at most one pair in the fibre, by the two distinctness properties above. Let \(A\) be the eligible rows \(t'\) whose matched columns \(s'\) can be assigned to \(t\) by unused reserve edges. Let \(B'\) be the eligible columns \(s''\) whose matched rows \(t''\) can be assigned to \(s\) by unused reserve edges. In either test the previously used reserve pairs exclude at most \(2J\) further choices: at \(t\) charge the counters of its \(x,y\), and at \(s\) each previously consumed pair in colour four (five) excludes at most one row because the \(x\) (\(y\)) labels in this fixed \(z\) fibre are distinct. Thus \FitDisplay{
 |A|,\ |B'|\ \ge\lambda m-3\nu m-18\nu m^2/J-2J>\lambda m/4.
} By (2) there are at least \(\lambda |A||B'|\) reserve links from \(A\) to \(B'\). For each row these lose at most \(2J\) choices to previously used pairs and at most one more to its own matched column. Since \(\lambda |B'|\ge\lambda^2m/4>2J+1\), choose a remaining link \(t's''\). Replace the two main assignments \(t's',t''s''\) by \FitDisplay{
                       ts',\qquad t's'',\qquad t''s .
} The three reserve assignments are valid and use distinct columns, so there are no conflicts within this repair. They are disjoint from all main resources in colours four and five, and we excluded every previously used reserve pair. The updates preserve a partial bijection with one fewer defect. Finishing all repairs gives the claimed exact assignment. \(\square\)

The role of (1) is essential to this argument: the chest's marginal degrees alone do not certify the conditional intersections for a prescribed triangle decomposition.


\subsection{Outer Path Completion with Order-Four Supports}\label{src:Path-2340-AF}
Keep the thicker paired stock, exact path quotas and the real relative and marked entrance of \hyperref[src:Path-2530-AF]{Compatibility-Restricted Repair Edges for Stages A--F}. In particular retain all (DE) conditions, true parity witnesses, candidate classifications, signed/raw forecasts and independent sample exposures. This is a \textbf{conditional local A--F} size comparison, not a new geometry or global cutoff. Assume \FitDisplay{
 U=10^{224},\quad 10^{2340}\le m=N-1,\quad N\le10^{8100},
 \quad K<U^{2.789},\quad\Pi\le U^{2.37},\quad
 R_q+2R_q/\delta_-\le N^{.65}.
} As before, one can provide the actual separate deterministic A counts instead of this last sufficient bound. For G the independent \hyperref[src:Actual-projection-G-2240]{Actual Two-Mask Projection for Final Completion} fits its own same-stock input. No local bound here supplies an ordinary or coupled raw premise.

\subsubsection{1. The actual D/E support floor}\label{src-local:Path-2340-AF:the-actual-de-support-floor}

Use \(\zeta_D=\zeta_E=10^{-460}\) for both retained positive setup predictions and the monitored level-set truncations. Here is a count on the actual \emph{Carry Only the Index and Guest Tests That G Consumes} lists at \(l=4\). This does \textbf{not} use \(k_D=5\) or \(k_E=8\) as a replacement test order.

\begin{itemize}
\tightlist
\item
  \textbf{Index tests.} There are at most four fixed physical, free-row or marked-row entries \textbf{in total}. Each physical density factor is at least \(10^{-90}\) including the actual E output \(d'_{ab}\ge2\lambda\sigma_0\ge3.2\cdot10^{-90}\) of \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} §4. An old marked-row entry before D sampling may conservatively be charged twice its free probability \(\delta_-/2\), i.e.~the product of two such factors (the paired forecast actually uses one). Thus this entry, a single free-entry factor and a selected-index \(2\rho\ge\lambda_-\) all exceed \(10^{-90}\). The outside cardinality exceeds \(m/3\) after its original rounding. Moving entries to the marked-row list in D uses the same total order. Even charging \textbf{in addition} four selection probabilities at their lower bound \(10^{-3}\) and four true vacancy factors at \(5\cdot10^{-7}\) yields more than \(2\cdot10^{-400}m\). These extra factors are not needed if already included in the displayed output forecast.
\item
  \textbf{Guest tests.} In an unaffected \(J_1\) or \(J_2\) row pattern there are at most four statuses, with single free fractions at least \(\delta_-/2\), occupied fractions at least \(.9\), and guest group size at least \(\sigma_{1,-}m/2\). In \(J_0\), before D's new-index sampling, each signed monomial needs at most eight old free labels on at most four indices, and at most four selected eligible indices; the group size is at least \(\sigma_{0,-}m/2\). Use the same conservative \((\delta_-/2)^8\) for the old factor, and \(10^{-3}\) per eligible sampling factor, since \(2\rho/F\ge\lambda_-/(1.1\cdot10^{-40})> .003\) for the paired old free fraction \(F\). The actual falling-factorial probability differs by the previously certified small relative correction \((1+O(k^2/R))\), not an extra denominator of order \(\delta_-\). Both old and final row products exceed \(2\cdot10^{-400}m\). In particular the post-packing complementary occupied expansion still has at most four effective entries. Its fewer slot-vacancy factors are at least .8 in E and .9 in D. No signed term is concentrated as though it were an independent positive count; this is only its support check.
\item
  \textbf{Anchor and star tests.} The retained single-row anchor-side supports, when nonempty, are at least \(\sigma_{1,-}m/8\). A star needs at most two physical factors (with forecast density at least \(10^{-90}\)) and at most four vacancy factors at \(5\cdot10^{-7}\). Thus its positive support exceeds \(2\cdot10^{-350}m\). The remaining guest anchor counts use one group factor, one anchor fraction (or one marked-index fraction) and at most one further free fraction. Even using the two \(\sigma_{1,-}/8\) factors and \(\delta_-/2\) leaves over 140 decimal decades against the proposed floor. The signed (D-old) count is the positive net \(2\rho(F-2\rho)|J_0|\); its two summands and both parts of C.v have no smaller support than these bounds. The physical setup for either call counts common neighbors with at most two adjacency factors and one guest vacancy into a side, also covered.
\end{itemize}

Only genuine positive comparisons were counted here; inconsistent index requirements and empty classes retain their original exact zeros. The relative pressure, falling factorials, and both entry vacancy laws are the old statements, not approximations inferred from this scale count. Keeping the same \(e_0\), the level-set truncation \(\zeta'=e_0\zeta/100\) now has reciprocal logs 793 and 774 for D and E, respectively (\(e_{0,D}=10^{-331}\), \(e_{0,E}=10^{-312}\)). A larger \(\zeta'\) restores at most \(\zeta' m+2k\) as before, compared with its own certified \(\zeta m\), so the output error is identical.

\subsubsection{2. Finite comparisons and the same actual exact repairs}\label{src-local:Path-2340-AF:finite-comparisons-and-the-same-actual-exact-repairs}

Use \hyperref[src:Path-2530-AF]{Compatibility-Restricted Repair Edges for Stages A--F} §1 with its unchanged raw/conditional deviations \(10^{-1030}N\) and \(b_A=10^{-462}\). The direct A deterministic budget still holds since \(.35(2340)=819>805+\log_{10}(810000)+.001\); the raw and conditional squared exponents far exceed \(10^{270}\). The actual C factorial cap is \(R<10^{1063}\), whence \(R+1<\sqrt N\), \(4KR<10^{1689}\), below the actual per-guest side-adjacency deviation whose decimal log is greater than \(1762\) at the floor. The fixed-anchor opposite-side exponent exceeds \(N10^{-1258}/(128R)>10^{16}\), and the independent sign index exponent still exceeds \(N/10^{2050}\). The same C Hall, cap and routing proof applies directly.

In the W--D terminal-index comparison take the allowable deviation \(\Gamma\zeta_D N\) and the same martingales. The squared exponent is now at least \(\Gamma^2\zeta_D^2N/(100k_D)>10^{731}\). The unchanged \(10^5(D+1)(\sqrt N+1)\) deterministic bank is smaller than \(\Gamma\zeta_D N\); its comparison uses actual \(D=8\) of the A--C tests, not a geometric incidence cap. No conclusion of W--D on masks, avoiding already occupied labels, or fixed-index sampling ratios is weakened.

Keep the uniform reserved complete-path law, the actual reserve degree bound and compatible-anchor repair budget in \emph{Compatibility-Restricted Repair Edges for Stages A--F} §2. In both calls use its same \(\mu=e_0/(10^3 L_{\rm hit})\), same independent reserve split and the same conditional rejection and hit bounds. The cutoff change concerns only the support floor: both \(\mu^2\zeta'm/10^{185}\) exponents are now above \(10^{345}\). The fixed split normalization, actual marked reuse budget and restored rare terms still leave the identical \(10^{15}h\) relative vacancy comparison.

For the real rank ceilings take \FitDisplay{
                       b_l=m^{-.6935-.2466(l-2)} .
} The spare exponents for a pair, deficit one, and \(d_{\rm lab}\ge2\) are respectively \(.3065\), \(.0599\), and \(.5068d_{\rm lab}-.6935\). They pay the existing \(10^{480},10^{132},10^{300d_{\rm lab}}\) numerators including their initial margins, since at the floor the deficit-one comparison has \(140.166\) decades and at larger deficits the spare exponent is at least \(.16005 d_{\rm lab}\). Thus the same actual finite rank and class-averaged initialization hold. With the identical degree-four drift, immutable prefix clocks and entered supports the unit/live exponents are \FitDisplay{
            >m^{.6935}/10^{1615.1},\qquad
            >m^{.2466}/10^{569.55}.
} Their decimal logs at the floor exceed \(7.68\) and \(7.49\); both pay \(1000\log(4m)\) and the same unions and are monotone in the required ratios. All actual, exactly budgeted path repairs remain on the same reserved edges and vacant sites.

Set \(e_{\rm side}=10^{-450}\) in the independent E side experiment. Then \(8m^{-.4}<e_{\rm side}^2\) and \(e_{\rm side}^4m\ge10^{540}\). The actual \(\lambda^3m\) and \(.9\lambda^2\delta m\) side conversions still absorb \(25e_{\rm side}\) relatively to \(\gamma_D\), and the exact aggregate (23) is unchanged. Use \emph{Compatibility-Restricted Repair Edges for Stages A--F}'s direct linear F tail in place of the squared sufficient proxy in (F1). Its two genuine filtrations, mate forecasts, discrepancy corrections and integer budgets are unchanged; the exponent \(\gamma_F BN/(1600L)\) already exceeds \(10^{997}\). This finishes A--F at the claimed local order. \(\square\)


\subsection{Charge an internal repair edge only at compatible anchors: A–F at \(10^{2530}\)}\label{src:Path-2530-AF}
Keep the thicker paired request stock of \hyperref[src:Path-2708-AF]{Match the Local Path Floor to the Existing Terminal Network}, with its genuine relative A1/B.v, A2--A5 and both-sided marked inputs, actual raw loss and occupancy tests, and every (DE) condition. This is a \textbf{conditional local A--F} result, not a supply, bulk, geometry or global cutoff theorem. Take \FitDisplay{
  U=10^{224},\quad 10^{2530}\le m=N-1,\quad N\le10^{8100},
  \quad K\le U^{4.131},\quad \Pi\le U^{2.25}.
} For the deterministic A edits require the sharper actual delay \(R_q+2R_q/\delta_-\le N^{.67}\) (or these same separate allowances on each count). Keep the actual parity witnesses and \(c=\xi_{\rm path}=10^{-1350}\). The independent G construction at this order is \hyperref[src:Tested-hub-G-2530]{Network Absorption with Capped Reuse}.

\subsubsection{1. Finite tests, signs and geometry}\label{src-local:Path-2530-AF:finite-tests-signs-and-geometry}

Use the actual \(b_A=10^{-462}\) for the A-only label forecasts, with squared raw and conditional trim deviations \(10^{-1030}N\) as in \emph{Match the Local Path Floor to the Existing Terminal Network}. This tolerance is below both the raw-supply and finite forecast banks. Its independent squared exponent after division by \(100N\) exceeds \(10^{468}\). The geometric edits, paid separately, satisfy \FitDisplay{
       8100(N^{.67}+1)< \Gamma b_A N/100
} since \(.33(2530)=834.9\). No random deviation is required to outweigh \(N^{.6}\) or any other deterministic count in this comparison: the random additions beyond their conditional means and the deterministic deletions are charged separately to their own forecasts or supplies. In particular the within-qualified-set correction of \hyperref[src:Path-3360-AF]{Relative Entrance and Stages A--F} §2 retains its proportional \(20a_A/\delta_-\) and separate rounded terms. Do not replace a masked physical error or any prelisted raw (P3) or marked endpoint test by an order estimate.

In C retain the three genuinely different \hyperref[src:Path-3080-AF]{sign variance classes}. The factorial multiplicity bound and the per-guest mate-request bound use \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil<10^{1010}\) throughout this window. Thus \(R+1<\sqrt N\) and \(4KR<10^{1936}\), whereas the actual side-adjacency deviation has log above \(1952\). The fixed-anchor opposite-side exponent \(N10^{-1258}/(128R)>10^{259}\) and the independent paired-index exponent \(N/10^{2050}\) pay their unions. The edits at the singleton host and the same-index crossings use the original square-root incidence cap and actual Hall hypotheses.

\subsubsection{2. A compatible-anchor hit bound for uniform reserved paths}\label{src-local:Path-2530-AF:a-compatible-anchor-hit-bound-for-uniform-reserved-paths}

Keep the real one-path fractional law, the independent split probabilities \(\sigma_D=1/16,\sigma_E=4\cdot10^{-7}\), and the uniform complete-reserved-path preliminary law of \hyperref[src:Path-3584-AF]{Reserved Whole-path Proposals for Stages A--F} §3. We do not alter any collisions, rejection caps or repair embeddings. In addition to the same reserve menu events, impose \FitDisplay{
       \Delta(\text{physical reserve})\le 50\,p_-\sigma m .       \qquad\text{(1)}
} Indeed actual input density parameters are \(d_C\) in D and \(d_{ab}=(1\pm5\gamma_D)d_D\) with \(d_D\le18\lambda^2\) in E (\hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} §4). All are at most \(20p_-\) at this stock: \(d_C\le1.001p\le
1.001(2.112\cdot10^{-83})\), and \(18\lambda_+^2<
1.153\cdot10^{-83}\). The one-label physical setup gives initial total degree at most \(21p_-m\). Independent reserve sampling and Chernoff prove (1) with failure at most \(m\exp(-p_-\sigma m)\). This does not add any condition on the output of the ordinary matching or on its future repair set.

Write \(L_*=80/(\delta_-p_-\sigma^2)\). For a single specified site the accepted repair point cap is \(2L_*/m\), provided the unchanged rejection bound is below \(1/2\). For two adjacent specified interior labels \(x,y\), the enumeration of that same uniform whole-path law gives more precisely: * With only their common edge forced, the conditional probability of the pair is at most \(72/(\delta_-^2p_-\sigma^3m^2)\). * With an additional forced old endpoint edge it is at most \(144/(\delta_-^2p_-^2\sigma^4m^2)\) and is zero unless the old endpoint's label is in the physical reserve neighbourhood of the interior label next to it.

These constants include a factor two for the counting ratio and another two for rejection. The two slot factors are each at least \(\delta_-\sigma m/3\), and each wholly forced physical factor is at least \(p_-\sigma/2\). There cannot be two additional old endpoint edges at adjacent interiors: all requests have at least four edges. Neither count treats the two sites independently.

The ordinary matching supplies at most \(\mu m\) missing paths per forest and per endpoint host and at most \(\mu m^2\) in total. Condition on the entire matching now. For a specified edge, interior position pair and orientation, if an additional endpoint edge is forced, \textbf{only} paths with that endpoint in the neighbourhood in (1) can contribute. At most \(50p_-\sigma\mu m^2\) such missing paths exist by their original endpoint cap. Thus the sum of conditional hit probabilities over the entered repairs, for that shape and orientation, is at most \(7200\mu/(\delta_-^2p_-\sigma^3)\), not a bound with a second factor \(1/(p_-\sigma)\) on all \(\mu m^2\) paths. In the no-additional-edge case use \(72\mu/(\delta_-^2p_-\sigma^3)\). There are at most five adjacent interior position pairs and two orientations. Attachment hits at a fixed physical edge use the single-position cap and at most \(2\mu m\) missing paths; slot hits use that cap on at most six sites of each of the at most \(\mu m\) missing paths of its forest. Including these cases, the total hit probability budget on \textbf{any one resource} is at most \FitDisplay{
                    \mu L_{\rm hit},\qquad
       L_{\rm hit}=\frac{10^6}{\delta_-^2 p_-\sigma^3}.             \qquad\text{(2)}
} This is a predictable sum bound along every repair history. It does not condition upon which candidates will be accepted.

\subsubsection{3. Relative error, rank and exact finish}\label{src-local:Path-2530-AF:relative-error-rank-and-exact-finish}

Take \(e_{0,D}=10^{-2}h_D,\ e_{0,E}=10^{-15}h_E\) and \(\zeta'=e_0\zeta/100\) as in \emph{Match the Local Path Floor to the Existing Terminal Network}, but now set \FitDisplay{
                       \mu=e_0/(10^3L_{\rm hit})
} in each call. The reciprocal logs are \(508.165202\ldots\) and \(504.746662\ldots\). In either call \(100k^2(L_*\sqrt\mu+L_*^2\mu)<1/2\), since \(L_*<10^{139}\) and \(\mu<10^{-504}\). This justifies using the post-rejection point factors in §2 with the original legal reserve law. The precise charge (2), not the looser rejection estimate, governs tests: at most \(4t\) resources appear on any of the retained level-set supports of size \(t\), so their cumulative repair-hit compensator is at most \(e_0t/250\). One path hits at most \(2k\) resources on that support; the conditional chord of \hyperref[src:Fixed-path-reserve]{Fixed Edge and Slot Reserves for Path Repair} §2 at \(1/(2k)\) gives an \(e_0t\) hit bound with failure \(\le\exp(-e_0t/(4k))\). Each hit changes at most two terms. Consequently the actual certified vacancy, signed transfer and relative errors are unchanged. In particular retain the independent split comparison, its actual positive vacancy-product minima, the restoration of repeated and very small terms, and the full prescribed physical and guest-slot budgets.

Keep the actual degree-four drift rule \(\ell=\mu/[10^8(A+1)]\) and the real rank of \hyperref[src:Path-2708-AF]{Match the Local Path Floor to the Existing Terminal Network} §3, with \(b_l=m^{-.670-.235(l-2)}\). For the original initialization, the spare exponents are \(.330\) for pairs, \(.095\) for deficit one, and \(.530 d-.670\) for \(d\ge2\). At the floor these pay the \(10^{480},10^{132},10^{300d}\) numerators, respectively, with their existing initial margins. These are the actual endpoint-class and finite-density codegrees of \hyperref[src:Path-2850-AF]{Bounded Paths at on the Actual Thick Paired Stock} §2.

Here \(A+1<1280,\ s_{\rm PN}^{-J}<10^{561.12}\) and \(32/\ell<10^{520.78}\), with the usual time calibration. Using the actual variance/jump bounds of \emph{Match the Local Path Floor to the Existing Terminal Network} gives the unit exponent \(>m^{.670}/10^{1615.1}\) and live exponent \(>m^{.235}/10^{569.55}\); the latter has log above \(25\). The active pair cap is far below \(\ell\). Both exponents and the unchanged support comparisons pay their original polynomial and entered-prefix unions; e.g. \(\mu^2\zeta'm/10^{185}>10^{85}\). The direct W--D comparisons also hold: \(m^{1/2}\ge10^{1265}\) pays the \(\Gamma\zeta_D=10^{-1253}\) error with its \(10^5(D+1)\) deterministic coefficient and the independent squared index exponent exceeds \(10^{21}\). The two real matchings are followed by precisely the same complete repairs, not fractional adjustments or changes to previous labels.

Set \(e_{\rm side}=10^{-500}\) in the separate E side experiment. Then \(8m^{-.4}<e_{\rm side}^2\), \(e_{\rm side}^4m\ge10^{530}\), and the actual conversions through \(\lambda^3m\) and \(.9\lambda^2\delta m\) absorb \(25e_{\rm side}\). The exact aggregate (23), site projections, (RP) finite inequalities and parity comparisons are unchanged.

For \hyperref[src:Thicker-path-stock-F]{Degree Balance with a Larger Path Reservoir} keep all the actual inputs, discrepancy and completion analysis. Replace only the \textbf{sufficient squared} third size proxy in (F1) by its direct use \FitDisplay{
       2(4N)^{9L}\exp\{-\gamma_F B N/(1600L)\}<1/10 .
} Indeed the two frozen filtrations there each give that exponential tail, since every tested support has size at least \(BN/4\). Here \(B^{-1}<10^{1209},\ \gamma_F=1.6\cdot10^{-130}, L=4\); already \(\gamma_F B N/(1600L)>10^{1186}\) at the new floor. The other two (F1) size checks and the separate local-stop bounds are much smaller, including \(N\ge[10^{10}/(\gamma_E d^2\Delta)]^2\) if retained. No stock square inequality, mate test, correction choice or exact side count is relaxed. The A--F construction now meets the already separate G floor at this order. \(\square\)


\subsection{Actual Two-Mask Projection for Final Completion}\label{src:Actual-projection-G-2240}
Keep the \textbf{actual} thicker paired F output, six-role chest and stock, oriented and nested decomposition of \hyperref[src:Tested-hub-G-2530]{Network Absorption with Capped Reuse} (TH), and the exact fourth-role completion of \hyperref[src:Paired-fibres]{Matching Triangles to Guest Requests}. In particular retain the fixed-name exclusions and both genuine orientations of the order-four tests. This is a \textbf{conditional G-only} order, not a claim about A--F or the ordinary bulk. Take \FitDisplay{
 m=N-1\ge10^{2240},\quad b=m/2,\quad s^2=1.6\cdot10^{-90},
 \quad p\ge2s^2,\quad \alpha=10^{-4},\quad\beta=10^{-24}.
} Change the crossing-vacancy parameter and the matching accuracy to \FitDisplay{
                 \rho=10^{-92},\qquad \mu=10^{-196},
   \qquad M=\lceil s^{-23.52}\rceil .
} The larger vacancy budget will be charged against the \textbf{actual} two mask product in the projection, not against the much weaker \(s^2\).

\subsubsection{1. Actual projection and vacancy budgets}\label{src-local:Actual-projection-G-2240:actual-projection-and-vacancy-budgets}

The stock of \emph{Matching Triangles to Guest Requests} has \(d_4,d_5\ge .99\delta\), \(\delta\ge .99\cdot10^{-40}\) and \(d_6\ge4\cdot10^{-43}\). Every product \(a b'\) of two distinct role mask densities is therefore at least \(3.9\cdot10^{-83}\), so the actual comparison scale in \hyperref[src:Smooth-G]{Preservation of Triangle Projection Estimates} §6 is \(P=pab'\ge
(3.9\cdot10^{-83})p\). Use its \textbf{same} telescoping, exact centers, tracked levels and triangle count, with the new \(\rho\) throughout both the fractional balance and the ideal counts \(P(n-\rho u)\), \(P(1-\rho)w\). The relative absolute-error budget per level, including matching and the later completions, is still below \(10^{-8}\): in units of \(Pn\) it is at most \FitDisplay{
    10^{-12}+\frac{3\rho}{a b'}+\frac{6\mu}{p a b'}<10^{-9}.
} The use of \(Pw\) instead of \(Pn\) in the continuing case costs at most a factor \(1/(1-\alpha)\). The untracked tail \(2s^5 b+L\) still costs less than \(10^{-8}Pb\) by §3. Thus the original projection (5), with its same relative \(0.001\), is retained for the actual role degree. There is no change to the fourth-role eligibility or reuse proof.

Use the original directed crossing transport and signed physical fractional corrections from \emph{Relative Inheritance in G} §1. The vacancy relative error \(600(\beta+6\epsilon_0 u/(\rho w))\) remains \(<10^{-13}\) with \(\epsilon_0=10^{-33}s^2\). In particular \(10^{-13}\rho<
\beta\), so its deficit and relative weight corrections, and the physical upper \(2/(p^2n)\) on one triangle, are unchanged.

In all the local degree and two-vacancy tests of \emph{Stage G at a Smaller Size by Local Vacancy Observations} §2, after dividing by the true positive underlying support, the matching error is at most \(2\mu/\rho\) or \(2\mu/\rho^2\), respectively. The latter is \(2\cdot10^{-12}\), so even with the two fractional vacancy factors at relative \(10^{-13}\) each and current input error \(\beta\), their total relative error is \(<10^{-10}\). The upper bounds in its (1), the lower support \(p^2\rho^2u/2\), and all single- and two-vacancy tests of \emph{Preservation of Triangle Projection Estimates} and \emph{Relative Inheritance in G} follow on the same inputs. The positive supports and zero tests are not merged; in particular still use unpaid outer degree \(\Delta\le4\mu pn\).

The stopped expected first-loss quantities are still strictly small: \FitDisplay{
\begin{aligned}
 64\mu p^2 n&<10^{-3}p^2\rho^2u,\\
 32\mu p^{k+1}n&<10^{-14}p^kD_*,
 &&D_*=p\rho u,\quad k=0,1,2,\\
 192p^2\rho^2n&<.0001pt_v,
 &&t_v\ge p\rho\alpha n/4,\\
 128\rho/\alpha&<10^{-29}.
\end{aligned}
} The first loss ratio is at most \(128\mu/(\alpha\rho^2)=
1.28\cdot10^{-6}\); the others follow from \(n/u\le2/\alpha\). No union is weakened: the same entered exponential tails depend on \(p^2\rho^2u,\ p^kD_*,\ pt_v,\) or the representative \(p^4\alpha^2 u/8\), all with logarithms larger than \(590\) at the new floor even after their fixed tolerance factors. Thus local greed, exact balance, and next-inner preservation apply with their old neighbourhood directions and actual edge veto.

\subsubsection{2. Nested sizes and the faster physical matching}\label{src-local:Actual-projection-G-2240:nested-sizes-and-the-faster-physical-matching}

Use the same exact nested landing interval as TH; \(\log(b/M)>2720\) and the interval for its number of levels has length \(>10\). The ratios stay in \([\alpha/2,\alpha]\); the final role size is exactly \(M\). Choose the same hypergeometric samples, now with additive deviation \(u^{.51}\) at size \(u\). The separate per-test failure is at most \(2\exp(-2u^{.02})\), which pays each polynomial family at \(u\ge M\) with the same parent-size and tracking conditions. The geometric relative-to-size loss is at most \(4M^{-.49}\). Dividing by the old worst four-factor product \(s^8\), this is at most \(4s^{.49(23.52)-8}<10^{-34}s^2\). Orientation uses TH's exact-mean estimates with \(e=s^{20}\) and cap \(\lceil s^{14}b\rceil\); the exponent \(2e^2b>10^{444}\) already pays the original union. The untouched precision \(\epsilon_0\) is therefore unchanged.

At a nonfinal matching level \(n\ge M/\alpha\). Use the very same rank-three whole-run proof and constants of \emph{Sparse Final-edge Indexing for Stage G} §3, now with \FitDisplay{
  A=1+\log(10^{10}(8192+1)/\mu),\qquad
  \ell=\mu/[10^{20}(A+1)],\quad J=\lceil A/\ell\rceil,
  \quad z=1-\ell(1+\ell).
} We have \(A+1<486,\ 32/\ell<10^{220.20}\) and \(z^{-2J}<10^{425.80}\) from \(2\cdot1.01(A+1)/\log 10\) using the actual \(A+1=485.343565\ldots\). The actual point pair cap on entered histories is \(\bar b=2z^{-2J}/(p^2 n)<10^{605.10}/n\). At \(t=\ell/32\) use the original variance and jump \(18432(A+1)\bar b,\ 48\bar b\). Both terms of the weaker Bernstein exponent now exceed \(n/10^{1053.4}\). Since \(\log_{10} n\ge
23.52\log_{10}(1/s)+4>1059.99\), this beats \(200\log(4n)\) at every level. The original drift \(4CB^2(A+1)\bar b<\ell/64\) holds directly.

For the local potential and still-active terms, the same degree-four/rank-three bookkeeping has variance at most \(s^{-.36}q\) and jump at most \(s^{-.122}\) on scale \(q\ge s^9 n\); the constants and exposure sums only improve when \(A+1\) decreases. The centered threshold remains \(\mu q/(100\cdot8192)\). Its reciprocal multiplier has decimal log \(<201.92\), so each exponent is greater than \(n/10^{826}\). These bounds preserve the original signed drift, potential, active counts and sum-of-hits ranges. All are on entered histories, with no conditioning on later matching or repair success.

\subsubsection{3. Same pairing absorber and exact endgame}\label{src-local:Actual-projection-G-2240:same-pairing-absorber-and-exact-endgame}

Plant exactly the TH single-hub rearrangeable network and sparse rings, with the same choices, nonhub caps and physical edge inventory. For the new final \(M\) put \FitDisplay{
 L=2000pM^2\log_2(4M),\qquad
 g=\lfloor10^{-34}p^4\alpha^2b\rfloor .
} At \(p=2s^2,\ m=10^{2240}\), \(\log_{10} L<2030\) and \(L/(p^2 b)<10^{-31}\) using the actual \(\log_{10}L<2029.36\). The comparison is worst at this lower \(p\); also \(g\gg
100pM\log_2(4M)\) and \(L/g\ll p^4b\) uniformly. All local pair palette and nonhub adjacency losses in TH §§1--2 therefore still fit, with the original count and uniform conditional point bounds.

For the high hub the expected loss into any prelisted required first-level set \(S\) is at most \(40 L |S|/(p^2b)<4\cdot10^{-30}|S|\). Even at this larger bound the chord at \(1/2\) yields failure at most \(\exp(-10^{-27}|S|)\) at \(10^{-26}|S|\) deletions, since jumps are in \([0,2]\). So the same \(\beta\) first-level entrance and untouched inner tests follow, not a blanket bound on the hub degree divided by the smallest four-factor support.

Both remaining comparisons follow using the actual \(p\): \FitDisplay{
      L<10p\rho b/\alpha,\qquad
          2s^5b+L<10^{-8}Pb,\qquad P\ge3.9\cdot10^{-83}p.
} For example \(\log_{10}(L/(pb))<-120\) at the new floor and it decreases thereafter. The final role paths, ring menu, two-mode exact coverage and untouched final core are all unchanged. \emph{Matching Triangles to Guest Requests} retains its actual \(\pi d_6\) product, both degree ratios, and finite term \(48/(\pi^4s^4m_{\rm ch})\), which remains negligible at \(m_{\rm ch}\ge10^{2240}/2\). This proves exact G on its stated input. \(\square\)


\subsection{Plant the network absorber with capped reuse: a local G floor at \(10^{2530}\)}\label{src:Tested-hub-G-2530}
Keep the actual thicker paired F output, oriented chest, four-name tests, nested-cover construction, matching/projection law and exact fourth-role assignment of \hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion} (NA), as well as the same network slot and cycle choices. We change only the \textbf{placement} of the network's ring auxiliaries and the entrance test accounting. This gives the conditional G-only order \(m=N-1\ge10^{2530}\); it is not an A--F or a common cutoff.

Write \(b=m/2\), \(p\ge2s^2\), \(s^2=1.6\cdot10^{-90}\), \(\alpha=10^{-4}\), \(\rho=10^{-18}s^2\), \(\beta=10^{-24}\), \(M=\lceil s^{-26.67}\rceil\), and \FitDisplay{
 L=2000pM^2\log_2(4M),\qquad
 g=\lfloor10^{-34}p^4\alpha^2b\rfloor .
} The original sum bound gives fewer than \(L\) edges and new label positions in all slots and rings. At minimum \(p,b\), the decimal log of \(L\) is below \(2312.3\); compare involving \(L\) with the \textbf{true} \(p\) before using the lower bound on \(p\). In particular \(L/(p^2b)<10^{-38}\), \(g\gg100pM\log_2(4M)\), and \(L/g\ll p^4b\).

Use the nested first sets and the uniform physical complement from NA; all added positions below lie in that complement. The exact final size \(M\) is obtained with the same landing interval: \(\log(b/M)>3060\), so the interval with endpoints \(\log(b/M)/\log(1/(.6\alpha))\) and \(\log(b/M)/\log(1/(.9\alpha))\) still has length greater than one. The original complement and nested original-graph typicality tests (including one guest mask for tracked tests) are all pretested as before, before planting any slots/rings.

\subsubsection{1. Paths first; old-side versus new ring loads}\label{src-local:Tested-hub-G-2530:paths-first-old-side-versus-new-ring-loads}

Keep the single hub \(h\). Choose every hub path from its \(h\) end, with globally fresh interior physical labels across \textbf{all} hub paths. A position sees at most two prescribed adjacent labels; the first position sees \(h\) and at most the other endpoint. The path palette is at least \(p^2b/3\) by the pretested complement, so globally avoiding all previous path labels, the reserved core and \(h\) costs less than half its size. Choose uniformly among the remaining candidates. In particular the selected neighbor of \(h\) has point probability at most \(6/(p^2b)\), conditional on the entered history. Now all original cycle input sides are fixed. They can share a reserved hub path or a potential core side as permitted in NA. Their vertices within one cycle are distinct.

Reserve all path edges in a global edge inventory. An auxiliary ring may reuse a physical label of another ring or a hub-path interior outside its own input cycle, but within a ring all vertices must be physically distinct and avoid all its own input vertices and \(h\). Every new edge must be absent from the previously reserved inventory and not duplicate another new edge of its ring. No putative input side is re-reserved. Count a physical label once for each time it is used as an \textbf{auxiliary ring vertex}, and veto it after \(g\) such occurrences. At any time at most \(L/g\) labels have filled this cap.

The nonhub degree in the reserved graph is at most \FitDisplay{
                    8g+100pM\log_2(4M)+8
                      <10^{-32}p^4\alpha^2b=:D_* .
} Indeed every ring auxiliary vertex has degree at most eight, including its two attachments. Each hub path occurs on the input of at most three menu cycles: at most two network arcs in the relevant direction and a possible identity or core arc. A core vertex has at most \(2q_x(1+2a_x)\) incident paths and gets at most two added side incidences per cycle occurrence. Using \(q_x<2(1.001)pM\) gives the displayed old-side bound. Distinct hub-path interiors have the constant old-side cap. The same bound is valid with degrees summed across physical copies of a nonhub label. The hub itself has degree at most \(L\).

\subsubsection{2. Choose the two hub ring neighbors together}\label{src-local:Tested-hub-G-2530:choose-the-two-hub-ring-neighbors-together}

For each menu cycle rotate its input vertices so that \(h=z_1\). Its ring vertices \(w_1,w_k\) on the two neighboring input sides are selected simultaneously, before the other vertices of that ring. Each must meet its own two named side endpoints. Both such original palettes have size at least \(p^2b/3\), and the orientation requires the edge between the two chosen vertices. After excluding locally repeated names, each vertex on either palette has between \(p^3b/3\) and \(2p^3b\) neighbors in the opposite palette, by the same complement tests with three distinct fixed labels. The two palettes are in different roles. This bounds the original number of allowable ordered pairs below by \(p^5b^2/10\) (use the actual complement fraction \(1-3\alpha\) and its relative tolerance, stronger than the individually rounded inequalities).

Exclude choices whose h-incidence or other side incidence was previously reserved, as well as saturated labels. On either side at most \(L+D_*+L/g+20\) labels are lost, removing at most \(2p^3b\) candidate pairs per label; the sum is \(o(p^5b^2)\) by \(L/(p^2b)<10^{-38}\). A previously reserved mutual edge loses in total at most \(2p^2bD_*\) pairs, also \(o(p^5b^2)\). A missing mutual edge or repeated physical label is never an option. At least \(p^5b^2/20\) pairs remain. Choose uniformly from them. Since each one label occurs in at most \(2p^3b\) pairs, the \textbf{two marginal} conditional point probabilities are bounded by \(40/(p^2b)\). This is a count of the actual legal pair choices, not independent sampling of the endpoints.

For the remaining ring positions use the cyclic indices \FitDisplay{
 1,6,5,3,2,4\quad(k=6),\qquad
 1,9,8,6,5,3,2,4,7\quad(k=9).
} The first two in each are the pair already chosen. The original diagonals are \(13,35,15\), and for nine also \(16,68,18\). Checking this list, each later position has at most two earlier ring neighbors and its two side endpoints (neither is \(h\)). Thus its palette has at least \(p^4b/3\) elements. Avoiding locally repeated names, saturated labels and the at most \(4D_*\) edges physically incident to those fixed labels does not exhaust the palette. Add to the global inventory every actual ring edge exactly once at the later of its chosen ends (with its side incidences at that end's choice). Freshness \textbf{inside} a ring guarantees its original two signed decompositions, and edge disjointness \textbf{between} rings, not label disjointness, is all that is needed for their simultaneous use. No new edge is internal to \(V_1\). The same balanced \(A\) with the same universal two-mode core property has now been planted.

\subsubsection{3. The high-degree hub is paid against each actual test}\label{src-local:Tested-hub-G-2530:the-high-degree-hub-is-paid-against-each-actual-test}

Prelist the genuine first-level original-graph physical or one-guest-mask candidate sets used by the level zero relative proof. These sets are fixed after nesting and orientation, before the above plantings. A relevant positive test has size at least \(p^4\alpha^2 b/4\) with its actual distinct-name restrictions. If its constraints contain an edge to the hub role, call its original candidate set \(S\). Only a planted edge at \(h\) can contribute to its loss via that role; no other role of the same physical label is an extra fixed name. The conditional expected number of such lost candidates, summing over eligible placements, is at most \(40L|S|/(p^2b)\): each added hub incidence is chosen as the adjacent path label or one of the two ring positions of §2, at the stated point bound. Ignore their other eligibilities in this upper charge. The increment per trial is bounded by two, and conditional means are bounded on entered histories independently of the later choices. The exponential chord at \(1/2\) shows that the probability of more than \(10^{-26}|S|\) such losses is at most \(\exp(-10^{-27}|S|)\); indeed the mean is below \(10^{-35}|S|\). The original polynomial union of tests is covered. No loss of a label not required in the test is charged to it.

For the other fixed names, the deterministic loss is at most \(4D_*\), hence relatively at most \(16\cdot10^{-32}\). The hub and nonhub charges plus the old sampling/orientation precision are below \(\beta\). Inner-only tests are untouched, as required. This replaces only the old first-level inequality involving \(L/(p^4b)\); max degree at the hub is \emph{not} assumed small on that scale.

\subsubsection{4. The remaining original comparisons}\label{src-local:Tested-hub-G-2530:the-remaining-original-comparisons}

For orientation and score repair keep \(e=s^{20}\) and the intermediate cap \(\lceil s^{14}b\rceil\) of NA. The union still has logarithmic exponent above \(733\) in base ten, and the path alternatives and relative score errors are unchanged. The same checks give \FitDisplay{
        L<10p\rho b/\alpha,\qquad
        2s^5b+L<10^{-8}P b\quad(P\ge ps^2).
} The first compares true \(L\) to an available degree budget; the second is the projection-tail allowance, including the possibly heavy hub and \textbf{all} absorber triangles. After the stronger first-level test handling above the original relative level induction applies literally. Its nonfinal lower level \(M/\alpha\) is unchanged, with the same rank-three unit, support, matching and conditional next-layer exponents. The absorber still covers the final balanced graph by the same network pairing, and the true \hyperref[src:Paired-fibres]{Matching Triangles to Guest Requests} argument for assigning each triangle its actual guest meets its finite and union comparisons at \(m_{\rm ch}\ge10^{2530}/2\). All real guest masks, terminal pairs and edge counts are unchanged. \(\square\)


\subsection{Matching Triangles to Guest Requests}\label{src:Paired-fibres}
Use the conditional stock and \(m=N-1\) order of \hyperref[src:Paired-path-4900]{Paired P Stock: a Conditional 4,900-decade Local Floor} and its unchanged physical triangle decomposition and projection counts \hyperref[src:Smooth-G]{Preservation of Triangle Projection Estimates} (5). This note replaces the two unnecessary product-density hypotheses and the future-row loss calculation in \emph{Preservation of Triangle Projection Estimates} §7. With \(\lambda\) of order \(\delta/100\), one may \textbf{not} use its old \(\pi=d_4d_5\ge25s\), \(\pi d_6\ge25s^2\), or \(d_6/\pi\) upper bound. The actual chest and all edge, slot and terminal-incidence demands are unchanged.

\subsubsection{1. Actual mask scales and the fibre cut}\label{src-local:Paired-fibres:actual-mask-scales-and-the-fibre-cut}

Write \(b=(N-1)/2\), \(m_{\rm ch}=b+|U|\) for the chest size and \(\gamma=400\gamma_F\). \emph{Quantitative Triangle Completion} §§2--3 give \(d_4,d_5\ge .99\delta\), \(\lambda_-\le d_6\le2.01\lambda\), and \(p b=d_6|U|\). The rounded stock has \(\delta\ge.99\cdot10^{-40}\), \(\lambda\le8\cdot10^{-43}\), \(\lambda_-=4\cdot10^{-43}\), \(s^2=1.6\cdot10^{-90}\). Therefore \FitDisplay{
 \pi\ge9.60\cdot10^{-81},\quad
 \pi d_6\ge3.84\cdot10^{-123},\quad
 \max(d_6/d_4,d_6/d_5)<.0165.
} In particular each \(d_4,d_5,d_6\) is above \(s\), so all order-four product floors \(s^8\), the inequalities \(pab'\ge2s^4\) for the projection counts, and preceding triangle tests are retained. Those steps do not use the stronger product bounds on \(\pi\).

Use the same fibres, with size \(T_z=a_z\), and put \(D=\pi d_6|U|=\pi p b\). Since \(p\ge2s^2\) and \(b\ge m_{\rm ch}/2\), we have \(D\ge\pi s^2 m_{\rm ch}\). Use the original squared cut error in \emph{Preservation of Triangle Projection Estimates} §7. At \(i,j\ge D/4\) its upper bound is \FitDisplay{
 \frac{12\gamma}{\pi d_6}
       +\frac{48|U|}{\pi^2D^2}
    \le .0002+\frac{48}{\pi^4s^4m_{\rm ch}}
    < .03^2 .
} Here \(12\gamma=7.68\cdot10^{-127}\), and \(m_{\rm ch}\ge(N-1)/2\) at the stated local order more than pays the second term. Also \(D\gg\log m_{\rm ch}\). The degree bounds and the cut argument therefore give exactly the same spanning \(\lfloor D/2\rfloor\)-factor after \(.15D\) deletions, and link probabilities at most \(2.1/D\).

\subsubsection{2. Future-row reuse: sum by eligible guests instead}\label{src-local:Paired-fibres:future-row-reuse-sum-by-eligible-guests-instead}

Fix a future row \(r=(x,y,z)\). For losses via \(x\) consider \textbf{only} its future eligible guests, at most \((1+\gamma)D\). For each such guest \(g\), all possible earlier matches using \(x:E_4\) are among the triangles \((x,y',z')\) counted by projection (5) in role \(X\), at most \((1+.001)b_x d_5d_6\) triangles. Any such earlier eligible matching link has conditional probability at most \(2.1/D\), given the previous history before the first failed fibre. These are upper bounds on original eligible links, so deleting links in an entered fibre only reduces the sum being bounded. Swap the order of the two finite summations, first by \(g\), then by eligible earlier triangle. The predictable loss budget is at most \FitDisplay{
  (1+\gamma)D\,(1+.001)b_xd_5d_6\,\frac{2.1}{D}
   \le 2.1(1+.001)(1+\gamma)^2\frac{d_6}{d_4}\,D
   < .045D .
} The inequality uses \(b_x\le(1+\gamma)d_6|U|\). For losses via \(y\) interchange the masks and use \(c_y\) and \(d_6/d_5\). In each earlier fibre, there is at most one triangle containing the specified \(x\) (or \(y\)), because each corresponding physical edge occurs once. Thus the loss is still an indicator at that step, even if several earlier eligible guests were possible. No probability of different eligible matches is multiplied together, and no new assumption on a common neighbor of two different fibres is used.

For a future \textbf{column} the original calculation already sums by eligible rows and uses the same projection bound, now with the actual ratios \(d_6/d_4,d_6/d_5<.0165\). Its budgets are likewise each below \(.045D\), with at most one match to the fixed guest at each earlier fibre. All four original stopped chord estimates and the \(.15D\) deletion cap therefore follow. This completes the same exact last paths with no edge or guest-slot reuse. \(\square\)


\subsection{Effective G with spread-out transports and sequential guest assignment}\label{src:Smooth-G}
This is a replacement for the tolerances in \emph{Effective Stage G with Telescoping Projections}, with the same exact terminal task. We keep the signed triangle absorber of \hyperref[src:Vortex]{Nested Triangle Completion} but reduce the loss in the fractional adjustment and the degree corrections. We do \textbf{not} need the fourth-role nibble in this version.

\subsubsection{1. Input and notation}\label{src-local:Smooth-G:input-and-notation}

Use the full and active host conventions of \hyperref[src:Effective-G]{Quantitative Triangle Completion} §§1--3, its exact counts, degrees and loop exclusions, and the same actual chest. Assume \FitDisplay{
 \delta\le10^{-14},\quad \lambda\le\delta_-^2/100,\quad
 \sigma_0\le\lambda/10^4,\quad 0<\sigma_{0,-}\le\lambda_- .
} As there, subscripts minus give fixed positive lower bounds for the actual fractions. Set \FitDisplay{
  s=(\lambda_-\sigma_{0,-})^{1/2},\qquad
  \boxed{\quad 0<\gamma_F\le s^8=(\lambda_-\sigma_{0,-})^4,\qquad
 N\ \ge\ \left\lceil\max\left\{2s^{-700000}+2,\
                1000 L_F/(\gamma_F\delta_-),\ 2/\lambda_-\right\}\right\rceil .\quad}  \qquad\text{(S1)}
} Take \(4\le L_F\le20\), truncating a larger order if necessary. In the two input tests from F it suffices to have total order four, as specified in \emph{Effective Stage G with Telescoping Projections} §1: at most four fixed names across the five lists of the paired-index test, and at most four fixed distinct indices in the guest test on \(J_0\). No expansion to unrestricted tests is made.

Put \(V=[(N-1)/2]\), \(b=|V|\), \(U=J_0\), \(m=b+|U|\), and use \(p=d_1\), \(a_v=\deg_6(v), b_v=\deg_1^+(v), c_v=\deg_1^-(v)\) as in \hyperref[src:Orientation]{Orientation of the Physical Blocks}. The translation in \emph{Quantitative Triangle Completion} §§1--3, now with \(\gamma=400\gamma_F\) and at most four factors, gives every chest test needed here, with relative error at most \(\gamma\). In particular \FitDisplay{
 \begin{gathered}
 s\le10^{-32},\quad m\ge s^{-700000},\quad b\ge m/2,\quad p\ge 2s^2,
 \quad d_2=d_3=2pb/(b-1),\\
 d_6\in[\lambda_-,2.01\lambda],\quad d_4,d_5\ge .99\delta,\quad
 d_6|U|=pb\ge s^2m,\quad \pi=d_4d_5\ge 25\lambda_-\ge25s, \\
 a_v,b_v,c_v=(1\pm\gamma)pb,\quad
 \deg_2(v)=a_v+b_v,\quad \deg_3(v)=a_v+c_v .
 \end{gathered}                                                     \qquad\text{(S2)}
} All three mask densities are at least \(s\). The unoccupied labels of a given guest need not be independent of one another. We only use the supplied tests on distinct physical labels.

\subsubsection{2. A transport bound and the initial orientations}\label{src-local:Smooth-G:a-transport-bound-and-the-initial-orientations}

\textbf{Signed transport.} In a bipartite graph with part sizes \(l_1,l_2\), let degrees be at most \(2P\) times the opposite part size. Suppose every missing pair has at least \(P^3 l_1l_2/16\) three-edge paths. Row and column demands of equal total and absolute values at most \(\epsilon\) times the opposite size can be realized by signed entries supported on this graph with \FitDisplay{
                        \|\text{entry}\|_\infty\le 600\epsilon/P.     \qquad\text{(4)}
} Use the complete-rectangle matrix from Vortex §2a, of norm at most \(3\epsilon\), and distribute each missing entry uniformly as \(+,-,+\) along its three-edge paths. For a fixed edge in each of the three possible positions, at most \(4P^2l_1l_2\) choices of the other two vertices contribute, by the two degree upper bounds. Hence the cost is at most \(3\epsilon+3\cdot3\epsilon\cdot4P^2\cdot16/P^3\), as asserted.

\textbf{Orientations.} Use the roles \(X\to Y\to Z\to X\) from Orientation. In colour 2 the desired outdegree on \(V\) is \(a_v\) and in colour 3 it is \(c_v\). In each separately, let \(f_v\) be the difference from half the undirected degree, so \(\sum f_v=0,\ |f_v|\le\gamma pb\). In the bipartite copy of that undirected colour use (4) with \(P=d_i,\ \epsilon=\gamma p\), row margins \(f_v\), column margins \(-f_v\). The hypotheses follow from the one- and two-name tests: take a neighbor of the first label and then a common neighbor of that neighbor and the last label. These last two names differ even when the missing pair is diagonal. If the resulting entries are \(A_{uv}\), give direction \(u\to v\) probability \FitDisplay{
                  1/2+(A_{uv}-A_{vu})/2 .
} The absolute bias is at most \(300\gamma\), and the row sums are exactly the desired expected outdegrees.

Orient independently across edges and colours. As in Orientation §1, a test on \(V\) uses independent bits across candidates and distinct bits for all its incidences. The mean has relative error at most \(3000\gamma+20/b\) compared to the oriented product (use \(d_i/2=pb/(b-1)\)). This also holds with one fixed guest mask and at most four incidences in total. With positive probability all additive deviations, including outdegree deviations, are at most \(e b\), \(e=s^{50}\): use \(4(20m)^{10}\exp(-2e^2 b)<1\). Correct each colour's scores by the untouched two-path reversals of Orientation §1 with intermediate cap \(\lceil s^{35} b\rceil\). At most \(s^{15}b\) intermediates are full and at most \(3s^{35}b\) arcs have changed at each vertex in the colour. Before correction every ordered pair of distinct labels had at least \(p^2b/2\) two-paths. Thus the corrections succeed. With every tested product at least \(s^8\), the resulting order-four relative errors, including all these changes, are at most \(2\cdot10^6 s^8\). The graph is balanced at each role-vertex as required in Vortex. All tests on \(U\) are unchanged.

\subsubsection{3. Nested classes and the absorber}\label{src-local:Smooth-G:nested-classes-and-the-absorber}

Use Vortex §1 with \FitDisplay{
       \alpha=10^{-4},\qquad \rho=10^{-10}s^7,\qquad
       \nu=s^{3600},\qquad M=\lceil s^{-160000}\rceil .
} Here \(\rho\) is the conditional vacancy scale in a crossing rectangle, not the number of paths per guest divided by \(N\). As there, \(V_j\) means three sets of size \(n_j\), \(n_0=b\), \(n_{j+1}=\lfloor\alpha n_j\rfloor\) until the last size \(v\in[M,2M/\alpha]\). At a nonfinal level write \(n=n_j,\ I=V_{j+1},\ O=V_j\setminus I,\ u=n_{j+1},\ w=n-u\). Call the level tracked when \(n\ge s^5 b\).

Preserve original-graph physical tests of order at most four in the nested classes and their differences, and, for tracked levels, tests with one guest mask up to the same total order. Preserve each into \(I\) and \(O\) with fixed labels from \(V_j\); also preserve physical tests into \(V_{j+2}\) if present with labels from \(V_j\). Require relative error at most \(10^7 s^8\). Use Vortex §1's sequential hypergeometric argument: at every sampling step include also the tests with labels from the immediately preceding level, already controlled into the current sets. At a tracked step \(m\le2s^{-5}n\le n^2\); the preceding size is at most \(2n/\alpha\). Fewer than \(10^5 n^{12}\) choices per step suffice, so the same deviation \(u^{2/3}\) and total normalized sampling error \(4M^{-1/3}\) work, as all products are at least \(s^8\). At the first step choose the three sets as physically disjoint uniform samples as before. Also preserve the tests into the physical complement of their \textbf{union}, a uniform subset of size \(b-3n_1\).

Keep the universal balanced absorber \(A\) and all its slots and menu cycles from Vortex §1. Choose every auxiliary label from that last physical complement, including the hub, with all choices fresh. In the six- and nine-site ring use respectively the orders \FitDisplay{
            1,3,5,2,4,6 \qquad\text{and}\qquad 1,6,8,5,9,7,3,2,4 .
} The additional diagonals are \(13,35,15\) and in the longer ring also \(16,68,18\); each position has at most two earlier ring neighbors and two original side endpoints. These are distinct physical labels. Every required position has at least \(p^4 b/3\) choices before the \(10^4 v^4<s^{1000}n_1\) exclusions. There is no loss of \(3\alpha b\) from a small candidate set, precisely because its count is already in the complement. Thus \(\Delta(A)\le10^4v^4\), no edge of \(A\) is internal to \(V_1\), and every balanced subgraph of the final sets together with \(A\) admits the prescribed two-mode decomposition.

\subsubsection{4. Exact fractional target with a spread-out cone}\label{src-local:Smooth-G:exact-fractional-target-with-a-spread-out-cone}

At a level start with the original oriented graph on \(V_j\) minus deletions of maximum degree at most \(10p\rho n/\alpha\), keeping balance and with no deletions internal to \(I\). Initially just remove \(A\). For the tests of §3 into \(O,I,V_{j+2}\), when applicable, we have current relative error at most \FitDisplay{
                                \beta=10^5 s.
} Indeed at most \(40p\rho n/\alpha\) candidates are lost, while the original target is at least \(p^4\alpha^2 n/4\). The quotient is at most \(160\rho/(p^3\alpha^3)\le2000s\). Within \(I\) alone retain the stronger undeleted bound \(10^7s^8\).

Use (4) at \(P=p\) in the crossing rectangles and in the links on two outer classes of a vertex of the third role. The same counts as Vortex §2a give at least \(p^3l_1l_2/16\) paths. For a link the sizes \(l_i=(1\pm\beta)pw\) and degrees \((1\pm\beta)p^2w\) verify the degree upper bound as well. Neighbors of the link vertex have labels distinct from it; the other two names in a three-name test are distinct in their common role.

Prescribe \(s_X,s_Y,s_Z,D_x\) and the exact vacancy margins of Vortex §2b. In each crossing rectangle the change from constant vacancy \(\rho\) has absolute margin at most \FitDisplay{
                  \epsilon=p(\beta\rho+6\cdot10^7s^8 u/w)
} times the opposite size, by the degree and undeleted internal edge tests. By (4), crossing vacancies are \(B_e=\rho(1\pm10^{17}s)\), using \(u/w\le2\cdot10^{-4}\). All are strictly between zero and one. Vortex §2b proves exact balance of this fractional residual and hence of the complementary target.

Begin with its §2c weights \FitDisplay{
          w_1=(1-\rho)/(p^2 w),\qquad
          w_0=(1-(1-\rho)u/w)/(p^2w)
} on triangles with one and zero inner vertices respectively, excluding triangles with two or more. Initial deficits against load 1 on outer edges and \(1-B_e\) on crossings are at most \(2\beta\), by the two-label tests and \(\rho\,10^{17}s\le\beta\). Correct first in every inner link, as in Vortex: each triangle costs at most \(2400\beta/(p^2w)\) by (4). At most \(2p^2u\) such triangles meet an outer edge, giving remaining deficits at most \(4\beta\). Next correct in every outer \(Z\)-link, costing at most \(4800\beta/(p^2w)\) each. There remain on \(O_X,O_Y\) signed entries \(R_{xy}\) of modulus at most \(E=10^4\beta\) and zero row and column sums. This uses at most \(2p^2w\) completions per edge and balance after each correction.

Here is a sharper coning estimate than charging an entire signed edge to a single triangle. Represent each row \(x\) by its wedges \FitDisplay{
      (R_{xy}/d_x)(+xy,-xy')\quad (y,y'\in N(x)),
      \qquad d_x=|N(x)\cap O_Y|
} where the neighbors in this display are in \(O_Y\). The sum equals the row by zero row sum; omit trivial wedges. Average over a uniform pivot \(y_0\in O_Y\). For each wedge, transfer it uniformly to rows \(x'\) adjacent to \(y,y',y_0\) (repetitions counted once), at least \(p^3w/2\) choices. The difference is an alternating square or zero. Split each transferred wedge at the pivot, deleting zero spokes. For each \(y\ne y_0\) the total signed coefficient over all rows on the spoke \((+y,-y_0)\) is zero by column balance. Transfer each such spoke uniformly to all rows adjacent to \(y,y_0\), at least \(p^2w/2\) choices. The new spokes cancel, leaving only alternating squares from the two transfers.

For a fixed unoriented square, the first transfers cost at most \(32E/(p^3w^2)\). Indeed for each of four choices of original row and column the coefficient is at most \(2E/(pw)\); the pivot must neighbor the recipient row (probability at most \(2p\)), which receives a share at most \(2/(p^3w)\). For a fixed pivot, recipient row \(x'\) and nonpivot column \(y\), the absolute mass reaching this spoke is at most \(32E/p\). There are at most \(2pw\) other columns \(y'\) adjacent to \(x'\), at most \(2p^2w\) original rows meeting \(y,y'\), and two orders, with the same coefficient and share bounds. The second transfers therefore cost at most \(256E/(p^3w^2)\) per square, by a further share \(2/(p^2w)\), pivot probability \(1/w\) and four choices of pivot column and transferring row. In total use \(300E/(p^3w^2)\).

Cone uniformly over at least \(p^4w/2\) common \(O_Z\)-neighbors of the four distinct labels of each square. All spokes cancel. A given triangle \(xyz\) is involved in at most \(4p^5w^2\) such squares: choose \(y'\ne y\) meeting \(x,z\), then \(x'\ne x\) meeting \(y,y',z\). Thus its absolute cone correction is at most \(2400E/(p^2w)\). The total correction at any triangle is at most \(3\cdot10^7\beta/(p^2w)\). We have obtained the exact loads, with positive weights at most \(2/(p^2 n)\), and relative perturbation of each initial weight below \(10^{-15}\).

\subsubsection{5. Matching and exact triangle completion}\label{src-local:Smooth-G:matching-and-exact-triangle-completion}

Use the rank-three matching and numerical bounds in Vortex §3 with \(s\) in place of its \(r\) and \(\nu=s^{3600}\). The same bound \(M\) suffices since \(2/(p^2n)\le 2/(s^4 n)\le s^{72000}/\log n\). As there, a vacancy observation refers to a graph edge not covered by a triangle of the matching. Write \(B(v,J)\) for the vacant neighbors of an outer vertex \(v\) in an opposite inner class \(J\), and \(D_*=p\rho u\). Impose the following tests, all on the current graph. Each uses the matching error \(\nu n\) and fewer than \(n^8\) tests suffice jointly.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At most \(\nu n\) outer--outer incidences remain uncovered at each outer vertex, and at most \(3p\rho n\) crossing incidences at each inner vertex.
\item
  For \(k=0,1,2\) distinct fixed vertices of the other opposite inner class with labels different from \(v\), the count in \(B(v,J)\) adjacent to all of them is \((1\pm10^{-10})p^kD_*\). For \(y\) in that other class adjacent to \(v\), when \(V_{j+2}\) exists also require \FitDisplay{
        |B(v,J)\cap N(y)\cap V_{j+2}|\le2\alpha p^2\rho u .
  }
\item
  For distinct same-role outer vertices \(v,v'\) and an inner \(y\) adjacent to both, take the remaining inner class \(J\) and require \FitDisplay{
      |B(v,J)\cap B(v',J)\cap N(y)|\le2p^3\rho^2u .
  } For an outer edge \(vv'\) with third inner class \(J\), require the intersection \(B(v,J)\cap B(v',J)\) to have size at least \(p^2\rho^2u/2\).
\item
  At every tracked level use the tests on assigned triangles through every role-vertex and every guest of Vortex §3 condition 4, within \(\nu n\) of the corrected predictions.
\end{enumerate}

Items 1--2 sum individual vacancy observations; item 3 sums products of two vacancies on distinct edges, each used once, with the extra neighbor condition merely a deterministic coefficient. Their predictions use \(B_e\) and \(B_eB_f\) respectively, zero for any outer--outer vacancy. The fixed physical labels in item 3 are distinct by the two adjacencies or the specified edge. Apply the relative tests of §4 into \(I\) and \(V_{j+2}\), and \(|B_e/\rho-1|\le10^{17}s\). The matching error is negligible even against \(p^3\rho^2u\) and \(\alpha p^2\rho u\): it is less than \(10^{-12}\) times each. Item 4 again uses just one observable per outgoing edge at the specified vertex and at most \(3nm\le3n^3\) tests. These are the same types of observables as in Vortex §3.

Complete all remaining outer edges greedily by item 3: the two ends exclude at most \(2\nu n\) earlier choices. Each outer vertex \(v\) now has only vacant crossings, in equal numbers \(t_v\) in and out by balance. Denote the two remaining neighbor sets by \(P_v,Q_v\) and the graph between them in \(I\) by \(F_v\), before spending edges in the following step. By item 2 and the loss of at most \(\nu n\) labels from each set, \FitDisplay{
 t_v=(1\pm10^{-9})D_*,\qquad
 \deg_{F_v}=(1\pm10^{-8})p t_v,\quad
 \text{same-side codegrees}\le(1+10^{-8})p^2t_v .
} All tested vertices differ from \(v\) physically since they are adjacent to it.

Put \(t=t_v\). After deleting at most \(.01pt\) edges per vertex a spanning \(\lfloor pt/8\rfloor\)-regular subgraph still exists. For the integral bipartite flow criterion take opposite subsets of sizes \(i\le j,\ i+j>t\). For \(i\le pt/4\), each vertex of the smaller set still sees at least \(pt/2\) vertices of the larger. Otherwise \(j>t/2\), and the variance of degrees from the \(i\)-set around \(pi\), summed over the opposite side in the original graph, is at most \FitDisplay{
                   2ipt+3\cdot10^{-8}i^2p^2t .
} This follows by expanding with the codegree and degree bounds. The relative error in the cut count is at most \(\sqrt{4/(ip)+6\cdot10^{-8}}<.01\) by Cauchy--Schwarz and \(t\ge p\rho\alpha n/4\). Deletions cost at most \(.02pij\), so there remain at least \(pij/2\) edges, enough since \(ij\ge t(i+j-t)\). The argument works with the two sides reversed. A uniform perfect matching from a decomposition of the factor gives edge probabilities at most \(16/(pt)\).

Forbid edges internal to \(V_{j+2}\) whenever present: the extra test in item 2 bounds the cost at every vertex by \(2\alpha p^2\rho u<.001pt\). Process outer vertices successively using those random perfect matchings on the unspent, permitted edges, stopping on a first deletion-budget failure. Fix a later \(v\), and \(y\in P_v\). At most \(3p\rho n\) prior vertices \(v'\) have the same role and \(y\in P_{v'}\). At such a step the conditional chance of taking an edge from \(y\) into \(Q_v\) is at most \FitDisplay{
                  2p^3\rho^2u\cdot16/(pt_{v'})\le64p\rho
} by item 3. Use the same argument on the opposite side. The stopped sum of conditional expectations is at most \(192p^2\rho^2 n<.0001pt_v\). The exponential moment at 1, as in Vortex §4, bounds the probability of exceeding \(.005pt_v\) by \(\exp(-.004pt_v)\). Summed over at most \(6n^2\) choices this is less than one. On simultaneous success no first failure occurs.

This covers every edge touching \(O\) by directed triangles. Every inner vertex has spent at most \(3p\rho n\) edges inside \(I\), by item 1. No edge internal to the subsequent inner set was spent. Since \(u\ge\alpha n/2\), the balanced remainder thus satisfies §4's induction hypothesis. Choose a successful outcome at each level; no union over an unbounded number of levels is needed. The absorber of §3 handles the final balanced remainder exactly.

\subsubsection{6. Projection counts through all levels}\label{src-local:Smooth-G:projection-counts-through-all-levels}

For a role-vertex and a guest \(g\), let \(a,b'\) be the two mask densities among \(d_4,d_5,d_6\) on the other roles. Set \(P=pab'\ge2s^4\). At each tracked level containing the vertex, and in each permitted pattern (at most one inner vertex), counts with both masks in variable classes of sizes \(n',n''\) are \FitDisplay{
                   (1\pm3\beta)p^3ab'n'n'' .
} Indeed first count neighbors with the first mask, then common neighbors of the two previous distinct labels with the other mask. These use at most three fixed names apiece, by §4. No count needs two masks on one variable for the same guest.

As in \emph{Effective Stage G with Telescoping Projections} §5, multiplying by \(w_0,w_1\) gives ideal predictions \(P(n-\rho u)\) for an outer vertex and \(P(1-\rho)w\) for an inner one. The multiplicative error before rounding is below \(10^{-12}\), including §4's signed corrections. Rounding costs \(\nu n\). Further completions at this level cost at most \((3p\rho+2\nu)n\) triangles through the fixed vertex, by §5 items 1--2, charging a crossing vacancy for an inner vertex and the two crossing sets and outer vacancies for an outer one. Since \(ab'\ge s^2\), the total error against \(Pn\) on retiring or \(Pw\) on continuing is at most \(10^{-8}Pn\) per level.

The ideal contributions telescope and the errors sum to at most \(2\cdot10^{-8}Pb\). If tracking ends before retirement, the ideal remainder is at most \(s^5 b\), and at most \(2s^5 b+\Delta(A)\) additional triangles through the vertex can be used: apart from the absorber they must use edges in the first untracked sets. After retirement only absorber edges could contribute. This counts even the two-mode payment at the last sets. By §3 this further error is below \(10^{-8}Pb\), and the actual degree in that role is \((1\pm\gamma)pb\). Thus simultaneously for all guests and role-vertices the assigned triangles satisfying both other masks number \FitDisplay{
        (1\pm.001)a_zd_4d_5,\qquad
        (1\pm.001)b_xd_5d_6,\qquad
        (1\pm.001)c_yd_4d_6
                                                               \qquad\text{(5)}
} in roles \(Z,X,Y\) respectively.

\subsubsection{7. Direct fourth-role assignment}\label{src-local:Smooth-G:direct-fourth-role-assignment}

For each \(z\) let its fibre have rows the selected triangles \((x,y,z)\) and columns \(U_z=\{g:zg\in E_6\}\). Each side has size \(T_z=a_z\). A row is eligible for \(g\) when \(xg\in E_4,\ yg\in E_5\). Write \FitDisplay{
                D=\pi d_6|U|\ge25s^3m,\qquad \pi=d_4d_5 .
} In a fibre the \(x\)'s are distinct and so are the \(y\)'s, by the physical edge decomposition. Row degrees are \((1\pm\gamma)D\) by a three-index guest test; column degrees are \((1\pm.003)D\) by (5) and (S2).

\textbf{Robust factor.} Extend the eligibility graph temporarily to all \(g\in U\), requiring only the two free masks. For each row the degree is \((1\pm\gamma)\pi |U|\); for rows with disjoint \(x,y\) labels the codegree is \((1\pm\gamma)\pi^2 |U|\). These use at most four distinct physical labels. There are at most three exceptional partners per row including itself. For any set of \(i\) rows the degrees \(d_i(g)\) into it thus satisfy \FitDisplay{
          \sum_{g\in U}(d_i(g)-\pi i)^2
          \le 3\gamma\pi^2 |U| i^2 +3|U|i .
} For any set of \(j\) actual columns, \(i,j\ge D/4\), Cauchy--Schwarz gives relative edge count error at most \FitDisplay{
       \sqrt{3\gamma |U|/j +3|U|/(\pi^2ij)}<.03
} by (S1)--(S2). This controls the actual restricted graph because all its columns are among those tested.

After deleting at most \(.15D\) edges at any row or column there is still a spanning \(\lfloor D/2\rfloor\)-factor. Indeed take a cut \(i+j>T_z\), with \(i\le j\) after possibly interchanging sides. If \(i\le D/4\), at least \(.59D\) neighbors of each smaller-side vertex remain in the larger set. Otherwise \(j>T_z/2\) and the preceding bound leaves at least \(.97\pi ij-.15Di\ge .65\pi ij\) edges, sufficient since \(ij\ge T_z(i+j-T_z)\) and \(\pi T_z=(1\pm\gamma)D\). A uniform matching from a decomposition of this factor uses each link with probability at most \(2.1/D\).

\textbf{Avoid reusing free sites.} Process fibres in a fixed order. Delete from each all links reusing an \(E_4\) or \(E_5\) incidence already used, stopping on a first violation of the deletion bound. Draw a perfect matching as just described at each surviving step. We control losses against the original eligible sets of future fibres.

For a fixed future row \((x,y,z)\), previous uses of \(x\) can remove at most one eligible link per earlier fibre \(z'\), since \(xz'\) in colour 2 occurs at most once. If such a row exists then \(z'\ne x\). Except possibly \(z'=y\), its potential guests eligible also at our row belong to the simultaneous \(x:E_4,y:E_5,z:E_6,z':E_6\) test of size at most \((1+\gamma)d_6D\), dropping the earlier row's other requirement. Charge the one possible exception directly. Thus the sum of conditional probabilities of losses via \(x\) is at most \FitDisplay{
           1+2.1(1+\gamma)d_6 b_x\le .045D .
} Indeed \(b_x\le(1+\gamma)d_6|U|\), \(d_6/\pi\le 2.01/(100\cdot .99^2)\) and \(D\) is large. The \(y\) calculation uses \(c_y\) with the \(z'=x\) exception.

For a fixed future column \(g\in U_z\), in any previous fibre there is at most one match to \(g\). For losses via \(x\), each eligible row of this future column contributes a distinct \(x\); the total number of candidate earlier triangles through that \(x\) eligible at \(g\) is at most \((1+.001)b_xd_5d_6\) by (5). The earlier triangles satisfying the other two masks include all such candidates. Thus the sum of conditional probabilities is at most \FitDisplay{
          1.003 D\,(1+.001)\max_x b_x d_5 d_6\cdot 2.1/D
                     \le .045D ,
} by \(d_6/d_4\le d_6/\pi\) and (S2). The estimate via \(y\) is identical.

With zero increments after stopping, each of the four kinds of tests concerns indicators whose conditional expectations sum to at most \(.045D\). The exponential moment at \(1/2\) bounds the probability of reaching \(.075D\) by \FitDisplay{
                 \exp\bigl(((\mathrm e^{1/2}-1).045-.0375)D\bigr)
                           \le e^{-.008D}.
} There are at most \(4m^2\) tests and their total failure bound is below one. Consequently a first failure is impossible on some outcome: the two loss counts together are below \(.15D\) at every row and column. Within each fibre no guest is reused, and across fibres no free site of either colour is reused.

This assigns every required \(E_6\) incidence exactly once. As in \emph{Quantitative Triangle Completion} §4, the ordered path \(-z,-x,+y,+z\) in the assigned guest uses its two prescribed terminal labels and two genuinely free sites. Every remaining physical edge is used exactly once. This proves Stage G at (S1), conditional on the specified Stage F output. \(\square\)


\subsection{A rearrangeable pairing absorber gives Stage G at \(10^{2708}\)}\label{src:Network-absorber-G}
Keep all the actual Stage F outputs and paired G stock of \emph{Sparse Final-edge Indexing for Stage G}, including the genuine order-four chest tests, fibres and whole-run rank-three law. Use the same \(s^2=1.6\cdot10^{-90}\), \(p=d_1\ge2s^2\), \(\alpha=10^{-4}\), \(\rho=10^{-18}s^2\), and \(M=\lceil s^{-26.67}\rceil\). This gives the \textbf{conditional G-only} sufficient order \FitDisplay{
                              m=N-1\ge10^{2708}.
} It is not a claim about A--F, the bulk matching or the common cutoff.

\subsubsection{1. A finite pairing network}\label{src-local:Network-absorber-G:a-finite-pairing-network}

For \(q=2^a\) construct a directed layered network with \(q\) input and \(q\) output vertices. For \(q=1\) use a single arc. For \(q\ge2\) put the inputs and outputs in pairs. Use two disjoint copies of the network on \(q/2\) positions. Both vertices of input pair \(j\) have arcs to position \(j\) at the input of each copy. Each copy's \(j\)-th output has arcs to both vertices of output pair \(j\). These are ordinary graph vertices and arcs, not crossings that can share one capacity.

For a permutation between the \(q\) endpoints, form the bipartite multigraph between input pairs and output pairs with one edge per requested pair. It is 2-regular, so alternate its edges on each even cycle (parallel edges are allowed). Send one color through the upper copy and the other through the lower copy. Each copy receives a bijection, and by induction routes it by vertex-disjoint paths. The added arcs at the ends are disjoint at their endpoints for the same reason. This gives vertex-disjoint paths for the original permutation. Any partial bijection also routes: extend it arbitrarily to a permutation and discard the routes not requested. The counts, including the two copies' endpoint vertices as internal at the current level, are \FitDisplay{
             I(q)=2q a\quad\hbox{internal vertices},\qquad
             E(q)=q(4a+1)\quad\hbox{arcs}.
}

\subsubsection{2. Put the network at each final core vertex}\label{src-local:Network-absorber-G:put-the-network-at-each-final-core-vertex}

Choose the exact same nested samples, with last size \(v=M\); in the landing argument use \(c=\log(b/M)>3400\), \(b=m/2\), which still gives an integer in the indicated interval. Let \(G_*\) be the actual directed graph induced by the untouched final cores. As before let \(d_x=\max(\deg_{G_*}^+(x),\deg_{G_*}^-(x))\) at a final role-vertex \(x\), so \(d_x\le1.001pv\). Ignore \(x\) with \(d_x=0\). Take the least power of two \(q_x\ge d_x\). Make \(q_x\) paths from \(x\) to the hub and \(q_x\) from the hub to \(x\), with their lists indexed by the input and output vertices, respectively, of the network of order \(q_x\). In the first list include a separately indexed path for every actual predecessor in \(G_*\), and in the second include one for every actual successor; pad both lists with unused indices as needed. For every network internal vertex \(z\) add two further hub paths, one \(P_z:x\to h\) and one \(Q_z:h\to x\). All these abstract indices at different core vertices are unrelated. Use the original role-dependent path lengths and globally fresh physical internal labels.

Plant the original two-mode ring absorber for each of the following cycles: * an actual arc \(x\to y\) of \(G_*\) with the two preset endpoint hub paths of \emph{A Cubic Universal Absorber and a Smaller Local P Endgame}; * for each network arc \(u\to v'\) at \(x\), the two-path cycle \(P_u,Q_{v'}\); * for each internal vertex \(z\) of the network, the identity two-path cycle \(P_z,Q_z\).

No new directed cycle shape is used. Each two-path cycle is simple: \(x,h\) are distinct, and the two paths have separately fresh interiors, including for the identity cycle. The six/nine-site ring templates, their extensions, and disjointness of their added physical edges are the original ones. Ring input sides are not counted as another reserve of those edges.

For a balanced final remainder \(H\subseteq G_*\), consume the actual-arc cycles for exactly the arcs of \(H\). At each \(x\) equally many endpoint \(P\) and \(Q\) paths remain unused, because the original two lists had the same size and \(H\) is balanced there. Pair the still unused input indices with the still unused output indices arbitrarily. Route this partial bijection as in §1. For every arc of every selected network path consume the corresponding \(P,Q\) cycle. At a used internal index the path enters and leaves once, so both its physical hub paths are consumed once. At unused internal indices consume the identity cycles. This pays both lists and every internal path once, together with the exact edges of \(H\). Choose positive rings on those cycles and negative rings on all other menu cycles. In particular the reserved graph \(A\) is balanced (take \(H=\varnothing\)). There is no balance requirement on \(G_*\) and no restriction on the size or degree of \(H\).

\subsubsection{3. Sizes, orientation and exact completion}\label{src-local:Network-absorber-G:sizes-orientation-and-exact-completion}

At \(x\) its hub paths need at most \(8q_x(1+2a_x)\) edges, where \(a_x=\log_2q_x\), and its network-arc and identity rings at most \(36q_x(1+6a_x)\) auxiliary edges. Count the actual-arc rings once, at their tails, at cost at most \(36q_x\) there. Since \(q_x<2d_x\) and \(a_x\le\log_2(4v)\), the total number of labels needed, number of reserved edges and maximum degree are each less than \FitDisplay{
                          L_*=2000pM^2\log_2(4M).
} Indeed the per-vertex edge expression is \(q_x(80+232a_x)\) and there are \(3M\) vertices; for the comparison one may use \(a_x+1\le\log_2(4M)+1\) and \(\log_2(4M)>3900\). The physical label count is bounded by the same estimate, since a path or ring uses fewer fresh labels than new edges, with ample room for the single hub. Every auxiliary label can again be globally fresh: \(3L_*/(p^4b)<10^{-36}\) at the minimum order, using only \(p\ge2s^2\). The first-level deletion error is bounded by \FitDisplay{
                    16L_* /(p^4\alpha^2 b)< 6\cdot10^{-29}.
} This is below the first-level \(\beta=10^{-24}\); the finer \(\epsilon_0\) remains on the untouched inner classes. The \(10p\rho b/\alpha\) auxiliary degree budget and \(2s^5b+L_*<10^{-8}P b\), with \(P\ge ps^2\), also follow directly. All three comparisons use the \textbf{true} \(p\) in the denominator before bounding it below.

At the smaller host order set the initial orientation score and test deviation \(e=s^{20}\), with intermediate-use cap \(\lceil s^{14}b\rceil\), instead of the old exponents 40 and 25. The bits and exact expected scores are unchanged. The union has the same family and exponent \(2e^2b>10^{912}\). In \hyperref[src:Orientation]{Orientation of the Physical Blocks} §1's two-path correction there are at most \(4eb/s^{14}=4s^6b\) full intermediates and at most \(4eb+2\lceil s^{14}b\rceil<3s^{14}b\) changed arcs at any one label. The removed choices are fewer than the original \((p^2-2e)b\). Thus the exact score corrections still succeed. Their relative contribution on any tested product, including the sampling prerequisite, is at most \((e+12s^{14})s^{-8}\ll10^{-34}s^2\). The original expectation error \(3000\gamma+20/b\) is unchanged. This gives the same untouched \(\epsilon_0\) after the same \(u^{.59}\) nested-sampling concentration argument.

The minimum nonfinal level is still \(M/\alpha\). Thus the precise unit exponent \(>10^{6.15}\) at that level, its growth against the union, the other local matching, inherited vacancy and greedy exponents, and the relative next-inner preservation all remain unchanged from \emph{Sparse Final-edge Indexing for Stage G}. The projection tail was checked against its \textbf{current} size above. The exact fourth-role method of \hyperref[src:Paired-fibres]{Matching Triangles to Guest Requests} likewise uses its actual \(\pi d_6\) and \(d_6/d_4,d_6/d_5\), and at \(m_{\rm ch}\ge10^{2708}/2\) its finite term \(48/(\pi^4s^4m_{\rm ch})\) and concentration requirements are still far smaller than their allowances. Therefore all remaining prescribed paths are paid exactly. \(\square\)


\subsection{Paired P stock: a conditional 4,900-decade local floor}\label{src:Paired-path-4900}
Use \emph{Paired Raw Masks in the Long-path Rows}, the genuine raw and marked bulk inputs including both reference orientations, and the original parity witness and (DE) counts. This changes neither C and S nor the core threshold \(\theta=10^{-39}\). Let \(m=N-1\ge10^{4900}\), and separately require \(\Pi\le U^{4.8}\), \(U\le10^{224}\) and the ordinary structural and reserve hypotheses. Nothing about ordinary exposure or (DE) is deduced from the local order.

\subsubsection{1. Parameters and A--C}\label{src-local:Paired-path-4900:parameters-and-ac}

Use \FitDisplay{
\begin{gathered}
 \delta_+=10^{-40},\quad \lambda_+=8\cdot10^{-43},\quad
 \sigma_{0,+}=8\cdot10^{-48},\quad \sigma_{1,+}=10^{-181},\\
 \gamma_E=10^{-369},\quad \gamma_D=10^{-395},\quad
 \Gamma=10^{-435},\quad h_D=10^{-421},\quad h_E=10^{-389},
 \quad a_A=10^{-790},\quad c=\xi_{\rm path}=10^{-1350}.
\end{gathered}
} Half endpoints are permitted as lower bounds for arithmetic; round \(\delta\ge.99\delta_+\) so the actual \(\lambda\le\delta/100\) and \(u_i\le1.1\delta\) in the path rows. The ratio \(5\cdot10^{-6}\lambda\le\sigma_0\le10^{-4}\lambda\) holds at all the stated endpoints. In particular \FitDisplay{
 p_-=1.12\cdot10^{-84},\quad
 d=\lambda_-\sigma_{0,-}=1.6\cdot10^{-90},\quad
 s=\sqrt d,\quad \gamma_F=10^{-40}d .
} We have \(a_A\ll \Gamma p_-^4/10^8=1.5735\ldots\cdot10^{-779}\), \(a_A\ll \Gamma p_-\lambda_-/10^5\), and \(a_A\ll\delta_-^2p_-/10^5\). Thus the absolute incidence replacement \(4a_A N\) is sufficiently small in every order-four ordinary or paired A1/B.v test. A3, the marked A4 relative trimming allowance and the immutable-edge filtering have their original positive margins; the \textbf{raw marked} input is a separate condition. The rounded integer stocks and lower positive parity targets fit.

Take \(b_{\rm loc}=10^{-835}\). For the retained A row/count test, even 16 old free-status factors \(\delta_-/2\) and one smallest group \(\sigma_{1,-}/2\) cost \(831.236\) decimal decades. Repeating a mate requirement can only increase a nonzero comparison model probability. For C, four physical factors \(p_-\) and eight free-status factors \(\delta_-/2\), with the order factor \(1/3\), cost fewer than 662 decades. Other anchor and mark supports are larger. Use \(d_*N=\Gamma b_{\rm loc}N/(10^{12}9^4)\) for finite deviations as in \emph{An Local Order for the Enlarged P Stock}; the reciprocal log of \(d_*\) is below 1286. The independent and uniform-order A exponents are above \(N/10^{2575}\). The enlarged deterministic row/column errors and \(O(N^{.7}+\sqrt N+1)\) comparisons are charged to \(\Gamma b_{\rm loc}N\), not to \(a_A\Gamma b_{\rm loc}N\). They are negligible at this order, and \(N^{.7}\ll a_A N\) for the separate raw trimming surplus. Retained clipping uses \(8DcN+8D<\Gamma b_{\rm loc}N/10^8\) and \(4+8cN+2/c<.9 p^2\delta^2N\). The actual witness and Hall geometric inputs are still (DE), not the crude order bound.

For the two pair-count tails use \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\). At the minimum order \(R<10^{2152}\), \(R+1<\lceil\sqrt N\rceil\), and \(4KR<10^{3275}\) with the common \(K=\lceil100U^5\rceil\). Thus the within-row mate bias is far below \(d_*N\). Using the independent-sign variance from \emph{Paired Raw Masks in the Long-path Rows} §3 the worst C exponent is at least \((d_*N)^2/(128RN)>10^{170}\). The bound uses \(RN\), not \(R^2N\); the latter would not justify this local order. The comparison to the polynomial union increases for all larger orders, using \(R\le4\mathrm e U^{9.6}+100\log N+1\). The separate \(O(\sqrt N)\) C greedy edits and side-test probability \(\exp(-\delta\lambda^2N/10)\) have ample slack. For this paired proof the cap \(R\) replaces the old \(N^{.3}\) cap entirely; it is not asserted that \(R\le N^{.3}\) at \(10^{4900}\).

\subsubsection{2. Two bounded path calls and F}\label{src-local:Paired-path-4900:two-bounded-path-calls-and-f}

The modified D sampling has the same positive forecasts as before. Choose \(\zeta_D=\zeta_E=10^{-1060}\). For D indexed predictions, four physical \(\lambda_-^2\), eight free \(\delta_-/2\), four terminal \(\lambda_-/2\), four vacancies at least \(.9\), and exterior factor \(1/3\) cost fewer than 840 decades. For a positive D row term use eight free factors, four terminal factors, two anchor fractions \(\sigma_{1,-}/8\), one group factor \(\sigma_{1,-}/2\) and at most eight occupied fractions \(\ge.9\); the cost is below 1043. This includes the positive monomials in the signed sampling calculation. Even using \(10^{-8}\) as the vacancy floor in E and using the weaker lower block density \(\lambda_-\sigma_{0,-}\) in the same indexed estimate gives fewer than 900 decades. Single stars are at least the minimum nonempty side count times two physical and four vacancy factors. Thus every required positive forecast is \(>2\zeta m\); the zero classes stay exact. The (W-D) bound \([10^{10}9^4/(\Gamma\zeta_D)]^3<10^{4527}\).

Use the \(10^{-7}\) independent physical/slot split and the \(10^{53}(A+1)\) rate divisor of \emph{Terminal Path Completion in the Unbounded Range}. The actual E physical vacancy is still at least \(5\cdot10^{-7}\) by the same \(\sigma_0/\lambda\) ratio, so normalization and all reserve repairs have the same guarantees. Use \(\tau_D=\lambda_-^2/2\), \(\tau_E=d/10\). Their reciprocal logs are \(85.09691\ldots,90.79588\ldots\); those of \(\mu\) are \(1054.78558\ldots,1056.97940\ldots\). Hence \(Q<10^{938}\), \(A+1<2543\), \(\ell>10^{-1114}\), \(z^{-J}<10^{1105}\). The normalized real-rank ceilings are \FitDisplay{
                        b_l=m^{-.686-.230(l-2)} .
} Pair room is \(.314\) in the exponent. For label deficit one the numerator with the two-interior prescribed-edge refinement and factor four is \(<10^{375}\), against \(m^{.084}\ge10^{411.6}\). At deficit \(d_{\rm lab}\ge2\) the cost from \(j\le2d_{\rm lab}\) labels and the \(4\tau^{-3j}2^{2l}14^j\) estimate is \(<10^{550d_{\rm lab}}\); the spare power \(.54d_{\rm lab}-.686\ge.197d_{\rm lab}\) is sufficient. The original entered-round analysis has active pair cap \(10^{1105}m^{-.686}\). The live and unit exponents are respectively \(>m^{.230}/10^{1116}\) and \(>m^{.686}/10^{3352}\); their logs at the floor are 11 and 9.4 or larger. Signed drift and the credit/repair guarantees follow with the identical constants from \emph{Terminal Path Completion in the Unbounded Range} §2. The two support exponents exceed \(m/10^{3850}\), using \(2\log_{10}(1/\mu)<2114,\ \log_{10}(1/\zeta')\le1543\). No probability is conditioned on a future repair outcome.

For E side bits and exact flips only use \(e_{\rm side}=10^{-800}\). Then \(.4\log_{10}m\ge1960>1600+\log_{10}8\); its conditional loss ratios \(12e_{\rm side}/\tau_E^2,\,
2e_{\rm side}/\tau_E^3,\,26e_{\rm side}/\lambda_-\) are negligible against \(\gamma_D\). The active conversion, the separate \(30m^{-.4}<\gamma_D\tau_E\), the RP comparison \(k/(\tau^3m)\le h\), and exact aggregate (23) all hold directly (the \(\xi_{\rm path}\) check can use \(100\lambda_-^{-2}N^{-.4}<10^{-1350}\)). In F the linear and squared \emph{Preserve the Live Free Sets While Correcting the Discrepancy} restrictions have reciprocal logs \(180.09691\ldots\) and \(360.19382\ldots\); compare with 181 and 362. Also \(\gamma_E<10^{-6}\sigma_{1,-}^2\) and \(d<\delta_-^2/100\). For the size tests, \(\log_{10}(B^{-1})<1209\) in (F1), and the squared \emph{Preserve the Live Free Sets While Correcting the Discrepancy} size threshold has reciprocal exponent below 1200. These fit at \(10^{4900}\), including all rounding and per-site drift comparisons.

\subsubsection{3. G at the new scale}\label{src-local:Paired-path-4900:g-at-the-new-scale}

Here \(\log_{10}(1/s)=44.89794\ldots\). Use the same rank-three physical construction and exact fibre checks, with \FitDisplay{
  \mu_G=10^{-8}s^5,\quad
  \ell_G=\mu_G/[10^{20}(A_G+1)],\quad
  A_G=1+\log(10^{10}(8192+1)/\mu_G),\quad
  M_G=\lceil s^{-27}\rceil .
} Smaller \(\mu_G\) is used uniformly in the whole-run tests, unmatched caps and local G estimates. In particular \(\mu_G/\rho^2=10^{28}s<1.27\cdot10^{-17}\) where the crossing reserve is \(\rho=10^{-18}s^2\). This pays the old relative vacancy and first-loss checks (\(2\mu_G/\rho^2<10^{-13}\) and \(128\mu_G/(\alpha\rho^2)<.001\), with \(\alpha=10^{-4}\)). The reserve parameters and exact physical weights are not changed.

Now \(A_G+1<570\), \(\ell_G/32\ge s^{5.73}\), \(J\le s^{-6.2}\), \(z^{-2J}\le s^{-11.03}\). For example \(\log_{10}(32/\ell_G)<256.751\) and \(2(A_G+1)/\log 10<495\), with the latter ratio to \(\log_{10}(1/s)\) below \(11.03\). Use the deterministic pair cap \(\bar b=s^{-15.03}/n_i\) on a level of size \(n_i\), since a pair fixes at most one triangle. The rank-three credit variance and jump are at most \(s^{-.16}\bar b\) and \(s^{-.04}\bar b\) (\(18432(A_G+1)<s^{-.16}\), \(48<s^{-.04}\)). Its exponent is at least \(n_i s^{26.68}\), as \(2(5.73)+15.03+.16=26.65\). The drift is negligible against \(\ell_G/64\) on entry at \(n_i\ge M_G\). The signed drift constant \(<2\cdot10^9\) fits the rate divisor \(10^{20}\). The two-exposure variance and jump for ordinary potential/support tests are at most \(s^{-.36}q\) and \(s^{-.122}\), using the old probability sums \(96\ell_Gq\), \(144\ell_Gq\) and Lipschitz bound. The centered deviation \(\mu_G q/(100\cdot8192)\) is at least \(s^{5.313}q\). The resulting exponent is at least \(n_i s^{20.03}\) since \(q\ge s^9n_i\). Both exponents easily pay the identical unions with \(M_G\). Earlier stochastic and repair laws are unchanged.

Keep orientation deviation \(s^{40}\), intermediate cap \(\lceil s^{25}b\rceil\) and the same tested counts. Write \(b=m/2\). At \(b\ge s^{-92.6}\) the cubic absorber bound \(10^{19}s^{-81}\) is below \(s^{11}n_1\) because \(2\cdot10^{23}s^{.6}<1\). Relative first-level deletion is at most \(s^3/\alpha<10^{-34}s^2\), and the nested relative loss \(4s^{2.8}<10^{-34}s^2\) follows from the same \(u^{3/5}\) deviation at size \(u\ge M_G\). All other host, greedy and first-loss powers are looser. For exact fourth-role fibres, use \hyperref[src:Paired-fibres]{Matching Triangles to Guest Requests} instead of the stronger product-density hypotheses and the future-row loss estimate of \emph{Preservation of Triangle Projection Estimates} §7. In particular the true cut term is \(12\gamma/(\pi d_6)\), and reuse is bounded by summing over eligible guests first; neither \(\pi d_6\ge 25s^2\) nor \(d_6/\pi\le .02\) is needed. Finally \(2s^{-92.6}+2<10^{4158}<10^{4900}\). This proves only the conditional local A--G size.


\subsection{A fixed repair reserve for the two path matchings}\label{src:Fixed-path-reserve}
Keep the stock family of \emph{Direct Path-size Comparison for Smaller Stocks} with \(96\le t\le537\), \(u=t+17\), \(N=2n+1\), \(m=N-1\). Keep its order-four path setup, \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}, \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} (RP), the actual terminal-index and parity construction and (W-D) of \hyperref[src:Whole-paths]{Whole-Run Matching for Path Completion} (WP). Keep the separate \(B_*^{20}\) and the ordinary bulk requirements. We replace only the reserved split, the two bounded path matchings and their local vacancy calculations. A sufficient \textbf{nonbulk A--F} size is \FitDisplay{
                               m\ge10^{1520u}.                    \qquad\text{(FR)}
} For G at its retained entrance conditions \emph{Stage G at a Smaller Size by Local Vacancy Observations} fits this size as well. This is not a new global cutoff or a new source of stock.

\subsubsection{1. A reserve whose vacancy expectation is exact}\label{src-local:Fixed-path-reserve:a-reserve-whose-vacancy-expectation-is-exact}

Use the fractional laws of \hyperref[src:Path-PN]{Matching for Prescribed Paths} §§1--2 under RP's relative inputs. Their largest load is at most one, each path has total one, a physical edge or guest slot \(r\) has load \(a_r+O(50k h)\) where \(a_r\) is its target usage, \(1-a_r\ge10^{-8}\), and each pair has initial mass at most \(Q/m\). Here \(k=5\) or \(8\); keep the respective \(h,\tau,Q,\zeta\) of \emph{Direct Path-size Comparison for Smaller Stocks}. In particular \(k/(\tau^3m)\le h\). Independently reserve each resource (not a path token) with \textbf{fixed} probability \FitDisplay{
              \sigma=10^{-12},\qquad
              L=4(\tau\sigma)^{-3},\qquad
              e_0=10^{-60}h,\qquad
              \mu=10^{-80}h/L^2,\qquad
              \zeta'=\frac{e_0\zeta}{100}.
} In the ordinary law multiply by \(\mathbf1_{\mathrm{unreserved}}/(1-\sigma)\) on every resource. Each path total has mean one; the ordinary load of a resource, conditional just on its own unreserved bit, has mean its old load divided by \(1-\sigma\). As in \emph{Smaller Path Scales by Sequential Backup and Relative Tests} (SP) §1, a distinct bit changes a tested total by at most \(2Q/m\) (pair bound), and the sum of these change bounds for a given total is at most \(4k\). Thus all these estimates hold within \(h\) apart from probability at most \(40m^2\exp(-h^2m/(8kQ))\). Normalize the ordinary law at each path separately. The unreserved resource loads \(p_r\) now satisfy \FitDisplay{
      \left|p_r-\frac{a_r}{1-\sigma}\right|\le100kh,
        \qquad p_r\le1,\qquad \text{pair mass}\le4Q/m .
} Indeed the normalized load changes by at most \(h(1+h)/(1-h)\), using the preceding unnormalized cap, or the weaker bound \(4h\); the \(50kh/(1-\sigma)\) input error and the additive deviation also fit. The target unreserved vacancy is at least \(.999\cdot10^{-8}\) and \(h\le10^{-35}\), giving the cap. Private padding for the matching does not touch these resources.

At each forest and free side require the same SP common-neighbor reserve event: at least \((\sigma\tau)^3 m/3\) candidates have a reserved slot and every required edge to \(j=0,1,2\) distinct fixed labels present and reserved. The tested candidates exclude the fixed labels. Their \(1+j\) bits are disjoint across candidates and their initial common-neighbor count has RP's lower bound. The SP failure bound \(\exp(-(\sigma\tau)^3m/20)\) per test is unchanged and covers fewer than \(20m^4\) tests.

For each of the vacancy tests discard at most \(2k\) repeated-token terms as in SP; the bound for restoring them is their count. Take its level-set subsets after writing each coefficient \(c\in[0,1]\) as \(\int_0^1\mathbf1_{c\ge z}\,dz\); the count is at most \(m^{105}\). Temporarily retain only subsets of size \(s_0\ge\zeta' m\). Define the \textbf{predicted vacancy after the split} \FitDisplay{
        f_r(X_r)=
        \begin{cases}1& r\text{ reserved},\\
              1-a_r/(1-\sigma)&r\text{ unreserved}.
        \end{cases}
} It lies in \([0,1]\), and \(\mathbb E f_r(X_r)=1-a_r\) exactly. Distinct tokens in a term use independent bits, so the expected sum of products coincides with the original target sum \(V_0\) on the subset. Each bit changes that sum by at most two, as the retained test uses each token at most twice, and there are at most \(4s_0\) bits. Bounded differences at \(e_0s_0\) has failure at most \(2\exp(-e_0^2s_0/8)\). This gives \FitDisplay{
       F(X):=\sum_{\text{terms}}\prod_r f_r(X_r)
                      =V_0\pm e_0s_0                                \qquad\text{(1)}
} for all these subsets simultaneously. No concentration here is conditional on a particular matching or on the earlier reserve tests. Fix a single split meeting all three types of test.

\subsubsection{2. Matching and repair}\label{src-local:Fixed-path-reserve:matching-and-repair}

Use WP §§2--4 for the ordinary law, with the new \(\mu,\zeta'\) and the same rank 14, \(C=260\), marginal pair cap and actual support sizes. In testing vacancies include every reserved resource as an identically vacant token: such factors can instead be removed. Constant terms can be subtracted before applying the lemma and restored afterward. Using the actual normalized load predictions gives ordinary test accuracy \(\mu s_0\). The unmatched-path tests are unchanged, giving at most \(\mu m\) missing paths per forest and endpoint host, and at most \(\mu m^2\) in total.

The actual product of normalized fractional vacancy predictions on any term differs from \(\prod f_r(X_r)\) by at most relative \(10^{12}h\). For each unreserved factor the additive change is at most \(100kh\), and its split prediction is at least \(.999\cdot10^{-8}\); there are at most four factors altogether, with no change on reserved ones. Use the product inequality \((1+101k\cdot10^8h)^4-1\le 10^{12}h\) in our range. This is a relative error on the product, \textbf{not} an additive \(O(kh)\) charged against a tiny support.

Repair missed paths by SP §3's sequential conditional law within the reserved resources. At least \(m/L\) legal sites remain at a step of the preliminary path law after exclusions inside this one path. The conditional cost of prescribing one or two sites under that preliminary law is at most \((L/m)^j\), \(j=1,2\), regardless of intermediate choices. Use the same caps on previous repair uses of sites, edges and slots and the same resulting acceptance bound \FitDisplay{
       100k^2(L\sqrt{\mu}+L^2\mu)<1/2 .
} Consequently the eventual repair distribution charges any one resource at most \(8(k+1)L^2\mu\) in all its conditional probabilities, by the attachment, interior and slot counts of SP. For the at most \(4s_0\) tokens of a monitored subset the sum of hit probabilities is less than \(e_0s_0/100\); this also bounds the sum of conditional expected hit counts with multiplicity. To avoid treating simultaneous hits as independent, use the exponential moment at \(1/k'\) with \(k'=2k\): one repair hits at most \(k'\) tokens, so conditional expectation of its exponential minus one is at most \((e-1)\) times the conditional expected count divided by \(k'\). Thus exceeding \(e_0s_0\) hits has probability at most \(\exp(-e_0s_0/(4k))\). There is a single repair outcome satisfying all subsets. Each hit changes at most two terms, so repairs cost at most \(2e_0s_0\) there. Their edges and slots are physically disjoint from the ordinary matching, and each repair realizes its exact prescribed paths.

Each \(V_0\ge10^{-32}s_0\). Combine (1), the relative \(10^{12}h\) prediction error, \(\mu s_0\), and the repair contribution to get at most \(2\cdot10^{12}h V_0\) total error on a monitored subset. Integrating gives the same relative error on the retained portion. The integral of smaller subsets has total coefficient weight at most \(\zeta'm\). Restore those subsets and the repeated-token terms with error at most \(\zeta'm+2k\); this is less than \(e_0\zeta m\) at (FR). Divide by the original support forecast \(\zeta m\). The final relative error is less than \(10^{15}h\), so all original RP positive transfers and signed output expansions hold. There is no change of any exact quota, guest injectivity, parity, degree or edge accounting at C, D, E, F or G. In particular the same edge quantities, not merely predictions, enter the next stage.

\subsubsection{3. Size verification}\label{src-local:Fixed-path-reserve:size-verification}

By \emph{Direct Path-size Comparison for Smaller Stocks}, \(u\ge113,\ h\ge10^{-18u},\tau\ge10^{-4u},\ Q\le10^{41u}\) and \(\zeta\ge10^{-360u}\). Therefore \FitDisplay{
 L\le10^{13u},\quad \mu\ge10^{-45u},\quad
 e_0\ge10^{-19u},\quad \zeta'\ge10^{-380u}.
} All reserve, mass and repair concentration exponents, including the exponent \(e_0^2\zeta'm/8\) in (1), exceed \(m/10^{500u}\); the repeated-term cost has \(2k\le e_0\zeta m/2\). These dominate the polynomial unions at (FR) and at all larger orders.

For WP's whole-run matching set \(L_0=2C^{B+1}\), \(A=1+\log(10^{10}(L_0+1)/\mu)\), \(\lambda=\mu/[10^{100}(A+1)]\). Its numerical checks now give \FitDisplay{
 A/\log 10\le47u,\quad \lambda\ge10^{-47u},\quad
 J\le10^{48u},\quad F\le10^{620u},\quad
             \bar b=4QF/m\le10^{662u}/m.
} In particular \(A+1<10^6\) as before, \(\bar b<\lambda\) with ample margin for the drift \(4CB^2(A+1)\bar b<\lambda/64\), and the variance sum and maximum jump bounds of WP are respectively \(10^{15}\bar b\) and \(10^4\bar b\). At tolerance \(\lambda/32\ge10^{-48u}\), the active-credit exponent exceeds \(m/10^{760u}\); the support exponents \(\mu^2 s_0/10^{185}\) exceed \(m/10^{473u}\). These inequalities hold at (FR) and are more than sufficient for the same union sums. Thus WP's stopped argument applies verbatim, not the older per-round bound on unscaled supports.

The unchanged (W-D) has decimal exponent at most \(1135u\). \emph{Direct Path-size Comparison for Smaller Stocks} §3 gives (TA-size) at exponent at most \(10(20+150u)<1520u\); (RP-size), (F1), (CF), the other original comparison and rounding tests, and the optional local G threshold are smaller. Keep their premises and the separate \(B_*^{20}\) and ordinary bulk requirements. \(\square\)


\subsection{Match the local path floor to the existing terminal network}\label{src:Path-2708-AF}
On the same thicker paired stock, retain the genuine raw/relative entrance, actual marked budgets, (DE), quota and real reserve inputs of \hyperref[src:Path-2850-AF]{Bounded Paths at on the Actual Thick Paired Stock}. The following calibrates its \textbf{conditional A--F} step all the way to the already proved \hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion} order: \FitDisplay{
             m=N-1\ge10^{2708},\quad  U=10^{224},\quad
             N\le10^{8100},\quad K\le U^{4.131},\quad \Pi\le U^{2.59}.
} There is no exposure, new marked-input supply, or global order deduction here. Keep the actual geometry, in particular its \(N^{.7}\) delay allowance or a better bound.

\subsubsection{1. Finite A and C}\label{src-local:Path-2708-AF:finite-a-and-c}

Only for the retained A forecasts use \(b_A=10^{-462}\). The count \((\sigma_{1,-}/2)(\delta_-/2)^8(.9)^8N\) in \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance} §3 has reciprocal log \(460.484\); all other positive A forecasts fit this sharper floor as there. This is not a relative comparison at inconsistent paired requirements. Thus \(8100(N^{.7}+1)\ll\Gamma b_A N/100\) since \(.3(2708)=812.4>805+\log_{10}(810000)+1\). Use \(10^{-1030}N\) for the finite independent and qualified-support conditional A deviations, keeping all the smaller truly required separate raw and marked tests. It is below the applicable normalized A and retained C-reference tolerances after the usual constants, above \(10^6N^{.6}\), and smaller than the raw supply margin. Do not change the exact trim, parity clipping or witness proof. In C keep all three distinct ranges and actual forecasts, not the A floor. Now \(R<10^{1162}\) and \(R+1<\sqrt N\). The mate bias \(4KR<10^{2088}\) fits the actual per-guest allowed deviation with log above \(2130\), and the fixed-anchor exponent \(N\,10^{-1258}/(128R)>10^{285}\). The independent paired-index bound is unchanged.

\subsubsection{2. Use the actual vacancy products in D and E}\label{src-local:Path-2708-AF:use-the-actual-vacancy-products-in-d-and-e}

Keep the two reserve probabilities, independent split and genuine complete-reserved-path law of \hyperref[src:Path-3584-AF]{Reserved Whole-path Proposals for Stages A--F}. The \(L_*=80/(\delta_-p_-\sigma^2)\) one-site/adjacent-two-site caps and every collision/geometry rule remain. Use \FitDisplay{
 e_{0,D}=10^{-2}h_D,\qquad e_{0,E}=10^{-15}h_E,\qquad
 \mu=\frac{e_0}{10^5 L_*^2},\qquad \zeta'=e_0\zeta/100
} in the two independent local calls.

The retained positive test \(V_0\) from \hyperref[src:Fixed-path-reserve]{Fixed Edge and Slot Reserves for Path Repair} has at most four distinct factors per term. In D both types of target vacancies exceed \(.9\), so \(V_0\ge .9^4 t\) on a retained subset of \(t\) terms. In E all target vacancies are at least \(5\cdot10^{-7}\) (including the slots, whose stronger bound is \(.8\)). This is the actual stock from \emph{Stages A--F with Degree-four Vacancy Tests} §2 before subtracting the fixed independent reservation. Thus \(V_0\ge(5\cdot10^{-7})^4t\) there. Since reserved terms are handled by the exact split prediction, the smaller \emph{unreserved} E vacancy only enters the old \(10^{12}h V_0\) physical-prediction comparison, whose vacancy denominator is still valid. There is no division by a smaller independent support in bounding the absolute split deviation.

With these floors the larger \(e_0t\) split deviation costs at most \(.016 h_D V_0\) or \(1.6\cdot10^{10}h_E V_0\). The waiting-path and repair tolerances still fit: the rejection probability is below \(1/2\), as \(L_*\sqrt\mu =10^{-2.5}\sqrt{e_0}\), \(L_*^2\mu=10^{-5}e_0\), and \(32(k+1)L_*^2\mu\, t < e_0t/100\). The same chord proves the simultaneous charge on repaired resources; no independence of the repaired hits is used. The resulting \(2e_0t+\mu t\) still fit the above vacancy relative bound with a factor three. The discarded small supports and repeated terms cost at most \(\zeta'm+2k\), below the original restoration budget. Hence every real subsequent vacancy forecast retains the stated \(10^{15}h\) error and original signed-output allowance; there is no change in a quota, physical edge or guest-site count.

The reciprocal \(\mu\) logs are \(593.12629\ldots\) and \(594.90157\ldots\); \(\zeta'\) logs are \(1243,1224\). All independent split, actual repair and local-support exponents fit; even \(\mu^2\zeta'm/10^{185}>10^{93}\) at the stated order.

\subsubsection{3. Same true rank and exact completion}\label{src-local:Path-2708-AF:same-true-rank-and-exact-completion}

Use the sharper initial pair, deficit-one and all-order counts of \emph{Bounded Paths at on the Actual Thick Paired Stock} §2, including its actual endpoint-class average on the two-slot internal triple. The ceilings now are \(b_l=m^{-.699-.246(l-2)}\). The deficit-one spare power is \(.055(2708)>148\), and the larger-deficit spare power \(.508d-.699\) covers all unchanged \(10^{300d}\) numerators. Use the same degree-four drift divisor \(10^8(A+1)\) and the same entered martingales. From the larger \(\mu\), \(A+1<1480\), \(s_{\rm PN}^{-J}<10^{642.30}\), \(1/(\ell/32)<10^{607.59}\); the actual total variance/jump expressions give unit/live exponents \FitDisplay{
                    >m^{.699}/10^{1870.1},\qquad
                    >m^{.246}/10^{651.0}.
} Indeed the unit denominator log is below \(1869.88\) using \(4\cdot32\cdot260^2\cdot14^2(A+1)\), the live one below \(650.78\) using \(64\cdot16\cdot14^2(A+1)\). The active pair cap is negligible against \(\ell\). Both exponents pay the same polynomial and entered-prefix unions. Keep the direct W--D comparisons: the square-root deterministic errors still fit \(\Gamma\zeta_D=10^{-1253}\) and the index squared exponent far exceeds \(10^{190}\). (The old stronger order proxy is not reinstated.)

For the independent E side bits set \(e_{\rm side}=10^{-535}\). Then \(.4(2708)=1083.2>1070+\log_{10}8\) and \(e_{\rm side}^4m\ge10^{568}\). Use the actual conversions through \(\lambda^3m\) and \(.9\lambda^2\delta m\) from \emph{Bounded Paths at on the Actual Thick Paired Stock}, so the new \(25e_{\rm side}\) flip loss is far below \(\gamma_D\) relatively. The exact aggregate (23), C side counts, projections and real clipping hold on the original inputs. The thicker F squared estimates hold at this order (\(2708>2692\)); its \(J_1\) mate tests and distinct filtrations remain. The separate network G can now be invoked at the same local order, not inferred from these A--F bounds. \(\square\)


\subsection{Bounded paths at \(m\ge10^{2850}\) on the actual thick paired stock}\label{src:Path-2850-AF}
This is a \textbf{conditional A--F} substitution below \hyperref[src:Path-3080-AF]{Direct Stage C Scales and Bounded Paths}. Keep its real stock, quotas, matching and reserve laws, all independent A3/A4 and witnessed raw inputs, and every (DE) condition. Use the physical entrance of \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance} or any already proved entrance with the same forecasts and parity witnesses. No pressure or geometry premise follows from the new order. Take \FitDisplay{
 m=N-1\ge10^{2850},\quad U=10^{224},\quad N\le10^{8100},\quad
 K\le U^{4.131},\quad \Pi\le U^{2.94}.
} The unchanged network G then fits with all its own inputs (\hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion}). There is no new global threshold or change to classes C and S in this note.

\subsubsection{1. Separate the actual A and C scales}\label{src-local:Path-2850-AF:separate-the-actual-a-and-c-scales}

By \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance} §3 the positive A-only floor \(b_A=10^{-500}\) suffices: A2 has at most eight free factors and eight forbidden factors, the latter at least \(.9\); retain the special exact paired zeros and all unrestricted \(J_1\) tests. Keep original actual \(N^{.7}\) deterministic permission as there. Indeed \FitDisplay{
 (8100(N^{.7}+1))/N<\Gamma b_A/100
} by \(.3\log_{10}N\ge855>843+\log_{10}(810000)+.001\). Use \(10^{-1080}N\) for the independent and qualified-support conditional A deviations and the old separate small concentration for any additional genuine raw or A4 test. This choice is above \(10^6N^{.6}\), below \(a_A N\) at the supplied slack, and smaller than the required \(A\) forecast bank. No test asks a random deviation to dominate a larger deterministic edit: charge both separately to their forecasts. The conditional trim mean, actual parity witness, \(c=\xi_{\rm
path}=10^{-1350}\), integer counts and Hall certificates are unchanged. Any raw mixed/C-reference comparison needed before signs still uses its independent raw and conditioned-trim estimates, not \(b_A\) as a common floor in C.

In C keep the three comparisons of \emph{Direct Stage C Scales and Bounded Paths} §2. We have \FitDisplay{
 R=\lceil4\mathrm e\Pi^2+100\log N\rceil<10^{1319},\qquad
 R+1<\sqrt N,\qquad 4KR<10^{2245}.
} The paired-index forecasts still use \(b_C=10^{-665}\) and independent squared ranges at most \(N\). The per-guest side counts, including adjacency on \(J_0,J_2\), use squared ranges \(16N\); the allowed deviation \(\Gamma p_-\sigma_{1,-}N/(10^{12}9^4)\) has log above \(2272\), absorbing the mate bias. The fixed-anchor opposite-side tests use \(2RN\), and their relative scale makes their exponent greater than \(N\,10^{-1258}/(128R)>10^{270}\). All the exact C maps and square-root incidence clipping remain unchanged.

\subsubsection{2. Actual codegree: an anchored average only at deficit one}\label{src-local:Path-2850-AF:actual-codegree-an-anchored-average-only-at-deficit-one}

Keep the normalized ordinary law of \hyperref[src:Path-3584-AF]{Reserved Whole-path Proposals for Stages A--F} §3. In each call there are at most \(m\) forests, at most \(4\lambda_+m\) paths in any one forest, and prescribed endpoints are distinct inside a forest. The paths have four edges in D, seven in E. The free side size is at least \(\delta_-m/3\), the input block density at least \(p_-/2\). If some interior positions are prescribed, use \hyperref[src:Path-PN]{Matching for Prescribed Paths} (D2): the same counting proof enumerates all unfixed sites, each with at most two already fixed neighbors; every factor not forced cancels on division by the full count. This works for \textbf{all} prescribed interior positions, not just \(j\le3\) as quoted there for its original short pair bound. It is zero if a wholly forced edge fails. For a compatible choice the upper is \FitDisplay{
       4\prod_{\text{fixed interior sites}}w_{sa}^{-1}
         \prod_{\text{wholly forced edges}}d_{ab}^{-1},
} including the unreserved indicator factors (drop their zero values for this upper bound). The pre-split relative factor \((1+10kh)\), multiplier \((1-\sigma)^{-2k}\), and one-path normalization together cost less than \(4\) at the actual \(k,\sigma,h\). This bound is pointwise in the fixed reserve split and does not use independence after normalizing it.

For a list of \(l\ge3\) real tokens carry over exactly the static status list of \emph{Direct Prescribed-path Endgame with Live Finite Codegrees} §2 and \emph{Use Real Path Ranks and the Actual Absorber Budget at Stock 43} §2. After splitting by the \(j\) interior labels and their positions, there are at most \(m^r\) candidate paths. Write \(d=j-r\), so \(l\le2d+2,\ j\le2d\); the factors \(2^{2l}14^j\) cover the indicated choices. Forced physical edges among fixed sites and the two old endpoints are at most \(j+1\) because they form a subgraph of a path on \(j+2\) labels. For \(d\ge2\), including the factor-four initial margin, the numerator is at most \(10^{300d}\): the log is bounded by \FitDisplay{
  \log_{10}16+(4d+4)\log_{10}2+2d\log_{10}14
       +2d\log_{10}(3/\delta_-)+(2d+1)\log_{10}(2/p_-)
       <300d.
}

If \(d=1\), then \(l=3\). For \(r=0,j=1\) all three tokens are the path, one slot and its attachment: only one physical edge can be forced. For \(r=2,j=3\) only internal edges are allowed and there cannot be three on three interior labels of a path. For \(r=1,j=2\), without a slot three physical tokens would require one internal edge and two attachments at the two adjacent interiors, impossible with at least four edges. The only remaining case is two slots in the same forest and their internal edge. For each ordered pair of adjacent positions in an actual path, its at most one additional forced endpoint adjacency can be averaged over that forest's prescribed endpoint class. Precisely, use the relative hypothesis 2 of \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} §2 (actual version in D or E): the class specifies endpoint, next and second-next sides, and the fixed next label is a permitted free site. The number of actual compatible endpoint paths is at most \(2d_{ab}\) times the class size. In the upper, ignore all unreserved indicators after bounding their multiplier by \(4\) as above, so there is no thinning or independence assumption on their occurrences in this endpoint average. This cancels the extra \(1/d_{ab}\) factor, preserving the size of the true class. Thus each of these cases has numerator below \(10^{132}\) after taking the two possible orientations, label/position factors and the initial margin: one site/edge costs at most \(3/\delta_-\) and \(2/p_-\); two slots, one physical edge and a forest cost at most \((3/\delta_-)^2(2/p_-)4\lambda_+\), apart from the displayed constant choices and the factor two.

For \(l=2\) use directly \(10^{480}/m\) as an initial pair bound (it also covers the pre-split law). In the same classification \(d\ge1\). At \(d=1\) one has \(j\le3\) and at most four forced physical factors, so even \(16\,2^4 14^3(3/\delta_-)^3(2/p_-)^4<10^{480}\). At \(d\ge2\), the preceding generic numerator fits because \(j\le d+2\le2d\) and \(m\ge10^{2850}\). Keep the older \(Q\) in the raw reserve mass comparison if desired; this sharper bound is for the matching initialization.

Take the real-rank ceilings \(b_l=m^{-.705-.247(l-2)}\). The pair and deficit-one inequalities hold with the required initial margin because \(.295(2850)>480+\log_{10}4\) and \(.048(2850)=136.8>132\). At \(d\ge2\) the spare power is \(.506d-.705\ge.1535d\), again enough. No private padding tokens are reintroduced.

\subsubsection{3. Enlarge only the two local error parameters}\label{src-local:Path-2850-AF:enlarge-only-the-two-local-error-parameters}

For each independent reserve keep the actual complete-path repair distribution and its \(L_*=80/(\delta_-p_-\sigma^2)\) from \emph{Reserved Whole-path Proposals for Stages A--F}. Set \FitDisplay{
 \mu=10^{-50}h/L_*^2,\qquad e_0=10^{-38}h,\qquad
 \zeta'=e_0\zeta/100
} in place of the smaller constants. The probability of rejecting the whole-reserve trial from prior collisions is still less than \(1/2\): \(L_*\sqrt\mu=10^{-25}\sqrt h\) and \(L_*^2\mu=10^{-50}h\). For a retained subset of size \(t\), the repair hit bound is \(32(k+1)L_*^2\mu\,t<e_0t/100\). Its same unit chord and all the old legal-assignment maxima apply. The independent split's normalized vacancy-product means are unchanged. Since the predicted vacancy product is at least \(10^{-32}\) per term, the increased \(e_0\) (and \(\mu\le e_0\)) spend at most \(10^{-6}h\) per such tolerance relatively. The repeat/unmonitored terms still cost at most \(\zeta'm+2k\); their total restoration fits the relative \(10^{15}h\) allowance along with the original \(10^{12}h\) term. There is no relaxation of any output comparison, only use of its unused error budget.

The D/E reciprocal \(\mu\) logs are below \(636.127,624.902\). The \(\zeta'\) logs are at most \(1279,1247\), and even the old conservative support exponent \(\mu^2\zeta' m/10^{185}\) exceeds \(10^{110}\). The independent reserve, raw mass, subset concentration and repairs are no stronger: the subset concentration exponent is \(e_0^2\zeta' m/8\), well within the order. Keep the actual degree-four drift, time \(\ell=\mu/[10^8(A+1)]\) and real-rank law of \emph{Direct Stage C Scales and Bounded Paths}. Its \(A+1<1575\), \(s_{\rm PN}^{-J}<10^{683.54}\) and \(1/(\ell/32)<10^{648.84}\) follow directly from \(A=1+\log(10^{10}(2\cdot260^{15}+1)/\mu)\). The actual entered unit and live variance/jump expressions of \emph{Stages A--F with Degree-four Vacancy Tests} §3 now give \FitDisplay{
       \text{unit exponent}>m^{.705}/10^{1994.2},\qquad
       \text{live exponent}>m^{.247}/10^{692.6}.
} Indeed the unit variance coefficient is at most \(32\cdot260^2\cdot14^2(A+1)\), and the live coefficient is at most \(16\cdot14^2(A+1)\), times the respective active pair or one-order extension cap. The actual pair cap \(10^{683.54}m^{-.705}\) is negligible relative to \(\ell\). Both exponents beat the original polynomial and reached-prefix unions. Stopping includes the first entered failure; no force or repair probability conditions on a future success. The previous direct W--D estimates with \(\zeta_D=10^{-910}\) still fit: \(m^{1/2}\) beats the reciprocal normalized \(\Gamma\zeta_D\) scale and the original constant factors.

\subsubsection{4. E sides and the real finish}\label{src-local:Path-2850-AF:e-sides-and-the-real-finish}

Use \(e_{\rm side}=10^{-560}\) in the separate E side experiment. Then \(km^{-.4}\le e_{\rm side}^2\) and \(e_{\rm side}^4 m\ge10^{610}\) with ample union margins. In the side-class conversions use the actual \(d_D A/4\ge\lambda^3m\) from \(d_D\ge12\lambda^2\) and \(A\ge\lambda m/3\), and \(\lambda(\delta+6\lambda) f
\ge.9\lambda^2\delta m\). Their reciprocal normalized logs are below \(128\), so \(25e_{\rm side}\) losses after conversion are far below \(\gamma_D=10^{-303}\); the old proxy \(.9\tau_E^3\) is not needed here. The caps and explicit flips still give the same exact side quotas and parity. Other relative calculations, the exact aggregate (23), the normalizer/label rounding and the tighter F with its two filtrations and all future-mate tests are unchanged and fit this order. \(\square\)


\subsection{Direct C scales and bounded paths at \(m\ge10^{3080}\)}\label{src:Path-3080-AF}
Use the same rounded thicker paired stock, exact parity, mark and path inputs as \hyperref[src:Path-3584-AF]{Reserved Whole-path Proposals for Stages A--F} and the actual relative entrance of \hyperref[src:Path-3360-AF]{Relative Entrance and Stages A--F}. Keep all genuine raw, occupancy, hole, witnessed real-spending, (DE) geometry and actual matching requirements. In particular when the larger slack is used, demand the actual hypotheses of \emph{A Larger Trim and a Masked One-edge Loss}, not just its unfiltered degree test. Allow \FitDisplay{
  U=10^{224},\quad \Pi\le U^{3.35},\quad K\le U^{4.131},
  \quad 3\cdot10^{-576}\le a_A\le10^{-519},
  \quad c=\xi_{\rm path}=10^{-1350}.
} For this variant require the stronger actual deterministic condition \(R_q+2R_q/\delta_-\le N^{.62}\) (or the corresponding stronger bounds on each used count). All remaining (DE) conditions stay in force. This is an A--F result under those inputs for \(m=N-1\ge10^{3080}\), not a new global order or a change to the stocked families.

\subsubsection{1. Actual finite tests at the entrance}\label{src-local:Path-3080-AF:actual-finite-tests-at-the-entrance}

Use the same separation of independent, conditional-trim and deterministic tests as \emph{Relative Entrance and Stages A--F} §2. Take independent and conditional within-qualified-support deviations \(10^{-1155}N\). The former is above \(10^6N^{.6}\), and both are separately below \(a_A N\) and \(\Gamma b_{\rm loc}N/(10^{12}9^4)\), \(b_{\rm loc}=10^{-790}\). Their squared exponents exceed \(10^{768}\). The deterministic error \(8100(N^{.62}+1)\) is much smaller than \(\Gamma b_{\rm loc}N/100\) since \(.38\cdot3080=1170.4\). Neither test deviation is required to pay a larger deterministic edit or inferred from a conditioning on future success.

Use the actual relative A1/B.v and marked comparisons of the chosen entrance, not any old absolute \(4a_AN\) replacement. \emph{The Parity Argument Does Not Require} is valid throughout the displayed range, so the genuine immutable witness pruning uses its actual \(a_A\)-budget and the unchanged orientation and clipped \(c\) conditions. All separate (DE) estimates, the actual raw/prior and signed uses, integer counts, and the A3 distinction from masked loss estimates are unchanged.

\subsubsection{2. Stage C: don't put a global multiplicity variance on an index test}\label{src-local:Path-3080-AF:stage-c-dont-put-a-global-multiplicity-variance-on-an-index-test}

Keep the exact count and actual construction of \emph{Paired Raw Masks in the Long-path Rows} §3. At the floor \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil<10^{1502}\) and \(R+1<\sqrt N\). Route the odd host and same-index edges by the same maps and actual degree bounds. Use three separate numerical settings in the independent sign experiment, identifying the tests exactly as there.

\begin{itemize}
\tightlist
\item
  \textbf{Index tests.} Pretest both orientations as before; the conditional sum of squared ranges is at most \(N\), since each sign acts on just its own index. Use \(d_C N\), \(d_C=\Gamma\,10^{-665}/(10^{12}9^4)\). This pays the smallest indexed forecast. Its exponent is above \(N/10^{2050}\) even with a factor \(128\) allowance. It does not need any factor \(R\).
\item
  \textbf{Side counts per guest, with or without adjacency.} Their smallest positive reference scale is at least \(p_-\sigma_{1,-}N/4\), including full/active rounding. Use absolute deviation \(\Gamma p_-\sigma_{1,-}N/(10^{12}9^4)\). A sign changes at most four counted incidences in this guest, as two anchors can use its pair in this guest. The conditional squared ranges sum to at most \(16N\). The at most \(2KR\) mate requests may bias a count by at most \(4KR<10^{2428}\); this is much smaller than the new allowed deviation, whose logarithm at the floor exceeds 2502. The original expectation and deterministic error statements otherwise apply verbatim.
\item
  \textbf{At a fixed anchor, opposite-side counts in \(J_1,J_2\).} The smallest reference is at least \(\sigma_{1,-}^2 N/4\) by the original anchor count test. Use deviation \(\Gamma\sigma_{1,-}^2N/(10^{12}9^4)\), whose reciprocal normalized log is below 629. Conditional on the anchor's own bit, other sign variables have squared ranges summing to at most \(2RN\), just as in the paired proof. Its few mate exceptions cost at most \(R\). The sign Bernstein (or independent Hoeffding) bound now has exponent at least \(N\,10^{-1258}/(128R)>10^{317}\) at the floor. This is the only kind of count that uses \(RN\); its true support is much larger than \(10^{-665}N\).
\end{itemize}

Every degree, parity and set test not involving random signs keeps its old deterministic proof. Relative substitution of the paired index factors uses the same actual truncations. There is no price to paying a better uniform error on tests that never used the worst support. The three slack ratios improve against their polynomial/logarithmic unions at larger orders (in the finite window \(R<10^{1502}\) throughout).

\subsubsection{3. The two bounded paths}\label{src-local:Path-3080-AF:the-two-bounded-paths}

Use the same actual \(10^{-910}\) positive D/E forecast floors and the direct W-D comparisons of \emph{Reserved Whole-path Proposals for Stages A--F}. They still fit: the terminal-index concentration exponent is above \(10^{571}\) and all \(\sqrt N\)-scale changes fit \(\Gamma\zeta_D N\) directly. Keep the same independent reserve bits, uniform whole reserved preliminary paths, singleton and adjacent two-site odds, actual repair caps and true \(L_*\) and \(\mu\) values. In particular the original elementary reserve, support and real repair bounds are unchanged.

The degree-four drift from \emph{Stages A--F with Degree-four Vacancy Tests} §3 allows the larger rate \(\ell=\mu/[10^8(A+1)]\). In fact with \(b_*\le\ell\) its total test drift is at most \(6\cdot10^4 t(A+1)(\ell+b_*)\le.0012\mu t\). The Bernoulli comparison, exact survival/extra coin, and the actual entered variance estimates are unchanged. As in \emph{Reserved Whole-path Proposals for Stages A--F}, \(A+1<1644\) and \(s_{\rm PN}^{-J}<10^{713.53}\). Thus now the reciprocal \(\ell/32\) is \(<10^{678.86}\).

Use real-rank powers \(b_l=m^{-.680-.237(l-2)}\). The true one-deficit forcing cost still has decimal log \(255.362483\ldots\), including the factor-four margin, versus \(.083\log_{10}m\ge255.640\). At larger deficits the spare power \(.526d_{\rm lab}-.680\ge.186d_{\rm lab}\) exceeds the original \(550d_{\rm lab}\)-decade numerator on this order. The initial pair estimate \(4Q/m\) fits \(m^{-.680}/4\) and the active pair mass is much smaller than \(\ell\). The same conditional unit and live bounds now give exponents greater than \(m^{.680}/10^{2084.1}\) and \(m^{.237}/10^{722.5}\), respectively. The logs at the floor exceed \(10.29\) and \(7.45\); these cover the same polynomial families and reached prefixes. The local support threshold \(\zeta'\) and the real reserve and repair conditions are the original ones, with ample room. Neither larger rate nor weaker pair convenience constants change the vacancy forecasts.

Use \(e_{\rm side}=10^{-600}\) in the separate E side-bit experiment. Here \(.4\log_{10}m\ge1232>1200+\log_{10}8\), \(e_{\rm side}^4 m\ge10^{680}\), and the worst relative conversion through \(.9\tau_E^3\) still leaves more than twenty decades against \(\gamma_D\) even including the factor \(25\) for the actual flips. All other E comparisons, the true aggregate (23) and the rounded counts and parity remain. The actual thicker F conditions with their distinct filtrations and marked future-mate tests still fit the separate \(10^{2692}\) scale. The independently verified \hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion} fits this order at its same F stock, but is not part of this A--F transfer. \(\square\)


\subsection{The relative entrance and A–F at \(m\ge10^{3360}\)}\label{src:Path-3360-AF}
Use the actual thicker paired stocks, \hyperref[src:Path-3584-AF]{Reserved Whole-path Proposals for Stages A--F}, and the genuine raw/matching inputs of \emph{Mask the One-hole Lists Before the Ordinary Matching}, with the refinements below. This is a \textbf{conditional A--F check}, not a supply, geometry, signed pressure or ordinary matching theorem. Keep \(U=10^{224}\), all actual rounded stock values, \(K\le U^{4.131}\), \(c=\xi_{\rm path}=10^{-1350}\), and (DE) with the same actual delayed deterministic count \(R_q+2R_q/\delta_-\le N^{.66}\). Require the true endpoint proposal bound \(\Pi\le U^{2.8}\). Use \(m=N-1\ge10^{3360}\).

\subsubsection{1. Relative physical and parity interface at the larger slack}\label{src-local:Path-3360-AF:relative-physical-and-parity-interface-at-the-larger-slack}

Allow \(3\cdot10^{-576}\le a_A\le10^{-553}\). Use \emph{The Parity Argument Does Not Require} in the actual relative route, not the obsolete sufficient bound \(\beta^4\delta_-/10^9\) copied into the older entrance notes. Here \FitDisplay{
             a_A\le\delta_-^2p_-/10^5 =2.8\cdot10^{-170}.
} Thus the real immutable-witness loss from slot thinning still fits its actual comparison (\(20a_A/\delta_-\)); the relative A1 and B.v forecasts and (DE) are separate inputs, and the first-step Hall orientation and later clipped \(c\) budget are unchanged. The general \(\Gamma\le\beta/10^4\) in \emph{The Parity Argument Does Not Require} still holds. No absolute \(4a_AN\) replacement is used.

The previous masked one-hole proof also works when its actual unfiltered graph conclusion is provided directly with \(\Delta(H_A\triangle Q)\le10^{-474}N\) for A3, and the unchanged smaller one-sided raw loss comparisons. Indeed the cost to A3 is still below \(\Gamma p_-\lambda_-N/100>10^{-472}N\). Use the original numerical prelisted list and exceptional bounds of \emph{Mask the One-hole Lists Before the Ordinary Matching}, or directly their shown actual relative consequences: the one-hole leading term must be compared with the true \(Mq_A^k\prod_i u_i\), the pair and exceptional additive terms against \(E_4\), and the true one-sided raw loss on each specified coordinate against its \(E_k\). In particular neither an unfiltered degree theorem nor a side-independent vacancy estimate is a substitute for these inputs. For the original \(Q^+\) coupling, \(2Xa_A<10^{-500}\) even at the larger surplus, and the raw shifts \(a_A/\delta_-\) and \((10^{-500}+2a_A)/p_-\) remain far below \(\Gamma/10^5\). Preserve both separate A3/A4 relative and marked inputs.

\subsubsection{2. A direct conditional trim tolerance}\label{src-local:Path-3360-AF:a-direct-conditional-trim-tolerance}

After qualifying the actual candidate set \(I\) on the raw bits and the already realized physical graph, fix it before the trim orders. Conditional on all those data, the uniformly discarded successes in a given row cost in that set at most \FitDisplay{
                       20a_A|I|/\delta_-+d_{\rm trim}+2
                                                               \qquad\text{(1)}
} except with the hypergeometric tail at \(d_{\rm trim}\). This is exactly the within-row comparison of RPE §2; for a paired \(J_0\) mask the variable candidates are its full indices and the exceptional singleton/partial index are the displayed finite terms. The conditional mean cost is unchanged. The product \(a_A\Gamma b_{\rm loc}N\) is not needed in the \textbf{deviation}: sum the at most four row errors in (1) and compare the deviations directly with the relative forecast \(\Gamma b_{\rm loc}N\). The proportional part by itself is negligible after division by the qualified comparison's original forecast, since \(80a_A/\delta_-\ll\Gamma\). Upper forecasts are still monotone under trimming; no comparison conditions the order in one row on successful trimming anywhere else.

Use independent A deviations and conditional trim deviations equal to \(10^{-1290}N\). This is above \(10^6 N^{.6}\) and below both \(\Gamma b_{\rm loc}N/(10^{12}9^4)\) and \(a_A N\), with old \(b_{\rm loc}=10^{-790}\). The independent and conditional squared exponents after division by \(100N\) exceed \(10^{778}\). The separate deterministic \(N^{.66}\) counts, allowing the full \(8100(N^{.66}+1)\) budget with a factor \(100\) of spare against \(\Gamma b_{\rm loc}N\), hold since \(.34\cdot3360=1142.4>1133+\log_{10}(810000)\). This uses the stated stronger actual geometric cap, not an inference from the deleted generic \(N^{.7}\) size proxy. The finite constants and the phases of A/B stay exactly as before.

In C \(b_C=10^{-665}\) and \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil<10^{1256}\) at the floor, giving \(R+1<\sqrt N,\ 4KR<10^{2182}\) and \(d_C^2N/(128R)>10^{53}\), where \(d_C=\Gamma b_C/(10^{12}9^4)>10^{-1024}\). The same monotonic checks and genuine paired sign counts are used.

\subsubsection{3. D, E and F at the actual revised order}\label{src-local:Path-3360-AF:d-e-and-f-at-the-actual-revised-order}

Use the direct W-D comparisons and the true reserved complete-path law of \emph{Reserved Whole-path Proposals for Stages A--F}. The terminal-index squared exponent already exceeds \(10^{851}\); its direct \(O(\sqrt N+1)\) and active/full comparison also still fit \(\Gamma\,10^{-910}N\). The same true reserve menu, \(L_*,\mu\), all entered variance and repair bounds and rank exponents \((.680,.226)\) continue to fit: the unit exponent has decimal log greater than \(159\), the live exponent greater than \(36\), and the other support and repair exponents have larger margins. In E use \(e_{\rm side}=10^{-660}\) in just the independent side experiment. Then \(.4\log_{10}m\ge1344>1320+\log_{10}8\) and \(e_{\rm side}^4m\ge10^{720}\). The usual relative conversions against \(\tau_E^2/12\) and \(.9\tau_E^3\) still have more than 70 decades against \(\gamma_D\); the \(q/50\) bound and the exact flips hold as before. Retain the true aggregate D (23) as in \emph{Reserved Whole-path Proposals for Stages A--F}. The paired quotas, real resource payments, and all thicker F estimates, including the \(J_1\) future-mate tests and independent two filtrations, are unchanged.

This proves only the indicated local A--F substitution. For G use a separately proved completion, e.g. \hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion} at the same F stock. \(\square\)


\subsection{Reserved whole-path proposals for A–F at \(m\ge10^{3584}\)}\label{src:Path-3584-AF}
Retain the thicker paired stock and actual relative entrance of \emph{Stages A--F with Degree-four Vacancy Tests}, \emph{Relative Mixed Physical Tests at the Paired Path Entrance} and \hyperref[src:Thicker-path-stock-F]{Degree Balance with a Larger Path Reservoir}. The geometry, raw and marked tests, mixed vacancy comparisons, both actual parity tails and all (DE) conditions remain inputs. Use \(U=10^{224}\), \(m=N-1\), the original \(a_A=3\cdot10^{-576}\), \(c=\xi_{\rm path}=10^{-1350}\), and assume \(\Pi\le U^{3.35},\ K\le U^{4.131}\). For the actual deterministic A edits additionally require \(R_q+2R_q/\delta_-\le N^{.66}\) (or the same smaller bounds for each used count directly). These are entrance assumptions, not consequences of the order. We prove the conditional completion through F at \(m\ge10^{3584}\). Stage G and the ordinary packing are separate.

\subsubsection{1. Actual finite A/C comparisons}\label{src-local:Path-3584-AF:actual-finite-ac-comparisons}

Use the same independent floors \(b_{\rm loc}=10^{-790}\) in A, \(b_C=10^{-665}\) in C, with raw independent A deviation \(10^{-1350}N\) and conditional within-row thinning deviation \(d_A^*=a_A\Gamma b_{\rm loc}N/(10^{12}9^4)\). The first exceeds \(10^6N^{.6}\) and is independently below the relative forecast tolerance and the raw-supply margin. The second satisfies \(d_A^*/N>10^{-1725}\). The independent squared exponents after division by \(100N\) are bigger than \(10^{882}\) and \(10^{132}\), respectively. The comparison for actual deterministic erasure and the following C edits remains termwise: the A contribution of order \(N^{.66}\) is negligible since \(N^{-.34}\le10^{-1218.56}\), whereas \(\Gamma b_{\rm loc}=10^{-1133}\). The old \(O(\sqrt N+1)\) changes in C and fixed names fit as before. No row count is compared with an assumed product of marginal probabilities in place of the real relative entrance.

At the floor the A cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil<10^{1502}\) is smaller than \(\sqrt N-1\), and \(4KR<10^{2428}\ll d_CN\), \(d_C=\Gamma b_C/(10^{12}9^4)>10^{-1024}\). The paired-sign exponent satisfies \(d_C^2 N/(128R)>10^{31}\). These inequalities persist, using the logarithmic cap and the same monotone comparisons. Use no change in either odd-host Hall argument or the real endpoint and parity counts.

\subsubsection{2. Retain the actual W-D conditions, not the cube proxy}\label{src-local:Path-3584-AF:retain-the-actual-w-d-conditions-not-the-cube-proxy}

Use \(\zeta_D=\zeta_E=10^{-910}\), supported by precisely the same positive retained D/E products as \emph{Stages A--F with Degree-four Vacancy Tests} §2. In \hyperref[src:Whole-paths]{Whole-Run Matching for Path Completion} §1, the cube proxy (W-D) was used only for the actual terminal-index concentration and its deterministic orientation, projection and finite-error checks. The same proof at this scale has centered exponent at least \FitDisplay{
 \Gamma^2\zeta_D^2N/(100k_D)>10^{1075},\qquad k_D=5,
} which pays its \(2(4N)^{8k_D+20}\) union. The retained \(O((D+1)\sqrt N+(D+k_D+1))\) bound, even with multiplicative constant \(10^5\), is much smaller than \(\Gamma\zeta_DN\). The falling-factor denominators are at least \(\min(\lambda_-/2,\delta_-^2/5)N\); the vacancy and density denominators are at least the same original positive fractions, in particular no smaller than \(\min(\delta_-/2,\lambda_-\sigma_{0,-}/2)\). Thus every \(O(k_D^2/N)\) normalized rounding, drift of \(F\), and active/full difference in that proof fits its old allowance. Nothing here replaces the separate C sign count or (DE). Keep the relative accuracy \(\eta_D\) and the exact stocks.

\subsubsection{3. Use a uniform reserved complete path for each preliminary repair}\label{src-local:Path-3584-AF:use-a-uniform-reserved-complete-path-for-each-preliminary-repair}

Keep the independent resource split, predictions, normalized ordinary matching law, and the values \(\sigma_D=1/16,\ \sigma_E=4\cdot10^{-7}\) of \emph{Stages A--F with Degree-four Vacancy Tests}. The D paths each have four edges, the E paths seven edges, with distinct fixed endpoints, actual masks and (for E) fixed sides. The larger D reserve remains compatible with its normalization factor because \(k_D=5\). The ordinary fractional law and its relative vacancy properties before rounding are unchanged.

Strengthen just the available \textbf{input reserve menu}: for each guest, each permitted side, and \(j=0,1,2\) distinct fully specified neighbours, let \(w_{sa}\) be the input free size and \(d_{ab}\) the input physical density. For each candidate label require its reserved slot and all \(j\) required incident edges to be present and reserved. There are, simultaneously, between \(1\pm.001\) times \FitDisplay{
                    w_{sa}\sigma\prod_{u=1}^j(\sigma d_{a,b(u)})
                                                               \qquad\text{(1)}
} such labels, excluding the at most two fixed names. Indeed the input common-neighbour forecasts from \emph{Relative Pressure in Path Placement} have their old tiny relative error, and the independent reserve bits for distinct candidates in this fixed test are disjoint. The mean is at least \(\delta_-p_-^2\sigma^3m/20\), since \(w_{sa}\ge\delta_-m/3\) and every \(d_{ab}\ge p_-/2\). Chernoff at relative error \(.0008\) and the original finite union suffice: already each exponent exceeds \(m/10^{244}\). This uses the reserved graph \emph{before} prior repair collisions, which are controlled below. It is independent of any future matching outcome.

For the preliminary repair law now draw a uniformly random \textbf{whole} legal path inside the reserved graph, with no prior-repair restrictions yet. Its total number of choices is estimated by sequential enumeration as in \hyperref[src:Path-PN]{Matching for Prescribed Paths} (D2), using (1) with relative error \(.002\) after omitting the at most eight already named labels. For any finitely specified interior sites, first check their own reserved slots and the wholly forced reserved edges. If any is absent their probability is zero. Otherwise enumerate the remaining sites with the same one- or two-neighbour conditions, and divide by the total. Each factor for a variable site or a not-wholly-fixed edge cancels; multiplying the at most eight relative errors in each enumeration costs a factor below two. This is a count of a uniform law, not a stochastic independence assertion about its vertices.

For one specified interior position at most \textbf{one} edge to an old endpoint can be forced. For two \textbf{adjacent} specified interior positions the common edge is forced, but they cannot also touch both old endpoints, since each path has at least four edges. Thus there are at most two forced physical edges in total. With \FitDisplay{
                         L_*=\frac{80}{\delta_-p_-\sigma^2}
} we obtain probabilities at most \(L_*/m\) for each specified single label and at most \((L_*/m)^2\) for a pair of adjacent interior sites. For a collision on a slot, a saturated host or an attachment edge only a single site must be prescribed. An internal edge collision or a bound on use of a specific internal physical resource requires two \textbf{adjacent} positions, and no other two-position repair bound is used. Thus the proof in \emph{Fixed Edge and Slot Reserves for Path Repair} §2 works with \(L_*\) in both of its inequalities, except that our preliminary law is uniform on complete reserved embeddings rather than uniform at successive sites. Concretely the same deterministic union bounds the rejected preliminary mass by \(100k^2(L_*\sqrt\mu+L_*^2\mu)<1/2\); after conditioning on this local legal choice the point probabilities at most double. Every actual repair remains injective, uses only reserved unused slots and edges, and pays an actual entire path. Its contribution to a tested reserved resource is bounded by \(8(k+1)L_*^2\mu\), allowing both orientations, as before. This also retains the simultaneous chord for weighted sums of vacancy products.

Set \(\mu=10^{-80}h/L_*^2\), \(e_0=10^{-60}h,\ \zeta'=e_0\zeta/100\) as before. The two needed invariant products remain \(L_*\sqrt\mu=10^{-40}\sqrt h,\ L_*^2\mu=10^{-80}h\). The decimal logarithms of \(L_*\) are below \(128.564,138.951\) in D/E, and the reciprocal \(\mu\) logs below \(666.127,654.902\). All stricter reserve, raw-mass, local-support and repair tail requirements are thus covered; the forecast scale \(\zeta'\) has not decreased.

\subsubsection{4. A shorter real-rank ledger and exact E/F finish}\label{src-local:Path-3584-AF:a-shorter-real-rank-ledger-and-exact-ef-finish}

Use the same degree-four vacancy-only drift proof and \(\ell=\mu/[10^{28}(A+1)]\) as \emph{Stages A--F with Degree-four Vacancy Tests} §3. The active inflation is \(<10^{713.53}\), \(A+1<1644\), and the reciprocal \(\ell/32\) is \(<10^{698.86}\). Use the looser real-rank ceilings \(b_l=m^{-.680-.226(l-2)}\). Their one-deficit ratio has spare power \(m^{.094}>10^{336}\) against the previous \(10^{256}\) numerator; the larger-deficit spare power is at least \(.208d_{\rm lab}\), beating the original bound including its factor-four margin. The initial pair estimate is unchanged and the active pair mass is far below \(\ell\). With the same actual conditional variance and maximal jumps as in \emph{Stages A--F with Degree-four Vacancy Tests} the unit/live exponents exceed \(m^{.680}/10^{2125}\) and \(m^{.226}/10^{722.5}\), both with over eighty decimal decades at the smaller order. Each tested local support is at least \(\zeta'm\); the old worst support exponent \(\mu^2\zeta'm/10^{185}\) also suffices. This is the same actual stopped matching and repair, not an assertion for an ordinary packing that has not been proved at this order.

For the independent E side experiment use \(e_{\rm side}=10^{-700}\). Now \(.4\log_{10}m\ge1433.6>1400+\log_{10}8\). The direct comparison of \((e_{\rm side}^4 m)\), the flip cap and the \(O(e_{\rm side})\) changes against \(d_D A/4\ge\tau_E^2m/12\), \(\lambda(\delta+6\lambda)f\ge .9\tau_E^3m\), and the actual demand \(q\ge.99\lambda^2N^2\) all have slack. In particular \(25e_{\rm side}\) changes in an individual normalized count are below the original \(30\gamma_D\) relative allowance after these conversions. \(30m^{-.4}<\gamma_D\tau_E,\ k/(\tau^3 m)\le h\) and the active-order projection also hold. For the estimated D density use the \textbf{exact aggregate} comparison (23) from \emph{Conditional Local-path Calibration at Stock} §3: C has paid at most \(3N/2\) paths in total, so the normalized loss costs \(100\lambda_-^{-2}/N<c\). Do not use the stronger proxy \(100\lambda_-^{-2}N^{-.4}<c\) for this one check. The exact (23) edge equality, all individual path stocks and both side demand and parity equalities remain unchanged.

Use the same thicker F and its two entered filtrations, including all retained \(J_1\) tests for eventual mates. The independent F sizes already fit \(10^{2692}\) as in \emph{A Conditional 4,500-decade Local Path Floor}. There is no weakening of its host, mask or actual A--E input requirements. \(\square\)


\subsection{Relative pressures in the two path calls}\label{src:Relative-pressure}
This supplement keeps the exact construction in \emph{A Smaller Stage D Interface}, \hyperref[src:Stage-E]{Embedding the Seven-Edge Requests}, \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss} and the scaled reserves of the latter. It uses \emph{Carry Only the Index and Guest Tests That G Consumes} at \(l=4\) or \(5\), with or without \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}. It replaces the error windows in (TD) and (TE), \textbf{not} the small-support size requirements. The point is to measure an entrance error in a prescribed endpoint class against that class's degree rather than the whole host. This also requires controlling vacancies after subtracting a nearly full usage.

\subsubsection{1. Interface}\label{src-local:Relative-pressure:interface}

Retain \(\lambda\le\delta_-^2/100\) and the original pool inequalities. Impose the additional condition \FitDisplay{
                  5\cdot10^{-6}\lambda\le\sigma_0\le10^{-4}\lambda.
} Use \(k_D=5\), \(k_E=2l\), and keep \(\tau,\zeta,Q\) in each call exactly as in (TD) and (TE). Set \FitDisplay{
 0<\gamma_E\le10^{-30},\quad
 \gamma_D=10^{-26}\gamma_E,\quad
 \Gamma=\gamma_A=10^{-40}\gamma_D,\qquad
 h_D=10^{14}\Gamma,\quad h_E=10^6\gamma_D.                      \qquad\text{(RP)}
} As before impose (TD-size), \(N^{.4}\ge2/\sigma_{1,-}\), and (D1) for both calls with \(h_0=h\zeta\) in every occurrence of \(h\) in that size requirement, including \(Z,\mu\). For convenience require \FitDisplay{
                  m=N-1\ge (10^6/(\tau_E\gamma_D))^{50}.           \qquad\text{(RP-size)}
} This includes the former size condition \(m\ge(10^5/\gamma_D)^{20}\).

\subsubsection{2. Modified vacancy lemma}\label{src-local:Relative-pressure:modified-vacancy-lemma}

In \hyperref[src:Path-PN]{Matching for Prescribed Paths} take \(5\le k\le10,\ 0<h\le10^{-35}\) instead of \(h\le\tau/Q^3\). Keep the other scale and slack hypotheses, requiring additionally that \emph{all} target vacancy fractions \(d'_{ab}/d_{ab}\) and \(1-g_{sa}/w_{sa}\) are at least \(10^{-8}\). Hypothesis 1 on common neighbours is unchanged. Replace the additive errors in hypotheses 2 and 3 by relative errors at most \(h\) against \FitDisplay{
 d_{ab}|\text{endpoint class}|,\qquad d_{ab}-d'_{ab},
} respectively. For nonnegative tests of \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss} §1, with its same support floor \(\zeta m\), the relative vacancy error is at most \(10^{15}h\).

Indeed (D1) implies \(k/(\tau^3 m)\le h\), so (D2) holds as stated. For slot pressure, sum the anchored and nonanchored position terms separately. The extra forced adjacency at a first position has mean \(1\pm h\) over its endpoint class after dividing by the block density, by the new hypothesis 2. For an interior edge ordered at two free sites, at most one further anchor adjacency is prescribed; its class includes the second-next side, so the same averaging applies to each such class. The positions farther from an anchor need no averaging. For an endpoint edge at its specified anchor there is no further forced adjacency. All summands are nonnegative; the \(10kh\) relative errors of (D2) survive summation, including the two orders on a diagonal. Thus slot loads are \(g_{sa}/w_{sa}\) and physical loads are \(\sum_s w_{uv;s}/d_{ab}\), each within relative \(20kh\). Using hypothesis 3 gives absolute error at most \(50kh\) against the target usage, in particular all loads are below one. Zero classes contribute zero. The \(Q/m\) pair cap still follows from the individual bounds in (D2).

Reserve with probability \(h_0\) and use concentration tolerance \(h_0\) as in \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss} §1. Those estimates depend only on (D1), ranks, loads at most one and the pair cap. The unreserved loads after normalization have additive errors at most \(50kh+8h_0\le100kh\) against target usage and stay below one. The \(4Q/m\) pair cap and all matching and repair bounds are unchanged. For a product with no reserved token the relative change is at most \((1+10^{10}kh)^{4k}-1\le 8\cdot10^{10}k^2h\), also bounding the decrease. This uses the \textbf{vacancy} lower bound. The terms with reserves, matching errors, repair and repeated tokens together cost at most \(200 k^3 h_0m\) by the same calculation as \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss} §1; after division by \(\zeta m\) they cost at most \(200 k^3 h\). This proves the stated bound for the same simultaneous tests. No assertion is made here about signed cancellations or arbitrary tests of unknown support.

\subsubsection{3. D: one block}\label{src-local:Relative-pressure:d-one-block}

The relative terminal-index selection of \emph{A Smaller Stage D Interface} §2 is unchanged, with \(\eta_D=10^5(D+1)k_D2^{2k_D}\Gamma<10^{10}\Gamma\); the applicable old tests are those specified in \emph{Carry Only the Index and Guest Tests That G Consumes}. For clarity, its conditional thinning of a class of \(M\) indices to \(R\) members multiplies both the expected neighbour count and the target by the \textbf{same} ratio \(R/M\). This gives relative accuracy \(\eta_D\), including concentration under (TD-size). The two parts of the old-anchor adjacency count have the same accuracy by C. Thus hypotheses 1--2 hold with relative errors at most \(3\eta_D\) by adding nonnegative terms.

For a physical edge with distinct indices, the two-free counts and each of the two anchor-free counts have relative error at most \(\eta_D\), by the old and newly chosen anchor calculations. As in \emph{A Smaller Stage D Interface} §3, these contribute respectively \FitDisplay{
         8\rho |J_0|/N,\qquad 4\rho |J_0|/N,\qquad 4\rho |J_0|/N
} up to relative \(10\eta_D\), including the change \(wN\mapsto wN\pm1\) in the denominators. Their sum of main terms divided by the \textbf{exact} \(d_C-d_D\) is \(m(m-1)/N^2\) by (D-edges). Hence the relative error is below \(20\eta_D<h_D\). Both physical and slot vacancy fractions exceed .9, as in \emph{A Smaller Stage D Interface}. This proves the inputs of §2 with \(h=h_D\).

The rest of \emph{A Smaller Stage D Interface} §3 now uses the relative error \(10^{15}h_D\) instead of \(Q^2h_D\) for every positive prediction. Including the occupied-label expansions and the projection slack, the same upper bound \FitDisplay{
       10\cdot 2^{2k_D}(\eta_D+10^{15}h_D)<\gamma_D/10
} is valid. All supports are supplied by the old \(\zeta_D\). Exact counts and parity are unchanged.

\subsubsection{4. E: the two-block comparison}\label{src-local:Relative-pressure:e-the-two-block-comparison}

Put \(\gamma=\gamma_D,\ t=\tau_E,\ e=\gamma^2t^4\), and retain all other symbols of \emph{Embedding the Seven-Edge Requests}. We use \(k_E m^{-.4}\le e^2\) by (RP-size). All Quasi counts are read with relative error at most \(3\gamma\) in the active normalization. In particular \(q_s\) is within relative \(\gamma\) of \(\lambda m\) for \(s\in J_2\), \(f\ge .9\lambda m\), \(12\lambda^2\le d_D\le18\lambda^2\), and \(d_{ab}=(1\pm5\gamma)d_D\). For the upper bound on \(d_D\) use \(7q+3r_0+11r_1\) with the size bounds of \emph{Embedding the Seven-Edge Requests} §2. The target residual satisfies \FitDisplay{
             d'_{ab}\ge4r_0/m^2\ge2\lambda\sigma_0,\qquad
             d'_{ab}/d_{ab}\ge10^{-8},
} using \(\lambda^*\ge\lambda/2\), \(d_{ab}\le20\lambda^2\) and the lower bound on \(\sigma_0/\lambda\). Its relative difference from \(d^*_{ab}\) is at most \(100\gamma\): Quasi 2 gives \(j_{aa}=(1\pm3\gamma)r_1/4\), \(j_{-+}=(1\pm3\gamma)r_1/2\). The contributions from \(r_1\) to the block targets are therefore \((11/4\pm\gamma)r_1\) and \((11/2\pm2\gamma)r_1\), respectively, before dividing by the diagonal and crossing denominators. The replacement of \(r_1\) by \(\sigma_1^2N^2\) costs at most \(30m^{-.4}\) in density, below \(\gamma t\), and the denominators contribute at most \(10/m\) relatively. This reasoning does not divide by \(\sigma_1^2\).

\textbf{Rounding the sides.} Keep the same expectations, eligibility, and side-bit law as in \emph{Embedding the Seven-Edge Requests} §2. For its conditions 1--3 replace the \emph{additive} tolerance \(\gamma m\) by \(em\), and for condition 4 use \(e^2m^2\). Keep condition 5. The same Hoeffding comparisons give total failure at most \(100m^3\exp(-e^4m/10^4)<1\), using \(q\ge .99\lambda^2N^2\) and (RP-size). Use cap \(\lceil em\rceil\) for the identical flips; the at most \(3e^2m^2\) flips and at most \(3em^2\) paths in saturated guests still total fewer than \(q/50\). The first error increases to at most \(25em\); 2--3 are unchanged. The diagonal quotas and crossing count are exact, with the original crossing parity.

\textbf{Hypotheses 1 and 2.} Write \(z=\delta+6\lambda\). Quasi 1 with the guest mask gives \(w_{sa}=(1\pm10\gamma)zm/2\), because replacing \(q_s\) by \(\lambda m\) costs at most \(2m^{.6}\) paths. Hence the slot vacancy ratio exceeds .8, using \(g_{sa}\le6\lambda N\) and \(\lambda\le\delta/100\). The one- and two-neighbour estimates have relative error at most \(30\gamma\) as before. For each guest of \(J_2\), the number \(A\) of its anchors on either specified side is at least \(\lambda m/3\), by Quasi 2 and the bound on \(q_s\). Their adjacency count at the tested free site equals \((1\pm3\gamma)d_D A\) by summing Quasi 5 over opposite-end sides. Each required next-two-side class has size \(A/4\pm em\), and its adjacency count differs by at most \(em\) from one quarter of the old adjacency count. Since \(d_D A/4\ge t^2m/12\) and \(e=\gamma^2t^4\), conversion to \(d_{ab}\) times the actual class size costs at most \(30\gamma\) relatively.

\textbf{Hypothesis 3.} For \(uv\in H_D\) the indices differ. In \emph{Embedding the Seven-Edge Requests} §3's notation, Quasi 6 and 8 give \FitDisplay{
 Y_{uv}=(1\pm20\gamma)fz^2,\qquad
 Z_{uv}=(1\pm20\gamma)2\lambda zf .
} Indeed the active mask fraction is \((1\pm3\gamma)z\) and the anchor fraction is \((1\pm2\gamma)2\lambda\) in every such row. The ordered interior role count per guest is \((1\pm10\gamma)\pi_{ab}\lambda m\) by the tightened property 1, since \(2\le\pi_{ab}\le3\). The anchor count using the next specified side is \(Z_{uv}/2\pm em=(1\pm30\gamma)\lambda zf\), since \(\lambda z f\ge .9t^3m\). Substitution in the nonnegative pressure sum, using the relative \(w_{sa}\) estimates, gives \FitDisplay{
 (1\pm100\gamma)\,4(\pi_{ab}+1)\lambda f/m .
} The interior contribution to its main term has coefficient \(4\pi_{ab}\); each anchor order has coefficient 2. For comparison the exact ordered demand is \((\pi_{ab}+1\pm3\gamma)q\) by \emph{Embedding the Seven-Edge Requests} §2, with \(q=(1\pm\gamma)\lambda m f\). Division by \(m^2/4\), or \(m(m-2)/4\) on the diagonal, shows that the sum differs from \(d_{ab}-d'_{ab}\) by at most \(200\gamma\) relatively. This verifies all three hypotheses at \(h=h_E\).

\textbf{Transfer.} The same positive support floor \(\zeta_E\) of (TE) is available. Now each physical reference-density ratio \(d_Dd'_{ab}/(d_{ab}d^*_{ab})\) differs from one by at most \(200\gamma\), so the initial relative error including all such factors is at most \(1000 k_E\gamma\). Section 2 gives the combined relative error at most \FitDisplay{
               1000 k_E\gamma+2\cdot10^{15}h_E<\gamma_E/10 .
} All other setup counts are unchanged, with the same projection slack. The quota, pairing and remaining path conclusions are precisely those used by Stage F. \(\square\)


\subsection{Degree Balance with a Larger Path Reservoir}\label{src:Thicker-path-stock-F}
This replaces the parameter restriction and the stochastic bounds of \emph{Preserve the Live Free Sets While Correcting the Discrepancy}, not the discrepancy table or exact counts of \hyperref[src:Crossing-F]{Crossing Corrections for Degree Balance} (CF). Keep the paired A--E procedure, the definitions of both sides and the active/full convention, and the same exact inputs to \hyperref[src:Paired-fibres]{Matching Triangles to Guest Requests}. The needed input tests are the same E index setup together with the two unrestricted \(J_1\) counts specified below. We make no claim of a separate bulk placement theorem.

Keep the paired \(\delta,\lambda,\sigma_0\) and define \FitDisplay{
 \Delta=.99\cdot10^{-40}\le\delta,\qquad
 d=\lambda_-\sigma_{0,-}=1.6\cdot10^{-90},\qquad
 \gamma_F=10^{-40}d.
} Use instead \FitDisplay{
 10^{-135}=\sigma_{1,-}\le \sigma=\sigma_1
            \le\sigma_{1,+}=2\cdot10^{-135},\qquad
 \mu=\gamma_E=10^{-277}.
} In particular \(\mu\le10^{-6}\sigma_{1,-}^2\). Take \(\gamma_D=10^{-26}\mu=10^{-303}\) and \(\Gamma=10^{-40}\gamma_D=10^{-343}\) for the earlier stages. No change to \(d,\gamma_F\) or the three/four-role endgame is needed. The statements below use \(N\ge10^{4900}\), which more than pays (F1) and every tail displayed here.

\subsubsection{\texorpdfstring{1. Two \(J_1\) censuses and the completion ratio}{1. Two J\_1 censuses and the completion ratio}}\label{src-local:Thicker-path-stock-F:two-j_1-censuses-and-the-completion-ratio}

In the actual input E state require, for every pair of distinct active labels \(x,y\), the upper bounds \FitDisplay{
 \#\{i\in J_1:x,y\text{ both initially free in }i\}\le2\sigma\Delta^2 N,
 \qquad
 \#\{i\in J_1:x\text{ an anchor and }y\text{ initially free in }i\}
                         \le4\sigma^2\Delta N.                   \qquad\text{(1)}
} These are the usual Quasi 6 and 8 forecasts, respectively, with the current free fraction \(\le1.02\Delta\), and original anchor fraction \(\le2\sigma\), allowing the errors stated below. If the labelled formulation of either quasi condition excludes mates, retain its unrestricted version for \(J_1\) \textbf{already at A--C}: ordinary A2 gives its two-free count, and A4 gives its anchor-plus-one free count, including for two eventual mates. Raw slot protections on \(J_1\) were not paired. As with the old tests, B and the whole paired-entrance C edit caps change at most \(O(\sqrt N)\) membership incidences per fixed label in these rows, so their positive predictions are unchanged within the allotted relative errors. D and E use no new sites of \(J_1\). Thus (1) is not inferred from colour tests which exclude mate pairs. Use the two-free lower test similarly when selecting correction guests. The needed fixed-guest common-neighbour counts with at most two fixed distinct labels and a free side test are supplied by E Quasi 1 (Definition 28 in \href{https://arxiv.org/html/2106.11720v3\#S6.SS4}{the source}, as used in CF). They apply whether or not those two fixed labels have the same index.

For any specified guest and side, let \(W_i\) be the theoretical initial size of its free set on that side: half the active-order free count. Thus \(W_i\ge.49\Delta N\). For two sides use \(d_{ab}\) for the input E density parameter, \(d_{ab}\ge2d\) and \(\Delta(H_E)\le40dN\) as in CF. Crucially, keep the \textbf{actual same} \(W_i\) and side density parameter products in both the upper and lower counts for a path. A candidate set with \(j\le2\) specified neighbours has initial count \((1\pm10^{-6})W_i\prod_{e=1}^j d_{a b_e}\), by E's quasirandomness (including the negligible active normalization). Use the three original \emph{Preserve the Live Free Sets While Correcting the Discrepancy} stops, unchanged. Before entering a path the prior occupied positions remove at most \(.10\) of each such initial set by stop 2. The prior edge uses at its at most two neighbours remove at most \(.08\) in total by stop 3. At most twelve further sites are excluded within this path. Thus the lower count used in enumerating legal completions is at least \(.819 W_i\prod_{e=1}^j d_{a b_e}\); the upper bound is \(1.001 W_i\prod_{e=1}^j d_{a b_e}\). The least of these reference sets is \(>d^2\Delta N\), so the finite subtraction is harmless.

Sample the whole path uniformly from its legal completions. For a compatible specification of \(h=1\) or \(2\) free positions, let \(q\) count its edges whose two positions are now fixed. In the denominator count all completions successively; in the numerator apply the initial upper bounds, omitting deletions, with the specified extra positions already fixed. Each edge except a fixed--fixed edge is checked once. The side counts for all other free positions and the density parameters for all other edges cancel. Since there are at most ten free positions and \((1.001/.819)^{10}<8\), \FitDisplay{
 \Pr(\text{the specification}\mid\text{past and fixed positions})
       \le 8\prod_{\text{newly fixed sites}} W_i^{-1}
                   \prod_{\text{now fixed edges}}d_{a b}^{-1}.     \qquad\text{(2)}
} There is no fixed--fixed edge before making the extra specification by CF's gaps. This gives at most \(9/(\Delta d N)\) for \(h=1\) (since \(q\le1\)), and, for \(h=2,q=1,2,3\), at most respectively \(17/(\Delta^2 d N^2)\), \(9/(\Delta^2 d^2 N^2)\) and \(5/(\Delta^2 d^3 N^2)\). No factor of \(d^{-1}\) was lost for every unspecified adjacency.

\subsubsection{2. Discrepancy selection and local stops}\label{src-local:Thicker-path-stock-F:discrepancy-selection-and-local-stops}

Use CF's deterministic discrepancy-pair rule and its first correction row only, keeping \(r=100\mu d\), at most \(rN^2\) corrections and at most \(rN\) correction prescriptions at any label. For a correction, discard guests with fewer than \(\sigma N/12\) crossing paths remaining. Initially they all have at least \(\sigma N/6\) crossing paths, by Quasi 2 and the post-C count. Thus at most \(12rN/\sigma\) guests are discarded for exhaustion. Before either correction stop the number of guests lost from the original \(\Delta^2\sigma N/2\) that allow the two discrepancy sites is at most \(2(.01\Delta^2\sigma+r)N+12rN/\sigma\). At least \(.3\Delta^2\sigma N\) therefore remain: \(r/(\Delta^2\sigma)\) and \(12r/(\Delta^2\sigma^2)\) are tiny. Choose a guest uniformly among them, then a crossing path uniformly among its remaining choices, and finally its legal completion as above. One individual eligible crossing path then has selection probability at most \(40/(\Delta^2\sigma^2N^2)\) before the guest/path choice. During the ordinary phase keep the original fixed order. All combinatorial discrepancy updates are unchanged.

By (2), the sum of conditional hit probabilities at any fixed site in the free correction positions is at most \(90rN/(\Delta d)=9000\mu N/\Delta\), below \(10^{-8}\Delta^2\sigma N\). This pays stop 1 by the same chord. For a fixed guest and initial set \(Y\), the prescribed part of stop 2 has conditional probability sum at most \(4r|Y|/(\Delta^2\sigma)<10^{-5}|Y|\), even with the stricter exhaustion rule. For the free part, the sum of path-hit probabilities is at most \FitDisplay{
           90\sigma |Y|/(\Delta d)<.00114 |Y|.
} The threshold is at least \(.005|Y|\) hits because one path uses at most ten free sites there, so its failure exponent is at least \((.005-(\mathrm e-1).00114)|Y|>.003|Y|\). All conditional estimates include the first crossing path and use zero increments after a crossing.

\subsubsection{3. Physical losses and preservation of the tests}\label{src-local:Thicker-path-stock-F:physical-losses-and-preservation-of-the-tests}

Fix a physical edge \(xy\) of the initial \(H_E\). For the next three cases take conditional probabilities immediately before the free completion, with the path and its fixed sites known. The bounds for their sums are pathwise on any entered history. Count the at most eleven edge positions and two orders, enlarging choices whenever useful.

\begin{itemize}
\tightlist
\item
  If one endpoint is fixed and the other free, the fixed endpoint was an anchor in a row with the other site initially free on at most \(4\sigma^2\Delta N\) paths by (1). Alternatively it was a discrepancy site on at most \(rN\) paths. Use the one-position bound of (2). The total is at most \(792\sigma^2/d+19800\mu/\Delta\).
\item
  For two free positions with \(q=1\), only rows initially free at both sites can contribute. By (1) they carry at most \(2\sigma^2\Delta^2 N^2\) paths. Use the \(17/(\Delta^2dN^2)\) bound and obtain at most \(748\sigma^2/d\).
\item
  For \(q=2\), the additional fixed neighbour, an anchor or discrepancy site, lies in one of the two initial physical neighbourhoods. Each has at most \(40dN\) possibilities. For a fixed anchor use (1) with the other free label; for a fixed discrepancy site use \(rN\). Allow two choices of which free position has that neighbour. The total is at most \(63360\sigma^2/(\Delta d)+1.584\cdot10^6\mu/\Delta^2\).
\end{itemize}

Together these are \(<2\cdot10^{-135}\) for each original edge.

For \(q=3\) use a \textbf{separate} indicator and condition before the correction's guest and path selection, not after it. The event can occur only in the unique length-three gap in CF's crossing correction row. One of its two fixed ends is the chosen discrepancy site \(u\), and the other is the ending anchor. For either order there are at most \(40d r N^2\) entered corrections with \(u\) in the needed initial neighbourhood (use the deterministic prescription cap). Given this discrepancy pair, the selected crossing path must have its ending anchor in the other neighbourhood and its row initially free at a specified one of \(x,y\). By (1) this holds for at most \(160 d\sigma^2\Delta N^2\) candidate paths, so its conditional probability is at most \(6400d/\Delta\) by §2. The subsequent complete selection costs at most \(5/(\Delta^2 d^3N^2)\). Thus with both orders its predictable sum is at most \(2.56\cdot10^8\mu/\Delta^3<10^{-148}\). This multiplies only sequential conditional upper bounds, not probabilities for two endpoints of an accepted path.

For a fixed \(x,Y\) test sum the appropriate bounds over \(y\in Y\). For the first three cases the unit path indicator has predictable sum \(<2\cdot10^{-135}|Y|\) with the post-selection filtration. For the last it is \(<10^{-148}|Y|\) with the pre-selection filtration. Both are stopped processes including a possible crossing path; in the first set of tests the intermediate choices give zero increments. For the \(J_0\) and final graph tests of CF, apply the chord separately with threshold \(\gamma_F |Y|/(200L)\), \(L=4\), per process, giving failure at most \(\exp(-\gamma_F |Y|/(400L))\) each. On success the combined threshold is exactly the old \(\gamma_F|Y|/(100L)\); each path hit may cost two edges as before. This pays the same polynomial union using (F1). For stop 3 the same two processes at \(.01|Y|\) each pay its union with much larger slack. Both unions also pay the local stops in §2 since their sets have size at least \(d^2\Delta N\) and the first correction cap is linear. Thus a single complete realization avoids every stop and preserves the same tests. The target change due to removal of the \(J_1\) stock is negligible since \(11L\sigma^2/(d/2)\ll\gamma_F/100\). Every original quota, parity and degree identity passes to G unchanged. \(\square\)


\section{Finite-window and large-order estimates}
\noindent The estimates below are conditional on their inherited
hypotheses. The first calibration is used in the finite window; the
bridge-promotion calibration is used for the unbounded range. Earlier
calibrations are retained for their specific estimates, not imposed
as additional orders. See Section~\ref{sec:effective} for the two
ranges of the main argument.

\subsection{Finite-Window Calibration by Spectral Correction}\label{src:Lower56}
For the \hyperref[src:Lower15]{full input}, the proposed cutoff, conditional on the inherited core and probabilistic hypotheses, is \FitDisplay{
                       \boxed{n\ge10^{2498}}.
} Use \(N=2n+1,\ m=N-1\); for \(N>10^{8100}\) use \CalRef{55}. In the remaining range take \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad U^{11.15}=10^{2497.6}<N\le10^{8100},
 \quad v=\log N<\min(U^{.020},N^{.0016}),\\
 T=U^{-4.39}N/v,\qquad
 \eta=U^{-2.42},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-538.08},\\
 K=\lceil100/\eta\rceil<U^{2.429},\quad B=2K+2<U^{2.431},
 \quad X=8.5\cdot10^{41},\quad
 Y_P=Y=10^{85},\quad Y_S=10^{46}.
 \end{gathered}
} Use the stocks, split, prescriptions, original witness and paired-address rules of \CalRef{55} except as changed below. Use the displayed log bound, not \(N^{.0015}\). The main change is to the \emph{ordinary} matching; the signed correction is calculated from the actual active weights at each step.

\subsubsection{1. Active hubs and the true trial counts}\label{src-local:Lower56:active-hubs-and-the-true-trial-counts}

Use \hyperref[src:Own-size]{Effective Trial Counts at Hubs} (OS) and \hyperref[src:Height-1115]{Pressure and Parity at Height 11.15} (H). Keep every original \(B(v)>T\) mark, parity parent, hull and paired exit. Activate a marked hub for the pin law only at \(\ge .99T/K\) neighbors off the original hull. All its hull neighbors are still old if it is inactive. The non-old offshoot mass there is below \(.99T\), and its degree is below \(q_0+.99T/K<T\), \(q_0=3N/T\). Use the nonhub averages, not a new exceptional charge. An active hub has \(w_j\ge .99T/K-2>2N/D\) true free pins. Do not subtract \(q_0\) from \(T/K\). Both thresholds \(T,eT\) exceed \(8K\). Recompute the proportional P cut on the resulting true nonpin count after this global hull and the free pins. Keep the ideal A/B pairing before omissions, the exceptional guest convention, the true step-normalized legal laws and the earlier/frozen prescriptions of \CalRef{55}.

Keep the same P prices \(a=10^{-437},a_0=10^{-477}\): the raw edge, normal and raw slot rates are \(p-2ar,r-p+ar,u_i+a\) at the true \(r\ge .49 S,\ S\ge10^{-39}\). The supplemental uniforms give \(Q\subset Q^+\), with each law independent across physical addresses and both rates in \([p-2a,p+4a]\). Prelist both on all required supports, including future mates. P directs still use real normal addresses. Remove every consumed address from future use and the true hole tests: it is already paid. Keep the separate raw backup and secondary prices on P. On S use three genuine auxiliary offers of probability \(1/Y_S\); \(3/Y_S<10^{-44}\). Keep the S terminal tests on the original protection, not a false same-address independence.

Take \FitDisplay{
 D=U^{6.829}v,\quad D'=U^5v,\quad
 V_b=10U^{.2}q_0,\quad V=U^{6.846}v,\quad R_h=U^{5.94}v .
} Use the true inverse count \(d_j=N/w_j\) in OS (1), provisional factor \(\max(1,d_j/D')\) only before the final thinning, and the full score. The two individual count deviations are \(U^{-3.123}\sqrt{a_j},U^{-3.111}\sqrt{b_j}\), in the notation of OS. The last count uses the independent thinnings at distinct candidate addresses. The genuine weighted surplus sums give at most \(20U^{-3.11}N\) unused winners. In the last mixed comparisons retain the one-hub square test with the \textbf{single} physical indicator, and on an incoming child use \(2Tw_j\) for the count in that hub. The priced count comparisons in OS \S3 (with the actual physical indicator and incoming count) give \FitDisplay{
 \rho_0=U^{-2.07},\quad \rho_D=U^{-2.015},\quad
 \rho_E=U^{-1.994}\text{ on P},\quad
 \rho_{E,\mathrm{aux}}=U^{-1.83}.
} For the separate scaled and weak comparisons use OS \S4 with the actual raw and postpilot roles. Apply the weighted old partner test of OS §5 before redrawing any such endpoint, in both chronological directions; the bound \(U^{-2.10}\) in OS (3) already includes the direct tag. Keep \(W/N<U^{-3.427},\ C_*/N<U^{-3.40}\) and \(\Delta_0=U^{-2.27},\Delta_p=U^{-2.23}\) on the tested terms. These are preliminary prices; the adaptive losses involving the shared direct addresses are separate.

\subsubsection{2. The actual pressures}\label{src-local:Lower56:the-actual-pressures}

Use H §2 and \hyperref[src:Shared-direct]{Direct Edges from the Shared Ordinary Colour} (SD). The unweighted link and two exceptional classes are tested before restoring the optional slots. Include \(\max(1,1/O_g)\) on the permitted support in the preliminary positive lists. Use the actual \(2D/N\) point bound on the supplementary postpilot group, separately from the deterministic \(U^{9.20}\) cohub group. Prelist the genuine unary tests of the \(3V_b+3\) groups at \(U^{-2.20}N\); the bound on that small family is not used on a larger one. By H the two compensators in SD (2) sum to at most \((3\cdot10^6+60)\zeta N\) before the small costs. Thus take \(W_{\rm loc}=10^7\zeta\) in the local loss, using the actual chord. This both preserves the legal step denominators and pays the stronger final tolerance. For SD (6) use the weighted \(10^4 S\) total and the actual \(100/S\) on the next prescribed edge. The two orders together, (7) and the small classes fit \(10^{19}\zeta/S^2\). After the other shared-address charges, \(D_{\rm sh}<3\cdot10^{-441}\) \textbf{on the restored scale}.

Use H §3 with divided grouped lists at \(U^{-3.935}\), not the weaker absolute geometric estimate in their place. For P the post-LS list with two prescribed positions uses \(F(z\mid y)\bar E(y,z)\le100/S<X\) on the subsequent nonfirst edge by \hyperref[src:Balanced-interior]{Balanced Interior Corrections} (BI); this saves one \(X\), giving total release \(U^{1.89}\). At the actual first site keep its own exterior; on S the grouped release fits \(U^{2.10}\). Apply the link calculation at \(U^{.94}\), the multiplied fixed-ball costs and the weaker free-pin comparison separately, giving the needed \(\eta/100\). Use H's \(10^6\rho_D,10^6\rho_E\) total orientation allowances and its \(\Delta\) estimate on the prescribed sites; a prescribed initial root is treated relatively. Thus \(L_P<U^{-2.044}\). At \(\omega_b=U^{-2.15}\) and \(h_*=1.985\) the centered gains are \(.09,.044\); only the final fully priced hit uses \(10^4 U^{-h_*}\) directly. The restored P sum \textbf{including} \(D_{\rm sh}\) is below \(8\cdot10^{-441}<a/1000\).

On P this keeps the uniform deficit below \(10^{-433}\) and the integrated allowance at \(2U^{-3.10}+10^5X^3 V/N<U^{-3.085}\). The separate omission count \(100(V+C_*+W+|Z|+1)\) and the unused winners each fit \(U^{-3.085}N/16\). On S charge \(X^4\) separately now that \(Y_S<X^2\). The positive individual and signed aggregate arguments give structural, released and measured bounds \(10^{-365},10^{-359},10^{-410}\), respectively; no signed individual physical lower is required on S.

\subsubsection{3. Project the ordinary fluctuations}\label{src-local:Lower56:project-the-ordinary-fluctuations}

Replace the ordinary mark rounds by \hyperref[src:Orthogonal-clock]{Spectral Correction of the Ordinary Matching} (OC), \hyperref[src:Projected-lists]{List Estimates for the Spectrally Corrected Matching} (PL) and \hyperref[src:Single-event-tests]{Signed Tests under Single-Event Sampling} (ST). Use the same actual initial assignments, support-deletion tests and genuine legal backup process as in \CalRef{55}. Write \FitDisplay{
 (b,l,c,\nu_0,d)=
 \begin{cases}
 (4.008,8.50,1.980,1.965,1.935)&\mathrm{P},\\
 (3.848,8.30,1.900,1.885,1.855)&\mathrm{S}.
 \end{cases}
} Set \(b_H=U^{-b}/v,\ b_L=U^{-l}/v,\ \tau=N^{-6}\), \(J=\lceil c\log U/\tau\rceil<N^7\), \(s_j=1-\tau(1+U^{-c}S_j^{-.82})\), \(S_0=1,\ S_{j+1}=s_j S_j\). Use the actual \(2X^2\) step price and admissible-slot secondary sums. The initial light bounds are \(U^{2.622}/N,U^{2.818}/N\), with BI's \(K_iG_i\le4K\) on P, and \(100X<K\). Keep the weighted deletion with floor \(U^{-1.96}\); the unit influence now fits \(U^{.50}b_H/S_j\), not a constant times \(b_H/S_j\).

The old comparison \(B^2 b_L\le b_H\) is \textbf{not} used. On entry take the current incidence second moment \(C=\sum w_f a_f a_f^{\mathsf T}\), and its spectral projection \(P_j\) at \(\Lambda=U^{1.80}S_j^{-.32}\). Each tick selects at most one assignment or one empty retirement, with the remaining probability assigned to no event. Accept an assignment outcome. Use exactly OC (2) on the surviving assignments, including its no-event compensator; in particular the signed relative increment \(a_f^{\mathsf T}P_j a_g\) applies only on disjoint assignment outcomes. This neither changes the label of an accepted assignment nor introduces a new proposal outside the support. OC (3) holds also when the test ignores the loss of some of its tokens. The leading unit fluctuation on the outside vector \(z\) is now \(-a_g^{\mathsf T}(I-P_j)z\). The overlap, focal-coordinate and disjointness errors in OC §4 all fit the resulting variance \(450b_H S_k^{-1.57}\) through tick \(k\), with \(b-2c=.048\). This includes the genuine secondary subset units, and the designated-only units with their actual \(q_y=b_y+10^{-43}\) normalization, not a classification recomputed at retirement.

Use PL on the \textbf{updated} weights with actual pair bounds \(b_H/S_j,b_L/S_j^{5/4}\). Keep all low status lists through length 99, exceptional triples at \(.15\) and the other exponents \(.1875(a'-2)+.219(d'-1)\) in PL notation. The two exceptional extensions add no ordinary name when entered from a light pair; the growth of that pair's normalized ceiling saves \(S_j^{1/4}\). The first four low variance gains are \(>.120,.109,.186,.170\) respectively. Use the moving induced lists above 99, with transition exponent below \(-1.48\) and discounted variance \(<U^{-.80}/t\). Keep the first failed step in the stopped estimates, including the union over the \(N^7\) possible endpoints.

By ST §1 use \(100\tau BM\) per tick on supported token tests of total weight \(M\). There is no lower bound on \(\tau M/B\). This gives the actual signed and missed tolerances \(\nu=U^{-\nu_0}\) and, with H §4, the receiver cap \(2U^{-d}N\) using \(N^{.52}\) in place of \(N^{.53}\). On P keep the actual bare and masked one-hole lists, and the two-hole lists. The light covariance is at most \(\tau b_L/S_j^{5/4}+4\tau^2\). With the separate integrated and omitted exceptions above, the one-hole upper is \(10^{-432}m'+10^{-683}N\) on a list of size \(m'\); the two-hole and deterministic omission bounds are each \(10^{-683}N\). For the assignment multiplicity use ST §3: survival of \(k\) distinct required atom tokens on a tick without a prescribed draw costs at most \(s_j^k\), not by independence. The missing survival factors on prescribed ticks cost at most \(1.01\) in all. Thus \(\Pi<U^{2.22}\).

\subsubsection{4. Real spending and the exact suffix}\label{src-local:Lower56:real-spending-and-the-exact-suffix}

Apply \hyperref[src:Ticks-path-1115]{Marked-Path Transfer at Height 11.15} (TP) to the same ordinary process. The test of a current class mass is \textbf{not} just a retirement test. Use ST §2, with conditional variance \(128\tau B^2 H_j\) on class mass \(H_j\), including the disjoint correction and its compensator. For each reference side put \(b'=p^h u\), \(B_*=\Gamma p b'/10^3\) with the actual distinct physical companions and merged raw slots. The qualified initial mass is below \(10^{-451} b'N\); even at \(B_*N/100\) the centered exponents for the active and active-plus-accepted tests exceed \(10^{30}\). Thus actual accepted secondary uses cost below \(B_*N/20\). Add H §4's four true repair chords and its separate auxiliary charges. In particular, the earlier-secondary conflict uses the \textbf{parent} trial, at normalized cost \(192XY^2\zeta/N\), not a charge for every prospective link. The four ordinary compensators per \(b'N\) are below \(1.2\cdot10^{-432}\) against \(B_*/b'\ge1.12\cdot10^{-430}\). With the skeleton this gives the actual per-factor loss below \(B_*N\).

For A4 use H §4's own fractional errors \(10^{-493},10^{-709}\) and the separate shared-address column errors \(10^{-524},10^{-666}\). In TP retain \(\sum S_j d_j^*<U^{-3.12}\), not merely the loose sum without \(S_j\). The two acceptance and repair budgets are each \(10^{-521}N\) on the large groups and \(10^{-660}N\) on \(J_1\). For A3 keep both raw predictions on their true supports, including eventual mates. Use the frozen active designation credits and actual outcomes on retirement. New endpoints cost at most \(4\cdot10^{-480}N\), and each actual raw comparison with its own fractional forecast costs at most \(5\cdot10^{-480}N\). The extra shared-address row cost is below \(10^{-483}\), the rate shift at most \(4ah_i\le1.6\cdot10^{-478}\).

Prelist the fixed secondary subset tests and the actual \(\sum_y G_i(y)C_x(y)\le2N\) probe where \(x\) is not preplaced in the row. The initial product of the secondary and designation credits is below \(10^{-493}N\). The backward secondary payment times the designation credit gives an actual accepted loss below \(10^{-483}N\) on that marked row. The \(10^{-486}N\) earlier nonsecondary allowance is separate; it is \textbf{not} used on all accepted secondary uses. Apply the genuine earlier-contact and translated offset tests of TP §2. The two actual A3 losses against \(Q^+\) and \(Q\) are below \(10^{-474}N\) and \(10^{-473}N\) respectively. The relative shift remains below \(5.4\cdot10^{-351}\), with the qualified trim paying \(20a/\delta_-\) and separate rounding as in \CalRef{55}.

H §1 verifies all six (DE) comparisons with \(P_0,P_1\le2U^2\), the old-parent threshold \(U^{-2.01}N\), \(P_0E_{\rm edit}/N<U^{-2.28}\) and \(10^4(R_q+2)/\delta_-<N^{.64}\). In particular delayed edits fit \(N^{.65}\). Now use \hyperref[src:Path-2340-AF]{Outer Path Completion with Order-Four Supports} and \hyperref[src:Actual-projection-G-2240]{Actual Two-Mask Projection for Final Completion}: \(m>10^{2340}, K<U^{2.789}, \Pi<U^{2.37}\). Keep the \(10^{-1030}N\) independent and qualified-order deviations distinct, the actual path supports, the reserved repair law and the terminal projection and fibre counts. The categorical matching rule did not change the path or witness matchings. The C and S order comparisons \(10^{1800},10^{2400}\) also fit numerically. The required inputs and the separate \CalRef{34} tail are recorded in Section~\ref{sec:numerical-assembly}. \(\square\)


\subsection{Shared direct-edge calibration}\label{src:Lower55}
For the \hyperref[src:Lower15]{full input} a sufficient condition is \FitDisplay{
                        \boxed{n\ge10^{2599}}.
} Use \(N=2n+1,\ m=N-1\); above \(N=10^{8100}\) use \CalRef{54}. In the remaining range set \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{11.60}=10^{2598.4}<N\le10^{8100},
 \qquad v=\log N<\min(U^{.020},N^{.0015}),\\
 T=U^{-4.40}N/v,\qquad \eta=U^{-2.43},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-540.32},\\
 K=\lceil100/\eta\rceil<U^{2.439},\qquad B=2K+2<U^{2.441},
 \quad X=8.5\cdot10^{41},\quad Y=10^{85}.
\end{gathered}
} Use \CalRef{54}'s stock, branches, immutable witnesses, pairing, preliminary upper masks, quotas and order with the following changes. All finite checks here use the new log bound, not \(v<N^{.0014}\).

\subsubsection{1. Common setup and the changed direct law}\label{src-local:Lower55:common-setup-and-the-changed-direct-law}

Use \emph{Direct Links Using Ordinary Edges} (ND) and \hyperref[src:Height-116]{\emph{Pressure and Receiver Estimates at Height 11.60}} (H116). Keep the \(T,eT\) thresholds with the original hub rule and short bridges. On P keep the proportional interior cuts of \hyperref[src:Balanced-interior]{Balanced Interior Corrections} after the global hull and free pins, and its complete-ideal joint pairing and tilt before omissions as in \CalRef{54}. Here \(100X<K\) and \(K_iG_i(y)\le4K\). On S retain the alternating law and the separate raw direct color. In both branches retain the genuine step-normalized legal main law, the uniform last transitions, the same earlier bans and the distinct-address corrections. No conditional-on-success marginals are substituted.

On P put \(a=10^{-437},a_0=10^{-477}\). For the true target \(.49S\le r\le1,\ S\ge10^{-39}\), take raw \(p-2ar\), normal \(r-p+ar\) and slot rates \(u_i+a\) as in \CalRef{54}. Use the supplemental uniforms at \(4a\) to give \(Q\subset Q^+\), each separately independent across physical addresses with rates in \([p-2a,p+4a]\). Prelist both raw laws including the eventual mate tests. Retain the old raw secondary and backup colors but do \textbf{not} use the old raw direct color on P. Use the actual normal offer \(E\) on a direct edge. Once paid it is unavailable to all later roles, including ordinary assignments. It is already covered and is not a vacant normal token. The removal from other forecasts requires the following additional estimates.

In ND §§1--3 take \FitDisplay{
 D=U^{6.849}v,\quad D'=U^{-1.674}D,\quad
 V_b=U^{4.65}N^{.0032},\quad V=U^{6.87}v,\quad R_h=U^{6.02}v.
} Use the provisional intensities and full overlap score before final thinning; only then charge the true \(D\). The three true pin surpluses are \(U^{-2.24},U^{-2.82},U^{-3.11}\), at the fixed cuts \(NU^{-5.525},NU^{-4.93}\). Use the two restricted mass caps \(U^{-.89},U^{-.30}\) to get \(20U^{-3.11}N\) unused winners. On P a genuine pin followed by a direct edge has only one earlier link at the new anchor. Use the \(Q_p\) comparison and its additional drift in one direction, the \(Q_1\) exclusion and its counted weight in the other. Charge \(U^{-2.52}\) before the two frozen slots in the weak two-site comparison; do not substitute the strong grouped tolerance on that pair. Use the supplementary two-slot and center tests of ND §3, including the weighted cohub exception, the actual postpilot \(2D/N\) estimate rather than a future-dependent prelist, and \(\sum_y G_i(y)C_x(y)\le2N\) for an eligible nonhub \(x\). The bad families cost at most \(U^{-2.75}N\) in size and the fixed unary error is \(U^{-2.20}N\).

\subsubsection{2. Pay for the shared addresses in chronological order}\label{src-local:Lower55:pay-for-the-shared-addresses-in-chronological-order}

Use \hyperref[src:Shared-direct]{Direct Edges from the Shared Ordinary Colour} (SD) on P, with the whole-guest exposure of \CalRef{54}. Use the unweighted link stop before its weighted versions. SD (2) bounds the sum on already played partners by \(10^8\zeta N\) against the indicated preliminary tags, and (3) controls occupations inside a guest. These bounds and the positive denominator estimates meet ND §4's actual step hypotheses: the extra loss in a local denominator is bounded by \(4X^2\zeta+10^{10}\zeta/S\), leaving it above \(1/2\); the one-connecting-factor comparison retains mass below two after the same division (the additional unscaled parent loss is bounded by SD (6) with \(L_a\le X\)). Subtract the ideal constant at earlier variable steps; apply the relative version at a prescribed root. Enforce distinctness, not equality, between distinct positions.

Include the positive prelist with \(\max(1,1/O_g)\) on the permitted support as well as \(1/O_g\) itself in ND §2; its first mean is at most three, still giving the upper ten. Use SD (5) on the true reciprocal primary weights before restoring the optional secondary and the frozen slots. For an internal prescription starting at an attached first position, pay (7) by the earlier and later exposures separately. Use the true primary marginal before taking a maximum on the meeting classes. There is no independence of a chosen primary and its final set of spent neighbors. The extra physical price of SD, including both orders and these small classes, is below \(10^{-441}\) \textbf{after} restoration. The separate marked costs are \(10^{-484}\) on rows and \(10^{-525},10^{-667}\) on columns.

Use H116 §§2--3 for the remaining prices. The basic, grouped and late tolerances are \(U^{-2.16},U^{-4.11},U^{-2.97}\). Use \(\rho_0=U^{-2.27}\), \(U^{-2.19},U^{-2.14}\) on the P and S direct lists, respectively, and \(U^{-2.055},U^{-1.99}\) on the priced P and auxiliary mixed lists. Use the actual weighted old one-direct trial, the \(U^{-4.42}\) reversal and \(3T|F_{\rm exc}|/N
<U^{-3.84}\) separately, the already multiplied fixed-ball terms, and \(\Delta_0=U^{-2.63},\Delta_p=U^{-2.48}\) for the tested parts of the step comparison. Then \(L_P<U^{-2.032}\). The centered gains are \(.08,.046\); only the final full-price hit uses \(10^4 U^{-1.989}\) directly, not a grouped comparison. The P price is below \(10^{-441}\) before SD, hence the total is below \(a/1000\). The signed uniform deficit fits \(10^{-433}\).

On S use the \textbf{upper} individual price and the signed aggregate incidence, not a signed individual physical lower. H116 bounds the unpriced and structural costs separately by \(10^{-360}\) and the measured cost by \(10^{-374}\), using \(2X^2Y/N\) at a secondary hit. The unweighted link and small-class comparison is below \(\eta/100\). On P retain the distinct integrated and omission bills: \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\), \(C_*/N<U^{-3.60}\), and \(100(V+C_*+W+|Z|+1)\) and the unused winners each fit \(U^{-3.085}N/16\). These last comparisons do not debit spent normal edges as holes.

\subsubsection{3. Matching, physical losses and marked tests}\label{src-local:Lower55:matching-physical-losses-and-marked-tests}

Use \hyperref[src:Expanding-light]{\emph{Light-Pair Expansion}} (EL), setting \FitDisplay{
 (b,l,c,\nu_0,d)=
 \begin{cases}
 (4.008,8.900,1.980,1.965,1.935)&\mathrm{P},\\
 (3.848,8.740,1.900,1.885,1.855)&\mathrm{S}.
 \end{cases}
} Use the true \(2X^2\) step price, the admissible-slot secondary sums and the two pre-deletion latest-name bounds \(U^{2.632}/N,U^{2.828}/N\). Take \(b_H=U^{-b}/v,\ b_L=U^{-l}/v,\lambda=U^{-7.9}\), \(J=\lceil c\log U/\lambda\rceil,\beta_j=U^{-c}S_j^{-.82}\), and heavy localization floor \(U^{-2.445}\). Only the normalized light-pair ceiling grows, to \(b_L S_j^{-1/4}\). Both exceptional triples retain all their ordinary names when a token is deleted, giving the \(S_j^{-3/4}\) entry price from light pairs. Keep all low status parts through length 99, then the moving induced ceilings. The three low gains are at least \(.218,.107,.254\) respectively. With \(B^2b_L/b_H<U^{-.010}\) the unit variance through \(k\) is at most \(450b_H/S_k^{5/4}\). This gives the actual signed and missed tolerance \(\nu=U^{-\nu_0}\), repair cap \(2U^{-d}N\), and \(\Pi<U^{2.22}\). On P retain bare and masked one-hole lists and the two-hole lists. The backward initial payment is below \(1.01\cdot10^{-433}\); the one-hole bound is \(10^{-432}m'+10^{-683}N\) on a list of size \(m'\), and the two-hole and deterministic omission bounds are each \(10^{-683}N\).

Apply \emph{Integrate the Excess Survival Against the Active Mass} (WE). On each actual reference side let \(b'=p^hu,\ B_*=\Gamma p b'/10^3\) for \(h\) physical companions and effective merged raw slot product \(u\), with \(\Gamma=10^{-343}\). The actual accepted secondary charge is below \(B_*N/20\). Use H116 §4 with the true backup receiver. In the conflicting earlier-center cases charge the ordinary parent's hit on its prescribed label, not every prospective link at that center. In particular the exceptional parent compensator divided by \(N\) is at most \(192XY^2\zeta/N\): the number of indicated links over all guests is at most \(6(h+1)\zeta N\), and each parent hit costs at most \(2XY^2/N\) before the orientation count. The four compensators per \(b'N\) are below \(1.2\cdot10^{-432}\), whereas \(B_*/b'\ge1.12\cdot10^{-430}\). With the separate auxiliary and skeleton prices this gives total raw loss below \(B_*N\) per factor. No unfiltered \(10^{-486}N\) estimate is applied to accepted secondary uses.

For A4 retain the original fractional errors of H116 §5 \(10^{-548},10^{-758}\) and the separate SD column costs. In WE keep \(S_j\) in the excess sum \(D_*<U^{-3.48}\) for the final drift. Acceptance and repair each cost at most \(10^{-521}N\) on the larger groups and \(10^{-660}N\) on \(J_1\). For A3 prelist both true raw predictions, including eventual mates. Use the frozen designation credit while active and the binary outcome on retirement, with \(q_y=b_y+10^{-43}\). The light covariance payment is now \(\lambda b_L/S_j^{5/4}+32\lambda^2\). New endpoints cost at most \(4\cdot10^{-480}N\); each true row differs from its own fractional prediction by at most \(5\cdot10^{-480}N\), with separate density shift at most \(4ah_iN\).

For the other direction prelist also the fixed ordinary unit subtests of \emph{Price Pre-repair Secondary Spend Only at Accepted Path Endpoints}. Their ignored-unit proof is the same EL estimate with nonnegative weights restricted to secondary proposals. Use the genuine \(G_i C_x\) upper from §1. The initial product of the classified sums costs at most \(48h_* (2X^2)\zeta N\), where \(h_*=4\cdot10^{-42}\). The backward secondary payment times the designation credit gives an accepted loss below \(10^{-483}N\) on the actual marked row. The separate earlier nonsecondary spend is below \(10^{-486}N\). Apply \hyperref[src:Height-116-path]{\emph{Marked-Path Transfer at Height 11.60}} (HP) §2 with the actual earlier-contact probes and offsets. In particular the earlier \(x\) mean \(2.91\cdot10^{-474}N\) is paid with threshold \(6\cdot10^{-474}N\). This gives the two actual losses against \(Q^+\) and \(Q\) below \(10^{-474}N\) and \(10^{-473}N\), respectively.

\subsubsection{4. Finite suffix}\label{src-local:Lower55:finite-suffix}

Use HP §§1,3 with the real density band above. The positive expectation shift is below \(5.4\cdot10^{-351}\) in relative terms. The qualified trim still pays \(20a/\delta_-\) and separate rounding. H116 §1 verifies (DE) with \(P_0,P_1\le2U^2\), \(H<U^{-2.30}N,\ P_0 E_{\rm edit}/N<U^{-2.70}\) and \(10^4(R_q+2)/\delta_-<N^{.63}\). In particular delayed edits fit \(N^{.67}\). Use \hyperref[src:Path-2530-AF]{Compatibility-Restricted Repair Edges for Stages A--F} and \hyperref[src:Tested-hub-G-2530]{Network Absorption with Capped Reuse}: \(m>10^{2530}, K<U^{4.131}\) and \(\Pi<U^{2.25}\). Keep the \(10^{-1030}N\) independent and qualified-order deviations distinct. The compatible-endpoint count in the reserved-path repairs and the actual hub-neighborhood tests in planting the network preserve the exact terminal budgets. The C and S heights \(10^{1800},10^{2400}\) also fit. This proves the common bound. \(\square\)


\subsection{\emph{Balanced Interior Corrections} calibration}\label{src:Lower54}
For the \hyperref[src:Lower15]{full input} a sufficient condition is \FitDisplay{
                        \boxed{n\ge10^{2756}}.
} Put \(N=2n+1,\ m=N-1\). If \(N>10^{8100}\) use \CalRef{53}. In the remaining range use \FitDisplay{
 \begin{gathered}
 U=10^{224},\qquad U^{12.30}=10^{2755.2}\le N\le10^{8100},
 \qquad v=\log N<\min(U^{.020},N^{.0014}),\\
 T=U^{-4.60}N/v,\qquad \eta=U^{-2.66},\quad
 e=\eta/1000,\quad \zeta=10^4\eta=10^{-591.84},\\
 K=\lceil100/\eta\rceil<U^{2.669},\quad B=2K+2<U^{2.671},
 \qquad X=8.5\cdot10^{41},\quad Y=10^{85}.
 \end{gathered}
} Keep \CalRef{53}'s actual stocks, quotas, paired reference sides, color and placement order, rejection tests, short bridges and preliminary upper masks, with the following replacements. In particular \(S\) in the price estimates is at least \(\theta=10^{-39}\), and \(\kappa=\theta/4\). Keep only the original mass thresholds \(T,eT>8K\) as in \CalRef{53}; no \(e^2T\) test is imposed.

\subsubsection{1. Deterministic choices and the physical rebate}\label{src-local:Lower54:deterministic-choices-and-the-physical-rebate}

On the P branch use \hyperref[src:Balanced-interior]{Balanced Interior Corrections} (BI) §1. Fix the original hull and free pins with global \(K\) first. For guest order less free pins \(m_i\) take \(K_i=\min(K,\max(100,\lceil3K m_i/N\rceil))\) for the remaining size cuts. The smaller cuts cost at most \(N/(3K)\) marks in such a guest; the original global mark budgets suffice. In particular \(K_iG_i(y)\le4K\) on the preliminary normal slot. There is no corresponding proportional reduction asserted in the number of new anchors.

Use the original tilt and exceptional conventions in the cases specified by BI, including the corrected low-child sign in \emph{First Shorter Scalar and Endpoint Transfer}. In the changed case strip the designated tips for the deterministic pairing. The first primary edge uses \(J'_g\), with child marginal \(L'\); use the transpose on its outgoing edges to leaves. Pair each other outgoing edge with one edge to a leaf below it, in its own disjoint subtree. The two joints \(A=2H-O\otimes R,\ B_{\rm law}=R\otimes O\) have the correct successive marginals with \(H\) between them. Count a pre-tilt \(\Theta\) parent with weight \(1/2\) in the tilt parameter \(e_L\), and restore the uniform last steps. Make all these choices before the raw draws. Apply \(\operatorname{sym}A+\operatorname{sym} B_{\rm law}=2H\) only on the \textbf{complete ideal sum} before any omissions. This gives the ideal \(r-p\) and the incidence columns; use the actual assigned kernels on every individual test. Retain the original alternation and exceptional rules on S.

On P use \emph{Relative Physical Reserve and the Split Scalar Handoff} (H123) §1: with \(a=10^{-441}\) and the fixed physical target \(r=r(y,z)\) use rebate \(ar\), raw probability \(p-2ar\), and normal probability \(r-p+ar\). Here \(.49S\le r\le1\) and \(1.12\cdot10^{-84}=p_-\le p\le2.112\cdot10^{-83}\). Retain the immutable half and the three disjoint auxiliary subcolors in the remaining raw supply, and the paired slot offers \(u_i+a\). In the restricted comparison use \(a_0=10^{-481}\le ar\). After omitting the listed exceptions the vacancy is at most \(r+a_0\), so the conditional nonnormal mass on an unprotected vacant site is at most \(4a\). Use the independent supplemental uniforms at that threshold to couple \(Q\subset Q^+\). Each graph separately has independent physical bits with rates in \([p-2a,p+4a]\). Prelist both sets of genuine marked comparisons; do not assume independence of the selected endpoints. The positive headroom \textbf{after} multiplication by the common reciprocal is at least \(a\).

\subsubsection{2. Actual geometry, adaptive terms and pressure}\label{src-local:Lower54:actual-geometry-adaptive-terms-and-pressure}

Use \emph{Stepwise Normalization of Legal Placements} (CS) with the H123 prices. Set \FitDisplay{
 \begin{gathered}
 q_0=3N/T,\quad D=U^{7.279}v,\quad D'=U^{-1.30}D,\quad
 V_b=U^{4.85}N^{.003},\quad V=U^{7.30}v,\quad R_h=U^{6.60}v.
 \end{gathered}
} Use \(D'\) only in the temporary experiment with the full overlap score, thinning independently to the true intensity before the last colors. At the cutoff \(NU^{-5.59}\) the true small and large surpluses are \(U^{-2.36},U^{-3.11}\). The incoming prediction includes the deterministic common physical price and leaves the eligibility indicator outside. Keep the actual \(D\) at that final step. This gives \(W/N\le U^{-3.42886},\,A_p D'/N\le U^{-2.77886}\) and \FitDisplay{
 (\rho_{0,s},\rho_{0,l},\rho_D,\rho_E)=
       (U^{-2.385},U^{-3.13},U^{-2.275},U^{-2.15}).
}

Use the main-atom law of CS §4. Normalize at each actual legal step with the original history; no future prescription enters that denominator. An earlier equality check between different vertices means \textbf{enforce distinctness}. In evaluating a fixed single or adjacent prescription impose that restriction at the earlier end. At a variable parent put the connecting edge and scaled transition in its numerator, using \(S/10\) on the ordinary P density and unit scaling on a uniform marked last density. A prescribed initial root with fixed source keeps its actual fixed factor outside its relative estimate. At most two prescribed denominators cost a relative error. Elsewhere the prelisted continuations normalized by oscillation telescope on the ancestor chain: the common overlap \(10^{-90}\) bounds the sum of regular oscillations by \(10^{90}\), not \(K\). Thus take scaled error \(8(\Delta_0+\Delta_p)\) with \(\Delta_0=U^{-2.85},\ \Delta_p=U^{-2.50}\). The averaged uniform tip costs at most \(2G_i(y)/N\). Before support deletion the all-order upper is \(2(2X^2/N)^t\), with a further \(Y\) only at a prescribed secondary. On S this uses the same low-child forward and reverse bounds on actual interior steps. The backup law is unchanged.

Apply \emph{Charge Paid Direct Addresses in Chronological Order} (DA) in whole-guest order for new anchors. Prelist its shadow, direct and prospective weights, including the two-shadow and direct products with CS §3's actual distinct-address guards. Prelist the restricted unary tests at \(U^{-2.25}N\) on \textbf{deterministic} families of size at most \(1+q_0V_b+10V_b+10<U^{9.60}\); include the normalized meeting and link weights. For the supplementary \textbf{postpilot} guard of degree \(U^{1.88}N^{.0003}\) instead use the conditional \(2D/N\) bound. This costs at most \(20DU^{1.88}N^{.0003}<U^{-2.25}N\) on basic groups and \(10\eta DU^{1.88}N^{.0003}\) on links. The combined bad fraction is below \(U^{-2.75}\). This is not a retrospective choice of initial predictors. DA's chronological charges and BI's propagated \(2000/S^2\) estimate give the P structural cost \(10^{16}XY\zeta+10^7(X^3+XY)\zeta
<2\cdot10^{-448}\) on either sign.

Use H123 §§2--3 with \(\omega_g=U^{-4.36},\omega_b=U^{-2.27}\). The regrouped first-child term uses the shadow \(U_i(y)\) and normal \(G_i(z)\) with the actual \(m_i\) weights; the old reversal uses the actual incidence before summing over a selected ball. Retain respectively \(U^{-4.64}\) on that reversal, \(U^{-4}\) on the already multiplied fixed-ball term, \(U^{-3.22}\) on the late comparison and \(U^{-3.49},U^{-2.83}\) on meetings and (T2). Keep the separate exceptional ideal charge with the actual count \(4|F_{\rm exc}|/\kappa\). Then \(L_P<U^{-2.059}\); the two centered gains are \(.06,.084\), the latter with the full \(10X^2 T\) jump at exponent \(2.07\). The restored P cost is below \(10^{-448}\) before adding the structural bill, hence together below \(a/1000\). The signed comparison including headroom gives \(Q_{\rm def}=10^{-433}\). The unpriced cost is below \(10^{-359}\), the S structural and measured costs below \(10^{-369},10^{-383}\) respectively, and the separate link-only cost below \(\eta/100\).

As in \CalRef{53} do not discard all cohub pairs. Use the real missing intensities with cutoff \(a_0/2\) off the frozen low square. By CS §5 and H123 the integrated comparison \(2U^{-3.10}+10^5X^3V/N\) is below \(U^{-3.085}\); \(C_*/N<U^{-3.38}\), and the deterministic omissions \(100(V+C_*+W+|Z|+1)\) and unused winners \(20U^{-3.11}N\) each fit \(U^{-3.085}N/16\).

\subsubsection{3. Different rates and both marked comparisons}\label{src-local:Lower54:different-rates-and-both-marked-comparisons}

Use \emph{Separate the Allowed Credit Deviation from the Proposal Rate} (SR), setting \FitDisplay{
 (b,l,c,\nu_0,d)=
 \begin{cases}
 (4.048,9.409,2,1.985,1.955)&\text{on P},\\
 (3.850,9.210,1.90,1.885,1.855)&\text{on S}.
 \end{cases}
} Use \(b_H=U^{-b}/v,\ b_L=U^{-l}/v,\lambda=U^{-7.9}\), \(J=\lceil c\log U/\lambda\rceil,\beta_j=U^{-c}S_j^{-.82}\). The pre-deletion light starts are \(U^{2.862}/N\) by BI on P and \(U^{3.058}/N\) on S. Keep the localized heavy floor \(U^{-2.68}\), all status lists through length 99, and the moving induced high ceilings. The two low gains after survival and actual rank are \(.125,.090\), and \(B^2 b_L/b_H<U^{-.018}\). With \(S_J^{-1}<U^{c+.001}\) this gives the true signed and missed tolerance \(\nu=U^{-\nu_0}\), repair cap \(2U^{-d}N\) and \(\Pi<U^{2.22}\). On P the two \(2U^{-3.085}N\) hypotheses hold by §2. Retain masked as well as bare physical tests. The backward initial payment is below \(1.01\cdot10^{-433}\); on each qualified support of size \(m'\) the one-hole upper is \(10^{-432}m'+10^{-683}N\). The two-hole upper and the separate omitted-degree bound are each \(10^{-683}N\).

Apply \emph{Actual Marked Upper and Secondary Tests with Split Rates} (TR) on P. For \(h\) other physical addresses and effective merged mask product \(u\), let \(b'=p^hu,\ B_*=\Gamma p^{h+1}u/10^3\) with \(\Gamma=10^{-343}\). Prelist both orientations on the genuine reference sides. The initial secondary mass per \(N\) is at most \(96 b'(2X^2)\zeta\); the actual accepted cost is below \(N\min(4\cdot10^{-489},B_*/20)\). Use H123 §4 with \emph{Slot-weighted Real Spokes for the Second Shorter Clock}. In particular retain the free masks on exceptional earlier contacts even at \(h=1\), using \(h-1\) nonclashing physical companions when the tested center is earlier and all \(h\) in the reverse orientation. Use the slot ceiling outside that public product. At \(h=0\) use \(6\zeta<B_*/4\). The true loss is below \(B_*N\) per factor.

On A4 retain the preliminary normal and backup column tests and the fractional bounds \(10^{-553}N,10^{-706}N\) on the larger groups and \(J_1\). Use TR §2's separate acceptance and repair charges each below \(10^{-524}N\) and \(10^{-665}N\), respectively, including the actual future-mate and incompatible-index rules.

On A3 keep the designated-only credit divided by \(q_y=b_y+10^{-43}\), the frozen classified value while active, the actual outcome on retirement, and the backward hole payment. The shared-bit covariance is at most \(\lambda b_L/S_j+32\lambda^2\). New endpoints cost at most \(4\cdot10^{-485}N\); each raw row differs from its own initial prediction by at most \(5\cdot10^{-485}N\). Its rate shift to \(p\) costs at most \(4a\cdot4\cdot10^{-42}N\). For the other direction use \emph{The Actual Lower Marked Row at Height} with the actual \emph{A3 Lower Comparison Against the Realized Path Row} tests, including the fixed-pair offsets normalized by \(X\). The pre-repair loss is below \(10^{-486}N\) by H123 §5; charge earlier-secondary contacts on the already accepted set, with compensator \(24XY\zeta\cdot4\cdot10^{-42}N\). Thus the two actual one-sided losses on the marked row are below \(10^{-474}N\) for \(H_A\setminus Q^+\) and \(10^{-473}N\) for \(Q\setminus H_A\). No analogous unfiltered all-repairs bound is assumed.

\subsubsection{4. The terminal orders}\label{src-local:Lower54:the-terminal-orders}

Apply \emph{Independent Inhomogeneous Raw Edges at the Paired Path Entrance} and \emph{The Height 12.3 Path Finish Uses the Same Local A-G Proof}. Keep the independent raw errors and the qualified-support trim separate; condition the latter on the actual graph and masks before drawing the fresh row orders. H123 §2 verifies (DE) with \(P_0,P_1\le2U^2,\ H<U^{-2.50}N\), \(P_0E_{\rm edit}/N<U^{-2.97}\) and \(10^4(R_q+2)/\delta_-<N^{.62}\). Thus the actual delayed changes fit \(N^{.70}\). Use the independent and conditional \(10^{-1030}N\) deviations and the distinct A and C floors \(10^{-462},10^{-665}\) of \hyperref[src:Path-2708-AF]{Match the Local Path Floor to the Existing Terminal Network}. Its genuine reserve and repair procedure and \hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion} apply since \(m>10^{2708},\ K<U^{4.131},\ \Pi<U^{2.59}\). The unchanged C and S requirements \(10^{1800},10^{2400}\) also hold. This proves the common bound. \(\square\)


\subsection{Repaired-endpoint calibration}\label{src:Lower53}
For the \hyperref[src:Lower15]{full input} a sufficient condition is \FitDisplay{
                        \boxed{n\ge10^{2912}}.
} Let \(N=2n+1,\ m=N-1\). Apply \CalRef{52} if \(N>10^{8100}\). In the remaining range use \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{13}\le N\le10^{8100},\quad
 v=\log N<\min(N^{.0014},U^{.020}),\qquad T=U^{-4.86}N/v,\\
 \eta=U^{-2.78},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-618.72},\quad
 K=\lceil100/\eta\rceil<U^{2.789},\quad B=2K+2<U^{2.791}.
\end{gathered}
} Use \CalRef{52}'s actual stocks, short bridges, paired raw bits, reference sides, palette, orientations and role order, with the replacements below. In particular \(X=8.5\cdot10^{41},Y=10^{85}\); in P retain \(a=a_A=10^{-481}\), the raw graph \(Q\) of density \(p-2a\), the normal offers \(r-p+a\), and the supplementary independent uniforms of threshold \(2Xa\) for the upper comparison \(Q^+\). Here \(1.12\cdot10^{-84}\le p\le2.112\cdot10^{-83}\).

\subsubsection{1. Public placement and the two pressure comparisons}\label{src-local:Lower53:public-placement-and-the-two-pressure-comparisons}

Apply \emph{The Genuine Second Shorter Scalar Row} (H13) §1: only \(T,eT\) are needed in the mass argument for \emph{Only the Original Hubs Need a Pin Law}. For either \(a'\) the mass \(M\) above it satisfies \(M\le N+4KM/a'\) and \(a'>8K\). Do \textbf{not} impose \(e^2T>8K\); the old swallowed positions still use the averaging argument. Put \(q_0=3N/T,\ D=U^{7.659}v\). In particular \(N>100(q_0+1)K^2,\ D(q_0+2)<N\) and \(T/K-q_0-2\ge 2N/D\).

Apply \emph{Weight the Old Prohibitions Before Taking Suprema} (WOB) with \emph{A Provisional Size Floor for the Merged Matchings}. Use \(D'=U^{-1.10}D\) only for the temporary experiment, including its full overlap score and the \(8A_pD'/N\) erasure test. Thin independently to the true intensity before the final colors. Use the actual \(D\) at that last step; the true small/large surpluses at cutoff \(NU^{-6.15}\) are \(U^{-2.40},U^{-3.11}\). The positive mixed majorants have mean at most \(10^5 X\) and the last-step variance bound \(U^{.604}D/N\). Use WOB's separate direct bound and the three last-step tolerances \(N^{-.0002}(U^{-2.56},U^{-2.439},U^{-2.29})\). This gives H13's unmodified, direct and mixed inputs \FitDisplay{
 \rho_{0,s}=U^{-2.45},\quad\rho_{0,l}=U^{-3.13},\quad
 \rho_D=U^{-2.43},\quad\rho_E=U^{-2.25}.
} Keep \textbf{all} the supplementary lists in §3 below, prior to any relevant draws. The unary restricted first-child and pin incoming lists on the fixed exceptional guest families there use error at most \(U^{-2.25}N\): these are the same unary tests with nonnegative weights set to zero off the listed guests, using the preliminary, not the subsequently eroded, slot, and no larger range or variance. Keep ordinary and backup separation as in \CalRef{52}.

Use \(V_b=U^{5.11}N^{.0028}, V=U^{7.68}v,\ R_h\le U^{7.1}v\). WOB §4 gives the \(U^{-2.925}\) old comparison, \(U^{-4.30}N\) changed basic cost per guest, and the fixed-host reversal bound \FitDisplay{
 [3(T/N)V_b+10^5v](V+R_h)/N<U^{-4.85}.
} It is the \textbf{actual earlier incidences} paid at each label before summing over any selected ball. The distinct altered regrouped tests use the frozen shadow and optional slot; the physical upper, signed and link-only costs are \(U^{-2.31},U^{-2.10},U^{-2.92}\), respectively. Use \(\omega_g=U^{-4.54},\ \Delta_0+\Delta_p\le2U^{-2.43}\); the fixed-ball term already includes \(400XY^2\). Keep \emph{Use the \emph{Use the Low-child Kernel and the High-child Slot Separately} Kernel and the High-child Slot Separately} with \emph{First Shorter Scalar and Endpoint Transfer}'s low-child sign, high-slot floor and exceptional convention. In H13 §2 the basic and full positive gains at \(\omega_b=U^{-2.38}\) and exponent \(2.22\) are \(.10,.044\); the last uses variance \(10^3X^2TN\) before the common physical price. The three restored charges are below \(U^{-2.1618},U^{-1.975},U^{-1.623}\) respectively. Including the separate structural charges from \CalRef{52}, the P positive bound retains slack \(a/1000\), and the uniform deficit is below \(U^{-1.955}\). The S measured charge is below \(10^{-410}\) and its full error below \(\epsilon_S/1000\). Keep H13's separate unweighted link test, with total cost less than \(\eta/100\).

Crucially, do \textbf{not} discard all \(V_bq_0\) possible cohub incidences. Outside the frozen low square \(|Z|\le4q_0|F_{\rm exc}|/\kappa\), sum their missing unmodified intensities \(l_{yz}\) using the true normalized pin weights, at most one in a guest or at a source. By H13 §3 the sum at \(y\) is at most \(100X(V_b+q_0)\). For the comparison only discard \(l_{yz}>a/2\); \(20U^2V/N+1/N<a/2\) pays the other correction. Physical bans retain their own costs. Thus WOB §5 gives \FitDisplay{
 \begin{gathered}
 C_*=10^3 X(V_b+q_0)/a+10W+100V<U^{-3.46}N,\qquad
 100(V+C_*+W+|Z|+1)<U^{-3.085}N/16,\\
 20U^{-3.11}<U^{-3.085}/16,\qquad
 2U^{-3.10}+10^5X^3V/N<U^{-3.085}.
 \end{gathered}
} These are the omission, unused-winner and two-direction integrated comparisons separately, with the S convention of WOB. For (DE) H13 gives \(P_0,P_1\le2U^2\), \(H<U^{-2.70}N,\ P_0E_{\rm edit}/N<U^{-3.29}\) and \(10^4(R_q+2)/\delta_-<N^{.62}\).

\subsubsection{2. Shorter matching and the upper row}\label{src-local:Lower53:shorter-matching-and-the-upper-row}

Use the \textbf{second} row of \emph{A Single Step-price Bound in Two Shorter Clocks}, with true step bound \(200X^2\) and at most one separate secondary tag. The pre-deletion light estimate is \(U^{3.189}/N\). Take \FitDisplay{
 b_H=U^{-4.13}/v,\quad b_L=U^{-9.75}/v,\quad
 \lambda=U^{-7.9},\quad J=\lceil2.04\log U/\lambda\rceil,
 \qquad\beta_j=U^{-2.04}S_j^{-.82}.
} Retain localization at floor \(U^{-2.805}\), the status lists through length 99 and moving high ceilings there. With \(S_J^{-1}<U^{2.041}\), the real signed and missed tolerance is \(\nu=U^{-2.025}\), the chronological repair cap \(2U^{-d}N,\ d=1.995\), and \(\Pi<U^{2.22}\). Keep the masked and bare lists at \(Q_{\rm def}=U^{-1.955}\); deficits and omissions are at most \(2U^{-3.085}N\) each. The single-hole coefficient is \(U^{-1.945}\); the additive and double-hole charges are \(U^{-3.065}N\).

Use \emph{Rare Unit Credits on the Actual Designated Positions}, not an unweighted whole-row error, for the actual A3 upper comparison. Prelist the designated-only slot credit with \(q_y=b_y+10^{-43}\), where \(b_y\) is the frozen initial classified mass. All partners on a designated proposal at this slot are light. Keep the backward hole payment, the frozen classified value while active, the actual retirement outcome and the shared-bit covariance. The missed offsets put at most \(4\cdot10^{-485}N\) new endpoints into a row. For each of \(Q,Q^+\) the real row differs from its own initial prediction by at most \(5\cdot10^{-485}N\), and \FitDisplay{
             |N_{H_A\setminus Q^+}(x)\cap A_i|<10^{-478}N
} on every tested eligible row.

\subsubsection{3. Weighted spokes, the lower row and the local finish}\label{src-local:Lower53:weighted-spokes-the-lower-row-and-the-local-finish}

Use \emph{Slot-weighted Real Spokes for the Second Shorter Clock} (WC) and \emph{A3 Lower Comparison Against the Realized Path Row} (ERL) with H13 §4. Use actual \(p\), effective merged slot product \(u\), \(h\) other physical factors and \(b=p^hu,\ B_*=\Gamma p^{h+1}u/10^3\). Prelist WC (1) on the preliminary backup slot, up to three distinct physical auxiliary addresses and up to three further companions on their correct reference sides. Exclude the own mask rows and guests with a hub at a companion center. WOB §3 gives range \(XY^6<U^{2.47}\) and the \(8bN\) upper. The excluded set has size at most \(3V_b+3\); the unary tests in §1 and the \(10T\) chord give less than \(10^{-490}N\) first-child contacts at each label there. Under the unchanged weighted missed tests WC thus charges, in particular, \FitDisplay{
 16b(\nu+2U^{-d})N+32Xb\,10^{-490}N,\qquad
 32\cdot10^4 b\nu N+320X^2Yb(3V_b+3).
} There is no universal exterior \(X\) on the main terms. Use the \(h-1\) nonclashing filters of \emph{Earlier Positions at the First Shorter Clock} at \(h=2,3\) for the separate exceptions and all \(h\) in its reverse preplaced orientation. \emph{Real Secondary Spending and Rare Marked Columns at Height Thirteen} charges the actual accepted secondary loss in both directions by \(N\min(4\cdot10^{-489},B_*/20)\), since \(p\ge p_-\). The total actual loss per factor is below \(B_*N\); as in ERL this costs at most \(.012\Gamma F\) over all four factors of the true forecast \(F\).

Separately prelist ERL (A), with and without a backup slot, using WOB's supplementary \textbf{full} guest score at \(U^{-1.64}N^{-.0002}\), and at most three distinct nonhub probes. Its degree is at most \(U^{1.88}N^{.0003}\); including common hubs and the row itself the bad family has size at most \(1+q_0V_b+U^{1.88}N^{.0003}<U^{-2.82}N\). The designated one-site upper \(2G_i(t)/N\) and the prelisted signed tests normalized by \(XY^3\) thus give ERL (B) on the \textbf{accepted} endpoints. Use ERL §3 on the actual repair trials. In particular each fixed \((t,x)\) first-child missing test divides the weight by \(X\), using support at most \(750N/X+2\) and centered tolerance \(\nu N/X\) before summing over any selected \(t\). Keep the separate close case and the extra probe at the ordinary parent. The pre-repair loss is below \(10^{-486}N\) by WC; the new endpoints can use the stronger bound of §2. This gives \FitDisplay{
                 |N_{Q\setminus H_A}(x)\cap A_i|<10^{-473}N ,
} not a blanket raw degree loss at that precision. The raw fractional errors of H13 are below \(10^{-538}N\) and \(10^{-680}N\) in the larger and smaller groups. Retain the accepted and repaired A4 charges each below \(10^{-530}N,10^{-665}N\) respectively from \CalRef{52}, and both A3 rows against their own densities. The shift on a designated row is at most \(2Xa\cdot4\cdot10^{-42}N\). Thus \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance} applies using the tested lower row rather than its sufficient unfiltered raw-loss premise, since \(10^{-473}<\Gamma p_-\lambda_-/100\).

Finally use \hyperref[src:Path-2850-AF]{Bounded Paths at on the Actual Thick Paired Stock} unchanged: \(\Pi<U^{2.94},\,K<U^{4.131}\), the true delayed edits fit \(N^{.7}\), and \(m\ge10^{2912}>10^{2850}\). The separate C, S and network G requirements \(10^{1800},10^{2400},10^{2708}\) also hold. This proves the common bound. \(\square\)


\subsection{Provisional-hub calibration}\label{src:Lower52}
For the \hyperref[src:Lower15]{full input}, a sufficient condition is \FitDisplay{
                         \boxed{n\ge10^{3002}}.
} Use \(N=2n+1,\ m=N-1\); for \(N>10^{8100}\) apply \CalRef{51}. Otherwise \(224\cdot13.4=3001.6\), so put \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{13.4}\le N\le10^{8100},\quad
 v=\log N<\min(N^{.0013},U^{.020}),\qquad T=U^{-4.94}N/v,\\
 \eta=U^{-2.78},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-618.72},\quad
 K=\lceil100/\eta\rceil<U^{2.789},\quad B=2K+2<U^{2.791}.
\end{gathered}
} Use the actual stocks, roles, short-bridge promotions, exposure order, support and chronological requirements of \CalRef{51} with the following changes. Keep \(X=8.5\cdot10^{41}, Y=10^{85}\), \(a=a_A=10^{-481}\) throughout P, including the raw and normal offers \(p-2a,r-p+a,u_i+a\), parity and trim tests.

\subsubsection{1. The step price and the two hub scales}\label{src-local:Lower52:the-step-price-and-the-two-hub-scales}

Apply \emph{Use the \emph{Use the Low-child Kernel and the High-child Slot Separately} Kernel and the High-child Slot Separately} (LC). On high hosts take the maximum of the previous normal slot floor and \(.20\) before the final \(\kappa/20\). This is feasible since the pin and terminal incidence is below \(.751\). Use this actual price in the predictors. At a low child in the overloaded case use the sign calculation of \emph{First Shorter Scalar and Endpoint Transfer} (H134): \(d_h\le t_*\le2b\le2\tau+2h_*\le 2-S\) in the load notation. Thus \(J_h-O_h\le0\) before perturbation; the bound three on the forward conditional does not follow merely from an upper error of \(S/4\). For the exceptional guests retain the required first-position laws and LC's product convention for the later ideal marginals. They have no terminal requests. In the nonexceptional reversal use the actual \(L'_h\ge.24\). Consequently each permitted step has \(FEG\le Z_{\rm step}=200X^2<U^{.385}\), apart from the one possible extra secondary tag. Keep all the old prefix, suffix and permitted-slot tests, including the scaled continuation and unit \(NP_{\rm dest}=1\) tests. In particular this is an upper bound before support deletion, not after conditioning on future survival.

Use \emph{A Provisional Size Floor for the Merged Matchings} (PF) with the actual unscaled demand including the relative surpluses \(U^{-2.40}\) for \(w_j\le NU^{-6.35}\) and \(U^{-3.11}\) otherwise. Put \FitDisplay{
 q_0=3U^{4.94}v,\quad D=U^{7.739}v,\quad D'=U^{-.90}D,\quad
 V_b=U^{5.19}N^{.0026},\quad V=U^{7.76}v,\quad R_h=U^{7.42}v .
} Only in the copies, clipping and merging increase the intensities by \(\max(1,N/(w_jD'))\). The increment at any resource is at most \(20V_b/D'<U^{-1.5}\), preserving the protected slack. Divide the final retention probability by the same multiplier before assigning colors. Thus the predictors recover the \textbf{original} means; they use \(D'\) up to that last exposure and true \(D\) with bounded read at the last one. Use the full overlap score, with mates and base cuts included; form the extra cuts before the final coins. For the first-role erasure use the retained-sum chord with \(8A_pD'/N\), not a point bound with \(D'\) after thinning. The old comparison of H134 uses the separate \(U^{-4.50}\) basic-guest test; it does not apply a basic jump to the regrouped charges.

Use H134 §§1--2 for both signs, the preliminary exposures, sparse and real link tests and compensation. With \(\omega_b=U^{-2.43}\) the basic and full positive gains are \(.08,.114\); the latter uses the new \(10^3X^2TN\) variance. The restored upper before the common physical reciprocal, the signed comparison and the slot/S bound are respectively below \(U^{-2.162},U^{-1.975},U^{-1.628}\), using the actual expressions, not their rounded inputs. Add LC's structural and H134's measured charges. The P positive upper retains its slack and the uniform deficit is below \(U^{-1.955}\); the S sum is below \(\epsilon_S/1000\). As in \hyperref[src:J51-roles]{\CalRef{51} accounting}, price the nonuniform deficits and omissions \textbf{separately}. Use PF §4 in both directions, including the moving-direction exceptional intermediate allowance, and the old-slot charge: \FitDisplay{
 2U^{-3.10}+10^5X^3V/N<U^{-3.085}.
} The frozen omitted square has degree only \(|Z|\le4q_0|F_{\rm exc}|/\kappa\). With \(C_*/N<U^{-3.26}\) and \(W/N<U^{-3.61}\), H134 gives \(100(V+C_*+W+V_bq_0+|Z|+1)<U^{-3.085}N/16\). The true unused winners separately cost less than \(20U^{-3.11}N<U^{-3.085}N/16\); no temporary excess is added. The parity cap \(P_0,P_1\le2U^2\), true edit estimate \(P_0E_{\rm edit}/N<U^{-3.61}\) and \(10^4(R_q+2)/\delta_-<N^{.60}\) retain (DE).

\subsubsection{2. The matching and the classified row}\label{src-local:Lower52:the-matching-and-the-classified-row}

Apply the \textbf{first row} of \emph{A Single Step-price Bound in Two Shorter Clocks}. With one true secondary price when necessary the prescribed cost is at most \(2(Z_{\rm step}/N)^t\) times that tag, with the prefix version there. The latest-name light bound is \(U^{3.189}/N\). Use \FitDisplay{
 b_H=U^{-4.48}/v,\quad b_L=U^{-10.08}/v,\quad
 \lambda=U^{-7.9},\quad J=\lceil2.216\log U/\lambda\rceil,
 \quad \beta_j=U^{-2.216}S_j^{-.82}.
} The heavy multiplier floor \(U^{-2.805}\) pays the localized jumps. Keep every list through length 99 with exponent \(.176(l-2)+.216(d-1)\), then the moving induced-position bounds of that note. The two low gains are at least \(.244\) and \(.141\); the high contraction pays the union by actual number of names. With \(S_J^{-1}<U^{2.217}\) the signed and missed tests give \(\nu=U^{-2.201}\), and the separate reserve opportunities and credit give the actual charge \(2U^{-2.171}N\) and \(\Pi<U^{2.22}\). For the masked and bare physical lists use \(Q_{\rm def}=U^{-1.955}\), with separate nonuniform deficits and omissions at most \(2U^{-3.085}N\) each. The one-hole coefficient is \(U^{-1.945}\); the additive and two-hole costs are \(U^{-3.065}N\).

In addition prelist \emph{Rare Unit Credits on the Actual Designated Positions}. The classified unit test at slot \((i,y)\) uses the initial designated mass \(b_y\) and \(q_y=b_y+10^{-43}\). A genuine designated proposal cannot contain the anchor attachment that would give a heavy partner at this slot. The normalized variance is at most \(112\lambda b_H/S_j\). In the product with the backward physical payment use the frozen initial classified value while active and actual outcome after retirement; the same-bit contribution is paid, not set to zero by independence. Use the true missed endpoint support and the atom offsets there. At most \(4\cdot10^{-485}N\) endpoints are added on repair, and the real row differs from its initial prediction on either raw graph by at most \(5\cdot10^{-485}N\). For eligible \(x\), \FitDisplay{
             |N_{H_A\setminus Q^+}(x)\cap A_i|<10^{-478}N .
}

\subsubsection{3. The other direction and the local finish}\label{src-local:Lower52:the-other-direction-and-the-local-finish}

Use \emph{Real Secondary Spending and Rare Marked Columns at Height Thirteen} and \emph{Earlier Positions at the First Shorter Clock} (ES) with their actual public and chronological tests. With \(h\) other raw physical factors and effective slot product \(u\) put \(B_*=\Gamma p_-^{h+1}u/10^3\). The \textbf{real accepted} secondary charge on both orientations is below \(N\min(4\cdot10^{-489},B_*/20)\). At \(h=2,3\) filter the extra direct and backup exceptions even in the presence of one mask: if an address clashes retain at least \(h-1\) nonclashing companions at the trial assigning the variable end. Use all \(h\) in the opposite direct orientation. Only for these extra terms may the remaining mask be dropped. The ES compensators per \(N\) are below \(10^{-652}\) and \(10^{-730}\) respectively. Thus the actual loss per factor is below \(B_*N\), and \(\Delta(Q\setminus H_A)<10^{-485}N\).

Retain the independent supplementary uniforms for \(Q^+\) and prelist both true raw endpoint rows. For A4 the two larger groups separately have initial normalized mass and missed-test coefficient sum at most \(2\cdot10^{-83}\) by ES §2; use \(10^{-225}\) for \(J_1\). At a fixed column one proposal has at most one hit. Thus the stopped active variance uses \(B^2\) rather than \(B^3\) times the mass. The accepted and repaired column errors each cost below \(10^{-530}N\) or \(10^{-665}N\) respectively for these groups, in addition to H134 §3's initial \(10^{-538}N,10^{-680}N\). Keep own-index zeros and unrestricted future-mate tests. For A3 each row has error below \(10^{-481}N\) against its own density; the density shift costs below \(10^{-480}N\). Use the lower raw row minus its actual loss and the upper augmented row plus the classified-hole estimate. This gives \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance} with its true qualified-support comparison before trim, not a global upper graph-distance premise.

Apply \hyperref[src:Path-2850-AF]{Bounded Paths at on the Actual Thick Paired Stock} at \(m\ge10^{3002}>10^{2850}\). Keep separate independent and conditional trim deviations \(10^{-1080}N\), the A-only floor \(10^{-500}\) and all three genuine C sign scales. For the bounded D/E paths use the deficit-one anchored average there, the initial pair ceiling \(10^{480}/m\) and the reserved path costs with \(\mu=10^{-50}h/L_*^2,\ e_0=10^{-38}h\) in the local notation. At ranks \((.705,.247)\) the unit and live exponents exceed \(m^{.705}/10^{1994.2}\) and \(m^{.247}/10^{692.6}\); the separate E side uses \(10^{-560}\). The actual F and network G hypotheses are unchanged. The other C, S and G floors \(10^{1800},10^{2400},10^{2708}\) all fit. This proves the common bound. \(\square\)


\subsection{Overlapping-pin calibration}\label{src:Lower51}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                         \boxed{n\ge10^{3136}}.
} Use \(N=2n+1,\ m=N-1\) and \CalRef{50} for \(N>10^{8100}\). Otherwise put \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{14}\le N\le10^{8100},\quad
 v=\log N<\min(N^{.0013},U^{.020}),\quad T=U^{-5.07}N/v,\\
 \eta=U^{-2.92},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-650.08},\quad
 K=\lceil100/\eta\rceil<U^{2.929},\quad B=2K+2<U^{2.931}.
\end{gathered}
} Keep \CalRef{50}'s actual \(X=8.5\cdot10^{41},Y=10^{85}\), paired stocks, guest-size slot floor, short-bridge promotions, support and chronological rules with these changes. Use \(a=a_A=10^{-481}\) throughout P, including \(p-2a,r-p+a,u_i+a\), the three auxiliary subcolors in the mutable part, and the actual trim and parity tests. Do not use the smaller slack or global graph-distance requirements of earlier joins.

\subsubsection{1. Exposure and signs}\label{src-local:Lower51:exposure-and-signs}

Apply \emph{A Marginal-weighted Overlap Score} (MO) and \emph{Rejoin the Actual Endpoint Exposure at Height Fourteen} (H14). End the first hub phase at normalized weights \(\kappa/2\). If already overloaded, forbid further hub insertions at the low outliers of that phase. The maximizing insertion has the original critical exclusions; the minimum eligible load plus a subsequent small weight is below one. Consequently \FitDisplay{
       |F_{\rm exc}|\le100/\kappa^3,\qquad
       |Z|\le 4q_0|F_{\rm exc}|/\kappa .
} Keep this last count in the exceptional-graph comparison, not the old squared occurrence charge.

Use \FitDisplay{
\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{8.009}v,\quad
 V_b=U^{5.32}N^{.0026},\quad V=U^{8.03}v,\quad R_h=U^{7.82}v,\\
 A_pD/N<U^{-2.693},\quad W_f/N<U^{-3.413},\quad
 W/N<U^{-3.223},\quad C_*/N<U^{-3.20}.
\end{gathered}
} In the directed overlap sum, weight the common variable label by MO's \(g_1\), not by the maximum inverse marginal. It has total mass at most \(10N\) on host labels and is one on guest labels. With variable pin image \(p'\), use \(1/O_h(p')\le4g_1(p')\) on permitted sites and the transition times its actual edge price. For variable guest use the normal slot bound \(m_iG_i(y)\le N\) also on the affine predictor. Thus the mixed drift uses \(8\cdot10^5XD\epsilon_1\), without lowering any range in the concentration estimates. Keep the weak \(Q'\) unweighted, with mates.

Split pools at \(U^{-7}N\), with relative winner surpluses \(U^{-2.46}\) and \(U^{-3.11}\). Their actual count errors are \(U^{-2.68},U^{-3.13}\); unused incidences cost at most \(20U^{-3.11}N\). MO supplies unmodified, direct and mixed prices \(U^{-2.50},U^{-2.455},U^{-2.25}\) as well as \(\omega_g=U^{-4.58}\), both telescope bounds \(U^{-2.45}\), (T2) at \(U^{-2.50}\) and the integrated error \(U^{-3.10}\). Use the old preliminary, final and link-only bounds \(U^{-3.50},U^{-2.48},U^{-3.18}\); keep the link prelist scaled by \(\eta\) and use the actual masses for placement. Use \(U^{-3.95}N\) for the centered late-secondary sum.

With the same structural antecedent weights of \CalRef{50}, retain the positive upper before its common physical tag, and both orientations of the signed lower. The internal loss \(14400XY\zeta/S^2<1.02\cdot10^{-441}\) and the other structural terms fit \(2\cdot10^{-441}\) together. The full prices of H14 §2 give \(L_+<U^{-2.23}\), \(L_-<U^{-2.045}\) and basic exponents \(2.50,2.22\). The released upper \(U^{-2.162}<a/1000\) leaves the normal pressure margin. For the lower and integrated losses \FitDisplay{
  X(a+2/N)+10U^{-1.985}+2\cdot10^{-441}+N^{-300}
       <Q_{\rm def}=U^{-1.955},\qquad
  2U^{-3.10}+10^5X^3V/N<U^{-3.085}.
} The slot and S bound \(U^{-1.64}\) is separate. Use the real occupied-label and cohub bounds of H14 §3 for all deterministic omissions. The heavy-prefix change retains the parity-only cap and maximizing-prefix proof: \(P_0,P_1\le2U^2,\ H<U^{-3.20}N,\ P_0E_{\rm edit}/N<U^{-3.94}\). The remaining (DE) checks of H14 apply, in particular \(10^4(R_q+2)/\delta_-<N^{.60}\).

\subsubsection{2. Follow the designation and the hole in one matching}\label{src-local:Lower51:follow-the-designation-and-the-hole-in-one-matching}

Apply \emph{A Star of Holes Tested Against Its Own Row of Endpoints} (EH). Keep the true pre-deletion law, (S), light estimate and localized heavy multiplier with floor \(U^{-2.995}\). Use \(b_H=U^{-4.48}/v,\ b_L=U^{-10.43}/v\), designated \(U^{2.20}/N\), rate \(U^{-7.9}\), \(\beta_0=U^{-2.216},\ S_J^{-1}<U^{2.217}\). The static ordinary-status powers through length 99 are \(.168(l-2)+.221(d_{\rm lab}-1)\). The new-name and no-new gains are \(.389,.168\); keep the moving high ceiling and grouped variance \(U^{-1.50}/t\). Use the enlarged unit multipliers 450 and 40; the first variance ratio pays the union by \(U^{.048}/(4\cdot4096\cdot450)>1000\). Thus the signed and missed tolerance is \(\nu=U^{-2.201}\), the genuine receiver exponent \(d=2.171\), and \(\Pi<U^{2.22}\). On the masked and bare lists keep H14's deficit and omission allowances \(2U^{-3.085}N\) each. This gives \(U^{-1.945}m'+U^{-3.065}N\) for one hole on the genuine support of length \(m'\), and \(U^{-3.065}N\) on each unfiltered pair list.

For the \textbf{additional} A3 comparison prelist EH §3's star products and the designated-only singleton credits, before any proposal bits. While a token is active use its \textbf{frozen initial} fractional reference (unfilled physical or designated slot), not the current assignment weight. Upon retirement use its actual binary value. The product of changes is then bounded by joint retirement, covered by the same entered drift and two-exposure estimates. The slot and physical coordinates are separately injective. For the actual endpoint set \(A_i\) after repairs, with \(|A_i|=h_iN\le4\cdot10^{-42}N\), this yields \FitDisplay{
 |N_{H_A\setminus Q^+}(x)\cap A_i|
   \le (Q_{\rm def}h_i+4U^{-3.085}+2\nu)N<10^{-478}N.
} Charge every newly inserted endpoint in this bound. No independence between the actual endpoint set and the ordinary graph, or global symmetric-difference estimate, is required.

\subsubsection{3. The two raw graphs and true charges}\label{src-local:Lower51:the-two-raw-graphs-and-true-charges}

Use \emph{Filter the Earlier Anchor and Both Endpoint Rows} (EA) with \emph{Both Orientations of a Secondary Edge on a Qualified Support}. Prelist each raw mixed support with \(h=k-1\) other physical requirements and all effective raw masks, including the direct, secondary and backup variants. The combined accepted secondary bill in \textbf{both orientations} is below \(N\min(4\cdot10^{-500},B_*/20)\), where \(B_*=\Gamma p_-^{h+1}u(T)/10^3\). When \(h=3\) the old deterministic charge \(3(h+2)\zeta N\) need not fit. Charge earlier direct and exceptional backup \textbf{opportunities} instead; when the variable end is assigned, a repeated address can cost at most one companion and the other two remain. For the opposite direct orientation use all three and the true raw color at the fixed center. Use the separate step and atom-start chords through the first crossing. This proves the actual one-sided qualified loss \(B_*N\) per factor, and \(\Delta(Q\setminus H_A)<10^{-485}N\) unfiltered.

Keep independent supplementary physical uniforms for the \(Q^+\) coupling, with \(p_+\le p+2Xa<p+2\cdot10^{-439}\). Freeze the baseline slot factors before these uniforms and prelist the same endpoint row on both raw graphs as in EA §2. Use the genuine last transition \(NP_{\rm dest}=1\), H14's fractional errors \(10^{-540}N,10^{-660}N\), and EA's two stopped marked-column estimates and translated missed tests. Keep the own-index zeros and the unrestricted future-mate \(J_1\) tests. Each retained row compares to its own raw density within \(10^{-481}N\). The actual A3 count is bounded below by the original raw row less the one-sided raw loss, above by the augmented raw row plus the EH bound. The density shift on the row costs less than \(10^{-480}N\). This is the A3 hypothesis of \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance}; the other columns and the hole bills remain separate. Use its \(192U^{-1.945}/p_-<\Gamma/10^5\) and true qualified forecast comparison, paying at most \(.012\Gamma\) relatively on the lower side, before the conditional trim.

\subsubsection{4. Three sizes for the sign tests}\label{src-local:Lower51:three-sizes-for-the-sign-tests}

Apply \hyperref[src:Path-3080-AF]{Direct Stage C Scales and Bounded Paths} at \(m\ge10^{3136}>10^{3080}\), with its slack and relative entrance replaced by \emph{A3 by the Real Designated Row, Not by Unfiltered Graph Distance} §§1--3. The actual \(.60\) edit exponent already supplies the required \(.62\), so no A-only relaxation is needed. Use separate independent and conditional trim deviations \(10^{-1155}N\). In C the paired-index signs have squared ranges summing to at most \(N\); the per-guest side tests use \(16N\) and their actual \(p_-\sigma_{1,-}\) scale. Only the fixed-anchor opposite-side tests need \(2RN\), and these have scale \(\sigma_{1,-}^2\), not \(10^{-665}\). Use the actual proposal bound above. In D/E keep the uniform reserved paths and the degree-four drift with divisor \(10^8(A+1)\), real ranks \((.680,.237)\), E side \(10^{-600}\) and the exact aggregate comparison. The thicker F and network G are unchanged. The C and S thresholds \(10^{1800},10^{2400}\) and the G threshold \(10^{2708}\) are all lower. This proves the asserted common bound. \(\square\)


\subsection{Accounting for Exceptional Terms in the Overlapping-Pin Estimate}\label{src:J51-roles}
This is a correction to the \textbf{index}, not to the input, scope or numerical threshold of \CalRef{51}. Delete the earlier index's additional ``IB'' comparison. The actual calculation has no budget of that name or premise with a basic exponent \(2.47\). In particular an estimate at that scale would not by itself suffice for the integrated two-hole calculation. The following identifies the relevant payments, retaining the accounting of the signed and conditional arguments in the cited notes. All row errors below are divided by \(N\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{The scalar estimates.} Use the separated exceptional, link and ordinary arrays of \emph{Rejoin the Actual Endpoint Exposure at Height Fourteen} (H14) §§1--2 and \emph{A Slot Floor for the Signed Loss at Height Fifteen} §§2--3, including the restricted-law fallback and the actual previous incidences. In particular the old comparison in H14 §2, with its exceptional \(U^{-4.45}\) term and the two nonnegative sparse allowances, is \(<U^{-2.24117}\). The extra signed fixed-host reversal is already a term of \(L_-\), not an integrated erasure. Substituting \(X=8.5\cdot10^{41}, Y=10^{85}, S\ge10^{-39}\) and \(\Delta\le2U^{-2.45}\) gives \(L_+<U^{-2.2366}, L_-<U^{-2.0485}\). With \(\omega_b=U^{-2.50}, h_*=2.22\), the three scalar sums displayed in H14 §2, including the factor \(4\cdot10^{12}\), are respectively below \FitDisplay{
     U^{-2.1637},\qquad U^{-1.9922},\qquad U^{-1.6486}.
  } Use the first before the positive P physical reciprocal; the signed P \textbf{uniform} deficit with the separate structural charges is \(<U^{-1.9600}<U^{-1.955}\) even with the looser \(10U^{-1.985}\) there. The third is the slot and S estimate. Independently the S structural cost \(10^{11}X^3Y\zeta<10^{-428}\) and measured cost \(2\zeta+8YX^3\eta+2\nu+2U^{-2.171}<10^{-442}\) of \emph{Pricing Pressure at Its Normal Capacity, Height Sixteen} §2 at the changed prices fit with it below \(\epsilon_S/1000=10^{-357}\). The S endgame retains its actual request and witness tests (\hyperref[src:S-whole-run]{Whole-Run Matching for Leaf Completion}); it does not use a second physical two-hole bound.
\item
  \textbf{The P integrated deficits.} Use \emph{Balancing Ordinary Slots and Two Pin Surpluses} §4 with the changes of \emph{A Marginal-weighted Overlap Score} (MO) §4, paying missed slot and pin roles in their actual two directions. In the fixed-intermediate-host argument do not require that fixed host to be nonexceptional; in the opposite orientation the excluded intermediate labels cost at most \(|F_{\rm exc}|\) per row within the sparse bound. The uniform summands of part 1 do not enter this sum. Using \(V/N\le U^{-5.9527}\) by decrease of \(\log N/N\) from \(N=U^{14}\), and the three MO bounds \(W/N<U^{-3.223}, W_f/N<U^{-3.413}, W'/N<U^{-4.36}\), gives \FitDisplay{
    10^{10}(U^2V+XV/a_A+W+XW_f+X^6W')/N<U^{-3.1779}.
  } Thus even using H14's weaker allowance twice, and the old-slot integrated payment of \emph{Reviving the Signed Normal Pressure at the Two-hole Heights} §3, \FitDisplay{
       2U^{-3.10}+10^5X^3V/N<U^{-3.0986}<U^{-3.085}.
  } This is an \textbf{additional}, nonuniform deficit, not estimated by applying the worst individual scalar error at every site.
\item
  \textbf{The P omitted graph.} Separately the frozen low set of MO §1 gives \FitDisplay{
    |Z|\le(4/\kappa)|F_{\rm exc}|q_0,\qquad
    |F_{\rm exc}|\le100/\kappa^3,\quad q_0=3U^{5.07}\log N .
  } This bounds the degree of the omitted square \(Z\times Z\) by \(|Z|\), not the product of two occurrence caps. In fact \(|Z|/N<U^{-8}\) and \(V_bq_0/N<U^{-3.55}\) by the same endpoint comparison with \((\log N)/N^{.9974}\). Use MO §2's actual \(C_*/N<U^{-3.20}\), not merely H14's weaker \(U^{-3.16}\). Hence the exceptional degree of H14 §3 divided by \(N\) is bounded by \FitDisplay{
      100(V+C_*+W+V_bq_0+|Z|+1)/N
                    <U^{-3.191}<U^{-3.085}/16.
  } The actual unused-winner bill \(20U^{-3.11}<U^{-3.085}/16\) is separate. Therefore the integrated deficits and the deterministic omissions each fit \(2U^{-3.085}N\) on a two-coordinate list, as required for \emph{A Star of Holes Tested Against Its Own Row of Endpoints}. The separate masked lower losses and realized endpoint comparison of \CalRef{51} §3 are unchanged. \(\square\)
\end{enumerate}


\subsection{Guest-slot balance calibration}\label{src:Lower50}
For the \hyperref[src:Lower15]{full input} a sufficient order is now \FitDisplay{
                        \boxed{n\ge10^{3360}} .
} Use \(N=2n+1,\ m=N-1\), with \CalRef{49} when \(N>10^{8100}\). Otherwise put \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{15}\le N\le10^{8100},\qquad
 v=\log N<\min(N^{.0012},U^{.020}),\quad T=U^{-5.52}N/v,\\
 \eta=U^{-3.08},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil<U^{3.089},\quad B=2K+2<U^{3.091}.
\end{gathered}
} Keep the two short-bridge promotions, paired stock, true \(X=8.5\cdot10^{41},Y=10^{85}\), fixed supports and chronological charges of \CalRef{49}, with the changes below. In P use \(a=a_A=10^{-529}\) throughout, including physical offers \(p-2a,r-p+a\), the three auxiliaries within the mutable part, and slot protection \(u_i+a\). Use the one-sided hypotheses of §3 here instead of an absolute \(4aN\) error or the smaller slack ranges of earlier lemmas.

\subsubsection{1. The new offers and the two signs}\label{src-local:Lower50:the-new-offers-and-the-two-signs}

Apply \emph{Balancing Ordinary Slots and Two Pin Surpluses} (BO) with \emph{A Slot Floor for the Signed Loss at Height Fifteen} (H15). Freeze \(m_i\), the guest order less free pins and, in S, reserved terminal leaves, before the tests. Increase the normal offer to \(\max(F_i(y),m_i/N)+\kappa/20\), using the same conditional color rule and the \textbf{new} reciprocal. In the floor case the pin and terminal demand plus this floor before slack is at most \((2-1.30\kappa)(n+1-m_i)/N+m_i/N<1-.64\kappa\). Now \(m_iG_i(y)\le N\). Prelist BO's two-slot \(\sum_i m_iU_i(y)G_i(z)\le2SN^2\) only at the separated names, with the shadow \(U_i\), and retain the preliminary upper slots, optional slots and all earlier mate conventions. For the adaptive capture also prelist the fixed structural upper weights \(m_aN/m_i\) of H15 §2 on the incoming unmodified lists, including at free pins (zero for \(m_i=0\)). Their sum per guest is at most \(10N\); the adaptive proof is not applied to a retrospectively selected list.

Use deterministic relative pin surpluses \(U^{-2.735}\) for pools of at most \(U^{-8}N\) and \(U^{-3.11}\) otherwise. The conditional intensities use the respective surpluses throughout, even in a sum at one slot. The actual count accuracies are \(U^{-2.894}\) on all and \(U^{-3.13}\) on large pools. In particular, do not pay the unmodified incoming error \(U^{-2.77}\) as the denominator error of a large pool. The restricted small-pool count is at most \(U^{-1}N\) at a host; the deterministic outgoing payment and conditional incoming chord together give at most \(20U^{-3.11}N\) unused incidences.

Keep BO's nonbranch and parity caps with \FitDisplay{
\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{8.619}v,\quad
 V_b=U^{5.77}N^{.0024},\quad V=U^{8.64}v,\quad R_h=U^{8.62}v,\\
 W_f/N<U^{-3.416},\quad W/N<U^{-3.229},\quad C_*/N<U^{-3.20}.
\end{gathered}
} In addition to the count bounds BO gives direct and mixed errors \(U^{-2.70},U^{-2.50}\), grouped \(U^{-4.98}\), the two telescope bounds \(U^{-2.65}\), old preliminary/final \(U^{-3.60},U^{-2.65}\), link-only final \(U^{-3.38}\), (T2) at \(U^{-2.48}\), and late-secondary center \(U^{-4.32}N\). Use link-only masses divided by \(\eta\) in the initial lists, not for actual expenditures. Keep the \(NS/10\) prescription scale on P, the unit \(NP_{\rm dest}=1\) on marked last transitions, and the eligible (S) and actual prefix comparisons of \CalRef{49}.

For the integrated losses retain the weak auxiliary guard \(Q'\), including mates, with \(W'/N<U^{-4.75}\). BO (5),(6) pay the primary losses by the new floor and separate small-guest charge. For the fixed second host \(z\) use the three-label estimate (7) only on admissible triples with nonexceptional intermediate \(y\). Exceptional partners are discarded in this direction, not by assuming a good density at a fixed exceptional label. Summing \(g(p)\) costs at most \(2N\); each such \(p\) loses at most \(W_f\) choices. Thus both directions fit \FitDisplay{
 10^{10}(U^3V+XV/a+W+XW_f+X^6W')/N<U^{-3.10}.
} In particular the full reverse degree is not multiplied by the worst three-label density.

Use H15's upper comparison before restoring the common physical factor \(E\). For the lower, keep the actual first-child capture and the internal-edge sum over both orders, \(14400XY\zeta/S^2<1.5\cdot10^{-477}\). The total signed structural loss \(2\cdot10^{-477}\) is charged \textbf{once}. The primary test has prescribed root; for a variable root use the two adjacent prescriptions for a physical internal edge, not a summed unary error. With basic exponents \(2.715,2.445\), H15 gives \(L_+<U^{-2.436}\), \(L_-<U^{-2.24}\), restored errors \(U^{-2.379}<a/1000\) and \(U^{-2.18}\), and \(U^{-1.88}\) on slots and S. Hence \FitDisplay{
 X(a+2/N)+10U^{-2.18}+2\cdot10^{-477}+N^{-300}
   <Q_{\rm def}=U^{-2.125},\qquad
 2U^{-3.10}+10^5X^3V/N<U^{-3.085}.
}

\subsubsection{2. Matching and actual holes}\label{src-local:Lower50:matching-and-actual-holes}

Apply \emph{The Ordinary Clock with a Larger Physical Allowance} (LA). Use the static status parts through 99 and the moving fixed-position ceilings of \CalRef{49}, with \FitDisplay{
 b_H=U^{-4.93}/v,\quad b_L=U^{-11.25}/v,\quad
 b_{\rm des}=U^{2.20}/N,\quad\beta_0=U^{-2.44},
 \quad S_J^{-1}<U^{2.441}.
} Keep the localized heavy floor \(U^{-3.16}\), the one-sided positive jump and deterministic discounts. The low variance powers are \(.268,.124,2.527\), the high bound \(U^{-1.59}/t\). Use the actual \(\nu=U^{-2.425}\), receiver exponent \(d=2.395\), and true proposal \(\Pi<U^{2.22}\).

In LA §3 use the above \(Q_{\rm def}\) in place of \(U^{-2.15}\), with one-hole coefficient \(U^{-2.120}\) in place of \(U^{-2.14}\). Indeed the initial backward credit is bounded by \FitDisplay{
 S_J+Q_{\rm def}+2U^{-2.44}/.18+4B\lambda<U^{-2.120}
} and its square is negligible against \(U^{-3.065}\). The centered \(U^{-3.30}N/2\) bounds, entered variance, and the two \(2U^{-3.085}N\) per-list allowances for exceptional deficits and deterministic omissions are unchanged. Use the genuine masked, bare and two-hole prelists before the first mark. Thus the bills are \(U^{-2.120}m'+U^{-3.065}N\) on the actual one-hole support \(m'\) and \(U^{-3.065}N\) on the unfiltered pair lists. For the leading term \(192U^{-2.120}/p_-<\Gamma/10^5\).

\subsubsection{3. Raw expenditure, parity and the whole terminal comparison}\label{src-local:Lower50:raw-expenditure-parity-and-the-whole-terminal-comparison}

Use \emph{Actual Companion Counts at Height Fifteen} and \emph{Slot Witnesses on the Raw Physical Repairs}. The decaying active weight gives accepted-secondary bounds \(3.02\cdot10^{-557},10^{-634},10^{-700}\) times \(N\) at zero, one, and at least two physical companions, respectively. For repairs prelist the other actual raw physical requirements \textbf{and} all required raw slot bits, one per effective row, with the two prescribed halves and exceptional singleton handled separately. For \(k\) physical requirements the normalized support price is \(b=p^{k-1}u(T)\). The fixed masks add no physical contact centers; the actual later slot is paid at its point bound, even for a guest in the list. Keep the earlier-contact exceptions, including the tested center itself secondary. The resulting real loss per chosen physical coordinate is at most \FitDisplay{
             \Gamma p_-^k u(T)N/10^3.
} Apply \textbf{§3} of \emph{A Larger Trim and a Masked One-edge Loss} (WME), not its first option. On the real reference \(F=Mq_A^k u(T)\), \(M\ge N/3\), this costs at most \(.012\Gamma F\) for all coordinates. For the upper coupling \(2Xa<10^{-476}\) and the density shift fits WME. The unfiltered raw loss is \(<10^{-535}N\); with the bare hole tests and exceptional graph this gives \(\Delta(H_A\triangle Q)<U^{-2.119}N<10^{-474}N\) for A3. Keep both A4 and the unrestricted future-mate tests, with fractional \(10^{-580}N\), respectively \(10^{-665}N\) on the smaller \(J_1\) columns, and the separate actual signed, missed and receiver bills.

Keep \(P_0,P_1\le2U^2\) and H15's parity cap with \(H<U^{-3.40}N,\ P_0 E_{\rm edit}/N<U^{-4.33}\); \(10^4(R_q+2)/\delta_-<N^{.61}\) suffices for the \(.66\) deterministic budget and both parity estimates hold. Apply \hyperref[src:Path-3360-AF]{Relative Entrance and Stages A--F} at \(m\ge10^{3360}\), with its \textbf{§1 superseded by WME} and the actual \emph{The Parity Argument Does Not Require} comparison \(a<\delta_-^2p_-/10^5\). The independent A and conditional within-qualified-support trim deviations are each \(10^{-1290}N\), not multiplied by \(a\). In C the true \(\Pi\) is below \(U^{2.8}\); use the real \(R<10^{1256}\) at the floor and \(b_C=10^{-665}\). Keep the complete reserved path law, the actual W-D comparisons, ranks \((.680,.226)\), E side \(10^{-660}\), the true aggregate (23) and thicker F. Use the same network G as \CalRef{49}. Its \(10^{2708}\) and the unchanged C and S thresholds \(10^{1800},10^{2400}\) are lower, so this proves the common assertion. \(\square\)


\subsection{Occupancy-loss calibration}\label{src:Lower49}
For the \hyperref[src:Lower15]{full input} the sufficient order is now \FitDisplay{
                    \boxed{n\ge10^{3584}} .
} Put \(N=2n+1,\ m=N-1\); use \CalRef{48} when \(N>10^{8100}\). Otherwise use \FitDisplay{
\begin{gathered}
 U=10^{224},\quad U^{16}\le N\le 10^{8100},\quad
 v=\log N\le N^{.0011},\quad T=U^{-5.90}N/v,\\
 \eta=U^{-3.20},\quad \zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil<U^{3.209},\qquad B=2K+2<U^{3.211}.
\end{gathered}
} Keep the stocks, actual reserve laws, two promotions, absolute support rules and chronological conventions of \CalRef{48} except for the following replacements. Use \(X=8.5\cdot10^{41}\) and true \(Y=10^{85}\) as there. Put \(a=a_A=10^{-556}\) \textbf{throughout} P, including the raw offer \(p-2a\), the normal offer \(r-p+a\) and the positive mask surplus. The three auxiliary offers still fit \((p-2a)/2\). Use pin inflation \(1+U^{-3.145}\) in both cases.

\subsubsection{1. Public tests and the two signs}\label{src-local:Lower49:public-tests-and-the-two-signs}

Apply \emph{Interior Occupancy Is Nearly Constant} (IO) with \emph{Pricing Pressure at Its Normal Capacity, Height Sixteen} (H16), using \textbf{\(U^{-3.10}\)} instead of \(U^{-3.11}\) for the integrated error in both occurrences in H16. In the P sort retain H16's voluntary cap \(U^2\) on parity-leaf charges at hub hosts. This excludes at most \(2N/U^2\) additional labels and is inactive on the maximizing prefix. The coarse sorting exclusions need only fit the original fixed stock and kernel allowances there; they are not charged as public prediction errors. Use \FitDisplay{
 \begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{9.119}v,\qquad
 (V_b,V,R_h)=(U^{6.15},U^{9.36},U^{9.335})N^{.0022},\\
 A_pD/N<U^{-3.218},\quad W_f/N<U^{-3.708},\quad
 W/N<U^{-3.521},\quad C_*/N<U^{-3.50}.
 \end{gathered}
} The new score uses the exact conditional retention \(a_{\rm merge}/2\) of each copy. Replace an overlapping interior \textbf{color} predictor by its value at occupancy one at mean cost at most \(2/h\) of its range; never make that replacement for a pin. Thus the relevant forward overlap bound is \(U^{.040}\); use \(U^{.227}\) in the reverse pin direction and for genuine concentration reads. The extra first-step prohibition uses the forward neighbors only. Keep the preliminary upper slot before any later loss, the independent pilot, simultaneous lists and signed tests of IO. This gives the three pin bounds \(U^{-3.175},U^{-3.035},U^{-2.70}\), the grouped bound \(U^{-5.33}\), and the two telescope allowances \(U^{-2.785},U^{-2.82}\). Use the bounded \(NS/10\) prescription scaling in P, the earlier \(N/X\) on both branches, and the unit \(N P_{\rm dest}=1\) for the marked last step.

Use both directions of IO §5 for the integrated cost. The weak auxiliary exclusion \(Q'\) with degree \(W'<U^{-5.25}N\) includes the mate of each label (at most one extra neighbor) and is for the comparison alone. The actual incoming two-slot majorant is applied only on its separated triples; at a forbidden slot use the ideal-averaged charge instead. With \(W_f\) only in the forward enumeration, the full allowance is \FitDisplay{
 10^7(10^3U^3V+10^3XV/a+20X^3W_f+20XW+20X^6 W')/N
          <U^{-3.10}.
} Do not use the symmetric \(W\) in its cubic term.

Use the unweighted link and both small meeting arrays with H16's preliminary upper scaling by \(1/\eta\), and restore the true masses in subsequent stops. Their old final price is \(U^{-3.36}\); keep the ordinary old prices \(U^{-3.84},U^{-2.855}\), (T2) at \(U^{-2.91}\), LS centered at \(U^{-4.62}N\), meeting term \(U^{-5.35}\). Retain \CalRef{48}'s actual eligible (S) and its \(10l_i+\theta N\) secondary incidence refinement. Count each grouped modifier only once, at H16's full ordinary price \(U^{2.60}\omega_g\) or unweighted \(U^{1.95}\omega_g\).

On a positive P normal physical token the upper comparison is \textbf{before} restoring its common factor \(E=1/(r-p+a)\); restoration recovers the same relative share of the slack \(aE\). The first prescribed root uses \CalRef{48}'s multiplicative rule. An ordinary internal edge with variable root has two adjacent prescriptions, whose remaining two factors use the summed \(50SN^2\) majorant. The variable-root one-site tests are slot or aggregate comparisons, where the \(X^2\) allowance remains available; a primary attachment has prescribed root, and a secondary is paid separately. Use H16's S symmetrization, the signed lower comparison with its actual factors, and its \(2.90,2.62\) basic exponents. Thus \(L_+<U^{-2.57}, L_-<U^{-2.27}\) and the two released scalar bounds are \(U^{-2.51}\) and \(U^{-2.20}\). In particular \FitDisplay{
 X(a+2/N)+10(U^{-2.20}+10^{-490})+N^{-300}<U^{-2.15},
 \qquad 2U^{-3.10}+10^5X^3V/N<U^{-3.085}.
} Keep the comparison-only exceptional bill of H16 §4.

\subsubsection{2. Entered matching and true raw lists}\label{src-local:Lower49:entered-matching-and-true-raw-lists}

Apply \hyperref[src:Moving-ceiling]{\emph{Status Lists with Moving Ceilings}} (MC). Keep bare pairs; above them through length 99 use the static ordinary/exterior status parts with exponents \(.171(l-2)+.219(d-1)\). A step adding no ordinary label has coefficient sum at most 500 per normalized test, not a bound on the number of possible varying anchors. The ignored update is decreasing in each bit, hence the centered Doob increments are bounded \textbf{above} by \(4\lambda\), including for the extra coins. This and the conditional variance pay the upper tail without truncating any large negative increment. At high lengths use the genuine fixed-position closure and the moving exponent \(.17l+(.55-.02j/J)(t+u)\). Its deterministic discount gives variance \(<U^{-1.70}/t\) and pays the union at each \(t\). Use the localized heavy floor \(U^{-3.34}\), \(b_H=U^{-5.31}/v,\ b_L=U^{-11.98}/v\) and restricted pair \(U^{2.20}/N\). With \(\beta_0=U^{-2.625}\), keep \(S_J^{-1}<U^{2.621}\), \(\nu=U^{-2.61}\), actual repair exponent \(2.58\) and true proposal \(\Pi<U^{2.22}\).

Before any proposal bits prelist all the raw masked one-hole tests, plus the bare lists and the two-hole lists of \emph{Mask the One-hole Lists Before the Ordinary Matching} (MRPE). The extra \(Q^+\) coupling fits \(2Xa<10^{-500}\). Use MC at uniform deficit \(U^{-2.15}\), with deficits and omissions at most \(2U^{-3.085}N\) each on the pair lists. Thus the one-hole bill is \(U^{-2.14}m'+U^{-3.065}N\) on the \textbf{true support} \(m'\le2(2p)^{k-1}\prod_i u_i\,N\); the pair bill is \(U^{-3.065}N\), including on unfiltered pairs. The leading term is compared to the actual forecast, while the joint additive costs are below \(E_4/20\). No independence of final holes is used.

Keep the weighted actual receiver and witnessed tests of H16 §4. In \emph{Telescope Actual Companion Spending at Height Sixteen} use the negative drift of the active marked mass to pay the cumulative positive accepted drift; no extra \(J\lambda\) on the initial charge. Thus accepted secondary bills divided by \(N\) are \(3.1\cdot10^{-580},10^{-649},10^{-700}\) for zero, one and at least two actual companions. The real one-sided raw loss is \(<2.5\cdot10^{-578}N\); the three filtered bounds of MRPE are retained. For A3 use the separate unfiltered \(\Delta(H_A\triangle Q)<U^{-2.13}N\), \textbf{not} \(4aN\). Keep H16's unit-scaled fractional errors \(10^{-600}N\) and \(10^{-690}N\), the latter on the smaller \(J_1\) support, and all separate signed, receiver and future-mate tests. In (DE) use \(P_0,P_1\le2U^2\), \(H<U^{-3.50}N,\ P_0E_{\rm edit}/N<U^{-4.59}\) and \(10^4(R_q+2)/\delta_-<N^{.61}\); both parity tails and the required \(.66\) deterministic budget hold.

\subsubsection{3. Whole-path proposals and a sparse routing menu}\label{src-local:Lower49:whole-path-proposals-and-a-sparse-routing-menu}

Use \hyperref[src:Path-3584-AF]{Reserved Whole-path Proposals for Stages A--F} at \(m=N-1\ge10^{3584}\), replacing its \(a_A\) by the larger MRPE value throughout. The conditional within-row trim deviation \(a_A\Gamma10^{-790}N/(10^{12}9^4)\) only increases; keep the independent \(10^{-1350}N\) deviation separate. The paired-sign bound uses the real \(R<10^{1502}\) at the minimum. Use the actual W-D comparisons, not the old cubic sufficient test. For preliminary D/E repairs sample a \textbf{whole reserved path} from the simultaneous zero-, one- and two-neighbor counts. One fixed interior site forces at most one edge; two adjacent sites force at most two since the path has at least four edges. Only these site sets are needed for the genuine resource charges. Use \(L_*=80/(\delta_-p_-\sigma^2)\) with the two actual reserve probabilities of \CalRef{48}, ranks \(.680,.226\), E side \(10^{-700}\), the exact aggregate (23) and unchanged F.

Finally use \hyperref[src:Network-absorber-G]{Rearrangeable Network for Exact Completion}. At each final vertex pad the lists indexed by true incoming and outgoing arcs to a common power of two. The remaining indices after consuming a balanced remainder admit a partial bijection. Route it on the preplanted network via alternating colors on the two-regular pair graph, recursively; the paths are vertex disjoint. Every unused internal vertex consumes its identity cycle. This pays exactly the reserved hub paths and remaining arcs, using only the prior ring shapes. The menu bound \(2000p_GM^2\log_2(4M)\) and the revised orientation cap give the G-only threshold \(10^{2708}\) with the same paired fibres. The C and S thresholds remain \(10^{1800},10^{2400}\); hence the common assertion follows. \(\square\)


\subsection{Frozen-transition calibration}\label{src:Lower48}
For the \hyperref[src:Lower15]{full input} we obtain the common order \FitDisplay{
                       \boxed{n\ge10^{3808}} .
} Put \(N=2n+1,\ m=N-1\). Use \CalRef{47} above \(N=10^{8100}\). Otherwise take \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad U^{17}\le N\le10^{8100},\quad
 v=\log N\le N^{.0011},\quad T=U^{-5.95}N/v,\\
 \eta=U^{-3.40},\quad \zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil<U^{3.409},\quad B=2K+2<U^{3.411}.
 \end{gathered}
} Here \(\log_{10}(3808\log10)<3.95\). Keep \CalRef{47}'s true split and stocks, prelisting and chronological rules, paired law and independent reserves. Keep \(X=8.5\cdot10^{41}\) and in P \(a_A=3\cdot10^{-576}\). In both branches take the \textbf{actual} reciprocal \(Y=10^{85}\) on the three distinct auxiliary physical offers. Their union fits the same protections, in particular \(3/Y<(p-2a_A)/2\) in P. Use pin inflation \(1+U^{-3.43}\).

\subsubsection{1. Entrance and summation}\label{src-local:Lower48:entrance-and-summation}

Apply \emph{Pin Tests After Freezing the Next Transition} (FC) with \emph{Summed Secondary Incidences at Height Seventeen} (H17). Use \FitDisplay{
 \begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{9.369}v,\qquad
 (V_b,V,R_h)=(U^{6.20},U^{9.61},U^{9.585})N^{.0022},\\
 A_pD/N<U^{-3.505},\quad V/N<U^{-7.352},\quad
 W/N<U^{-4.108},\quad C_*/N<U^{-4.10}.
 \end{gathered}
} Keep the single-union read bound and summed drift of \CalRef{47}, using \(V_b\) only for genuine original hub occurrences. The three pin budgets are \(U^{-3.48},U^{-3.415},U^{-2.865}\). In the adjacent free-pin comparison, given the first two prescribed labels the next ideal transition is fixed. Leave it outside the prediction, splitting by the actual kernel including the uniform last step. This leaves a mixed modifier at most \(100X^2\). Keep the extra incoming test with just the slot, yielding FC (1) simultaneously on the permitted labels, and the transition-weighted base average FC (2). For the nonpin exponents explicitly use \(XY^3<U^2\) in the backup term: the later cost before constants is at most \(\max(14.608,15.56,14.88,12.60,14.13)+.227\). The grouped accuracy is \(U^{-6}\).

For the unweighted upper link precursor and both small meeting arrays, prelist the special upper pin tests divided by \(\eta\) as in FC. Their true underlying mass per guest is at most \(10\eta N\), hence the free-pin direct error here costs \(60\eta\rho_D\) using the frozen shadow sum. Use \(U^{2.5}\omega_g\) here and \(U^{3.30}\omega_g\) on the ordinary grouped estimates. Keep the independent old scales \(U^{-4.74},U^{-3.68}\), late-secondary centering \(U^{-5.10}N\), meeting loss \(U^{-6.08}\) and (T2) \(U^{-3.52}\). The reduced entropy cutoff \(\lceil10^5Y\rceil\) of \CalRef{47} still pays the adaptive capture; no capture of an adaptive product of two slots is used.

The external price of the mixed pin error is restored, not omitted: keep the second transition and common edge on the actual two-slot weighted sum of internal incidences, giving \(60/S<X\) per orientation in P. The restored bracket \(2X^4(\rho_D+U\omega_g)+30X\rho_E<U^{-2.66}\). For a first position prescribed, use the multiplicative rooted-subtree estimate. Otherwise use the additive normalization scales \(\Delta_0=U^{-3.24},\Delta_p=U^{-3.10}\) of FC on the singleton and adjacent prescriptions. Retain the simultaneous secondary chord of H17 for each guest with nonzero normal slot, at \(10l_i+\theta N\), where \(l_i\) is its internal-edge count. It gives both the \(10^5 X^2(\Delta_0+\Delta_p)\) error of H17 after the two-slot average and the earlier (S) required below. The empty prescription retains the prefix and all-orders bounds. H17 now gives \(L<U^{-2.655}\) and the two actual restored allowances \(U^{-2.22}, U^{-2.59}\).

For integrated losses use \textbf{both} orientations of FC §5. At the first fixed image sum out the next transition by FC (2). At the other fixed image pay a missing slot guard on the ideal marginal, not by averaging a pin at a forbidden slot. On the remaining suppressed primary guards use the actual FC (1) when permitted and the squared \(W\) count otherwise. Thus the geometric loss is at most \FitDisplay{
 10^7(10^3U^3V+10^3XV/a_A+20X^3W+20X^6W^2/N)/N<U^{-3.50}.
} Use H17 (1) including its \textbf{separate} S maximum \(X^7Y\), not the obsolete \(2X^5<Y^2\). With the same negligible deletion, on retained P normal pairs we therefore have \FitDisplay{
 1-\deg_{\rm frac}(yz)\le U^{-2.375}+d_{yz},\qquad
                      \sum_z d_{yz}\le U^{-3.40}N.
}

\subsubsection{2. Ordinary lists, real payments and delay}\label{src-local:Lower48:ordinary-lists-real-payments-and-delay}

Use \emph{Use the Secondary Incidence Sum at Height Seventeen}. Keep the clocks and genuine link charges of \CalRef{47}. The initial light estimate is now \(U^{4.01}/N<b_L/8\) at \(b_L=U^{-12.92}/v\); the heavy floor is \(U^{-3.60}\). In the two-slot internal triple use the actual secondary sum (S) against the ordered edges, not \(Y\) times every incidence. The other sparse triangle fixes one position; the \(T/N\) saving concerns the remaining nonsparse triple with attachment. Keep the nonattached designation as a leaf, so it cannot coincide with the intervening position used in the full four-label restricted count.

Use all low lists through length 1999, with eight exceptional extensions of orders five through twelve. On a subregular gain there are still no new ordinary names. Per contributing assignment the forest permits at most six slots, five internal edges, two attachments and one atom, so \(Z\le16\) and the ordered 1950th moment continues to give bad-bit probability \(<\lambda N^{-350}\). Keep the true coin parameters in the auxiliary argument. The powers above \(v\) in the two length-dependent low terms are \(.0213,.0363\) or larger, and \(B^2 b_L/S_J<U^{-3.477}/v\). Use the genuine fixed-position closure above 1999, with gain \(.60\) and high exponent at least \(U^{3.42}v\). At unit level the unchanged weighted deletion and true support give the same \(\nu=U^{-2.61}\). The signed and hole exponents exceed \(N^{.06},N^{.014}\); keep the original one- and two-hole bounds of \CalRef{47}. The true chronological proposal cap is \(\Pi\le J\lambda U^{3.70}+2XU^2<U^{3.72}\).

Use H17 §4's actual \(Q^+\) comparison and receiver tests, separating the genuine-companion charge from the unfiltered one. At the new centering \(10^{-708}N\) on the former, the variance coefficient is \(<U^{10.26}\) and the exponent exceeds \(10^{87}\). Keep \(10^{-620}N\) centering for the latter. Hence the accepted bills \(10^{-700}N,10^{-610}N\), the weighted receiver stop and the three witnessed repair caps of \CalRef{47} persist. For the designated endpoint prelist its uniform final step at unit scaling, and sum the remaining single slot before bounding the fractional errors. The result \(10^{-680}N\) fits the separate \(J_1\) comparison with at most one other raw vacancy, together with its signed and real repair tests; keep all the unmarked tests on eventual mates. Use both (DE) tails with \(P_0 E/N<U^{-1.16}\), \(H<U^{-4.40}N\) and \(10^4(R_q+2)/\delta_-<N^{.59}\).

\subsubsection{3. The actual path stages}\label{src-local:Lower48:the-actual-path-stages}

Use \emph{Stages A--F with Degree-four Vacancy Tests} at \(m=N-1\ge10^{3808}\). The independent raw deviation \(10^{-1450}N\) is separate from the conditional within-support trim tolerance; the deterministic \(100\cdot9^2(N^{.7}+1)\) budget fits \(\Gamma 10^{-790}N/100\). Use the actual \(R<10^{1668}\) in the paired sign bound. The positive D/E floors \(10^{-910}\) give (W-D) cost below 3801 decades. The two reserve probabilities \(1/16,4\cdot10^{-7}\) fit their actual input vacancies, with the menu \(80/(\delta_-p_-^2\sigma^3)\) taken separately in each call. Expand the potential only through the four actual vacancy indicators after removing repeats. The linear drift and shared-bit pair bound of §3 there give the rate divisor \(10^{28}(A+1)\). With ranks \(.696,.2365\), unit and live exponents have decimal logs above 14 and 7.79. Use the stated independent E side tolerance \(10^{-750}\) and the unchanged thicker F.

Finally use \emph{Sparse Final-edge Indexing for Stage G}. Land at \(M=\lceil s^{-26.67}\rceil\) with sample deviation \(u^{.59}\). At each vertex of the last directed graph index hub paths by its actual incoming and outgoing arcs, padding to the larger of those counts. Every balanced leftover uses equally many indices of the two lists; the remaining indices pair bijectively. The bound \(110p_G^2 M^3\) on labels and edges uses the true G density \(p_G\ge2s^2\), not the earlier raw path density. The initial relative loss is \(<7\cdot10^{-26}\) with the inner sets untouched. Every nonfinal matching level has size at least \(M/\alpha\), giving the required exponent \(>10^{6.15}\) already at the smallest such level. The physical paths and paired fourth roles are therefore all paid exactly. The C and S local orders remain below this height, proving the common assertion. \(\square\)


\subsection{Single-entrance calibration}\label{src:Lower47}
For the \hyperref[src:Lower15]{full input} a common sufficient bound is \FitDisplay{
                         \boxed{n\ge10^{4032}} .
} Use \(N=2n+1,\ m=N-1\) and use \CalRef{46} for \(N>10^{8100}\). Otherwise \FitDisplay{
 U=10^{224},\quad U^{18}\le N\le10^{8100},\qquad
 v=\log N\le N^{.001},\qquad T=U^{-5.95}N/v .
} Indeed \(\log_{10}(4032\log10)<3.969\). Keep \CalRef{46}'s actual split, ordering, true quotas, orientation, prelisting, raw and paired laws and disjoint charging of edges and slots, with the numerical replacements below. In particular \(w=3.55,\ \eta=U^{-w},\ \zeta=10^4\eta,\ K=\lceil100/\eta\rceil
<U^{3.559},\ B=2K+2<U^{3.561}\), \(X=8.5\cdot10^{41}\) and the true \(Y=10^{105}\) on both branches. The P trim parameter is still \(a_A=3\cdot10^{-576}\).

\subsubsection{1. Signed geometry, with an entrance charged only once}\label{src-local:Lower47:signed-geometry-with-an-entrance-charged-only-once}

Use \emph{Reading a Coin in Its Own Paired Union} and \emph{One Incoming Equation at Height Eighteen} (H18). In a given conditional merge a fresh coin belongs to just \textbf{one} paired union. Count the addresses using it there, and then the grouped variable names per address. This gives read \(U^{.227}\), without multiplying by the total number of paired unions. At the raw stage use \(24V_b\) just for the hub-entry multiplicities, not for later old placements. Keep the summed score over layers for the mixed drift. With \(q_0=3N/T,\ B_0,D\le U^{9.519}v\), take \FitDisplay{
 (V_b,V,R_h)=(U^{6.20},U^{9.80},U^{9.755})N^{.0022},
 \quad A_pD/N<U^{-3.898},\quad V/N<U^{-8.16},
 \quad W/N<U^{-4.36},\quad C_*/N<U^{-4.35}.
} Use \(1+U^{-3.70}\) for the pin inflation on both branches, \((\rho_0,\rho_D,\rho_E)=(U^{-3.83},U^{-3.71},U^{-3.27})\) and \(\omega_g=U^{-6.85}\). The former fits the unused-winner and slot margins. The direct lower is aggregated as before. In particular use H18's \(60\rho_D\) on the \textbf{unweighted upper link precursor}, summing the guest masses against the single frozen shadow factor \(U_i(y)\), not an additional normal slot; this is not a pointwise estimate. Keep both small meeting arrays. Use the H18 \(m_0=\lceil10^5Y\rceil\) center exception bound by entropy of the actual small sets and the prespecified singletons. Use the stronger late-secondary centering \(U^{-5.40}N\) and separate \(10^3 YX^6K/T<U^{-6.84}\) meeting loss of H18 §1. In particular (T2) fits \(U^{-3.67}\). The old preliminary and final powers are \(-5.74,-4.18\).

For a main atom the ordinary local errors have sum bounded by \(K U^{-7.53}+3U^{-6.15}<U^{-3.95}\). The \textbf{single} additional entrance at a free pin costs \(<U^{-3.54}\). Use the looser \(\Delta_0=U^{-3.94},\Delta_p=U^{-3.42}\) in H18 §2. The unprescribed suffix therefore retains the uniform continuation-one bound also needed before deletion in the latest-name argument. For singleton or adjacent tests with this first position prescribed, the weaker entrance allowance is needed only on the normalization. For a variable entrance the primary tag is already inside the average: charge the actual oriented secondary incidence using (S2) where the slot is nonzero, then sum the two frozen slots. The cost is \(10^4 X^3\Delta_p\), not a maximum joint entry times an entrance error at every site. The grouped and restored errors therefore give \(L<U^{-2.68}\). The basic and full positive tests at \(\omega_b=U^{-2.90}\), \(h_*=2.66\) retain gaps \(.15,.066\); H18 yields the actual \(U^{-2.22},U^{-2.60}\) final allowances.

For integrated P losses prelist the extra base sum \(\sum_z E(y,z)G_i(z)\le2N\) where base-eligible. A first position and its adjacent ordinary position cannot carry a secondary attachment here by the two short-bridge promotions. At the first fixed endpoint sum out the other edge and slot via this test; at the other fixed endpoint use the per-pin veto size and the unary incidence-weighted slot sum. Thus the geometric part is at most \FitDisplay{
 10^7(10^3U^{4.4} V+10^3 X V/a_A+20 X^4 W)/N<U^{-3.50}.
} With H18's exceptional square and H19's adaptive signed bounds, on retained normal pairs after the specified negligible deletion this gives \FitDisplay{
 1-\deg_{\rm frac}(yz)\le U^{-2.375}+d_{yz},\qquad
                     \sum_zd_{yz}\le U^{-3.40}N .
}

\subsubsection{2. Four small-gain steps}\label{src-local:Lower47:four-small-gain-steps}

Apply \emph{Four Weighted Extension Steps at Height Eighteen} with \(x=5.95\), the actual pre-deletion prefix law, true link charges and unchanged \CalRef{43} clocks. Use \(b_H=U^{-5.35}/v\) with local floor \(U^{-4}\), \(b_L=U^{-13.42}/v\), and \(b_{\rm des}=U^{4.20}/N\). Here \(8X^3<U^{.60}\) and the latest-name light estimate \(U^{4.16}/N<b_L/8\) still applies.

Use all low lists through length 1999, now with four exceptional transitions into lengths five through eight. For full lists at fixed atom the two nonadjacent attachment positions fix an intervening tree position as well. The ordinary \(d=3\) exceptions are static by their compulsory slot. As in \CalRef{46} every subregular gain in these four steps adds no new ordinary name, so the total coefficient per assignment is bounded even when the number of possible outside tokens is not. Use the ordered moment at 1950 with \(z_*\le2S_j^{-1}N^{-.16}\). The bad-bit probability per entered short test is \(<\lambda N^{-350}\); zero such bits only in its auxiliary centering, retaining the actual extra coin probabilities, and pay the conditional drift difference and discrepancy probability separately. The first and third low powers retain \(U^{.052},U^{.162}\) above \(v\). For higher lists \(K\le N^{.198}\); the genuine prescribed-position closure gives gain \(.60\). With \(S_J^{-1}<U^{2.621}\), \(B^2b_L/S_J<U^{-3.677}/v\); the high exponent \(U^{3.61}v\) pays the union.

The same unit and weighted credits give \(\nu=U^{-2.61}\). The signed and two-hole exponents exceed \(N^{.12}\) and \(N^{.06}\), respectively. Keep the original \(Q=U^{-2.375}\) option, giving one-hole bound \(U^{-2.36}m'+U^{-3.17}N\) on each witnessed list of length \(m'\) and \(U^{-3.17}N\) for the two-hole tests. Thus \CalRef{46}'s relative comparison against the actual \(Q^+\) applies. The true designated proposal constant satisfies \(\Pi\le J\lambda U^{4.20}+2U^4<U^{4.22}\).

\subsubsection{3. Physical and terminal ledgers}\label{src-local:Lower47:physical-and-terminal-ledgers}

Keep H18 §3's weighted receiver and witnessed repairs. The accepted secondary bills \(10^{-610}N,10^{-700}N\) are respectively unfiltered and with genuine distinct raw companions. The finer centered exponent \(N/10^{3988}\) still suffices. Keep the three witnessed caps \(10^{-610},10^{-655},10^{-688}\) times \(N\), the \(U^{-2.58}N\) receiver threshold and the true aggregate raw cap \(2.5\cdot10^{-578}N\). At the designated terminal the last transition is uniform. Prelist its continuation functions with \(NP_{\rm dest}=1\), retaining the unit coefficient range. With the single restored slot use H18's fractional error \(10^{-710}N\) together with the separate signed \(J_1\) and actual repair bounds, including the unrestricted future-mate tests. Use (DE) with \(P_0E/N\le U^{15.97}N^{-.9967}<U^{-1.96}\) and both parity tails of H18.

Use \emph{A Conditional Local Path Floor} with \(m\ge10^{4032}\). The independent A error \(10^{-1570}N>10^6N^{.6}\) is distinct from the smaller conditional within-row trim tolerance \(a_A\Gamma b_{\rm loc}N/(10^{12}9^4)\); both have their own squared tail estimates. Keep \(b_{\rm loc}=
10^{-790}\) and use \(10^{-665}\) only at C, with actual \(R<10^{1892}\) and paired sign variance scale \(RN\). For D/E use the positive-support floor \(10^{-980}\), the actual reserve menu and separate input physical and slot denominators. The deficit-one numerator \(<10^{260}\) fits \(m^{.069}\) and the real-rank powers \(.696,.235\) give unit and live exponent logs above 9.27 and 13.51. The thicker crossing and paired fibres are unchanged. For G choose the rounded nested sizes landing exactly at \(M=\lceil s^{-27}\rceil\). Count the true cubic absorber at \(<111s^{-81}\); its first-level relative loss is \(<1.9\cdot10^{-26}\) and the finer internal error is retained on the untouched first inner set. All inherited C and S local floors fit, and the full P completion now fits the same common height. \(\square\)


\subsection{Weighted-extension calibration}\label{src:Lower46}
For the \hyperref[src:Lower15]{full input} it suffices to have \FitDisplay{
                         \boxed{n\ge10^{4256}} .
} Take \(N=2n+1,\ m=N-1\); above \(N=10^{8100}\) use \CalRef{45}. Otherwise retain \CalRef{45}'s split, orientation, raw law, actual stocks, payment of every edge and slot, prelisting and ordering rules, with \FitDisplay{
 U=10^{224},\quad U^{19}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-6}N/v,\quad
 \eta=U^{-3.55},\quad\zeta=10^4\eta.
} Indeed \(\log_{10}(4256\log10)<4.00\). Thus \(K=\lceil100/\eta\rceil<U^{3.559}\), \(B=2K+2<U^{3.561}\). Use the true \(X=8.5\cdot10^{41}\), \(Y=10^{105}\) in both branches, and \(a_A=3\cdot10^{-576}\) in P.

\subsubsection{1. The signed entrance}\label{src-local:Lower46:the-signed-entrance}

Use \emph{The Stripped Denominator and Adjacent Prescriptions at Height Nineteen} and \emph{Absorb the Incoming Transition at Height Nineteen} (H19). Both use the actual pin inflation \(1+U^{-4}\) which fits the nominal and unused-winner margins. Take \FitDisplay{
 B_0,D\le U^{9.569}v,\qquad
 (V_b,V,R_h)=(U^{6.25},U^{9.82},U^{9.80})N^{.002}.
} Then \(A_pD/N<U^{-4.379},\ V/N\le U^{-9.142},\
 W/N<U^{-5.009},\ C_*/N<U^{-4.96}\). For the one-hub direct comparison use the actual stripped absolute majorant stopped at 20, so its normalization cost is \(40\rho_0\) before external multiplication. Its lower comparison is \textbf{aggregated}, not a bound at each hub after erasures. The mixed list keeps its separate denominator cost. Use \FitDisplay{
 (\rho_0,\rho_D,\rho_E)=(U^{-4.14},U^{-3.89},U^{-3.45}),\quad
 \omega_g=U^{-7.86},\quad \tau_{\rm main}=U^{-8.93}.
} Keep the additional two-slot average over eligible guests. At an actual pin entrance the singleton and adjacent prescriptions need at most one prescribed child. The unprescribed sums hold at every legal prefix and their cumulative errors in an atom are bounded by \(\lceil100U^5\rceil U^{-8.93}<.01\). For a prescribed edge with one endpoint a first position under the larger veto, neither position can be secondary, by the two short-bridge promotions. Hence its lost actual term needs \(2X^6\), not \(2YX^6\); keep the full cost on the other losses. The two-direction integrated geometric bound is \(U^{-3.62}\).

For the adaptive lower losses use H19 (1) on P: the nonexceptional first transition, primary marginal and ordinary edge tag together cost at most \(20/S\). Use this only inside the conditional mean, not on a realized primary. Remove the secondary in the summed internal comparisons first, paying its actual signed omissions before averaging the primary. In the upper comparison leave the fixed normal slots outside and sum them using the two-slot test, including on the small exceptional-primary atom mass. Thus H19 (2) costs less than \(10^{-589}\) on P upper and aggregate, \(10^{-547}\) on P lower and \(10^{-378}\) on S. The true physical secondary capacity is separate.

Use the unweighted \(U^4\) link comparison with both small meeting arrays, the actual \(U^5\) multiplier of H19 §2 on the remaining grouped errors, (T2) \(U^{-4.35}\) and late-secondary centering \(U^{-5.95}N\). The restored pin bracket is \(<U^{-2.87}\); the old preliminary and final scales are \(U^{-6.65},U^{-4.90}\). The resulting bracket \(L<U^{-2.79}\) with the same \(\omega_b=U^{-2.90}, h_*=2.66\) yields the original \(U^{-2.22},U^{-2.60}\) final allowances. In particular after the prescribed support deletion, on retained normal pairs, \FitDisplay{
  1-\deg_{\rm frac}(yz)\le U^{-2.375}+d_{yz},\qquad
             \sum_z d_{yz}\le U^{-3.40}N .
} Keep the actual \(Q^+\) coupling and the H19 exceptional graph, using the sharper \(2U^{.2}q_0^2|F_{\rm exc}|\) on the exceptional square, \(|F_{\rm exc}|\le U^{.60}\), and \(20U^{-4}N\) on unused winners.

\subsubsection{2. Two new sparse steps}\label{src-local:Lower46:two-new-sparse-steps}

Apply \emph{A Weighted High Moment for Two Short Extensions}. The initial light estimate uses the \textbf{original}, undeleted assignment law. The latest relevant ordinary label either has one token already present in the prefix, or lies on both tokens, with the special shared-label cases paid by the true guest and link counts. The resulting \(U^{4.16}/N\) fits \(b_L/8\) at \(b_L=U^{-13.90}/v\). Keep the primary localization, \(b_H=U^{-5.35}/v\), \(S_J^{-1}<U^{2.621}\) and all \CalRef{43} clocks.

At lengths five and six use the new \(d=2\) ceilings. A small gain then forces \textbf{no new ordinary name}, but does not by itself bound the possible outside tokens over all assignments. Use the weighted ordered moment at \(h=1950\) on the same reached history: this order still has a full unconstrained ordinary-list test. A proposal with exceptional coefficient sum \(>U^{-.05}\) has total bad-bit probability, summed over such proposals, below \(\lambda N^{-350}\) per short test and entered round. Only in that test's auxiliary centering are these bits zeroed. All other parameters, including the original extra-removal coin probabilities, stay fixed. Pay both the conditional drift discrepancy and the probability of ever seeing the discrepancy; do not condition the actual experiment on its absence. This gives the stated low tails through order 1999, followed by the actual prescribed-position closure. In particular \(B^2b_L/S_J<U^{-4.157}/v\), the high union uses \(U^{4.08}v\), and the signed and two-hole exponents exceed \(N^{.16},N^{.11}\), respectively. Use \(\nu=U^{-2.61}\), \(\Pi<U^{4.72}\) and the \textbf{original} \(Q=U^{-2.375}\) degree option, giving the same \(U^{-2.36}\) list coefficient and \(U^{-3.17}N\) additive and pair bounds as \CalRef{43}. Thus its relative upper calculation applies without alteration.

\subsubsection{3. True companions and paths}\label{src-local:Lower46:true-companions-and-paths}

Use \emph{Accepted Secondary Spending with an Actual Companion Test} with all chronological and raw-probe rules of H19 §3. At the receiver the unfiltered initial secondary charge is bounded by \(8X^3\zeta N<10^{-660}N\); with a genuine distinct raw companion the bound is \(32p^h X^3\zeta N<10^{-743}N\), \(h\ge1\). The respective accepted upper charges \(10^{-610}N\) and \(10^{-700}N\) are different: use the latter only with an actual companion. For the analogous earlier secondary at repair the filtered compensator is \(48p^hXY\zeta N<10^{-725}N\). The opposite orientation is paid by the link bound. Use \CalRef{45}'s three witnessed allowances \(10^{-610},10^{-655},10^{-688}\) times \(N\), its weighted receiver threshold \(U^{-2.58}N\) and the same true total raw cap \(2.5\cdot10^{-578}N\). These give the required relative lower comparison; no unfiltered bound at the finest scale was used. Retain the separate \(J_1\) signed and marked repair tests, all unrestricted future-mate comparisons, and the marked fractional allowance \(10^{-780}N\).

Use (DE) with \(P_0 E/N\le U^{16.04}N^{-.997}<U^{-2.90}\), the actual \(N^{.58}\) delayed correction bound and both parity tails. The independent A deviation \(10^{-1750}N\) exceeds \(10^6N^{.58}\), is below \(a_A\Gamma 10^{-790}N/(10^{12}9^4)\), and its squared exponent after division by \(100N\) exceeds \(10^{750}\). For \emph{The Actual Reserve Menu Gives Local Path Order 4,256} use \(m=N-1\ge10^{4256}\): retain the A floor \(10^{-790}\), using \(10^{-665}\) only for the C tests, with actual cap \(R<10^{2116}\) in the finite window. For D/E the reserve common-neighbour tests are in the \textbf{inputs}, giving \(L_{\rm menu}=
10^3/(\delta_-p_-^2\sigma^3)\) at \(\sigma=10^{-7}\). The two invariant products with \(\sqrt\mu,\mu\) are unchanged. The real-rank rates \(.680,.226\) give unit and live exponents above \(10^{91},10^{27}\), respectively, and (W-D) costs less than 4251 decades. The same thicker crossing, paired G and local C and S requirements all fit. This proves the claimed common sufficient order. \(\square\)


\subsection{Physical-cost calibration}\label{src:Lower45}
The \hyperref[src:Lower15]{full input theorem} holds for \FitDisplay{
                       \boxed{n\ge10^{4480}}.
} Use \(N=2n+1,\ m=N-1\). Above \(N=10^{8100}\) apply \CalRef{44}; otherwise use \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad U^{20}\le N\le10^{8100},\quad
 v=\log N\le N^{.00090},\quad x=6,\quad T=U^{-6}N/v,\\
 w=3.77,\quad \eta=U^{-3.77},\quad
 K=\lceil100/\eta\rceil<U^{3.779},\qquad B=2K+2<U^{3.781}.
 \end{gathered}
} Indeed \(\log_{10}(4480\log 10)<4.014<.00090(4480)\). Retain \CalRef{43} split, true stocks, all ownership, exceptional and prelisting rules and both directions of its relative physical comparison. Use \(X=8.5\cdot10^{41},Y=10^{105}\) on \textbf{both} branches, \(a_A=3\cdot10^{-576}\) on P, and inflate pin offers by \(1+U^{-4.30}\); no other offer changes.

\subsubsection{1. Actual signs and supports}\label{src-local:Lower45:actual-signs-and-supports}

Use \emph{A Larger Surplus and the True Tagged Cost at Height Twenty} and \emph{Two-hole Transfer at Height 20} (H20) §§1--2. They retain the coupled paired-slot law, separate old, unweighted and optional tests, and signed probes of \CalRef{44}. Use \FitDisplay{
 D,B_0\le U^{9.789}v,\qquad
 (V_b,V,R_h)=(U^{6.25},U^{10.20},U^{10.16})N^{.0019},
} so \(A_p D/N<U^{-4.669},\ V/N\le U^{-9.762},\
W/N\le U^{-5.23}\), \(C_*/N<U^{-5.20}\). The pin accuracies are \((\rho_0,\rho_D,\rho_E)=(U^{-4.55},U^{-4.14},U^{-3.91})\); in particular \(2\rho_0<U^{-4.30}\), and the inflation was included in the initial law, not treated as a denominator fluctuation. The restored pin bracket is below \(U^{-3.33}\). Use \(\omega_g=U^{-8.43}\), \(\tau_{\rm main}=U^{-9.27}\), the separate old bounds \(U^{-7.65},U^{-5.97}\), and centered \(U^{-6.35}N\) on late secondaries for (T2) below \(U^{-4.60}\). Retain both small meeting arrays. Only the unweighted link precursor uses \(U^4\omega_g\); other tests keep \(U^{5.5}\omega_g\). In particular the link degree bound \(2\zeta N\), \(\zeta=10^4\eta\), is obtained before the subsequent rare-spending test.

Crucially the actual suppressed two-site term carries at most one secondary, so the summed loss uses \(2YX^6\), not \(2UX^6\). The resulting integrated geometric bound is \(U^{-3.50}\); the separate supplementary bracket in H20 is \(<U^{-3.55}\). With \(\omega_b=U^{-2.90}\), \(h_*=2.66\), the unchanged signed orientations and \(8\lceil100U^5\rceil X^6
U^{-9.27}\) at message restoration, H20 gives the same upper feasibility and the actual post-deletion lower input \FitDisplay{
     1-\deg_{\rm frac}(yz)\le U^{-2.375}+d_{yz},
      \qquad \sum_z d_{yz}\le U^{-3.40}N.
} Keep the separate deterministic exceptions and independent upper graph of \CalRef{43}: \(Vq_0/N<U^{-3.73}\), unused winners cost at most \(20U^{-4.30}N\), and \(200U^4 V/N<a_A/2\).

\subsubsection{2. Two-hole matching}\label{src-local:Lower45:two-hole-matching}

Apply \textbf{row A only} of \emph{Height 20: Ordinary and Two-hole Matching Inputs at X=6}; its alternative reciprocal is not needed. Use the same \(b_H=U^{-5.35}/v\), localized heavy floor \(U^{-4.8}\), \(b_L=U^{-14.02}/v\), and \CalRef{43} clocks \FitDisplay{
 \lambda=U^{-7.9},\quad J=\lceil2.62\log U/\lambda\rceil,\quad
 \beta_j=U^{-2.65}S_j^{-.82},\quad S_J^{-1}<U^{2.621}.
} The light start \(U^{5.952}/N+U^{24}/N^2\) is below \(b_L/8\) using \(v<U^{.020}\). Through length 99 use slope \(.325\), sparse exponents \(.195,.525\) and restricted exceptions \(.88,1.90\). At \(d=2,l=6\) the true \(6KT\) bound gives numerator exponent \(<13.987\) against \(20(.700)=14\). The three propagation margins use \(20(.325-.001)-6.460=.020\), \(20(.195-.001)-2.700=1.18\) and \(B^2 b_L/S_J<U^{-3.827}/v\). In the position-induced crossing and high lists \(U^{3.80}v>(10B+40)v\) still pays the union. Retain the unit credit proof and centered signed tolerance \(U^{-2.86}N\) with exponent \(>N/U^{15.82}>N^{.20}\). This gives \(\nu=U^{-2.61}\), \(\Pi<U^{4.72}\), and the \emph{One- and Two-hole Tests Via a Backward Payment} comparison on the specified one-hole supports and two distinct physical tokens, hence \CalRef{43}'s upper comparison. Do not charge an absolute vacancy tolerance to the order-four raw neighbourhood.

\subsubsection{3. Lower comparison, marks and terminal floors}\label{src-local:Lower45:lower-comparison-marks-and-terminal-floors}

Follow H20 §3, changing the three companion-qualified repair allowances in \emph{Relative Raw Losses During Genuine Repairs} to \(L_1=10^{-610}N,\ L_2=10^{-655}N,\ L_3=10^{-688}N\). The larger last allowance pays \(12XY\zeta<4\cdot10^{-693}\). The true weighted receiver cap remains \(U^{-2.58}N\). Use \emph{Local Path Order 4,480 and the Smaller-rank Spending Test} §2: \(8X^3\zeta<10^{-713}\), centered \(10^{-712}N\) and exponent \(>N/10^{4210}\) give the actual accepted-secondary charge \(<10^{-700}N\). Adding the deterministic earlier losses still fits \(E_{h+1}\) in the relative entrance, including \(E_4>10^{-683.81}N\). Order one retains the total raw cap \(2.5\cdot10^{-578}N\). Use the true marked fractional allowance \(10^{-865}N\), the separate small-support \(J_1\) signed and repair proofs, and all \CalRef{43}'s unrestricted \(J_1\) tests including future mates, with unmarked two-free comparisons kept.

Use (DE) at \(P_0E/N\le U^{16.42}N^{-.997}<U^{-3.51}\) with both parity tails. The independent deviation \(10^{-1778}N\) exceeds \(10^6N^{.6}\), is below even \(a_A\Gamma10^{-835}N/(10^{12}9^4)\), and its squared exponent after division by \(100N\) exceeds \(10^{920}\). Keep the actual \(10^{-790}\) path support and pay deterministic edits separately as in \CalRef{44}. Use \emph{Local Path Order 4,480 and the Smaller-rank Spending Test} §1 at \(m\ge10^{4480}\): D/E pair and rank parameters \(.6873,.2304\) give \(368.4861<.0823(4480)=368.704\), and unit and live exponents greater than \(10^{8.31}\) and at least \(10^{8.192}\), respectively, at the endpoint. The retained paired signs, thicker crossing and fourth-role fibre rule apply; local C and S floors remain \(10^{1800}\) and \(10^{2400}\). This proves the stated common cutoff. \(\square\)


\subsection{Unweighted matching calibration}\label{src:Lower44}
For the \hyperref[src:Lower15]{full input} it suffices to have \FitDisplay{
                         \boxed{n\ge10^{4704}}.
} Take \(N=2n+1,\ m=N-1\). Use \CalRef{43} above \(N=10^{8100}\); below it take the same actual stocks, two-hole physical entrance, nominal prices, supplies and earlier-later order as \CalRef{43}, now with \FitDisplay{
 U=10^{224},\quad U^{21}\le N\le10^{8100},\quad
 v=\log N\le N^{.0009},\quad x=6,\quad T=U^{-6}N/v,\quad
 w=4,\quad\eta=U^{-4}.
} Here \(\log_{10}(4704\log10)<4.04\). Thus \(K=\lceil100U^4\rceil<U^{4.009},\ B=2K+2<U^{4.011}\). Use \(X=8.5\cdot10^{41},Y=10^{105}\) on both branches, and \(a_A=3\cdot10^{-576}\) on P as before.

\subsubsection{1. Geometry and actual lower exposures}\label{src-local:Lower44:geometry-and-actual-lower-exposures}

Use \emph{The Unweighted Link Precursor at Height 21} and the lower row of \emph{Reviving the Signed Normal Pressure at the Two-hole Heights} (H22). Keep the same \emph{Two Grouped Accuracies and Signed Slot Probes at Height 22} §4 lists, orientations, signed role corrections, optional slot, whole-mate comparisons and raw backup witnesses. Use \(B_0,D\le U^{10.019}v\) and \((V_b,V,R_h)=(U^{6.25},U^{10.45},U^{10.42})N^{.0019}\). The actual degree, spoil and crop conditions are those of H22 §1. In particular \FitDisplay{
 V/N\le U^{-10.5101},\quad
 A_pD/N<U^{-5.158},\quad W/N<U^{-5.848},\quad
 C_*/N<U^{-5.80},\quad
 3(T/N)V(V+R_h)/N<U^{-6.0}.
} The unmodified pin lists retain unnormalized indicators: their absolute stop \(U^{.03}\) and point range \(U^{.03}D/N\) give the improved later variance. Use \((\rho_0,\rho_D,\rho_E)=(U^{-5.04},U^{-4.56},U^{-4.16})\), restored bracket \(<U^{-3.58}\), pin surplus \(U^{-5}\), \(\tau_{\rm main}=U^{-9.52}\) and \(\omega_g=U^{-8.90}\). The old comparison still has preliminary \(U^{-7.65}\) and final (DS) \(U^{-5.97}\). At (T2) and later secondaries use centered \(U^{-6.70}N\) on the actual \(K,Y\), retaining (T2) below \(U^{-5.24}\).

Only on the positive conditional \textbf{unweighted} link precursor use \(U^4\omega_g\) as in \emph{The Unweighted Link Precursor at Height 21} §5. In that comparison the child shadow with at most two direct factors costs \(2XY^2\); there is no additional transition or slot there. Include the two small meeting arrays with their own stops. This gives the same \(2\zeta N\) link cap at a host, with \(\zeta=10^4\eta\). Do not apply this smaller multiplier to the optional slot, the restored physical hit or the signed lower terms. For these retain \(U^{5.5}\omega_g\) and the separate H22 budgets. In the integrated suppression cost the \(W\) term has power at most \(1+6(.188)-5.848=-3.720\) before fixed constants. The bound \(U^{-3.65}\) suffices. Thus H22 §§2--4 give \CalRef{43}'s upper credit, \FitDisplay{
 1-\deg_{\rm frac}(yz)\le U^{-2.375}+d_{yz},
      \qquad\sum_z d_{yz}\le U^{-3.40}N
} on retained normal pairs, and \CalRef{43}'s independent upper graph and separate exceptional graph. Again no averaged degree inequality substitutes for the signed comparisons.

\subsubsection{2. Matching and terminal ledger}\label{src-local:Lower44:matching-and-terminal-ledger}

Apply \emph{Two-hole Ordinary Matching with Shorter Atoms} with \emph{Ordinary Matching for the Two-hole Comparison}'s same clocks, heavy tests, weighted deletion and signed support, changing \(b_L=U^{-14.74}/v\). Use the actual \(U^{6.19}/N+U^{24}/N^2\) light start; the divisor through a localized heavy pair is \(U^{-4.59}\). Through size 99 take all low lists with slope \(.321\) and exceptions \(.175,.51,.88,1.84\). In particular the two restricted exits have gaps \(.404,.407\), and the six-list check is \(21(.716)>28.96-8-6+\log_U24\) using the actual \(6KT\) count. At size 99 and above use the prescribed-position crossing and high hierarchy with \FitDisplay{
 B^2b_L/S_J<U^{-4.097}/v,\qquad
 21(.58-.001)-2.621-4.011-.048=5.479.
} The second high exponent \(U^{4.03}v\) still dominates \((10B+40)v\). The unit variance stays below \(257b_H/S_k\) and the centered signed exponent exceeds \(N^{.24}\). This retains all \CalRef{43}'s tests with \(\nu=U^{-2.61}\), \(S_J^{-1}<U^{2.621}\), \(\Pi<U^{4.72}\), including the appropriate light bound and degree changes for \emph{One- and Two-hole Tests Via a Backward Payment}.

Use the same two-hole upper and true raw lower comparisons of \CalRef{43} §3. The separate rare-spending, \(J_1\) signed and witnessed-repair proofs admit these rates: \(8X^3\zeta<10^{-765}\), the true receiver threshold is \(U^{-2.58}N\), and the larger-relation bound is used only as in H22 §5. The \(J_1\) forecasts still include all distinct pairs for its anchor-plus-one-free test, and its unmarked two-free tests are retained. Use (DE) with \(P_0E/N\le U^{17.26}N^{-.9972}<U^{-3.68}\); both parity tails exceed the required powers. The smaller independent deviation \(10^{-1830}N\) satisfies \(10^6N^{.6}<10^{-1830}N\) and its squared exponent after division by \(100N\) exceeds \(10^{1040}\).

Use \emph{A Conditional 4,500-decade Local Path Floor} in the relative paired entrance. In particular set \(b_{\rm loc}=10^{-790}\); the preceding smaller independent deviation is below its \(d_A N\) at the actual \(a_A\), and the deterministic edits are paid separately. Use the true paired cap and sign calculation, the unchanged real D/E exponents, the thicker crossing and the fourth-role fibre rule. Now \(m\ge10^{4500}\); the untouched local C and S floors are also met. \(\square\)


\subsection{Witnessed-vacancy calibration}\label{src:Lower43}
For the \hyperref[src:Lower15]{full input}, it suffices to have \FitDisplay{
                         \boxed{n\ge10^{4928}}.
} Write \(N=2n+1,\ m=N-1\), and use \CalRef{42} directly if \(N>10^{8100}\). In the remaining window take \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad U^{22}\le N\le10^{8100},\quad
 v=\log N\le N^{.00085},\qquad x=6,\quad T=U^{-6}N/v,\\
 w=4.12,\quad \eta=U^{-w},\quad \zeta=10^4\eta,\quad
 e=\eta/1000,\quad K=\lceil100/\eta\rceil<U^{4.129},\quad
 B=2K+2<U^{4.131}.
 \end{gathered}
} The logarithmic bound follows from \(\log_{10}(4928\log10)<4.06\). Keep the actual thicker path and S stocks, eligibility order, short-bridge promotions and true \(X=8.5\cdot10^{41},Y=10^{105}\) offers of \CalRef{42}. On P change the actual surplus to \(a=a_A=3\cdot10^{-576}\): the physical protection has probability \(p-2a\), the raw guest masks \(u_i+a\) with the same pairing, and the normal target is \(r(y,z)-p+a\). Keep \(\Gamma=10^{-343}\), \(\delta_-=.5\cdot10^{-40}\), \(p_-=1.12\cdot10^{-84}\) and the original pin surplus \(U^{-5}\). In particular \(3/Y<(p-2a)/2\), \(2X^5<Y^2\), and the larger raw mask costs still fit the two protection margins.

An absolute error \(4aN\) is now \textbf{too large} for a four-physical-factor test. We use one-hole tests on a fixed raw support, pair-hole tests without any other conditions, and a separate upper bound on real spending when the other required raw addresses are present. None of these is deduced from the number of unfilled edges.

\subsubsection{1. Generating the ordinary input}\label{src-local:Lower43:generating-the-ordinary-input}

Use the upper row of \emph{Reviving the Signed Normal Pressure at the Two-hole Heights} (H22) with \emph{Two Grouped Accuracies and Signed Slot Probes at Height 22} (SP). Use both exposures of the earlier pin comparisons with the actual earlier link and degree stops (no multiplicity saturation), the local ordinary support and the full earlier-label backup rule. Keep \(\bar K=\lceil100U^5\rceil\) only for numerical message allowances. The stock and path-spoil comparisons of H22 §1 hold; the exceptional guests still cost less than \(\lambda_-N/2\). In the notation of SP, \FitDisplay{
 \begin{gathered}
 (V_b,V,R_h)=(U^{6.25},U^{11.04},U^{11.02})N^{.0018},\\
 B_0,D\le U^{10.139}v,\qquad
 A_pD/N<U^{-5.393},\quad W/N<U^{-6.591},\quad C_*/N<U^{-6.54}.
 \end{gathered}
} Thus the unweighted geometric losses are \(<10U^{-10.90}\), and the larger relation used in the optional-slot test has fraction at most \(U^{-5.70}\). Use SP's link comparison at \(U^{-9.72}\) and the remaining grouped tests at \(U^{-9.45}\), with the conditioned raw shadow-vector estimate for the three-direct upper only. The later squared power is at most \(21.902\), using the exceptional main deviation \(U^{-8.69}N^{-.0002}\). The main tolerance is \(U^{-9.80}\); (T2) and final (DS) cost \(U^{-5.90},U^{-5.97}\) respectively. Keep \((\rho_0,\rho_D,\rho_E)=(U^{-5.15},U^{-4.73},U^{-4.30})\). These pay the restored pin bracket \(U^{-3.72}\), the unweighted link comparison, both separate meeting arrays and the true receiver pretests with the preliminary optional slot fixed before the relevant trial.

In H22 §2 keep the \(400N\) basic and \(10N\) restored stops, the latter at the fully weighted primary hit, at precisions \(U^{-2.90}\) and \(U^{-2.66}\). For the separate link charge use the more accurate precursor; this gives at most \(2\zeta N\) incident links \textbf{at a host across all guests}. The slot/S and physical/degree scalar costs are \(<U^{-2.22}\) and \(<U^{-2.60}\); the latter is below \(a/1000\). Pay the upper structural terms separately as in H22 §1, using the \(X^4\) envelope only for P's upper consolidation, not as an actual physical reciprocal.

For the lower comparison prelist the two orientations and subclasses in SP §4. At internal edges integrate the later secondary before replacing the earlier primary, counting the actual lost terms on that later trial. At primary edges retain the extra normal slot; omit bridges, meeting primaries and the indicated meeting children on the lower side at their ideal costs. No three-direct upper is reversed. At a vetoed mixed address charge the omitted mass by the integrated row bound rather than averaging it there. Thus SP §4 supplies \(U^{-4.40}\) to H22 §3. Applying the two-sided weighted comparison there gives, on retained normal pairs after the negligible support deletion, \FitDisplay{
  1-\deg_{\rm frac}(yz)\le U^{-2.375}+d_{yz},\qquad
  d_{yz}\ge0,\qquad \sum_z d_{yz}\le U^{-3.40}N.
} Indeed \(Xa=2.55\cdot10^{-534}<U^{-2.375}=10^{-532}\); the separate structural and centered errors fit the remainder. This uses the deterministic ideal comparison and its signed corrections, \textbf{not} a lower bound inferred from the upper degree estimate.

\subsubsection{2. Upper graph and the actual matching}\label{src-local:Lower43:upper-graph-and-the-actual-matching}

Use H22 §4's coupling before the ordinary matching. The cohub loss is bounded by \(V_bq_0\), and the exceptional square by \(Vq_0\) per host. These are not charged as the square of the larger old count. Off the additional exceptional pairs the preliminary vacancy satisfies \(v_f\le r(y,z)+1/N+200U^4V/N<r(y,z)+a\). Take \(Q^+\) to contain \(Q\) and all addresses where the fresh physical uniform is at most \(2Xa\). Its independent density is at most \(p+2Xa<p+10^{-500}\). Include the unused retained pin winners and other sparse deletions in H22's exceptional graph of maximum degree \(<U^{-3.40}N/8\). Outside it every true residual edge outside \(Q^+\) must be an uncovered normal token.

Prelist the mixed supports on \(Q,Q^+\), the actual normal one- and two-hole lists, and the raw companion and missed tests before their respective sampling operations. Use \emph{Ordinary Matching for the Two-hole Comparison} with \FitDisplay{
 \begin{gathered}
 b_H=U^{-5.35}/v,\quad b_L=U^{-15.56}/v,\quad
 \lambda_{\rm bulk}=U^{-7.9},\quad
 J=\lceil2.62\log U/\lambda_{\rm bulk}\rceil,\\
 \beta_j=U^{-2.65}S_j^{-.82},\quad
 U^{2.62}\le S_J^{-1}<U^{2.621},\quad \nu=U^{-2.61}.
 \end{gathered}
} Keep all low lists through 99 at slope \(.312\), sparse \(.18,.50\), restricted \(.88,1.84\), and use \emph{Position Induction at the Smaller Ranks} above, including the boundary. Here \(B^2b_L/S_J<U^{-4.677}/v\); the low and high gains after division by \(v\) have respective powers at least \(.0442,5.938\) before taking the light variance minimum. The signed exponent exceeds \(N^{.28}\) at centered \(U^{-2.86}N\). The actual unit, weighted support and proposal comparisons, in particular \(\Pi<U^{4.72}\), hold on the same entered process.

In \emph{One- and Two-hole Tests Via a Backward Payment} use the backwards active payment, distinguishing a retired-unmatched token from a covered one. The two tested physical tokens are light, and their shared mark probability is bounded by \(\lambda_{\rm bulk} b_L/S_j\). The degree change \(\beta_j/8\) and the exceptional loss summed in the two orientations fit that lemma. Consequently one normal hole on a list of length \(m'\le2(2p)^{k-1}N\) costs at most \(U^{-2.36}m'+U^{-3.17}N\); pairs of holes cost \(U^{-3.17}N\) on the unfiltered pair list. Later payments can only reduce these upper counts.

\subsubsection{3. Actual expenditures and local closure}\label{src-local:Lower43:actual-expenditures-and-local-closure}

Apply \emph{An Upper Test for Rare Physical Spending in the Ordinary Matching} to the secondary class. Its starting mass at the receiving host is at most \(8X^3\zeta N<10^{-765}N\), by the host link cap and raw column bound. The accepted payment is at most \(10^{-735}N\). Keep the atom-start order of \emph{Relative Raw Losses During Genuine Repairs} (WR), including the prelisted raw tests from SP §4 at the real addresses and opposite mates. Suppress repeated addresses, paying separately the cases with the earlier fixed host itself secondary and those with a conflicting secondary at another prescribed center. The larger-relation cost uses \(400XYU^{-5.70}<10^{-1100}\). WR's actual new-position stop has charge at most \(2U^{-2.58}N\); the companion-filtered payments are at most \(10^{-610-45(h-1)}N\) with \(1\le h\le3\). Together with the prior payments of H22 §5 these give the raw-loss condition on every required spoke. The aggregate raw use is below \(2.5\cdot10^{-578}N<aN/100\).

Now apply \emph{Relative Mixed Physical Tests at the Paired Path Entrance}. At \(k\ge2\) physical factors its error unit is \(\Gamma p_-^k\delta_-^{4-k}N/10^5\). The two normal-hole bounds pay the upper excess, and the actual witnessed raw comparison pays the lower loss. Trim conditionally inside the qualified sets, counting a repeated paired index only once. At order one the \(4aN\) comparison still suffices. For \(J_1\) keep the separate unmarked two-free and anchor-plus-one-free forecasts \textbf{including future mates}. Use \emph{Signed and Actual Repair Tests on the Small Group} §1 on the single-slot signed tests, WR §3 for true repairs and H22's fractional forecast. Their combined error \(<10^{-715}N\) meets \(5\cdot10^{-656}N\). For the other groups the larger forecasts admit the ordinary two-sign and missed estimates. These are estimates on actual placements, not independence assumptions on final labels.

Use H22 §5 for (DE), both parity tails and the separate \(10^{-1830}N\) deviation, retaining the actual proposal cap and separately charged \(N^{.7}\) edits. In particular \(P_0E/N\le U^{17.26}N^{-.9972}<U^{-4.67}\). The \emph{thicker path} argument, including its actual crossing and paired-fibre rules, and the S completion now apply on the same resources. The local floors \(n\ge10^{1800},N\ge10^{2400}\) and \(m\ge10^{4900}\) hold. \(\square\)


\subsection{Larger direct-offer calibration}\label{src:Lower42}
For the \hyperref[src:Lower15]{full input} it suffices to have \FitDisplay{
                        \boxed{n\ge10^{5152}}.
} Use \(N=2n+1,\ m=N-1\). For \(N>10^{8100}\) use \CalRef{41} directly. Otherwise take \FitDisplay{
 U=10^{224},\quad U^{23}\le N\le10^{8100},\quad
 v=\log N\le N^{.0008},\quad x=7,\quad T=U^{-7}N/v.
} Indeed \(\log_{10}(5152\log 10)<4.08\). Keep \CalRef{41}'s stock, terminal scheme and order, including the thicker \(J_1\) rows and their unrestricted tests, but use \FitDisplay{
 w=4.28,\quad\eta=U^{-w},\quad e=\eta/1000,\quad\zeta=10^4\eta,
 \quad K=\lceil100/\eta\rceil<U^{4.289},\quad B=2K+2<U^{4.291},
 \quad X=8.5\cdot10^{41},\quad Y=10^{105}.
} Use the three actual direct, secondary and backup physical offers \(1/Y\) on both branches. This changes neither the ambient raw law nor the paired slot law: \(3/Y\) fits inside both \(\chi/2\) and \((p-2a_A)/2\), where \(a_A=3\cdot10^{-688}\). Moreover \(2X^5<Y^2\). Only in the P structural upper bound use the envelope \(X^4\) for \(Y\); it does not determine any true sampling density.

\subsubsection{1. Generating the weighted assignments}\label{src-local:Lower42:generating-the-weighted-assignments}

Apply \emph{A Smaller True Auxiliary Reciprocal at Height 23} and \emph{The Thinner Physical Coloring at Height 23} at these common parameters. Use the actual smaller \(K\) in all structural and degree counts, keeping \(\bar K=\lceil100U^5\rceil\) for the conservative message allowance. Retain short-bridge promotion and the full degree and link stops. With \(B_0,D\le U^{11.309}v\) and \((V_b,V,R_h)=(U^{7.25},U^{11.60},U^{11.565})N^{.0017}\), the same stock and spoil guards hold. In particular the exceptional guest loss is below \(\lambda_-N/2\). The entrance estimates give \(A_pD/N<U^{-5.223}\), \(W/N<U^{-6.421}\), \(C_*/N<U^{-6.38}\).

Use the actual support conditioning of \CalRef{41} on the raw shadow means only for the three-direct comparison; its variance is now at most \(U^{1.79}/N\). The paired factors are kept in the other comparisons. The nonpin squared estimates after the raw step cost at most \(U^2/N\) before read allowances. The old-image comparison likewise uses the first absolute moment. Take grouped tolerance \(U^{-10.02}\), main message tolerance \(U^{-10.10}\), and the stripped, direct and mixed pin tolerances \(U^{-5.15},U^{-4.73},U^{-4.30}\). These give the same \(U^{-5}\) pin surplus, the link comparison \(2X\rho_D+\rho_0<10^{-20}\eta\) and restored bracket below \(U^{-3.72}\). Include (DS) at \(U^{-5.97}\), (T2) at \(U^{-5.78}\), both small meeting charges and the later-secondary estimate with the true \(Y\). Hence the small link and separate fully restored first-pair stops of \emph{The Thinner Physical Coloring at Height 23} apply. In particular the slot/S and physical/degree errors are \(<U^{-2.72}\) and \(<U^{-3.10}\) respectively. The two structural costs \(2\cdot10^8X^6\zeta\) and \(2\cdot10^{14}X^2Y^3\zeta\) are below \(3\cdot10^{-693}\) and \(10^{-538}\); the former is smaller than \(a_A/1000\).

\subsubsection{2. Ordinary matching}\label{src-local:Lower42:ordinary-matching}

Apply \emph{Height 23: Ordinary Credits and Low Lists at X=7} and \emph{Position Induction at the Smaller Ranks}. Keep \CalRef{41}'s unit schedule, localized heavy divisor convention, weighted support tests and negligible nonrenormalized deletion: \FitDisplay{
 b_H=U^{-6.35}/v,\qquad b_L=U^{-16.25}/v,\qquad
 \lambda_{\rm bulk}=U^{-8.4},\quad
 J=\lceil3.12\log U/\lambda_{\rm bulk}\rceil,\quad
 \beta_j=U^{-3.15}S_j^{-.82},\quad S_J^{-1}<U^{3.121}.
} The leading light pair start is \(U^{6.47}/N\) with \(U^{24}/N^2\) also allowed, and the heavy extension ratio is at most \(U^{-5.10}\). In the low initialization at \(d=3,l=7,i=1\), the compulsory guest slot and internal edge give \(2\sum_A|A|^3\le2NK^2\) choices in that guest. The unrounded \(i=0\) comparison is \(23(1.365-.0008)>31.31\); the generic \(d=7,i=1\) one is \(23(7\cdot.346-.0008)>16.73+8(4.860)\).

Use all low lists through 99 with slope \(.327\), sparse \(.21,.54\) and restricted \(.88,1.90\). The two restricted exits have gaps \(.428,.389\). Use the same one-step crossing from 99 and the same prescribed-position closure from 100, with no added survival price for the static data. Indeed \(K<N^{.203}\), \(3.121+.02<.14(23)\) and \FitDisplay{
 23(.58-.001)-3.121-4.291-.048=5.857,\qquad
 B^2 b_L/S_J<U^{-4.547}/v .
} For this last bound use the variance in \emph{Position Induction at the Smaller Ranks} directly as in \emph{Height 23: Ordinary Credits and Low Lists at X=7} §3: the second high exponent \(U^{4.48}v\) dominates the full \((10B+40)v\) union. The ordinary low power after division by \(v\) gains \(23(.327-.0008)-7.460=.0426\). The unit variance stays below \(257b_H/S_k\), and the signed exponent at \(U^{-3.36}N\) exceeds \(N/U^{16.82}>N^{.26}\). Thus \(\nu=U^{-3.11}\) and the actual proposal bound \(\Pi<U^{4.8}\) suffice on this same process.

\subsubsection{3. Rejoining the terminal arguments}\label{src-local:Lower42:rejoining-the-terminal-arguments}

Use the preliminary optional slot, not a future-eroded tag, in the backup comparisons. The actual \(U^{-3.08}N\) receiver stop and the marked row and column chords of \CalRef{41} hold by \emph{The Thinner Physical Coloring at Height 23} §3. In particular \(8YX^3\eta<2\cdot10^{-725}\) and the raw spend stays below \(2.5\cdot10^{-690}<a_A/100\). For the two signed marked terms and actual repairs use \FitDisplay{
 2\nu+10^{-776}+10^{-1040}+N^{-300}<5\cdot10^{-697}
 <\Gamma\sigma_{1,-}^2\delta_-^2/100,\qquad
 4a_A<\Gamma p_-^4/10^8,\quad\Gamma=10^{-343}.
} Use (DE) with \(P_0,P_1<U^{7.22}v,\ E\le V,\ H\le U^{-6}N,\
 R_q\le8V\). Now \(P_0E/N<U^{-4.12}\) and both parity exponents still exceed \(N^{.5}\). For the smaller independent deviation and its \(10^6N^{.6}\) cost use the \(10^{-2000}N\) comparison in \emph{The Thinner Physical Coloring at Height 23} §4; retain the separately paid \(N^{.7}\) edits of \CalRef{41}. Thus all hypotheses of the same thicker-path discrepancy and paired fourth-role argument and of the same S terminal proof hold. The local requirements \(n\ge10^{1800},\ N\ge10^{2400},\ m\ge10^{4900}\) are met. \(\square\)


\subsection{Shorter-rank calibration}\label{src:Lower41}
For the \hyperref[src:Lower15]{full input} it suffices to have \FitDisplay{
                        \boxed{n\ge10^{5376}}.
} Write \(N=2n+1,\ m=N-1\). Apply \CalRef{40} directly above \(N=10^{8100}\). Below this take \FitDisplay{
 U=10^{224},\qquad U^{24}\le N\le10^{8100},\qquad
 v=\log N\le N^{.0008},\qquad x=7,\quad T=U^{-7}N/v .
} The logarithmic inequality follows from \(\log_{10}(5376\log10)<4.10\). Keep \CalRef{40}'s \textbf{actual} stock in both branches, including the thicker \(J_1\) rows, \(a_A=3\cdot10^{-688}\), \(\Gamma=10^{-343},\ X=8.5\cdot10^{41},\ Y=10^{120}\), and the same time and exposure order. We change the structural cut and the lists used to prove ordinary matching. We also use a conditional calculation on the initial colors; we do not replace any later matching by independent choices.

\subsubsection{1. Geometry and concentration}\label{src-local:Lower41:geometry-and-concentration}

Use \emph{Conditioning on the Direct Spoke Colors at Height 24} (ED) and \emph{Scalar Transfer at Height 24} (H24) at \FitDisplay{
 w=4.45,\quad\eta=U^{-w},\quad e=\eta/1000,\quad
 \zeta=10^4\eta,\quad K=\lceil100/\eta\rceil<U^{4.459},
 \quad B=2K+2<U^{4.461}.
} Keep \(\bar K=\lceil100U^5\rceil\) only in the numerical message allowance. Construct the roles with this actual \(K\) and preserve the short-bridge promotions, earlier link and degree stops, both proximity conventions, paired exposures, optional backup labels and unrestricted \(J_1\) tests of \CalRef{40}. No bound on the multiplicity of linked image pairs is needed. Both absolute spoil estimates hold by H24 §1; in particular the exceptional guest loss is still below \(\lambda_-N/2\), and \(B_0+4N/K+4q_0<\theta N/10^6\).

Use ED §1 with \(V_b,V,R_h=(U^{7.25},U^{12.12},U^{12.08})
N^{.0017}\), and \(B_0,D\le U^{11.754}v\). In particular \(A_pD/N<U^{-5.477},\ W/N<U^{-6.475},\
 C_*/N<U^{-6.43}\). For the three-direct upper, the possible centers are nonhub images for their guest: its hull neighbors at hubs are old and its off-hull exits are pins; a tested new-host image may not occupy a hub slot in that guest. Omit the centers from the variable domain. Condition at the raw step on the vector of \textbf{true} shadow expectations used by ED. Its physical arguments are disjoint from the three-direct variables, since any common edge would require a center to be a guest hub or to be the variable label in this vector. Paired raw slots in \(J_0\) are different resources. The conditional variance is at most \(4X^2Y^3/N\). Use the ordinary raw oscillation estimate separately for the vector mean. At later stages count the already observed direct support, with the two-direct nonpin range \(2XY^2\) on the required lists: the predecessor test keeps the child and optional slot coefficients outside, while the ordinary primary averages against a normal physical edge have at most one direct tag. For pin lists use ED §4's stripped and tagged stops, including the crossing exposure.

Consequently keep the pin surplus \(U^{-5}\) and the same three pin tolerances as \CalRef{40}. Use \(\omega_g=\tau_{\rm main}=U^{-10.4}\), (T2) at \(U^{-5.8}\) and (DS) at \(U^{-5.97}\). For the old smoothing use the absolute first moment against the independent proposals, not a second maximum-range factor. The reverse and forbidden-domain terms are below \(U^{-6.65},U^{-6.40}\). Use the real \(Y\) in the meeting comparison, \(10^3YX^6 K/T<U^{-10.54}\). The small-link chords (including both meeting arrays), the \(400N\) basic and \(10N\) fully restored primary stops, and the aggregate degree calculation now have the H24 §2 bounds. Thus the ordinary slot/S and physical/degree budgets stay \(<U^{-2.72},<U^{-3.10}\), respectively. At \(\zeta=10^{-992.8}\) the two structural contributions are \(2\cdot10^8 X^6\zeta<1.2\cdot10^{-733}\) and \(2\cdot10^{14}X^2Y^3\zeta<10^{-534}\); these pay the same distinct P and S requirements.

\subsubsection{2. The entered laws}\label{src-local:Lower41:the-entered-laws}

Use \emph{Height 24: Ordinary Low Lists at X=7} with \emph{Position Induction at the Smaller Ranks}. Keep the localized heavy ceiling of \CalRef{40}, change \(b_L=U^{-17.15}/v\), and retain the weight schedule \FitDisplay{
 b_H=U^{-6.35}/v,\qquad \lambda_{\rm bulk}=U^{-8.4},\quad
 J=\lceil3.12\log U/\lambda_{\rm bulk}\rceil,\quad
 \beta_j=U^{-3.15}S_j^{-.82},\quad S_J^{-1}<U^{3.121}.
} The leading light start is now bounded by \(U^{6.70}/N\), with the remaining \(U^{24}/N^2\) also allowed. The heavy extensions have the factor \(U^{-6}\). At \(d=2,l=4,i=1\) the case without a slot has two attachments: the two anchor names alone need not determine a guest, but there is at most one connecting component for them per guest, and both prescribed attachment positions are fixed inside each. This gives the required \(O(NK)\) count with the old bounded orientation choices.

Through length 99 use all low lists with ordinary slope \(.321\), sparse \(.205,.528\), restricted \(.88,1.90\). In particular both restricted exits have gap at least \(.347\). The centered low-list exponent divided by \(v\) gains at least \(U^{.0548}\) on the ordinary part and \(U^{1.5808}\) on the sparse part. From the update at 99 use the actual position-induced closure with \(\alpha=.14l+.645(t+u)\). Indeed \(K\le N^{.203}\), \(3.121+.02<.14(24)\), and \FitDisplay{
 24(.58-.001)-3.121-4.461-.048=6.266,\qquad
 B^2b_L/S_J<U^{-5.107}/v .
} The drift bound and high-list union follow on the same entered rounds. No survival factor is added for an atom index that is not a token of the list.

The unit variance stays below \(257b_H/S_k\). For the signed estimates use \(\lambda_{\rm bulk} N/B>N^{.46}\) and \(N/U^{16.82}>N^{.29}\) at the same centered tolerance. Thus \(\nu=U^{-3.11}\) and the true \(\Pi<U^{4.72}\) are retained, with all actual weighted and marked tests and the nonrenormalized preliminary deletion of \CalRef{40}.

\subsubsection{3. Closing the altered transfer}\label{src-local:Lower41:closing-the-altered-transfer}

The weighted missed receiver still uses the preliminary upper slot before each relevant exposure. Its actual \(U^{-3.08}N\) stop, marked row and column laws and \(10^{-776}N\) chord follow by H24 §3 and H26 §3. In particular \(8YX^3\eta<10^{-750}\), so the total spent raw fraction is \(<2.5\cdot10^{-690}<a_A/100\). The marked last-step term is \(<10^{-1100}\); the same two-sign and four-spoke inequalities as in \CalRef{40} hold. Use \(P_0,P_1<U^{7.22}v,\ E\le V,\ H\le U^{-6}N,\
R_q\le8V\) in (DE). The product term is bounded by \(P_0 E/N\le U^{19.34}N^{-.9975}<U^{-4.59}\); both parity exponents still exceed \(N^{.5}\). The squared proposal cap, separated deterministic edits and excess-loss accounting are those of \CalRef{40}, with the remaining clipping and deviation comparisons as in H24. All hypotheses of the thicker \(J_1\) handoff, including its unrestricted label tests, are thus retained. Apply \CalRef{40}'s unchanged discrepancy and paired fourth-role proof and its S terminal argument. The local floors \(n\ge10^{1800}\), \(N\ge10^{2400}\), and \(m\ge10^{4900}\) are met. \(\square\)


\subsection{Discrepancy-reserve calibration}\label{src:Lower40}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                          \boxed{n\ge10^{5600}}.
} Write \(N=2n+1,\ m=N-1\), applying \CalRef{39} directly if \(N>10^{8100}\). In the remaining interval use \FitDisplay{
 U=10^{224},\quad U^{25}\le N\le10^{8100},\quad
 v=\log N\le N^{.00074},\quad x=7,\quad T=U^{-7}N/v .
} Indeed \(\log_{10}(5600\log10)<4.12<.00074(5600)\). This time \textbf{both} the matching rates and the path stock change. In particular the old absolute order-four and marked precision obligations cannot just be imposed at the new rates.

\subsubsection{1. Stocks and exposures}\label{src-local:Lower40:stocks-and-exposures}

Keep the C and S stock, actual paired convention, witness, entry order, \(w=4.735,\ \eta=U^{-w},\ e=\eta/1000,\
\zeta=10^4\eta,\ K=\lceil100/\eta\rceil,\ B=2K+2<U^{4.746}\), \(X=8.5\cdot10^{41},\ Y=10^{120}\), the auxiliary physical offers and both pin inflations \(1+U^{-5}\) of \CalRef{39}. In P take the \(x=7\) row of \emph{The Two Lower Scalar Rows and Actual Charged Leaves} (H26) and \emph{Paired Terminal Handoff with the Thicker Stock}: \FitDisplay{
 \begin{gathered}
 \delta_+=10^{-40},\quad \lambda_+=8\cdot10^{-43},\qquad
 \sigma_{0,+}=8\cdot10^{-48},\quad
 \sigma_{1,+}=2\cdot10^{-135},\\
 \gamma_E=10^{-277},\quad \gamma_D=10^{-303},\quad
 \Gamma=10^{-343},\quad h_D=10^{-329},\quad h_E=10^{-297},
 \qquad a_A=3\cdot10^{-688}.
 \end{gathered}
} Round with \(\delta\ge.99\delta_+\) as before, using the safe half-endpoints for all four lower parameters. Only \(J_1\)'s stock is enlarged. The original guest pool and path supply, the paired protection in \(J_0\), the tilt and the active slot and physical margins are retained: \(\sigma_{1,+}<\sigma_{0,-}/100\), \(p_-=7\lambda_-^2=1.12\cdot10^{-84}\), \(p\le33\lambda_+^2\) and the maximum slot protection is still below \(.433\kappa\). Prelist the unrestricted two-free and anchor-plus-free counts for \(J_1\) over \textbf{all} distinct physical label pairs, including eventual mates. They use the ordinary A2 and A4 forecasts, the marked probes and the same unpaired row protections in \(J_1\); no independent-index forecast for mates in \(J_0\) is asserted. Keep both reference orientations, all pretests of \emph{An Optional Backup Slot Before the Ordinary Matching} §1 and the genuine weighted receiver inputs.

Use \emph{One Lower Hub Height, with the Same Saturation-free Geometry} with the actual link charges and role restrictions of \CalRef{39}. Here \FitDisplay{
 B_0,D\le U^{11.754}v,\qquad
 (V_b,V,R_h)=(U^{7.25},U^{12.17},U^{12.14})N^{.0017},
 \qquad K/T,B_0/N<U^{-13.20}.
} In particular \(e^2T>8K,\ N>100(q_0+1)K^2\). Use the initial \(U^{-12}\) relation threshold and \(A=U^{12.109}N^{.00030}\) for the regular class. Keep \(C_*/N<U^{-7.42}\) and the three pin accuracies \(U^{-5.42}, U^{-5.02}, U^{-4.80}\); the total restored pin cost in the bracket is \(<U^{-4.08}\). The heavier remaining lists use their true direct support: at raw exposure \(2(10.60+1.80)=24.80\) \textbf{without} a further conditional read power, then the later squared bound uses the already seen direct colors. Thus \(\omega_g=U^{-10.5}\) holds; use \(\tau_{\rm main}=U^{-10.9}\) with \(\bar K\) only in numerical restoration, (T2) at \(U^{-6.6}\) and final (DS) at \(U^{-5.97}\). The public estimates on fixed balls have tolerance \(U^{-11.45}\); before restoration the unweighted omissions cost \(<10U^{-12.75}\). No global proximity prohibition is added to the ordinary law.

\subsubsection{2. Scalar and physical estimates}\label{src-local:Lower40:scalar-and-physical-estimates}

Apply H26 §2, including the separate small chords for links and both exceptional primary families as in \CalRef{39}. In the basic comparisons use \(\omega_b=U^{-3.40}\) and the separate \(400N\) predictable stop. In the physical upper use \(U^{-3.16}\) for the \textbf{full} positive first-child charge and the \(10N\) stop: \(7-2(3.16)-3(.188)=.116\) pays the stopped union. The later-secondary and grouped comparisons, before and after restoring the old roles, use their own allowances. In particular \(3(T/N)V(V+R_h)/N<U^{-7.54}\), \(3T|F|/N<U^{-6.40}\). The resulting \(<U^{-2.72}\) individual slot and S budget still fits, while the physical upper and signed degree budget is \(<U^{-3.10}<a_A/1000\). The charged structural terms of H26 still use the real \(Y\) where needed and the upper envelope \(X^4\) where the \(X^6\) term has to be included.

\subsubsection{3. Matching and payments}\label{src-local:Lower40:matching-and-payments}

Use \emph{Height 25: Ordinary Low Lists at X=7} with the unit and signed argument of \emph{Conditional Ordinary Matching at Height 26} §1 and the high part of \emph{Record the Atom and the Occupied Positions at High Orders}. The actual pair starts use \(U^7/N+U^{24}/N^2\) on the light part, not the coarser estimate for \(N\ge U^{26}\). Take \FitDisplay{
 \begin{gathered}
 b_H=U^{-6.35}/v,\qquad b_L=U^{-17.50}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda_{\rm bulk}=U^{-8.4},\qquad
 J=\lceil 3.12\log U/\lambda_{\rm bulk}\rceil,\qquad
 \beta_j=U^{-3.15}S_j^{-.82},\qquad
 S_J^{-1}<U^{3.121},\quad\beta_j<U^{-.59}.
 \end{gathered}
} Keep all low lists through length 99 as in \CalRef{39}, now at slope \(.319\), with ordinary exceptional exponents \(.212,.532\) and restricted \(.88,1.90\). Both exits from the restricted lists have their required ordinary gaps: \(4(.319)-.88=.396\) and \(7(.319)-1.90=.333\). The incoming gaps are \(.242,.305\) with the bounded completions. The ordinary rare four-list has gap \(.320\) from the special triangles and \(.213\) from a usual triangle. The low gain above \(v\) is now \(25(.319-.00074)-7.915=.0415\). The new high prescription interface holds since \(.319\cdot97\le.327\cdot97,\ B^2b_L/S_J<U^{-4.887}/v\) and \(8J\lambda_{\rm bulk}(2b_H+B^2 b_L)/S_J<1/8\). Hence the same entered-list and unit credit arguments apply.

At this height use \(\lambda_{\rm bulk}N/B>N^{.45}\). For the signed test tolerance \(U^{-3.36}N\) the exponent exceeds \(N/U^{16.82}>N^{.32}\), and the signed and missed error is \(\nu N,\ \nu=U^{-3.11}\). Keep the true localized deletion, translated unit subsets, full-separation backup, and proposal and actual stopping rules. The designated estimate gives \(\Pi<U^{4.72}\).

For the physical receiver take \textbf{only} the weighted repair cap of H26 §3 and \emph{Charge the Backup Slot Only Where It Is Offered}: \(2.2\cdot10^5 U^{-.03}<.042\), so the compensator is less than \(U^{-3.08}N/10\) and early stopping at \(U^{-3.08}N\) works. The raw spending bound including prior costs is \(<2.5\cdot10^{-690}N<a_A N/100\). For the marks use the uniform last transition with the prelisted coefficients, the original signed tests and the separate row and column repair compensators. This time the full two-sign bound \FitDisplay{
  2\nu+10^{-776}+10^{-1100}+N^{-300}<5\cdot10^{-697}
             <\Gamma\sigma_{1,-}^2\delta_-^2/100
             =2.5\cdot10^{-696}
} suffices without a rare accepted-slot estimate. We also have \(\Delta(H_A\triangle Q)<4a_A N\) and \FitDisplay{
       4a_A=1.2\cdot10^{-687}<
        \Gamma p_-^4/10^8=1.5735\ldots\cdot10^{-687}.
} The actual (DE) comparison uses \(P_0,P_1<U^{7.22}v\), \(E\le V,\ H\le U^{-6}N,\ R_q\le8V\). In particular \(P_0 E/N\le U^{19.39}N^{-.99756}<U^{-5.54}\). The other size and parity comparisons of H26 §3 hold, including both exponents \(>N^{.5}\).

\subsubsection{4. The changed path correction}\label{src-local:Lower40:the-changed-path-correction}

Apply \emph{Paired Terminal Handoff with the Thicker Stock}, retaining the actual squared proposal cap, the separated deterministic edits, both marked orientations and the paired C sign tests. The two labelled \(J_1\) counts survive the C edits and are unchanged in D/E. Their altered tolerances give the same real-rank D/E proof with larger margins. Use \hyperref[src:Thicker-path-stock-F]{Degree Balance with a Larger Path Reservoir} in place of the earlier small-stock restrictions. It retains the side-size and density products in the numerator and denominator of the path count. For a length-three gap it conditions \textbf{before} choosing the correction guest and crossing path, using the unrestricted anchor-plus-free census to retain a further neighborhood factor. Use the two stopped edge-loss sums with their respective filtrations. This gives the original F output with \(d=1.6\cdot10^{-90}\) and \(\gamma_F=10^{-40}d\). The paired fourth-role argument and the G forecasts then have their unchanged inputs.

Thus the remaining C, S and P thresholds, respectively \(n\ge10^{1800},\ N\ge10^{2400},\ m\ge10^{4900}\), are met. The common exponent is \(25\cdot224=5600\); \CalRef{39} covers the larger orders. \(\square\)


\subsection{Fixed-position calibration}\label{src:Lower39}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                         \boxed{n\ge10^{5824}}.
} Write \(N=2n+1,\ m=N-1\). Use \CalRef{38} directly above \(N=10^{8100}\). Below this write \FitDisplay{
 U=10^{224},\qquad U^{26}\le N\le10^{8100},\qquad
 v=\log N\le N^{.00074},\qquad x=8,\quad T=U^{-8}N/v .
} The logarithmic inequality holds since \(\log_{10}(5824\log10)<4.13<.00074(5824)\). Use only the \(x=8\) row in the new transfer; in particular we do \textbf{not} need a change to Stage F at this threshold.

\subsubsection{1. Geometry and pressure}\label{src-local:Lower39:geometry-and-pressure}

Retain the stock, ordering, paid anchors, actual link and role stops, short bridges, paired raw laws, both separation conventions, \emph{An Optional Backup Slot Before the Ordinary Matching} §1 and all prelisted tests of \CalRef{38}. Keep \FitDisplay{
 w=4.735,\quad\eta=U^{-w},\quad e=\eta/1000,\quad\zeta=10^4\eta,
 \quad K=\lceil100/\eta\rceil,\quad B=2K+2<U^{4.746}.
} Take \(X=8.5\cdot10^{41},\ Y=10^{120},\
a_A=10^{-783},\ \Gamma=10^{-435}\); the common pin inflation is now \(1+U^{-5}\). The actual pin margins, including the conditional two-denominator test, hold at this upper endpoint by \emph{Paired Raw Slots: Stock, Tilt and Bulk Transfer} §2 and \emph{The Paired Entrance at Heights 30 and 29}. Use \emph{Three Separate Public Scales at Height 26} in the exposure: \FitDisplay{
\begin{gathered}
 B_0,D\le U^{12.754}v,\quad
 (V_b,V,R_h)=(U^{8.25},U^{13},U^{12.72})N^{.0016},\\
 (A_p,A,W)=(U^{7.742},U^{12.643},U^{5.744}D)N^{.00030}.
\end{gathered}
} Thus \(A_pD/N<U^{-5.476},\ W/N<U^{-7.474},\
 C_*/N<U^{-7.42}\); \(K/T,B_0/N<U^{-13.20}\). The old counts and the two spoil allowances still apply (\(e^2T>8K\), \(N>100(q_0+1)K^2,\ q_0=3N/T\)). No pair-saturation estimate is used.

Use \(\omega_g=U^{-10.5}\) on the grouped comparisons, \(\tau_{\rm main}=U^{-11.5}\) with \(\bar K=\lceil100U^5\rceil\) only in the numerical message restoration, and the three pin tolerances \(U^{-5.42},U^{-5.02},U^{-4.80}\). This preserves the single-position and adjacent-pair tests, the all-order upper and the fully separated repair law. The unweighted sparse bound is \(10U^{-12.90}\), the pin term inside the restored bracket is \(<U^{-4.08}\), (DS) costs \(<U^{-5.97}\) and the (T2) correction \(<U^{-6.6}\). Use the (T2) exponent \(>N^{.003}\) via \(18+2+6(.188)+4.735+6/224<.997\cdot26\).

Apply \emph{The Two Lower Scalar Rows and Actual Charged Leaves} (H26). The link precursor errors, including \(2X\rho_D+\rho_0<10^{-20}\eta\), fit before the small compensator chord. Apply it also to each of the meeting first-edge and two-direct-meeting-child arrays with unit external weight, using their \(6eN\) mass per guest and \(T\) maximum hit. Keep the separate \(400N\) basic stop at \(\omega_b=U^{-3.90}\) and the \(10N\) stop on the \textbf{fully restored} positive primary comparison in \CalRef{38}. The latter uses \(8-2(3.60)-3(.188)=.236\). The allowance \(<U^{-2.72}\) is used for the individual slots and S only. The physical upper and signed degree use the tighter \(<U^{-3.53}<a_A/1000\) by H26 §2. The grouped adaptive-set comparison still has \(\lceil Y/\zeta\rceil\omega_g<10^{-118}\zeta\).

\subsubsection{2. A different ordinary hierarchy}\label{src-local:Lower39:a-different-ordinary-hierarchy}

Use \emph{Height 26: Small Ordinary Lists at X=8} and \emph{Record the Atom and the Occupied Positions at High Orders}. Keep \CalRef{38}'s localized heavy cutoff, but take \FitDisplay{
 b_H=U^{-7.35}/v,\quad b_L=U^{-18.55}/v,\quad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}).
} The actual auxiliary factor \(Y\) permits the improved light start \(U^7/N+U^{24}/N^2<b_L/8\). The true heavy primary-position estimate and the negligible deletion without renormalization still hold by \(2U/T\ll U^{-4.8}\), \(KX^3/T\ll1\). Retain the genuine signed, missed, exposure and proposal tests. Use \(\lambda_{\rm bulk}=U^{-8.9}\), \(J=\lceil3.62\log U/\lambda_{\rm bulk}\rceil\), \(\beta_j=U^{-3.65}S_j^{-.82}\), hence \(S_J^{-1}<U^{3.621}, J\lambda_{\rm bulk}<U^{.02}\). Then \(B^2 b_L/S_J<U^{-5.437}/v\) and \(8J\lambda_{\rm bulk}(2b_H+B^2b_L)/S_J<1/8\).

Through length 99 track \textbf{all} low lists, without any induced-only requirement at 34 or above, with the indicated exceptional subfamilies and the same restricted tests. Enlarge by one token through length 99; ordinary low slope is \(.325\) with exceptional exponents \(.22,.549\). The minimum ordinary power over \(v\) at these steps is \(26(.325-.00074)-8.415=.01576\), and \(U^{.01576}>1000\). At length 99 the exponent \(.325\cdot97\) meets the new boundary requirement. From that update on, record the fixed atom and the prescribed positions in it, inducing \textbf{all} corresponding tokens apart from the optional atom token. The count of refinements of a high test through one more named token is determined by the new positions, not by a separate choice of an edge for every forced incidence. The static atom index does not carry an extra survival factor. \emph{Record the Atom and the Occupied Positions at High Orders} gives coefficient at most \(2S_j^{-1}N^{-.54}\), including the first crossing from size 99, and the exponent exceeds \(\min(N^{.54}U^{-8.415},U^{4.80}v)\), paying \((10B+40)v\). This closes both hierarchies on the same entered histories.

Use \emph{Local Matching at Heights 28 and 27} with these stronger pair ceilings and the same unit variance \(257b_H/S_k\). Here \(\lambda_{\rm bulk}N/B>N^{.47}\); the signed tolerance \(U^{-3.86}N\) has exponent \(>N/U^{17.82}>N^{.31}\). The original drift and conversion \(10U^{-3.62}<\nu/10,\ \nu=U^{-3.61}\) give the same signed and missed conclusions and \(\Pi<U^{4.72}\).

\subsubsection{3. Marked and terminal accounting}\label{src-local:Lower39:marked-and-terminal-accounting}

Use \emph{Signed Accuracy for Rare Marked Slots} with \(N/U^{23.55}>N^{.09}\) in the tail union, not the earlier \(N^{.12}\). The marked last-transition error is \(<10^{-1100}\) by H26 §3, with the paired forecast and the actual zero on a contradictory index. The initial \(10^{-82}N\) mass comparisons and the \(<10^{-891}N\) accepted error of \CalRef{38} apply. Keep the weighted missed tests of \emph{Charge the Backup Slot Only Where It Is Offered} with the preliminary slot upper tags fixed before their respective exposures; \(400XY(V+W+1)<N\). The actual repair cap \(U^{-3.55}N\) follows as in \CalRef{38}, and the marked row and column repairs cost \(<10^{-888}N\). Thus the total marked error fits \(\Gamma\sigma_{1,-}^2\delta_-^2N/100\), and raw spending \(<10^{-794}N\) gives \(\Delta(H_A\triangle Q)<4a_A N\) using the separate physical comparisons above.

The remaining (DE) inequalities of H26 hold with \(P_0,P_1<U^{8.22}v,\ E\le V,\ H\le U^{-6}N,\ R_q\le8V\); in particular \(P_0 E/N\le U^{21.22} N^{-.99766}<U^{-4.71}\) and both parity exponents exceed \(N^{.5}\). Use the same paired proposal cap with its true square, separate deterministic edits, fourth-role correction and local A--G proof as \CalRef{38}; use \emph{Whole-Run Matching for Leaf Completion} unchanged. The floors \(n\ge10^{1800},\ N\ge10^{2400},\ m\ge10^{4900}\) are met. Thus the new common threshold is \(26\cdot224=5824\) in decimal exponent, with \CalRef{38} covering the upper window. \(\square\)


\subsection{Rare-slot calibration}\label{src:Lower38}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                          \boxed{n\ge10^{6048}}.
} Write \(N=2n+1,\ m=N-1\). Apply \CalRef{37} directly if \(N>10^{8100}\). We give the new comparison on the remaining interval. Here \textbf{neither} the ordinary single-slot error nor the generic backup incidence can be substituted unchanged into every physical and marked budget.

\subsubsection{1. Inputs to the exposure}\label{src-local:Lower38:inputs-to-the-exposure}

Use \CalRef{37} §1 with the following substitution and the \(x=8\) row of \emph{Read the Actual Support of Direct Spokes}: \FitDisplay{
 U=10^{224},\quad x=8,\quad U^{27}\le N\le10^{8100},\quad
 v=\log N\le N^{.00070},\quad T=U^{-8}N/v.
} Indeed \(\log_{10}(6048\log10)<4.15\). Retain \(w=4.735,\ \eta=U^{-w},\ K=\lceil100/\eta\rceil,\
B=2K+2<U^{4.746}\), with \(e=\eta/1000,\ \zeta=10^4\eta\). Both stock branches, actual pin inflations, deterministic role ordering, short bridges, joint tilt, preassigned mate relation, paired raw masks, integer quotas and actual auxiliary probabilities \(10^{-120}\) are unchanged from \CalRef{37}. Thus \(X=8.5\cdot10^{41}\), \(Y=10^{120}\), \(a_A=10^{-783}\), \(\lambda_+=8\cdot10^{-43}\) for the paths, and \(\Gamma=10^{-435}\). Use \(X^4\), not the smaller \(Y\), when absorbing the \(400X^6\zeta\) structural cost. As in \CalRef{37} \(q_0=3N/T,\ B_0=7N/(eT)\); \(e^2T\ge8K\), \(B_0/N,K/T<U^{-13.95}\) and \(N>100(q_0+1)K^2\) still give the same count, spoil and exception bounds, including the comparison to \(\lambda_- N/2\).

Take \(D=\lceil100K v U^8\rceil\le U^{13.019}v\), \FitDisplay{
 (V_b,V,R_h)=(U^{8.25},U^{13.25},U^{13.175})N^{.0015}
} and the same \(A_p,A,W\) formulas as in \CalRef{37}. The actual supports of the direct lists still give raw and later exponents above \(N^{.002},N^{.01}\), respectively. The two pin exponents have powers at least \(.2025,.1581\) on \(U\). The same \(U^{-7.46}\) preliminary normal allowance, local main law, one-site and adjacent prescriptions, continuation-one bounds, paired and S witness conventions and full-separation backup are used. The bound \(|F|\le U^{.60}\) on exceptional hosts gives \(3T|F|/N<U^{-7.40}\). Add the public tests of \emph{An Optional Backup Slot Before the Ordinary Matching} §1 in advance. In particular for the normalized backup slot \(W_i(y)\) the column sum over the marked guests is at most \(2\lambda_+N\), and its row sum against the raw graph at a legal probe is at most \(2pN\). Use the \textbf{preliminary} upper tag at each relevant old or new draw. Do not select a test coefficient by an erasure later than the draw.

\subsubsection{2. Allocation of stopped scalar errors}\label{src-local:Lower38:allocation-of-stopped-scalar-errors}

Apply \emph{Separate Physical Pressure from the Ordinary Slot Tolerance} (H27). Use \(\omega_g=U^{-11.5},\ \omega_b=U^{-3.90}\) with the same link-only predictable cap and chord as \CalRef{37}, since \(\eta N/T=U^{3.265}v\). For basic terms use the separate \(400N\) stop and exponent \(10^{-5}U^{.20}v\). Keep the same three pin tolerances and \(\tau_{\rm main}=U^{-11.4}\), with \(\bar K=\lceil100U^5\rceil\) only in message restoration. The coarse restored error \(<U^{-3.20}\) suffices for individual ordinary slot upper bounds by the \(\kappa/40\) slack, and for the S ledger.

At a specified permitted physical pair center the \textbf{full} positive first-child payment, including the frozen slot and common physical tag. The contemplated ideal upper is a subsum of the nonnegative two-orientation upper after the physical divisor. H27 §2 excludes its \(10N\) predictable cap separately for the three classes using positive precursor calculations, not realized centered hits. Jump \(10X^3T\) and variance \(10^3 X^3TN\) give the restored tolerance \(U^{-3.60}N\) since \(8-7.20-3(.188)=.236\). The primary degree count has no such three exterior factors. For the remaining incidence column center across guests after the later-secondary replacement, as for the internal edge; there is no sum of the coarse slot errors. Thus H27 §3 gives the tighter P physical and signed degree error \(<U^{-3.53}<a_A/1000\).

\subsubsection{3. Ordinary matching and its extra tests}\label{src-local:Lower38:ordinary-matching-and-its-extra-tests}

Use \emph{Thinner Lists Below Height Twenty-nine} and \emph{Local Matching at Heights 28 and 27} with the same localized deletion and actual support hypotheses, now at \FitDisplay{
 \begin{gathered}
 b_H=U^{-7.35}/v,\quad b_L=U^{-18}/v,\quad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda_{\rm bulk}=U^{-8.90},\quad
 J=\lceil3.62\log U/\lambda_{\rm bulk}\rceil,\quad
 \beta_j=U^{-3.65} S_j^{-.82},\quad S_J^{-1}<U^{3.621}.
 \end{gathered}
} For the special triples use \(27(.78-.00070)>20.2+
\log_U(4\cdot2^8)\), with the actual \(b_L\). The high gain is \(.490+.311(k-1)\) on \(k\) new tokens, \(27(.311)-4.746-3.621=.030\), and the low, high and sparse powers above \(v\) exceed \(.171,4.763,1.750\). Use the exact unit variance \(257 b_H/S_k\). Here \(\lambda_{\rm bulk}N/B>N^{.49}\), and the signed tolerance \(U^{-3.86}N\) gives exponent \(>N^{.33}\). The closing active conversion uses \(10U^{-3.62}<\nu/10\) at \(\nu=U^{-3.61}\). Keep the true vacancy, weighted missed and guest-position tests and \(\Pi<U^{4.72}\).

Add \emph{Signed Accuracy for Rare Marked Slots}. Each nonnegative marked row or column test uses at most \(N\) distinct slots. Including the preliminary deletion, its initial mass is below \(10^{-82}N\) by the uniform last transition and respectively \(2\lambda_+pN,\ 2\lambda_+^2N\) with the H27 errors. The additional test tracks the active fractional mass paying the mark, not the number of available tokens. The survival correction uses the at most two heavy pairs per assignment. The prefix and undiscounted estimates are on the same entered process, yielding accepted error \(<10^{-891}N\). The new coefficients and extra martingales cost only polynomial unions; they do not change which assignments are sampled.

\subsubsection{4. Restoring the legal backup and closing}\label{src-local:Lower38:restoring-the-legal-backup-and-closing}

Use \emph{Charge the Backup Slot Only Where It Is Offered} with the optional tests in §1 above. The weighted first-tag and secondary upper bounds are made \textbf{before} the matching with the actual \(W_i(y)\) or the prior upper version. On the near pairs the standalone unweighted bound costs at most \(400XY(V+W+1)/N<1\) in normalized units. Include in the ordinary matching the translated atom-token tests there: for the weighted charge and also, in P, for the designated endpoint count \(m_A\) weighted by \(W_i(y)/(10^{-82}N)\). Their respective coefficient sums are at most \(N\), and each coefficient is below one. The translated unit subsets have size at most \(N\) even when the original support is larger.

With the slot multiplier already in the charged missed weight, the repair compensator is at most \(2(10^4+10^5)\nu N\), below \(U^{-3.55}N/10\). Stop at the latter exponent's actual cap \(U^{-3.55}N\) retaining the crossing. The prior use and extra-tag tests give actual backup incidence \((\nu+2U^{-3.55})N\) or less. For marked tests use instead the separate atom-start compensators \(8\cdot10^{-82}\nu N\) and \(16p\nu N\) for columns and rows, respectively. Thus the repair errors are below \(10^{-888}N\) and the total marked error below \(10^{-887}N\), including the signed transfer, fractional tests and preliminary deletion. This fits \(\Gamma\sigma_{1,-}^2\delta_-^2N/100\).

The incident raw loss is \(<10^{-794}\) in normalized units. Thus \(\Delta(H_A\triangle Q)<4a_A N\). Use (DE) with \(P_0,P_1<U^{8.22}v,\ E\le V,\ H\le U^{-6}N,\ R_q\le8V\). The product \(P_0E/N<U^{-5.46}\), both parity exponents exceed \(N^{.5}\), and H27 §4 verifies the remaining clipping and Hall inequalities. Use \CalRef{37}'s paired handoff with the actual squared proposal cap, separate deterministic edits, independent sign tests and fourth-role correction.

For S use \hyperref[src:S-whole-run]{Whole-Run Matching for Leaf Completion} at the same \(\delta_S=10^{-41},\epsilon_S=10^{-354}\); the coarse error and repair fit \(\epsilon_S/1000\). Only the terminal matching threshold changes; orientation, reservations and witness repair are retained. Thus the remaining floors are \(n\ge10^{1800}, N\ge10^{2400},
m\ge10^{4900}\), all met. \CalRef{37} supplies the upper-window continuation. \(\square\)


\subsection{Support-and-leaf calibration}\label{src:Lower37}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                         \boxed{n\ge10^{6272}}.
} Write \(N=2n+1,\ m=N-1\). Use \CalRef{36} directly for \(N>10^{8100}\); on the remaining interval keep its two stock branches and paired construction with the changes below. In particular, all matching estimates that use the finite upper endpoint are applied within that interval only.

\subsubsection{1. Stock and actual support}\label{src-local:Lower37:stock-and-actual-support}

Use \FitDisplay{
 U=10^{224},\quad x=9,\quad U^{28}\le N\le10^{8100},
 \qquad v=\log N\le N^{.00070},\qquad T=U^{-9}N/v .
} The log bound follows at the lower endpoint from \(\log_{10}(6272\log10)<4.17\), and improves thereafter. Keep \CalRef{36}'s \(w=4.735,\ \eta=b=U^{-w},\ e=\eta/1000,\
\zeta=10^4\eta,\ K=\lceil100/\eta\rceil,\ B=2K+2<U^{4.746}\). As there, \(S>\theta=10^{-39}\) before sorting in both branches, \(\Gamma_C=2.10\theta,\ \kappa=\theta/4,\ h=8\cdot10^{41},\
 X=8.5\cdot10^{41}<U^{.188}\). Use the original hubs, the same maximizing-prefix and exceptional bounds, and the same pool before parity parents, short-bridge promotions and cropping. The exceptional host set has \(|F|\le100/\kappa^3<U^{.60}\) by the degree and neighbor count retained from \emph{Three-step Pilot Separation and a Linear Dependence on the Hub Exponent}. The actual link and incidence stops are required, not a linked-pair saturation. Here \(e^2T\ge8K,\ N>100(q_0+1)K^2,\ B_0/N,K/T<U^{-13.95}\) with \(q_0=3N/T,\ B_0=7N/(eT)\). The same two spoil bounds and exceptional count \(<\lambda_-N/2\) follow by \emph{Stopped Charges and Marked Receivers at Height 28} (H28) §3.

Keep the paired tilt, surplus \(a_A=10^{-783}\), pin inflations and all terminal stock of \CalRef{36}; in particular \FitDisplay{
 (\delta_+,\lambda_+,\sigma_{0,+},\sigma_{1,+})
 =(10^{-40},8\cdot10^{-43},8\cdot10^{-48},10^{-181}),\quad
 p_-=1.12\cdot10^{-84},\quad\Gamma=10^{-435}.
} Keep the half lower endpoints, \(\delta\ge.99\delta_+\) and all \CalRef{35} paired quotas, including its singleton and the identification of just the two slot-protection bits per unsigned index in each \(J_0\) row. In \textbf{both} laws take three physical auxiliary offers of \(10^{-120}\) each, hence actual reciprocal \(Y=10^{120}\); in S this is still inside \(\chi=10^{-44}\). Use \(X^4\) only as an envelope in the condensed structural comparison, not as that reciprocal.

Use \emph{Read the Actual Support of Direct Spokes} with \(D=\lceil100KvU^9\rceil\le U^{14.019}v\) and \FitDisplay{
 (V_b,V,R_h)=(U^{9.25},U^{14.25},U^{13.175})N^{.0015},
 \qquad
 (A_p,A,W)=(U^{7.702},U^{13.143},U^{6.444}D)N^{.00030}.
} Thus \(A_pD/N<U^{-6.250},\ W/N<U^{-7.508}\) and \(C_*/N<U^{-7.46}\). Keep \CalRef{36}'s main local separation, nonmate edge rule, one-site and adjacent prescriptions, all-order upper and full earlier-label backup separation. The two- and three-direct lists retain their \textbf{full} ranges at raw exposure. At subsequent exposures their observed nonzero supports have size at most \(2N/Y^k\) simultaneously for each tuple of \(k=2,3\) names. Thus the squared-range sum is at most \(U^{2.23}/N\) on these lists. This uses independence of the physical pairs for distinct candidate labels, not independence of paired slot indicators. The raw and later exponents exceed \(N^{.999}/U^{26.90}\) and \(N^{.998}/U^{26.60}\); the two pin exponents dominate \(N^{.999}/(U^{13.48}V)\) and \(N^{.998}/(U^{13.75}D)\). All four pay their simultaneous unions. Keep the S request and helper triples and actual grouped fixed-ball comparisons.

\subsubsection{2. Before and during matching}\label{src-local:Lower37:before-and-during-matching}

Use \(\omega_g=U^{-11.5},\ \omega_b=U^{-4.40}\), \(\tau_{\rm main}=U^{-11.4}\) and the same pin tolerances \((U^{-6.05},U^{-5.505},U^{-5.38})\) as \CalRef{36}. The basic tolerance is now \textbf{larger} than \(\eta\). Apply H28 §1: for each link class the contemplated nonnegative compensator is at most \(40\eta N\) by the grouped predecessor calculation with \(W_i=1\), using at most \(2X\) exterior on a pin with a direct tag. Its predictable stop is excluded without assuming accuracy of realized basic hits. The \(10T\) chord excludes the \(100\eta N\) crossing, summably over all these classes. Use the separate \(400N\) stop for the general basic tests. The old reversal is below \(U^{-8.40}\), the forbidden-domain term \(3T|F|/N<U^{-8}\); (DS) and (T2) use \(U^{-5.97}\) and \(U^{-6.8}\) at the final scale only. With \(\bar K=\lceil100U^5\rceil\) only in message restoration, H28 gives total scalar \(<U^{-3.65}<a_A/1000\). This is \textbf{not} the marked-position accuracy.

Apply \emph{Thinner Lists Below Height Twenty-nine} and \emph{Local Matching at Heights 28 and 27} together with the same actual assignment law and pre-match deletion without renormalization as \CalRef{36}. In the attachment notation of those notes use \FitDisplay{
 \begin{gathered}
 b_H=U^{-8.35}/v,\quad b_L=U^{-19}/v,\quad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda_{\rm bulk}=U^{-9.40},\quad
 J=\lceil4.03\log U/\lambda_{\rm bulk}\rceil,\quad
 \beta_j=U^{-4.10} S_j^{-.82},\qquad S_J^{-1}<U^{4.031}.
 \end{gathered}
} The localized divisor gives ratio at most \(U^{-5.85}\). For the special triples compare \(28(.78-.00070)>21.2+
\log_U(4\cdot2^8)\). Use ordinary low slope .322 and the induced high increment at least \(.486+.314(k-1)\) for \(k\) added tokens. In particular \(28(.314)-4.746-4.031=.015>\log_U40\). The low, high and sparse propagation powers above \(v\) are at least \(.1714,4.7634,1.7504\) on this row. The unit variance at prefix \(k\) is at most \(257 b_H/S_k\). The truncated signed exposure retains the first crossing; at tolerance \(U^{-4.25}N\) its exponent exceeds \(N/U^{18.60}>N^{.33}\). The real weighted missed tests, guest-position tests and designated proposals are included. Consequently \FitDisplay{
 \nu=U^{-4},\qquad \text{backup incidence}\le(\nu+2U^{-3.75})N,
 \qquad \Pi<U^{4.72}.
}

\subsubsection{3. Marked and terminal comparisons}\label{src-local:Lower37:marked-and-terminal-comparisons}

Use H28 §2 for the designated leaves, whose last transition is uniform and whose parent is ordinary and nondesignated. The legal fractional error here is only \(8\bar K X^2 U^{-11.4}/N\) per leaf and label. Keep the signed tests and paired zero and repeated-index conventions. A row loses at most \(\nu N\) marked positions to missed atoms. For a column use the additional repair test there: the atom-start expected hit of each missed marked leaf is at most \(8X/N\) by the extra-tag calculation before its parent. The total compensator is at most \(8X\lambda_+\nu N=5.44\nu N\); injectivity gives an atom increment at most one. Thus \(100\nu N\) suffices simultaneously. The resulting marked error is \(<10^{-890}<\Gamma\sigma_{1,-}^2\delta_-^2/100\). The generic backup incidence by itself would not prove this.

For S the structural cost \(2\cdot10^{14}X^2 Y^3\zeta<10^{-590}\) and the actual remaining charges fit \(\epsilon_S/1000\) with \(\epsilon_S=10^{-354}\). For P apply H28 §3, giving incident raw loss \(<10^{-805}\), \(\Delta(H_A\triangle Q)<4a_A N\) and \(a_A<\Gamma p_-^4/10^8\). In (DE) use \(P_0,P_1<U^{9.22}v,\ H\le U^{-6}N,\ E\le V,\ R_q\le8V\). Then \(P_0E/N<U^{-4.46}\); both parity exponents exceed \(N^{.5}\). Keep \(c=10^{-1350}\), the actual cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\), and \CalRef{36}'s separate deterministic edits against \(\Gamma b_{\rm loc}N\) and \(a_A N\), not their product. The paired entrance, fresh signs, signed availability and fourth-role fibre replacement are unchanged.

Finally \(n\ge10^{1800}\), \(N>10^{6240}\) and \(m>10^{4900}\). The comparisons improve over this interval; \CalRef{36} covers larger orders. \(\square\)


\subsection{Paired-reserve calibration}\label{src:Lower36}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                          \boxed{n\ge10^{6496}}.
} Put \(N=2n+1,\ m=N-1\). Use \CalRef{35} directly for \(N>10^{8100}\). This note joins changes to the ordinary support, the signed matching exposure and the marked and path comparisons on the remaining interval only. The unsigned pairing and the fourth-role projection of \CalRef{35} remain essential.

\subsubsection{1. Stocks and the two raw laws}\label{src-local:Lower36:stocks-and-the-two-raw-laws}

Use \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad x=10,\quad U^{29}\le N\le10^{8100},\quad
 v=\log N\le N^{.00065},\quad T=U^{-10}N/v,\\
 w=4.735,\quad \eta=b=U^{-w},\quad e=\eta/1000,\quad
 \zeta=10^4\eta,\quad K=\lceil100/\eta\rceil,\quad
 B=2K+2<U^{4.746},\quad q_0=3N/T,\quad B_0=7N/(eT).
 \end{gathered}
} The logarithm inequality holds since \(\log_{10}(6496\log10)<4.18\) and \(.00065(6496)>4.22\). As in \CalRef{35} use the actual common \(S>\theta=10^{-39}\) on both branches, with \(\Gamma_C=2.10\theta\), \(\kappa=\theta/4,\ h=8\cdot10^{41},\
X=8.5\cdot10^{41}<U^{.188}\). Keep the direct split, original hubs, crown and parity argument and \CalRef{35} path pool before parity parents and cropping. \emph{The Paired Entrance at Heights 30 and 29} (PSH) gives \(e^2T\ge8K,\ N>100(q_0+1)K^2,\ B_0/N,K/T<U^{-13.9}\), the same mark count, both spoil bounds and the exception bound against \(\lambda_-N/2\). Use \emph{Promotion of Short Bridges} at this actual \(K\), so no common or adjacent attachment positions remain. Keep the actual incidence and degree stops. The earlier linked-pair multiplicity test is not used.

Use \emph{Paired Raw Slots: Stock, Tilt and Bulk Transfer} (PB) §§1--4 with PSH. The tilt, the maximizing-prefix comparison and both denominators are unchanged. In P use \FitDisplay{
 (\delta_+,\lambda_+,\sigma_{0,+},\sigma_{1,+})
 =(10^{-40},8\cdot10^{-43},8\cdot10^{-48},10^{-181}),\quad
 p_-=1.12\cdot10^{-84},\quad \Gamma=10^{-435},\quad
 a_A=10^{-783}.
} Keep the same half lower endpoints and rounding \(\delta\ge.99\delta_+\), the true paired quotas, and these \CalRef{35} parameters:\FitDisplay{ d,\gamma_E,\gamma_D,h_D,h_E,\gamma_F,c,\xi_{\rm path}. } Choose P pin inflation \(1+U^{-6}\) and physical auxiliary probabilities \(10^{-120}\) each. In S keep the old inflation, \(\delta_S=10^{-41},\epsilon_S=10^{-354},\chi=10^{-44}\) and take each of the three auxiliary offers \(2\cdot10^{54}/U\). The unsplit raw graphs and the immutable restrictions are unchanged apart from the new P surplus \(a_A\). In P prepair the hosts other than the singleton. Identify only the two raw slot-protection bits within an index of a \(J_0\) row. \emph{Paired Public Protections on One Class of Path Rows} and the zero/once-only cases of PB §4 apply before all sign selections.

\subsubsection{2. Local supports, geometric scales and stopped errors}\label{src-local:Lower36:local-supports-geometric-scales-and-stopped-errors}

Use \emph{Local Separation in the Ordinary Tree Law} (LM) including the index expansion of \emph{A Projection Charged to a Uniform Output Index}. For \textbf{main} assignments retain all label equalities as exclusions, all exterior restrictions and the parent and grandparent far tests. A singleton or adjacent pair of fixed positions cuts the tree into variable branches. Each variable has at most one fixed child; enforce the grandparent rule against a prescribed grandchild already at the earlier step. Thus when a step uses its parent and its prescribed child as fixed names those two names are separated. The same entrance exception applies at a free pin only in its first role. The legal prefix recursion now has at most \(K+20V\) forbidden values at an ordinary step. An edge between mates is never used, and the estimates for the two slots of an internal edge require nonmate names. No approximate product is claimed for two distant sites. The one-site and adjacent comparisons cover all slot, incidence, endpoint and ordinary-edge pressures of PB. For all-order upper bounds one may omit later prescriptions when summing an unspecified position, as in LM §1. The designated proposal estimate is for distinct atoms. \textbf{Backup} retains separation from every earlier position and the genuine extra-tag tests.

With \(D=\lceil100KvU^{10}\rceil\le U^{15.019}v\), take \FitDisplay{
 \begin{gathered}
 (V_b,V,R_h)=(U^{10.25},U^{15.25},U^{13.85})N^{.00135},\\
 (A_p,A,W)=(U^{7.702},U^{13.813},U^{6.444}D)N^{.00030}.
 \end{gathered}
} The resulting \(A_pD/N<U^{-6.250}\), \(W/N<U^{-7.508}\) and \(C_*/N<U^{-7.46}\) use \(1/a_A<U^4\). The unweighted costs \(<10U^{-13}\) and the restored prespecified-ball compensator \(<U^{-11.90}\) are separate. Use \(Y_*=U^{.76}\) as a ceiling for the auxiliary reciprocals on either branch. The three-direct public numerator is one-sided; its denominator uses at most two direct tags. LM §2 therefore applies with remaining range \(U^{2.47}\). The nonpin and two pin exponents are bounded below respectively by \FitDisplay{
 \frac{N^{.998}}{U^{28.84}},\qquad
 \frac{N^{.999}}{U^{13.48}V},\qquad
 \frac{N^{.998}}{U^{13.75}D}.
} At \(N=U^{29}\) the powers of \(U\) are at least \(.102,.20185,.1538\). Use the retained S request and helper triple tests and the unchanged grouped precision \(\omega_g=U^{-11.5}\). With LM's three pin tolerances \FitDisplay{
 (\rho_0,\rho_D,\rho_E)=(U^{-6.05},U^{-5.505},U^{-5.38}),
 \qquad 2\rho_0<U^{-6},\qquad
 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-4.74}.
} The direct erasure estimate here is the actual aggregated one, not an assertion at an arbitrary individual hub. Use \(\tau_{\rm main}=U^{-11.4}\) and only in this restoration majorize \(K\) by \(\bar K=\lceil100U^5\rceil\), giving \(8\bar K X^6\tau_{\rm main}<U^{-5.25}\).

Apply \emph{Basic and Grouped Scalar Checks at Height 29} at this same \(w\). In particular the \(400N\) cap is proved for the contemplated compensator without assuming the centered conclusion. At \(\omega_b=U^{-4.90}\) the exponent is at least \(10^{-5}U^{.20}v\). Since \(\omega_b/\eta=U^{-.165}\), even after replication it fits the link-count budget. These counts use the unmodified pin bound or at most the one extra direct product, not the final restored error. With \(\omega_g=U^{-11.5}\), the actual old exclusions below \(U^{-7.68}N\), reverse old cost \(<U^{-8.40}\) and \(3T|F|/N<U^{-9}\) for \(|F|\le U\), use the distinct old preliminary scale \(U^{-7.65}\). The new-anchor (DS) uses the original relation bound \(V\), not \(W\). Thus the total scalar is bounded by \FitDisplay{
 4\cdot10^{12}\left(
 U^{-4.29}+U^{5.5}\omega_g+U^{-4.74}
 +U^{-5.55}+U^{-6.8}+8\bar K X^6U^{-11.4}
 +U^{-5.80}+U^{-7}\right)<U^{-4.20}.
} Here (DS) and the signed omission (T2) occur only once. No pointwise normal-edge lower comparison is used.

\subsubsection{3. Matching and actual remaining budget}\label{src-local:Lower36:matching-and-actual-remaining-budget}

Take \emph{Charge the First Signed Exposure to Marked Support} and \emph{A Thinner Rank for the Paired Matching} with \(q=x/2=5\) in their notation. Their localized deletion uses the same actual \(m_i(z)\le T,\ \sum_zm_i(z)\le N\) as \CalRef{35} and \(KX^3/T\ll1\). It is before matching and without renormalization. The negligible absolute change is covered as in \CalRef{35}. We have \FitDisplay{
 \begin{gathered}
 b_H=U^{-9.35}/v,\quad b_L=U^{-19}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda_{\rm bulk}=U^{-9.90},\quad
 J=\lceil4.53\log U/\lambda_{\rm bulk}\rceil,\quad
 \beta_j=U^{-4.60}S_j^{-.82},\quad S_J^{-1}<U^{4.531}.
 \end{gathered}
} Each full assignment contains at most two global heavy pairs, and the particular localized divisor has \(b_L/b^{\rm H}_{(i,y),yz}\le U^{-4.85}\). The induced high-order gain \(.487+.329(k-1)\) on \(k\) new tokens fits the starting masses even at \(r=29\) since \(29(.184)=5.336>5.325\). The powers above \(v\) at low, high and sparse propagation are at least \(.196,4.778,1.46\), respectively; even the high-order union with \(B<U^{4.746}\) fits.

For a signed test truncate \textbf{its martingale only} at the first bit crossing the \(128\lambda_{\rm bulk}N\) revealed support-weight threshold. A neighbor whose acceptance changes must itself be marked. Thus summing the first-exposure probability times conditional range uses only previously observed marked weight or the conditional means of unrevealed marks. The crossing bit is included in the centered estimate but cannot enter a future sum of previous marks. With the second exposure the joint variance is at most \(600J\lambda_{\rm bulk}B^2N\). On every entered prefix without this auxiliary failure the martingale is the true centered test. The additional tail pays the full polynomial union separately. The tolerance \(U^{-4.75}N\) gives exponent \(>N/U^{19.60}>N^{.31}\). Keep all the real weighted missed tests and legal reserve inputs. Thus \FitDisplay{
 \nu=U^{-4.50},\quad
 \text{backup incidence}\le(\nu+2U^{-4.25})N,\quad
 \Pi\le J\lambda_{\rm bulk}U^{4.70}+2U^4<U^{4.72}.
} In PSH these are the values for its different symbol \(q=(x-1)/2=4.50\). Neither the survival proof nor the signed comparison conditions on a successful final matching.

\subsubsection{4. Closing the same terminal obligations}\label{src-local:Lower36:closing-the-same-terminal-obligations}

Use PSH §§2--3. In S the true reciprocal ceiling \(Y_{*,S}=U/10^{54}\) gives \(2\cdot10^{14}X^2Y_{*,S}^3\zeta<10^{-440}\); the actual charges and the signed and scalar terms fit \(\epsilon_S/1000\) at \(N>10^{6240}\).

In P use the actual \(Y=10^{120}\) in measured expenditures. Use \(X^4\), not this smaller \(Y\), as the envelope when absorbing the separate \(400X^6\zeta\) upper term. The doubled cost satisfies \(2\cdot10^8 X^6\zeta<a_A/10^5\). The incident raw loss is below \(10U^{-11}+2\zeta+8YX^3\eta+2\nu+2U^{-4.25}<10^{-805}\). Together with the true paired upper pressure and \textbf{signed} incidence comparison this again gives \FitDisplay{
     \Delta(H_A)\le(p+a_A/100)N,\qquad
     \Delta(H_A\triangle Q)<4a_A N,\qquad
     a_A<\Gamma p_-^4/10^8.
} The marked error is \(<10^{-938}\), using the same paired zero and repeated-index conventions as \CalRef{35}. For (DE) take \(P_0,P_1<U^{10.22}v,\ H\le U^{-6}N,\ E\le V,\ R_q\le8V\). Then \(P_0E/N<U^{-3.47}\), and the two parity exponents exceed \(N^{.5}\) by \((.5-.00065)29>10.22+1+3/224\). The clipping and Hall bounds follow by PSH §3.

Use the \emph{paired entrance} and \hyperref[src:Paired-path-4900]{local order} with \hyperref[src:Paired-fibres]{the fourth-role correction}. In particular retain the reference orientations, actual unsigned-index trimming and fresh signs. Their cap is \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\), \textbf{not} a claim that \(4\mathrm e\Pi^2<N^{.3}\). The deterministic \(O(N^{.7})\) edits are charged to \(\Gamma b_{\rm loc}N\), \(b_{\rm loc}=10^{-835}\), and the raw surplus separately to \(a_A N\); do not require their product to pay every deterministic edit. The smaller \(10^6 N^{.6}\) errors and the independent raw concentration fit even the product budget in PSH §3. Keep the \(F=\delta+10(\lambda-1/N)\) paired availability, the signed D selection and the new fibre sums using \(d_6/d_4,d_6/d_5\), not \(d_6/(d_4d_5)\).

The remaining floors \(n\ge10^{1800}, N>10^{6240}\) and \(m\ge10^{4900}\) are met. All lower-endpoint comparisons improve on this finite window, and \CalRef{35} covers larger orders. \(\square\)


\subsection{Localized-attachment calibration}\label{src:Lower35}
For the \hyperref[src:Lower15]{full input}, a sufficient threshold is \FitDisplay{
                           \boxed{n\ge10^{7168}}.
} Use \CalRef{34} directly if \(N=2n+1>10^{8100}\). On the remaining interval use the changes below. No rate estimate for a finite window is being extrapolated to an unbounded order. The main changes concern \textbf{which} slots are protected together, the resulting fourth-role assignment, and the concentration scales of the ordinary assignment.

\subsubsection{1. Supply and the new raw law}\label{src-local:Lower35:supply-and-the-new-raw-law}

Put \FitDisplay{
 \begin{gathered}
 U=10^{224},\quad x=12,\quad r=32,\quad
 U^{32}\le N\le10^{8100},\quad m=N-1,\quad v=\log N\le N^{.00060},\\
 \theta=10^{-39},\ \Gamma_C=2.10\theta,\quad
 \kappa=\theta/4,\quad h=200/\kappa,\quad X=8.5\cdot10^{41}<U^{.188},\\
 T=U^{-12}N/v,\quad \eta=b=U^{-5},\quad e=\eta/1000,\quad
 \zeta=10^4\eta,\quad K=\lceil100U^5\rceil,\quad
 q_0=3N/T,\quad B_0=7N/(eT).
 \end{gathered}
} Use \CalRef{34}'s C proof at \(n\ge10^{1800}\) and \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply} with the \textbf{new} P pool size proved in \emph{Paired Raw Slots: Stock, Tilt and Bulk Transfer} (PB). The fee-preserving normalization and the two nonpin proofs \(S>\theta\) come before the exceptional deletions. We retain the original hubs, actual charge stops and \emph{Promotion of Short Bridges}. In particular \(N>100(q_0+1)K^2\) and the new anchors plus special positions number \(<3N/K\) per guest. For the old mark count use \emph{Height 32 for the Two Raw Laws} (PH) §1: \(e^2T\ge8K\) and the marked branch mass inequality \(M\le N+4KM/a\le N+M/2\) for \(a\ge e^2T\); \textbf{not} \(e^2T>4K^2\). The old-primary replacement, not a \(40K^2T\) charge, is used. The per-guest spoil bound \(B_0+4N/K+4q_0<\theta N/10^6\) and the exception bound \(200U^{.2}q_0/\kappa^3<\min(\theta N/10^6,\lambda_-N/2)\) hold. Reserve the P pool before choosing parity parents. After the actual marking, promotion and sorted placement, make the final selections and crop as in \CalRef{34}.

Only in P take the rounded stock with upper endpoints \FitDisplay{
 (\delta_+,\lambda_+,\sigma_{0,+},\sigma_{1,+})
  =(10^{-40},8\cdot10^{-43},8\cdot10^{-48},10^{-181})
} and half lower endpoints, actual \(\delta\ge .99\delta_+\). In particular \(\lambda\le\delta/100\). We do \textbf{not} require \(\lambda\le\theta/10^5\) or \(\lambda\le\delta_-^2/100\). PB §1 gives more than \(.004\theta N\) candidate rows with at least \(\theta N/1000\) marks each, sufficient for \(2\lambda N\le.0016\theta N\), and still enough for all the parity leaves outside this pool. Put \FitDisplay{
 \begin{gathered}
 \gamma_E=10^{-369},\ \gamma_D=10^{-395},\ \Gamma=10^{-435},
 \ h_D=10^{-421},\ h_E=10^{-389},\
 a_A=10^{-790},\ c=\xi_{\rm path}=10^{-1350},\\
 p_-=7\lambda_-^2=1.12\cdot10^{-84},\qquad
 d=\lambda_-\sigma_{0,-}=1.6\cdot10^{-90},\quad s=\sqrt d .
 \end{gathered}
} Keep the maximizing-prefix argument. The new tilt is small in different senses in the two load regimes: for \(t_*\le1\) it costs at most \(140\lambda_+^2/S^2<.001\) on the joint and changed column, leaves the first marginal unchanged, and uses the old half-unit lower bounds. For \(t_*>1\) it costs at most \(140\lambda_+^2/S<\kappa/100\). Thus PB gives the same permitted marginals, transition and combined slot bounds. The two pin denominators cost at most \(.433\kappa,.001\kappa\) in P, separately. Use P pin inflation \(1+U^{-6.12}\) and the three auxiliary physical offers \(1/Y\) with \(Y=10^{168}\); \(X^4<Y\) and \(1/Y\le p_-/100\). In S keep the true \(\delta_S=10^{-41}\), \(\chi=10^{-44},\epsilon_S=10^{-354}\) and old pin inflation, using three subcolors of probability \(2\cdot10^{30}/U\) inside the unchanged physical protection.

In P fix the singleton \(o\) and an \textbf{unsigned} pairing of the other hosts before any raw bits. In \(J_0\) only, use one slot protection per row and index, the singleton separately; the physical bits and other rows retain their laws. \emph{Paired Public Protections on One Class of Path Rows} applies: prohibit mate physical addresses for pins and ordinary products, and include the mate in the initial named relations. At a nonmate physical pair there is no extra coincidence within a predictor. The fixed names of a star are separated; in the host-variable case the possible mate values of the variable are omitted. In the P3 column count each raw block once, with target zero when it includes the marked index. The raw variance bound pays a factor two for merging coordinates. Subsequent pilot trials, slots, provisional winners and actual placements are \textbf{not} identified. The underlying raw physical graph remains the original one, including its same-index edges.

\subsubsection{2. Public tests and actual charges}\label{src-local:Lower35:public-tests-and-actual-charges}

Use \emph{A Projection Charged to a Uniform Output Index} §1 with PH's scales, not its earlier numerical height. The independent output indices in the drift calculation expand the product of averages, not the placement algorithm. Thus a fixed address has total overlap score \(\le201(\ell+1)\). Use PH with \FitDisplay{
 \begin{gathered}
 D=\lceil100KvU^{12}\rceil\le U^{17.019}v,\quad
 (V_b,V,R_h)=(U^{12.25},U^{17.25},U^{13.85})N^{.0012},\\
 (A_p,A,W)=(U^{8.372},U^{13.813},U^{6.844}D)N^{.00030}.
 \end{gathered}
} In particular \(A_pD/N<U^{-6.580}\), \(W/N<U^{-8.10}\), \(C_*/N<U^{-8.05}\), and \(5V+q_0V_b<U^{-7.68}N\). Use the actual link-degree, position and activation stops; omit only the obsolete linked-pair multiplicity test. The unweighted sparse losses are \(\le10U^{-13}\); the weighted prespecified-ball calculation is separate. Keep the same \(Q_p\)-eligible S request and helper triples. PH gives the genuine backup tests at \(.01\), the full continuation upper bound, and the ordinary two-position precision \(\tau_{\rm main}=U^{-12.1}\), including the once-only entrance. The grouped precision is \(\omega_g=U^{-11.5}\). The two pin read exponents exceed \(N^{.002}\): at the lower order the raw and later powers are at least \(.999(32)-14.60-17.25-.0012(32)=.0796\) and \(.998(32)-14.75-17.019-.00060(32)=.1478\) in units of \(\log U\). The corresponding normalized tolerances are \FitDisplay{
 (\rho_0,\rho_D,\rho_E)=(U^{-6.51},U^{-6.075},U^{-5.94}),\quad
 2\rho_0<U^{-6.12},\quad
 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-5.30}.
} These use the aggregated lower comparison of \emph{A Projection Charged to a Uniform Output Index} for the erasures against one direct tag.

Apply \emph{Old Primaries at the Paired Heights} §1 and \emph{The X12 Basic Scalar, with the Actual Old Direct Ranges} for the actual old and scalar comparisons. Use the latter's final scalar ledger. Its \(.0013\) caps majorize PH. The reverse loss \(3(T/N)V(V+R_h)/N<U^{-9}\); \(3T|F|/N<U^{-11}\) at \(|F|\le U\). The old one-address preliminary comparison uses \(U^{-7.65}\), not the ungrouped hit tolerance. At \(\omega_b=U^{-5.90}\) the independent absolute compensator stop at \(400N\) gives exponent \(>10^{-5}U^{.20}v\), and the ungrouped restoration costs only \(2X^3\omega_b\). In (DS) the optional slot is for a new anchor, not the free-pin first role. Use the true auxiliary reciprocals \(Y_*\le10^{168}\) in P, \(Y_*\le U/10^{30}\) in S. Thus (DS) costs \(U^{-5.33}\); (T2) costs \(U^{-7.30}\), each once at the end. In particular \FitDisplay{
 4\cdot10^{12}\big(U^{-5.29}+U^{-5.28}+U^{-5.33}+U^{-7.30}
   +U^{5.5}\omega_g+8KX^6U^{-12.1}+U^{-6.04}+U^{-7}\big)
    <U^{-5.20}.
} No integrated estimate for lower pressure at a normal physical pair is needed in P. Keep all signed one-site and aggregate incidence comparisons.

\subsubsection{3. Matching on this same exposure}\label{src-local:Lower35:matching-on-this-same-exposure}

Take the actual assignment laws after the preceding comparisons. Use \hyperref[src:Local-heavy-credits]{\emph{Local Attachment-Weighted Credits}} (LH) and \emph{The Localized Unit Ceiling and One More Sparse List}. The localization uses the true number \(m_i(z)\) of attachments at anchor image \(z\) of guest \(i\). Its sum over \(z\) is at most \(N\), and its maximum is at most \(T\). The two possible incoming secondary roles are paid separately; a prescribed primary attachment does not see the secondary tag in its marginal. Hence the global heavy pair starts below a quarter of \FitDisplay{
 b_H\min(1,m_i(z)/T+U^{-5.2}),\qquad
 b_H=U^{-11.35}/v,\quad b_L=U^{-22.35}/v .
} Drop the LH §2 candidates of per-atom mass \(<N^{-400}\) without renormalization. Only the fractional-input argument of \emph{A Fixed-neighborhood Cap on Ordinary Assignments} §2 is used: \(N^2\) atoms with \(B=2K+2<N\) tokens per candidate give at most \(4N^{-397}\) change in the unscaled bounded references, negligible even after \(N^3\) rescaling. All upper pressures weakly improve. This uses LH's own discard bound at \(N\ge U^{32}\), not the §1 order of that earlier lemma. Backup placements are not restricted by this operation.

Use the entered-round schedule \FitDisplay{
 \lambda_{\rm bulk}=U^{-10.9},\quad J=\lceil5.53\log U/\lambda_{\rm bulk}\rceil,
 \quad \beta_j=U^{-5.60}S_j^{-.82},\quad S_J^{-1}<U^{5.531}.
} The localized unit jump is at most \(1020v b_H/S_j\), since every retained candidate obeys every guest's attachment-weight bound. This is where the finite upper order is used. The ordinary four-list exception, the two sparse triangles and the restricted five- and eight-lists in \emph{The Localized Unit Ceiling and One More Sparse List} pay their true survival powers. The induced high increment is \(.489+.332(k-1)\). The low, high and sparse margins over \(v\) exceed powers \(.045,5.037,1.08\) of \(U\), respectively. The signed tolerance \(U^{-5.75}N\) gives exponent \(>N/U^{31.7}>N^{.009}\). Retain the weighted missed tests and sequential parent-first backup on the same first-failure histories. Thus \FitDisplay{
 \nu=U^{-5.50},\quad
 \text{actual host backup incidence}\le(\nu+2U^{-5.25})N,\quad
 \Pi\le J\lambda_{\rm bulk}U^{4.70}+2U^4<U^{4.72}.
} Here \(T/Y_*>N^{.57}\) and \(2X(10^4+10^5)\nu<U^{-5.25}/10\). No estimates condition on eventual acceptance.

\subsubsection{4. Transfer to the terminal problems}\label{src-local:Lower35:transfer-to-the-terminal-problems}

For S the increased auxiliary offers only improve the \(2\cdot10^{-364}\) structural cost. The signed, scalar and actual raw-loss costs of PB §5 fit \(\epsilon_S/1000\) at \(N>10^{6240}\). Use the same terminal payment.

In P the maximum normalized raw loss is below \(10U^{-13}+2\zeta+8YX^3\eta+2\nu+2U^{-5.25}<10^{-824}\). With the true tilt identity and aggregate incidence, PB gives \(\Delta(H_A)\le(p+a_A/100)N\). The raw graph \(Q\) has degree \((p-2a_A\pm a_A/10)N\), so \FitDisplay{
       \Delta(H_A\triangle Q)<4a_A N,\qquad
       a_A<\Gamma p_-^4/10^8 .
} This \textbf{absolute} comparison and PB's paired marked tests replace the vacancy and raw-multispoke lower estimates. The marked normalized error is \(<10^{-1160}\). The same parameters give \(P_0,P_1<U^{12.22}v,\ H\le U^{-6}N,\ E\le V,\ R_q\le8V\). In particular \(P_0E/N<U^{-2.46}\) with PH's \(V\), and \((.5-.00060)32>12.22+1+3/224\). Both parity powers exceed \(N^{.5}\). Use PB §5's remaining (DE) comparisons and the retained clipping with \(b_{\rm ret}=10^{-835}\) and \(c=10^{-1350}\).

Apply \emph{Paired Raw Masks in the Long-path Rows} with \hyperref[src:Paired-path-4900]{Paired P Stock: a Conditional 4,900-decade Local Floor}, \textbf{replacing the fibre estimates there by} \hyperref[src:Paired-fibres]{Matching Triangles to Guest Requests}. Trim whole allowed \(J_0\) indices except for the optional partial index, accounting separately for the singleton. Both raw orientations on the fixed unsigned indices were prelisted. After paying the singleton, choose fresh signs. The two ends of each nonmate request have independent signs; different requests need not be independent. Use \(R=\lceil4\mathrm e\Pi^2+100v\rceil\) both for endpoint multiplicity and in the \(2KR\) mate-request bound per guest. The sign bound at one fixed anchor uses sum of squared ranges \(2RN\), not \(NR^2\). After paying the surviving same-index edges in \(J_2\), a \(J_0\) row's both-free index density is \(F=\delta+10\rho\) up to the stated errors, \(\rho=\lambda-1/N\). Selection with reference \(2\rho/F\) therefore yields the same signed D targets, not those of an independent pair of slot protections. Keep the actual tests on distinct indices. Use the new D/E real-rank powers \(.686,.230\) and G triangle accuracy \(10^{-8}s^5\) at \(m\ge10^{4900}\).

For the fourth role one cannot use \(\pi d_6\ge25s^2\) or the old small \(d_6/\pi\) assertion, where \(\pi=d_4d_5\). Instead \(\pi d_6\ge3.84\cdot10^{-123}\), so \(12(400\gamma_F)/(\pi d_6)\le.0002\) with \(\gamma_F=10^{-40}d\). The other cut term in \emph{Matching Triangles to Guest Requests} is negligible at this order. For a future row sum over its eligible guests first; the projection through the fixed \(x\) for each such guest counts at most \(1.001b_xd_5d_6\) earlier candidate triangles. The resulting loss probability sum uses \(d_6/d_4<.0165\), not \(d_6/\pi\), and the analogous estimate uses \(d_6/d_5\). All four stopped loss bounds are thus \(<.045D\) on their own fibre scale \(D\). This completes the actual same path and slot obligations without assuming any stronger mask product.

The remaining orders \(n\ge10^{1800}\), \(N>10^{6240}\), \(m\ge10^{4900}\) all fit \(N\ge U^{32}=10^{7168}\). All decreasing power-log comparisons hold on the stated window; the initial \CalRef{34} alternative covers its complement. \(\square\)


\subsection{Large-Order Continuation by Bridge Promotion}\label{src:Lower34}
For the \hyperref[src:Lower15]{same full input}, the sufficient order is \FitDisplay{
                         \boxed{n\ge10^{7840}}.
} Use \CalRef{33} with the following replacements. The stock and the two terminal applications are unchanged. In particular this is not an improvement in the core-case threshold and does not invoke a new raw mask law.

\subsubsection{1. Structural change before the terminal selections}\label{src-local:Lower34:structural-change-before-the-terminal-selections}

Use \(U=10^{224},\ x=13,\ r=35,\ z=.95,\ N=2n+1\ge U^{35},\
m=N-1,\ v=\log N\le N^{.00056}\), and \FitDisplay{
 \begin{gathered}
 \theta=10^{-39},\quad \Gamma_C=2.10\theta,\quad
 \kappa=\theta/4,\quad h=8\cdot10^{41},\quad X=8.5\cdot10^{41}<U^{.188},\\
 \eta=b=U^{-5},\quad\zeta=10^4\eta,\quad e=\eta/1000,\quad
 K=\lceil100U^5\rceil,\quad T=U^{-13}N/v,\quad
 q_0=3N/T,\quad B_0=7N/(eT).
 \end{gathered}
} The core proof, exact normalization, old and parity-parent marks, true lower bound \(S>\theta\) in both noncore branches, and link and location charges are as in \CalRef{33}. In the new marking step, \textbf{before} cropping, apply \emph{Promotion of Short Bridges}: replace the two- and three-edge bridges by direct paths, inserting all their internal vertices as new anchors in the old link direction. Indeed \(N>100(q_0+1)K^2\). The initial new count \(a_0\le N/K-N/(2K^2)\) and at most \(a_0+2q_0\) entering links give fewer than \(3N/K\) final links and fewer than \(3N/K\) final new anchors plus special positions. This is below both the actual \(.03\eta N\) allowance and the \(4N/K+4q_0\) in the per-guest stock exclusions. For a meeting with two earlier direct neighbors the full off-hull child bound is still \(6eN\) summed over meetings. The ordered injection and all arrays use the new forest, not the old bridges in addition to the promoted paths.

Thus \(B_0+4N/K+4q_0<\theta N/10^6\) and \(200U^{.2}q_0/\kappa^3<\min(\theta N/10^6,\lambda_-N/2)\) still supply all \CalRef{33} selections, including distinct S tips and P paths and all actual parity parents. The sorting exclusions apart from \(16U^{-.2}\) are below \(U^{-8.74}<\delta_S^2/100\), with the whole sum below \(\kappa/4\). Use the maximizing-prefix argument of \CalRef{33}. Consequently one-site densities in \([1.30\kappa,2-1.30\kappa]\), slot and physical protections \(.401\kappa,.001\kappa\) in P, the two-denominator pin rule, and the three S auxiliary offers \(2\cdot10^6/U\) each are unchanged. The S and P inventories do not require a larger \(\theta\).

\subsubsection{2. Exposure at the smaller host order}\label{src-local:Lower34:exposure-at-the-smaller-host-order}

Apply \emph{Entrance Estimates for Separated Attachments} (PE) and \emph{Transfer of the Entrance Estimates}, with the hypotheses on the actual ordinary law and the terminal parameters checked below. Use \FitDisplay{
 \begin{aligned}
 D&=\lceil100KvU^{13}\rceil\le U^{18.019}v,\qquad
 (V_b,V,R_h)=(U^{13.25},U^{18.25},U^{16.3})N^{.0012},\\
 A_p&=U^{9.31}N^{.0009},\quad A=U^{14.23}N^{.0009},\quad
 W=U^{7.59}D N^{.001}.
 \end{aligned}
} In particular \(5V+q_0V_b<U^{-8.68}N,\ A_pD/N<U^{-7.619},\
W/N<U^{-9.336}\). No smallness of \(V^2/N\) is used. The old exclusions still meet \(U^{-8.25}\); \(K/T,B_0/N<U^{-16}\), \(3T|F|<U^{-12}N\) and \(3(T/N)V(V+R_h)/N<U^{-11}\). Only the old linked-pair saturation test is optional. Retain the actual link-degree charge stop: charging the full link degrees through first crossing gives \(8\zeta U^{.95}K^2/T<U^{-15.98}\). Keep the actual \(10U^{-15}\) sparse budgets.

Use the read factor \(U^{.64}N^{.00065}\) and PE's three pilot thresholds. The two later pin powers pay the simultaneous tests since \(35(.998-.00056-.002)>16.78+18.019\). With the weighted-erasure thresholds in PE this keeps \FitDisplay{
    (\rho_0,\rho_D,\rho_E)=(U^{-7.55},U^{-6.53},U^{-6.30}),
    \quad 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-5.73}.
} A primary first position has no secondary tag, even when the next position is prescribed. The once-only \(Q_p\) entrance range is at most \(X^5\), so its \(U^{-7.65}\) cost is already in the \(KU^{-12.65}\) message allowance. A later secondary is still averaged by its own test. Keep the \(Q_p\)-separated S request tests, including the helper triples, and actual conditional backup precision \(.01\). Hold \(\omega_b=U^{-6.40},\ \omega_g=U^{-11.5}\); the grouped and late-secondary exponents exceed \(N^{.33}\). The separate singleton and prespecified-ball comparisons, actual exposure of injection tests, and prefix compensator bound \(400N\) persist.

In PE §3 the formal missing intensity uses \(X\), not a raw reciprocal. Set \FitDisplay{
 C_{\rm base}=10^3XV/a_A,\qquad
 C_*=C_{\rm base}+10W<U^{-9.30}N
} with \(1/a_A\) omitted for S. The \(W\) charge, only for pin-entrance roles, has actual restored factor at most \(2UX^6<U^3\). Thus \(10^7(U^6 C_{\rm base}+10U^3W)/N<U^{-6.29}\) and (R) keeps \(4U^{-6.25}\). The single-site (T2) and (DS) terms after restoration are \(U^{-8.70},U^{-6}\) respectively, charged once at the end, not substituted into earlier tests. Use \emph{Transfer of the Entrance Estimates} with \CalRef{33} scalar proof: \(4\cdot10^{12}(U^{-5.73}+2U^{-6}+U^{-8.70})<U^{-5.65}/2\); the other contributions have the same spare margin. Thus the total scalar is at most \(U^{-5.65}\).

\subsubsection{3. Ordinary matching}\label{src-local:Lower34:ordinary-matching}

Every two-ended atom now has its attachment positions at distance at least two inside the atom. Apply \emph{Two Sparse Triangle Types} with \(B=2K+2<U^{5.011}\). Neither a one-position double attachment nor a two-label sextuple can occur. Keep the full survival correction for each token. Use the same deterministic credit schedule with \(\lambda_{\rm bulk}=U^{-11.25},\
J=\lceil5.97\log U/\lambda_{\rm bulk}\rceil,\
\beta_j=U^{-6.03}S_j^{-.82}\) and \(S_J^{-1}<U^{5.971}\).

Replace the sparse exceptions by the two ordinary triangle types and the restricted five- and eight-lists of that note. The high induced hierarchy uses the increment \(.49+.340(k-1)\); \(20BS_J^{-1}N^{-.340}<1/2\). The actual global light pairs fit \(U^8/N+U^{24}/N^2\). At the tight ordinary four-list with an attachment, a primary first site and its internal neighbor carry no secondary factor, and in the secondary case there are at most two incoming links at the specified anchor. These give the \(2^{10}U^{10.55}N^{-.326}\) ratio used in that note. The low, high and sparse hierarchy margins over \(v\) exceed powers \(.071,5.12,.72\), respectively, even at \(N=U^{33}\); here \(N\ge U^{35}\). All credit and signed-support bounds are on the entered rounds, including the first failure. The signed exponent \(N/U^{32.8}>N^{.06}\) suffices.

Thus the missed tolerance is \(\nu=U^{-5.95}\). For \(Y_*\le U\), \(T/Y_*>N^{.59}\), and \(2X(10^4+10^5)\nu<U^{-5.7}/10\). Keep actual charges \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3,5.7\) in S,P. The smaller restricted pair \(U^{4.70}/N\) gives the chronological proposal bound \FitDisplay{
 \Pi\le J\lambda_{\rm bulk}U^{4.70}+2U^4<U^{4.8}<U^{5.02},
 \qquad N^{.3}>4\mathrm e\Pi^2 .
} No proposal independence conditional on acceptance is used.

\subsubsection{4. Parity and terminal orders}\label{src-local:Lower34:parity-and-terminal-orders}

Use the parity-only counts \(P_0,P_1<U^{13.22}v,\ H\le U^{-6}N\) of \emph{Paired Masks and Parity Multiplicity} with the same \(E\le V,\ R_q\le4V\), as in \emph{Transfer of the Entrance Estimates}. Then \(P_0E/N<U^{-3.46}\) and \((.5-.00056)35>13.22+1+3/224\). Both provisional and actual tails pay the \(N^{.5}\) bound. Use \(c=\xi_{\rm path}=10^{-2000}>U^{-9}\) via retained clipping. All other (DE), Hall and multiplicity bounds follow from \emph{Transfer of the Entrance Estimates} and \(4V<a_A N/100\).

In S the true auxiliary charge is still below \(2\cdot10^{-364}\), and all costs fit \(\epsilon_S/1000=10^{-357}\). In P keep \textbf{all} \CalRef{33} §4 parameters including \(p_-=1.75\cdot10^{-166},\ p_-\delta_->U^{-1},\
X^4<Y=100/p_-<10^{168},\ \Gamma=10^{-597},\
a_A=10^{-852},\ b_0=10^{-770}\). Replace the preliminary marked term of \emph{The T36-equivalent Path Floor at 8,050 Decades} by \(10XU^{-9.30}\), below \(10^{-2040}\). This is not raw spending. The two doubled structural bounds \(6\cdot10^{-771},8.3\cdot10^{-857}\), and the marked, mixed, four-raw and cumulative bounds \(10^{-1263},10^{-985},10^{-1276},10^{-1331}\) remain valid. In particular \(10^{-1276}<\Gamma p_-^4/10^8\). No weaker term from an earlier physical split is needed.

Use \emph{Terminal Path Completion in the Unbounded Range} in place of the old local floor. With the actual proposal bound use \(R=\lceil4\mathrm eU^{10.04}+100v\rceil\) for the endpoint test and \(8R\) for the C jump; the exponent is \(>10^{66}\) at the minimum local order. For D and E use the independent repair split \(10^{-7}\) against actual physical vacancy \(\ge5\cdot10^{-7}\) and the revised rate with divisor \(10^{53}(A_{\rm WP}+1)\). The real-rank pair power is \(.6823\), slope \(.228\); at \(m\ge10^{7800}\) one-label spare is at least \(10^{699.66}\) and the live and unit exponents exceed \(10^9,10^{9.9}\), respectively. For G, \(s=10^{-85.5}/2\), the bottom size \(\lceil s^{-26.65}\rceil\) still gives nested relative loss at most \(4s^{2.66}<10^{-34}s^2\); the revised credit exponent is at least \(s^{-.19}\) there, and \(2s^{-90.75}+2<10^{7787}\). The physical and slot payments, parity, integral repairs and exact completion are unchanged.

All normalized power-log comparisons become easier at larger orders. The requirements are now \(n\ge10^{1800}\), \(N\ge10^{6240}\), \(m\ge10^{7800}\), and \(N\ge U^{35}=10^{7840}\), all met by \CalRef{34}. \(\square\)


\subsection{Induced-token calibration}\label{src:Lower33}
For the \hyperref[src:Lower15]{full input} the sufficient bound is \FitDisplay{
                         \boxed{n\ge10^{8064}}.
} Apply \CalRef{32} with the changes below. In particular, the path and ordinary matching hierarchies are distinct. The ordinary one now uses induced lists of high order; the path one keeps the real-rank law and tightens its initial pair cap.

\subsubsection{1. The same core and larger usable margins}\label{src-local:Lower33:the-same-core-and-larger-usable-margins}

Keep the same C proof for \(n\ge10^{1800}\), with \(\theta=10^{-39},\ \Gamma_C=2.10\theta\). Use \emph{Paired Masks and Parity Multiplicity} over the \hyperref[src:Direct-stock-both]{common supply} in \CalRef{32}. This does not assume a larger stock of core edges. Both branches have \(S>\theta\) before sorting. Take \FitDisplay{
 \begin{gathered}
 U=10^{224},\qquad x=13,\quad r=36,\quad z=.95,\qquad
 N=2n+1\ge U^{36},\quad m=N-1,\quad v=\log N\le N^{.00054},\\
 \kappa_S=\kappa_P=\kappa=\theta/4=2.5\cdot10^{-40},
 \quad h=200/\kappa=8\cdot10^{41},\quad
 X=8.5\cdot10^{41}<U^{.188}.
 \end{gathered}
} Use \(K=\lceil100U^5\rceil,\ T=U^{-13}N/v,\ e=U^{-5}/1000\), and \CalRef{32}'s other small parameters. Here \(100\log U<h<X\). There are at most \(B_0+4N/K+4q_0<\theta N/10^6\) nonpin skeleton, hub and new anchor sites per guest with \(q_0=3N/T,\ B_0=7N/(eT)\). The exceptional count \(200U^{.2}q_0/\kappa^3\) is below both \(\theta N/10^6\) and \(\lambda_- N/2\) in P, and \(\lambda_+<\theta/10^5\). The selected leaves, bare paths, protected parity parents, exceptional exclusions and restoration after normalization are therefore supplied exactly as in \CalRef{32}.

Use the sorted \textbf{maximizing prefix} and \emph{Paired Masks and Parity Multiplicity} §1: on permitted sites the one-site densities are between \(1.30\kappa\) and \(2-1.30\kappa\), since \(S/3>4\kappa/3\) and the exceptional and tilt errors each fit \(\kappa/100\). Thus the combined position budget is below \(1-.64\kappa\). The enlarged P mask at \(\delta_+=10^{-40}=.4\kappa\) costs at most \(.401\kappa\) on the slot and \(.001\kappa\) on the pair. Counting the two denominators once each gives \FitDisplay{
 \frac{(1+U^{-5})(1-.63\kappa)}
      {(1-.401\kappa)(1-.001\kappa)}<1-\kappa/10.
} The slacks and raw protection cost less than \(.48\kappa\) in P and \(.13\kappa\) in S. Keep the actual transition ceiling \(10/S\), slot ceiling \(100/\kappa\) and formal \(4/\delta_S\), all below \(X\). In S keep \(\delta_S=10^{-41},\chi=10^{-44},\epsilon_S=10^{-354}\); offer the three auxiliary physical subcolors at \(2\cdot10^6/U\) each inside the same protection. They now cost at most \(U/10^6\) apiece. Unsplit tests still use indicators and actual spending, not reciprocal raw protection or the number offered.

\subsubsection{2. Pin and ordinary exposure at the smaller order}\label{src-local:Lower33:pin-and-ordinary-exposure-at-the-smaller-order}

Use \emph{Separate Full-token Losses from Entrance-role Losses} (TR), with the replacements of \emph{Two Deviation Scales for the Same Pin Exposure}. Retain \CalRef{32}'s role-local \(Q_1\) guards, winning \(Q_p\) filter and initial exclusions. In particular retain both enlarged S request tests including the helper triples. There is \textbf{no} general \(V^2/N\) smallness assumption. We have \FitDisplay{
 \begin{gathered}
 B_0\le U^{18.018}v,\quad
 D=\lceil100KvU^{13}\rceil\le U^{18.019}v,\qquad
 (V_b,V,R_h)=(U^{13.25},U^{18.25},U^{16.3})N^{.0012},\\
 q_0+2U^{.2}q_0^2<U^{-9.74}N,\quad
 5V+q_0V_b<U^{-9.68}N,\quad
 K/T,\ B_0/N<U^{-17}.
 \end{gathered}
} The first fraction with \(16U^{-.2}\) added is \(<\kappa/4\); without that addition it fits even \(\delta_S^2/100\). In the changed-proposal estimate use \(U^{.02}>10^4\), threshold \(U^{-9.66}N^2\) and independent smoothing at \(U^{-15}\). Take the resulting (DS) cost \(U^{-7}\) \textbf{after} restoration only; the preliminary and old-step losses are below \(U^{-8.25}\).

Keep the simultaneous pilot comparison. Use \(U^{.64}N^{.00064}\) for the read factor, \FitDisplay{
 \begin{gathered}
 (\epsilon_p,\epsilon_0,\epsilon_1)=
   (U^{-9.66},U^{-13.57},U^{-6.936}/D)N^{-.0002},\\
 A_p=U^{10.31}N^{.00085},\qquad A=U^{14.23}N^{.00085},
 \qquad W=U^{7.59}D N^{.001}.
 \end{gathered}
} Then \(A_pD/N<U^{-7.620}\), \(W/N<U^{-10.334}\). Use the two preassigned deviations \(U^{-7.64}N^{-.0002}\) and \(U^{-6.9}N^{-.0002}\) for unmodified and tagged pin tests, respectively. The corresponding later variance bounds are \(U^{.72}D/N\) and \(U^{2.72}D/N\); both raw and later exponents exceed \(N^{.01}\). With \(d_*=U^{-16}N^{-.001}\) and \(U^{-14}\) weighted-erasure thresholds, retain the three comparison scales \FitDisplay{
 (\rho_0,\rho_D,\rho_E)=(U^{-7.55},U^{-6.53},U^{-6.30}),
 \quad 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-5.73}.
} Here \(\omega_g=U^{-11.5}\), \(\omega_b=U^{-6.40}\). Late restoration for direct comparisons remains in sums only, not an authorization to use a suppressed resource.

In the ordinary messages the \(K\) earlier exclusions concern host labels; use \((K+1)R_h+20V\) in place of a uniform \((K+20)V\) for the one- and two-site omissions. The special first-step cost occurs at most once, and \FitDisplay{
 KU^{-12.75}+3U^{-11.2}+U^{-7.65}<KU^{-12.65}.
} The unnormalized S request tests cost at most \(U^{-9.6}\) in drift. Keep the actual injection tests, uniform backup precision \(.01\), separate singleton and prespecified-ball bounds, and \(400N\) compensator. The reverse old term is \(<U^{-12}\); the grouped and late-secondary exponents exceed \(N^{.35}\). The earlier link stop gives \(8\zeta U^{.95}K^2/T<U^{-16.98}\) and the geometric fraction stays below \(U^{-15}\).

Use TR §3's separation of costs at the revised powers. With \(C_{\rm base}=10^3UV/a_A\) (omit \(1/a_A\) in S), \FitDisplay{
 C_*=C_{\rm base}+10W<U^{-10.30}N,\qquad
 10^7(U^6 C_{\rm base}+10U^4 W)/N<U^{-6.29}.
} Only pin-entrance roles lose the additional resources. After the late-secondary replacement use the (T2) cost \(U^{-9.70}\) on the summed one-site test, not on an earlier variable replacement. This and (DS) enter once inside the common replication bracket. Keep \(4U^{-6.25}\) in (R), and permit \(10XU^{-10.25}\) on the preliminary marked term. The actual sparse charge is still \(10U^{-15}\). \emph{Paired Masks and Parity Multiplicity} §2 gives the same total restored scalar \(U^{-5.65}\) and \(\lceil Y/\zeta\rceil\omega_g/\zeta<10^{-175}\).

\subsubsection{3. Surviving assignments}\label{src-local:Lower33:surviving-assignments}

Apply \emph{Track Induced Lists at High Ordinary Orders} with \emph{Weight the Two Matching Exposures by Their Actual Test Support}. Keep \(B=2K+2<U^{5.011}\), linked cap \(\lfloor T/(U^{.95}K^2)\rfloor\), and the same actual pre-match and conditional reserve comparisons of \CalRef{32}. Use \(\lambda_{\rm bulk}=U^{-11.25}\), \(J=\lceil5.97\log U/\lambda_{\rm bulk}\rceil\) and deterministic CC tolerance \(U^{-6.03}S_j^{-.82}\). Then \(U^{5.97}\le S_J^{-1}<U^{5.971}\). The actual pair, light and restricted pair ceilings and open-triple convention are unchanged. At high ranks record physical edges induced by the named hosts and the appropriate slots when the guest is known. The coefficient bound \(2S_j^{-1}N^{-.47}\) follows by the unique enlargement and the convergent size sum, since \(20B S_J^{-1}N^{-.319}<1/2\). All contributions still use the same underlying assignment law.

The four hierarchy powers over \(v\) exceed \(.074,5.87,.024,.41\), including the two-factor survival corrections. The unit prefixes retain powers \(.25,.1966\). Use the actual support and provisional assignment variance bounds for the signed tests; the exponent \(N/U^{32.8}>N^{.08}\) now replaces the earlier insufficient \(N/U^{37.8}\) comparison. At \(\nu=U^{-5.95}\), \(10U^{-5.97}<\nu/50\), \(T/Y_*>N^{.61}\) for \(Y_*\le U\), and \(2X(10^4+10^5)\nu<U^{-5.7}/10\). Thus \CalRef{32}'s signed, vacancy, missed and actual repair conclusions hold with exponents \(5.3,5.7\); \(\Pi<U^{5.1}\) and \(N^{.3}\ge U^{10.8}>4\mathrm e\Pi^2\).

\subsubsection{4. Parity and endgames}\label{src-local:Lower33:parity-and-endgames}

Use \textbf{parity parents only} for the first three counts of (DE). In \emph{Paired Masks and Parity Multiplicity} §3 the multiplicity due to hubs is at most \(4U^{.2}q_0\) by the hub occurrence cap. For the other parents prelist both stopped counts and changed proposals. There are at most \(2N\) selected leaves with at most two at a parent. The provisional and actual point bounds \(2/N,4/N\), and the change probability \(2U^{-8.25}\), give the quoted simultaneous chord bounds. In particular use \FitDisplay{
 P_0,P_1\le4U^{.2}q_0+1000v<U^{13.22}v,\quad
 H\le U^{-6}N,\quad E\le V,\quad R_q\le4V.
} The last two counts remain immutable erasures and raw exclusions. Take \(c=\xi_{\rm path}=10^{-2000}>U^{-9}\) by \CalRef{32}'s retained clipping argument. Now \(P_0E/N<U^{-4}\) and \((.5-.00054)36>13.22+1+3/224\). This pays the actual \(H+P_0E+P_0\) comparison and \textbf{both} parity tails even at power \(N^{.5}\); the other clipping, multiplicity and Hall comparisons are those of \emph{Paired Masks and Parity Multiplicity} §3 and \emph{Two Deviation Scales for the Same Pin Exposure} §4, using \(4V<a_A N/100\). No independent sampling of the final set was assumed.

In S, \(2\cdot10^{14}X^2(U/10^6)^3\zeta<2\cdot10^{-364}\) and the actual scalar, sparse and measured losses together fit \(\epsilon_S/1000=10^{-357}\). Keep \(N\ge10^{6240}\). For P use \emph{A Third Conditional Path Stock} with half lower endpoints in the first four columns: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&40&83&88&262&531&557&597&583&551&852 .
\end{array}
} Then \(b_0=10^{-770},\ p_-=1.75\cdot10^{-166},\
p_-\delta_-=8.75\cdot10^{-207}>U^{-1},\
d=10^{-171}/4,\ X^4<Y=100/p_-<10^{168}\). In \emph{Preserve the Common Mass in Spoke Comparisons} §4 use \(1/S\le X\), as detailed in \emph{Paired Masks and Parity Multiplicity} §4; the two doubled structural charges are below \(6\cdot10^{-771}\) and \(8.3\cdot10^{-857}\). The lower one leaves more than \(.4b_0\); the upper one fits \(a_A/1000\). The true marked, mixed, four-raw and separate cumulative costs are below \(10^{-1263},
10^{-985},10^{-1276},10^{-1331}\), with \(\Gamma p_-^4/10^8=9.37890625\cdot10^{-1269}\). These comparisons use the preliminary normal loss only where required, not as raw spending.

For the local proof use \emph{The T36-equivalent Path Floor at 8,050 Decades} also in place of the earlier local floor in \emph{Paired Masks and Parity Multiplicity}. At \(m\ge10^{8050}\), transpose exponent \(>N^{.4}/10^{3212}\) suffices. Use the real-rank starting cap \(m^{-.685}\), slope \(.228\), and the same E side-only \(10^{-1600}\). The one-deficit spare is \(m^{.087}\ge10^{700.35}\); live and unit exponents exceed \(10^{36},10^{18}\) respectively. At \(s_G=10^{-85.5}/2,\ \gamma_F=10^{-40}s_G^2\) the squared \emph{Preserve the Live Free Sets While Correcting the Discrepancy} comparison reads \(524>523.80618\ldots\), and \(2s_G^{-92.10}+2<10^{7903}\) pays the cubic G order. All bounds hold for larger orders: the normalized power-log size checks have increasing slack from the displayed floor. Thus \(n\ge10^{1800},N\ge10^{6240},m\ge10^{8050}\) and \(N\ge U^{36}=10^{8064}\) hold at \CalRef{33} and above. \(\square\)


\subsection{Separate pin-protection calibration}\label{src:Lower32}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                          \boxed{n\ge10^{8740}}.
} Use \CalRef{31}, with the substitutions below. A normal role can now lose a slot without suppressing every other role there. The path quotas are larger; the original classification and the entire C proof are unchanged.

\subsubsection{1. Supplies and slot budgets}\label{src-local:Lower32:supplies-and-slot-budgets}

Use \emph{Separate the Kernel Margin from the Number of Terminal Leaves} and \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply}. The threshold is still \(\theta=10^{-39}\), with \(S>\theta\) before sorting on both branches: count disjoint nonhub core and pendant edges as in \CalRef{31}. Take \FitDisplay{
 \begin{gathered}
 U=10^{230},\quad x=13,\quad r=38,\quad z=.95,\qquad
 N=2n+1\ge U^{38},\quad m=N-1,\quad v=\log N,\\
 \kappa_S=\kappa_P=\kappa=\theta/10,\quad
 100\log U<h=200/\kappa=2\cdot10^{42}
 <X=8.5\cdot10^{42}<U^{.188}.
 \end{gathered}
} Retain \(K,T,\eta,e,\zeta,b\), the two pin inflations, the backup slots \(\kappa/100\) and S offers \(200/U\) as in \CalRef{31}, using this \(U\). In S this changes the \textbf{bulk} margin only: \(\delta_S=10^{-41},\chi=10^{-44},\epsilon_S=10^{-354}\). The exceptional and selected quotas persist: \(q_0/N=3/T\), \(200U^{.2}q_0/\kappa^3<\min(\theta/10^6,\lambda_-/2)N\) with §4's path fraction, and \(\lambda_+<\theta/10^5\).

Use \emph{Separate the Kernel Margin from the Number of Terminal Leaves} §1's maximizing-prefix argument, not a blanket claim about all insertions: \(16U^{-.2}+\omega_g/10<\kappa/4\) and the extra caps are inactive in that prefix. The resulting permitted densities are between \(3\kappa\) and \(2-3\kappa\); the combined slot mass is below \(1-\kappa\). In P now \(\delta_+=\kappa/10\), with raw slot and physical costs \(<.101\kappa\) and \(<.001\kappa\). In S both raw rates are \(\chi\). Even the larger inflation gives \FitDisplay{
 \frac{(1+U^{-5})(1-\kappa/2)}
 {(1-.101\kappa)(1-.001\kappa)}<1-\kappa/10 .
} The slacks and raw protection together cost \(<\kappa/5\) on either slot. The transition and actual slot reciprocals fit \(X\); the S unsplit raw indicators do not cost \(\chi^{-1}\). No \(10^{-37}\) core stock is used.

\subsubsection{2. Exposure and the role test}\label{src-local:Lower32:exposure-and-the-role-test}

Apply \emph{Put the Extra Prohibition on the Pin Role, Not on the Token} to \CalRef{31} §2. Use the same \(q_0,B_0,D,V_b,V,R_h\) and pilot. Here \(v\le N^{.0005}\) already at \(10^{8740}\), and \FitDisplay{
 \begin{gathered}
 D\le U^{18.018}v,\quad B_0/N,\ K/T<U^{-19},\quad
 5V+q_0V_b<U^{-11.68}N,\qquad
 q_0+2U^{.2}q_0^2<\omega_g N/10,\\
 16\cdot10^6(\log U)^3<U^{.067},\qquad
 U^{.02}>10^4>160(\mathrm e-1).
 \end{gathered}
} The last comparison pays the old changed-proposal compensator at threshold \(U^{-11.66}N^2\), without needing \(U^{.02}>10^5\). Keep the common simultaneous pilot comparison, read bound \(U^{.64}N^{.00058}\) and \CalRef{31}'s \(A,W\), with \FitDisplay{
 A_p=U^{11.995}N^{.0008},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)=
 (U^{-11.34},U^{-13.57},U^{-6.936}/D)N^{-.0002}.
} Then \(A_pD/N<U^{-7.937},\ W/N\le U^{-12.335},\
V^2/N\le U^{-1.424}\). Use the corresponding deviations and weighted erasure \(d_*=U^{-18}N^{-.001}\) of \emph{Put the Extra Prohibition on the Pin Role, Not on the Token} §2. In particular the two pin exposure exponents exceed \(N^{.005},N^{.01}\); the modified old and pin laws do not use a bound on \(D^2/N\).

At the first position of an atom attached to a free pin use both \(Q_1\) guards of \emph{Put the Extra Prohibition on the Pin Role, Not on the Token} §1; other normal roles use \(Q_0\). Keep the \(Q_p\) rule on retained winners, the actual resource tokens, all raw rules and the separate S (I) and (3) witness tests of \CalRef{31}; their extra drift \(800(L+1)U^2\epsilon_p<U^{-9.29}\) fits. The two mixed pin averages retain exactly their guards. Apply the late-secondary replacement before charging (T2), using the separate predictable omissions, not a pin average on a prohibited first slot. Thus \FitDisplay{
 10^4(2X^3)W/N<\omega_g/100,\qquad
 C_*<U^{-12.30}N,\qquad 10^7U^6 C_*/N<U^{-6.26}.
} Use \(4U^{-6.25}\) for (R) including its four-factor telescope, \(10XU^{-12.30}\) for preliminary marked loss, and still \(10U^{-15}\) for actual sparse losses. These are different charges.

The first step, separate secondary and regular step errors retain \CalRef{31}'s three tolerances. Keep \((\rho_0,\rho_D,\rho_E)=(U^{-7.55},U^{-6.61},U^{-6.30})\), the restored pin term below \(U^{-5.73}\), \(\omega_b=U^{-6.40},\omega_g=U^{-11.5}\), the \(400N\) compensator, main \(U^{-12.65}\), backup \(.01\), all real injection and separate capture tests. The reverse old term is \(<U^{-14}\); the basic, grouped and late-secondary exponents reach \(10^{-5}U^{.2}v,N^{.39},N^{.38}\). Use \emph{Separate the Kernel Margin from the Number of Terminal Leaves} §2, so the old contributions fit \(U^{-6.5}\), the singleton charge relative to \(\zeta\) is \(<10^{-180}\) and the total restored error remains \(<U^{-5.65}\).

\subsubsection{3. The ordinary rank at this height}\label{src-local:Lower32:the-ordinary-rank-at-this-height}

Use \emph{Matching Through a Shorter Final Epoch}, including its \textbf{full earlier link charge} before a possible crossing: \FitDisplay{
 8\zeta U^{.95}K^2/T<U^{-18.9},\qquad
 T/Y_*>N^{.63}\quad (Y_*\le U).
} Here \(8\cdot101^2<U^{.022}\) and \(-38(.9995)+13+.95+10+.022+4/230-5<-18.9\). This is the sharper fraction with the link stop, not the crude unweighted count. The single-label light cost remains \(\le2\cdot10^{-4}U^{-22.386}/v\).

Here are the height details for \(U=10^{230}\). Use \(K\le U^{5.01}\) and \textbf{\(B=2K+2<U^{5.011}\)}. The initial exponents of \emph{Matching Through a Shorter Final Epoch} §2 still apply: \(24.55+\log_U(4\cdot2^9)<38(.666-.0005)\), \(30.55+\log_U24<38(.82-.0005)\); the generic per-label bound \(U^{5.7}\) absorbs \(16KX^3<U^{5.59}\), and the uniform higher-order spare powers are still \(.47,.54\). Use the same slopes, open triples and two-survival rigid update as there.

For clarity, the exceptional \textbf{jump} in a closed-triple update of an ordinary pair in \emph{Bypass Closed Triples When Tracking Joint Survival} has the following small-support justification. If the pair contains the atom token, the anchors and the shared new label are determined in any rigid completion: with one physical edge one endpoint is a fixed anchor and the other is new. At most two remaining tokens can contribute. For a pair of physical edges the shared new label is fixed; any one mark has at most one atom token and at most one slot at this label. Finally a slot and physical edge having a rigid completion force the fixed guest's anchor at the other end of the edge; they are globally heavy by \emph{Classify Slot-attachment Pairs Globally}. They give no light contribution, and for the full pair the exceptional extension coefficient has the extra factor \(b_L/b_H=U^{-10}\), more than paying for \(B\) possible terms. Thus the exceptional jump bound holds even though a count of completions per extension alone would not bound the number of extensions in a mark. This also applies to the same update at prior heights.

Take the same \(J=\lceil5.99\log U/\lambda_{\rm bulk}\rceil\), \(\lambda_{\rm bulk}=U^{-11.25}\), and deterministic recursion of \emph{A Deterministic Survival-dependent Credit Tolerance}. Then \(S_J^{-1}<U^{5.995}\), \(J\lambda_{\rm bulk}<U^{.02}\). The first coefficient in \emph{Matching Through a Shorter Final Epoch} §3 now costs \(U^{5.011+5.995}\), still leaving \(>.05\) of a power for constants after summation against \(U^{11.08}\). The same Bernstein powers over \(v\) are \(.111,5.051,.56,.32\) or better; they pay both unions. For credits \(B^2b_L\le U^{.022}b_H\), \(2+U^{.022}<U^{.03},\ 256+64U^{.022}<U^{.04},\
2B<U^{5.02}\), retaining both prefix exponents. Use \(B\lambda_{\rm bulk}<U^{-6.23}\) in the signed drift. The support bound \(N/U^{37.8}>N^{.005}\) suffices, and \(10U^{-5.99}N<\nu N/50\) at \(\nu=U^{-5.95}\). Keep \CalRef{31}'s true conditional backup and proposal inputs and conclusions, with \(N^{.3}\ge U^{11.4}>4\mathrm e\Pi^2\) for \(\Pi<U^{5.1}\), and cap exponents \(5.3,5.7\).

\subsubsection{4. Both terminal arguments}\label{src-local:Lower32:both-terminal-arguments}

In S the doubled structural charge is \(2\cdot10^{14}X^2(U/100)^3\zeta<2\cdot10^{-362}\). It and the other actual allowances of \emph{Separate the Kernel Margin from the Number of Terminal Leaves} §3 fit \(\epsilon_S/1000=10^{-357}\). Keep \(N\ge10^{6240}\).

For P use \emph{A Second P-only Stock Increase with the Same Core Threshold}: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&41&85&90&267&541&567&607&593&561&875 .
\end{array}
} Use integer quotas and half lower endpoints in the first four columns. Here \(b_0=10^{-789},\ d=10^{-175}/4,\
p_-=1.75\cdot10^{-170},\ p_-\delta_-=8.75\cdot10^{-212}>U^{-1}\), \(X^4<Y=100/p_-<10^{172}\). The doubled structural costs fit \(6\cdot10^{-793}\) and \(8.3\cdot10^{-881}\). The actual marked, mixed, four-raw and separate cumulative costs are respectively below \(10^{-1297},10^{-1012},10^{-1310},10^{-1367}\), with \(\Gamma p_-^4/10^8=9.37890625\cdot10^{-1295}\). Use the separate comparisons, not the generic scalar on four-raw spending.

Take \(c=\xi_{\rm path}=10^{-2000}\) by \emph{Use the Retained Test Floor in the Parity Clipping Budget}, with \(b_{\rm ret}=10^{-1170}\) only on retained forecasts. The upper restriction has reciprocal log \(<1786\), and \(p_-^2\delta_-^2>10^{-423}\) pays the greedy comparison including \(2/c\). Then \(1/c<U^9\). All six (DE) conditions of \CalRef{31} §4 hold with the new constants: in particular \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000\) and \(.509\cdot38>18.25+1+5/230\) for both parity tails.

Use \emph{An Local Order for the Enlarged P Stock} with the actual new row as specified in \emph{A Second P-only Stock Increase with the Same Core Threshold} §§2--3. At \(m\ge10^{8250}\), \(b_{\rm loc}=10^{-1016}\) gives C exponent \(>N^{.4}/10^{3280}\). The real-rank slope \(.228\) and actual inflation \(<10^{1822}\) give live and unit exponents \(>m^{.228}/10^{1833}\) and \(>m^{.68}/10^{5600}\). With \(s_G=10^{-87.5}/2\) and \(\gamma_F=10^{-40}s_G^2\), the squared \emph{Preserve the Live Free Sets While Correcting the Discrepancy} comparison is \(534>533.80618\ldots\). The cubic absorber and corrected orientation require \(2s_G^{-92.10}+2<10^{8087}\). Thus the four bounds \(n\ge10^{1800},N\ge10^{6240},
m\ge10^{8250},N\ge U^{38}=10^{8740}\) hold at \CalRef{32} and above. \(\square\)


\subsection{Enlarged path-quota calibration}\label{src:Lower31}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                         \boxed{n\ge10^{9165}} .
} Apply \CalRef{30} with the following replacements. The actual core threshold has not moved; the larger P-only reserve uses spare space in a protected slot. The new ordinary order uses a separate relation for winning pins and a shorter matching schedule.

\subsubsection{1. Classification, stock and common setup}\label{src-local:Lower31:classification-stock-and-common-setup}

Keep \CalRef{30}'s C proof for \(n\ge10^{1800}\), with \(\Gamma_C=2.10\cdot10^{-39}\) and \(\theta=10^{-39}\). Read the split with \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply}. In particular, also in the S branch the nonpin fraction is \(S>\theta>8\delta_S\) \textbf{before sorting}: in a normalized guest at least \(c_i-P_i-2h_i\) core edges and \(P_i-h_i\) disjoint pendant edges have no hub endpoint. Use their sum; a singleton has \(c_i=0\). The parent and bare-path counts and the exceptional-guest restrictions stay as in \CalRef{30}.

Use \emph{An Enlarged P Protection Allowance at the Original Core Threshold}, with \FitDisplay{
 \begin{gathered}
 U=10^{235},\quad X_S=10^{44},\quad X_P=8.5\cdot10^{43},
 \qquad x=13,\quad r=39,\quad z=.95,\\
 N=2n+1\ge U^{39},\qquad m=2n,\quad v=\log N,\quad
 K=\lceil100U^5\rceil,\quad T=U^{-13}N/v .
 \end{gathered}
} Keep \(\eta=b=U^{-5},\ e=\eta/1000,\ \zeta=10^4\eta\), \(\kappa_S=\theta/400,\ \kappa_P=\theta/10\), the two pin inflations, backup slots \(\kappa/100\) and S offers \(200/U\). In each application \(100\log U<h=200/\kappa
\le X<U^{.188}\) using its own \(X\). Use the linked-pair cap \(\lfloor T/(U^{.95}K^2)\rfloor\). The two cardinality estimates of \CalRef{30} §1 continue to hold including \(200U^{.2}q_0/\kappa^3<\lambda_-N/2\) in P. The actual new \(\lambda_P\) remains below \(\theta/10^5\).

In P take \(\delta_{P,+}=10^{-42}=\kappa_P/100\), instead of the old \(\kappa_P/1000\). In the notation of §4, \(\delta_{P,+}+10\lambda_++2a_A+2/N<\kappa_P/50\) and \(600\lambda_+^2/S^2<\kappa_P/100\). The combined pin and ordinary ideal slot mass is at most \(1-\kappa_P/3\). After paying the ordinary slack, shadow, backup and raw protections (\(.05+.01+.01+.02\) times \(\kappa_P\)), more than \(\kappa_P/5\) remains. Keep the actual subdivision and both survival normalizations of \emph{An Enlarged P Protection Allowance at the Original Core Threshold}. No use is made of a \(10^{-38}\) stock.

\subsubsection{2. Winning entries and public comparisons}\label{src-local:Lower31:winning-entries-and-public-comparisons}

Apply \emph{Separating the First Ordinary Position at a Retained Pin} to \CalRef{30} §2. Keep \(q_0=3N/T,\ B_0=7N/(eT),\ D=\lceil100KvU^{13}\rceil\). We have \(v\le N^{.00048},\ B_0\le D\le U^{18.018}v,\
q_0<eD,\ D(q_0+2)<N,\ e^2T>4K^2,\ B_0<N/(10K)\). Use \FitDisplay{
 \begin{gathered}
 (V_b,V,R_h)=(U^{13.25},U^{18.25},U^{16.3})N^{.001},\\
 (A_p,A,W)=(U^{13.06}N^{.0008},U^{14.23}N^{.0008},
                                  U^{7.59}DN^{.001}).
 \end{gathered}
} Then \(5V+q_0V_b<U^{-11.68}N,\ B_0/N,K/T<U^{-20}\), \(8U^{.95}K^2/T<U^{-15.009}\). Retain the common pilot comparison, with read bound \(U^{.64}N^{.00058}\). Use the nested \(Q_p\subseteq Q_0\subseteq Q_1\), with thresholds \((U^{-12.405},U^{-13.57},U^{-6.936}D^{-1})N^{-.0002}\). The late deletion of winning entries may use \(Q_p\); actual occupancy, played pairs and the initial prohibitions are unchanged. All retained winners consume both resources. Use \(Q_0\) on the ordinary filters and \(Q_1\) for the two normal tags, as specified there.

For an extra retained free pin the weaker drift at its first variable position occurs at most once per atom, so \FitDisplay{
 KU^{-12.75}+3U^{-11.2}+U^{-9}<KU^{-12.65}.
} In S prelist \textbf{both} the first line of (I) and the \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} §2 (3) tests with request guest and parent \(i,y\) outside \(Q_p\). For (3) require \(j\) outside \(Q_0\) of both \(i,y\); losing at most \(2V+1\) names still leaves \(\delta_S^3N/(2\cdot10^4)\) witnesses in §3 (5). The extra drift \(800(L+1)U^2\epsilon_p<U^{-10.35}\) fits. Use the unsplit physical indicator before actual losses, and keep the original close-pair convention for physical edges.

Here \(A_pD/N<U^{-7.871},\ W/N\le U^{-13.3335},\
V^2/N\le U^{-2.422}\). Only preliminary normal suppressions use \(W\); for (T2) use the actual single-site charge \(10^4(2UX^3)W/N<\omega_{\rm g}/100\). Use \(C_*<U^{-13.31}N\) and \(10^7U^6 C_*/N<U^{-7.27}\) for the integrated estimates, hence \textbf{\(4U^{-7.25}\)} in (R) and its cumulative telescope, rather than the former \(4U^{-8}\). The true sparse cost remains \(10U^{-15}\).

Keep \(\omega_{\rm b}=U^{-6.40},\ \omega_{\rm g}=U^{-11.5}\), the \(400N\) compensator, main precision \(U^{-12.65}\), uniform backup \(.01\) and all actual injection and separate capture tests. Use \((\rho_0,\rho_D,\rho_E)=(U^{-7.55},U^{-6.61},U^{-6.30})\). In the restored direct average, the difference from actual allowed tags is paid using the grouped mass on the prescribed \(Q_0(y)\) ball. Thus \FitDisplay{
 2X^4(\rho_D+U\omega_{\rm g})+2X^3\rho_E<U^{-5.73}.
} No deleted direct edge is made available. Keep the \(U^{-8.25}\) old-step estimates and \(3T|F|<U^{-12}N\); the reverse term is \(<U^{-15}\). The basic, grouped and late-secondary exponents are at least \(10^{-5}U^{.2}v,N^{.40},N^{.40}\) respectively. \emph{An Enlarged P Protection Allowance at the Original Core Threshold} §2 gives \(\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta<10^{-184}\) and the same restored scalar \(U^{-5.65}\), using the new pin term and the actual one-site and grouped estimates.

\subsubsection{3. Ordinary survival and conditional repairs}\label{src-local:Lower31:ordinary-survival-and-conditional-repairs}

Use \emph{Matching Through a Shorter Final Epoch} with \CalRef{30}'s closed-triple convention, \(\lambda_{\rm bulk}=U^{-11.25}\) and the same deterministic credit recursion, but \(J=\lceil5.99\log U/\lambda_{\rm bulk}\rceil\). Then \(U^{5.99}\le S_J^{-1}<U^{5.995}\). At the new cap the two-attachment light contribution is \(\le2\cdot10^{-4}U^{-22.386}/v\), below a quarter of the light ceiling. Keep the three pair ceilings, use the slopes \(.295,.425\) through order eight and thereafter, and take the ordinary rigid and restricted two-label exceptional exponents \(.334\) and \(.78,.95\). The Bernstein powers over \(v\) at even \(U^{38}\) reach \(.111,5.051,.56,.32\). The two unit-credit powers \(.25,.1966\) persist, and \(N/U^{37.8}>N^{.03}\) here. The final active correction is at most \(10U^{-5.99}N<\nu N/50\) with \(\nu=U^{-5.95}\).

Retain all actual prematching and conditional repair tests. We have \(T/Y_*>N^{.64}\) even at \(Y_*=U\), and the same \(2X(10^4+10^5)\nu<U^{-5.7}/10\). Thus the signed, vacancy and actual incidence conclusions of \CalRef{30} §3 hold with the same \(\nu\) and cap exponents \(5.3,5.7\) respectively. The shorter schedule preserves \(\Pi<U^{5.1}\), so \(N^{.3}\ge U^{11.7}>4\mathrm e\Pi^2\).

\subsubsection{4. Endgames and full order}\label{src-local:Lower31:endgames-and-full-order}

Use \CalRef{30}'s S parameters. The doubled cost \(2\cdot10^{-370}\) and the other scalar, sparse and actual losses fit \(\epsilon_S/1000=10^{-357}\); \(N\ge10^{6240}\) suffices.

Use \emph{A Larger Path Reserve at the Same Global Stock} for P, with the full-order integer quotas and half lower endpoints in the first four columns: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&42&87&92&272&551&577&617&603&571&894 .
\end{array}
} Then \(b_0=10^{-807},\ d=10^{-179}/4,\ p_-=1.75\cdot10^{-174}\), \(p_-\delta_-=8.75\cdot10^{-217}>U^{-1}\), \(X_P^4<Y=100/p_-<10^{176}\) and \(1/c<10^{4628}<U^{20}\). The two structural costs are below \(1.15\cdot10^{-809}\) and \(1.15\cdot10^{-899}\), fitting \(b_0\) and \(a_A/1000\) with the other specified charges. The actual marked, mixed and four-raw upper bounds are \(10^{-1325},10^{-1034},10^{-1339}\), respectively; the last is below \(\Gamma p_-^4/10^8=9.37890625\cdot10^{-1321}\). Use the separate comparisons of \emph{An Enlarged P Protection Allowance at the Original Core Threshold} §3; in particular \(120U^{-7}+16(\nu+4U^{-7.25})<\Gamma p_-^4/10^5\).

For (DE) keep \(P_0,P_1\le4V,\ H=800V^2,\ E_{\rm erase}\le V,\
R_q\le4V\). Then \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\
4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100\), \((16V+2)/(\delta_-Nm_0^2)<\beta^2\) at \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\); \(.509\cdot39>18.25+1+5/235\) for both parity tails.

At \(m\ge10^{9130}\) the local proof uses \(e_{\rm side}=10^{-1600}\), real-rank slope \(.210\) and the at-most-two fully prescribed edges for two fixed interiors. The normalized live exponent exceeds \(m^{.210}/10^{1885}\). Use \(s_G=\sqrt d=10^{-89.5}/2\) directly, without further rescaling. At \(\gamma_F=10^{-40}s_G^2\) the squared \emph{Preserve the Live Free Sets While Correcting the Discrepancy} comparison is \(544>543.80618\ldots\); \(2s_G^{-101.60}+2<10^{9125}\) covers the cubic menu and actual rank-three rates of \emph{A Larger Path Reserve at the Same Global Stock} §3.

Thus \(n\ge10^{1800}\), \(N\ge10^{6240}\), \(m\ge10^{9130}\) and \(N\ge U^{39}=10^{9165}\) all hold at \CalRef{31} and above. \(\square\)


\subsection{Normalized-stock calibration}\label{src:Lower30}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                       \boxed{n\ge10^{9600}} .
} Use \CalRef{29} and its predecessors with the replacements below. In particular we change the supply argument, not just the three numerical cutoffs in the old split.

\subsubsection{1. Stock and classification}\label{src-local:Lower30:stock-and-classification}

The following calibration uses the companion \hyperref[src:Far-reserve-39]{\emph{Enlarged Aggregate-Core Allowance}} at \(n\ge10^{1800}\), keeping the regular stock of \CalRef{29}. Now \(\gamma=8.5\cdot10^{-33},\ \gamma_L=1.04\cdot10^{-18}\), the exceptional fraction is below \(1.225\cdot10^{-7}\), and \(\Gamma_C=2.10\cdot10^{-39}\). For the other branches take \FitDisplay{
 \begin{gathered}
 t=39,\quad \theta=10^{-39},\quad U=10^{240},\quad X=10^{44},\quad
 x=13,\quad r=40,\quad z=1,\\
 N=2n+1\ge U^{40},\quad m=2n,\quad v=\log N,\quad
 K=\lceil100U^5\rceil,\quad \xi=U^{-13},\quad T=\xi N/v,\\
 \eta=b=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta .
 \end{gathered}
} Retain \(\kappa_S=\theta/400,\ \kappa_P=\theta/10\); \(100\log U<h=200/\kappa\le X<U^{.187}\). Keep the pin inflations, backup slot \(\kappa/100\), S offers \(200/U\) and link cap \(\lfloor T/(UK^2)\rfloor\).

For the classification step use Appendix~\ref{src:Direct-stock-both},
\S\S1--3. Its requirements are \(n\ge10^{1800}\), \(0<\theta\le.01\),
\(\theta N>10^8\), the exceptional and per-guest loss estimates displayed
below, and the independent core hypothesis \(\Gamma_C\ge2.10\theta\).
Here \(\theta=10^{-39}\), \(X=10^{44}=10^5/\theta\), and
\(\kappa_S,\kappa_P,\lambda_P\) have the stated ranges.
Use the expanded \emph{Normalized Stock and Nonpin Supply} \S2 in place of the
older stock comparison for this supply call, as directed by the
in-file proof concordance (Appendix~\ref{app:source-concordance}). The expanded
supply proof does not establish the independent core hypothesis. If the sum of core excesses \((s(G)-1)^+\) exceeds the C allowance, normalize once preserving this sum. Count distinct leaf parents and disjoint strict bare paths \textbf{after} normalization. With at least \(\theta nN/60\) parents, the remaining S supply suffices at \(\delta_S=\theta/100\). Otherwise the path count exceeds \(\theta nN/50\); independently, the incidence bound on edges of the nonleaf trees gives the required nonpin fraction \(S\ge\theta\) before the sorted insertion. It is not inferred from the path count. The two supply losses are covered by \FitDisplay{
 B_0+4N/K+4q_0<\theta N/10^6,\qquad
 200U^{.2}q_0/\kappa^3<\theta N/10^6,
} with the latter also \(<\lambda_P N/2\) in P, since \(\lambda_P\ge\lambda_->U^{-1}\); see §2 for \(B_0,q_0\). Thus both the parity reserve and sufficiently many nonexceptional marked rows survive, with \(\lambda_P\le\theta/10^5\). No second batching is used. Restrict to the original guests at the end.

\subsubsection{2. Geometry and exposure}\label{src-local:Lower30:geometry-and-exposure}

Apply \emph{Pin Projections After Late-attachment Averaging} and then \emph{Three Pin Accuracies Instead of One}. Keep the original hubs and the structural replacements in \CalRef{28} §1; in particular do not reimpose \(40K^2T<\eta N/10\). Use \FitDisplay{
 \begin{aligned}
 q_0&=3N/T,&B_0&=7N/(eT)\le U^{18.017}v,&
 D&=\lceil100Kv/\xi\rceil\le U^{18.018}v,\\
 V_b&=U^{13.25}N^{.00095},&V&=U^{18.25}N^{.00095},&
 R_h&=U^{16.3}N^{.00095},\\
 A&=U^{14.23}N^{.0008},& W&=U^{7.80}DN^{.001}.
 \end{aligned}
} Here \(v\le N^{.00047},\ v^2\le N^{.00095},\ q_0<eD,\ B_0\le D,\
D(q_0+2)<N,\ B_0<N/(10K),\ e^2T>4K^2\), and \(5V+q_0V_b<U^{-11.68}N\). Keep the least dyadic \(q\ge h^2v\) with the common \(3N^{-6}\) overload charge once. The read bound is \(U^{.64}N^{.00055}\); use \(\epsilon_0=U^{-13.57}N^{-.0002}\) and \(\epsilon_1=U^{-7.145}D^{-1}N^{-.0002}\). In particular \FitDisplay{
 W/N\le U^{-14.1232},\qquad AD/N\le U^{-7.7012},
 \qquad V^2/N\le U^{-3.424}.
} These ratios use the decreasing powers of \(N\) at the lower endpoint. Pay \(W\) only on preliminary normal edges and slots, not raw, direct, backup or occupied incidences. Use \(C_*<U^{-14.10}N,\ 10^7U^6 C_*/N<U^{-8.06}\), \(10^4(2UX^6)W/N<\omega_{\rm g}/100\), and \(4U^{-8}\) in (R). The actual sparse cost remains \(10U^{-15}\).

The three pin tolerances are \FitDisplay{
 \rho_0=U^{-7.55},\qquad\rho_D=U^{-6.61},\qquad
 \rho_E=U^{-6.48}.
} In particular \(2\rho_0<U^{-7}\). Use the actual denominator estimates, raw direct tags, separate positive and signed comparisons, and the final-only old-proposal smoothing in \emph{Three Pin Accuracies Instead of One}. The direct predecessor of concern has no second predecessor when it is a free pin; average a late secondary before the primary comparison. The outside factors therefore give \(2X^4\rho_D+2X^3\rho_E<U^{-5.85}\). This replaces only the public pin term, not the injection or single-name bounds.

Use \emph{Spokes with the Direct Core Stock and Shorter Geometry} §1 with \(\omega_{\rm b}=U^{-6.40},\ \omega_{\rm g}=U^{-11.5}\), main tolerance \(U^{-12.65}\), backup \(.01\). Here \(K/T,B_0/N<U^{-21},\ 8UK^2/T<U^{-15.95}\), \(\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta<10^{-187}\). Old step and preliminary losses are \(\le U^{-8.25}\); \(3T|F|<U^{-12}N\) and \(3(T/N)V(V+R_h)/N<U^{-16}\). The basic \(400N\) predictable stop, grouped estimates and later-secondary test have exponents at least \(10^{-5}U^{.2}v,\ N^{.42},\ N^{.4}\), respectively. Keep the one-site \(2X^3\) bound and center the two-position sum across guests. The restored scalar cost is bounded by \FitDisplay{
 4\cdot10^{12}\big(U^{.61}\omega_{\rm b}
  +U^{5.5}\omega_{\rm g}+U^{-5.85}+8KX^6 U^{-12.65}
  +U^{-6.5}+U^{-7}\big)<U^{-5.65}.
} Keep the separate marked, signed and actual-spending tests.

\subsubsection{3. Ordinary matching and proposal multiplicity}\label{src-local:Lower30:ordinary-matching-and-proposal-multiplicity}

Use \emph{Bypass Closed Triples When Tracking Joint Survival} over \CalRef{28} §3's continuous credit schedule, with no reset and \(U^{6.10}\le S_J^{-1}<U^{6.13}\). The full, light and restricted pair ceilings are \(U^{-12.35}/v,\ U^{-22.35}/v,\ U^5/N\), respectively. Use slopes \(.283,.410\) through level eight and thereafter, rigid fourth power \(.32\), and the two-label restricted fifth and sixth powers \(.775,.95\). Only ordinary triple observables omit their rigid completions. The skipped part in a pair update has total at most two and maximum \(4U^{12.26}N^{-.32}\), using two powers of \(S_j^{-1}\). At one new label the atom position of a contributing triple is forced, so the generic free-position bound is not used. The Bernstein powers over \(v\) reach \(.08,5.16,.40,.73\) for the low, high and two exceptional terms. The unit ratios \(vU^{.25}/4096,\ vU^{.1966}/64\) and discounted support exponent \(N/U^{37.8}>N^{.05}\) suffice at all entered prefixes.

Apply the actual \emph{A Pre-matching Load Test for Backup Assignments} and \emph{Ordinary Matching with Predictable Backup Incidence} tests with the height checks in \emph{Spokes with the Direct Core Stock and Shorter Geometry} §1; in particular \(96U^2K/T<1\), \(T/Y_*>N^{.64}\) for \(Y_*\le U\), and \(2X(10^4+10^5)\nu<U^{-5.7}/10\). Thus \(\nu=U^{-5.95}\) suffices and actual repair incidence is bounded by \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3,5.7\) for S and P.

Use the \textbf{sharper} simultaneous proposal bound, since the older proxy \(4\mathrm e U^{12}\) is too large at \(U^{40}\). Each prescribed round costs \(\lambda_{\rm bulk} U^5/N\) after cancelling the deterministic survival factor with \(S_j^{-1}\), as in \emph{Count Only Proposals Whose Atom Survived}. Summing the proposal rounds and the conditional backup alternative gives \(\Pi\le J\lambda_{\rm bulk}U^5+2U^4<U^{5.1}\) since \(J\lambda_{\rm bulk}<U^{.02}\). Consequently \(N^{.3}\ge U^{12}>4\mathrm e\Pi^2\).

\subsubsection{4. Terminal orders}\label{src-local:Lower30:terminal-orders}

In S take \(\delta_S=10^{-41},\chi=10^{-44},\epsilon_S=10^{-354}\). The structural cost \(2\cdot10^{-380}\) plus sparse, measured and scalar losses fits \(\epsilon_S/1000\); the order exponent is \(144t+624=6240\).

Use \emph{Two Smaller Local Prescribed-path Orders} §§2--4 in P. Keep the full-order integer quotas and take half lower endpoints in the first four columns. \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&43&89&94&279.5&566&592&632&618&586&913 .
\end{array}
} This enlarges \(\sigma_{1,\pm}\) and \(\Gamma\) relative to \emph{Spokes with the Direct Core Stock and Shorter Geometry} §2, easing its entrance comparisons. Use \(b_0=10^{-829}\), \(p_-=1.75\cdot10^{-178},\ p_-\delta_-=8.75\cdot10^{-222}>U^{-1}\), \(Y=100/p_-<10^{180},\ d=10^{-183}/4\) and \(1/c<10^{4738}<U^{20}\). The lower and upper structural costs are below \(1.15\cdot10^{-830}\) and \(1.15\cdot10^{-920}\), fitting \(b_0,a_A/1000\) with the other specified charges. The marked cost is \(<10^{-1353}\), the mixed raw cost \(10^{-1059}\), and four-raw actual spending \(<10^{-1367}<\Gamma p_-^4/10^8=9.37890625\cdot10^{-1352}\). No generic scalar debit is added to that last comparison.

For (DE) retain \(P_0,P_1\le4V,\ H=800V^2,\ E_{\rm erase}\le V,\
R_q\le4V\). Then \(400Vv<cN,\ 1604V^2<p_-\delta_- N/1000,\
4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100\), \((16V+2)/(\delta_- N m_0^2)<\beta^2\) at \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\); \(40(.51-.00095)>18.25+1+5/240\) covers both parity tails.

For the local \(m\ge10^{9600}\) law keep the real D/E ranks, slope \(.202\), and the E-only side tolerance \(10^5\gamma_D^2\tau_E^4\) of \emph{Two Smaller Local Prescribed-path Orders}. The live exponent exceeds \(m^{.202}/10^{1925}\), and \(.4\log_{10}m\ge3840>2(1917.41)+\log_{10}8\). Only for G multiply \(\lambda_-,\sigma_{0,-}\) by \(10^{-2.5}\), so \(s_G=10^{-94}/2,\ \gamma_F=10^{-40}s_G^2\). Use the true \(d\) in F; \(10^{-559}<10^{-60}\gamma_F d\delta_-^2\) and \(\gamma_E<10^{-6}\sigma_{1,-}^2\). The cubic menu at \(M=\lceil s_G^{-27.1}\rceil\) fits since \(2s_G^{-101.55}+2<10^{9577}\), using the actual vacancy and support bounds at this larger \(s_G\).

Thus \(n\ge10^{1800}\), \(N\ge10^{6240}\), \(m\ge10^{9600}\) and \(N\ge U^{40}=10^{9600}\) all hold at \CalRef{30} and above. \(\square\)


\subsection{Intermediate core-reserve calibration}\label{src:Lower29}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                    \boxed{n\ge10^{10\,707}} .
} Use \CalRef{28}, with the following stock and height replacements. All rank, order, stopped and physical requirements are checked at the new parameters; this is not a substitution into the final maximum alone.

\subsubsection{1. Stock and common construction}\label{src-local:Lower29:stock-and-common-construction}

The following calibration uses the companion \hyperref[src:Larger-regular-41]{\emph{Regular Blocks with a Broader Sampling Range}} and \hyperref[src:Far-reserve-41]{\emph{Donor Reserves at the Intermediate Core Scale}} at \(n\ge10^{1800}\). Here \(\gamma=8.5\cdot10^{-33},\ \gamma_L=10^{-18}\); the combined exceptional fraction is below \(1.182\cdot10^{-7}\) and \(\Gamma_C/162=10^{-36}/82944>10^{-41}\). For the other branches take \FitDisplay{
 t=41,\quad\theta=10^{-41},\quad U=10^{249},\quad X=10^{46},
 \quad N=2n+1\ge U^{43},\quad m=2n,\quad v=\log N .
} Use \emph{Spoke Transfers with the Compensated Basic Tolerance}'s first row with \(x=13,\ r=43,\ z=1\). In particular \(100\log U<h=200/\kappa
\le X<U^{.187}\) in both branches; the caps, protections, slot offers, \(K=\lceil100U^5\rceil,\ T=U^{-13}N/v\) and auxiliary powers of \CalRef{28} are unchanged as functions of these new parameters.

For clarity, \emph{A Sliding Threshold for Original Hubs}, \emph{Separate the Fixed-host Compensator from Its Realized Error} and \emph{A Second Sparse Level for the Survival-dependent Matching} cover \(U\ge10^{235}, v\le N^{.00045}\), as here. The same checks give \CalRef{28} bounds on \(q_0,B_0,D,V_b,V,R_h,A,W\) and on \(W/N, AD/N, V^2/N\) with exponents \(-14.242,-10.692,-6.4226\), respectively. Use \(C_*<U^{-14.22}N\) with (R) at \(4U^{-8}\), not a raw spending charge. The saturation fraction remains \(<U^{-18.95}\), \(B_0/N,K/T<U^{-24}\), and the grouped singleton comparison now gives \(\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta<10^{-193}\). Use the same separate basic, grouped, pin and message tolerances \(U^{-6.40},U^{-11.5},U^{-9.38},U^{-12.65}\). The grouped and late exponents exceed \(N^{.46},N^{.4}\); the basic \(400N\) compensator stop, upper bound \(2X^3\le U^{.61}\), and all-guest centering of two-position sums give the same \(U^{-5.65}\) restored scalar allowance with the other terms of \CalRef{28} §2. Keep all actual signed and conditional reserve tests.

Use \CalRef{28} §3's continuous schedule and sparse fourth and sixth levels, including the height override of \emph{A Deterministic Survival-dependent Credit Tolerance}. The three Bernstein margins \(>.15,5.10,.049\) and the credit powers \(.25,.1966\) above the stated constant multiples of \(v\) persist. At \(U=10^{249}\) the active-support exponent still exceeds \(N^{.12}\). Thus \(\nu=U^{-5.95}\), \(\Pi=U^6\) and the two actual \((\nu+2U^{-a_{\rm rep}})N\) incidence bounds apply, \(a_{\rm rep}=5.3,5.7\) for S and P, respectively.

\subsubsection{2. Terminal recalibration}\label{src-local:Lower29:terminal-recalibration}

The S row is \(\delta_S=10^{-43},\chi=10^{-46},\epsilon_S=10^{-370}\). The doubled structural cost \(2\cdot10^{-394}\), scalar, sparse and measured losses fit \(\epsilon_S/1000\); the local order exponent is \(144t+624=6528\).

Use \emph{Local Path Completion with Tightened Stage F Stock} in P, keeping the original full-order integer quotas and using half endpoints for the first four columns: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&45&93&98&292&592&618&658&644&612&945 .
\end{array}
} These are the actual tightened \(\sigma_{1,+},\gamma_E\) and derived values, not the old generic stock formulas. Then \(b_0=10^{-853},\ d=10^{-191}/4,\ p_-=1.75\cdot10^{-186}\), \(Y=100/p_-<10^{188}\), \(p_-\delta_-=8.75\cdot10^{-232}>U^{-1}\) and \(1/c<10^{4949}<U^{20}\). \emph{Spoke Transfers with the Compensated Basic Tolerance} gives lower and upper costs below \(1.15\cdot10^{-859},1.15\cdot10^{-953}\), fitting \(b_0\) and \(a_A/1000\) with the other specified losses. The marked cost is \(<10^{-1404}\), mixed raw cost \(10^{-1098}\), and four-raw actual spending \(<10^{-1418}<\Gamma p_-^4/10^8\). Use the same separate entry and trimming comparisons there. For (DE) retain \CalRef{28}'s parameters \(4V,4V,800V^2,V,4V\); all five displayed inequalities of \CalRef{28} §4 hold, with \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). For both parity tails \(43(.51-.0009)>18.25+1+5/249\).

The real-rank path law uses \(m\ge10^{10300}\); in particular \(N^{.3}\ge10^{3090}>4\mathrm e U^{12}\). For G alone rescale both original lower endpoints \(\lambda_-,\sigma_{0,-}\) by \(10^{-4.5}\). Then \(s_G=10^{-100}/2,\ \gamma_F=10^{-40}s_G^2\). This tightens the F output tolerance without changing \(d\). The \emph{Preserve the Live Free Sets While Correcting the Discrepancy} first condition uses the actual \(d\); the squared condition holds since \(10^{-584}<10^{-60}\gamma_F d\delta_-^2\). The smaller G endpoints keep the cubic absorber and real-rank comparison, with \(2s_G^{-101.55}+2<10^{10186}\).

Thus the four requirements \(n\ge10^{1800}\), \(N\ge10^{6528}\), \(m\ge10^{10300}\) and \(N\ge U^{43}=10^{10707}\) hold at \CalRef{29} and above. \(\square\)


\subsection{Two-level credit calibration}\label{src:Lower28}
For the \hyperref[src:Lower15]{full input} it suffices that \FitDisplay{
                    \boxed{n\ge10^{11\,051}} .
} Use \CalRef{27} with the following replacements. The main changes are in the public, stopped and survival estimates, and in the finite path matching and absorber. In particular the former order and credit bounds are not additional conditions.

\subsubsection{1. Branches and geometry}\label{src-local:Lower28:branches-and-geometry}

Retain the entire \CalRef{27} core and split with \(\Gamma_C=10^{-38}/512,\ \theta=10^{-43},\ t=43\). Use the \((43,257)\) row of \emph{Spoke Transfers with the Compensated Basic Tolerance}: \FitDisplay{
 \begin{gathered}
 U=10^{257},\ X=10^{48},\ x=13,\ r=43,\quad
 N=2n+1\ge U^{43},\quad m=2n,\quad v=\log N,\\
 K=\lceil100U^5\rceil,\quad \eta=b=U^{-5},\ e=\eta/1000,\
 \zeta=10^4\eta,\quad \xi=U^{-13},\ T=\xi N/v .
 \end{gathered}
} Thus \(100\log U<h=200/\kappa\le X<U^{.187}\) at the same \(\kappa_S=\theta/400,\ \kappa_P=\theta/10\). Keep the two pin inflations, the backup slot \(\kappa/100\), the S subcolors \(200/U\), and the original-link cap \(\lfloor T/(UK^2)\rfloor\).

Apply \emph{A Sliding Threshold for Original Hubs} (SH) with \(z=1\), including its §1 replacement of the old skeleton bound. In particular \textbf{do not require} \(40K^2T<\eta N/10\). All old nonhub incidences including the parity additions are averaged by the old-primary comparison. The \(3T\) mass bound at such sites uses distinct first-neighbor branches; original hubs carry no ordinary attachment. Use \FitDisplay{
 \begin{aligned}
 q_0&=3N/T,& B_0&=7N/(eT)\le U^{18.017}v,&
 D&=\lceil100Kv/\xi\rceil\le U^{18.018}v,\\
 V_b&=U^{13.25}N^{.0009},&V&=U^{18.25}N^{.0009},&
 R_h&=U^{16.3}N^{.0009},\\
 A&=U^{14.23}N^{.0008},& W&=U^{10.67}DN^{.001}.
 \end{aligned}
} We have \(v\le N^{.00045},\ q_0<eD,\ B_0\le D,\ D(q_0+2)<N,\
e^2T>4K^2,\ B_0<N/(10K)\), and \(5V+q_0V_b<U^{-11.68}N\). The pilot is the least dyadic \(q\ge h^2v\). The simultaneous no-overload comparison costs at most \(3N^2 N^{-8}\) \textbf{once}, not per test. The locally compared predictors have the prescribed expectation errors even before this comparison. Use \(16\cdot10^6(\log U)^3<U^{.067}\), hence the read bound \(U^{.64}N^{.00052}\). Retain the two relation rules and public thresholds of \emph{Quadratic Pilot and Exceptional Message Steps}. In particular \FitDisplay{
  W/N<U^{-14.242},\qquad AD/N<U^{-10.692},\qquad
  V^2/N\le U^{-6.4226}.
} Use \(W\) only for preliminary normal omissions, not physical spending or actual occupied and old incidences. As in SH, \(C_*<U^{-14.22}N,\ 10^7U^6 C_*/N<U^{-8.18}\), \(10^4(2UX^6)W/N<\omega_{\rm g}/100\), and (R) has bound \(4U^{-8}\). Retain \(10U^{-15}\) for the actual sparse losses.

\subsubsection{2. Scalar inputs}\label{src-local:Lower28:scalar-inputs}

Take \FitDisplay{
 \omega_{\rm b}=U^{-6.40},\quad \omega_{\rm g}=U^{-11.5},
 \qquad \rho_{\rm pin}=U^{-9.38},\quad \tau_{\rm main}=U^{-12.65}.
} Keep all SH public comparisons, the final-only old-predecessor smoothing at \(U^{-9}\), and the separate backup tests at \(.01\), including (PB) and the additional-tag tests. The actual-tag restoration for marginals through two specified positions still uses \(KU^{-12.75}+3U^{-11.4}<K\tau_{\rm main}\). Use only continuation-one upper estimates at higher orders. Keep old-label exclusion costs and preliminary single means at most \(U^{-8.25}\); \(3T|F|<U^{-12}N\) at \(|F|\le U\) and \(3(T/N)V(V+R_h)/N<U^{-19}\). The grouped and later-secondary exponents exceed \(N^{.46}\) and \(N^{.4}\), respectively. The earlier single-name and ball tests are separate; in particular \FitDisplay{
 B_0/N,\ K/T<U^{-24},\qquad 8UK^2/T<U^{-18.95},\qquad
 \lceil Y/\zeta\rceil\omega_{\rm g}/\zeta<10^{-197}.
}

Use \emph{Separate the Fixed-host Compensator from Its Realized Error} rather than the old fixed-host variance proxy. The predictable absolute compensator stop at \(400N\) is excluded by the positive grouped estimates on prefixes including the contemplated step, not by the yet-to-be-bounded basic errors. The resulting variance \(10^4TN\) gives exponent \(10^{-5}U^{.2}v\). At basic accuracy the one-site and fixed-host terms restore at most \(2X^3\le U^{.61}\); special first and secondary edges use the true link counts. The two-position internal sum is centered across guests with \(1/N\) scaling, not at per-guest basic accuracy. Consequently the restored scalar allowance is \FitDisplay{
 4\cdot10^{12}\big(
 U^{.61}\omega_{\rm b}+U^{5.5}\omega_{\rm g}
 +U^{3.4}\rho_{\rm pin}+8KX^6\tau_{\rm main}
 +U^{-6.5}+U^{-7}\big)<U^{-5.65}.
} Use this instead of the earlier \(U^{-5.9}\) scalar proxy in the transfer as explicitly checked by \emph{Spoke Transfers with the Compensated Basic Tolerance}. Do not charge it to the four-raw spending statistic.

\subsubsection{3. Matching and repair}\label{src-local:Lower28:matching-and-repair}

Apply \emph{A Second Sparse Level for the Survival-dependent Matching} and \emph{A Deterministic Survival-dependent Credit Tolerance}, with the former's height and logarithm checks. Write \FitDisplay{
 \nu=U^{-5.95},\quad \lambda_{\rm bulk}=U^{-11.25},\quad
 J=\lceil6.10\log U/\lambda_{\rm bulk}\rceil,\quad
 S_0=1,\quad \beta_j=U^{-6.03}S_j^{-.82},\quad
 S_{j+1}=S_j(1-\lambda_{\rm bulk}(1+\beta_j)).
} There is no reset. Then \(U^{6.10}\le S_J^{-1}<U^{6.13}\). Use normalized masses \(S_j^{l-1}W_L(j)\), with all-pair and light ceilings \(U^{-12.35}/v,U^{-22.35}/v\), restricted pair ceiling \(U^5/N\), and slopes \(.265,.380\) as specified there. The ordinary rigid fourth power is \(.265+6.31/43\); the restricted two-label sextuple uses \(.95\). Each exceptional family has at most four possible extensions per preceding list. The remaining Bernstein powers over \(v\) exceed \(.15,5.10,.049\) for low, high, and exceptional terms respectively. Take the actual entered pair ceilings \(U^{-6.22}/v,U^{-16.22}/v\) or their tighter prefix values. The two unit-credit ratios are at least \(vU^{.25}/4096,\ vU^{.1966}/64\). Use the discounted active-support test at \textbf{every} prefix: \(N/U^{37.8}>N^{.12}\), and \(H_j\le5S_jN\) on success. This pays the increasing credit tolerance by \(\sum_j\lambda_{\rm bulk}S_j^{.18}\le1/.18\) without conditioning earlier trials on that success.

The signed, missed and vacancy guarantees cost \(\nu N\). For the proposal bound \(U^6\) the deterministic products \(S_j\) cancel. Use the same actual reserve exposures, offset tests, parent propagation and conditional repairs: \(T/Y_*>N^{.59}\) for \(Y_*\le U\), and \(2X(10^4+10^5)\nu<U^{-5.7}/10\). Final incidence is at most \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3,5.7\) for S,P respectively.

\subsubsection{4. Terminal checks and order}\label{src-local:Lower28:terminal-checks-and-order}

Retain \CalRef{27}'s two terminal stocks, including the smaller G-only bookkeeping endpoints. The S charge \(2\cdot10^{-406}\) plus measured, sparse and scalar charges fits \(\epsilon_S/1000=10^{-389}\). In P, \(p_-=1.75\cdot10^{-194}\), \(Y=100/p_-<10^{196}\), \(p_-\delta_-=8.75\cdot10^{-242}>U^{-1}\) and \(1/c<10^{5141}<U^{21}\). \emph{Spoke Transfers with the Compensated Basic Tolerance}'s lower and upper costs \(<1.15\cdot10^{-883},<1.15\cdot10^{-981}\) still fit \(b_0=10^{-881},a_A/1000=10^{-980}\). The marked comparison now costs \(<10^{-1450}\), the mixed raw comparison \(10^{-1132}\), and actual four-raw spending \(<10^{-1464}<\Gamma p_-^4/10^8\). Keep all separate trimming and entry inequalities there. Use \CalRef{27} (DE) checks with \(P_0,P_1\le4V,\ H=800V^2,\
E_{\rm erase}\le V,\ R_q\le4V\). Indeed \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\) \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100,\) \((16V+2)/(\delta_-N m_0^2)<\beta^2\) at \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\), and \(43(.51-.0009)>18.25+1+5/257\) for both parity tails.

Apply \emph{Use Real Path Ranks and the Actual Absorber Budget at Stock 43} at this stock. In particular \(N^{.3}>4\mathrm e U^{12}\); the normalized D/E increase uses the actual rank of each path assignment, deleting private padding only. For G use the same cubic menu, with \(M=\lceil s_G^{-27.1}\rceil\) and \(m/2\ge s_G^{-101.55}\). Thus \(n\ge10^{1800}\) suffices for the core, \(N\ge10^{6816}\) for S, \(m\ge10^{10600}\) for the local path order, and \(N\ge U^{43}=10^{11051}\) for the common construction. All four hold at \CalRef{28} and above. \(\square\)


\subsection{Two-epoch pilot calibration}\label{src:Lower27}
For the \hyperref[src:Lower15]{full input} the following is sufficient: \FitDisplay{
                     \boxed{n\ge10^{12\,336}} .
} Use \CalRef{26} with the replacements below. In particular replace the old size, survival and basic-error requirements, not just the final displayed maximum. The core stock, public means, stopped sampling, pressure, matching and terminal checks are separate.

\subsubsection{1. Stock and scales}\label{src-local:Lower27:stock-and-scales}

Use \emph{Wider Sampled Tiles at the Stock} and \emph{\emph{Aggregate-Core Packing} Stock with the Actual Finite-site Floor} for the aggregate core at \(n\ge10^{1800}\). With \(\Gamma_C=10^{-38}/512\) we have \(\Gamma_C/162>10^{-43}\). For the other two branches take \FitDisplay{
 \begin{gathered}
 t=43,\quad\theta=10^{-43},\quad U=10^{257},\quad X=10^{48},
 \quad N=2n+1\ge U^{48},\quad m=2n,\quad v=\log N,\\
 K=\lceil100U^5\rceil,\quad\eta=b=U^{-5},\quad e=\eta/1000,
 \quad\zeta=10^4\eta,\quad
 \xi=U^{-18},\qquad T=\xi N/v .
 \end{gathered}
} Use \emph{Entrance Comparisons at Stock} with the \((18,48)\) row. Here \(\kappa_S=\theta/400,\
\kappa_P=\theta/10\), so \(100\log U<h=200/\kappa\le X<U^{.187}\). Keep the actual \CalRef{26} offers and role laws, including backup slot \(\kappa/100\), S physical subcolors \(200/U\), raw protection in both branches, the two pin inflations and the rule that on the extra relation only the two normal factors are suppressed. Keep all old and new admissibility rules, including the later-anchor cap \(\lfloor T/(UK^2)\rfloor\).

\subsubsection{2. Exposure and stopped tests}\label{src-local:Lower27:exposure-and-stopped-tests}

Use \emph{Quadratic Pilot and Exceptional Message Steps}. The pilot has the least dyadic \(q\ge h^2 v\) and conditional overload probability at most \(N^{-8}\). It is the \textbf{number of copies} that changes, not the true color probabilities. Here \(v\le N^{.00037}\) and \(16\cdot10^6(\log U)^3<U^{.062}\), giving the stated read count \(U^{.64}N^{.00043}\). Use the \(P^2\) cut \(U^{-15.4}\), and \FitDisplay{
\begin{aligned}
 q_0&=3N/T,& B_0&=7N/(eT)\le U^{23.015}v,&
 D&=\lceil100Kv/\xi\rceil\le U^{23.016}v,\\
 V_b&=U^{18.25}N^{.00075},& V&=U^{23.25}N^{.00075},&
 R_h&=U^{16.3}N^{.00075},\\
 A&=U^{14.23}N^{.00075},& W&=U^{10.67}D N^{.001}.
\end{aligned}
} These give \(q_0<eD,\ B_0\le D,\ D(q_0+2)<N,\) \(e^2T>4K^2,\ 40K^2T<\eta N/10\) and \(5V+q_0V_b<U^{-11.68}N\). The raw and later pin read exponents use \(48(.999-.00075-.01)>23.25+24\) and \(48(.998-.00037-.006)>23.016+24.5\). In the respective geometric budgets \FitDisplay{
 W/N<U^{-14.248},\qquad AD/N<U^{-10.700},\qquad
 V^2/N\le U^{-1.428}.
} Use \(C_*<U^{-14.23}N,\ 10^7U^6 C_*/N<U^{-8.2}\) and \(10^4(2UX^6)W/N<\omega_{\rm g}/100\). Keep these losses integrated where required, with (R) at \(4U^{-8}\); the larger \(W\) is for extra normal omissions only. The actual physical, per-step and old incidence losses still use \(10U^{-15}\). Use the same final-only independent smoothing at \(U^{-9}\).

The tolerances are \FitDisplay{
  \omega_{\rm b}=U^{-8.3},\qquad\omega_{\rm g}=U^{-11.5},
  \qquad \rho_{\rm pin}=U^{-9.38},\qquad
  \tau_{\rm main}=U^{-12.65}.
} For up to two specified positions the incoming variable step has at most two exceptional prescribed-child sites and one secondary site over the \textbf{whole traversal}. Accordingly \(KU^{-12.75}+3U^{-11.4}<K\tau_{\rm main}\). Use the actual-tag restoration of \emph{Sum the Actual Secondary Factors in the Message Errors} and only the continuation-one upper bound at higher orders. Meetings still contribute to sampling and the direct comparisons; they are not ordinary nonmeeting primary averages against an extra normal physical tag. The late secondary and backup tests (including (PB) and the one-extra-tag tests to accuracy \(.01\)) remain in force.

For the basic martingales apply \emph{Basic Hit Tests: Charge the Second Direct Factor Only at Meetings}. The conditional \(3XU^2/N\) point cost is required at two-direct meetings, but their total basic mass is at most \(36eN\) per guest. All other new anchors pay \(3XU/N\). Thus the variance proxy is \(10^4U^{1.2}TN\), giving exponent \(10^{-5}U^{.2}v\) at the new tolerance. Do not use this mass saving on grouped predecessors. Their scaled exponent exceeds \(N^{.51}\), since \(48\cdot.49>23+5/257\); the separate late-secondary centered exponent exceeds \(N^{.5}\) since \(24>14+2+2.4+5+6/257\). For old nonhubs \(3T|F|<U^{-17}N\) and \(3(T/N)V(V+R_h)/N<U^{-19}\). The separate grouped singleton, categorical and saturation checks of \emph{Entrance Comparisons at Stock} apply using \FitDisplay{
 B_0/N,\ K/T<U^{-24},\qquad 8UK^2/T<U^{-18.95},
 \qquad \lceil Y/\zeta\rceil\omega_{\rm g}/\zeta<10^{-197}.
} Use the full old-hit comparison there. With the basic combined ceiling \(2UX^6\le U^{2.23}\), the restored scalar allowance, also paying the old and late terms, is \FitDisplay{
 4\cdot10^{12}\bigl(U^{2.23}\omega_{\rm b}
 +U^{5.5}\omega_{\rm g}+U^{3.4}\rho_{\rm pin}
 +8KX^6\tau_{\rm main}+U^{-6.5}+U^{-7}\bigr)<U^{-5.9}.
} This uses the actual pin precision here in place of the illustrative smaller error in \emph{Basic Hit Tests: Charge the Second Direct Factor Only at Meetings}.

\subsubsection{3. Matching and reserve}\label{src-local:Lower27:matching-and-reserve}

Use \emph{Two Credit Tolerances for the Ordinary Matching}, with its actual normalized lists and the same heavy-pair, offset and signed tests. Take \FitDisplay{
 \nu=U^{-5.95},\quad\lambda_{\rm bulk}=U^{-11.25},\quad
 j_0=\lceil\log U/\lambda_{\rm bulk}\rceil,\qquad
 J=\lceil6.10\log U/\lambda_{\rm bulk}\rceil .
} The degree and credit tolerance parameter changes from \(U^{-6.03}\) to \(U^{-5.38}\) after \(j_0\) rounds. Use the corresponding deterministic product of survival probabilities, not one fixed survival or a reset of the martingales. The initial pair exponents are \(17.35,27.35\); the early entered variance power is \(16.28>2(6.03)\) and the full one is \(11.16>2(5.38)\). The list slopes are \(.235,.344\), with rigid fourth level \(.370\). The low, high and rigid Bernstein exponent margins over \(v\) are \(.0408,5.2728,.2208\). The active absolute support in each potential test is at most \(5U^{-1}N\) at the switch, so the larger late tolerance costs at most the \(5U^{-6.38}\) contribution in the drift bound there. Use all actual conditional reservation inputs of PR. The survival products cancel in the proposal estimate \(\Pi=U^6\); signed, missed and vacancy estimates cost \(\nu N\), and final backup incidence is at most \((\nu+2U^{-a_{\rm rep}})N\), \(a_{\rm rep}=5.3,5.7\) in S,P respectively. In particular \(2X(10^4+10^5)\nu<U^{-5.7}/10\). No late tolerance is inserted in the terminal raw tests.

\subsubsection{4. Terminal checks}\label{src-local:Lower27:terminal-checks}

In S take \(\delta_S=10^{-45},\ \chi=10^{-48},\
\epsilon_S=10^{-386}\). The doubled structural cost \(2\cdot10^{-406}\), scalar, sparse and actual measured charges of \emph{Entrance Comparisons at Stock} fit \(\epsilon_S/1000\), and \(144t+624=6816\).

For P use \emph{Conditional Local Path Calibration at the Stated Stock}. Use original full-order quotas, \(D_{\rm path}=8\), and half endpoints on the first four columns: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&47&97&102&299&610&636&676&662&630&977 .
\end{array}
} Here \(d=10^{-199}/4,\ p_-=1.75\cdot10^{-194},\
Y=100/p_-<10^{196},\ p_-\delta_-=8.75\cdot10^{-242}>U^{-1}\). Use \(b_0=10^{-881}\). \emph{Entrance Comparisons at Stock} gives lower and upper costs \(<1.15\cdot10^{-883}, <1.15\cdot10^{-981}\), fitting \(b_0\) and \(a_A/1000\) with the other charges. The marked cost is \(<10^{-1462}\), the mixed raw cost \(10^{-1132}\), and the separate four-raw spending cost \(<10^{-1464}<\Gamma p_-^4/10^8\), with the separate trimming and entry inequalities there. Use \(1/c<10^{5141}<U^{21}\), \textbf{not} \(U^{20}\).

For (DE) take \(P_0,P_1\le4V,\ H=800V^2,\
E_{\rm erase}\le V,\ R_q\le4V\). Then \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\) \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100,\) \((16V+2)/(\delta_-N m_0^2)<\beta^2\) at \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). For both parity tails use \(48(.51-.00075)>23.25+1+5/257\).

Retain the exact aggregate deficit \(\le3N/2\) in (23) and all individual E checks as in the stock note. For G alone halve both positive lower endpoints again, taking \(s_G=10^{-99.5}/4<10^{-100}\) and \(\gamma_F=10^{-40}s_G^2\), as already allowed in F. This preserves the cubic comparison with \(m/2\ge s_G^{-120}\) without changing \(d\) or any actual density. The local A--G order is \(m\ge10^{12100}\).

All powers persist at larger orders. Thus \(n\ge10^{1800}\) for the core, \(N\ge10^{6816}\) for S, \(m\ge10^{12100}\) for P and \(N\ge U^{48}=10^{12336}\) for the public and ordinary matching steps are all implied by \CalRef{27}. \(\square\)


\subsection{Raw direct-spoke calibration}\label{src:Lower26}
For the same \hyperref[src:Lower15]{input}, one may take \FitDisplay{
                        \boxed{n\ge10^{13\,300}}.
} Use \CalRef{25}, retaining its core proof, on-shell stock, offers, role definitions and terminal mechanisms. Replace its public law and order, stopped tolerances, matching rates and entrance-error checks by the ones below. In particular we do \textbf{not} impose its earlier \(U^{52}\) sufficient floor.

\subsubsection{1. Scope and public law}\label{src-local:Lower26:scope-and-public-law}

Keep \(N=2n+1,\ m=2n,\ t=45,\ U=10^{266},\ X=10^{50}\). Now \(100\log U<h=200/\kappa\le X<U^{.19}\) on both branches. Take \(N\ge U^{50}\), \(v=\log N\le N^{.00035}\), \FitDisplay{
 K=\lceil100U^5\rceil,\quad \eta=b=U^{-5},\quad
 e=\eta/1000,\quad\zeta=10^4\eta,\quad
 \xi=U^{-19},\quad T=\xi N/v.
} The raw physical protections are essential. Use \emph{Keep the Shadow at Raw Spokes}: on the additional relation \(Q_1\) suppress the normal physical and normal slot factors only, not the shadow. Preserve all base prohibitions, occupied resources, erasures and the actual exposure order. The pin times direct product has one predicted pin and an already fixed raw subcolor; there is no two-address drift. Retain all comparisons with a normal tag, including both orientations of the integrated loss.

For these public estimates \FitDisplay{
\begin{aligned}
 q_0&=3N/T,& B_0&=7N/(eT)\le U^{24.015}v,&
 D&=\lceil100Kv/\xi\rceil\le U^{24.016}v,\\
 V_b&=U^{19.25}N^{.0007},&V&=U^{24.25}N^{.0007},&
 R_h&=U^{16.3}N^{.0007},\\
 A&=U^{15.18}N^{.0007},&W&=U^{10.89}D N^{.001}.&&
\end{aligned}
} In particular \(q_0<eD,\ B_0\le D,\ D(q_0+2)<N,\) \(e^2T>4K^2,\ 40K^2T<\eta N/10,\ 5V+q_0V_b<U^{-11.68}N\). Using the initial \(P^2\) cut \(U^{-15.4}\) and the two realized cuts of that note gives \FitDisplay{
 W/N\le U^{-15.026},\qquad AD/N\le U^{-10.751},
                         \qquad V^2/N\le U^{-1.43}.
} Indeed \(24.016+10.89+.00135\cdot50-50=-15.0265\); \(24.016+15.18+.00105\cdot50-50=-10.7515\). The two pin read exponents use \(50(.999-.0007-.01)>49.25\) and \(50(.998-.00035-.02)>48.716\). Use the weighted old erasures and final old-product smoothing, not a global worst-case parity perturbation at each comparison. With \(1/a_A<U^4\), the additional integrated cost has \(C_*<U^{-15.01}N,\ 10^7U^6C_*/N<U^{-8.9}\), and \(10^4U^3 W/N<\omega_{\rm g}/100\). Keep (R) at \(4U^{-8}\). Even the extra normal omissions satisfy the stronger \(10U^{-15}\) sparse allowance.

\subsubsection{2. Two stopped classes, then matching}\label{src-local:Lower26:two-stopped-classes-then-matching}

Apply \emph{Shorter Stopping with the Rigid Fourth Level} with \FitDisplay{
 \omega_{\rm b}=U^{-8.25},\quad \omega_{\rm g}=U^{-11.5},
 \qquad \rho_{\rm pin}=U^{-9.38},\qquad
 \tau_{\rm main}=U^{-12.65}.
} For the two basic classes the actual combined multiplier is \(\le 2UX^6\le U^{2.21}\), not a basic multiplier followed by another predecessor factor. Their exponent is at least \(10^{-5} U^{.3}v\); grouped tests retain the full \(U^{2.5}\) evaluated divisor and \(2X^5U^2\) restoration, with exponent \(>N^{.53}\) by \(50\cdot.47>23+5/266\). Keep the prespecified singleton and ball estimates separately; \(\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta
 \le 2\cdot10^{196}U^{-1.5}<10^{-202}\). In OP, \(3T|F|<U^{-18}N\) and \(3(T/N)V(V+R_h)/N<U^{-20}\). Use \emph{Shorter Stopping with the Rigid Fourth Level}'s \(U^{-6.5}\) allowance for the indicated old-hit terms, rather than the old termwise \(U^{-7}\) shorthand. The separate LS centered estimate has exponent \(>N^{.5}\) since \(25>14+2+2.4+5+6/266\).

In the ordinary message comparison the one possible special variable step costs \(U^{-12.1}\) instead of \(U^{-12.75}\): \(KU^{-12.75}+U^{-12.1}<K\tau_{\rm main}\). For a specified special position the actual tag, not its supremum, is restored and summed by (S1)--(S2) of \emph{Sum the Actual Secondary Factors in the Message Errors}; at higher orders use only the continuation-one bound. The total scalar estimate including the old and late terms is \FitDisplay{
 4\cdot10^{12}\bigl(U^{2.21}\omega_{\rm b}
  +U^{5.5}\omega_{\rm g}+U^{3.4}\rho_{\rm pin}
       +8KX^6\tau_{\rm main}+U^{-7}\bigr)<U^{-5.9}.
} Neither the signed integrated nor structural losses are included in this estimate.

Retain the actual later-anchor cap \(\lfloor T/(UK^2)\rfloor\); \(8UK^2/T<U^{-19.95},\ B_0/N,\ K/T<U^{-25}\). Thus all small-set and saturation checks of \emph{Spokes at Order} apply. Use \FitDisplay{
 \nu=U^{-5.95},\quad \beta_{\rm bulk}=U^{-6.03},
 \quad \lambda_{\rm bulk}=U^{-11.25},\qquad
 J=\lceil6.10\log U/\lambda_{\rm bulk}\rceil .
} Keep both \emph{An Asymmetric Fourth Level for Ordinary Matching} levels and its split variance; the initial heavy and light powers become \(18.35,28.35\). With \(s^{-J}<U^{6.13}\) the entered caps are \(U^{-12.22}/v,U^{-22.22}/v\); the unit variance is \(<U^{-12.16}/v\), leaving \(.10\) in its exponent. Keep the heavy-pair chord, backup-mass tests, full offset-subset tests, three-physical-factor reserve estimates at \(.01\) and the parent-before-child repair of \CalRef{25}. The proposal bound is \(\Pi=U^6\), signed and missed errors are at most \(\nu N\), and incidence at any host is at most \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3\) in S, \textbf{\(5.7\) in P}. Indeed \(2X(10^4+10^5)\nu<U^{-5.7}/10\). These replace the example rates in the earlier terminal notes.

\subsubsection{3. Actual entrance and maximum}\label{src-local:Lower26:actual-entrance-and-maximum}

Use \emph{Spokes at Order} with all \CalRef{25} §4 inputs unchanged except the error and order substitutions above. In S the structural cost \(2\cdot10^{-420}\) still fits the \(10^{-405}\) budget together with the scalar, sparse, matching and incidence costs. In P the two structural costs are still below \(1.15\cdot10^{-912}\) and \(1.15\cdot10^{-1014}\), respectively against \(b_0=10^{-909}\) and \(a_A/1000=10^{-1012}\) with the other charges. Keep the mixed raw test at \(10^{-1171}\). Explicitly, \FitDisplay{
\begin{aligned}
100(U^{-5.9}+10XU^{-14.2}+2\nu+2U^{-5.7})
    &<10^{-1513}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
10U^{-15}+2\nu+2U^{-5.7}
    &<10^{-1515}<\Gamma p_-^4/10^8,\\
120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5 .
\end{aligned}
} Here \(p_-\delta_-=8.75\cdot10^{-252}>U^{-1}\) and \(1/c<10^{5341}<U^{21}\). For (DE) take \(P_0,P_1\le4V,\ H=800V^2,\ E_{\rm erase}\le V,\ R_q\le4V\). Then \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\) \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100,\) \((16V+2)/(\delta_-N m_0^2)<\beta^2\) at \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). Since \(50(.51-.0007)>24.25+1+5/266\), \(p_-\delta_- N/(10^5V)>N^{.49}\) for both parity tails. All numerical power checks persist for larger orders.

Thus the core needs \(n\ge10^{1800}\), S needs \(N\ge10^{7104}\) and the local P comparison through G needs \(m\ge10^{12500}\), still using the exact \(3N/2\) aggregate deficit in (23), the individual Stage E checks and the cubic absorber as in \CalRef{25}. The binding condition is now \(N\ge U^{50}=10^{13300}\), which together with the other three is implied by \CalRef{26}. \(\square\)


\subsection{Weighted-message calibration}\label{src:Lower25}
For the \hyperref[src:Lower15]{full input} a sufficient bound is \FitDisplay{
                 \boxed{n\ge10^{13\,832}}.
} Use \CalRef{24} with the following replacements. All original quotas still use \(N=2n+1\); the active order is \(m=N-1=2n\). The size estimates below replace, not supplement, the previous larger sufficient floors. The backup law and the actual order of resource allocations are those of \CalRef{24}.

\subsubsection{1. Structural entrance}\label{src-local:Lower25:structural-entrance}

For the aggregate core use \emph{Regular Tiles for the Enlarged Exceptional Stock} and \emph{\emph{Aggregate-Core Packing} Stock : Downstream Calibration}. The regular and larger-exception thresholds are now \(\gamma=1.15\cdot10^{-36},\ \gamma_L=10^{-20}\). At \(n\ge10^{1800}\) they give \(\Gamma_C=10^{-40}/512\), so \(\Gamma_C/162>10^{-45}\). The complementary branches take \FitDisplay{
 \begin{gathered}
 t=45,\quad \theta=10^{-45},\quad U=10^{266},\quad
 X=10^{50},\quad N\ge U^{52},\quad v=\log N,\\
 K=\lceil100U^5\rceil,\quad \eta=b=U^{-5},\quad
 e=\eta/1000,\quad\zeta=10^4\eta,\quad
 \xi=U^{-20},\quad T=U^{-20}N/v .
 \end{gathered}
} Use \emph{Spoke Comparisons on the Stock}, including the actual occupancy, signed and structural inputs specified there. Here \(\kappa_S=10^{-47}/4,\ \kappa_P=10^{-46}\), so \(100\log U<h=200/\kappa\le X<U^{.2}\). Keep the backup slot probability \(\kappa/100\) and the three S physical subcolors \(200/U\) each, the unchanged P physical offers and the pin inflations \(1+U^{-5}\) in S and \(1+U^{-7}\) in P. Use original hubs, paired exits and the size cut without high-spine promotions as in \CalRef{24}. In particular both the \emph{Old Primaries Without Auxiliary Hubs} (OP) and \emph{Average the Late Attachment Instead of Cutting High Spines} (LS) sums are still required, with all their actual tags.

\subsubsection{2. Exposures and restoration}\label{src-local:Lower25:exposures-and-restoration}

Use \emph{Sum the Actual Secondary Factors in the Message Errors} for the public averages and the weighted main-law comparison. Set \FitDisplay{
 \omega_{\rm b}=U^{-8.7},\quad \omega_{\rm g}=U^{-11.5},
 \quad \rho_{\rm pin}=U^{-9.5},\quad
 \tau_{\rm main}=U^{-12.65}.
} The first of these meets the \(U^{-8.65}\) upper tolerance in \emph{Spoke Comparisons on the Stock}. Keep the two stopped classes of \emph{Separate Basic and Grouped Tolerances in the Stopped Tests} (TS). In the notation of \emph{Smaller Original-hub Geometry}, \FitDisplay{
 \begin{array}{ll}
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{25.015}v,
      &D=\lceil100Kv/\xi\rceil\le U^{25.016}v,\\
 V_b=U^{20.25}N^{.0007},\quad V=U^{25.25}N^{.0007},
      & R_h=U^{16.3}N^{.0007},\\
 A=U^{16.19}N^{.0007},& W=U^{11.70}D N^{.001}.
 \end{array}
} Use \(v\le N^{.00033}\) and the initial \(P^2\) threshold \(U^{-15.4}\). We have \(q_0<eD,\ B_0\le D,\) \(D(q_0+2)<N,\ e^2T>4K^2,\ 40K^2T<\eta N/10\), and \(5V+q_0V_b<U^{-11.68}N\). In particular \FitDisplay{
 W/N\le U^{-15.214},\qquad AD/N\le U^{-10.740},
                    \qquad V^2/N\le U^{-1.427}.
} The raw, realized-power and weighted erasure estimates use the new nonpin ranges and separate pure direct means. For example \(52(.998-.00033-.03)>25.016+24.7\) and \(52(1-.001-.00033-.08)>25.016+22\) pay the later pin read and pilot bounds, respectively. The changed old proposals are charged at the \textbf{last} predecessor product inside \(U^{2.5}\omega_{\rm g}=U^{-9}\). Their sparse contribution is not estimated by the total parity change. Use \(10U^{-15}\) for per-name sparse costs. For the added integrated geometric charges take \(C_*<U^{-15.19}N\), so \(10^7U^6 C_*/N<U^{-9}\). This uses the actual coefficients of \emph{Sum the Actual Secondary Factors in the Message Errors} §3, not an additional copy of a previously restored factor. Keep (R) separately at \(4U^{-8}\). Use \(V_0=V\) for OP, with \(3(T/N)V(V+R_h)/N<U^{-20}\) and \(3T|F|<U^{-18}N\).

Use the one-, two- and zero-prescription main-law estimates as in \emph{Sum the Actual Secondary Factors in the Message Errors} §1, including the late one-variable test for every needed far slot. For a specified special site with actual secondary factor \(C(q,y)\), the scaled \textbf{full} error is bounded by \(8K\tau_{\rm main}X^6 C(q,y)\); for other sites drop that last factor. Use (S2) there on the actual incidence weights and the separate link bound for anchor edges. This estimate precedes all replacements at the earlier primary. In particular it is not multiplied again by a supremum of the secondary or earlier direct tags. Use only the continuation-one bound at higher orders.

For the TS basic tests the centered exponent is at least \(10^{-5}U^{.4}v\); the normalized all-guest tests have exponent \(>N^{.54}\) since \(52\cdot.46>23+5/266\). The LS centered exponent exceeds \(N^{.5}\) since \(52/2>14+2+2.4+5+6/266\). Thus, including the OP and LS terms, the scalar allowance is \FitDisplay{
 4\cdot10^{12}\bigl(U^{2.5}\omega_{\rm b}
    +U^{5.5}\omega_{\rm g}+U^{3.4}\rho_{\rm pin}
    +8KX^6\tau_{\rm main}+U^{-7}\bigr)<U^{-5.9}.
} In the prespecified singleton estimate keep \(\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta
 \le2\cdot10^{196}U^{-1.5}<10^{-202}\) for \(Y=100/p_-\) below, not a pin or basic-hit error.

\subsubsection{3. Ordinary matching}\label{src-local:Lower25:ordinary-matching}

Retain \(\lfloor T/(UK^2)\rfloor\) at the later linked placement. Here \(B_0/N<U^{-26},\ K/T<U^{-26},\
8UK^2/T<U^{-20}\), so \(12B_0XY^2<10^{-10}X\zeta p_-^2N\) and the saturated fraction fits \(U^{-15},\zeta/Y,10\zeta/Y^2\). Use \emph{An Asymmetric Fourth Level for Ordinary Matching}, with the heavy-pair chord and the pre-match backup weights of \CalRef{24}, conditional on the independently verified pressures below. Include the added one-variable backup test at the later secondary, the fixed basic-mass tests and the uniform reserve sums with up to three physical factors. The latter require only accuracy \(.01\).

All ordinary matching rates are as in \CalRef{24}: \(\nu=U^{-6.15},\ \beta_{\rm bulk}=U^{-6.25},\
\lambda_{\rm bulk}=U^{-11.5}\). The new hierarchy applies at \(N\ge U^{50}\). The atom, its slot and both attachments at that single position form a rigid quadruple. Give that list exponent \(.364\), keeping \(.466\) on the other order-four lists. There are at most four rigid extensions of any triple, so their normalized extension coefficients sum to at most four. Use the split variance bound there, including the initial ratio paid by \(50(.636-.0004)=31.78\). The remaining initial order-four case at deficit one uses the actual \(B(a)\le T\) at a nonhub anchor. The low and high exponent margins at the order-\(50\) floor are \(.03\) and \(5.33\); the rigid term also has margin \(.03\). Keep the offset-subset tests of \emph{Ordinary Matching with Predictable Backup Incidence}, its conditional parent-before-child compensation and uniform full traversal. Thus the signed and missed estimates use \(\nu N\), the conditional proposal bound is \(\Pi=U^6\), and the incident charges including attachments fit \((\nu+2U^{-a_{\rm rep}})N\) at \(a_{\rm rep}=5.3,5.8\) respectively in S,P.

\subsubsection{4. Terminal hypotheses}\label{src-local:Lower25:terminal-hypotheses}

\textbf{S.} Take \(\delta_S=10^{-47},\ \chi=10^{-50},\
\epsilon_S=10^{-402}\). We have \(600/U<\chi\). \emph{Spoke Comparisons on the Stock} §3 gives the structural charge \(2\cdot10^{14}X^2(U/100)^3\zeta=2\cdot10^{-420}\), which with the scalar and sparse losses and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) fits \(\epsilon_S/1000\). Retain the actual surviving comparison and marked and degree tests. The S order is \(N\ge10^{144t+624}=10^{7104}\).

\textbf{P.} Use \emph{Conditional Prescribed-path Order at Stock} with \(D_{\rm path}=8\); the first four columns are upper endpoints and their halves are the lower endpoints: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&49&101&106&309&630&656&696&682&650&1009 .
\end{array}
} Here \(b_0=10^{-909},\ d=10^{-207}/4,\ \gamma_F=10^{-40}d,\
p_-=1.75\cdot10^{-202},\ p_-\delta_-=8.75\cdot10^{-252}>U^{-1}\). Then \(X^4\le Y<10^{204},\ X^2Y^2<U^2,\ 1/a_A<U^4\) and \(\Gamma<10^{-4}(p_-\delta_-/100)\). \emph{Spoke Comparisons on the Stock} §2 supplies the following separate comparisons:

\begin{itemize}
\tightlist
\item
  The lower structural cost is \(2\cdot10^{10}X^4Y\zeta<1.15\cdot10^{-912}\), fitting \(b_0\) with the scalar error and \(X(a_A+2/N)\), and the upper one is \(2\cdot10^8X^2Y\zeta<1.15\cdot10^{-1014}\), fitting \(a_A/1000\) with scalar, matching and repair. Keep the integrated losses separate.
\item
  The actual marked charge is \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})
    <10^{-1540}<\Gamma\sigma_{1,-}^2\delta_-^2/100\).
\item
  The mixed raw cost \(10^5X^3\zeta=10^{-1171}\) fits each of the four thresholds. Also \(10U^{-15}+2\nu+2U^{-5.8}<10^{-1542}<\Gamma p_-^4/10^8\), \(120U^{-7}+16(\nu+4U^{-8})<\Gamma p_-^4/10^5\), and \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\).
\end{itemize}

For (DE) take \(P_0,P_1\le4V,\ H=800V^2,\
E_{\rm erase}\le V,\ R_q\le4V\). We have \(1/c<10^{5341}<U^{21}\), so \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\) \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100\), and \((16V+2)/(\delta_-N m_0^2)<\beta^2\) for \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). The inequality \(52(.51-.0007)>25.25+1+5/266\) gives \(p_-\delta_-N/(10^5V)>N^{.49}\); both parity Chernoff exponents exceed \(125N^{.49}\).

Use the full local A--G comparison at \(m\ge10^{12500}\). This includes the exact aggregate C deficit of at most \(3N/2\) in (23), the individual projection and side-bit concentration comparisons in place of the old Stage E order proxy, and the cubic absorber at role size \(m/2\ge s^{-120}\), \(s=10^{-103.5}/2\). All individual mask and anchor errors and all exact quotas are retained.

\subsubsection{5. Maximum}\label{src-local:Lower25:maximum}

\FitDisplay{
\begin{array}{l|l}
\text{aggregate core}&n\ge10^{1800}\\
\text{S terminal}&N\ge10^{7104}\\
\text{P through G with auxiliary}&m\ge10^{12500}\\
\text{public exposure and ordinary matching}
             &N\ge U^{52}=10^{13832}.
\end{array}
} The checks persist at larger orders. With \(N=2n+1\) and \(m=2n\), \CalRef{25} suffices. \(\square\)


\subsection{Predictable-reserve calibration}\label{src:Lower24}
For the \hyperref[src:Lower15]{full input}, a sufficient bound is \FitDisplay{
                    \boxed{n\ge10^{15\,400}}.
} Use \CalRef{23}, replacing the following parameters, estimates and \textbf{actual choices}. In particular the stricter link cap, the added public lists, pre-match tests and the reserve sampling rule below apply from their first use. Keep \(N=2n+1\) for the original quotas and \(m=2n\) for the active order; these are not two independent size assumptions.

\subsubsection{1. Stocks and colors}\label{src-local:Lower24:stocks-and-colors}

Use \emph{\emph{Aggregate-Core Packing} Stock by Enlarging the Far Reserve} for the aggregate-core branch. Keep the regular blocks of \CalRef{23} at \(\gamma=9\cdot10^{-39}\) and take \(\gamma_L=10^{-21}\). This includes a larger far donor union, the new far row corrections and the finite selected-load proof, rather than a change in a threshold alone. It gives \(\Gamma_C=10^{-42}/512\), hence \(\Gamma_C/162>10^{-47}\) at \(n\ge10^{1800}\). For the complementary branches use \FitDisplay{
 \begin{gathered}
 t=47,\quad \theta=10^{-47},\quad U=10^{275},\quad
 X=10^{52},\quad N\ge U^{56},\\
 \eta=b=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
 K=\lceil100U^5\rceil,\quad x=20,\quad
 \xi=U^{-20},\quad v=\log N,\quad T=\xi N/v .
 \end{gathered}
} Thus \(100\log U< h=200/\kappa\le X<U^{.2}\) in both branches, with \(\kappa_S=10^{-49}/4,\ \kappa_P=10^{-48}\). Use \emph{Shorter Exposure and Predictable Repair: Two Endgame Rows} (SRS) at its first row, with the unchanged physical and slot offers of \CalRef{23}. In particular the backup slot uses \(\kappa/100\), the S physical subcolors have offers \(200/U\), and pin inflation is \(1+\eta\) in S and \(1+U^{-7}\) in P. Keep the no-spine-promotion setup of \emph{Average the Late Attachment Instead of Cutting High Spines} (LS), the actual old-primary averaging of \emph{Old Primaries Without Auxiliary Hubs} (OP) and the original \(B(v)>T\) hubs, paired exits and opposite-boundary rule. Neither promote auxiliary hubs nor invoke the earlier direct-side conversion.

\subsubsection{2. Geometry, public tests and stopped tolerances}\label{src-local:Lower24:geometry-public-tests-and-stopped-tolerances}

Use \emph{Smaller Original-hub Geometry} (FH), with the two-stage old placement there and the parameters \FitDisplay{
 \begin{array}{ll}
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{25.014}v,
      & D=\lceil100Kv/\xi\rceil\le U^{25.015}v,\\
 V_b=U^{20.25}N^{.0007},\quad V=U^{25.25}N^{.0007},
      & R_h=U^{19.6}N^{.0007},\\
 A=U^{19.40}N^{.0007},& W=U^{12.5}D N^{.001}.
 \end{array}
} Here \(v\le N^{.00032},\ q_0<eD,\ B_0\le D,\ D(q_0+2)<N,\) \(e^2T>4K^2,\ 40K^2T<\eta N/10\), and \(5V+q_0V_b<U^{-12.67}N\). Test the link cap \(\lfloor T/(UK^2)\rfloor\) at the later placement. Thus the list of saturated partners occupies fraction \(8UK^2/T<U^{-24}\); this fits both \(\zeta/Y\) and \(10\zeta/Y^2\), where \(Y=100/p_-\le U\). Also \(B_0/N<U^{-30},\ K/T<U^{-30}\) and \(12B_0XY^2<10^{-10}X\zeta p_-^2N\).

Keep the new backup test of \emph{A Pre-matching Load Test for Backup Assignments} (BM), with a single backup physical factor in place of the late secondary, and the uniform backup sums in FH §2 with one slot and up to \textbf{three} physical factors at separated names. These are separate from the ordinary main tests. The raw and late exposures use the FH ranges \(U^2,U^4,U^{6.45}\), not the earlier single worst-case range. Use the initial \(P^2\) threshold \(U^{-19.5}\) and both realized thresholds of FH. In particular \FitDisplay{
 W/N\le U^{-18.41},\qquad AD/N\le U^{-11.52},\qquad
                         V^2/N\le U^{-5.42}.
} The pilot comparison \(d_*N/D>N^{.08}\) for \(d_*=U^{-25}N^{-.001}\) follows from \(56(1-.001-.00032-.08)>25+25.015\). Use the actual late pin error \(10^5U^{1.1}(U^{-23}+AD/N)<U^{-10.3}\). The old changed-proposal term in (DS) costs \(<U^{-10}\) at the last product, inside the original \(U^{-9}\) allowance. In OP use \(V_0=V\); \(3(T/N)V(V+R_h)/N<U^{-20}\) and \(3T|F|<U^{-18}N\) on the exceptional class. As in SRS §1 the latter is charged on basic masses. For each name use the sparse fraction \(10U^{-15}\); the \(V^2\) term is for total parity damage only. For the additional integrated geometric losses use FH §4: \(C_*<U^{-18.3}N\) gives \(10^7U^9 C_*/N<U^{-9}\). Keep (R) separately at \(4U^{-8}\); no pointwise lower bound is inferred on suppressed pairs.

Apply \emph{Separate Basic and Grouped Tolerances in the Stopped Tests}: \FitDisplay{
 \omega_{\rm b}=U^{-8.7},\quad \omega_{\rm g}=U^{-11.5},
 \quad \rho_{\rm pin}=U^{-10},\quad \tau_{\rm main}=U^{-16}.
} These choices override the corresponding older exposure and scalar floors. The actual basic-hit and single-guest test cost, including fixed multipliers, is \(U^{2.5}\omega_{\rm b}\); the variance proxy \(10^4U^{2.2}TN\) gives exponent at least \(10^{-5}U^{.4}\log N\). The unrestricted all-guest predecessor tests use \(1/N\) scaling, cost \(2U^{5.5}\omega_{\rm g}\), and have exponent \(>N^{.58}\). Use the prespecified-name estimate, not a pin or basic error, for \(\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta
\le2\cdot10^{204}U^{-1.5}<10^{-207}\). The LS centered test at \(U^{-7}N\) has exponent \(>N^{.5}\) by SRS §1; its later factor is averaged before the earlier one. The message charge is \(8KU^3X^7\tau_{\rm main}\le U^{10}\tau_{\rm main}\). Including the OP and LS terms the restored scalar budget is \FitDisplay{
 4\cdot10^{12}\bigl(U^{2.5}\omega_{\rm b}+U^{5.5}\omega_{\rm g}
 +U^{3.4}\rho_{\rm pin}+U^{10}\tau_{\rm main}+U^{-7}\bigr)
                         <U^{-5.9}.
}

\subsubsection{3. Matching and predictable repair}\label{src-local:Lower24:matching-and-predictable-repair}

Before matching use \emph{Average Secondary Tags in the Largest Initial Ordinary Pairs} for the heavy-pair estimate and BM for the backup weights. In particular the one-anchor upper comparison costs \(20X^3T/N\) rather than paying a further backup or secondary reciprocal on every incident first child. For each host \(y\) BM gives \(\sum_A L_{A,y}\le10^4N^2\) on \textbf{all} atoms, where the weight includes the \(1+d_v\) position charge and its actual directly attached backup tags. Neither of these inputs is asserted only on a random subfamily.

Use \emph{Ordinary Matching with Predictable Backup Incidence} (PR) instead of \CalRef{23}'s matching and reserve rates, subject to the entry comparisons of §4. Here \(B=2K+2\le U^{5.01}\), \FitDisplay{
 \nu=U^{-6.15},\quad\beta_{\rm bulk}=U^{-6.25},\quad
 \lambda_{\rm bulk}=U^{-11.5},\quad
 J=\lceil6.34\log U/\lambda_{\rm bulk}\rceil .
} The low and high extension checks use \(56(.214-.0004)-11.6>.36\) and \(56(.305-.0004)-11.6>5.45\), and the tight quadruple uses \(56\cdot.5716>32\). The entered all-pair and light-pair caps are \(U^{-12.95}/v,\ U^{-22.95}/v\). Keep the signed, vacancy, proposal \((\Pi=U^6)\) and missed tests with the new tolerance \(\nu N\). Include the unit-subset tests of PR §2 from the cumulative half-open intervals of the coefficients \(L_{A,y}/(10^4N)\). Each subset has size at most \(N\); their integration gives \(\sum_{A\ {\rm missed}}L_{A,y}\le10^4\nu N^2\).

Use \textbf{uniform} reserve trials with the actual backup tags and eligibility, not any extra forbidden set of currently saturated labels. Root and order each missed atom as in PR §3. The third physical factor in the public backup sums is available for the test at a parent \emph{before} seeing its child. This bounds the stopped propagated sums by \(10^5\nu N^2\) and hence the actual charge compensators by \(2X(10^4+10^5)\nu N<U^{-5.8}N/10\). The two successive chord estimates there give a successful complete traversal. With \(a=5.3\) in S and \(5.8\) in P the full incidence allowance remains \((\nu+2U^{-a})N\), including attachments; the old deterministic saturated-count inequality for the reserve is \textbf{not} used.

\subsubsection{4. Endgames}\label{src-local:Lower24:endgames}

\textbf{S.} Take \(\delta_S=10^{-49},\chi=10^{-52},\
\epsilon_S=10^{-418}\). We have \(600/U<\chi\). In SRS §3 the structural allowance \(2\cdot10^{14}X^2(U/100)^3\zeta=2\cdot10^{-434}\), together with the scalar and sparse errors and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\), fits \(\epsilon_S/1000\). Keep the actual surviving-set, degree and marked-slot comparisons. The terminal order is \(N\ge10^{144t+624}=10^{7392}\).

\textbf{P.} Use \emph{Conditional Local-path Calibration at Stock} §§1--2 with \(D_{\rm path}=8\); the first four columns are the upper endpoints, with lower endpoints their halves: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&51&105&110&319&650&676&716&702&670&1041 .
\end{array}
} Here \(b_0=10^{-937},\ d=10^{-215}/4,\ \gamma_F=10^{-40}d,\
p_-=1.75\cdot10^{-210},\ p_-\delta_-=8.75\cdot10^{-262}>U^{-1}\). Thus \(X^4\le Y<10^{212}\), \(X^2Y^2<U^2,\ 1/a_A<U^4,\) and \(\Gamma<10^{-4}(p_-\delta_-/100)\). Apply the signed, marked and raw comparisons of SRS §3:

\begin{itemize}
\tightlist
\item
  The lower and upper structural costs \(2\cdot10^{10}X^4Y\zeta<2\cdot10^{-941}\) and \(2\cdot10^8X^2Y\zeta<2\cdot10^{-1047}\) respectively fit \(b_0\) with \(X(a_A+2/N)\) and scalar errors, and \(a_A/1000\) with scalar, matching and backup costs. Keep (R) separate.
\item
  The marked cost is \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})
    <10^{-1592}<\Gamma\sigma_{1,-}^2\delta_-^2/100\). This uses the achieved accuracy, not the structural tolerance.
\item
  The mixed raw cost \(10^5X^3\zeta=10^{-1210}\) fits all four thresholds. Also \(10U^{-15}+2\nu+2U^{-5.8}<10^{-1594}<\Gamma p_-^4/10^8\), \(120U^{-7}+16(\nu+4U^{-8})<\Gamma p_-^4/10^5\), and \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\).
\end{itemize}

For (DE) take \(P_0,P_1\le4V,\ H=800V^2,\
E_{\rm erase}\le V,\ R_q\le4V\). Use \(1/c<10^{5541}<U^{21}\); then \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\) \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100\), and \((16V+2)/(\delta_-N m_0^2)<\beta^2\) for \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). The inequality \(56(.51-.0007)>25.25+1+5/275\) gives \(p_-\delta_-N/(10^5V)>N^{.49}\), so \textbf{both} provisional and final parity-parent Chernoff exponents exceed \(125N^{.49}\). Use the local A--G proof with the cubic absorber at \(m\ge10^{14400}\); the optional improvement to the density comparison is not needed.

\subsubsection{5. Maximum}\label{src-local:Lower24:maximum}

\FitDisplay{
\begin{array}{l|l}
 \text{aggregate core}&n\ge10^{1800}\\
 \text{S terminal}&N\ge10^{7392}\\
 \text{P through G with auxiliary}&m\ge10^{14400}\\
 \text{public exposure and ordinary matching}
                          &N\ge U^{56}=10^{15400}.
\end{array}
} The checks improve above the stated endpoints. Since \(N=2n+1,\ m=2n\), \CalRef{24} suffices. \(\square\)


\subsection{Late-attachment calibration}\label{src:Lower23}
For the \hyperref[src:Lower15]{full input}, a sufficient bound is \FitDisplay{
                     \boxed{n\ge10^{18\,176}}.
} Use \CalRef{22} architecture with the changes below. Here \(N=2n+1\), and \(m=2n\) for the active order. The original rounded quotas still use \(N\). All changes are made before exposing the corresponding random choices; in particular the same assignment spends its actual slots and physical edges at every stage. Do not add back the older stock, geometry or auxiliary order floors.

\subsubsection{1. Stocks and setup}\label{src-local:Lower23:stocks-and-setup}

In the aggregate-core branch use \emph{Charge Owner Conflicts Only in the Receiving Pool} and \emph{\emph{Aggregate-Core Packing} Stock}. The two thresholds are \(\gamma=9\cdot10^{-39}\) on regular blocks and \(\gamma_L=10^{-22}\) for the larger exceptional construction. At \(n\ge10^{1800}\) we have \(\Gamma_C=10^{-44}/512,\ \Gamma_C/162>10^{-49}\). In the complementary branches take \FitDisplay{
 \begin{gathered}
 t=49,\quad\theta=10^{-49},\quad U=10^{284},\quad X=10^{54},
                   \quad N\ge U^{64},\\
 \eta=b=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
 K=\lceil100U^5\rceil,\quad \xi=U^{-26},\quad T=\xi N/\log N,\\
 \omega=U^{-11.5},\qquad \rho_{\rm pin}=U^{-10},
                        \qquad \tau_{\rm main}=U^{-16}.
 \end{gathered}
} Take \(\kappa_S=10^{-51}/4,\ \kappa_P=10^{-50}\), so \(100\log U<h=200/\kappa\le X<U^{.2}\). Use the \emph{Spoke and Backup Comparisons with Direct Averaging of the Late Attachment} (RS) offers. In both branches give the backup \textbf{slot} unconditional probability \(\kappa/100\). In the slack \(\kappa/3\), allow both normal and terminal additions of \(\kappa/20\), shadow and backup at \(\kappa/100\) apiece and even \(\kappa/50\) extra protection. This also covers the inflation and sparse errors. Keep the \textbf{physical} offers \(200/U\) for each of the three S subcolors and the P offers unchanged. The pin inflations are \(1+\eta\) in S and \(1+U^{-7}\) in P.

Use the smaller \(K\) from the start, including the effective masses and exit tests. Use \emph{Average the Late Attachment Instead of Cutting High Spines} (LS): do \textbf{not} promote the high internal spine positions. The number of special positions is controlled by the link count; their total incidence weight need not be small. In the predictable sums replace the single late tag using LS §§2--3, not by deleting the corresponding edge. Include (1) there in the one-direct public lists at the outset. In particular, this applies to special positions which are also first children. Keep every actual tag in the ordinary and backup assignments.

\subsubsection{2. Original hubs and public tests}\label{src-local:Lower23:original-hubs-and-public-tests}

Use \emph{Only the Original Hubs Need a Pin Law} (OH) at \(x=26\). This changes the structure \textbf{before} cropping. Retain exactly the \(B(v)>T\) hubs and neither promote additional hull positions to hubs nor impose the direct-side conversion of \CalRef{22}. Keep the paired exits, directional low test and ordinary marks of LS. In particular the per-guest exceptional-primary allowance of LS does \textbf{not} cover the newly ordinary old nonhub primaries. Use \emph{Old Primaries Without Auxiliary Hubs} in their place, retaining all actual role mass, with the one-variable tests specified in OH §2 and the signed fixed-host tests there. Here \(V_0=V\) in the old-primary note. Use the preliminary normal factors after both realized suppressions but before old erasures: the earlier comparison is already covered by \(10^5 U^8(V+W)/N<U^{-12.3}\) in OH. The later skeleton costs use the \(V\) incidence bound. In particular, reversing a paid old edge or boundary exclusion charges \(3(T/N)V(V+R_h)/N<3U^{-17}\) in normalized basic mass. An extra occupied slot in the fixed-endpoint test uses the predictable two-hit estimate of the old-primary note §3. The link count, rather than all ordinary attachments at old sites, controls the auxiliary charge stop. Keep the LS averaging of the later secondary before averaging the earlier primary. Test the \emph{Classify Slot-attachment Pairs Globally} multiplicity cap \(\lfloor T/K^2\rfloor\) at the later linked placement.

Here are the common size checks; \(v=\log N\le N^{.00027}\). Use \FitDisplay{
 \begin{array}{ll}
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{31.014}v,
      &D=\lceil100K v/\xi\rceil\le U^{31.015}v,\\
 V_b=U^{26.25}N^{.0006},\quad V=U^{31.25}N^{.0006},
      & R_h=U^{20.9}N^{.0006},\\
 A=U^{20.8}N^{.0006},& W=U^{12.5}D N^{.001}.
 \end{array}
} We have \(q_0<eD,\ B_0\le D,\ B_0<N/(10K),\
e^2T>4K^2,\ 40K^2T<\eta N/10,\ K/T<U^{-20}\); only the hub count uses the smaller cap \(eD\). Place the old branches first as in OH; then \(5V+q_0V_b<U^{-11.68}N\). The late changes cost less than \(U^{-9.03}\) in (DS), inside the final \(U^{2.5}\omega=U^{-9}\) allowance, not a bare \(\omega\) estimate. Keep the opposite-boundary rule for meeting predecessors, without requiring distance to every unrelated old label. The old sums use weighted hit tests, not \(V\) entire guests per partner in a ball.

Use the initial \(P^2\) threshold \(U^{-20.7}\) and both realized thresholds of OH. The raw and stopped pin estimates use \(64(.999-.0006-.02)>25+31.25\) and \(64(.998-.00027-.08)>27+31.015\). The pilot estimate with \(d_*=U^{-27}N^{-.001}\) uses \(64(1-.001-.00027-.08)>27+31.015\). In particular \FitDisplay{
 W/N\le U^{-20.403},\qquad AD/N\le U^{-12.12},\qquad
                     V^2/N\le U^{-1.423}.
} This gives the per-name geometric fractions below \(U^{-15}\) required by RS; the larger \(V^2\) budget is used for the total parity change, not as a per-name erasure estimate. The sparse comparison uses \(C_*<U^{-20.3}N\) and \(10^5U^{12}C_*/N<U^{-8.2}\) in the two integrated losses (R). There is no assertion of pointwise lower pressure at a suppressed entry.

\subsubsection{3. Scalar estimates and matching}\label{src-local:Lower23:scalar-estimates-and-matching}

For \emph{Stopped Scalar Tests at the Side-root Scales} retain the evaluated divisor \(U^{2.5}\) and maximum exterior cost \(2X^5U^2\). Use the given point estimates \(3XU^2/N,\ 4/N\) for new and old sites respectively, and the fixed-host pin majorant \(100N\). The variance bound \(10^4 U^{2.2}TN\) gives exponent at least \(10^{-5}U^{.8}\log N\), still retaining the first crossing. Single-guest test masses at ordinary primaries use \(3T\); regrouped masses at predecessors use the all-guest scaling, not that single-guest bound. The LS Azuma exponent exceeds \(N^{.6}\) as \(.4\cdot64>14+2+2.4+5+6/284\). With the new rank the two-point message charge is \(8KU^3X^7\tau_{\rm main}\le U^{10}\tau_{\rm main}\); no \(U^{15}\) proxy is required. Including the LS error, the total restored scalar allowance fits since \FitDisplay{
 2\cdot10^{12}\bigl(U^{5.5}\omega+U^{3.4}\rho_{\rm pin}
             +U^{10}\tau_{\rm main}\bigr)<U^{-5.9}.
} The singleton comparison uses the actual prespecified-name tolerance, not the pin-normalization error: \(\lceil Y/\zeta\rceil\omega/\zeta
 \le2\cdot10^{212}U^{-1.5}<10^{-213}\) with \(Y=100/p_-\) as below. Also \(12B_0XY^2<10^{-10}X\zeta p_-^2 N\). The saturated fraction \(8K^2/T\) fits both \(\zeta/Y\) and \(10\zeta/Y^2\).

Apply \emph{A Shorter Ordinary Matching at the Reduced Atom Rank} subject to the pressure tests of §4, in place of the label-split ordinary matching. Here \(B=2K+2\le U^{5.01}\), \(\nu=U^{-7.88},\ \beta_{\rm bulk}=U^{-7.98},\
\lambda_{\rm bulk}=U^{-13.2}\). The tight quadruple check uses \(64\cdot.5737>36.71\). The low and high extension checks use \(64(.213-.0003)-13.35>.26\) and \(64(.30-.0003)-13.35>5.8\). The signed, vacancy and actual missed-mass tests hold to \(\nu N\), with the same joint proposal bound \(\Pi=U^6\). The leading sequential repair terms are \(8U^{-.18}\) in S and \(8U^{-.08}\) in P, including the smaller backup slot reciprocal \(X\). Thus the new-position caps are \(2U^{-5.3}N,\ 2U^{-5.8}N\) respectively. Use these and the actual \(\nu\), not the previous numerical examples, in the terminal comparisons.

\subsubsection{4. Endgames}\label{src-local:Lower23:endgames}

\textbf{S.} Take \(\delta_S=10^{-51},\ \chi=10^{-54},\
\epsilon_S=10^{-434}\). We have \(600/U<\chi\). Use RS §3, including LS in \(2\cdot10^{14}X^2(U/100)^3\zeta=2\cdot10^{-448}\). With the scalar and sparse errors and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) this is less than \(\epsilon_S/1000\). Retain the actual surviving-set transfer, marked-slot comparisons and degree charges of \CalRef{22}. The terminal order is \(N\ge10^{144t+624}=10^{7680}\).

\textbf{P.} Use \emph{Conditional Local-path Calibration at Stock} with \(D_{\rm path}=8\); the first four columns are upper endpoints and their halves are the lower endpoints: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&53&109&114&329&670&696&736&722&690&1073 .
\end{array}
} Here \(b_0=10^{-965},\ d=10^{-223}/4,\ \gamma_F=10^{-40}d,\
p_-=1.75\cdot10^{-218},\ p_-\delta_-=8.75\cdot10^{-272}>U^{-1}\). In particular \(X^4\le Y<10^{220},\ X^2Y^2<U^2,\ 1/a_A<U^4\), and \(\Gamma<10^{-4}(p_-\delta_-/100)\). Use RS §3 instead of the old backup rates illustrated in §1 of the local-path note.

\begin{itemize}
\tightlist
\item
  Including LS, the lower and upper structural costs are \(2\cdot10^{10}X^4Y\zeta<2\cdot10^{-970}\) and \(2\cdot10^8 X^2Y\zeta<2\cdot10^{-1080}\). With the scalar error and \(X(a_A+2/N)\) the former fits \(b_0\) (keeping (R) separate); the latter with scalar, matching and backup costs fits \(a_A/1000\).
\item
  Use the actual marked cost \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})
     <10^{-1644}<\Gamma\sigma_{1,-}^2\delta_-^2/100\), not a multiple of the structural tolerance \(b\).
\item
  In the four raw comparisons of RS §3, \(10^5X^3\zeta=10^{-1249}\) is below all mixed thresholds, \(10U^{-15}+2\nu+2U^{-5.8}<10^{-1646}<\Gamma p_-^4/10^8\), \(120U^{-7}+16(\nu+4U^{-8})<\Gamma p_-^4/10^5\), and \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\). These use the actual pressure comparisons, not a conclusion from averaged degrees alone.
\end{itemize}

For (DE) use \(P_0,P_1\le4V,\ H=800V^2,\
E_{\rm erase}\le V,\ R_q\le4V\). The actual \(1/c<10^{5741}<U^{21}\) gives \(400V\log N<cN\). We have \(1604 V^2<p_-\delta_- N/1000\), \(4V+8V/\delta_-<N^{.7}\), and \((16V+2)/(\delta_-N m_0^2)<\beta^2\) for \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). Use \(p_-\delta_- N/(10^5V)>N^{.49}\) by \(64(.51-.0006)>31.25+1+5/284\); thus the provisional parity-parent Chernoff exponent still exceeds \(125N^{.49}\). This replaces only the comparison to \(N^{.5}\), not a witness count. Use the local A--G comparison of the cited note including \emph{A Cubic Universal Absorber and a Smaller Local P Endgame}, at \(m\ge10^{15000}\), with all auxiliary, proposal and live-set requirements. The faster menu, not an additional older path floor, is used here.

\subsubsection{5. Maximum}\label{src-local:Lower23:maximum}

\FitDisplay{
\begin{array}{l|l}
 \text{aggregate core}&n\ge10^{1800}\\
 \text{S terminal}&N\ge10^{7680}\\
 \text{P through G with auxiliary}&m\ge10^{15000}\\
 \text{public exposure and ordinary matching}
                            &N\ge U^{64}=10^{18176}.
\end{array}
} The size comparisons persist above the stated floors. As \(N=2n+1\) and \(m=2n\), \CalRef{23} suffices. \(\square\)


\subsection{Side-root calibration}\label{src:Lower22}
For the same \hyperref[src:Lower15]{full input} a sufficient bound is \FitDisplay{
                         \boxed{n\ge10^{22\,200}}.
} Use \CalRef{21} architecture with the replacements below. All thresholds concern the full host order \(N=2n+1\) unless explicitly stated otherwise; the active order is \(m=2n\). The rounded stocks continue to use \(N\). No older common size, stock range or auxiliary order floor is added to these checks.

\subsubsection{1. Supply, exposure and geometry}\label{src-local:Lower22:supply-exposure-and-geometry}

For the aggregate-core branch use \emph{\emph{Aggregate-Core Packing} Stock}, with the same regular proof, \(\gamma_L=3\cdot10^{-24},\ \Gamma_C=9\cdot10^{-48}/512\) and \(n\ge10^{1800}\). Since \(\Gamma_C/162>10^{-52}\), use the following stock and scales in the other two branches: \FitDisplay{
 \begin{gathered}
  t=52,\quad\theta=10^{-52},\quad U=10^{300},\quad X=10^{57},
  \quad N\ge U^{74},\\
  \eta=b=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
  K=\lceil100U^{10}\rceil,\quad \xi=U^{-28},\quad T=\xi N/\log N,\\
  \omega=U^{-11.5},\quad\rho_{\rm pin}=U^{-10},
                    \quad\tau_{\rm main}=U^{-21}.
 \end{gathered}
} Use \(1+\eta\) pin inflation in S and \(1+U^{-7}\) in P. With \(\kappa_S=10^{-54}/4,\ \kappa_P=10^{-53}\), in either case \(100\log U<h=200/\kappa\le X<U^{.2}\). Retain exactly the \emph{Preserve the Common Mass in Spoke Comparisons} (WS) offers from \CalRef{21}: \(200/U\) for each of three S physical subcolors, \(\kappa_P/100\) for the P backup slot, disjointly inside the old budgets. The raw bits and unsplit protections are unchanged.

Use \emph{Direct Side Roots Instead of Small Auxiliary Hubs} (DSR) at \(x=28\), with the size refinement \emph{A Smaller Count Suffices for the Last Old-label Smoothing}. The change of structural roles is mandatory \textbf{before} taking the terminal marks. In particular the affected low-degree old sites are not hubs, and every off-hull child there is a new shadow anchor reached by a paid direct edge. No atom attached to such a demoted site is charged to a nonexistent pin. Retain the link multiplicity cap \(\lfloor T/K^2\rfloor\) from \emph{Classify Slot-attachment Pairs Globally} (GL), tested at the later placement.

Here are the tight common size checks, with \(\log N\le N^{.00025}\). Use \FitDisplay{
 \begin{array}{ll}
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{33.013}N^{.00025},
       &D=\lceil16 e^{-2}\log N/\xi\rceil\le U^{38.1}N^{.00025},\\
 V_0=U^{33.25}N^{.0006},\quad V=U^{33.95}N^{.0006},
       &R_h=U^{24.55}N^{.0006},\\
 A=U^{24.5}N^{.0006},& W=U^{12.5}D N^{.001}.
 \end{array}
} The ratios \(D(q_0+2)/N<1,\ 4K^2<e^2T,\ 40K^2T<\eta N/10\) hold. Use the raw oscillation calculation of DSR and the initial \(P^2\) threshold \(U^{-24.4}\). We have \(74(.998-.00025-.09)>65.1\) and \(74(.999-.0006-.02)>25+33.95\) for the stopped and raw pin bounds. Also \FitDisplay{
 \begin{aligned}
 V^2/N&\le U^{-6.0112},\qquad W/N\le U^{-23.3075},\\
 AD/N&\le U^{-11.3371},\qquad 3V+q_0V_0<U^{-12.68}N .
 \end{aligned}
} Hence the changed-proposal calculation of \emph{A Smaller Count Suffices for the Last Old-label Smoothing} §3 costs less than \(U^{-10}\) \textbf{at its last use}, not as a new bare-\(\omega\) error. The host-ball comparison there uses \(33.95+24.55+.0012\cdot74+2.2+5/300<74-13.1\). Use its actual geometric fractions \(<U^{-15}\) and the intensity-based sparse cost \(C_*<U^{-23}N\) from DSR and \emph{Restore Normalized Pin Averages at Their Ideal Mass}, so \(10^5U^{12}C_*/N<U^{-10}\) fits the two integrated (R) losses. The parity accounting uses \(V^2\), \textbf{not} \(D^2\).

\subsubsection{2. Scalar and matching estimates}\label{src-local:Lower22:scalar-and-matching-estimates}

For the stopped tests of \emph{Divide Each Stopped Modifier by a Common Smaller Ceiling} use \emph{Stopped Scalar Tests at the Side-root Scales}. Divide each evaluated modifier by \(U^{2.5}\) before applying the old \(10^4 U^4 TN\) variance bound. Its exponent at \(x=28\) is at least \(10^{-5}U\log N\). The last smoothing allowance is still \(U^{2.5}\omega=U^{-9}\); this is the same product as in \emph{A Smaller Count Suffices for the Last Old-label Smoothing} with its stated divisor, so the use there of \(\omega=U^{-12}\) is relaxed only with the smaller divisor. Keep the public pin and single-site tests separate as in \CalRef{21}. The restored cost is bounded by \FitDisplay{
          10^{12}(U^{5.5}\omega+U^{3.4}\rho_{\rm pin}
                        +U^{15}\tau_{\rm main})<U^{-5.9}.
} The singleton comparison with \(Y=100/p_-<10^{232}\) uses \(\lceil Y/\zeta\rceil\omega/\zeta
 \le 2\cdot10^{224}U^{-1.5}<10^{-225}\). Only the actual injection error, not the public pin normalization error, is multiplied by this list length. For \emph{Spokes at the Shorter Link and Precision Scales} retain the same weighted adaptive and direct tests with \(B_0/N<U^{-40}\) and \(8K^2/T<U^{-25}\), replacing its older sufficient size comparisons. Indeed \(12B_0XY^2<10^{-10}X\zeta p_-^2N\) and the saturated partner fraction fits both \(\zeta/Y\) and \(10\zeta/Y^2\).

Apply \emph{Track the Labels and Truncate Exceptional Unit Jumps} to the ordinary fractional laws, subject to the pressure checks of §3. Use \(\nu=U^{-8.56},\ \beta_{\rm bulk}=U^{-8.65},\
\lambda_{\rm bulk}=U^{-18.8}\). The status split on named labels is static. The auxiliary removal of exceptional marks is only in the centered estimates for the indicated variables: no conditional sampling, erasure or edge-budget change occurs in the actual law. The low and high list unions use \(74(.258-.00025)-19>.07\) and \(74(.395-.00025)-19>10.2\), respectively. The total atom potential, signed and four-vacancy tests and the joint proposal bound \(\Pi=U^6\) follow at these rates. The new \(\nu\) replaces the older \(U^{-8.65}\) hypothesis of WS and \emph{Spokes at the Shorter Link and Precision Scales}. The leading additional repair terms are \(8U^{-.06}\) in S and at most \(8U^{-.31}\) in P since \(X^2Y^2<U^2\). Thus the actual new-position caps remain \(2U^{-5.3}N\) and \(2U^{-6.25}N\). Their uses in the terminal comparisons are checked below.

\subsubsection{3. Endgames}\label{src-local:Lower22:endgames}

\textbf{S.} Put \(\delta_S=10^{-54},\ \chi=10^{-57},\
\epsilon_S=10^{-458}\). We have \(600/U<\chi\). Use \emph{Spokes at the Shorter Link and Precision Scales} §2, whose surviving-set calculation gives \(10^{14}X^2(U/100)^3\zeta=10^{-474}\). This together with the scalar and sparse charges of §§1--2 and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) is below \(\epsilon_S/1000\). Use this actual error, not the old proxy \(200/U\), in \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §1. The S terminal degree and witness transfer uses \(N\ge10^{144t+624}=10^{8112}\).

\textbf{P.} Use \emph{Local Path Endgame at the Stated Stock} and the \(t=52\) row of \emph{Spokes at the Shorter Link and Precision Scales}. Specifically use \(D_{\rm path}=8\), the upper endpoints below and half of each as lower endpoint: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&56&115&120&344&700&726&766&752&720&1121 .
\end{array}
} Thus \(d=10^{-235}/4,\ \gamma_F=10^{-40}d,\ b_0=10^{-1007},\
p_-=1.75\cdot10^{-230}\), and \(p_-\delta_-=8.75\cdot10^{-287}
>U^{-1}\). We have \(X^4\le Y\) and \(1/a_A<U^4\).

\begin{itemize}
\tightlist
\item
  The lower structural and upper degree costs \(10^{10}X^4Y\zeta\) and \(10^8X^2Y\zeta\) are below \(10^{-1026}\) and \(10^{-1142}\) respectively. With the scalar error and \(X(a_A+2/N)\) the former fits \(b_0\) (keeping (R) separate); the latter with scalar, matching and repair costs fits \(a_A/1000\).
\item
  The marked absolute cost \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-6.25})\) is below \(10^{-1767}<\Gamma\sigma_{1,-}^2\delta_-^2/100\). Do not use the older \(10b\) allowance.
\item
  The four raw comparisons of \emph{Spokes at the Shorter Link and Precision Scales} §2 still hold: \(10^5X^3\zeta=10^{-1320}\) is below its four mixed thresholds, \(10U^{-15}+2\nu+2U^{-6.25}<\Gamma p_-^4/10^8\), and \(120U^{-7}+16(\nu+4U^{-8})<\Gamma p_-^4/10^5\). The other entry and two-slot inequalities involve no changed matching rate.
\end{itemize}

Use (DE) with \(P_0,P_1\le4V,\ H=800V^2,\ E_{\rm erase}\le V,\
R_q\le4V\). The actual \(1/c<10^{6041}<U^{21}\) gives \(400V<cN/\log N\). We have \(4V+8V/\delta_-<N^{.7}\), \(1604V^2<p_-\delta_-N/1000\), \(p_-\delta_-N/(10^5V)>N^{.5}\), and \((16V+2)/(\delta_-Nm_0^2)<\beta^2\) with \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). Thus the local A--G and auxiliary comparisons of the cited note apply with \(m\ge10^{20600}\). This includes the proposal bound, live-set, rank-three matching and integral projection conditions.

\subsubsection{4. Maximum}\label{src-local:Lower22:maximum}

\FitDisplay{
\begin{array}{l|l}
 \text{aggregate core}&n\ge10^{1800}\\
 \text{S terminal}&N\ge10^{8112}\\
 \text{P through G with auxiliary}&m\ge10^{20600}\\
 \text{common exposure and ordinary matching}&N\ge U^{74}=10^{22200}.
\end{array}
} All ratios used in the size checks persist at larger orders. Since \(N=2n+1\) and \(m=2n\), \CalRef{22} suffices. \(\square\)


\subsection{Global-attachment calibration}\label{src:Lower21}
For the same \hyperref[src:Lower15]{full input} we obtain the sufficient order \FitDisplay{
                      \boxed{n\ge10^{26\,970}}.
} Use \CalRef{20} with the following changes, retaining \(N=2n+1\), \(m=2n\) and the full-order rounded quotas. Older common and terminal order floors are replaced, not added.

\subsubsection{1. Common scales and the changed cap}\label{src-local:Lower21:common-scales-and-the-changed-cap}

Retain \CalRef{20}'s core proof, \(n\ge10^{1800}\), \(t=55\), \(\theta=10^{-55}\) and its S and P margins and stocks. Use \FitDisplay{
 \begin{gathered}
 u=310,\quad U=10^{310},\quad X=10^{60},\quad N\ge U^{87},\\
 \eta=b=U^{-5},\quad \zeta=10^4\eta,\quad e=\eta/1000,\quad
 K=\lceil100U^{10}\rceil,\quad \xi=U^{-31},\quad T=\xi N/\log N,\\
 \omega=U^{-13},\quad\rho=U^{-10},\quad\tau_{\rm main}=U^{-21}.
 \end{gathered}
} In S retain \(1+\eta\) pin inflation, in P \(1+\eta'\) with \(\eta'=U^{-7}\). With \(\kappa_S=10^{-57}/4\) and \(\kappa_P=10^{-56}\), \(100\log U<h=200/\kappa\le X<U^{.2}\) and \(\log h>100\) in each case.

Use \emph{Classify Slot-attachment Pairs Globally} (GL) §1 \textbf{during placement}, capping the multiplicity of an anchor-image pair at \(\lfloor T/K^2\rfloor\). The altered cap controls physical pairs sharing one new position. The only pairs needing the larger bound are now slot--attachment pairs; on every assignment at most two such pairs can occur, even when their common incidence is measured over other assignments. This global property is used in the survival calculation, not just for a maximum degree inside a marking bit.

Before exposure use the offers in \emph{Preserve the Common Mass in Spoke Comparisons} (WS): in P only, backup slots of probability \(\kappa_P/100\), and in S only, the three auxiliary physical offers \(200/U\) each. Use the original disjoint sampling and unsplit protections. These changes only reduce the largest normalized tags; in P the extra slot offer fits within the \(\kappa_P/3\) margin and in S \(600/U<\chi=10^{-60}\). No new independence assumption is made within an address.

\subsubsection{2. Exposure and ordinary matching at this height}\label{src-local:Lower21:exposure-and-ordinary-matching-at-this-height}

Use \emph{Restore Normalized Pin Averages at Their Ideal Mass} (IP), \emph{Divide Each Stopped Modifier by a Common Smaller Ceiling} (MSX) and GL. We explicitly extend their \(U\ge10^{335}\) comparisons to \(10^{310}\) here.

\begin{itemize}
\tightlist
\item
  We have \(\log N\le N^{.0002}\): the lower endpoint gives less than \(62110\) against over \(247000\), with the ratio improving thereafter. Thus \(B_0=7N/(eT)\le U^{36.013}N^{.0002}\) by \(7000<U^{.013}\), and \(D=\lceil4Ke^{-2}\log N/\xi\rceil\le U^{51.1}N^{.0002}\). The direction bound \(D(3N/T+2)<N\), \(e^2T>4K^2\) and \(40K^2T<\eta N/10\) still hold. Use \(8NK^2/T\) for saturated partners. This is at most \(U^{51.1}N^{.0002}\), less than \(U^{-35}N\); it fits every affected small-set comparison, including \(10\zeta N/Y^2\) for \(Y\le U\).
\item
  Keep all the IP powers: \FitDisplay{
   V_0=U^{36.25}N^{.0005},\quad V=U^{36.95}N^{.0005},\quad
   R_h=U^{33.1}N^{.0005},\quad
   A=U^{24.5}N^{.0005},\quad W=U^{12.5}DN^{.001}.
  } The overlap bound uses \(16\cdot10^6(\log U)^3<U^{.1}\) and \(h^4\le U^{.8}\). The nonpin and pin exponents still exceed \(N^{.02}\) and \(N^{.09}\) respectively, since \(87(.999-.0005-.02)>47.5+36.95\) and \(87(.998-.0002-.09)>27+51.1\). In the old-label changes, \(3V+3NV_0/T<U^{-19.6}N\), \(AD/N\le U^{-11.3391}\) and \(10^5U^{1.1}(U^{-30}+AD/N)<U^{-10.2}\). For the host-ball omissions, \(36.95+33.1+.001\cdot87+2.2+5/310<72.5\). In particular \(B_0/N,1/T,10V/N\), and the step fractions in the spoke comparisons, are less than \(U^{-15}\). These checks use the weighted old-vertex losses, not the total number of changed trials times a largest pin reciprocal.
\item
  We have \(V^2/N\le U^{-13.013}\), \(W/N\le U^{-23.2956}\). With \(1/a_A<U^4\) the intensity-based sparse cost \(C_*\) of IP §4 is \(<U^{-23}N\) in both branches, and \(10^5U^{12}C_*/N<U^{-10}\) pays the integrated losses (R) of \emph{Relative Neighborhood Costs for the Initial Path Graph}. No pairwise uniform lower estimate is used on suppressed terms.
\item
  The MSX normalized stopped exponent is at least \(10^{-5}U\log N\), retaining the first crossing. IP §3 includes the absolute pin tests, hence the full restored cost is bounded by \FitDisplay{
          10^{12}(U^6\omega+U^{3.4}\rho+U^{15}\tau_{\rm main})
                      <U^{-5.9}.
  } This uses \(\rho\) only for public pin means and denominators; \(\rho<\eta'/2\) suffices for the winning counts. The injection and the prespecified singleton mass tests retain \(\omega\). In \emph{Spokes at the Shorter Link and Precision Scales} §1 interpret the pin tolerance accordingly: the \(\lceil Y/\zeta\rceil\omega\) singleton cost uses the actual grouped-mass test, \textbf{not} a public-denominator error times the number of exceptional centers. Indeed its right side is below \(2\cdot10^{-2240}<\zeta\), and the unscaled

  \begin{enumerate}
  \def\labelenumi{(\Alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    expectations used for old or injected singleton weights are bounded by \(100N\), even at \(\rho\). The final direct test and the marked-role averages use the restored error.
  \end{enumerate}
\item
  For GL take \(\nu=U^{-8.65},\ \lambda_{\rm bulk}=U^{-18.85},\
  \beta_{\rm bulk}=U^{-8.72}\). Here \(B\le U^{10.01}\), \(J\lambda_{\rm bulk}<U^{.02}\) and \(s^{-J}\le U^{8.82}\). The all-order point bound (1) is obtained by continuation one, without any \(j>2\) approximation. The tight initial ratios use \(87\cdot.5598-48.6=.1026\) and \(2^9<U^{.01}\); the low-order union has \(87\cdot.2198-19=.1226\) spare. The credit variance uses \(64B^2(J\lambda_{\rm bulk})U^{-37.56}<
  U^{-17.51}\), and \(2(8.72)=17.44<17.50\). The weighted potential estimate has \(U^{-68}N>N^{.2}\). Thus GL applies with the same stopped sequence and joint proposal coefficient \(\Pi=U^6\). As before, these matching statements are used \textbf{after} the pressure checks on the fractional law. In S retain GL's new-position cap \(2U^{-5.3}N\); in P use WS §1's \(2U^{-6.25}N\), justified by \(X^2Y^2<U^2\) and its actual missed-mass bound. Both use only the backup continuation-one comparison within \(1/100\).
\end{itemize}

\subsubsection{3. The two terminal calculations}\label{src-local:Lower21:the-two-terminal-calculations}

\textbf{S.} Keep \(\delta_S=10^{-57},\chi=10^{-60},
\epsilon_S=10^{-482}\). By WS §5 the new direct and secondary tag costs give \(10^{14}X^2(U/100)^3\zeta=10^{-488}\). This, the sparse and scalar costs, and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) fit \(\epsilon_S/1000\). The S terminal comparison at \(N\ge10^{8544}\) is unchanged.

\textbf{P.} Keep exactly \CalRef{20} endpoint and precision row, including \(a_A=10^{-1169}\), \(b_0=10^{-1049}\), \(p_-=1.75\cdot10^{-242}\), \(p_-\delta_->U^{-1}\), \(Y=100/p_-<10^{244}\), \(X^4\le Y\). Use WS §§1--4 and \emph{Spokes at the Shorter Link and Precision Scales} §1 with the substitutions checked above. In particular perform the additional absolute and weighted slot averages and special bridge tests there at the original stages of the exposure. The later anchor of a bridge is new; its possible one direct predecessor and its secondary-color test use their disjoint colors at a repeated address.

\begin{itemize}
\tightlist
\item
  The lower structural loss \(10^{10}X^4Y\zeta<10^{-1052}\), plus scalar error and \(X(a_A+2/N)\), fits \(b_0\), with the integrated (R) tests separate. The upper and degree loss \(10^8 X^2Y\zeta<10^{-1174}\), plus scalar, matching and actual repair terms, fits \(a_A/1000\).
\item
  Pay the marked counts directly by \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-6.25})<
  \Gamma\sigma_{1,-}^2\delta_-^2/100\) using the last uniform transition. Do not round this to \(10b\).
\item
  For the raw mixed test WS §1 gives \(10^5X^3\zeta=10^{-1361}\) against the same four residual thresholds as \CalRef{20}, and \(10U^{-15}+2\nu+2U^{-6.25}<\Gamma p_-^4/10^8\). The upper side uses \(120U^{-7}+16(\nu+4U^{-8})
  <\Gamma p_-^4/10^5\). All other rates in the signed and parity comparisons are unchanged.
\end{itemize}

In the (DE) check take \(P_0,P_1\le4V,\ H=800V^2,\
E_{\rm erase}\le V,\ R_q\le4V\). Now \(1/c<10^{6341}<U^{21}\); the older convenience \(1/c<U^{20}\) is \textbf{not} assumed. The only corresponding geometric use is still valid: \(400V<cN/\log N\) since \(36.95+21+.0007\cdot87+\log_U400<87\). Also \(4V+8V/\delta_-<N^{.7}\), \(1604V^2<p_-\delta_-N/1000\), \(p_-\delta_-N/(10^5V)>N^{.5}\) and \((16V+2)/(\delta_-Nm_0^2)<\beta^2\) with \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). The actual physical and guest-slot laws and exact path quotas have not changed. Apply \emph{Shorter Local P Size at T=55}: the local A--G and auxiliary order is \(m\ge10^{21500}\) with these same parameters and \(\Pi\le U^6\), including the reduced rank-three matching floor in G. This is not the older \(400v\) proxy.

\subsubsection{4. Maximum}\label{src-local:Lower21:maximum}

\FitDisplay{
 \begin{array}{l|l}
 \text{aggregate core}& n\ge10^{1800}\\
 \text{S terminal}& N\ge10^{8544}\\
 \text{P through G with auxiliary}&m\ge10^{21500}\\
 \text{common exposure and ordinary matching}
                    &N\ge U^{87}=10^{26970}.
 \end{array}
} All order comparisons persist above these floors. Since \(m=2n,\ N=2n+1\), \CalRef{21} suffices. \(\square\)


\subsection{Averaged-slot calibration}\label{src:Lower20}
With \CalRef{19} as the starting proof, for the \hyperref[src:Lower15]{full input} a sufficient order is \FitDisplay{
                     \boxed{n\ge10^{35\,175}}.
} Retain \(N=2n+1,\ m=N-1=2n\) and the exact quotas calculated at the full order, before projection. The following replaces the earlier lower size conditions, rather than imposing both sets.

\subsubsection{1. Selection, structure and measurement scales}\label{src-local:Lower20:selection-structure-and-measurement-scales}

Use \emph{Two Distinct Core Thresholds and Local Pair Damage} with \emph{Exceptional Finishing at the Larger Core Scale} and \emph{\emph{Two Distinct Core Thresholds and Local Pair Damage} Core Threshold with Both Directions of Pair Damage Capped}. These retain \CalRef{19}'s regular core threshold but promote intermediate bins into the exceptional construction, paying for them from the aggregate nonleaf count. The passive threshold is now \(10^{-25}\); the two-sided pair damage rule in the last note is essential. At \(n\ge10^{1800}\) the aggregate C allowance is \(\Gamma_C=10^{-50}/512\). Hence the stock ratio in the complementary cases is at least \(\Gamma_C/162=10^{-50}/82944>10^{-55}\).

Put \FitDisplay{
 \begin{gathered}
 t=55,\quad \theta=10^{-55},\quad u=335,\quad U=10^u,\quad X=10^{60},\\
 K=\lceil100U^{10}\rceil,\quad \eta=b=U^{-5},\quad
 \zeta=10^4\eta,\quad e=\eta/1000,\quad
 \xi=U^{-40},\quad T=\xi N/\log N,\\
 N\ge U^{105},\qquad \omega=U^{-16},\quad\rho=U^{-14},\quad
 \tau_{\rm TM}=U^{-22}.
 \end{gathered}
} Here \(\rho\) is a public pin tolerance, not a pilot density. Use \(1+U^{-7}\) pin inflation in P, \(1+\eta\) in S. For \(\kappa_P=10^{-56}\) or \(\kappa_S=10^{-57}/4\), \(100\log U<h=200/\kappa\le X<U^{.2}\) and \(\log h>100\).

Use \emph{Restore the Actual Factors of a Comparison} (RF) and \emph{Separate Host Balls and Weight the Old Proposals} (HB), both at the height of \emph{Shorter Decimal Inputs for Host-ball Geometry}. In particular \FitDisplay{
 \begin{gathered}
 B_0=7N/(eT)\le U^{45.013}N^{.00016},\quad
 D=\lceil4Ke^{-2}\log N/\xi\rceil\le U^{60.1}N^{.00016},\\
 q_0=3N/T,\qquad D(q_0+2)\le4U^{100.1}N^{.00032}<N .
 \end{gathered}
} Use the directions of the original hull, so the last comparison gives \(w_j\ge2N/D\) even for promoted hubs; do not require the product \(B_0D/N\) to be small. The normalized stopped exponent is at least \(10^{-5}U^4\log N\). Use RF's restored error \FitDisplay{
           10^{12}(U^9\omega+U^7\rho+U^{15}\tau_{\rm TM})< U^{-5.9}.
} This uses the original \(X\le U^{.2}\), at most two prescribed positions in a main-law approximation, and continuation one for each backup step and the higher probability upper bounds.

\subsubsection{2. Conditional geometry and ordinary matching}\label{src-local:Lower20:conditional-geometry-and-ordinary-matching}

Use \FitDisplay{
 \begin{array}{ll}
 V_0=U^{45.25}N^{.0004},& V=U^{45.95}N^{.0004},\\
 R_h=U^{40.1}N^{.0004},\quad A=U^{27.3}N^{.0004},
    & W=U^{19.1}DN^{.001}.
 \end{array}
} Thus \(V^2/N\le U^{-13.016}\), \(W/N\le U^{-25.6782}\) and \(AD/N\le U^{-17.5412}\). Use HB's old weighted erasure and smoothing, including the \(AD/N\) test. The step cost from the small host balls uses \(100(V+1)(R_h+1)+8N/T\), less than \(U^{-15}N\); also \(B_0/N,1/T,10V/N<U^{-15}\). For the physical upper comparison in P discard pairs by \textbf{lost intensity} as in HB §4, not all pairs sharing a guest. At \(1/a_A<U^4\), \(C_*=10^3 UV/a_A+10W<U^{-25}N\); in S use \(10V+10W\). The restricted normalization costs below \(a_A/2\) in P. Integrated losses (R) of \emph{Relative Neighborhood Costs for the Initial Path Graph} (RN) use \(10^5 U^{12} C_*/N<U^{-12}\), not a uniform claim on suppressed terms. Neither \(D^2/N\) nor \(V^2/N\) is used as an ordinary omission bound.

Apply \emph{Charge by the Pairs Inside a Marked Assignment} (MP), with \FitDisplay{
  B=2K+2,\quad \nu=U^{-8.65},\quad
  \lambda_{\rm bulk}=U^{-19},\quad \beta_{\rm bulk}=U^{-8.8},
  \quad J=\lceil8.9\log U/\lambda_{\rm bulk}\rceil .
} Its height assumption \(U\ge10^{390}\) may here be replaced by \(U=10^{335}\). Indeed \(U^{.01}>2200>201\), \(8.9\log U+1<U^{.02}\), \(\log N<N^{.001}\), \(8U^{-.1}<1/16\). Thus the same initial pair estimates, the \(B\) bound, the survival inequalities and the displayed higher-order ratios hold. In the concentration bounds the factors \(48,256,1000\) are absorbed even by \(U^{.01}\); the narrow high-order comparison \(105\cdot.299-19.1>12\) still pays the order union. The per-test bit variance uses \(16\lambda_{\rm bulk}BN U^{40.2}\le U^{31.3}N\), and \(2JU^{-28}<\nu/10\). The backup cap test uses \(8U^{3.2-8.65+5.3}<1/8\) with the smaller terms in MP §4. Thus the entered all-pair and light bounds remain respectively \(U^{-29.3}/\log N,\ U^{-39}/\log N\). The new-position cap is \(2U^{-5.3}N\), the joint proposal coefficient is \(\Pi\le U^6\), and the bounded unit and four-vacancy tests retain accuracy \(\nu N\). These conclusions use the branch pressure estimates below as input to matching; those estimates use only the initial fractional laws, not the resulting matching.

\subsubsection{3. Terminal comparisons at the actual precision}\label{src-local:Lower20:terminal-comparisons-at-the-actual-precision}

Use \emph{Averaged Slots and Two Extra Raw Spokes} (FS) in place of the scale restrictions in \emph{Relative Path Accuracy from Matched Spokes}. This includes FS's unweighted two-slot test and the ordinary one-token tests for triples, fixed after the raw arrays and before the ordinary matching. They add at most \(2N^3\) tests, within the same polynomial union. In particular \(2\nu+2U^{-5.3}<10b\).

\textbf{S.} Take \(\delta_S=10^{-57},\ \chi=10^{-60},\
\epsilon_S=10^{-482}\). The surviving-set calculation has \(10^{14}X^2U^3\zeta=10^{-532}\). Together with the scalar and sparse losses of §§1--2 and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) this fits \(\epsilon_S/1000\). The separate terminal transfer of \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §1 needs \(N\ge10^{144t+624}=10^{8544}\); its degree, rounding and witness estimates still use \(\delta_S\le10^{-3}\).

\textbf{P.} Keep half the upper endpoints as lower bounds for the rounded stocks. Use \(D_{\rm path}=8\) and \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&59&121&126&359&730&756&796&782&750&1169 .
\end{array}
} Thus \(d=\lambda_-\sigma_{0,-}=10^{-247}/4,\ \gamma_F=10^{-40}d,\ 
p_-=7\lambda_-^2=1.75\cdot10^{-242},\
p_-\delta_-=8.75\cdot10^{-302}>U^{-1}\), \(X^4\le Y=100/p_-<10^{244}\).

\begin{itemize}
\tightlist
\item
  As in FS §1, keep the two final slots outside the internal average and use their sum \(\le3N\). This gives structural lower cost \(10^{13}X^6Y\zeta<10^{-1054}\). Adding the scalar error and \(X(a_A+2/N)\) fits \(b_0=10^{-1049}\) apart from (R). The upper and degree cost \(10^{14}X^4Y\zeta<10^{-1173}\), plus scalar, ordinary and repair errors, fits \(a_A/1000\).
\item
  The absolute marked error \(100U^{-5}=10^{-1673}\) is below \(\Gamma\sigma_{1,-}^2\delta_-^2/100\). No old cubic comparison or subtraction of the entire \(4a_AN\) difference from test 1 is used.
\item
  At four physical factors the raw lower comparison uses \textbf{two} additional successful raw spokes as in FS §2. Its coefficient \(10^5 X^3\zeta=10^{-1486}\) fits each of the four thresholds there. The smaller additive costs satisfy \(10U^{-15}+2\nu+2U^{-5.3}<\Gamma p_-^4/10^8\); the right side has reciprocal exponent below \(1772\) while \(5.3u=1775.5\). Use the pre-repair vacancy products for the upper comparison. Both shifts in FS §2 meet the stated tolerances.
\item
  The unchanged scalar entry tests in FS hold; in particular \(a_A<\Gamma p_-\lambda_-/10^5,\ 12a_A/\delta_-<\Gamma/10^5\) and \(\Gamma<\beta/10^4\) with \(\beta=p_-\delta_-/100\). Keep \CalRef{19} parity argument with the separately verified mixed and marked tests.
\end{itemize}

For (DE) in \emph{Direct Finite Path Requirements, Without the Envelope} use \(P_0,P_1\le4V,\ H=800V^2,\ E_{\rm erase}\le V,\ R_q\le4V\). Here \(H\) is used only for parity. We have \(4V+8V/\delta_-<N^{.7},\ 1604V^2<p_-\delta_-N/1000,\ 
p_-\delta_-N/(10^5 V)>N^{.5},\ 400V<cN/\log N\), and \((16V+2)/(\delta_-Nm_0^2)<\beta^2\) with \(m_0\ge p_-\delta_-/2\). Indeed \(1/a_A<U^4\), and \(c=\xi_{\rm path}=\Gamma p_-^{16}\delta_-^{16}
 \sigma_{1,-}^2/(9\cdot10^8)\) has \(1/c<10^{6357}<U^{20}\). Each comparison improves above the stated order floor.

Use \emph{Direct Prescribed-path Endgame with Live Finite Codegrees} at \(v=t+17=72,\ U\le10^{9v}\), with the explicit extension in \emph{Direct Finite P Stages at Stock T=55}. In particular the physical scales for D and E are both at least \(10^{-4v}\); use the positive forecasts and normalized finite hierarchy of that note and not the earlier deterministic maximum inflation. The live-set order \(10^{38t+502}=10^{2592}\) and G requirement \(10^{400t+2764}=10^{24764}\) fit this bound.

\subsubsection{4. Maximum}\label{src-local:Lower20:maximum}

\FitDisplay{
 \begin{array}{l|l}
 \text{aggregate core}& n\ge10^{1800}\\
 \text{S terminal}& N\ge10^{8544}\\
 \text{P through G with auxiliary}
                     & m\ge10^{400(t+17)}=10^{28800}\\
 \text{common exposure and ordinary matching}
                     & N\ge U^{105}=10^{35175}.
 \end{array}
} Since \(N=2n+1\) and \(m=2n\), \CalRef{20} pays all four rows. These are sufficient orders. \(\square\)


\subsection{Normalized stopping calibration}\label{src:Lower19}
For the \hyperref[src:Lower15]{full family}, it suffices that \FitDisplay{
                       \boxed{n\ge10^{66\,300}} .
} Use \CalRef{18} with the following changes. The physical order is still \(N=2n+1\), the active order \(m=2n\); all full quotas are computed before projecting. In particular the older order floors are not simultaneous requirements with their replacements below.

\subsubsection{1. Branch selection and calibration}\label{src-local:Lower19:branch-selection-and-calibration}

Use \emph{Four-owner Regular Tiles at Larger Size Width} with \emph{Exact C Finishing with Fewer Selected Leaves and an Exact Row Total}. At \(n\ge10^{1800}\) the aggregate core allowance is now \(\Gamma_C=10^{-82}/512\). The other cases have stock at least \(\Gamma_C/162>10^{-87}\), so take \(\theta=10^{-87}\). Use \FitDisplay{
          t=87,\quad u=5t+75=510,\qquad U=10^u,\quad X=10^{92}.
} Keep \(K=\lceil100U^{10}\rceil,\ \eta=b=U^{-5},\
\zeta=10^4\eta,\ e=\eta/1000,\ \nu=U^{-11}\). Keep the P-only pin inflation \(1+\eta'\), \(\eta'=U^{-7}\); in S it is still \(1+\eta\). With \(\kappa_P=10^{-88}\) or \(\kappa_S=10^{-89}/4\), we have \(100\log U<h=200/\kappa\le X<U^{1/5}\) and \(\log h>100\). Use the common parameters \FitDisplay{
 \xi_{\rm bulk}=U^{-46},\quad T=\xi_{\rm bulk}N/\log N,\qquad
 \omega=U^{-20},\quad \tau_{\rm TM}=U^{-30},\quad N\ge U^{130}.
}

\subsubsection{2. Geometry and matching}\label{src-local:Lower19:geometry-and-matching}

Use \emph{Normalize the Stopped Coefficients and Charge Only an Attached Position} (NS) instead of the numerical hypotheses on the skeleton, scalar errors and ordinary matching in \CalRef{18}. Use \emph{\emph{Short-message Geometry at Order} Geometry at Order} (SM) for the geometry, pilot, and public comparisons. Thus the actual old skeleton has at most \(B_0=7N/(eT)\le U^{51.01}N^{.0001}\) positions per guest, and \(D=\lceil4Ke^{-2}\log N/\xi_{\rm bulk}\rceil\le U^{66.1}N^{.0001}\) still gives \(w_h\ge2N/D\), with \(B_0+2<2N/D\). The stopped exponent on the normalized tests is now \(10^{-5}U^2\log N\). For the two-position formula of the main law and all required single-position tests NS gives \FitDisplay{
 E_*'=10^{12}(U^{14}\omega+U^{23}\tau_{\rm TM})<U^{-5.9}.
} This uses the SM comparison with at most two prescribed positions. For higher-order probability upper bounds and sequential backup only the continuation-one comparison is used. The all-pair entered bound is now \(U^{-32.1}/\log N\); the light bound is unchanged. This retains the estimates of \emph{Sequential Backup of the Missed Atoms} including the four-vacancy tests, missed mass \(\nu\), actual new-position charge \(2U^{-6}\), and \(\Pi\le U^6\) for joint endpoint proposals. Matching uses the cap and assignment hypotheses only after the pressure checks, not as inputs to the fractional law.

For clarity take \FitDisplay{
 V=U^{51.85}N^{.0003},\quad A=U^{35.4}N^{.0003},
 \qquad W=U^{31}D N^{.001}.
} Here \(V^2/N\le U^{-26.222}\), \(W/N\le U^{-32.757}\). Hence \((4W+10V^2)/N<U^{-26}\) and \(10^5U^{12}(V^2+W)/N<U^{-14}\). Use the former for the sparse cost of the physical \textbf{upper} comparison and the latter for both integrated deficits (R) in \emph{Relative Neighborhood Costs for the Initial Path Graph}. The exceptional normalization costs at most \(100U^4 V^2/N<a_A\) in P. Also \(B_0/N,1/T,10V/N\) and the excluded fraction bounded by \([100(V+1)^2+8N/T+4W]/N\) are below \(U^{-15}\). These uses do not estimate the omitted winning mass by the number of affected winners: apply SM §3, including its separate \(AD/N\) test. Do not substitute \(D^2/N\) for actual count bounds. The larger relation still affects only the designated normal and shadow colors, not the protected raw masks or backup.

\subsubsection{3. Terminal costs}\label{src-local:Lower19:terminal-costs}

\textbf{S.} Take \(\delta_S=10^{-89},\ \chi=10^{-92},\
\epsilon_S=10^{-738}\). The actual surviving-set estimate of \emph{Relative Path Accuracy from Matched Spokes} (MS) §5 has \(10^{14}X^2U^3\zeta=10^{-818}\), \(X^5\le U^2\). This error, \(E_*'\), the sparse losses in §2 and \(2\zeta+8UX^3\eta+2\nu+2U^{-6}\) fit together within \(\epsilon_S/1000\). Thus the same S transfer applies with the actual removed colors. The independent terminal size floor of \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §1 is \(10^{144t+624}=10^{13152}\); its degree, witness and rounding comparisons only need \(\delta_S\le10^{-3}\) and that floor.

\textbf{P.} Keep the rounded quotas at the following upper endpoints and use their halves as lower bounds, with \(D_{\rm path}=8\). The reciprocal exponents, including the MS precision, are \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&91&185&190&519&1050&1076&1116&1102&1070&1686 .
\end{array}
} In particular \(d=\lambda_-\sigma_{0,-}=10^{-375}/4,\
\gamma_F=10^{-40}d,\ p_-=7\lambda_-^2=1.75\cdot10^{-370}\), \(p_-\delta_->10^{-462}>U^{-1}\), \(X^4\le Y=100/p_-<10^{372}\). Use MS at \(b_0=10^{-1503}\).

\begin{itemize}
\tightlist
\item
  In the lower comparison MS (5) contributes \(<10^{-1517}\); adding \(E_*'\) and \(X(a_A+2/N)\) still fits \(b_0\), with

  \begin{enumerate}
  \def\labelenumi{(\Alph{enumi})}
  \setcounter{enumi}{17}
  \tightlist
  \item
    separate. MS (6) costs \(<10^{-1792}\), so even after scalar, matching and repair errors it fits \(a_A/1000\).
  \end{enumerate}
\item
  For designated endpoints the absolute bound \(100U^{-5}=10^{-2548}<\Gamma\sigma_{1,-}^2\delta_-^2/100\) pays the marked tests directly. No old cubic comparison is used.
\item
  For mixed tests in MS (7), \(10^5X^3\zeta=10^{-2265}<\Gamma p_-^3/10^8\) and \(10U^{-15}+2\nu+2U^{-6}<\Gamma p_-^4/10^8\). On the upper side \(120\eta'+16(\nu+4U^{-8})<\Gamma p_-^4/10^5\) and \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\). These comparisons use MS's extra raw spoke on the lower side, and the pre-repair vacancy products on the upper side.
\item
  For the other A entry tests, \(12a_A/\delta_-<\Gamma/10^5\), \(\Gamma<\beta/10^4\) with \(\beta=p_-\delta_-/100\), and \FitDisplay{
    a_A<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
        \Gamma\delta_-^2/[10^5(D_{\rm path}+1)],
        \delta_-^2p_-/10^5,\Gamma p_-\lambda_-/10^5\}.
  } Preserve the separate parity and first-test comparisons of \CalRef{18}.
\end{itemize}

Thus use \emph{The Prescribed Paths with Stock at the Larger P Stocks} §§1--3, as in \CalRef{18} increasing the displayed \(a_A\) to the MS value. The stocks are in its range \(60\le t\le96\) and that of MS; this is an explicit recalibration, not an extrapolation of a previous \(t\ge96\) size bound. We have \(1/a_A<U^4\) and \(c=\xi_{\rm path}=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/
(9\cdot10^8)\), so \(1/c<10^{9557}<U^{19}\). Also \(U\le10^{10(t+17)}\). For (DE) of \emph{Direct Finite Path Requirements, Without the Envelope}, use SM §3: \(P_0,P_1\le4V,\ H\le800V^2,\ E_{\rm erase}\le V,\ R_q\le4V\). Indeed \(4V+8V/\delta_-<N^{.7}\), \(805V^2<p_-\delta_-N/1000,\ p_-\delta_-N/(10^5 V)>N^{.5}\), \(400V<cN/\log N\), and \((16V+2)/(\delta_-Nm_0^2)<\beta^2\) with \(m_0\ge p_-\delta_-/2\). All comparisons have increasing slack above \(N=U^{130}\). The live-set requirement \(10^{3808}\) fits the direct A--F size floor. For G use \emph{A Smaller G Base Without Changing Its Matching} with \(s=\sqrt d=10^{-187.5}/2\); it lowers the host-size condition, not the order of the input tests or the matching precision.

\subsubsection{4. Maximum}\label{src-local:Lower19:maximum}

\FitDisplay{
 \begin{array}{l|l}
   \text{aggregate core}& n\ge10^{1800}\\
   \text{S terminal}& N\ge10^{13152}\\
   \text{P through F with auxiliary}
                      & m\ge10^{600(t+17)}=10^{62400}\\
   \text{G}& N\ge10^{636t+4393}=10^{59725}\\
   \text{common exposure and ordinary matching}
                      & N\ge U^{130}=10^{66300}.
 \end{array}
} Since \(m=2n\) and \(N=2n+1\), \CalRef{19} pays every row. These are sufficient bounds. \(\square\)


\subsection{\emph{Sequential Backup of the Missed Atoms} calibration}\label{src:Lower18}
For the full \hyperref[src:Lower15]{guest family}, a sufficient order is \FitDisplay{
                        \boxed{n\ge10^{86\,025}}.
} Use \CalRef{17} with the replacements below. In particular its superseded size tests are not additional hypotheses. We use \(N=2n+1\) and \(m=2n\), retaining actual \(N\)-based quotas and the established active-label projection.

\subsubsection{1. Inputs and common parameters}\label{src-local:Lower18:inputs-and-common-parameters}

Keep the small-core argument in \CalRef{17} §1. The aggregate-core construction at \(n\ge10^{1800}\) supplies that branch up to \(\Gamma_C=10^{-90}/512\), and \(\Gamma_C/162>10^{-95}\) suffices for the other branches with \(\theta=10^{-96}\). Use \(t=96\) but now take \(u=5t+75=555\), \(U=10^u,\ X=10^{101}\). The new set of scales is \FitDisplay{
\begin{gathered}
 K=\lceil100U^{10}\rceil,\quad \eta=b=U^{-5},\
 \zeta=10^4\eta,\quad e=\eta/1000,\quad
 \xi_{\rm bulk}=U^{-60},\quad T=\xi_{\rm bulk}N/\log N,\\
 \omega=U^{-20},\qquad \tau_{\rm TM}=U^{-35},\quad
 \nu_{\rm bulk}=U^{-11}.
\end{gathered}
} For either \(\kappa=\delta_S/4\) in S or \(\kappa=10^{-97}\) in P, \(100\log U<h=200/\kappa\le X<U^{1/5}\) and \(\log h>100\). All geometric, ordinary-matching and structural hypotheses below are imposed at \(N\ge U^{155}\).

Use \emph{Shorter Exit and Scalar Estimates} (SEst) with the \emph{side-exit} test in P. In particular the old skeleton size bound is \(B_0=7N/(eT)\le U^{65.01}N^{.0001}\). The reciprocal pin bound \(D=\lceil4K e^{-2}\log N/\xi_{\rm bulk}\rceil
\le U^{80.1}N^{.0001}\) still gives \(w_h\ge 2N/D\), using \(B_0+2<2N/D\) instead of the old \(60KD+2\) comparison. The stopped exponent now uses \(10^{-5}U^4\log N\). Charge scalar errors using \FitDisplay{
 E_* =10^{12}(U^{14}\omega+U^{28}\tau_{\rm TM})<U^{-5.9},
} not the obsolete \(10^6U^{19}\omega\), preserving structural costs and geometric suppression deficits separately.

\subsubsection{2. Physical and guest resources}\label{src-local:Lower18:physical-and-guest-resources}

Replace the size-dependent exposure by \emph{Charge Erased Winners by Weight Rather Than the Largest Possible Weight} (WE). Use \FitDisplay{
            V=U^{65.85}N^{.0003},\qquad W=U^{31}D N^{.001}.
} In particular \(V^2/N\le U^{-23.207}\), \(W/N\le U^{-43.7295}\), so \((4W+10V^2)/N<U^{-23}\). In counting actual hub, guest and host incidences use \(V\), not \(D\). One cannot assume \(D^2/N\) is small here. The small relation controls all geometric exclusions; the extra exclusions of size \(W\) affect the specified normal and shadow colors only, not the immutable masks or pin entries.

In \emph{Relative Neighborhood Costs for the Initial Path Graph} (RN) §1 discard \(Z\times Z\), pairs sharing a hub guest and the changed physical resources \textbf{for the upper estimate only}, costing at most \(10V^2+4W\) partners per host. This need not be the full set suppressed at exposure. The exceptional-law normalization error there uses \(100U^4V^2/N<a_A\), since the exceptional target set and affected guest counts have the bounds of WE. For RN §2 the supplementary row deficits of the normal-color estimates in WE are bounded in either order by \(10^5 U^{12}(V^2+W)<U^{-10}N\). This supplies (R). It does not deduct a fixed percentage pointwise from every pressure. Geometric omissions outside (R) use the scalar and deterministic estimates of WE and SEst.

In P change the \textbf{pin inflation only} to \(1+\eta'\) with \(\eta'=U^{-7}\), as in \emph{Relative Path Accuracy from Matched Spokes} (MS). This decreases the pilot means and does not change the relative estimates of WE: each normalization now uses this same deterministic factor, which remains between 1 and 2. In particular \(\omega<\eta'/2\). Structural bounds use \(\eta\), not \(\eta'\). In S keep \(1+\eta\).

Use \emph{Sequential Backup of the Missed Atoms} (SB) in both branches; it replaces the earlier ordinary matching thresholds and the numerical part of RN §3. The entered-trial estimates now require only \(N\ge U^{125}\) and \(\xi_{\rm bulk}\le U^{-53}\). All initial hypotheses on assignment probabilities, attachments, resource degrees and ordinary tests are as in \CalRef{17} with the current estimates; the matching is applied after those checks. The conditional proposal cap remains \(\Pi=U^6\), including the sequentially repaired atoms. Count \(\nu_{\rm bulk}\) for the missed mass tests, \(2U^{-6}\) for actual new-position charges and \(\nu_{\rm bulk}+2U^{-6}\) for backup incidences. In particular \(10b\) still pays the total matching and repair costs.

\subsubsection{3. Terminal branches}\label{src-local:Lower18:terminal-branches}

\textbf{S.} Use \CalRef{17} §3 at \(\delta_S=10^{-98},\ \chi=10^{-101},\ \epsilon_S=10^{-810}\). Use the \emph{Mutable Protection for Distinct-parent Leaves} construction at the new scales by MS §5. The structural comparison \(10^{14}X^2U^3\zeta=10^{-890}\) and \(E_*\) together fit \(\epsilon_S/1000\). This uses \(X^5\le U^2\), not the old tenth-power condition. The sparse losses of §2 and \(2\zeta+8UX^3\eta+2\nu_{\rm bulk}+2U^{-6}\) together fit another \(\epsilon_S/1000\) per host in normalized units. Thus we still use the actual surviving subset, not the original offered colors. \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §1 therefore gives the same transfer at \(N\ge10^{14448}\).

\textbf{P.} Retain the exact rounded stocks of \CalRef{17} §4 including the same half-endpoint lower bounds, and \(D_{\rm path}=8\). The following reciprocal decimal exponents include the new \(a_A\): \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&100&203&208&564&1140&1166&1206&1192&1160&1830.
\end{array}
} Use \(d=10^{-411}/4,\ \gamma_F=10^{-40}d,\ p_-=7\lambda_-^2
=1.75\cdot10^{-406},\ p_-\delta_->10^{-507}>U^{-1}\), \(Y=100/p_-<10^{408}\). Use MS at \(b_0=10^{-1629}\) in place of the former structural comparisons in the pressure and mixed common-neighbor estimates. Its preliminary geometric costs fit: \(B_0/N,\ 1/T,\ 10V/N\) and the fraction of geometric or saturated-partner exclusions at a step are all below \(U^{-15}\) by §2, using \(100(V+1)^2+8N/T\) for the small-ball and saturated-partner count, and \(W/N<U^{-43}\) for any additional normal-color omissions. The last figure does not bound removed winning mass by cardinality; it is the separate weighted comparison of WE that handles that mass.

For clarity, these are the actual error comparisons in the new order:

\begin{itemize}
\tightlist
\item
  MS (5) costs \(<10^{-1643}\); even adding \(E_*\) and \(X(a_A+2/N)\) leaves room in \(b_0\), with (R) paid separately. MS (6) costs \(<10^{-1945}\), hence fits inside \(a_A/1000\) also after the scalar and rounding comparisons.
\item
  No designated endpoint is first or special, and its last transition is uniform. The marked estimate of MS §4 is \(100U^{-5}=10^{-2773}<\Gamma\sigma_{1,-}^2\delta_-^2/100\), applied directly, not via the obsolete cubic comparison.
\item
  For mixed tests, use both estimates in MS (7). The coefficient \(10^5X^3\zeta=10^{-2463}<\Gamma p_-^3/10^8\) pays the first part after factoring out the extra raw spoke when there are two or more physical labels. The remaining cost \(10U^{-15}+2\nu_{\rm bulk}+2U^{-6}<\Gamma p_-^4/10^8\). For the upper test use \(120\eta'+16(\nu_{\rm bulk}+4U^{-8})<\Gamma p_-^4/10^5\). This uses the vacancy products \textbf{before} repair, not independence of final vacancies. In particular the former \(120\eta\) error would not suffice.
\item
  Keep \emph{The Parity Argument Does Not Require}, since \(a_A<\delta_-^2p_-/10^5,\ \Gamma<\beta/10^4\), \(\beta=p_-\delta_-/100\); also \(a_A<\Gamma p_-\lambda_-/10^5\) and \(12a_A/\delta_-<\Gamma/10^5\). These retain the marked rows \(J_0,J_2\) and column \(J_1\). The \(4a_A N\) physical comparison is used only for the tests that permit that cost, not for test 1.
\end{itemize}

For the finite requirements use \emph{The Prescribed Paths with Stock at the Larger P Stocks} §§1--3 with the preceding A entry check. Its displayed \(a_A\) has been increased; all estimates involving \(a_A\) from above are checked by MS and the preceding inequalities, and \(a_A<\min(\kappa_P/100,\theta/10^4,
\lambda_-^2,\Gamma\delta_-^2/[10^5(D_{\rm path}+1)])\). The lower bounds on \(a_A\) only improve. The effective \(c=\xi_{\rm path}=\Gamma b_*/(9\cdot10^8)\) is unchanged, where \(b_*=p_-^{16}\delta_-^{16}\sigma_{1,-}^2\). Hence \(1/c<10^{10457}<U^{19}\), \(1/a_A<U^4\), \(\Pi=U^6\), \(U\le10^{10(t+17)}\). Do not reimpose the \(B_*^{20}\) envelope.

The separate (DE) of \emph{Direct Finite Path Requirements, Without the Envelope} holds with \FitDisplay{
 P_0,P_1\le4V,\quad H\le800V^2,\quad E_{\rm erase}\le V,\quad R_q\le4V.
} Indeed \(R_q\) here counts raw mask exclusions only, not normal colors on the extra relation. Also \(4V+8V/\delta_-<N^{.7}\), \(805V^2<p_-\delta_-N/1000\), \(p_-\delta_-N/(10^5V)>N^{.5}\), and \(400V<cN/\log N\). With \(m_0\ge p_-\delta_-/2\), \((16V+2)/(\delta_-Nm_0^2)<\beta^2\). These all hold at \(N=U^{155}\), with increasing slack thereafter.

\subsubsection{4. Maximum}\label{src-local:Lower18:maximum}

\FitDisplay{
\begin{array}{l|l}
 \text{aggregate core}& n\ge10^{1800}\\
 \text{S terminal}& N\ge10^{14448}\\
 \text{P through F with auxiliary}&m\ge10^{600(t+17)}=10^{67800}\\
 \text{G}&N\ge10^{740t+5110}=10^{76150}\\
 \text{ordinary matching}&N\ge U^{125}=10^{69375}\\
 \text{exposure}&N\ge U^{155}=10^{86025}.
\end{array}
} In particular \CalRef{18} pays every row for \(N=2n+1,\ m=2n\). These are sufficient, not necessary, order estimates. \(\square\)


\subsection{Mixed-vacancy calibration}\label{src:Lower17}
For the same full \hyperref[src:Lower15]{guest family} a sufficient order is \FitDisplay{
                        \boxed{n\ge10^{141\,960}}.
} Use the argument of \CalRef{16}, replacing the parameters and the estimates below. In particular the geometric, matching, and path-stage order bounds they replace are not additional hypotheses. Write \(N=2n+1\) and \(m=2n\), using actual \(N\)-based quotas and the active \(m\) only as in the prior path handoff.

\subsubsection{1. Before padding}\label{src-local:Lower17:before-padding}

Use \emph{Denser Primary Masks on Regular Blocks} and \emph{Shorter C Stock at the Enlarged Far-donor Scale} with \FitDisplay{
 (\eta_C,\delta_C,\beta_C,\gamma_C)
       =(10^{-4},5\cdot10^{-8},10^{-20},10^{-45}),\qquad n\ge10^{1800}.
} The former supplies the latter's regular-block interface: width at most \(10^{-9}n\), fewer than \(1.41\cdot10^{-9}n\) exceptions, full internal coverage, host and guest errors at most \(\delta_C t_i\) and an untouched \(\lfloor.65t_i\rfloor\)-regular reserve at actual block mean \(t_i\). Apply the \emph{near-safe} adjustments with the overrides in \emph{Shorter C Stock at the Enlarged Far-donor Scale}. With \(\epsilon_C=\gamma_C/128\), we obtain \(\Gamma_C=10^{-90}/512\) at the small-core gate. Since \(\Gamma_C/162=10^{-90}/82944>10^{-95}\), the other side of the \emph{stock split} supplies S or P with at least \(\theta nN\), where we deliberately take \FitDisplay{
       \theta=10^{-96},\quad t=96,\quad u=6t+100=676,\quad
                      U=10^{676},\quad X=10^{101}.
} This avoids extending any lemma below its stated lower stock index.

\subsubsection{2. Exposure and ordinary matching}\label{src-local:Lower17:exposure-and-ordinary-matching}

Take \(K=\lceil100U^{10}\rceil,\ \eta=b=U^{-5},\ \zeta=10^4\eta\), \(\omega=U^{-26},\ e=\eta/1000,\ x=73,\ \xi_{\rm bulk}=U^{-73}\) and \(T=\xi_{\rm bulk}N/\log N\). Both branches satisfy \(100\log U<h=200/\kappa_{\rm branch}\le X\le U^{1/6}\) and \(\log h>100\). Use \emph{Floor for the Actual Matching and Exposure Estimates} for the scalar and ordinary matching estimates and \emph{Charge Actual Atom Mass at Paired Exits} §§1--2 with the additional \emph{side test} in P. Thus the old skeleton size is at most \(B_0=7N/(eT)\) and the mass estimates still use \(10T\) at a nonhub. The separate preconditions \(60KD+2<2N/D\) and \(e^2T>4K^2\) hold at the order below, with \(D=\lceil 4K e^{-2}\log N/\xi_{\rm bulk}\rceil\); both inequalities on \(\xi_{\rm bulk}\) from \CalRef{16} still hold.

Replace the exposure parameters including the pilot and the large-order part of \emph{Floor for the Actual Matching and Exposure Estimates} by \emph{Separate Geometric Exclusions from Normal-color Exclusions} at \(N\ge U^{210}\), with \FitDisplay{
   D\le U^{93.1}N^{.0001},\quad V=U^{78.75}N^{.0003},
                          \qquad W=U^{37}D N^{.001}.
} Only the smaller relation is used as a distance exclusion. The other one suppresses certain \textbf{normal and shadow colors}, not individual raw protections, pins, backup colors or whole geometric neighborhoods. In the overloaded case the stronger initial bound on excluded hosts needed for the kernel is used only in the maximizing prefix, where the extra cap is inactive. Its bound of \(\omega\) is below the squared branch margin divided by 100. In the underloaded case the formulas of \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} (1) use \(t_*\le1\) directly, with no low-host exceptional class.

Here \(D^2/N\le U^{186.2}N^{-.9998}<U^{-23}\), \(V^2/N\le U^{-52.374}\) and \(W/N\le U^{-79.669}\). Thus \((4W+10V^2)/N<U^{-50}\), in place of all older sparse allowances in the branch spending estimates. For the P normal-pressure calculation use the signed \textbf{row} version (R) of \emph{Relative Neighborhood Costs for the Initial Path Graph}. The extra omissions on free-pin products are exactly those in \emph{Separate Geometric Exclusions from Normal-color Exclusions} §5: its two orientations cost in total at most \(10^5U^{12}(V^2+W)<U^{-30}N\) per row before the harmless fixed multiplicities. For example the lost incoming mass at a fixed slot sums over the other host by its guest total, and in the opposite order by the one-host pin bound. Normal tags at the tested edge require the larger separation; products without a pin retain the ordinary omissions budget. This supplies (R), not a pointwise estimate inferred from a row average.

Use \emph{Pair Moments Instead of the Maximum Mark Size} for the ordinary matching at \(N\ge U^{165}\); in P include the products in \emph{Relative Neighborhood Costs for the Initial Path Graph} §3. Keep \(\nu=U^{-21}\), the actual backup charges and the simultaneous proposal bound \(\Pi=U^6\). The additional products concern only the vacancies of at most four physical tokens, not independent behavior of entire assignments.

\subsubsection{3. S, distinct-parent terminal leaves}\label{src-local:Lower17:s-distinct-parent-terminal-leaves}

Use \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §1 with \(\delta_S=10^{-98},\ \kappa_S=\delta_S/4,\ \chi=10^{-101}\), \(\epsilon_S=10^{-810}\). Now \(200/U>\epsilon_S\). Use \emph{Mutable Protection for Distinct-parent Leaves}, not the former offered-color allowance: direct, secondary and backup colors are offered \textbf{within} the protected physical pairs. Count only the actual loss of incident terminal pairs. The three ordinary comparisons use \emph{Separate Geometric Exclusions from Normal-color Exclusions} in place of its former \(N\ge U^{260}\) exposure; no other part of \emph{Mutable Protection for Distinct-parent Leaves} uses that order. Its bulk cost is \(10^{14}X^2U^3\zeta=10^{-1132}<\epsilon_S/1000\); the per-host surviving-color loss is also below \(\epsilon_S N/1000\). Consequently the witnesses use a genuine surviving subset \(R^0\subseteq R\). Use the degree-weighted column repair of \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} and the separate rank-three S terminal bound \(N\ge 10^{144t+624}=10^{14448}\).

\subsubsection{4. P, the bare paths}\label{src-local:Lower17:p-the-bare-paths}

Take \(\kappa_P=10^{-97}\), use the original rounded upper intervals and lower endpoints equal to half the upper endpoints. Take the following reciprocal decimal exponents: \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&100&203&208&564&1140&1166&1206&1192&1160&2088.
\end{array}
} This is \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §2 with its correction stock, but with \(a_A=10^{-18t-360}\). Keep \(d=10^{-411}/4,\ \gamma_F=10^{-40}d\), \(p_-=7\lambda_-^2=1.75\cdot10^{-406}\), \(p_-\delta_->10^{-507}>U^{-1}\), \(Y=100/p_-<10^{408}\). The \emph{live-set} ratios are unchanged, including the uniform draw among eligible guests. Its order exponent is below \(38t+502=4150\).

The side-exit pressure and marked-test errors are respectively \FitDisplay{
  10^{14}X^3Y^2\zeta<10^{-2243}<a_A/1000,\qquad
  10^{11}X^4Y\zeta<10^{-2553}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
} The second estimate pays the marked tests \textbf{directly}. Neither the superseded \(2a_A/U^2\le a_A^3/20000\) comparison nor the old absolute test-1 loss against the smallest common-neighbor target is used. Apply \emph{Relative Neighborhood Costs for the Initial Path Graph} §§1--5: the unilateral raw loss is below \(10^{-3062}N\) per host, and the unspent extras are paid on products by (R) with \(b_0=10^{-1836}\). Thus the relative test 1 holds even on mixed tuples of four labels. Apply \emph{The Parity Argument Does Not Require}: \(a_A<\delta_-^2p_-/10^5\), \(\Gamma\le\beta/10^4\) for \(\beta=p_-\delta_-/100\). Test 3 still uses the full absolute \(8a_A N\) cost on the two retained groups \(J_0,J_2\); test 4 retains \(J_1\).

Use \emph{Direct Finite Path Requirements, Without the Envelope} for the remaining path and auxiliary size requirements, \textbf{not} \(B_*^{20}\). The ratio and support checks of \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} and \emph{Preserve the Live Free Sets While Correcting the Discrepancy} remain valid: only \(a_A\) increased since that stock table, without changing \(b_*,\Gamma\) or the effective choice \(c=\xi_{\rm path}=\Gamma b_*/[10^8(D_{\rm path}+1)]\) for \(D_{\rm path}=8\) and \(b_*=p_-^{16}\delta_-^{16}\sigma_{1,-}^2\). In particular \(1/c<10^{10457}<U^{16}\), \(1/a_A<U^4\), and \(U\le10^{10(t+17)}\). The direct order-four support estimates are monotone in the larger groups and tolerances, with the same paths and the unchanged integer quotas per actual stock. Use the marked and parity overrides just established, keeping \(4a_A N\) for the tests that still use the full physical replacement estimate.

For (DE) there use \(P_0,P_1\le4V,\ E_{\rm erase}\le V,\ H\le800V^2\), \(R_q\le4W\), as in \emph{Separate Geometric Exclusions from Normal-color Exclusions} §6 including two leaves per moved parent. Indeed \(4W+8W/\delta_-<N^{.7}\) since \(W\le U^{130.1}N^{.0011}\); \(805V^2<p_-\delta_-N/1000\), and \(p_-\delta_- N/(10^5 V)>N^{.5}\). Also \(400V<cN/\log N\), and with \(m_0=d_A\delta/2\ge p_-\delta_-/2\) one has \((16V+2)/(\delta_-Nm_0^2)<\beta^2\). All these comparisons already hold at \(N=U^{210}\) and improve thereafter. The remaining A--G requirements including simultaneous proposal multiplicity thus use \(m\ge10^{800(t+17)}=10^{90400}\).

\subsubsection{5. Maximum}\label{src-local:Lower17:maximum}

\FitDisplay{
\begin{array}{l|l}
\text{aggregate core}&n\ge10^{1800}\\
\text{S terminal}&N\ge10^{14448}\\
\text{A--G with auxiliary and live-set checks}&m\ge10^{90400}\\
\text{ordinary matching}&N\ge U^{165}=10^{111540}\\
\text{tiered exposure}&N\ge U^{210}=10^{141960}.
\end{array}
} All demands hold at \CalRef{17} and for every larger \(n\), since \(m=2n\) and \(N=2n+1\). These are sufficient estimates, not lower bounds on the size of a possible exception. \(\square\)


\subsection{Effective exit-mass calibration}\label{src:Lower16}
For the full \hyperref[src:Lower15]{input of \CalRef{15}}, a sufficient order is \FitDisplay{
                       \boxed{n\ge10^{286\,000}} .
} Here \(N=2n+1,\ m=2n\). Use \CalRef{15a} argument with the following substitutions. The earlier order comparisons are replaced, not added back.

\subsubsection{1. Entire family, before padding}\label{src-local:Lower16:entire-family-before-padding}

Use \emph{Fallback Masks and Balanced Charges on the Regular Blocks} and \emph{Larger Block Widths with a Separated High-vertex Charge} at \FitDisplay{
 n\ge10^{1800},\qquad
 (\eta_C,\delta_C,\beta_C,\gamma_C)=(10^{-7},10^{-11},10^{-29},10^{-60}).
} The first gives exactly the regular blocks required by the second: width at most \(10^{-13}n\), at most \(2\cdot10^{-14}n\) exceptions, all core placements and internal edges handled inside the block, guest and host errors at most \(\delta_C t_i\), and an untouched \(\lfloor.65t_i\rfloor\)-regular reserve. With \(\epsilon_C=\gamma_C/128\), the C threshold is \(\Gamma_C n^2,\ \Gamma_C=10^{-120}/512\). Outside that case the \emph{stock inequality} gives an S or P stock of at least \(\theta nN\) since \(\theta=10^{-125}<\Gamma_C/162\).

\subsubsection{2. Simultaneous S and P choices}\label{src-local:Lower16:simultaneous-s-and-p-choices}

Use \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} and \emph{Preserve the Live Free Sets While Correcting the Discrepancy} with \(t=125,\ u=1100,\ U=10^u,\ X=10^{130}\). In S take \(\delta_S=10^{-127},\ \kappa_S=\delta_S/4,\ \chi=\delta_S/1000,\ \epsilon_S=10^{-1042},\ a_S=200/U\). Use the degree-weighted entry repair bound in \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §1. In P take \(\kappa=10^{-126}\); the reciprocal log table with the same original-\(N\) rounding and half-endpoint convention as \CalRef{15} is \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&129&261&266&709&1430&1456&1496&1482&1450&3598 .
\end{array}
} In particular \(d=\lambda_-\sigma_{0,-}=10^{-527}/4,\ p_-=7\lambda_-^2,\ \gamma_F=10^{-40}d,\ Y=100/p_-<10^{524},\ p_-\delta_->10^{-652}>U^{-1}\). The larger correction stock uses uniform eligible-guest sampling and the live-set stops in \emph{Preserve the Live Free Sets While Correcting the Discrepancy}; its extra size exponent is below \(38t+502=5252\).

Keep \(K=\lceil100U^{10}\rceil,\ b=\eta=U^{-5},\ \zeta=10^4\eta,\ \omega=U^{-26}\), and use \FitDisplay{
             x=73,\quad \xi_{\rm bulk}=U^{-73},\quad
               T=\xi_{\rm bulk} N/\log N,\qquad N\ge U^{260}.
} Each branch has \(100\log U<h=200/\kappa_{\rm branch}\le X\le U^{1/8}\) and hence the merge and outlier estimates in \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} §3.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exposure.} Apply \emph{Charge Actual Atom Mass at Paired Exits} with effective branch mass in all three thresholds and \(e=\eta/1000\). The basic masses at a nonhub cost at most \(10T\), not \(10KT\); the scaled all-guest tests are separate. Thus \(\xi_{\rm bulk}\le\omega^2/(200U^{20})\) is enough, and \(\xi_{\rm bulk}\le1/[200(K+1)^4U^{12}]\) still holds. The demand \(2x+114=260\) gives \FitDisplay{
   U^{93}\le D\le U^{93.1} N^{.0001},\qquad W=U^{37}D N^{.0001},\qquad H=100DW.
  } In particular \(U^{73.4}D^2N^{.0001}/N\le U^{259.6}N^{-.9997}<N^{-.0008}\) and \(U^{147}D/N\le U^{240.1}N^{-.9999}<N^{-.02}\). Use \(4W/N<U^{-129}\), replacing \(U^{-149}\) in the raw spending comparison.
\item
  \textbf{Ordinary matching.} \emph{Pair Moments Instead of the Maximum Mark Size} covers this same \(\xi_{\rm bulk}\) already at \(N\ge U^{165}\). Its two variance estimates use the conditional probability of sharing a mark, not a bound treating every pair of tokens in a mark as coincident. The \(10bN\) allowance, actual-mass backup and \(\Pi=U^6\) remain valid. This does not change any of the separate terminal matchings.
\item
  \textbf{Precision.} The S charge is \(10^{13}X^7U^3\zeta=10^{-1273}<a_S/1000\). The P charges are \FitDisplay{
   10^{14}X^2Y^3\zeta<10^{-3650}<a_A/1000,\qquad
   10^{11}X^4Y\zeta<10^{-4441}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
  } The second is also below \(a_A\) and pays both marked comparisons \textbf{directly} as in \CalRef{15} §3. The cubic comparison is not used. In the raw graph spending test \(4W/N+2\zeta+8YX^3\eta+2\nu+2U^{-6}<a_A/100\), since the last four terms total less than \(10^3X^2Y^3\zeta\) and \(\nu=U^{-21}\).
\end{enumerate}

\subsubsection{3. Rejoin and maximum}\label{src-local:Lower16:rejoin-and-maximum}

Use the separate rank-three S terminal. The nonbulk path and auxiliary bounds of \emph{Balanced S and P Scales: Charge the Live Degree, Not the Host Count} apply with no further improvement: \(1/c<10^{13357}<U^{13}\) and \(B_*^{20}\le U^{260}\). The full list is \FitDisplay{
\begin{array}{l|l}
 \text{aggregate core}& n\ge10^{1800}\\
 \text{S terminal}& N\ge10^{18624}\\
 \text{A--F including the additional live-set size}&m\ge10^{215840}\\
 \text{G}& N\ge10^{105222}\\
 \text{proposal and auxiliary}&N\ge U^{260}\\
 \text{ordinary matching}&N\ge U^{165}\\
 \text{exposure}&N\ge U^{260}.
\end{array}
} Here \(144t+624=18624,\ 1520(t+17)=215840,\ 741(t+17)=105222\). All demands hold at \CalRef{16} and thereafter, for \(m=2n,\ N=2n+1\). The auxiliary and physical-host comparisons are sufficient bounds, not optimality claims. \(\square\)


\subsection{Enlarged witness-stock corollary}\label{src:Lower15a}
For the same inputs as \CalRef{15}, the simultaneous sufficient range improves to \FitDisplay{
                       \boxed{n\ge10^{486\,000}}.
} Use the \emph{weighted reach argument} for regular blocks and the \emph{split far-donor pools} downstream. The two interfaces agree on \FitDisplay{
 (\eta_C,\delta_C,\beta_C,\gamma_C,\rho_C)
    =(10^{-8},10^{-12},10^{-33},10^{-76},10^{-21}),\qquad n\ge10^{1800}.
} Keep width \(10^{-15}n\), the regular reserve and all other block outputs of \CalRef{15} §1, allowing \(f\le 2\cdot10^{-16}n\). Thus \(\epsilon_C=\gamma_C/128\) gives \(\Gamma_C=10^{-152}/512\). Outside this C case the stock argument of \CalRef{15} §1 applies with \(\theta=10^{-157}<\Gamma_C/162\).

Invoke the variable-stock conclusion of \CalRef{15} at \(t=157,\ u=1620,\ U=10^u,\ X=10^{162}\). Explicitly, the S parameters are \(\delta_S=10^{-159}\), \(\epsilon_S=10^{-1455}\), \(a_S=200/U\), and the negative P logarithms in the same order and with the same rounding are \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&161&325&330&1480&2970&2996&3036&3022&2990&5650 .
\end{array}
} In particular \(Y<10^{652}\); the pressure and marked estimates in \CalRef{15} §3 are below \(10^{-5802}\) and \(10^{-6785}\), respectively. Again the latter pays both marked comparisons directly; the superseded cubic comparison is not used.

The decimal exponents for S, nonbulk A--F, G and the auxiliary proposal test are \(23232,264480,128934,388800\), respectively. The two ordinary bulk requirements still coincide at \(N\ge U^{300}=10^{486\,000}\). Because \(N=2n+1\) and \(m=2n\), the stated guest edge cap suffices. \(\square\)


\subsection{Weighted-exposure calibration}\label{src:Lower15}
For the \emph{packing argument}, let \(n\) be the maximum allowed number of edges per tree and \(N=2n+1,\ m=2n\). The following common order suffices for arbitrary finite input of at most \(nN\) edges: \FitDisplay{
                    \boxed{n\ge 10^{558\,000}} .
} This is a sufficient large-order condition. It does not settle the smaller orders. Use the \hyperref[src:Lower14]{\CalRef{14} argument} with the following \textbf{simultaneous substitutions}. Older size conditions for a replaced step are not imposed again.

\subsubsection{1. Stock, before padding}\label{src-local:Lower15:stock-before-padding}

Use the donor construction of \CalRef{14} with \hyperref[src:Dyadic-C]{Dyadic Blocks for Regular Guests}, \hyperref[src:Early-tail-palettes]{Leaf Palettes at Early Tails} and \hyperref[src:Compact-C]{Compact Regular-Block Estimates}, at the scales of \hyperref[src:Wide-blocks]{Baseline Regular Blocks with Wider Tiles} and \hyperref[src:Wide-donor]{Baseline Donor Palettes with Wider Blocks}. At \(n\ge10^{1800}\) the two latter estimates use \FitDisplay{
 (\eta_C,\delta_C,\beta_C,\gamma_C,\rho_C)
  =(10^{-8},10^{-12},10^{-43},10^{-88},10^{-25}),\qquad
 \epsilon_C=\gamma_C/128 .
} They agree on size width \(10^{-15}n\), exception cap \(2\cdot10^{-26}n\), own-block placement, exact internal coverage, degrees \((1\pm\delta_C)t_i\) and untouched regular reserve of degree \(\lfloor.65t_i\rfloor\). Thus C covers aggregate nonleaf excess up to \(\Gamma_C n^2,\ \Gamma_C=\gamma_C\epsilon_C/4=10^{-176}/512\). Otherwise the \emph{stock inequality} supplies more than \(\Gamma_C n^2/54\) distinct leaf parents or disjoint bare paths. Since \(N\le3n\), both remaining routes can use \(\theta=10^{-181}<\Gamma_C/162=10^{-176}/82944\). Each alternative packs the whole family.

\subsubsection{2. Large-stock scales}\label{src-local:Lower15:large-stock-scales}

Use \emph{Calibrating Both Large-stock Branches} §1 and \emph{Keeping the Incidence and Pressure Charges Separate} at \FitDisplay{
 t=181,\quad u=\max(1100,10t+50)=1860,\quad U=10^u,\quad X=10^{186}=U^{1/10}.
} * \textbf{S.} Use \(\delta_S=10^{-183},\ \kappa_S=\delta_S/4,\ \chi=\delta_S/1000,\ \epsilon_S=10^{-24}\delta_S^9=10^{-1671}\). The physical shift and terminal accuracy are \(\epsilon_S\), not the smaller \(a_S=200/U\). \hyperref[src:Separate-shadow]{Separate Shadow Slots} §6 still gives \(S\ge8\delta_S\) and the normal intensity floor \(.49\delta_S\). * \textbf{P.} Use \(\kappa=\theta/10\). Here are negative decimal logarithms. Round each of the four upper endpoints down after multiplication by the original \(N\), then divide by \(N\), using half the endpoint as a fixed lower bound. Quotas use the rounded values. \FitDisplay{
\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&185&373&378&1696&3402&3428&3468&3454&3422&6466 .
\end{array}
} Set \(d=\lambda_-\sigma_{0,-},\ \gamma_F=10^{-40}d,\ p_-=7\lambda_-^2,\ Y=100/p_-<10^{748}\). In particular \(p_-\delta_->10^{-932}>U^{-1}\). The common non-sparse costs remain bounded by \(X\).

\subsubsection{3. Two different reasons for the same power of U}\label{src-local:Lower15:two-different-reasons-for-the-same-power-of-u}

Use \(K=\lceil100U^{10}\rceil,\ b=\eta=U^{-5},\ \zeta=10^4\eta,\ \omega=U^{-26},\ x=83,\ \xi_{\rm bulk}=U^{-83},\ T=\xi_{\rm bulk}N/\log N\). Assume \(N\ge U^{300}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exposure.} Retain the paired exits, realized layers and delayed skeleton of \CalRef{14}, applying \emph{The Clipped Pilot Comparison}, \emph{Weighted Projection of the Raw Exposure} and then \emph{Short Projection Scales}. Here \(h=200/\kappa_{\rm branch}\) satisfies \(100\log U<h\le X,\ 100\le\log h\le.1\log U,\ 10^5(\log h)^3h^4\le U\). The increase in \(\omega\) costs at most \(10^6U^{19}\omega=10^6 U^{-7}<\eta/1000\) in the shadow allowance. Use the weighted overlap exclusions with \FitDisplay{
   U^{113}\le D\le U^{113.1}N^{.0001},\quad
   W=U^{37}D N^{.0001},\quad \varepsilon_*=U^{-35.5}/D,\quad H=100DW .
  } Indeed \(2x+134=300\); \(U^{73.4}D^2N^{.0001}/N\le U^{299.6}N^{-.9997}<N^{-.0008}\), \(U^{177}D/N\le U^{290.1}N^{-.9999}<N^{-.02}\), and \(4W/N<U^{-149}\). Use \(2H+400DW\) in the parity test, not a square of all changed images. Here \(D\) denotes the bulk parameter, not the path order.
\item
  \textbf{Ordinary atom matching.} Use \emph{Match the Uncovered Guest Mass, Not Just Its Number of Atoms}, \emph{Charging Exceptional Active Pairs Only at Their Common New Position} and \emph{Separate the Allowed Credit Deviation from the Proposal Rate} over \CalRef{14}'s degree credit. Put \(\nu=U^{-21},\ \lambda_{\rm match}=U^{-32},\ \beta=U^{-21.5},\ s=1-\lambda_{\rm match}(1+\beta),\ J=\lceil22\log U/\lambda_{\rm match}\rceil\). The normalized pair bound is \(U^{-78}/\log N\); each token has at most two heavy partners in any assignment containing it. The initial and entered-round estimates of these three notes use \(N\ge U^{300}\) independently of the exposure check. The deterministic restrictions \(\xi_{\rm bulk}\le\omega^2/(200KU^{20})\) and \(\xi_{\rm bulk}\le1/(200(K+1)^4 U^{12})\) follow from \(200(K+1)\le U^{11}\). Charge the actual missed guest mass, using \(2U^{-6}N\) for the repair cost within the \(10bN\) allowance. In P the prescribed endpoints of each cropped path are in distinct atoms. \emph{Count Only Proposals Whose Atom Survived} applies since \(J\lambda_{\rm match}\le120\log U+1\), so \(\Pi=U^6\); the other entries of \(B_*\) stay below \(U^{12}\) by \emph{Keeping the Incidence and Pressure Charges Separate}. Thus \(B_*^{20}\le U^{240}\).
\item
  \textbf{Precision.} In S, \(10^{13}X^7U^3\zeta<a_S/1000\) as required by \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion}. In P, \(Y^2\ge X^5\) and \FitDisplay{
   10^{14}X^2Y^3\zeta<10^{-6666}<a_A/1000,\qquad
   10^{11}X^4Y\zeta<10^{-7793}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
  } The second bound is below \(a_A\) as well. It pays the marked row and the small-group column \textbf{directly} by \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} §3 and \emph{Keeping the Incidence and Pressure Charges Separate}. This replaces the comparison \(2a_A/U^2\le a_A^3/20000\) in the earlier restricted calculation, which does not hold at these scales. The spent fraction of the raw P graph at any host is bounded by \FitDisplay{
    4W/N+2\zeta+8YX^3\eta+2\nu+2U^{-6}<a_A/100,
  } since the terms after the first total less than \(10^3X^2Y^3\zeta\). The immutable half, except for skeleton edges, remains available for real parity witnesses.
\end{enumerate}

\subsubsection{4. Rejoin}\label{src-local:Lower15:rejoin}

Use the separate rank-three terminal matching in S. Retain \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests} subject to §3 above, \emph{Carry Only the Index and Guest Tests That G Consumes} at \(l=4,\ D_{\rm path}=8\), \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement}, \hyperref[src:Crossing-F]{Crossing Corrections for Degree Balance} and \emph{Relative Inheritance in G}. In the path size ledger use \hyperref[src:Whole-paths]{Whole-Run Matching for Path Completion} and \hyperref[src:Fixed-path-reserve]{Fixed Edge and Slot Reserves for Path Repair} over \CalRef{14}, then \emph{Stage G at a Smaller Size by Local Vacancy Observations}. The fixed reserve \(10^{-12}\) belongs only to the bounded path assignments, not to §3. The G scale satisfies \(10^{-2(t+17)}<\sqrt d\le10^{-100}\).

\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Requirement & Sufficient order \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Aggregate core & \(n\ge10^{1800}\) \\
S terminal & \(N\ge10^{144t+624}=10^{26\,688}\) \\
Nonbulk A--F & \(m\ge10^{1520(t+17)}=10^{300\,960}\) \\
G & \(N\ge10^{741(t+17)}=10^{146\,718}\) \\
P proposal and auxiliary & \(N\ge U^{240}=10^{446\,400}\) \\
Ordinary matching and exposure & \(N\ge U^{300}=10^{558\,000}\) \\
\end{longtable}

Since \(N=2n+1,\ m=2n\), \CalRef{15} covers every row. More generally, for independently attained stock \(10^{-t}\), integer \(96\le t\le537\), with corresponding small-core cutoff \(n_C\), the same substitutions suffice at \(n\ge\max(n_C,10^{300u})\), \(u=\max(1100,10t+50)\). Indeed \(300(10t+50)-1520(t+17)=1480t-10840>0\), and the S and G exponents are smaller. \(\square\)


\subsection{Common-order calibration}\label{src:Lower14}
Let \(N=2n+1\). The \emph{packing argument} for arbitrary finite families of trees with at most \(n\) edges apiece and at most \(nN\) in total has sufficient range \FitDisplay{
                        \boxed{n\ge 10^{3\,474\,000}}.
} This is a sufficient bound on the \textbf{guest edge cap}, not a claim of optimality or a verification of the smaller orders. The following substitutions are made together. A later estimate below replaces the indicated earlier hypothesis; we do not take the maximum over superseded bounds.

\subsubsection{1. Split once, before padding}\label{src-local:Lower14:split-once-before-padding}

Use \hyperref[src:Donor-C]{Donor Assignment and Completion} §§1--3 with \hyperref[src:Deferred-C]{deferred leaves} §1. For \(n\ge10^{1800}\), \(c=10^{-180}/4,\ \epsilon_C=10^{-198}\) give \(\Gamma_C=c\epsilon_C=10^{-378}/4\). If the aggregate nonleaf excess is at most \(\Gamma_C n^2\), C applies. Otherwise the \emph{stock inequality} forces either the leaf-parent or bare-path count to exceed \(\Gamma_C n^2/54\). Since \(N\le3n\), either remaining branch may use \(\theta=10^{-381}<\Gamma_C/162\). Each chosen branch handles the \textbf{entire} family.

Use \emph{Calibrating Both Large-stock Branches} §1 with \emph{separate charges}, so \(t=381,\ u=10t+50=3860,\ U=10^u,\ X=10^{386}=U^{1/10}\).

\begin{itemize}
\tightlist
\item
  \textbf{S.} Put \(\delta_S=10^{-383}\), \(\kappa_S=\delta_S/4,\ \chi=\delta_S/1000,\ \epsilon_S=10^{-3471}\). Keep \(\epsilon_S\) for the physical shift and terminal error, not \(a_S=200/U\). Use \hyperref[src:Separate-shadow]{Separate Shadow Slots} §6: after batching and exclusions the surplus of distinct non-pin leaf edges gives \(S\ge8\delta_S\); hence the normal physical intensity is at least \(.49\delta_S\). The quotients in \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} (1) are at most \(8/S\).
\item
  \textbf{P.} Use \(\kappa=\theta/10\) by \hyperref[src:Lower3]{the tilt margin}. Here are negative decimal logarithms; round each of the four upper endpoints down after multiplication by \(N\), then divide by \(N\), using half the endpoint as a fixed lower bound. All quotas use the \textbf{rounded} values. \FitDisplay{
  \begin{array}{c|rrrr|rrr|rr|r}
   &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
   &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
   -\log_{10}&385&773&778&3496&7002&7028&7068&7054&7022&13266.
  \end{array}
  } Use \(d=\lambda_-\sigma_{0,-},\ \gamma_F=10^{-40}d,\ p_-=7\lambda_-^2,\ Y=100/p_-<10^{1548}\). As in \emph{Reuse the Raw Graph As the Source of Auxiliary Colours}, the tilted transition ratios are at most \(10/S\). Thus \(X\) controls the common non-sparse costs in either branch. The earlier fixed minima on \(X,U\) in the shadow and mutable estimates are replaced by the stock and geometry checks here.
\end{itemize}

\subsubsection{2. Common bulk order and its interfaces}\label{src-local:Lower14:common-bulk-order-and-its-interfaces}

Replace the first two checks of \emph{Calibrating Both Large-stock Branches} §3 by \emph{Bounded Reads and Sparseness at the Winning Entries} and \emph{Degree-charged Atom Backup and Unit-credit Matching}. Use \FitDisplay{
 K=\lceil100U^{10}\rceil,\quad b=\eta=U^{-5},\quad\zeta=10^4\eta,\quad
 \omega=U^{-35},\quad x=155,\quad \xi_{\rm bulk}=U^{-155},\quad
 T=\xi_{\rm bulk}N/\log N,\qquad N\ge U^{900}.
} The following distinguishes parameters that played more than one role in earlier versions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Geometry.} Use \emph{No Dyadic Hub Selection: Paired Exits Along the Original Hull} and \emph{Common Polynomial Ledger with Exact Short Pin Intensities} §1 for the formulas for \(D,M\) and the merge parameters \(h=200/\kappa_{\rm branch},\ \rho=1/h,\ L,q,\ell\). Here \(100\le\log h\le .1\log U\) and \(10^5(\log h)^3h^4\le U\). Use \emph{realized layers}, \emph{public tests}, \emph{delayed skeleton}, \emph{tree messages} and \emph{delayed masks} with the pilot and overlap changes in \emph{Three-step Pilot Separation and a Linear Dependence on the Hub Exponent} and \emph{Bounded Reads and Sparseness at the Winning Entries}. In particular the latter's separate \(D,M,W,H\) estimates replace the single large exclusion radius, not just the numerical order condition.
\item
  \textbf{Orders of loss.} At \(x=155\), \(4x+280=900\). We have \(D\le U^{186}N^{.0001},\ M\le U^{47}D,\ W=4D^3\). Thus \(U^{150}D^4/N<N^{-.006}\) and \(U^{285}D^3/N<N^{-.06}\), giving the sparse and concentration checks in \emph{Bounded Reads and Sparseness at the Winning Entries}. This uses \(\log N\le N^{.0001}\), valid with increasing slack throughout the range. Old-image changes, individual multiplicities and neighborhood losses have separate bounds; in particular the total number of changed images is \textbf{not squared} in the parity test.
\item
  \textbf{Ordinary matching.} Use the unpadded stopped hierarchy and unit-credit bounds in \emph{Degree-charged Atom Backup and Unit-credit Matching}, not the general rank-based size formula. Each test sums single-token outcomes after the raw arrays and masks have been fixed; an additional raw coefficient is not a second matching outcome. Use \(\nu=U^{-31}\), and the degree charge on new backup positions, not the earlier square-root rule. It keeps the \(10bN\) combined allowance. For prescribed endpoints in P use \emph{Count Only Proposals Whose Atom Survived}: each fixed pair uses paths from distinct guests, with the two endpoints in different atoms by \hyperref[src:Path-tilt]{the crop}. Thus \(\Pi=U^6\), and \(N\ge U^{240}\) covers the remaining \(B_*^{20}\) test in \hyperref[src:Path-AB]{Reserve and Parity Correction} (1), since the nonproposal entries are below \(U^{12}\).
\item
  \textbf{S and P precision.} In S the charged error \(10^{13}X^7U^3\zeta<a_S/1000\) suffices for the \hyperref[src:Effective-S-terminal]{binary terminal calculation}. In P, \(Y^2\ge X^5\); the separate incidence/pressure and marked-slot bounds are \FitDisplay{
    10^{14}X^2Y^3\zeta<10^{-13866}<a_A/1000,\qquad
    10^{11}X^4Y\zeta<10^{-16193}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
  } The second bound is also below \(a_A\). It pays the marked row and the small-group column directly, \textbf{not} via the former \(2a_A/U^2\) estimate. At each host the spent fraction of the raw P graph is bounded by \FitDisplay{
      4W/N+2\zeta+8YX^3\eta+2\nu+2U^{-6}<a_A/100.
  } Indeed \(4W/N<U^{-285}\), and the other terms total less than \(10^3X^2Y^3\zeta\). The immutable half, except for skeleton edges, remains available for real parity witnesses.
\end{enumerate}

\subsubsection{3. Terminal orders and maximum}\label{src-local:Lower14:terminal-orders-and-maximum}

Use the separate S terminal matching at rank three. In P use \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}, \emph{Carry Only the Index and Guest Tests That G Consumes} at \(l=4\), \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement}, \hyperref[src:Crossing-F]{Crossing Corrections for Degree Balance} and \emph{Relative Inheritance in G}. Keep \emph{Smaller Path Scales by Sequential Backup and Relative Tests} with \emph{Direct Path-size Comparison for Smaller Stocks}, including its D support \((\sigma_{1,-}/10)^{40}\) and the simultaneous vacancy tests in G. These are \textbf{not} calls to the ordinary matching.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4286}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5714}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Requirement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Sufficient order
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Aggregate core & \(n\ge10^{1800}\) \\
S terminal & \(N\ge10^{144t+624}=10^{55\,488}\) \\
Nonbulk A--G path checks & \(m=N-1\ge10^{7400(t+17)}=10^{2\,945\,200}\) \\
Path proposal and auxiliary size & \(N\ge U^{240}=10^{926\,400}\) \\
Ordinary matching and exposure & \(N\ge U^{900}=10^{3\,474\,000}\) \\
\end{longtable}

Since \(m=2n\) and \(N=2n+1\), \CalRef{14} suffices in all branches. More generally, given an independently attained stock \(10^{-t}\) for an integer \(96\le t\le537\) and corresponding small-core cutoff \(n_C\), the same substitutions suffice at \(n\ge\max\{n_C,10^{900\max(1100,10t+50)}\}\): already \(900(10t+50)-7400(t+17)=1600t-80800>0\), and the S order exponent is smaller. \(\square\)


\subsection{Compact calibration}\label{src:Lower12}
With the preceding proof and the substitutions below, every finite family of trees with at most \(n\) edges per tree and at most \(n(2n+1)\) edges in total packs into \(K_{2n+1}\) for all integers \FitDisplay{
                              n\ge10^{139\,200\,000}.
} The conclusion covers a range of edge caps, not the remaining smaller orders. This note is a \textbf{single} choice of parameters: each branch uses \(N=2n+1\), and \(m=N-1\) in the paired path stages.

\subsubsection{1. Order of substitutions}\label{src-local:Lower12:order-of-substitutions}

Use \CalRef{10} for the realized-layer proof order, then the mutable-physical-bit and smoothing checks of \CalRef{11} for P. Use \hyperref[src:Deferred-C]{Deferred Leaves in the Core Construction} for small core and \emph{Relative Inheritance in G} for the path terminal tolerance. Make the following numerical replacements \textbf{jointly}; there is no need to impose the older size comparisons as well.

\begin{itemize}
\tightlist
\item
  In both branches take \(U=10^{5800}\), \(X=10^{542}\). Use \emph{Direct Geometry and Sparse-error Ledger} (BG) throughout the exposure and sparse losses instead of the large radius and (L0). Apply \emph{A Smaller Polynomial Envelope for Realized Layers} \textbf{§2 only} for the atom matching, with the two exponent adjustments verified below. The common hypothesis is \(N\ge U^{24000}\) and \(\xi_{\rm bulk}=U^{-760}\).
\item
  Use \emph{Smaller Path Scales by Sequential Backup and Relative Tests} (SP) instead of (D1) for path rounding and instead of the long size comparison for G, including its local-scale potential observations, sequential repairs and revised triangle and absorber scales. Keep the \(B_*^{20}\) check separately. These are not the matching parameters of the ordinary atoms.
\end{itemize}

For clarity, the following checks justify using the smaller convenient floors \(X\ge10^{542}\), \(U\ge10^{5800}\) where the earlier numerical notes imposed \(X\ge10^{1000}\), \(U\ge10^{10000}\). We still have \(X\le U^{1/10}\). Every use of that ratio in \hyperref[src:Separate-shadow]{Separate Shadow Slots} §§1--4,6, \emph{Reuse the Raw Graph As the Source of Auxiliary Colours}, the stopped estimates or the entropy estimates is retained. In particular \(10^{13}X^7U^3\cdot10^4 U^{-5}< (200/U)/1000\), and the sharper P inequalities are checked in §3. The superseded power inversions of \emph{Separate Shadow Slots} §5 and \emph{Common Polynomial Ledger with Exact Short Pin Intensities} §2 are not used. The pin choices of \emph{Common Polynomial Ledger with Exact Short Pin Intensities} §1 retain \(100\le\log h\le(\log U)/10\), so the bounds on \(q,\ell,L\), the factor \(100(L+1)q(\ell+1)\le U\) and the conditional mean calculation in \emph{Realized Layers: Replacing the Exponential Pin Radius} are unchanged: for example \(100(L+1)q(\ell+1)\le10^5(\log h)^3h^4\le U\). The tests and the predecessor comparison require only the \(U\)-power estimates of BG. Below we check the remaining small coefficient absorptions directly.

\subsubsection{2. Common exposure and atom matching}\label{src-local:Lower12:common-exposure-and-atom-matching}

Write \(t=\log U\); already \(10^4t<U^{.01}\) and \(U^{.01}\ge10^{58}\). Keep \(\eta=b=U^{-5}\), \(\zeta=10^4\eta,\ \omega=U^{-35},\ K=\lceil100U^{10}\rceil\). The bounds \(D\le U^{791}\log N,\ M\le U^{47}D\) for the bulk hub and multiplicity caps still hold: \(10^5K^3\le U^{31}\) and \(10^4K(D+1)/\omega+1\le U^{47}D\). In BG, \(\log N\le N^{.0001}\) since \(\log N\ge24000t\); hence (BG1) holds by its displayed calculation. Its uses of \(\varepsilon_*,V,W,R,R_*\), including \(R_*<N^{.46}\), require no additional lower bound on \(t\). The margin from (BG1) absorbs the constants in the sparse tests; in particular \(N^{.04}>10^6\log N\) and \(U^{82}V^{13}/N\le U^{-918}N^{-.04}\). The stopped jump exponent \(\omega^2 N/(10^5U^{16}KT)>U^{660}\log N\) still holds. Use \(R_*\), not \(R^2\), for the number of changed proposals, so the parity comparison loses at most \(2R_*\) moved leaves. Their image multiplicity is at most \(6M<R_*\) by \CalRef{10}. As in BG the weighted degree, sparse-erasure, addition and parity bounds used in \emph{Trimming and Parity with Delayed Exclusions} are covered by \(R_*^2/N<U^{-1000}N^{-.04}\) and the path floors in §3. This also pays the mutable \(R_*/N\) term.

For the matching, the power caps of \emph{A Single Test in the Ordinary Matching} used in \emph{A Stopped Codegree Hierarchy for the Common Matching} remain valid. Indeed \(U^{10}\le B,C\le U^{10.01}\), \(U^{-75}\le\alpha_{\rm PN}=(b/(K^2U^{12}))^2\le U^{-74}\), and its single-observable constants \(L_0,L_{\rm PN},M_{\rm PN}\) are bounded by \(U^{21},U^{42},U^{51}\), respectively, with \(M_{\rm PN}\ge U^{50}\). Substitution gives \(A\le120t\), \(U^{-127}\le\lambda_{\rm PN}\le U^{-124}\), \(J\le U^{128}\), \(r_{\rm PN}\ge U^{-257}\), \(a_\star\le U^{11}\), \(1/\nu_{\rm PN}\le U^{225}\), \(V_1\le U^{116}\), \(H_0\le U^{568}\) and \(N_{\rm PN}\le U^{1160}\); here \(10^4 t<U^{.01}\) absorbs all logarithmic factors. In particular \(s^{-J}\le U^{241}\).

Use the \(U^{-700}\) and \(U^{-455}\) pair scales and \(N^{-1/10}\) successive-level ratio of \emph{A Smaller Polynomial Envelope for Realized Layers} §2. For the higher initial codegrees replace \(U^{1600}\) there by \(U^{1500}\), since \(24000(1/6-1/10-.001)>1500\), still more than the \(U^{700+90}\) charge even at rank three. In the stepwise tails use \(U^{-400}N^{1/20}/4\ge N^{1/32}\), since \(24000(1/20-1/32)=450\). The same divided jump and variance estimates hold (\(2BU^{241}\le N^{1/20}\)). The union over \(N^{10BC+20}\) tests still costs less than \(N^{-10}\): \(\log N\le N^{.001}\), \(BC\le U^{20.02}\) and \(24000(1/32-.001)>700\). The one-step active-sum test of \emph{A Smaller Polynomial Envelope for Realized Layers} is unchanged. Thus \(\Pi=U^{248}\), including for the marked endpoints, and the unpadded ordinary matching applies at this scale.

\subsubsection{3. Stock, terminal and path parameters}\label{src-local:Lower12:stock-terminal-and-path-parameters}

As in \CalRef{9}, take \(\theta=10^{-537}\) by \emph{Deferred Leaves in the Core Construction}; \(648\theta<10^{-534}\). Its threshold \(n\ge10^{1800}\) is unchanged.

\textbf{S.} Use \(\delta_S=10^{-539},\ \kappa_S=\delta_S/4,\ \epsilon_S=10^{-4875},\ a_S=200/U\). Thus \(h=200/\kappa_S=8\cdot10^{541}<X,\ a_S<\epsilon_S\); \emph{Separate Shadow Slots} §6 applies with the smaller floor on \(X\). In particular \(S\ge8\delta_S\), the normal physical probability is at least \(.49\delta_S\) and the transition, slot and shadow costs are at most \(X\). The S endpoint requirement is \(N\ge10^{77952}\) as in \CalRef{9}.

\textbf{P.} Use \(\kappa=\theta/10,\ h=200/\kappa=2\cdot10^{540}<X\). Keep the first-column choices of orders in \CalRef{4}, in particular \(l=4,\ D_{\rm path}=8,\ k_D=5,\ k_E=8\). Use half each displayed stock endpoint as a lower bound and round its product with the original \(N\) down, as before: \FitDisplay{
   \delta_+=10^{-541},\quad\lambda_+=10^{-1085},\quad
   \sigma_{0,+}=10^{-1090},\quad\sigma_{1,+}=10^{-4900}.
} Thus \(\delta_+\le\kappa/1000,\ \lambda_+\le\delta_-^2/100,\ \sigma_{0,+}\le\lambda_-/10^4\) and \(\sigma_0/\lambda\ge 5\cdot10^{-6}\). The tilt and resource argument of \CalRef{3} §1 applies. Use \FitDisplay{
\begin{aligned}
 d&=\lambda_-\sigma_{0,-}=10^{-2175}/4,\quad
 \gamma_F=10^{-40}d,\quad \mu=\gamma_E=10^{-9810},\\
 \gamma_D&=10^{-9836},\qquad \Gamma=10^{-9876},\qquad
 h_D=10^{-9862},\qquad h_E=10^{-9830},\qquad a_A=10^{-18570}.
\end{aligned}
} Here \(\mu\) is the discrepancy input, not the matching tolerance in SP.

\begin{itemize}
\tightlist
\item
  The G tolerance is (RG). For \hyperref[src:Crossing-F]{Crossing Corrections for Degree Balance}, \(d>10^{-2176}\), \(\delta_->10^{-542}\), hence \(10^{-6}d^2\delta_->10^{-4900}\), \(10^{-60}\gamma_Fd\delta_-^2>10^{-5536}\), and \(10^{-6}\sigma_{1,-}^2>10^{-9808}\). The values of \(\gamma_D,\Gamma,h_D,h_E\) are exactly \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} (RP).
\item
  We have \(p_-=7\lambda_-^2>10^{-2170}\) and \(\beta>10^{-2714}\), so \(\Gamma\le\min(\sigma_{1,-},\beta/10^4)\), \(p_-\le\min(\delta_-,\lambda_-)\), and \(\Gamma p_-^4/[10^5(D_{\rm path}+1)]>10^{-18562}\). Also \(\beta^4\delta_-/10^9>10^{-11407}\). These inequalities and \(a_A\le\min(\kappa/100,\theta/10^4,\lambda_-^2)\) verify (RA) and the other retained entries in (TA).
\item
  Take \(Y=\max(X,100/p_-)<10^{2172}\) in \emph{Reuse the Raw Graph As the Source of Auxiliary Colours}. We have \(a_A\le\min(200/U,p_-/10)\), \(Y<U/2,\ \log(1/\zeta)<10^6<XY^2\), and \FitDisplay{
   \begin{aligned}
   10^{14}X^7Y^3\zeta &<10^{-18672}< a_A/1000,\\
   10^{11}X^4Y\zeta &<10^{-24645}<10^{-20764}<
                    \Gamma\sigma_{1,-}^2\delta_-^2/100 .
   \end{aligned}
  } Thus the higher-precision marked tests and actual expenditure bound hold as in \CalRef{11}. No subcolor is tested against its own raw bit as an independent event.
\item
  The (TA-size) floor has \(b_*>10^{-53194}\), by \(16(2170+542)+2(4901)=53194\). Choose \(c=\xi_{\rm path}=\min(a_A/100,\Gamma b_* /(10^8(D_{\rm path}+1)))\). Then \(1/c<10^{63079}<U^{11}\); in particular all inverse path scales required by BG, including \(1/b_*\), are below \(U^{20}\). The nonproposal entries in \(B_*\) are below \(U^{11}\); including \(\Pi\) gives \(B_*^{20}\le U^{4960}\).
\item
  The new stock and tolerance values meet every upper or lower comparison used in SP. In fact all lower endpoints, \(d,\gamma_F,\gamma_E,\gamma_D,\Gamma,h_D,h_E\) increase relative to \CalRef{7}, while the actual ratios \(\sigma_0/\lambda\) remain in the same interval. In particular \(\tau\ge10^{-3721}\), \(Q\le10^{37240}\), \(\zeta_{\rm support}\ge10^{-894720}\) by the (TD), (TE) formulas, so the path matching parameters in SP §§1--3 still satisfy its estimates. Its \(s=\sqrt d\) lies between \(10^{-1860}\) and \(10^{-32}\), and the G computation uses precisely \(\gamma_F=10^{-40}d\). The bounds used for (TD-size), (TA-size), (RP-size), (CF), (F1), all rounding and the other nonbulk checks in SP §5 only improve. Thus \(m\ge10^{20\,000\,000}\) still suffices for this group of comparisons.
\end{itemize}

\subsubsection{4. Maximum}\label{src-local:Lower12:maximum}

The branch requirements are \(n\ge10^{1800}\), \(N\ge10^{77952}\), \(m\ge10^{20\,000\,000}\), \(N\ge U^{4960}\) and the common \(N\ge U^{24000}\). Since \(5800\cdot24000=139\,200\,000\), the last dominates and \CalRef{12} is sufficient with \(N=2n+1,\ m=2n\). All inequalities were checked at the lower endpoints or by estimates valid at every larger order. \(\square\)


\subsection{Mutable-reserve calibration}\label{src:Lower11}
Under the conditions of \CalRef{10} the sufficient threshold can be reduced to \FitDisplay{
                         n\ge 10^{50\,000\,000\,000\,000}.
} The S computation and small-core comparison are unchanged. For P use \CalRef{7} §1 and its \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} choices, keeping the pre-merge and matching estimates of \CalRef{10}. In particular the physical tolerance is \(a_A=10^{-31750}\), \textbf{not} \(200/U\), and now \(U=10^{10000}\) in both branches. Here are the compatibility checks.

\subsubsection{1. Holding the finer physical bits}\label{src-local:Lower11:holding-the-finer-physical-bits}

In P, \(h=2\cdot10^{926}\le X=10^{1000}=U^{1/10}\). Use \(\rho=1/h\) as in \emph{Common Polynomial Ledger with Exact Short Pin Intensities} instead of \(1/X\); only the load margin \(200\rho\le\kappa\) is needed. Freeze the finer subdivision of the raw physical protections with the protections. On each admissible pair the normalized direct, secondary and backup factors have mean one and are bounded by \(Y<10^{3716}<U/2\). Their value is fixed throughout the preliminary copies, merge, and final color exposure. In particular it is an affine function with zero slope in the occupancy prediction of \emph{Realized Layers: Replacing the Exponential Pin Radius}. This creates no extra dependence between distinct addresses in any layer. At the initial raw exposure, a finer-color tag uses only the bits at its own pair, while the other tags' conditional means use the same intensity bits as before. The extra physical multiplier of (P3) multiplies \textbf{only} the normal slot after the ordinary marginal comparison, as checked in \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} §2. No term requires that multiplier to be independent of a finer tag at the same pair.

Consequently \emph{Public Tests and the Ex-post Forbidden Relation} and \emph{Delayed Skeleton and Fixed-predecessor Smoothing} apply with these P scales. In particular the smoothing of an old direct predecessor uses an \(O_0\)-weighted single-coordinate average of the \textbf{preliminary} direct tag, which is valid by the same raw-bit estimate. All skeleton erasures are charged separately as there. The structural, geometric, martingale and pointwise estimates still use the global \(U\) cap, while the main-term losses use the smaller \(X,Y\) bounds in \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} §3. The all-order assignment estimates are therefore unchanged. Keep the extra special-position counts of \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} §4: their values are single-token observations on the actual atom hypergraph, covered by \emph{A Stopped Codegree Hierarchy for the Common Matching} and \emph{A Single Test in the Ordinary Matching} §1. Use the geometric bound \(R_*\) of \CalRef{10} for exceptional losses in the physical comparison; \(R_*/N\le N^{-.99}\) suffices there.

Physical unavailability from these additional payments is charged in the \(4a_A N\) difference estimate, \textbf{not} as a small number of immutable-bit losses. The immutable half still loses only skeleton edges, so \emph{Trimming and Parity with Delayed Exclusions} applies as written. Its P-stage floors are all at least \(U^{-20}\) since \(1/b_*<10^{91034}\) and \(1/\Gamma=10^{16836}\). The initial (P3) tolerance uses the second inequality (Q+) in \emph{Reuse the Raw Graph As the Source of Auxiliary Colours}, numerically checked in \CalRef{7} §2.

\subsubsection{2. Maximum}\label{src-local:Lower11:maximum}

Use \emph{Direct Size Comparison for the Two Path Matchings} as an upper estimate on the size requirements: \(d,\delta_-,\lambda_-,\sigma_{0,-}\) have not changed, \(1/\sigma_{1,-},1/\gamma_F,1/\mu,1/\Gamma,1/h_D,1/h_E\) have decreased, and the displayed lower estimates on \(\tau,\zeta_D,\zeta_E,h_0\) in that note only improve. Thus the explicit comparison using those estimates is still valid. The variant \emph{Relative Inheritance in G} retains the indicated (S1) floor. The ordinary proposal bound \(\Pi=U^{248}\) replaces the exponential comparison of \CalRef{7}; all nonproposal entries of \(B_*\) remain below \(U^{11}\). Hence \(B_*^{20}\le U^{4960}\). The other single-power terms of \CalRef{10}, including \(N-1\ge10^{7\,000\,000\,000}\), fit.

In both branches the realized-layer comparison of \CalRef{10} now requires just \(N\ge U^{5\cdot10^9}=10^{50\,000\,000\,000\,000}\), which holds uniformly in \CalRef{11}. No old exponential radius or matching threshold is used. \(\square\)


\subsection{Realized-layer calibration}\label{src:Lower10}
For every integer \FitDisplay{
                       n\ge 10^{178\,000\,000\,000\,000},
} the construction packs every finite family of trees, each with at most \(n\) edges and together with at most \(n(2n+1)\) edges, into \(K_{2n+1}\). As before the lower bound is sufficient, not necessary. It does not settle every smaller order.

\subsubsection{1. Replacement order}\label{src-local:Lower10:replacement-order}

Use the inputs of \CalRef{8}, including the first column of \CalRef{4} for P. We do \textbf{not} use the optional \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} or \emph{Deferred Leaves in the Core Construction} changes in this calculation. Keep the four substitutions of \emph{Common Polynomial Ledger with Exact Short Pin Intensities} §1 except for the radius, the pin merge exposure and their size thresholds: drop \(H,R\) as defined there, the old logarithmic bound in (I) and its inversion. Keep \(\Pi=U^{248}\). Use the following together, in both bulk branches:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  After choosing the structure, kernels and hub images, list the public tests of \emph{Public Tests and the Ex-post Forbidden Relation}. Perform the provisional pin matching and coloring of \emph{Realized Layers: Replacing the Exponential Pin Radius} using only the public exclusions. Use its realized relation, degree \(W\), exceptional scales \(R,R_*\) and (L0), not a ball whose radius grows with the number or length of the merge layers.
\item
  Use \emph{Delayed Skeleton and Fixed-predecessor Smoothing} to insert the other old marks, erase newly forbidden resources and smooth the fixed-predecessor products. In particular, the raw arrays and the baseline proposal labels can be sampled independently, without revealing those labels at the merge. Use the post-erasure retained entries, even when normalizing an injection. The allowed omissions, anchor charges, atom laws and one-coordinate tests then give the previously required bulk conclusions. In the remaining bulk estimates use \(R_*\) for the geometric upper bound: (L0) supplies (B) of \emph{Common Polynomial Ledger with Exact Short Pin Intensities} with this substitution. This includes the matching and proposal estimate; the shorter geometric scale does not replace the separate codegree argument.
\item
  In P use \emph{Trimming and Parity with Delayed Exclusions} for the trimming and parity tests. Baseline and final parity multiplicities are at most \(2(2M+D)\le6M<R_*\) (at most \(2M\) nonhub occurrences and \(D\) hub occurrences at a host, allowing two withheld leaves per occurrence); even if the baseline images were repeated, at most twice the number of changed occurrences need be discarded for the parity comparison. These counts and the forbidden row/column sizes fit \(R_*\); all forbidden sets and ordinary assignments precede the trimming coins. The parameters \(a,\delta_-,p_-,\Gamma,b_*\) in that note are at least \(U^{-20}\), by \CalRef{4} (in particular \(b_*>10^{-105914}\)). The aggregate physical and marked errors still use the first-column allowances, not an assumption of independence of the final masks from the placements.
\end{enumerate}

Thus the replacement is simultaneous. In particular, one never conditions the preliminary martingale on which pairs are declared exceptional later. In the bounded-rank path matchings and the other nonbulk numerical comparisons of P, use \emph{Direct Size Comparison for the Two Path Matchings} instead of the very coarse \(R,L\) comparison of \CalRef{8} §2.

\subsubsection{2. Numerical verification}\label{src-local:Lower10:numerical-verification}

Take \(N=2n+1,\ t=\log U,\ u=\log N\). The two scales in \CalRef{8} are \(U=10^{10000}\) in S and \(U=200\cdot10^{35500}<10^{35503}\) in P. In particular \(t\ge10^4\log 10\) and the pre-merge size and slack comparisons \(h\le X\le U^{1/10}\), \(\kappa\ge200/h\) still hold. In the notation of \emph{Common Polynomial Ledger with Exact Short Pin Intensities} §2, \(D\le U^{10031}u\) and \(\log(UM)\le10100t+\log u\). With \(R=(UM)^{200}, R_*=R^{20}\), the inequality \FitDisplay{
              10^7 t+400000(10100t+\log u)+\log u\le u
} implies (L0). At \(u_0=5\cdot10^9t\), \(\log u_0\le t\), and the left side is at most \(4\,050\,400\,001t<u_0\). Its derivative is \(400001/u<1\) thereafter. Hence \(N\ge U^{5\cdot10^9}\) suffices throughout. In base ten the largest of the two exponents required by this comparison is less than \FitDisplay{
                        35503\cdot5\cdot10^9
                       =177\,515\,000\,000\,000.
}

The other size checks are strictly cheaper:

\begin{itemize}
\tightlist
\item
  the small-core threshold is \(n\ge10^{1800}\);
\item
  the S endpoint threshold is \(N\ge10^{133536}\) by \CalRef{8};
\item
  in P one needs \(B_*^{20}\le U^{4960}\) and the remaining path comparisons, including both (D1) calls and the G threshold, are covered by \(N-1\ge10^{7\,000\,000\,000}\) by \emph{Direct Size Comparison for the Two Path Matchings}.
\end{itemize}

Each inequality holds at \CalRef{10} and for every larger \(n\). This compares actual sufficient thresholds across the entire construction, not only the degree of a dependency graph. \(\square\)


\subsection{Larger-stock calibration}\label{src:Lower9}
For the same guest family as \CalRef{8} the following smaller sufficient range holds: \FitDisplay{
                         n\ge10^{10^{569}}.
} Use \hyperref[src:Deferred-C]{Deferred Leaves in the Core Construction} for small core, and keep the same reduction into the other two cases. Since \(648\cdot10^{-537}<10^{-534}\), take \(\theta=10^{-537}\). There is no change in the \(n\ge10^{1800}\) floor for this alternative.

\begin{itemize}
\tightlist
\item
  \textbf{S.} Use \(\delta_S=\theta/100=10^{-539},\ \epsilon_S=10^{-4875},\ \kappa_S=\delta_S/4\). We still have \(X=10^{1000}, U=10^{10000}\) in \hyperref[src:Separate-shadow]{Separate Shadow Slots} §6, since \(h=200/\kappa_S=8\cdot10^{541}<X\), \(U=X^{10}\) and \(U>200/\epsilon_S\). Thus \(2\cdot10^{13}(\log h)^3 h\log U<7.3\cdot10^{568}\), using \(\log h<1249,\ \log U<23100\). The terminal requirement is only \(N\ge10^{336+144\cdot539}=10^{77952}\).
\item
  \textbf{P.} Retain every path-stage fraction and tolerance in \CalRef{8} calibration, including \(\delta_+=10^{-927}\). Increase only the stock parameter and its available kernel margin to \(\theta=10^{-537},\ \kappa=\theta/10\). The proof of \CalRef{3} §1 applies with the larger margin: \(\delta_+\le\kappa/1000,\ \lambda_+\le\delta_-^2/100\), so the stock, tilt and reserved-colour checks all persist. We now have \(h=200/\kappa=2\cdot10^{540}\) and \(X=2\cdot10^{1078}\le U^{1/10}\) with \(U=200\cdot10^{35500}\) unchanged. Thus \(2\cdot10^{13}(\log h)^3 h\log U<6.5\cdot10^{567}\) by \(\log h<1249,\ \log U<82000\).
\end{itemize}

Both meet (I) of \emph{Common Polynomial Ledger with Exact Short Pin Intensities} because \(\log N>(\log 10)10^{569}\). All comparisons for the smaller, single-power floors and proposal prefactors in \CalRef{8} remain valid. In particular \(10^{569}>16\,800\,000\,000\,000\,000\). No threshold for a later path call was replaced by the ordinary matching threshold. \(\square\)


\subsection{Tree-message calibration}\label{src:Lower8}
For every integer \FitDisplay{
                            n\ge 10^{10^{956}},
} the numerical proof covers the full family of \CalRef{6}: arbitrary finite lists of trees of at most \(n\) edges each, total at most \(n(2n+1)\), in the complete graph of order \(N=2n+1\). This lower threshold does not decide the smaller orders.

\subsubsection{1. Which estimates to use}\label{src-local:Lower8:which-estimates-to-use}

Keep the stock and tilt of \CalRef{3} §1, the \textbf{first column} of \CalRef{4}, the two branch inputs of \CalRef{5}, and the exact terminal and path calculations there. Replace the ordinary atom exposure and matching thresholds \textbf{in both branches} by \emph{Common Polynomial Ledger with Exact Short Pin Intensities}, including all four substitutions in its §1. This bypasses the exponential-in-rank estimates: dyadic hub selection is replaced by \emph{No Dyadic Hub Selection: Paired Exits Along the Original Hull}, the old full-tuple supremum by \emph{Tree Messages Instead of a Full-tuple Supremum}, and the ordinary active-weight estimate by \emph{A Stopped Codegree Hierarchy for the Common Matching}, using §1 of \emph{A Single Test in the Ordinary Matching}. In particular there is no use of the bound (SO) of its §2. The separate calculation using a mutable raw graph is unnecessary. The actual bounds on degrees, endpoint tests and admissibility are unchanged.

In S use \(\delta_S=10^{-925},\ \kappa_S=\delta_S/4,\ \epsilon_S=10^{-8349},\ X=10^{1000}, U=10^{10000}\). Thus \(h=200/\kappa_S=8\cdot10^{927}\). In P use \(\kappa=10^{-924}, a=10^{-35500},\ X=2\cdot10^{1850}, U=200/a\), so \(h=2\cdot10^{926}\). In each case \(h\le X\le U^{1/10}\), \(10^{10000}\le U<10^{60000}\). Thus (I) of \emph{Common Polynomial Ledger with Exact Short Pin Intensities} holds: the right side is less than \(2.16\cdot10^{956}\) and \(\log N>(\log 10)10^{956}\). In particular \(N\ge U^{10^7}\); for P the new proposal bound is \(\Pi=U^{248}\). The other entries of \(B_*\) remain below \(U^5\) as in \CalRef{4}, so \(B_*^{20}\le U^{4960}\), covered as well. The \(\xi\) in \(B_*\) is the \textbf{path} parameter from \CalRef{4}, distinct from the new bulk \(\xi=U^{-10000}\).

\subsubsection{2. The maximum across branches}\label{src-local:Lower8:the-maximum-across-branches}

The valid small-core range starts at \(n\ge10^{1800}\). The distinct-parent terminal requirement (7) of \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} is \(N\ge10^{336}\delta_S^{-144}=10^{133536}\). The D and E path matching calls still use the original bounded-rank matching estimate. In both, \(h_0>10^{-10\,000\,000}\), \(k\le10\) by \CalRef{4} §2. Thus the same comparison as in \CalRef{2} §3 applies: in \emph{A Closed Envelope for the Path Route Through F} §2 take comparison parameters \(R=10^{1000000}\), \(L=20\), which give \(h_0\ge R^{-264L}\) and \(Q\le R^{30}\). It suffices that \FitDisplay{
                m=N-1\ \ge R^{2100000 L^3}
                     =10^{16\,800\,000\,000\,000\,000}.
} This bound also covers all other single-power checks recorded in \CalRef{4} §2 for A--G. Even this large \textbf{single} exponent is smaller than \(10^{956}\). These bounds and (I) hold at every larger order; no uniformity in an optimally chosen rounding is assumed. This verifies \CalRef{8}. \(\square\)


\subsection{Reduced auxiliary-cost calibration}\label{src:Lower7}
For the same problem and integer guest edge cap as \CalRef{6}, a sufficient range is \FitDisplay{
                             n\ge10^{10^{110\,000}}.
} Use the previous small-core and two large-stock alternatives, keeping the stock split, tilt check, order restrictions and parity conventions. The S branch of \CalRef{6} already fits this bound. Only the P calibration changes.

\subsubsection{1. Correction, transport and terminal constraints}\label{src-local:Lower7:correction-transport-and-terminal-constraints}

Use \emph{Relative Inheritance in G} with \hyperref[src:Smooth-G]{Preservation of Triangle Projection Estimates}. As in \CalRef{4}'s first column, apply \hyperref[src:Crossing-F]{Crossing Corrections for Degree Balance} (CF), \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} (RP) and \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests} (RA). Keep \(l=4\), \(D=k_E=8,\ k_D=L_C=L_D=5\), \(\theta=10^{-923},\ \kappa=\theta/10,\ \delta_+=10^{-927},\ \lambda_+=10^{-1857},\ \sigma_{0,+}=10^{-1862}\). Use the same half-endpoint lower bounds and rounding, now with \FitDisplay{
\begin{aligned}
 \sigma_{1,+}&=10^{-8380},\qquad
 d=\lambda_-\sigma_{0,-}=10^{-3719}/4,\qquad
 \gamma_F=10^{-40}d,\qquad
 \mu=\gamma_E=10^{-16770},\\
 \gamma_D&=10^{-16796},\qquad
 \Gamma=10^{-16836},\qquad a_A=10^{-31750}.
\end{aligned}
} Then (CF) holds since \(10^{-6}d^2\delta_->10^{-8374}\), \(10^{-60}\gamma_F d\delta_-^2>10^{-9396}\), \(10^{-6}\sigma_{1,-}^2>10^{-16768}\). The displayed tolerances satisfy (RP) exactly; take \(h_E=10^6\gamma_D,\ h_D=10^{14}\Gamma\). For (RA), \(p_-=7\lambda_-^2>10^{-3714}\), so \(\Gamma p_-^4/(10^5(D+1))>10^{-31698}>a_A\). Also \(\Gamma\le\sigma_{1,-}\), \(\beta>10^{-4644}\), \(\Gamma\le\beta/10^4\) and \(\beta^4\delta_-/10^9>10^{-19520}\). This verifies all other retained slack conditions in A--B. Use \(c=\xi=\min(a_A/100,\Gamma b_*/(10^8(D+1)))\) for those stages.

\subsubsection{2. Bulk and finite floors}\label{src-local:Lower7:bulk-and-finite-floors}

Use \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} in the P application of \CalRef{6} bulk argument. Set \(U=10^{10000}\). We have \(X=10^{1000}\), \(Y<10^{3716}\), and \(\zeta=10^{-49996}\). Thus \FitDisplay{
 10^{14} X^7Y^3\zeta<10^{-31834}<a_A/1000,\qquad
 10^{11} X^4Y\zeta<10^{-42269}<
      10^{-35456}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
} Also \(a_A\le\min(200/U,p_-/10)\), and \(\log(1/\zeta)<10^6<XY^2\). Thus all its hypotheses hold. For both stock branches \(U^{11}=10^{110000}\), covered since \(\log N>10^{110000}\) for \(N=2n+1\) under \CalRef{7}. The use of \emph{A Single Test in the Ordinary Matching} here includes the special-position tests in \emph{Reuse the Raw Graph As the Source of Auxiliary Colours} §4. We still have \(\log\Pi\le U^{10.3}\). In the path branch \(1/b_*<10^{91034}\) by \(16(3714+928)+2(8381)=91034\), so \(1/c=1/\xi<10^{108000}<U^{11}\); all nonproposal entries of \(B_*\) fit the same polynomial bound, giving \(B_*^{20}\le N\).

The inverses of \(\sigma_{1,-},\gamma_F,\gamma_E,\gamma_D,\Gamma,a_A\) all decreased from \CalRef{4}'s first column. Its single-power estimates for the fixed support floors, (D1), (TA-size), (TD-size), (RP-size), (F1), (CF), (S1) and rounding therefore remain sufficient. The same single-power lower bound on \(m=N-1\) holds since \(10^{110000}>16800000000000000\). This proves \CalRef{7} for the entire family, uniformly for larger \(n\). \(\square\)


\subsection{Single-token calibration}\label{src:Lower6}
For the same guest family as \CalRef{5} the following sufficient lower threshold replaces \CalRef{5}: \FitDisplay{
                         n\ge10^{10^{390\,533}}.
} This is a bound on the \textbf{guest edge cap} \(n\), with \(N=2n+1\) as before.

In both common atom calls of \CalRef{5}, replace the separator step by \emph{Charge Realized Branch Mass, Not the Worst Atom at Every Incidence} and the ordinary atom matching estimates by \emph{A Single Test in the Ordinary Matching}. The former supplies all structural hypotheses of the latter's (7), so \(t=10\). Recompute the ordinary matching parameters from the latter's §1 before selecting the occurrence threshold and raw proposal constant. The new inversion (SO) uses the same \(U\) in each branch as \CalRef{5}. No other matching call is changed.

In the leaf-stock branch \(U=10^{10000}\), so \(11\cdot 10000=110000\) suffices on the outer exponent scale. In the path-stock branch \(U=200\cdot10^{35500}<10^{35503}\) and \(11\cdot35503=390533\). Thus \(\log N>U^{11}\) in either branch, also giving \(\Pi^{20}<N\) by (SO). All remaining finite conditions of \CalRef{5} are unchanged or covered by this inversion, including the other entries of \(B_*\), the single-power lower bound on \(N-1\), and the small-core entry threshold. This proves the claim for all larger integers as well. \(\square\)


\subsection{Short bulk-experiment calibration}\label{src:Lower5}
In the same notation and for the entire family of \CalRef{4}, the revised proof suffices for every integer \FitDisplay{
                           n\ge10^{10^{745\,563}}.
} As throughout, \(n\) is the guest edge cap, \(N=2n+1\) the order of the complete host. The theorem under study for smaller orders is not decided by this bound.

Keep \CalRef{3} §1 and the \textbf{first column} of \CalRef{4}, changing the common atom step in S and P to \hyperref[src:Separate-shadow]{Separate Shadow Slots}, including \emph{A Shorter First Separator Scale}. The altered slack, exposure and inversion in those notes supersede the old bulk numerical choices, not the prescribed counts or endpoint-completion arguments. In particular (5) of \emph{Separate Shadow Slots} supplies the stronger raw marked error used by \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests}, and the actual pin surplus, auxiliary colors and exclusion bounds are those from the revised experiment.

\begin{itemize}
\tightlist
\item
  \textbf{Leaf stock.} Keep \(\delta_S=10^{-925},\ \kappa_S=\delta_S/4,\ \epsilon_S=10^{-8349}\), but take \(X_S=10^{1000}\), \(U_S=10^{10000}\). Use the smaller \(a_S=200/U_S\) only for the bulk scale, not the shift \(\epsilon_S\) in the physical probabilities. Since \(200/\kappa_S<10^{928}\), \(X_S^{10}=U_S\), and \(U_S>200/\epsilon_S\), these satisfy §6 there. Thus (6) and the independent terminal size threshold are covered: \(21\cdot10000=210000\) and \(10^{336}\delta_S^{-144}=10^{133536}\).
\item
  \textbf{Path stock.} Here \(\kappa=10^{-924}\), \(a=10^{-35500}\), \(U=200/a<10^{35503}\). In §1 there, \(X=\max(10^{1000},200/\kappa^2)=2\cdot10^{1850}\), so \(X^{10}\le U\). By (6) it suffices to take \(N\ge\lceil\exp(U^{21})\rceil\); this follows from \(35503\cdot21=745563\). Moreover \(\log\Pi\le U^{20.3}\), so \(\Pi^{20}\le N\), and all other entries of \(B_*\) remain below \(U^5\) as in \CalRef{4}. This includes the auxiliary \(c,\xi\) reciprocals, which do not set the atom precision.
\item
  \textbf{Single powers.} All other comparisons of \CalRef{4} hold without change. In particular \(m=N-1\ge10^{16800000000000000}\): here the exponent is a single integer, whereas \(10^{745563}\) is much larger. This covers the rounds of path matching, support floors, discrepancy and chest transfer. The small-core alternative is unchanged at \(n\ge10^{1800}\). Every comparison persists at larger \(n\). \(\square\)
\end{itemize}


\subsection{Terminal-precision calibration}\label{src:Lower4}
For the same whole family and guest edge cap as in \CalRef{3}, we obtain the sufficient integer range \FitDisplay{
                         n\ge10^{10^{4\,757\,402}} .
} A second calibration, independent of the new discrepancy correction, gives \(n\ge10^{10^{7\,625\,002}}\). Here \(N=2n+1\) is the host order. These are bounds for the arguments in this manuscript, not necessary lower bounds.

Keep the split of \CalRef{3} §1, including \emph{C: Rescaling the Aggregate Stock Without Changing the Packing Criterion}, the physical recalibration \(\kappa=\theta/10\) for P, and the same S input \(\delta_S=10^{-925}, U_S<10^{8352}\). For \textbf{both} bulk experiments use \emph{Short Local Pin Rounding and a Smaller Bulk Envelope} at exponent 134. Thus the S contribution to the comparison is at most \(8352\cdot134=1\,119\,168\); its other, single-power bound remains as in \CalRef{3}. Use the same path proof as there with the following replacements.

\begin{itemize}
\tightlist
\item
  Apply \hyperref[src:Restricted-AB]{Restricted Reserve and Parity Tests} and \emph{Carry Only the Index and Guest Tests That G Consumes} with \(l=4,\ D=8,\ L_C=L_D=k_D=5,\ L_E=L_F=4,\ k_E=8\). Use the restricted conclusion in every intermediate step. In particular this does not require the adjacency test into \(J_1\) anchor sets; it does require the side counts of their paths in every guest, and the per-host anchor counts.
\item
  Use \hyperref[src:Relative-pressure]{Relative Pressure in Path Placement} (RP) in both path calls, with both scaled reserves. Use \hyperref[src:Crossing-F]{Crossing Corrections for Degree Balance} in place of the former tolerance and filling rule in F for the first column below, or retain \emph{A Larger Correction Stock at F} as modified by \emph{Carry Only the Index and Guest Tests That G Consumes} for the second. Use \hyperref[src:Smooth-G]{Preservation of Triangle Projection Estimates} in \textbf{both} columns.
\end{itemize}

\subsubsection{1. Actual inputs}\label{src-local:Lower4:actual-inputs}

Keep \(\delta_+=10^{-927},\lambda_+=10^{-1857},\sigma_{0,+}=10^{-1862}\), the half-endpoint lower bounds and original-count rounding. Thus \(\sigma_0/\lambda\ge5\cdot10^{-6}\) and \(\delta\le10^{-14}\). Write \(d=\lambda_-\sigma_{0,-}=10^{-3719}/4>10^{-3720}\) and use \(\gamma_F=d^4>10^{-14880}\). In the table each integer \(x\) denotes the exact parameter \(10^{-x}\). As before take \(\sigma_{1,-}=\sigma_{1,+}/2\).

\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
Parameter & Crossing F & Earlier F \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\sigma_{1,+}\) & 10260 & 15820 \\
\(\gamma_E\) & 20530 & 41900 \\
\(\gamma_D\) & 20556 & 41926 \\
\(\Gamma=\gamma_A\) & 20596 & 41966 \\
\(a\) & 35500 & 56900 \\
\end{longtable}

In both cases use \(c=\xi=\min(a/100,\Gamma b_*/(10^8(D+1)))\) in A--B. These are not the atom thresholds.

\begin{itemize}
\tightlist
\item
  For the first column of (CF), \(10^{-6}d^2\delta_->10^{-8374}\), \(10^{-60}\gamma_F d\delta_-^2>10^{-20516}\) and \(10^{-6}\sigma_{1,-}^2>10^{-20527}\). We have \(d\le\delta_-^2/100\). For the other column, \(\chi>10^{-8368}\) gives \(\chi\sqrt{\gamma_F/(10^5L_F)}>10^{-15811}\) and \(\chi\delta_-^2\sigma_{1,-}^2/10^4>10^{-41870}\), as well as \(\gamma_E<\gamma_F/100\).
\item
  In each column the two next tolerances are \textbf{exactly} (RP), \(h_E=10^6\gamma_D,\ h_D=10^{14}\Gamma\). The prior tolerances (TD), (TE) do not have to hold; their support and size parameters do. The minimum residual ratio in the two-block calculation follows from the actual \(\sigma_0/\lambda\) range.
\item
  The density floor \(p_->10^{-3714}\) gives \(p_-^4>10^{-14856}\) and \(p_-\le\min(\delta_-,\lambda_-)\). We have \(\Gamma\le\sigma_{1,-}\). The (RA) allowance \(\Gamma p_-^4/(10^5(D+1))\) exceeds \(10^{-35458}\) and \(10^{-56828}\), respectively. In both cases \(\beta>10^{-4644}\), \(\beta^4\delta_-/10^9>10^{-19520}\) and \(\Gamma\le\beta/10^4\). Thus all other (TA) bounds also hold.
\end{itemize}

\subsubsection{2. Thresholds, including auxiliary ones}\label{src-local:Lower4:thresholds-including-auxiliary-ones}

The two \(U=200/a\) values are below \(10^{35503}\) and \(10^{56903}\). Multiplying these exponents by 134 gives precisely the two stated comparisons. By (SL), \(\log\Pi\le U^{111}\). The reciprocal of \(b_*\) is less than \(10^{105914}\) for either case by \(16(3714+928)+2(15821)=105914\), hence \(1/c=1/\xi<10^{148000}<U^5\); the rest of \(B_*\) besides \(\Pi\) has the same bound. Thus (1)'s \(B_*^{20}\) fits as well.

With \(k_D=5,\ k_E=8\), the lower bounds \(\tau_D\ge10^{-3715},\tau_E\ge10^{-3721},\zeta_D>10^{-9100000},\zeta_E\ge10^{-372100}\) from \CalRef{3} still hold, and each \(h_0=h\zeta>10^{-10\,000\,000}\). Thus the same arithmetic comparison in \CalRef{2} §3 applies to both (D1) calls. The single-power bound \(m=N-1\ge10^{16800000000000000}\) there covers all other conditions again, including (TA-size), (TD-size), (F1), (S1), the additional size test in (CF) and (RP-size): for example \(50(6+3721+41926)<2\,300\,000\) bounds the reciprocal-scale exponent in the last one, and \(d^{-350000}\le10^{1302000000}\). These comparisons hold for both calibrations at every larger order. \(\square\)


\subsection{Stock-and-tilt calibration}\label{src:Lower3}
For this manuscript's whole family of trees of at most \(n\) edges each and total size at most \(n(2n+1)\), the following lower sufficient threshold replaces \CalRef{2}: \FitDisplay{
                         n\ge 10^{10^{82\,544\,402}}.
} This is a bound on the edge cap of a guest. All size conditions below use host order \(N=2n+1\) unless explicitly stated otherwise. No assertion about the missing orders follows from the comparison.

\subsubsection{1. Stock and the physical margin}\label{src-local:Lower3:stock-and-the-physical-margin}

Keep the argument of \hyperref[src:Cutoff-map]{First-cutoff} §1 with the following replacements. For \(\Gamma_C=10^{-920}/4\), \emph{C: Rescaling the Aggregate Stock Without Changing the Packing Criterion} covers the case of total excess core at most \(\Gamma_C n^2\) for \(n\ge10^{1800}\). Otherwise the same reduction gives the leaf or path stock with \(\theta=10^{-923}<\Gamma_C/162\). The S argument may be used with \(\delta_S=\theta/100\), \(\epsilon_S=10^{-24}\delta_S^9\), \(U_S=200/\epsilon_S<10^{8352}\). Even the original S bounds \(10^{336}\delta_S^{-144}\) and \(\lceil\exp(U_S^{1500})\rceil\) fit: \(8352\cdot1500=12\,528\,000\).

For P, strengthen the \textbf{available kernel margin} in \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates} and \hyperref[src:Path-AB]{Reserve and Parity Correction} to \FitDisplay{
           \kappa=\theta/10 .
} This uses the additional restriction \(\lambda\le\delta_-^2/100\) already imposed in D. Indeed retain \(\delta_+\le\kappa/1000\). In the notation of \emph{Integration of Partial-Embedding Estimates}'s P calculation, \(S\ge\theta\), and (1) of \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion} supplies the unchanged \(S/3\) margins on allowed arguments before the tilt. The estimate there for insertion exclusions uses \(\min(\theta,10^{-3})\) as before. Moreover \FitDisplay{
 \|J'_g-J_g\|_\infty\le600\lambda^2/S^2
 \le .06\,\delta_+^4/\theta^2
 \le 6\cdot10^{-18}\theta^2 <\kappa/100 .
} Thus the marginals still have the stated gaps \(\kappa\) from zero and two, and the permitted joint densities remain positive, even with the exceptional-source normalization error \(<\omega\). The same transition, slot and pair inequalities apply: in particular \(r\ge.49S\), \(p\le33\lambda^2\le\kappa/50\), \(\delta_++10\lambda+a+2/N\le\kappa/50\), and \((2-\kappa)(n+1)/N\le1-\kappa/3\). The admissible tilted marginals and the reciprocal normalized-tag inputs therefore still fit \(U=\max(10^5,200/a,100/\kappa^4)\). The path pool inequality \(2\lambda<\theta/6\) also holds. All later path calculations use these margins or the exposed arrays, not the old cubic expression for \(\kappa\). This is why borrowing the square restriction from D early in the proof permits the larger stock parameters.

\subsubsection{2. Rejoining the path branch}\label{src-local:Lower3:rejoining-the-path-branch}

Use the entire list of arguments, orders, matchings and conventions in \CalRef{2} §1, including \emph{Short Local Pin Rounding and a Smaller Bulk Envelope} with exponent 134 and \emph{Carry Only the Index and Guest Tests That G Consumes} with \(l=5\). Replace the upper endpoints by \FitDisplay{
 \delta_+=10^{-927},\quad\lambda_+=10^{-1857},\quad
 \sigma_{0,+}=10^{-1862},\quad\sigma_{1,+}=10^{-146100}.
} Again take half each as the lower bound and round the actual counts down. Thus in particular \(\lambda_+\le\delta_-^2/100\), \(\sigma_{0,+}\le\lambda_-/10^4\). Put \(d=\lambda_-\sigma_{0,-}=10^{-3719}/4>10^{-3720}\). Use \FitDisplay{
\begin{array}{c|cccccc}
 &\gamma_F&\gamma_E&\gamma_D&h_D&\Gamma=\gamma_A&a\\\hline
 &d^{74}&10^{-302500}&10^{-389000}&10^{-464000}&10^{-464100}&10^{-616000}.
\end{array}
} Retain \(c=\xi=\min(a/100,\Gamma b_*/(10^8(D+1)))\) for A--B.

\begin{itemize}
\tightlist
\item
  \textbf{G,F.} In (T1) take \(s=\sqrt d\). Then \(\gamma_F>10^{-275280},\ \chi=(d/2)^2\delta_->10^{-8368}\). Hence \(\chi\sqrt{\gamma_F/(10^5L_F)}>10^{-146011}>\sigma_{1,+}\). Also \(\chi\delta_-^2\sigma_{1,-}^2/10^4>10^{-302430}\), and \(\gamma_E<\gamma_F/100\).
\item
  \textbf{E.} In (TE) we have \(\tau_E\ge10^{-3721}\), \(Q_E\le10^{37240}\), \(\zeta_E\ge10^{-372100}\). The two upper bounds on \(\gamma_D\) are at least \(10^{-388154}\) and \(10^{-126610}\), so use \(h_E=10^6\gamma_D/\tau_E^3\).
\item
  \textbf{D.} In (TD) we have \(\tau_D\ge10^{-3715},Q_D\le10^{37180},\zeta_D>10^{-9100000}\). The denominator on the \(\gamma_D\)-dependent bound on \(h_D\) is below \(10^{74380}\), and \(\tau_D/Q_D^3\ge10^{-115255}\). The denominator for \(\Gamma\) is below \(10^{26}\).
\item
  \textbf{A--C.} Here \(p_->10^{-3714}\), \(\delta_->10^{-928}\), \(\sigma_{1,-}>10^{-146101}\), hence \(b_1>10^{-83560}, b_3>10^{-149815}, b_*>10^{-385042}\). The small factor in (TA) thus exceeds \(10^{-615784}\). We have \(\beta>10^{-4644}\) so \(\Gamma\le\beta/10^4\), \(\beta^4\delta_-/10^9>10^{-19520}\). The remaining conditions of (TA) follow directly.
\end{itemize}

Here \(U=200/a<10^{616003}\). Consequently (SL) holds under \CalRef{3} since \(616003\cdot134=82\,544\,402\). Again \(\log\Pi\le U^{111}\), and \(1/c=1/\xi<10^{850000}<U^2\), so (1)'s auxiliary \(B_*^{20}\) also fits. Both scaled-reserve floors \(h_0\) exceed \(10^{-10\,000\,000}\); all the arithmetic comparison bounds of \CalRef{2} §3 hold with these parameters, with smaller reciprocal upper bounds. In particular the same single-power threshold there covers (D1), (TA-size), (TD-size), (F1), (T1), the explicit power conditions in (TE), active versus original counts and the rounding intervals. This proves the comparison for every larger \(n\). \(\square\)


\subsection{Second quantitative refinement}\label{src:Lower2}
For the same family as in \hyperref[src:Cutoff-map]{First-cutoff}, the revised proof in this manuscript suffices for all integers \FitDisplay{
                       n\ge 10^{10^{984\,096\,402}}.
} The guest edge cap is \(n\), and the host order is \(N=2n+1\). This replaces the sufficient bound in \hyperref[src:Smaller-cutoff]{Smaller-cutoff}; neither assertion decides all smaller orders. This is a sufficient threshold for these arguments, not a claimed optimum.

\subsubsection{1. Which arguments are used}\label{src-local:Lower2:which-arguments-are-used}

Retain the whole-family split, the small-core case and the leaf case from First-cutoff §1. The path case retains \(\theta=10^{-3623}\). Use the physical supply and budget of \hyperref[src:Path-AB]{Reserve and Parity Correction}, the revised bulk experiment \emph{Short Local Pin Rounding and a Smaller Bulk Envelope}, and \emph{Smaller A-B Error Cost: Trim Within the Tested Support} for the transfer to C. In particular, use the original marks and the raw, not trimmed, protections in the bulk experiment. The common matching lemma is unchanged.

Use \emph{Carry Only the Index and Guest Tests That G Consumes} at \(l=5\) in \hyperref[src:Stage-C]{Pairing the Host Vertices}, \emph{A Smaller Stage D Interface}, \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss}, \emph{A Larger Correction Stock at F}, followed by \emph{Effective Stage G with Telescoping Projections} in place of the former G parameters. The restricted tests, not an implication from low-order tests to full-order ones, allow \FitDisplay{
 D=10,\quad L_C=L_D=L_E=L_F=5,\qquad k_D=5,\quad k_E=10 .
} Both D and E use the \textbf{scaled reserve} choice of \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss} §1. In particular these choices maintain the guest test on up to five relevant indices via the full old test on up to ten labels, and the two site masks on any marked index are still tracked. The final chest uses at most four constraints in total. All quotas use the former full order \(N\); index membership on the paired sets uses \(m=N-1\). No path is excused by an error allowance.

\subsubsection{2. Parameters and comparisons}\label{src-local:Lower2:parameters-and-comparisons}

Take the actual values by rounding down \(N\) times the following upper endpoints and dividing by \(N\); take half each upper endpoint as its lower bound: \FitDisplay{
 \delta_+=10^{-10877},\quad\lambda_+=10^{-21757},\quad
 \sigma_{0,+}=10^{-21762},\quad\sigma_{1,+}=10^{-1720000}.
} These satisfy the old stock constraints, including \(\lambda_+\le\delta_-^2/100\), \(\sigma_{0,+}\le\lambda_-/10^4\) and \(\delta_+=\kappa/1000\), where \(\kappa=\theta^3/10^5\). Put \(d=\lambda_-\sigma_{0,-}=10^{-43519}/4>10^{-43520}\), and take \FitDisplay{
\begin{array}{c|cccccc}
 &\gamma_F&\gamma_E&\gamma_D&h_D&\Gamma=\gamma_A&a\\\hline
 &d^{74}&10^{-3560000}&10^{-4640000}&10^{-5540000}&10^{-5550000}&10^{-7344000}.
\end{array}
} Use \(c=\xi=\min(a/100,\Gamma b_*/(10^8(D+1)))\) for the two A--B auxiliary tolerances, distinct from the parameters in the atom experiment.

\begin{itemize}
\tightlist
\item
  \textbf{G,F.} The scale in (T1) is \(s=\sqrt d<10^{-6}\). Here \(\gamma_F>10^{-3220480}\), \(\chi=(d/2)^2\delta_->10^{-97918}\). Thus \(\chi\sqrt{\gamma_F/(10^5L_F)}>10^{-1708161}>\sigma_{1,+}\), and \(\chi\delta_-^2\sigma_{1,-}^2/10^4>10^{-3559680}>\gamma_E\); also \(\gamma_E<\gamma_F/100\). These give (TF).
\item
  \textbf{E.} Use (TE) with \(\tau_E\ge10^{-44000}\), \(Q_E\le10^{441000}\), \(\zeta_E\ge10^{-4400000}\). Its two upper bounds on \(\gamma_D\) are at least \(10^{-4574011}\) and \(10^{-1499006}\). Set \(h_E=10^6\gamma_D/\tau_E^3\).
\item
  \textbf{D.} Here \(\tau_D\ge10^{-43515}\), \(Q_D\le10^{435180}\) and \(\zeta_D>10^{-107000000}\), since the exponent in (TD)'s support floor is \(12k_D=60\). The denominators \(10^5 k_D^2 2^{6k_D}Q_D^2\) and \(10^9(D+1)^3 2^{4k_D}\) are below \(10^{870383}\) and \(10^{26}\). The choice of \(h_D\) also satisfies \(h_D\le\tau_D/Q_D^3\). This verifies (TD).
\item
  \textbf{A--C.} Since \(p_-=7\lambda_-^2>10^{-43514}\), \(\delta_->10^{-10878}\), \(\sigma_{1,-}>10^{-1720001}\), we have \(b_1>10^{-979060}\), \(b_3>10^{-1763515}\), \(b_*>10^{-4527842}\). In particular the small factor in (TA), \(\Gamma\delta_-^2\min(b_1,b_3)/(10^9(D+1)^2)\), exceeds \(10^{-7335284}\). Also \(\beta>10^{-54394}\), hence \(\Gamma\le\beta/10^4\), and \(\beta^4\delta_-/10^9>10^{-228500}\). This verifies (TA), including the other upper bounds on \(a\), and gives the requisite bulk margins.
\end{itemize}

\subsubsection{3. All remaining sizes}\label{src-local:Lower2:all-remaining-sizes}

Here \(U=200/a<10^{7344003}\). The sufficient bulk threshold (SL) is covered because \(134\cdot7344003=984\,096\,402\) and \(\exp(x)<10^x\) for \(x>0\). In \emph{Reserve and Parity Correction} (1), \(\log\Pi\le U^{111}\) by (SL); the other entries in \(B_*\) are below \(U^2\), including \(1/c=1/\xi<10^{10080000}\). Thus \(B_*^{20}\le N\). The unchanged S branch uses only \(48\,978\,000\) in the outer comparison.

For both matching calls \(h_0=h\zeta>10^{-114000000}\), \(k\le10\). The arithmetic bounds of \emph{A Closed Envelope for the Path Route Through F} §2 with comparison values \(R=10^{1000000}, L=20\) apply, since \(h_0\ge R^{-264L}, Q\le R^{30}, k\le4L\). As in Smaller-cutoff §3, both modified (D1) requirements therefore hold once \(m\ge10^{16800000000000000}\). That \emph{single} power suffices also for (TA-size), (TD-size), \(m\ge(10^5/\gamma_D)^{20}\), \(N^{.4}\ge2/\sigma_{1,-}\), (F1) and (T1): for instance the right sides of the two tenth-power tests are below \(10^{221000000}\), \(B\) of Stage F exceeds \(10^{-1100000}\), and \(s^{-700000}\le10^{15232000000}\). All are below \CalRef{2}, uniformly for all larger orders. \(\square\)


\subsection{First quantitative refinement}\label{src:Smaller-cutoff}
\textbf{Within this manuscript}, the full family in \hyperref[src:Cutoff-map]{First-cutoff} is covered for every integer \FitDisplay{
              n\ge 10^{\,10^{31\,800\,004\,500}} .
} The parameter \(n\) is the edge cap of a guest; the host order is \(N=2n+1\). The unverified smaller orders remain separate. This reduces the sufficient upper bound without claiming a lower bound on its attainable size. Keep the baseline files: the changes concern the actual tolerances entering the path proof, not just the coarse majorant in \emph{A Closed Envelope for the Path Route Through F}.

\subsubsection{1. Common choices and chain}\label{src-local:Smaller-cutoff:common-choices-and-chain}

Use the family split, C branch and S branch of \hyperref[src:Cutoff-map]{First-cutoff} §1 unchanged. Their largest displayed exponent in this scale is \(48\,978\,000\), below \CalRef{1}. In the P branch keep \(\theta=10^{-3623}\). For \FitDisplay{
 \delta_+=10^{-10877},\quad\lambda_+=10^{-21757},\quad
 \sigma_{0,+}=10^{-21762},\quad\sigma_{1,+}=10^{-2800000}
} use half the displayed endpoint as the fixed lower bound and use \(x=\lfloor Nx_+\rfloor/N\) for each actual value. The same stock and rounding checks apply, in particular \(\lambda_+\le \delta_-^2/100\) and \(\sigma_{0,+}\le\lambda_-/10^4\).

Set \FitDisplay{
  L_F=L_E=L_D=8,\qquad L_C=24,\qquad D=72.
} Use \hyperref[src:Path-AB]{Reserve and Parity Correction}, \hyperref[src:Stage-C]{Pairing the Host Vertices}, \emph{A Smaller Stage D Interface} with the \textbf{scaled reserve} option, \emph{Scaled Reserves and a Smaller Stage E Tolerance Loss}, \emph{A Larger Correction Stock at F} and \emph{A Wider Input Window for Effective Stage G}. The tuned notes modify their linked original proofs. The auxiliary path count on each side uses the original \(N\), not the active \(N-1\); membership tests still omit the spent vertex. No change to the exact block budgets is made.

\subsubsection{2. Checks of the tolerances}\label{src-local:Smaller-cutoff:checks-of-the-tolerances}

Take \(d=\lambda_-\sigma_{0,-}=10^{-43519}/4>10^{-43520}\), and set \FitDisplay{
\begin{array}{c|ccccccc}
 &\gamma_F &\gamma_E &\gamma_D & h_D & \gamma_A & a & c=\xi\\\hline
 \text{value} &d^{124}&10^{-5720000}&10^{-6800000}&10^{-7700000}
             &10^{-7710000}&10^{-21200000}&a/100.
\end{array}
}

\begin{itemize}
\tightlist
\item
  \textbf{F,G.} We have \(d^{124}>10^{-5396480}\) and \(\chi=(d/2)^2\delta_->10^{-97918}\). Hence \(\chi\sqrt{\gamma_F/(10^5 L_F)}>10^{-2796162}>\sigma_{1,+}\). Also \(\chi\delta_-^2\sigma_{1,-}^2/10^4>10^{-5719700}\), so the \(\gamma_E\) bound holds. The density and degree bounds in \emph{A Wider Input Window for Effective Stage G} apply, since \(\sigma_{0,-}\le\lambda_-\) and \(d^{1/8}\le10^{-8}\).
\item
  \textbf{E.} Take \(k_E=16\), \(\tau_E,Q_E,\zeta_E\) from (TE). Then \(\tau_E\ge10^{-44000}, Q_E\le10^{441000},\ \zeta_E\ge10^{-7040000}\). The two bounds on \(\gamma_D\) in (TE) are at least \(10^{-6734012}\) and \(10^{-1499006}\), respectively. Use \(h_E=10^6\gamma_D/\tau_E^3\).
\item
  \textbf{D.} Here \(k_D=8\), \(\tau_D\ge10^{-43515}\), \(Q_D\le10^{435180}\), \(\zeta_D\ge10^{-300000000}\) from (TD) and the product of the four lower endpoints divided by 100 raised to power 96. Since \(10^5k_D^2 2^{6k_D}Q_D^2<10^{870383}\) and \(10^9(D+1)^3 2^{4k_D}<10^{26}\), \(h_D,\gamma_A\) satisfy (TD). The further \(h_D\le\tau_D/Q_D^3\) and \(\gamma_A\le10^{-5}/D\) are immediate.
\item
  \textbf{A,B,C.} We have \(p_-=7\lambda_-^2>10^{-43514}\), \(\delta_->10^{-10878}\), and \(\sigma_{1,-}>10^{-2800001}\). Thus \(\beta>10^{-54394}\), \(\epsilon=\beta/100\) allows the chosen \(\gamma_A\), and \(b_*>10^{-13432450}\), using \(144(43514+10878)+5600002=13432450\). The bound \(\gamma_A b_*\delta_-^2/(10^9(D+1)^2)\) in \emph{Reserve and Parity Correction} exceeds \(10^{-21164220}\). Every other bound on \(a\) is larger than our choice too: \(\beta^4\delta_-/10^9>10^{-228500}\), \(\kappa=10^{-10874}\), \(\lambda_->10^{-21758}\). This verifies existence of the physical slack used in \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates}.
\end{itemize}

\subsubsection{3. Finite-order checks}\label{src-local:Smaller-cutoff:finite-order-checks}

Here \(U=200/a<10^{21200003}\), so \CalRef{1} covers \(\lceil\exp(U^{1500})\rceil\) exactly because \(21200003\cdot1500=31\,800\,004\,500\). By \emph{Integration of Partial-Embedding Estimates}'s estimates, \(\log\Pi\le 4\log U+U^{132}+U^{260}+2<U^{261}\) in \emph{Reserve and Parity Correction} (1). All other entries of \(B_*\) are at most \(U\), so its twentieth power is covered as well.

In both path matching calls \(h_0=h\zeta\ge10^{-310000000}\) and \(k\le16\). Apply just the \textbf{arithmetic bounds} of \emph{A Closed Envelope for the Path Route Through F} §2 with comparison values \(R=10^{1000000}\) and \(L=20\), not its old parameter choices. Indeed \(h_0\ge R^{-264L},\ k\le4L,\ Q\le R^{30}\), precisely the hypotheses used there to bound \(Z,\mu\) and the matching constants. Thus \(m=N-1\ge R^{2100000 L^3}=10^{16800000000000000}\) suffices for both modified (D1) bounds. This is well below \CalRef{1}: the last display is a \emph{single} power of ten. The same single-power bound covers (TD-size), \(m\ge(10^5/\gamma_D)^{20}\), \(N^{.4}\ge2/\sigma_{1,-}\), rounding, (F1) and (G+). For example the right-hand side in (TD-size) is below \(10^{608000000}\), \(B\) of Stage F exceeds \(10^{-1100000}\), and \((d^{1/8})^{-700000}\le10^{3808000000}\). All inequalities persist for every larger order, uniformly over the rounding intervals.


\subsection{One explicit sufficient cutoff for the joined argument}\label{src:Cutoff-map}
\textbf{Claim within this proof manuscript.} Take \FitDisplay{
        E=1\,360\,000\,100\,000\,000,\qquad
        n_0=10^{\,10^{E}} .
} For every integer \(n\ge n_0\), the estimates below suffice simultaneously for packing any finite family of trees of at most \(n\) edges each and total size at most \(n(2n+1)\) into \(K_{2n+1}\). The order in this display is the \textbf{guest edge cap}, not the host order \(N=2n+1\). This is a sufficient upper estimate, not a lower bound on the first true case, and it certifies no additional smaller order. It depends on the proofs linked below, not on an assumption that independent scrutiny or formal verification has been completed.

\subsubsection{1. A common stock parameter}\label{src-local:Cutoff-map:a-common-stock-parameter}

On the original family set \(\Gamma_C=10^{-3620}/4\). If the total excess core \(\sum_T\max(s(T)-1,0)\) is at most \(\Gamma_Cn^2\), where \(s\) counts nonleaves, \emph{C: Larger Aggregate Window by a Strong Forest Coloring and Explicit Rescaling} applies since \(n\ge10^{7200}\). Otherwise the \emph{aggregate reduction} supplies more than \(\Gamma_C n^2/54\) distinct leaf parents \textbf{or} that many pairwise disjoint bare 17-paths (disjoint in each guest). Either stock exceeds \(\theta nN\) since \(N\le3n\) and \FitDisplay{
                  \theta=10^{-3623}<\Gamma_C/162 .
} The alternative refers to the entire family; there is no separate host or reserve for another subfamily. Padding and joining at leaves are reversible by restriction. In the leaf case the factor-eight merger loss is included in \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates}; in the path case the central 13-edge subpaths avoid any identified leaves.

\textbf{S.} Use \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates} with \(\delta_S=10^{-3625}\), \(\epsilon_S=10^{-24}\delta_S^9\), \(U_S=200/\epsilon_S<10^{32652}\), and \hyperref[src:Effective-S-terminal]{Quantitative Leaf Completion}. In host order the two bounds are \(10^{336}\delta_S^{-144}=10^{522336}\) and \(\lceil\exp(U_S^{1500})\rceil\). Both are below \(n_0\), since \(32652\cdot1500=48\,978\,000<E\) and \(\exp(x)<10^x\) for \(x>0\).

\subsubsection{2. Compatible path parameters}\label{src-local:Cutoff-map:compatible-path-parameters}

\textbf{P.} Use the following fixed \textbf{upper} endpoints: \FitDisplay{
 \delta_+=10^{-10877},\quad \lambda_+=10^{-21757},\quad
 \sigma_{0,+}=10^{-21762},\quad \sigma_{1,+}=10^{-68000000}.
} For each take \(x_-=x_+/2\) and the actual value \(x=\lfloor Nx_+\rfloor/N\); \(N\ge 2/x_+\) in each case. Use \FitDisplay{
 L=L_F=L_E=20,\quad L_D=40,\quad L_C=240,\quad D=720.
} Then \(\kappa=\theta^3/10^5=10^{-10874}\), \(\delta_+=\kappa/1000\), \(\lambda_+\le\min(\delta_-/100,\delta_-^2/100)\), \(\sigma_{0,+}\le\lambda_-/10^4\), and \(\sigma_{1,+}\le\sigma_{0,-}/10\). The lower endpoints, not the rounded values, determine the next constants. Set \FitDisplay{
 r=\lambda_-\sigma_{0,-}^2=10^{-65281}/8>10^{-65282},
 \qquad \gamma_F=r^{1040}>10^{-67893280}.
} For \hyperref[src:Stage-F]{Stage F}, \(\chi=(\sigma_{0,-}\lambda_-/2)^2\delta_-=10^{-97915}/128>10^{-97918}\). Hence the required upper bound \(\chi\gamma_F/(10^5L)>10^{-67991205}\) indeed permits \(\sigma_{1,+}\). This checks that the small stock for correcting degrees is also large enough for earlier stages at the order considered.

Use equality in each successive minimum or upper bound specified by \emph{A Closed Envelope for the Path Route Through F}: first \(\gamma_E\) in F, then \(\gamma_D\) and \(h_E\) in \hyperref[src:Stage-E]{Stage E}, then \(h_D,\gamma_A\) in \hyperref[src:Stage-D]{Stage D} and \hyperref[src:Path-AB]{Reserve and Parity Correction} §1, then \(a,c,\xi\) there. Thus the tolerances are chosen \textbf{backwards} and the embeddings are performed \textbf{forwards}. In particular the physical slack in \hyperref[src:Bulk-integration]{Integration of Partial-Embedding Estimates} is this \(a\), not \(\epsilon_S\). For the P branch use its tilted law, the real parity rows, and \hyperref[src:Stage-C]{Stage C} after AB. Neither the old asymptotic hierarchy nor the earlier design threshold is an extra hypothesis: the local proofs replace each stage, using \hyperref[src:Path-PN]{Matching for Prescribed Paths} for both outer and side-constrained path packings.

\subsubsection{3. One order for every gate}\label{src-local:Cutoff-map:one-order-for-every-gate}

In \emph{A Closed Envelope for the Path Route Through F}, \(R=2\cdot10^{68000004}<10^{68000005}\). Consequently \FitDisplay{
  R^{10^6L}<10^{68000005\cdot20000000}=10^E,\qquad
  \left\lceil \exp(R^{10^6L})\right\rceil\le n_0 .
} That estimate includes the two matching thresholds in \textbf{active order} \(N-1\), the common atom bound and all intervening thresholds including rounding. It is sufficient by \(N=2n+1>n_0\). For \hyperref[src:Effective-G]{Quantitative Triangle Completion} the three additional lower bounds in (G1) have maximum at most \(10^{45697400002}\): use \(65282\cdot700000=45\,697\,400\,000\), \(\delta_-\ge10^{-10878}\) and the bound for \(\gamma_F\). In particular the \textbf{chest order} \((N-1)/2+\sigma_0N\) is at least \(r^{-700000}\). The tolerance \(20L_F\gamma_F\le r^{1032}\) and order \(L_F=20\) give the common-neighbour hypotheses of \hyperref[src:Orientation]{Orientation of the Physical Blocks} and \hyperref[src:Vortex]{Nested Triangle Completion}. The local triangle counts from the latter, not just the edge totals, supply \hyperref[src:Fourth-role]{Assignment of the Guest Role}. Every three-edge request left by F is then completed in its own guest.

All inequalities are uniform in the rounding intervals and apply for \textbf{every} larger \(n\). The outstanding finite range does not disappear because the new bound is explicit. In particular if only \(n\le5\) has been separately certified, the untreated range for this argument is \(6\le n<n_0\).



\endgroup

\input{companion-arguments.tex}

\end{document}

%% file: companion-arguments.tex
\clearpage
\section{Three estimates for the enlarged aggregate-core criterion}
\label{app:requested-core-proofs}
Here are the complete source arguments used in
Proposition~\ref{prop:sharp-core}. The broader sampling range supplies
the regular-block input; the intermediate and final donor calculations
are distinct substitutions in the same construction.
\subsection{Regular Blocks with a Broader Sampling Range}\label{src:Larger-regular-41}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-regular-41.md}\par\smallskip\noindent\emph{Regular tiles with a broader sampling window}\par\smallskip
This verifies the \textbf{regular-block lemma only}, with the same output and notation as \hyperref[src:Larger-regular-43]{Larger-regular-43} (LR43). It does not count the forced intermediate exceptions or supply either endgame. For \(n\ge10^{1800}\) take \FitDisplay{\eta=2.5\cdot10^{-4},\quad
 \gamma=8.5\cdot10^{-33},\quad T=\lceil4\gamma n\rceil,\quad
 \beta=4\cdot10^{-15},\quad b=2\lfloor\beta n/2\rfloor,\qquad
 \delta=1.2\cdot10^{-5}.} Use width \(3.3\cdot10^{-6}n\). Then the number of regular exceptions is below \(6.07\cdot10^{-8}n\); all remaining tiles still pay every internal edge, with both degree families in \(t\pm\delta t\) and a reserved factor of degree \(\lfloor.65t\rfloor\) for actual mean \(t\). Use the same four-owner, nine-pool, primary and fallback construction, with \FitDisplay{\begin{aligned}
 \rho&=2\cdot10^{-14},&\theta_h&=10^{-17},&z_m&=\rho^8,\\
 C_g&=8\cdot10^8,&A_0&=5\cdot10^{-7}n,&e&=7.5\cdot10^{-10},\\
 \lambda&=9.8\cdot10^{-12},& K&=302,&\alpha&=.001.
 \end{aligned}} Use the LR43 sample-only trigger with \(.755\sigma q\) primary choices, instead of \(.915\sigma q\). Keep all route caps, the bad trigger, and the densities \(.08,.001\) in diffuse pools and full masks in the concentrated case.

\subsubsection*{1. Covering and prefix estimates}

As \(2^{22}A_0>2n\), at most 25 flags suffice, counting the three nondyadic classes. The same rank and bucket bounds, since \(\theta_h\) is unchanged, give pruning and short-group cost at most \FitDisplay{(\lfloor 2/(3.3\cdot10^{-6})\rfloor+1)25b+10^{388}
       <6.07\cdot10^{-8}n.} The width is below \(\eta n/8\); the size ratios to the mean lie in \(1\pm6.6\cdot10^{-6}\). The inequalities \FitDisplay{4\theta_h n+b\le4.04\cdot10^{-15}n<\rho n/2,
 \qquad 4\theta_h n+T+4t/C_g<.021 A_0} give the old diagonal spare and now the interval \([.979A,2.021A]\) for both the adjusted demand and its mean in a nontiny dyadic class. This retains the \([-3\mu_j,.8\mu_j]\) offset bound of \hyperref[src:Dyadic-C]{Dyadic-C}. In sampled concentrated classes the old \(.27t\) lower bound still holds, since the host cap gives \(\le.011t\) sample and \(4/C_g<10^{-8}\).

In a diffuse block \(4/C_g=250000\rho\), so the global \(10^6\rho\) mean-error allowance still pays the omitted weight and rounding. The ordinary mean exceeds \(.918t\): in units of \(bt\) the heavy family costs at most \(.05+2\rho/b\), owners at most \(.0303\), and sample plus remaining losses below \(.0011\) using the actual \(\alpha+2\rho\) sample. The bound \(.115t\) per guest and pool holds since \(1.01/9+4006\rho+4/C_g<.115\), and the sample there is \(<1.0001\alpha t/9\). The owner design, sample availability and all four permutation tests are unchanged. The two-label mean still uses at most \(1.001t\). The mask estimates retain \(z_m^2 b>10^{-256}n^{.9}\), \(\sigma e/2>z_m\) and \FitDisplay{.08b(e^2/(1000\log n))^{26}>n^{.36}} for \(k_*=\lceil10\log(1000\log n/e^2)\rceil\); the last bound is easier than in LR43.

Through a putative first stop the sample primary saturated fraction is now at most \(3.02/80+2\alpha/.01=.23775\), below the triggered lower requirement \(.244\sigma q\) in the primary mask. The bad saturated fraction remains \(\le7.03/30\) against \(.259\sigma q\). The all-cuts bound with normalized gap \(.005\sigma\) gives at most \(z_m q/(.005\sigma)<10^{-105}q\) guests using fallback per role and pool, even if the final saturated set is chosen adaptively. Their total charge per coordinate in its original units is at most \(4.01\cdot10^{-105}q\); the old fallback caps thus exclude fewer than \(10^{-95}q\) positions, preserving \(.99\sigma' q\) choices. All crossing charges for both routes remain as before.

The good subtypes now have \(0\le j\le30\), since \(2^{30}>C_g\). Through the first crossing the total charge in each relevant normalization is at most \FitDisplay{17\cdot8.1+2(2^{31}-1)(5e+2\rho)+93+43+10+1
        <301<K .} Keep the receiving-pool charge of \hyperref[src:Larger-regular]{Larger-regular}, which uses only \(.115t\) of each conflicting guest. With \(T/b<8.51\cdot10^{-18}\), the two base estimates are \FitDisplay{10(T/b)(1+K+600+201K)<5.25\cdot10^{-12},\qquad
 10(T/b)(2K+2+70K+K^2)<9.62\cdot10^{-12},} both strictly below \(\lambda\). Also \(11KT<10^{-10}b\). This closes the prefix induction without relying on a subsequent balance assertion.

\subsubsection*{2. Expansion, balance, and payment}

Every sample choice still has at least \(.99\cdot.001q\) possibilities, so the small-set coefficient \(24000h/b\) works as before. For \(10^{-6}b<h\le b/2\) the primary predictable mass is bounded by \FitDisplay{\frac{1.001\alpha t}{.755\sigma b}
     (\sigma h^2+z_m b^2)<.664\alpha th.} The fallback cost is below \(2\alpha t\cdot10^{-105}b<.001\alpha th\). With the combined coefficient .68 the large-set chord at .2 gives \FitDisplay{.68(\exp(.2)-1)-.16<-.009,\qquad .009\alpha/(2\rho)>100.} These retain the same small- and large-set simultaneous sample expansion \(.2\alpha th\).

For subsequent deterministic subtypes keep the LR43 weighted reach and adjustment rule, since \(r_0=5\cdot10^{-17}<\sigma e/15,\ 2z_m/(\sigma r_0)<e,\ \lambda<\sigma e/6,\ 2\lambda/\sigma<.327e\). The monotonicity error stays \(<2.4et\), the upper excess stays \(<38et\) diffuse or \(<4et\) concentrated, and the omitted-adjustment errors still have coefficients \(.5,120\), respectively. For the subsequent random family \(1.02\cdot3.2\lambda/(\sigma-2\lambda)<.534e\); the remaining \(z_m,\rho^4\) terms in \hyperref[src:Fallback-masks]{Fallback-masks} are below \(10^{-48}\) in normalized units. Hence the \(.6et\) predictable and \(2et\) total errors apply, with the same two-label coefficient below .089. Neither subsequent rule uses the changed sample trigger.

Including the tiny class, the total host error in units of \(t\) is at most \FitDisplay{\max(124\cdot31,40\cdot62)e+50/C_g+6.6\cdot10^{-6}
 +10^{-6}+10^6\rho+100\rho
 <1.057\cdot10^{-5}<.9\delta .} The guest error fits as well, and \(2T+2b<.1\delta t\). The diffuse ordinary weight per host exceeds \(.90t\) by \(.918-.011-40\cdot31e>.90\). Use the unchanged owner and ordinary Hall arguments with \(k\tau<.001\) at \(k=\lceil10\log(1/\tau)\rceil,\ \tau\le2\rho\), and the same concentrated diagonal payment. The nonsampled reserve still uses the diagonal spare. The sampled reserve at \(z=12\delta\) has \(.35z\ge4\delta\) and \(.65z=9.36\cdot10^{-5}<2(.2\alpha)/3-2\delta\). This proves the claimed output. \(\square\)
\subsection{Donor Reserves at the Intermediate Core Scale}\label{src:Far-reserve-41}
\noindent\emph{Archival source: }\nolinkurl{proof/Far-reserve-41.md}\par\smallskip\noindent\emph{Aggregate-core stock \(10^{-41}\) with the same donor pools}\par\smallskip
Use \hyperref[src:Larger-regular-41]{Larger-regular-41} for the exact regular-block lemma, with \(\gamma=8.5\cdot10^{-33}\), \(\eta=.00025\), \(\delta=1.2\cdot10^{-5}\), \(b=2\lfloor4\cdot10^{-15}n/2\rfloor\), width \(3.3\cdot10^{-6}n\), and fewer than \(6.07\cdot10^{-8}n\) regular exceptions. Use \hyperref[src:Far-reserve-43]{Far-reserve-43} (FR43) with these substitutions. At \(n\ge10^{1800}\) let \FitDisplay{\gamma_L=10^{-18},\quad T_L=\lceil4\gamma_Ln\rceil,\quad
 \gamma'=T_L/n<4.001\cdot10^{-18},\quad
 \epsilon=\gamma_L/128,\quad \Gamma_C=10^{-36}/512 .} The aggregate-core theorem then applies up to \(\Gamma_C n^2\) total excess nonleaves. The two-tier normalization forces at most \(\Gamma_C n/(4\gamma)<5.745\cdot10^{-8}n\) additional exceptions, so \(f<1.182\cdot10^{-7}n\). This gives \(\Gamma_C/162=10^{-36}/82944>10^{-41}\), not a bound on the S or P orders.

\subsubsection*{1. Donor, passive, and low-forest budgets}

Keep the FR43 pools \(h_{\rm far}\ge3.4\cdot10^{-6}n,\ h_{\rm near}\ge.0058n\), overshoot below \(b\), and the near-only \(.475n\) prior / \(.975n\) final \(W_0\) caps. The larger blocks leave the same donor supply, \(s<3.53\cdot10^{-6}n\) far and \(s<.006803n\) near, and the same donor ratios. In particular near the term \(F/5+(6.01\eta/.475)n+.662f+.001q+10^{-13}n\) remains \(<.003564n<.625h\). The minor donor terms are \(15T_L+b+J(3.3\cdot10^{-11})f+2500\gamma'f<10^{-13}n\) in \(W_0\) and \(401|D|+15T_L+b<10^{-13}n\) in \(W_D\). The latter and \(Y\) retain their original separate choices and degree caps.

Take \(B_*=2.1\cdot10^{-13}n,\ a=1.02\cdot10^{-13},\ B^\dagger=2.1\cdot10^{-9}b\). Then \(6bB_*/B^\dagger=.0006n\) exactly. With \(D_0=64,D_1=64/\gamma_L,\ p\le1.01\epsilon n<\gamma_Ln/100\) we have \(D_1p\le.505n,\ D_1<an<B_*/2,\ D_0p<B_*\) and \(2\epsilon n/a<1.532\cdot10^{-7}n<h_{\rm far}/20\). The remaining normalized forest bounds are \(4\epsilon n/B_*<1.49\cdot10^{-7}\), \((2D_0p/\alpha+2p+1)/n<6.5\cdot10^{-14}\) for \(\alpha=(1000D_0)^{-1}\), \(2D_0^2p/(.03n)<2.2\cdot10^{-15}\), and \(2D_0 n^{-1/3}<130\gamma_L\). Each stays within the original margin, with the same safe-pair and private-candidate rules.

\subsubsection*{2. Selected, spread and assisted finishes}

Keep \(J=10^4,\xi=1/J,H=300\); use \(K_0=6.5\cdot10^{15}\). Small sites cost at most \(K_0T_L<.02601n\), bad-degree sites at most \(.02n\), and a guest has at least \(n/2-T_L\) leaves when the cell argument is used. After both halvings the good independent weight class still exceeds \(.113n>.1n\). With \(q\le9p/8\), \(Jp<7.9\cdot10^{-17}n,\ 3\cdot10^6q<2.7\cdot10^{-14}n\), and \(((H+18)+8(J+102))/K_0<10^{-10}\); use the FR43 split of those prefixes.

At the selected stop the core degree coefficient \(100\gamma'[409+8(J+200)]<3.3\cdot10^{-11}\), and the moving-guard coefficient \(200\gamma'(10^{10}+1)<8.01\cdot10^{-6}\). Thus fixed-label blocked donor-child weight is below \(6.6\cdot10^{-5}m^2\) and the extra light injectivity weight below \(3.3\cdot10^{-11}(309)m^2\). The two original light pair means (the earlier-\(y\) term using \(3.3\cdot10^{-11}m+1\) and the earlier-\(x\) term using \(409m\cdot309/(.333K_0)\)) still sum to below \(.01m\).

In the spread step raise the prior \textbf{donor-only} incidence threshold to \(10^{-9}d\). Its total is at most \(100\gamma'101pd\), so fewer than \(.000809d\) donors are excluded since \(p\le20d\). One update costs \(101p/K_0\le3.11\cdot10^{-13}d\), leaving at most \(1.001\cdot10^{-9}d\) edges barred at the parent, still below the \(10^{-8}d\) budget on combined label exclusions. The fixed-label omitted weight is at most \(20000\gamma' p(101p+1200p)<2.083\cdot10^{-9}dp\): the total spread core incidences \textbf{at that label} and the donor's separate \(1200p\) child-weight cap do not increase. Thus all spread sample, \(100p\pm.001p\) final load and \(p\)-factor comparisons still apply.

For assisted donors raise the prior threshold to \(10^{-5}q\); fewer than \(.000121d\) donors are excluded and one update costs at most \(4.62\cdot10^{-10}q\). The parent now excludes fewer than \(1.001\cdot10^{-5}q\) centers. In Aggregate-core §3.2 the guard and prior-outgoing-count tests lose at most \(3d\le q/3\); the other prior weight, injection and parent exclusions still leave more than \(.65q\) choices. This does not change the actual star forest, which spends no donor edge, nor the distinct small-assisted override.

When the three cells are used \(m>6.6\cdot10^{15}\). Use the FR43 \(c_m=1212m/\max(K_0,m^{.875})+2\) and its endpoint-convexity/decrease argument. The crossover \(m_*=K_0^{8/7}=1.1800515\ldots\cdot10^{18}\) has \(\mathcal B/m<.010296\), while at \(6.6\cdot10^{15}\) the ratio is \(<.001\). Thus eligible heavy choices exceed \(.32m\); the fixed-label loss \(309(.010296)m^2+6.6\cdot10^{-5}m^2<3.182m^2\) leaves the same \(\mu_H+22m,\mu_H-20m\) envelope. There is no light trial below the crossover. At and above it the old light deviation works since its starting exponent exceeds \(99.85>\log(800m_*^2)\), the latter below \(89.91\). The stop is excluded and the prior \(363m\) upper, \(259m\) lower, \(20m\) overlap and \(238m>230m\) Hall coverage remain valid.

\subsubsection*{3. The exact common return}

The early palette has both degrees below \(4.292\cdot10^{-5}n\) from \(363m\) with the separate \(q,p\) charges; its lists still exceed \(.49n\). Far the enlarged regular \(\delta\) requires the degree bound \((2-.20\eta)n\), since \FitDisplay{(1+\delta)(1+\eta/4)+(1-\eta/2)<2-.20\eta.} The degree fits the actual list by \(s+4.292\cdot10^{-5}n<.20\eta n\). Near the FR43 \(.99n\) split and all \(.975n\) or separate donor caps are unchanged; the list counts charge only the heads already used by the same guest and the actual tail. No change occurs in the separate \(Y,W_D\) lists.

Now \(\ell>4.98\cdot10^{14}\); the FR43 row perturbation \(.002\eta n\) gives exponent greater than 191 at this endpoint, enough for the same union. Safe degree and second-share tests are stronger. The exact mean-row bound still omits \(\delta t_i\), so the FR43 integral capacities \(.05\eta b\) far and \(.0107b\) near, the adjusted share ranges and the safe near upper cutoff \(.325b\) remain unchanged.

Far the actual first-graph mean satisfies \FitDisplay{P_i\ge t_i-s-2.5b-(.56t_i+.011n)>.41t_i} since \(t_i\ge n/2\). In pure VL the fair-direction estimate is at least \(.5(t_i-s-2.5b)-.01n\), up to negligible rounding, also \(>.41t_i\). Consequently the first-matching deficit is below \(d_f=4.68\cdot10^{-5}\) even including rounding, by \((\delta+2s/n+5b/n)/.41<4.65\cdot10^{-5}\). Since \(d_f<.189\eta\), undamaged chunks fit; on safe damaged chunks \(k\ge(\eta/6)b\) affords \(6\cdot10^{-5}\) tolerance and \(B^\dagger<(6\cdot10^{-5})(\eta/6)b=2.5\cdot10^{-9}b\). Near the pointwise excess is \(\delta t_i+s+2.5b<.006816n\); with \(P_i>.352n\) the relative deficit is still below \(.0195\), as required for NS's \(.02\) damaged-list recoloring. The undamaged and pure VL near cases remain within their previous slack. The modular cycle, prescribed-size recolorings, second regular Galvin payments, and unpacking every guest are unchanged. \(\square\)
\subsection{Enlarged Aggregate-Core Allowance}\label{src:Far-reserve-39}
\noindent\emph{Archival source: }\nolinkurl{proof/Far-reserve-39.md}\par\smallskip\noindent\emph{Aggregate-core allowance \(2.10\cdot10^{-39}\)}\par\smallskip
This modestly strengthens the C bound of \hyperref[src:Far-reserve-41]{Far-reserve-41}. It does \textbf{not} assert a new trichotomy or a particular common stock for S and P. Use precisely the same regular \hyperref[src:Larger-regular-41]{Larger-regular-41}, with all geometry and tolerance parameters unchanged. For \(n\ge10^{1800}\) replace only the two-tier large-core threshold and total excess allowance by \FitDisplay{\gamma_L=1.04\cdot10^{-18},\quad T_L=\lceil4\gamma_Ln\rceil,\quad
 \gamma'=T_L/n<4.161\cdot10^{-18},\quad
 \epsilon=\gamma_L/128,\qquad \Gamma_C=2.10\cdot10^{-39}.} We have \(\Gamma_C\le\gamma_L\epsilon/4=2.1125\cdot10^{-39}\). The forced exceptions are at most \(\Gamma_Cn/(4\gamma)<6.177\cdot10^{-8}n\), so using the existing regular bound the full count is \(f<1.225\cdot10^{-7}n\). It suffices to check the changed constants of FR41, as follows.

\begin{itemize}
\tightlist
\item
  Keep the same whole-block \(h_{\rm far}=3.4\cdot10^{-6}n+O(b)\) and \(h_{\rm near}=.0058n+O(b)\), and the same disjoint heavy/small and near \(Y,W_D,W_0\) donor schedules. The far heavy loss \(4f+b<.15h\), small loss \(8.862f+.001q+10^{-13}n<.33h\), and near choice bound \(.003564n<.625h\) still hold. The same bounds \(s<3.53\cdot10^{-6}n,\ s_{\rm near}<.006803n\) follow from \(|U_0|\le4.01\eta n\) and the unchanged disjoint reserved sets. Minor \(W_0\) donor terms with \(J(3.5\cdot10^{-11})f\) in place of \(J(3.3\cdot10^{-11})f\), and \(W_D\) terms with the new \(T_L\), are still \(<10^{-13}n\).
\item
  Keep \(a,B_*,B^\dagger\) and the two-way \(.0006n\) forest exclusion. The slightly larger ordinary mass has \(2\epsilon n/a<1.594\cdot10^{-7}n<h_{\rm far}/20\), \(4\epsilon n/B_*<1.55\cdot10^{-7}\), \((2D_0p/\alpha+2p+1)/n<6.8\cdot10^{-14}\), and \(2D_0^2p/(.03n)<2.3\cdot10^{-15}\). Here \(p\le1.01\epsilon n<\gamma_Ln/100\), \(D_1=64/\gamma_L,\ D_0=64,\ \alpha=(1000D_0)^{-1}\); the bounds \(D_1p\le.505n,\ D_1<an<B_*/2,\ D_0p<B_*,\ 2D_0 n^{-1/3}<130\gamma_L\) persist. No cut or raw palette is altered.
\item
  Keep \(J=10^4,\xi=10^{-4},H=300,K_0=6.5\cdot10^{15}\). Now \(K_0T_L<.02705n\), so after the bad-degree \(.02n\) loss and two halvings the good class still has weight \(>.113n>.1n\). The selected-stop physical coefficient is \(100\gamma'[409+8(J+200)]<3.5\cdot10^{-11}\), and the moving-guard coefficient \(200\gamma'(10^{10}+1)<8.33\cdot10^{-6}\). These replace the two FR41 bounds. The corresponding fixed-label blocked donor-child weight is at most \(7\cdot10^{-5}m^2\), and the light pair mean remains \(<.01m\). In the spread step the fixed-label omitted weight is at most \(2.166\cdot10^{-9}dp\), and with prior donor cap \(10^{-9}d\) the donor-choice loss is \(<.000841d\). The single-update, \(1.001\cdot10^{-9}d\) label-edge, and \(10^{-8}d\) total label eligibility bounds are unchanged. In the assisted step the \(10^{-5}q\) cap excludes fewer than \(.000126d\) donors; the prior center edge and injection bounds and hence \(.65q\) choices remain. The cyclic and assisted preliminary charges remain \(Jp<8.3\cdot10^{-17}n\) and \(3\cdot10^6q<2.8\cdot10^{-14}n\); no star-forest or perfect matching count changes.
\item
  The fixed lower \(m>6.4\cdot10^{15}\) in the three-cell step extends the short-weight endpoint of the FR41 convexity proof only. At that endpoint \(\mathcal B/m<.001\) and its unchanged crossover still gives \(\mathcal B/m<.010296\). The slightly larger fixed-label loss \(309(.010296)m^2+7\cdot10^{-5}m^2<3.182m^2\) leaves the same heavy envelopes; neither class threshold nor light starting exponent changes. Thus the same completed \(363m,259m,20m\) demand and overlap bounds pay precisely the same edges. In the early lists both loads are below \(4.447\cdot10^{-5}n\), since the largest is \((10^{10}+1)q+363m+(J+200)p\). The lists still exceed \(.49n\) and \(s+4.447\cdot10^{-5}n<.20\eta n\), as required by the FR41 far donor degree. The near \(.99n\) split, exact remaining means, flow capacities, \(P_i>.41t_i\) far and \(P_i>.352n\) near, actual degree deficits and two damage caps therefore retain every FR41 argument.
\end{itemize}

Thus the strengthened numeric allowance preserves the full C conclusion, with no unused demands or edges. Any proposed split at this allowance must separately verify its new S/P stock thresholds and their terminal input comparisons. \(\square\)

\clearpage
\section{Five estimates for ordinary matching and the two terminal routes}
\label{app:requested-noncore-proofs}
The following five source arguments give the estimates named in
Section~\ref{sec:effective}. At height \(11.15\), apply the earlier
height-\(11.60\) statements only with the indicated replacements. In
particular, the proof at a smaller order does not invoke the earlier
height as an extra hypothesis, or assume a weighted list bound from a
count of possible partners.
\subsection{Light-Pair Expansion}\label{src:Expanding-light}
\noindent\emph{Archival source: }\nolinkurl{proof/Expanding-light.md}\par\smallskip\noindent\emph{Expand only the light pairs}\par\smallskip
This adjusts the ordinary matching proof of \hyperref[src:Split-rates-123]{Split-rates-123} (SR) and \hyperref[src:Moving-ceiling]{Moving-ceiling} (MC). It assumes the actual laws, initial degrees, signed comparisons, short bridges, opportunities and conditional repair bounds at the new height. It supplies neither geometry, adaptive prices, true marked columns nor terminal inputs. Put \FitDisplay{\begin{gathered}
 U=10^{224},\qquad U^{11.60}\le N\le10^{8100},\quad v=\log N<U^{.020},
 \qquad T=U^{-4.40}N/v,\\
 w=2.43,\quad\eta=U^{-w},\quad\zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil<U^{2.439},\quad B=2K+2<U^{2.441},\\
 X=8.5\cdot10^{41},\qquad Y=10^{85},\qquad Z=2X^2<U^{.376}.
 \end{gathered}} Use SR's actual upper \(2(Z/N)^t\) for \(t\) prescribed positions before support deletion, with the single secondary tag retained if prescribed and otherwise omitted. Use the stepwise version of \hyperref[src:Balanced-interior]{Balanced-interior} (BI) on P. Its size-cut, pairing, tilt and point calculations do not need \(w\ge2.60\) here: \(100X<K\), the global counts must still hold and the bound (4) there is \(<U^{2.632}/N\), since \(6400K/S<U^{2.631}\) and \(\zeta K<2\cdot10^6\). Require the genuine (S) of \hyperref[src:Matching-seventeen]{Matching-seventeen} for the retained secondary tags on admissible slots. All degrees and maximum conditional point bounds here refer to the actual laws; coincidences previously prohibited cannot be made legal.

\subsubsection*{1. The clocks and normalized bounds}

Use \(b_H=U^{-b}/v,\ b_L=U^{-l}/v,\ b_{\rm des}=U^{2.20}/N\). Take the rows \FitDisplay{\begin{array}{c|ccccc}
 & b & l & c &\nu_0&d_{\rm rep}\\ \hline
 {\rm P}&4.008&8.900&1.980&1.965&1.935\\
 {\rm S}&3.848&8.740&1.900&1.885&1.855 .
 \end{array}} With \(\nu=U^{-\nu_0}\), \(\lambda=U^{-7.9}\), \(J=\lceil c\log U/\lambda\rceil\) keep \(S_0=1,\ \beta_j=U^{-c}S_j^{-.82}\), \(S_{j+1}=s_jS_j,\ s_j=1-\lambda(1+\beta_j)\). Thus \(U^c\le S_J^{-1}<U^{c+.001}\), \(\beta_j<U^{-.34}\), \(s_j^{-B}<2,\ J\lambda<3\log U\), by the same first crossing as SR.

Normalize a list of \(a\) tokens by multiplying its current weight by \(S_j^{a-1}\). Use the original global classification and the localized heavy bound with \(\min(1,m_i(z)/T+U^{-2.445})\) as multiplier of \(b_H\) for the actual anchor incidences \(m_i(z)\). Use \(b_{\rm des}\) for the restricted pair. \textbf{Only for an ordinary light pair} use \FitDisplay{C_j=b_L S_j^{-1/4}.\quad\text{(1)}} Thus the actual heavy and light maxima are respectively \(b_H/S_j,\ b_L/S_j^{5/4}\), the latter still smaller than the former. The initial thresholds hold: \(8Z<U^{.381}\), \(4.40-b\ge.392\), \(2Y/T\ll U^{-2.445}\); the two light starts are \(U^{2.632}/N\) on P and \(U^{2.828}/N\) on S by BI and SR's respective latest-name counts. For the latter use \(512[(K+Y)Z+(1+\zeta K)YZ^2]<U^{2.828}\). Indeed \(2.632+8.900+.020+\log_U8<11.60\) and \(2.828+8.740+.020+\log_U8<11.60\). The prescribed bound \(2YZ/N<b_{\rm des}/4\) remains. Keep the weighted support deletion from \hyperref[src:Local-heavy-credits]{Local-heavy-credits}: \(KZ/T\ll1,\ BU^{-2.445}<1\) and the same all-order expansion apply. In the heavy extension ratio the triple uses \textbf{unexpanded} leading scale \(b_L\), so the divisor gives \(b_L/(b_H U^{-2.445})=U^{-2.447}\).

For lengths \(3\) to \(99\) retain all MC lists and status parts. With \(d=t-i\) as there, use leading scale \(b_L\) or \(b_{\rm des}\), times \(N^{-\alpha}\), where \FitDisplay{\alpha=.18(a-2)+.22(d-1)\le .58d-.22.\quad\text{(2)}} There are two exceptions, both \textbf{ordinary} triples with \(d=1\): the atom, slot and attachment on one ordinary name; and the two slots and internal edge on two ordinary names. Use \(\alpha=.15\) on these parts only. The status makes these static classifications. On deleting any token in either type, every ordinary name is still specified: an attachment still displays its ordinary end if its slot is deleted. In the two-slot type each pair is globally light, since an ordinary name cannot be a guest anchor; in the one-slot type the slot-attachment pair can be heavy. Neither type creates a new ordinary name on entry from a pair.

\subsubsection*{2. Starting ratios}

For fixed parts the generic ratios are bounded by \FitDisplay{U^{P_t}vN^{-d+\alpha},\qquad
 U^{2.822t-4.25}N^{-(t-1-\alpha)},\qquad
 P_t=9.290+2.822t.} Use \(16KZ<U^{2.822}\), \(32Y/(K U^{2.20})<U^{-4.25}\). The same position savings as in SR apply, using \(K_i\le K\) on P. Write \(R=11.60\).

\begin{itemize}
\tightlist
\item
  For the two exceptions use \(2YZ/N\) and \(404Z^2/N\) by (S) and the specified-position estimate; compare \(R(.85)>8.900+.756+.020+\log_U(4\cdot404)\). All other \(d=1\) starts use the fixed-attachment saving: \(R(.64)>8.900+.380+.752-4.40+\log_U(4\cdot2^{10})\).
\item
  At \(d=2,i=1\) use \(R(1.60)>P_3+.020\) at three, \(R(1.24)>P_3-4.86+.020\) at four and five by the \(O(NK)\) counts, \(R(1.06)>P_3-4.86-4.40\) at six by \(6KT\). At \(i=0\) there is no sextuple; \(R(1.24)>P_2-2.43+.020\) at five by the attachment, and \(R(1.42)>P_2+.020\) at shorter lengths. At \(i=2\) only a triple occurs; the ordered edge gives \(R(1.60)>P_4-2.43+.020\).
\item
  At \(d=3,i=0\) use \(R(1.66)>P_3+.020\) through seven and \(R(1.48)>P_3-2.43+.020\) at eight by an attachment. At \(i=1\) use the compulsory slot and ordered edge above six, \(R(1.48)>P_4-4.86+.020\), and \(R(1.84)>P_4+.020\) otherwise.
\item
  At \(d=4,i\le1\) use \(R(2.08)>P_5+.020\) through nine; \(R(1.90)>\max(P_4,P_5-4.86)+.020\) at ten by the slot and ordered edge when \(i=1\). At \(d\ge5,i\le1\) use \(R(2.32)>P_6+.020,\ .42R>2.822\). At \(i=2,d\ge3\) use \(R(.60d+.40)>P_{d+2}+.020\).
\item
  Restricted: use \(R(.24)>2(2.822)-4.25\) at two names; \(R(.42t-.78)>2.822t-4.25\) from three.
\end{itemize}

These comparisons retain the factor-four initial margins.

\subsubsection*{3. Growing pairs in the stopped proof}

Use MC's ignored-update calculation, in the original law through the first failed entrance. The drift multiplier is at most \FitDisplay{\exp\{8\lambda(2b_H/S_j+B^2b_L/S_j^{5/4})\}\,C_j/C_{j+1}} for a ceiling \(C_j\). This quotient is at most one in (1); the positive bit jump stays at most \(4\lambda\). In (M) of \hyperref[src:Marked-pairs]{Marked-pairs} put \(\bar b_L=b_L/S_j^{5/4}\). Use \(\sum_{j<k}\lambda S_j^{-q}\le S_k^{-q}/q\) for \(q>0\), by \(s_j^{-q}\ge 1+q\lambda\).

The new-name and same-name gains in (2) are \(.40,.18\), including all exits from the two exceptions. For entries to the exceptions \textbf{from light pairs}, the bound on the coefficient in MC §3 is instead \(27 S_j^{-3/4}N^{-.15}\), by (1). Its sum is at most 500, by the no-new-name observation. The only heavy entry to an exception has the same sum bound and maximum \(27U^{-2.447}S_j^{-1}N^{-.15}\). Other heavy entries have the divisor \(U^{-2.447}\), maximum \(27U^{-2.447}S_j^{-1}N^{-.18}\) and sum at most \(B\). Thus the cumulative variance of a low test is bounded by \FitDisplay{10^8\{U^{-.218}+2U^{-.107}+2U^{-.254}
                       +U^{-2.20}+U^{-1.48}/v\}.} Indeed \(R(.40)-2.441-1.981=.218\), \(R(.18)-1.981=.107\), \(R(.15)-.75(1.981)>.254\), \(R(.15)+2.447-1.981>2.20\), and \(l-2(2.441)-1.25(c+.001)>1.48\) in both rows. The displayed constant covers the square split in MC with the additional exceptional part and the \(4/3\) summation factor. The cumulative positive drift is below \(1/8\); the one-sided estimate at \(1/4\) beats \(10^4v\).

Above 99 use the induced tests of MC §4 with \FitDisplay{\alpha_j=.18a+(.535-.02j/J)(t+u).} Here \(K<N^{.211}\), and the weaker restricted initial comparison \(R(.105t-1.895)>1+.376t\) holds from \(t=49\). Each added survival factor fits \(S_J^{-1}N^{-.18}\le U^{-.107}\). The single-position gain is at least \(.18+.515-.211>.48\); \(2+.18(97)-18-49(.515-.211-.22)<-2.65\) pays the length-99 boundary, charging the actual atom and positions. Since \(v\ge R\log U,\ J\lambda<3\log U\), the contraction \(1-.05\lambda t\) holds, and \FitDisplay{(20/t)\{96B S_J^{-1}N^{-.48}
                   +4B^2 b_L/S_J^{5/4}\}<U^{-1.10}/t .} The same positive-jump bound pays the union grouped by \(t\).

\subsubsection*{4. Unit and signed credits}

The growth in (1) cannot simply be ignored here. On entry \(B^2b_L/b_H<U^{-.010}\) using the \textbf{initial} scales. The ignored-unit drift and variance of \hyperref[src:Continuous-credits]{Continuous-credits} are bounded at each prefix \(k\), respectively, by \FitDisplay{48 b_H/S_k^{5/4},\qquad 450 b_H/S_k^{5/4}.} This follows by summing the per-round expressions with the actual maxima, including the same classified slot credit of \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits} §1, where \(q_y^{-1}\le B\) and all partners are light. For a general unit the light mass in one mark is at most \(B b_L/S_j^{5/4}\), and the localized heavy sum still fits \(1020v b_H/S_j\) including the factor two and the light part. For a classified slot the jump is at most \(2B b_L/(q_y S_j^{5/4})\). Hence the common jump bound through \(k\) is \(U^{.04}b_H/S_k^{5/4}\). At \(\beta_k/64\) the variance and jump ratios are at least \FitDisplay{\frac{vU^{.048}}{4096\cdot450}S_k^{-.39},\qquad
 \frac{v}{64}U^{b-.04-c-.43(c+.001)} .} The last power is above 1.09 and both ratios divided by four exceed \(1000v\). The drift is smaller than this tolerance. No conditioning on a unit remaining active is used.

For signed or support tests \FitDisplay{\lambda N/B>N^{.10},\quad 2304\lambda B<1,\quad
  600J\lambda B^2N<U^{4.91}N,\qquad 8B^2<U^{4.89}.} The centered tolerance \(U^{-2.45}N\) gives exponent \(>N/U^{9.84}>N^{.15}\). The simultaneous-hit term in the signed drift uses the \textbf{maximum}, still \(b_H/S_j\), not \(b_H/S_j^{5/4}\). Thus \FitDisplay{15 U^{-c}/.18+40B\lambda+11b_H/S_J+176J\lambda^2<\nu/10,
 \qquad 10U^{-c}<\nu/10 .} Keep the true weighted repair inputs. Then \(2.2\cdot10^5\nu<.042U^{-d_{\rm rep}}\) and \(\Pi\le J\lambda U^{2.20}+2XU^2<U^{2.22}\).

For P assume the actual qualified and bare \hyperref[src:Pair-vacancies]{Pair-vacancies} inputs with \(Q_{\rm def}=10^{-433}\) and the two exceptional allowances \(2U^{-3.085}N\) as in SR. The initial payment satisfies \FitDisplay{r_0^{\rm pay}\le Q_{\rm def}+S_J+2U^{-c}/.18+4B\lambda
                      <1.01\cdot10^{-433}.} At tolerance \(10^{-688}N/2\) the exponent exceeds \(10^{120}\) since \(11.60(224)-4.91(224)-1376-\log_{10}32>120\). The summed covariance is bounded per \(N\) by \(b_L/S_J^{5/4}+32J\lambda^2\), negligible even with \(2(1+J\lambda)U^{-3.085}\) added. Hence the same one-hole estimate \(10^{-432}m'+10^{-683}N\) on a list of size \(m'\), and two-hole and deterministic omission bounds each \(10^{-683}N\), hold. The marked and true spending comparisons still require separate proofs. \(\square\)
\subsection{Local Attachment-Weighted Credits}\label{src:Local-heavy-credits}
\noindent\emph{Archival source: }\nolinkurl{proof/Local-heavy-credits.md}\par\smallskip\noindent\emph{Local heavy credits with attachment-weighted support}\par\smallskip
This is an ordinary-matching \textbf{unit-credit} refinement. It does not supply the new exposure geometry, higher-list hierarchy, tighter backup overlap bounds or P entrance arithmetic. Use the actual ordinary laws and link/role estimates of \hyperref[src:Global-links]{Global-links} (GL) and \hyperref[src:Short-bridges]{Short-bridges}, not their earlier order cutoffs in place of the explicit comparisons below. Assume \FitDisplay{U\ge10^{218},\qquad U^{32}\le N\le10^{8100},\qquad v=\log N,
 \quad T=U^{-12}N/v,\quad X\le U^{.188},\quad
 K=\lceil100U^5\rceil,\quad B=2K+2<U^{5.011}.} Keep the actual continuation bound \(2U(X^3/N)^j\) for every prescribed \(j\)-set of positions in an atom. At a specified first ordinary position of a two-ended atom the secondary tag is absent, by Short-bridges. With its actual conditional message normalizers, this removes the factor \(U\) in the one-position bound for a primary attachment. The bound on a secondary attachment stays \(2UX^3/N\). The finite upper bound on \(N\) can be handled by J33 above its cutoff, not by asserting that the new numerical estimates apply at all orders.

\subsubsection*{1. Local heavy-pair ceilings}

Fix a guest \(i\). For each occupied host label \(z\) of one of its structural ordinary anchors, let \(m_i(z)\) be the number of its attachments to ordinary atom positions, including both primary and secondary roles; otherwise use zero. The anchor embedding is injective within the guest, and distinct attached atoms use distinct first branches. Thus \(0\le m_i(z)\le T\) and \(\sum_z m_i(z)\le N\).

A global heavy pair consisting of \((i,y)\) and \(yz\) fixes the anchor at \(z\) and the attachment position inside every contributing atom. Each primary contribution is at most \(2X^3/N\): the secondary tag is in an unspecified continuation if present at all. At most two attachments are incoming secondary links to this anchor, and each costs at most \(2UX^3/N\). In this way, without averaging any special tag at a fixed pair, \FitDisplay{W^{\rm H}_{(i,y),yz}(0)
                 \le 2X^3(m_i(z)+2U)/N .} Here \(U/T\ll U^{-5.2}\), since \(N\ge U^{32}\) and \(\log N\le N^{.00065}\). Also \(8X^3<U^{.65}\) with ample slack for the \(2U/T\) term. This starting mass is below one quarter of \FitDisplay{b^{\rm H}_{(i,y),yz}
 =b_H\min(1,m_i(z)/T+U^{-5.2}), \qquad b_H=U^{-11.35}/v .\quad\text{(Hloc)}} For the saturation at one, use \(m_i(z)\le T\) and the same estimate with \(m_i(z)=T\). In a light pair use \(b_L=U^{-22.35}/v\) from the separate hierarchy. The GL heavy classification is global.

\textbf{Propagation interface.} In taking ratios from a localized pair to an ordinary higher-list ceiling, the ordinary extension retains the normalizing numerator \(b_L\). Thus division by (Hloc), whose smallest factor is \(U^{-5.2}\), gives \FitDisplay{b_L/b^{\rm H}_{(i,y),yz}\le U^{-5.8}.} Every subsequent survival factor and initial ratio in the higher lists is unchanged. In particular relative estimates for a light pair's extensions remain valid upper bounds for these next-order extensions after division by the localized heavy ceiling. Check any exceptional triple or other sparse extension with its actual normalization and support, not by a claim about a global maximum codegree. This note assumes the resulting first-entered-round hierarchy, including (Hloc), so no localized cap is inferred from an initial test alone.

\subsubsection*{2. Cap weighted link support without a new physical charge}

After the anchors and ordinary laws are fixed, set \(a_i(z)=m_i(z)/T\). For each atom law and each guest \(i\), expand \FitDisplay{\mathbb E\exp\bigg(\sum_{\text{ordinary positions }p}a_i(r_p)\bigg)
   \le 1+2U\big[(1+(\mathrm e-1)X^3/T)^K-1\big]
   \le 2U\exp(2KX^3/T) <3U .} Indeed \(e^{a_i(z)}-1\le(\mathrm e-1)a_i(z)\), and in each product term sum the true all-order probability over the prescribed host names, using \(\sum_z a_i(z)\le N/T\). The very small \(KX^3/T\) follows from \(N\ge U^{32}\); there is no repeated cost of the secondary reciprocal. Erase any candidate with ordinary-label sum \(>500v\) for some \(i\). Its discarded mass per atom is at most \(6U N^{-499}<N^{-400}\). The restriction is valid for all guests even if the hyperedge belongs to another guest. Including its at most two attachment anchors yields \FitDisplay{\sum_{z\in H(f)} a_i(z)\le500v+2
       \quad\text{for all allowed }f,\ i .} Use the fractional-input argument of \hyperref[src:Link-neighborhood-cap]{Link-neighborhood-cap} §2: discarding without renormalizing improves every upper pressure; initial atom degrees and signed references change by negligible amounts covered by the same centered/drift slack. This is before matching, applies to the same ordinary resources, and neither changes raw bits nor restricts true backup placements.

Fix the tested token \(u\) for a unit observable. If \(u=(i,y)\) is a slot, the heavy partners in \textbf{any} mark \(f\) are distinct edges \(yz\) with the indicated anchors \(z\), even when \(f\) belongs to a different guest. Hence their total active pair mass is at most \FitDisplay{(500v+2+B U^{-5.2})\, b_H/S_j} by (Hloc), using the actual entrance state. If \(u=\{y,z\}\) is a physical token, a mark lives in one guest and can include at most two heavy slots, one at either endpoint. If \(u\) is an atom token it has no heavy partners. The remaining light mass in any mark is at most \(Bb_L/S_j\). Thus the one-step auxiliary unit-credit Doob jump is at most \FitDisplay{1020v\,b_H/S_j < U^{.04} b_H/S_j.} The factor two allows the same one-step inflation as CC. A removal coin meets one token and satisfies the same bound. The last inequality uses \(v\le8100\log 10\), so \(1020v<1.903\cdot10^7<U^{.04}\). This argument is deterministic on each entered round, including the first failed one; it does not choose a sparse family after the marks.

\subsubsection*{3. An x12 credit schedule and its scope}

Use the following deterministic schedule, at the matching rate \(\lambda=U^{-10.9}\): \FitDisplay{\beta_j=U^{-5.60}S_j^{-.82},\quad
  S_{j+1}=S_j(1-\lambda(1+\beta_j)),\quad S_0=1,\quad
  J=\lceil5.53\log U/\lambda\rceil,\quad \nu=U^{-5.50}.} The same deterministic first-crossing argument now gives \(U^{5.53}\le S_J^{-1}<U^{5.531}\), \(\beta_j\le U^{-1}\), and \(J\lambda<U^{.02}\). The ordinary unit variance proof still gives \(U^{.04}b_H/S_k\) through prefix \(k\); indeed \(B^2 b_L\le U^{.022}b_H\) and \(256+64U^{.022}<U^{.04}\). The jump just proved replaces the old \(U^{5.02}b_H/S_k\). For centered tolerance \(t_k=U^{-5.60}S_k^{-.82}/64\), the variance and jump ratios, respectively, are bounded below by \FitDisplay{\frac{v}{4096} U^{.11}S_k^{-.64},
             \qquad \frac{v}{64} U^{5.71}S_k^{.18}
                           \ge \frac{v}{64}U^{4.714}.} Absolute drift \(8U^{.03}b_H/S_k\) is still \(<t_k\). A fourth of the smaller ratio exceeds \(1000v\); this pays all the same unit tests and prefix unions and prevents a first credit failure.

Conditional on the separate actual higher-list hierarchy and on the bounded signed/test supports of \hyperref[src:Support-weighted-exposure]{Support-weighted-exposure}, the same two-exposure proof uses centered tolerance \(U^{-5.75}N\) instead of \(U^{-6.20}N\). The jump \(U^{10.03}\), total variance \(U^{20.10}N\) and actual support counts are unchanged, hence the exponent exceeds \(N/U^{31.7}>N^{.009}\). The discounted active-support bound remains \(H_k\le4S_kN+U^{-5.75}N\le5S_kN\) on every reached prefix. The centered error is below \(\nu N/100\). Also \(B\lambda<U^{-5.889}\) and the signed drift divided by \(N\) is bounded by \FitDisplay{\frac{15 U^{-5.60}}{.18}+40B\lambda+
              11b_H/S_J+176J\lambda^2 <\nu/10 .} The final conversion \(10U^{-5.53}<\nu/50\) pays still-active terms. Thus the same signed, vacancy and missed-mass conclusions hold at \(\nu\) before backup. With the genuine restricted pair ceiling \(U^{4.70}/N\) kept by the caller, the chronological proposal constant is \FitDisplay{\Pi\le J\lambda U^{4.70}+2U^4<U^{4.72}.} Indeed \(5.53\log U+\lambda+2U^{-.70}<U^{.02}\) already at the lower \(U\) and above, so \(N^{.3}\ge U^{9.6}>4\mathrm e\Pi^2\) even at \(r=32\).

The old uniform parent-first backup comparison now permits the crude incidence cap \((\nu+2U^{-5.25})N\) when its genuine pre-match and conditional tests hold: \(2X(10^4+10^5)\nu<U^{-5.25}/10\). This is sufficient only where the terminal budget permits that cap. In particular it does \textbf{not} on its own satisfy the P four-raw test or its signed entrance bounds at smaller \(U\); retain an independently verified relative-spending or tighter repair argument there. \(\square\)
\subsection{Status Lists with Moving Ceilings}\label{src:Moving-ceiling}
\noindent\emph{Archival source: }\nolinkurl{proof/Moving-ceiling.md}\par\smallskip\noindent\emph{A status refinement and a moving ceiling}\par\smallskip
This is a conditional ordinary matching lemma, replacing the numerical order of \hyperref[src:Matching-seventeen]{Matching-seventeen} (M17) and the upper hierarchy. Keep the same assigned atoms, two short-bridge promotions, genuine support bounds, true fractional pressures, public tests, status and chronological reserve assumptions, including the earlier (S) on eligible slots and pre-deletion continuation-one bounds. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{16}\le N\le10^{8100},\quad
 v=\log N<U^{.020},\quad 5.90\le x\le6,\quad T=U^{-x}N/v,\\
 3.18\le w\le3.32,\quad \eta=U^{-w},\quad
 K=\lceil100U^w\rceil\le K_+=\lceil100U^{3.32}\rceil<U^{3.329},\\
 B=2K+2<U^{3.331},\quad X\le U^{.188},\quad Y\le10^{85}.
 \end{gathered}} The true auxiliary reciprocal is \(Y\). No actual geometry, pressure, raw entry, or terminal comparison is inferred here.

\subsubsection*{1. Schedule and pairs}

Use the usual conditional survival rule with \FitDisplay{\lambda=U^{-7.9},\quad J=\lceil2.62\log U/\lambda\rceil,\quad
 S_0=1,\quad \beta_j=U^{-2.625}S_j^{-.82},\quad
 s_j=1-\lambda(1+\beta_j),\quad S_{j+1}=S_j s_j.} Thus \(S_J^{-1}<U^{2.621}\), \(\beta_j<U^{-.47}\), \(J\lambda<3\log U\), and \(s_j^{-B}<2\), by the same deterministic first-crossing calculation as M17. Take \FitDisplay{b_H=U^{-5.31}/v,\qquad b_L=U^{-11.98}/v,\qquad
 b_{\rm des}=U^{2.20}/N,\qquad \nu=U^{-2.61}.} For an ordinary pair use the global heavy test with the actual \hyperref[src:Local-heavy-credits]{local} multiplier \(\min(1,m_i(z)/T+U^{-3.34})\), or the light test as appropriate. The initial heavy bound holds by \(8X^3<U^{.59}\), \(2U/T\ll U^{-3.34}\); \(KX^3/T\ll1,\ BU^{-3.34}<1\) suffice for the earlier weighted deletion and \(1020v b_H/S_j\) unit jump. The extension divisor \(b_L/(b_H U^{-3.34})=U^{-3.33}\) will be accounted for explicitly. The true pre-deletion latest-name estimate of \hyperref[src:Matching-nineteen]{Matching-nineteen} is at most \FitDisplay{512[(K+Y)X^3+(1+10^4\eta K)YX^6]/N<U^{3.92}/N<b_L/8.} The designated pair has initial bound \(2YX^3/N<b_{\rm des}/4\).

\subsubsection*{2. Low orders with ordinary-label statuses}

Through length 99 use \textbf{all} lists. Keep the true ordinary pairs and designated pairs unpartitioned. For longer low lists partition the assignments through a list by the status of each host name displayed on it: ordinary or exterior anchor. The partition is static before matching. The ordinary subtests have normalized ceilings \(b_L N^{-\alpha}\), the restricted subtests \(b_{\rm des}N^{-\alpha}\); normalization is by \(S_j^{l-1}\) as usual. The restricted event, atom and designated slot are still required. For each part put \FitDisplay{\alpha=.171(l-2)+.219(d-1).\quad\text{(1)}} Here \(t\) is the number of ordinary names, \(i\) the atom-choice exponent of \hyperref[src:Pair-types]{Pair-types} §2, and \(d=t-i\); for restricted tests set \(i=0\). All of these are determined within the part. In particular a physical token having an exterior end is an attachment, and a slot and two such attachments specify at most one atom, as two different connecting components would make a cycle. A choice of a new name's status cannot change the status already specified on an old name. Thus in the same assignment, on adding a token, \(i\) cannot increase and \(d\) cannot decrease. Introducing an ordinary name strictly increases \(d\).

For an ordinary \textbf{light pair}, even before a status is specified, \(d\ge1\) in each realization. Indeed an atom token fixes the atom, two internal edges have at least three ordinary ends, and with one guest slot or an attachment there are at least two ordinary names unless the pair is heavy. Two attachments at a single position are excluded. A designated pair has \(d=1\). Thus a triple above a light or designated pair has \(\alpha\ge.390\) if a new ordinary name is added, and \(\alpha\ge.171\) otherwise. Out of a heavy pair use just \(\alpha\ge.171\) and the extra \(U^{-3.33}\) from §1. At all subsequent low steps the same gains \(.390,.171\) follow directly from (1).

\subsubsection*{Starting checks}

For one specified part the generic ratios are bounded by \FitDisplay{U^{12.37+3.90t}vN^{-d+\alpha},\qquad
 U^{3.90t-5.12}N^{-(t-1-\alpha)}} respectively. These follow from the same upper probabilities \(2YX^{3t}/N^t\) and \(K_+^t\) or \(K_+^{t-1}\) position choices as in M17. Even \(16K_+X^3<U^{3.90}\) and \(32Y/(K_+U^{2.20})<U^{-5.12}\). Saving a power of \(K_+\) below means using fewer actual choices, not a lower bound on \(K\). Here \(l\le2d+2\), so \(\alpha\le .561d-.219\).

\begin{itemize}
\tightlist
\item
  At \(d=1\) the atom-slot-attachment triple costs \(2YX^3/N\); the two-slot internal triple costs \(404X^6/N\) by the earlier (S) of M17, before support deletion. Use \(16(.829)>11.98+1.128+.020+\log_U(4\cdot404)\). For other triples the fixed-attachment incidences of \hyperref[src:Two-triangles]{Two-triangles} save \(T/N\); at length four one can even allow the full \(Y\) there: \(16(.658)>11.98+.380+1.128-5.90+
  \log_U(4\cdot2^{10})\). These cases use the short-bridge exclusion of adjacent attachment positions.
\item
  At \(d=2,i=1\) the generic triple uses \(16(1.610)>24.07+.020\). At lengths four and five use the same \(O(NK_+)\) counts as M17, saving two powers: \(16(1.268)>24.07-6.64+.020\). The sextuple has at most \(6K_+ T\) choices, giving \(16(1.097)>24.07-6.64-5.90\). At \(i=0\) two labels cannot support a sextuple; at length five one attachment fixes a position and \(16(1.268)>20.17-3.32+.020\); at smaller lengths \(16(1.439)>20.17+.020\). For \(i=2\) only the triple arises. The ordered edge saves at least one \(K_+\) by M18's sum over all atoms, and \(16(1.610)>27.97-3.32+.020\).
\item
  With \(d=3\), at \(i=0\) use \(16(1.536)>24.07+.020\). At \(i=1\) use the compulsory slot at lengths seven and eight and the ordered edge, saving two powers, \(16(1.536)>27.97-6.64+.020\). Shorter lengths use \(16(1.878)>27.97+.020\). At \(d=4,i\le1\) up to length nine the generic bound gives \(31.87+.020<16(2.146)\); at length ten the \(i=1\) case has a slot and an ordered edge, so \(16(1.975)>\max(31.87-6.64,27.97)+.020\). For all \(d\ge5\) even the generic maximum works: \(16(2.414)>35.77+.020\) and \(16(.439)>3.90\). At \(i=2,d\ge3\) use \(l\le d+1\), hence \(16(.610d+.390)>12.37+3.90(d+2)+.020\).
\item
  For restricted \(t=2\), length at most five, \(16(.268)>2.68\); from \(t=3\) even full lengths fit \(16(.439t-.781)>3.90t-5.12\).
\end{itemize}

These strict bounds leave the factor-four initial margins.

\subsubsection*{3. Upper tails need no upper bound on a large negative jump}

At a good entrance, for a test of length \(l\) use its ignored-token update: retain assignments whose tokens \textbf{off} the list survive, whether or not a listed token survives. This dominates the true next mass. Put \(Z_j\) equal to the current normalized mass divided by its ceiling, and \(z_y\) equal to the similarly normalized current mass containing an outside token \(y\). Thus \(\sum_yz_y\le BZ_j\). The usual survival identity for each contributing assignment, with the displayed static statuses left fixed, gives conditional expectation at most \FitDisplay{e^{8\lambda(2b_H+B^2 b_L)/S_j}\, Z_j\, C_j/C_{j+1}\quad\text{(2)}} for the next ignored value; \(C_j\) is the test ceiling. Indeed only additional common mark occurrences on pairs of the unlisted tokens correct the product of their survival probabilities, and at most two global heavy pairs occur in an assignment. The original unpadded inflation cancels the single-token factors exactly.

In this update changing a mark or extra-removal bit from zero to one \textbf{only removes terms}. In particular the conditional Doob difference for a bit of probability \(p_f\) has positive part at most \(2p_f\le4\lambda\): the difference of its two conditional means is nonpositive and has magnitude at most two by \(s_j^{-B}<2\) and \(C_j\le C_{j+1}\). This applies also before exposing any of the other bits, by coupling them identically. For variance use the usual absolute change \(2\sum_{y\in f}z_y\), hence (M) of \hyperref[src:Marked-pairs]{Marked-pairs}. We only need the \textbf{upper} tail. For clarity, if centered differences \(D_a\le c\) have sum of conditional variances bounded by \(V\), then \FitDisplay{\Pr(\textstyle\sum D_a\ge t)
       \le \exp[-\min(t^2/(4V),t/(4c))].} Indeed \(e^u\le1+u+u^2\) for every \(u\le1\); iterate the conditional exponential bound at \(\theta=\min(t/(2V),1/(2c))\). No lower jump bound is used. This is for stopped, centered increments, not a conditioning on the absence of large marks.

For low updates before length 99 split the coefficients by the status in each contributing assignment. An outside token can make at most three status choices for its own ends; even for a bare pair and its extension there are at most \(3^3=27\) choices, since a physical edge has at most one exterior end. Hence in the part adding ordinary names, out of a light or restricted pair or any longer list, the maximum coefficient is at most \(27S_j^{-1}N^{-.390}\), with sum at most \(B\). For a heavy pair put everything instead into the part with maximum \(27S_j^{-1}N^{-.171}U^{-3.33}\) and sum at most \(B\). In the remaining part, adding \textbf{no} ordinary name, use maximum \(27S_j^{-1}N^{-.171}\) and sum at most 500. Indeed in any assignment the old ordinary names can supply at most \(t\) slots, \(t-1\) internal edges, two attachments and one atom, with \(t\le2l\). The estimate concerns the sum per contributing assignment, not the number of distinct anchors or atoms over all assignments.

By the square split, (M) and \(\sum_j\lambda/S_j<S_J^{-1}\), a cumulative variance bound at a low test is \FitDisplay{10^7 S_J^{-1}
    [BN^{-.390}+(1+BU^{-3.33})N^{-.171}+B^2 b_L] .} The cumulative positive drift in (2) is \(<1/8\). At tolerance \(1/4\) the preceding one-sided bound beats \(10^4 v\): the three powers in brackets after multiplication by \(S_J^{-1}\) are bounded by \(U^{-.288},2U^{-.114},U^{-2.697}/v\) respectively. This covers the \(<N^{1000}\) low tests and prefixes, with no deletion of bad bits.

\subsubsection*{4. Moving the high ceiling}

Use \hyperref[src:Position-induced]{Position-induced} (PI) above length 99, with its true fixed atom and positions, attachment and atom-token conventions, and the same ordinary and designated leading scales as above. For \(l\ge100\) change the exponent over time: \FitDisplay{\alpha_j=.17l+(.55-.02j/J)(t+u) .} Thus \(C_j\) increases. The initial tests pass because \(t\ge49,\ t-\alpha_0\ge .11t-.89\), and \(16(.11)>.564\); at \(t=49\) even the weaker restricted exponent \(16(.11t-1.89)>1+.564t\) suffices. On adding a token, charge the actual \(K^a\) choices of positions for \(a=1,2\) new names, or the unique atom token if \(a=0\). Since \(K\le N^{.209}\) and \(S_J^{-1}N^{-.17}\le U^{-.099}\), the PI calculation at a single entrance gives gain at least \(.17+.53-.209=.491\). On exiting length 99 the previous \(d\) is bounded by the new \(t\); charge the at most \(2N^2\) atom choices and all positions anew. Thus a common coefficient bound, also at that boundary, is \(2S_j^{-1}N^{-.48}\), since \FitDisplay{2+.171(97)-17-49(.53-.209-.219)<-3 .} The low boundary obeys §3's concentration estimate with this better coefficient.

For a fixed high test (2) is at most \(\gamma Z_j\) with \(\gamma=1-.05\lambda t\). Indeed \(C_j/C_{j+1}=e^{-.02(t+u)v/J}\), \(v\ge16\log U,\ J\lambda<3\log U\), and the small pair correction is \(<.001\lambda\) in the exponent. For each prefix \(k\), concatenate the centered ignored updates with deterministic discounts \(\gamma^{k-j-1}\), \(0\le j<k\), and freeze the martingale after the first entered failure. Through a first crossing the true discounted recursion is dominated by \(\gamma^kZ_0\) plus this sum. The squared discounts sum to at most \(20/(\lambda t)\). By (M) the variance bound is now \FitDisplay{\frac{20}{t}\left[96B S_J^{-1}N^{-.48}
                      +4 B^2 b_L/S_J\right]<U^{-1.70}/t .} The largest \textbf{positive} jump remains at most \(4\lambda\). At tolerance \(1/4\) the exponent is therefore greater than \(100t v\), since \(t\le B\). This pays the actual union \textbf{grouped by \(t\)}: for example \(4N^5 (KN)^t\) choices at each \(t\), with \(J\) time indices. There is no need for an exponent of order \(Bv\) at a fixed small \(t\), nor is the moving ceiling used to enlarge a low pair cap.

\subsubsection*{5. Unit and signed credits}

Here \(B^2 b_L/b_H<U^{-.008}\), so the original unit variance and drift may use \(258 b_H/S_k,\ 17 b_H/S_k\) respectively, since \(64U^{-.008}<2\). Use \(1020v b_H/S_k<U^{.04}b_H/S_k\) for the jump. At \(\beta_k/64\) the variance ratio is at least \(v U^{.06} S_k^{-.64}/(4096\cdot258)\); the jump ratio is at least \((v/64)U^{5.31-.04-2.625-.18(2.621)}\). These and the drift leave the actual credit change within \(\beta_k/8\) on the same reached prefixes.

Use the \textbf{actual} variance and jump in \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure}, \(600J\lambda B^2N<U^{6.71}N,\ 8B^2<U^{6.68}\). Here \(2304\lambda B<1,\ \lambda N/B>N^{.29}\). At \(U^{-2.86}N\) the centered exponent exceeds \(N/U^{12.50}>N^{.21}\). Retain the active-support control and note \FitDisplay{15 U^{-2.625}/.18+40B\lambda+
             11 b_H/S_J+176J\lambda^2<\nu/10,\qquad
 10U^{-2.62}<\nu/10.} Thus the same \(\nu\) covers signed, marked-support and missed-position estimates as in M17, conditional as there on the requisite genuine initial tests. With the actual repair opportunity comparison of M17 the proposal bound is \(\Pi\le J\lambda U^{2.20}+2XU^2<U^{2.22}\).

For \hyperref[src:Pair-vacancies]{Pair-vacancies} use the new \(\beta\), the original \(Q=U^{-2.375}\), \(Q=U^{-2.32}\), or \(Q=U^{-2.15}\) with its separately established entrance. The same backward bounds hold since \(2U^{-2.625}/.18\ll Q\). The centered tolerance \(U^{-3.30}N/2\) now gives exponent \(>N/U^{13.40}>N^{.16}\). One may even allow the sum of exceptional deficits per list and the deterministic omissions to be at most \(2U^{-3.085}N\) each. In this option take the additive and pair bound \(U^{-3.065}N\) in place of \(U^{-3.17}N\), using \(2(J\lambda+1)U^{-.020}<.11\). The corresponding list coefficients are \(U^{-2.36}\), \(U^{-2.31}\), and \(U^{-2.14}\), respectively. In particular include any required one-hole lists prescribed on the actual prior joint raw mask intersections, as well as the unfiltered lists of length at most \(N\); each list is fixed before matching, with distinct tokens in its single coordinate. No independence of the final holes and these masks is used. Retain the original polynomial limit on the number of such tests. The actual pressure and path implications of these numerical choices remain separate. \(\square\)
\subsection{Pressure and Receiver Estimates at Height 11.60}\label{src:Height-116}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-116.md}\par\smallskip\noindent\emph{The shared-normal pressure and receiver handoff}\par\smallskip\noindent\textit{Scope. This is the source estimate at height \(11.60\). At height \(11.15\), use only the replacements specified in Section~\ref{sec:numerical-assembly}.}\par\smallskip
Use \hyperref[src:Height-123]{Height-123} (H123) and its indicated laws with the following changes. This is conditional on \hyperref[src:Normal-directs]{Normal-directs} (ND), \hyperref[src:Shared-direct]{Shared-direct} (SD), the classified and weighted inputs of \hyperref[src:Expanding-light]{Expanding-light} (EL) and \hyperref[src:Weighted-excess]{Weighted-excess} (WE), and the separate ordered A3 and terminal comparisons. Keep BI with the guest-size cuts on P; on S keep the old interior law and independent direct subcolor. Use the stepwise prescription throughout. Write \FitDisplay{U=10^{224},\quad U^{11.60}\le N\le10^{8100},\quad
 v=\log N\le N^{.0015},\quad v<U^{.020},\quad T=U^{-4.40}N/v,\quad
 \eta=U^{-2.43},\quad e=\eta/1000,\quad\zeta=10^4\eta,} \FitDisplay{K=\lceil100/\eta\rceil<U^{2.439},\qquad B=2K+2<U^{2.441},
 \quad X=8.5\cdot10^{41},\quad Y=10^{85},\quad S\ge10^{-39}.} Use the EL clocks, with \((\nu,d)=(U^{-1.965},1.935)\) on P and \((U^{-1.885},1.855)\) on S.

\subsubsection*{1. Real stock}

Use the H123 §1 relative rebate with \(a=10^{-437}\), \(a_0=10^{-477}\). Thus the actual independent raw rates in the two comparisons are between \(p-2a\) and \(p+4a\); the immutable witnesses, paired slot opportunities, dummy and prohibited addresses and the coupled supplemental-bit rule are unchanged. One can retain three raw subcolors, not using the direct subcolor on P. A direct choice on P uses the real normal offer of probability \(r-p+ar\), so such a paid edge is neither available to the main matching nor charged as a deficit on another live token. The effect on other forecasts is not ignored: SD estimates the normalized and unnormalized changes, including first attachments. The upper reserve \textbf{after} normalizing is at least \(a\); the ideal lower shortfall is at most \(2a\) including rounding.

Use all three actual cuts and the surpluses of ND §1. In particular the two restricted mass fractions are at most \(U^{-.89},U^{-.30}\), giving the true unused-winner cost \(20U^{-3.11}N\), and \(2U^{-2.24}<a_0/4\). The separate restriction error \(20U^2V/N+1/N<a_0/4\) suffices as in H123. Use the full indexed and final-thinning proof at \FitDisplay{\begin{gathered}
 D=U^{6.849}v,\quad D'=U^{-1.674}D,\quad
 V_b=U^{4.65}N^{.0032},\quad V=U^{6.87}v,\quad R_h=U^{6.02}v,\\
 V/N<U^{-4.7125},\quad B_0/N<U^{-4.73},\quad K/T<U^{-4.74},
 \quad A_pD'/N<U^{-2.8891},\quad W/N<U^{-3.6491}.
 \end{gathered}} Thresholds for size and older hull marks are \(T,eT\), not \(e^2T\). The auxiliary estimates at \(m_0=\lceil10^5Y\rceil\) have \FitDisplay{m_0\omega_g<10^{-280}\zeta,\quad
 \frac{12 B_0XY^2}{X\zeta p_-^2 N}<10^{-170},\quad
 N/(4Y^4)>N^{.86},\quad 10\log(\mathrm e/(10\zeta))<36000 .} They apply to the retained raw tags, not to an independence claim for two occurrences of a normal tag.

On rejection probability \(2U^{-2.49}\) use the H123 parity chord with \(H<U^{-2.30}N\). The same retained (DE) caps \(P_0,P_1\le2U^2,\ E_{\rm edit}\le V,\ R_q\le8V\) give \FitDisplay{P_0E_{\rm edit}/N<U^{-2.70},\quad
 10^4(R_q+2)/\delta_-<N^{.63},\quad
 (.5-.0015)11.60>2+1+4/224,\quad P_1<10^{-1350}N/v .} Thus the closures are within \(N^{.67}\), both concentration quotients exceed \(N^{.5}\), and the residual sum and minimum \(m_{\rm DE}\) comparisons in H123 §2 still hold. In particular only actual immutable \textbf{deletions} enter this estimate.

\subsubsection*{2. Which structural losses are needed}

On P the new-anchor comparisons and subsequent normalized deletions are SD §§1--5. Keep its true first-position and meeting estimates, including the late secondary and the prescribed-parent losses. On a fixed consumed edge there is no demand from a second placement; on the remaining live tests the entire additional adaptive and small-class charge \(<10^{-441}\) is already on the restored scale and is not multiplied again. Keep the separate sparse and exceptional ideal charges below. In unpriced slot/degree estimates the H123/WS exceptional terms may also be kept at the larger \(10^8X^2Y\zeta\) allowance, not charged to a P physical token. All comparisons for the ideal edge law still use the complete symmetrized total in BI, not a selected portion.

For S use exactly the \hyperref[src:Height-16]{Height-16} §2 calculation \textbf{only on the required tests}. Its last line for a signed individual physical lower is not needed here: \hyperref[src:Mutable-S]{Mutable-S} uses the positive token upper and the signed \emph{aggregate} incidence (H), not a positive lower at each ordinary physical pair. In detail the single-slot and aggregate structural terms in H19 include \(10^9XY\zeta,\ 3\cdot10^4X^2Y\zeta,\ 4\cdot10^4XY\zeta/S,\) and \(400X^2Y\zeta\). The exceptional and special-first positive terms \(36X^4\eta,\ 200X^4\zeta\) still fit since \(X^2<Y/10\). Use the same relative \(20XY\zeta\) normalizer corrections on positive totals and the LC per-position price; short bridges have no first secondary. Allowing both orders and the old rounding factor gives \FitDisplay{10^{11}X^2Y\zeta<10^{-360}.} No signed individual-edge term \(X^3Y\zeta\) has been placed within this budget. In the measured test use the actual LC price at an individual secondary hit: the step law gives \(2X^2Y/N\) including the slot and incoming ordinary edge. Therefore \FitDisplay{2\zeta+16YX^2\eta+2\nu_S+2U^{-1.855}<10^{-374}.} Use rule LC on actual incoming densities for this estimate, not merely the unrestricted maximum of the joint roles.

\subsubsection*{3. Released coefficients and stopped estimates}

Use the actual ND trials and supplementary tests. True rates are \(\omega_g=U^{-4.11}\), \(\rho_0=U^{-2.27}\), \(\rho_D=U^{-2.19}\) on P and \(U^{-2.14}\) on S, \(\rho_E=U^{-2.055}\) for priced P comparisons and \(U^{-1.99}\) for auxiliary ones. The unweighted precursor uses \FitDisplay{4\cdot10^{12}\left[
 U^{1.20}(\omega_g+U^{-3.72})+
 100\eta\rho_0+60\eta U^{-2.14}+U^{-3.20}+U^{-2.97}
 \right]<\eta/100 .} This applies to the link and the two small structural classes, with the divided unary lists; the weaker free-pin pair loss on P from ND §3 at the unweighted predecessor is at most \(1600X^3\epsilon_p<U^{-2.70}\), which also fits this comparison. No weighted auxiliary link test is imposed in order to prove its unweighted cap. Fixed-ball powers \(4.12\) (P) and \(3.72\) (S) have already paid \(400X D_{\max}^2\); use at most \(U^{1.20}\) additionally. Late centering \(U^{-2.97}N\), the meeting term \(U^{-3.21}\), and (T2) \(U^{-2.96}\) are those of ND. The LS exponent check uses \(5.94+.76+2.256+2.439+6/224<.995(11.6)\).

For the grouped releases apply the single divisor argument of H16 §3. On P the evaluated and outer factors \textbf{together} cost at most \FitDisplay{10^3\max(2X^7,2YX^6,4X^{11})<U^{2.076}.} Indeed the two direct factors on a precursor are now at most \(X\) each, and the post-LS internal group at a nonmeeting primary has no remaining secondary. It has the six ordinary factors, shadow, a single direct and at most the three additional evaluated factors as in H16. The further predecessor's direct is inside its own comparison. On S retain \(U^{2.30}\) by H15. The full priced P pin exteriors are \(400\rho_D\) and \(200\rho_E\) per order as in H123: multiply \(O_0 F\bar E\le20/S\) before using \(\sum_i m_iU_i(y)G_i(z)\le2SN^2\); in the incoming test the deterministic \(\bar E\) is inside, only its indicator outside. Use BI (3) and the two frozen slots on an internal comparison. At the weaker pin entrance keep the \(U^{-2.52}\) additional comparison and the \(Q_1\)-loss prices in ND §3. The direct and mixed loss at an erased role is not bounded by evaluating a prelist on missing guards.

On S and the unary tests the following smaller ceilings suffice. * A one-direct comparison at a pin has no other direct predecessor. If testing the next physical edge, use the actual weighted calculation with \(20/S\) just given; H16 §2 supplies this also on S. Without that edge the primary density times its first conditional density is the joint itself, bounded by four on the permitted ordinary arguments (use a separate exceptional ideal allowance for a changed restricted law). Thus beside the tested direct, at most a shadow and optional slot remain on a first-child list. In a unary list following propagation there is at most one density beside that shadow, with the optional slot paid by \(m_iG_i(z)\le N\), or by the weighted two-slot test on an aggregate orientation. An S auxiliary indicator costs at most one. Use \(10^3 X^2\rho_D\) and \(200X\rho_E\). For a single changed old direct use the same weights \textbf{before} the change test, so the extra slot with per-guest total \(\le10m_i\) is covered by the deterministic multiplier \(N/m_i\). The remaining shadow or propagated factor costs at most \(X\), giving \(10^4XYU^{-2.45}\) on these unpriced lists, or the smaller true \(U^{-2.05}\) on a first-child edge. There is no second propagated density at the one-direct predecessor test. * In a basic single-guest test use \(10^3 X^2\omega_b\): after LS a prescribed first site has price \(FEG\le X^2\) by LC, a later one only its marginal conditional density and the one normal slot. A root has no incoming price. The basic incoming count itself has no two-site exterior; grouped and late tests have their own estimates. The signed aggregate is tested directly, not obtained by adding the per-guest tolerances. Use the CS prescription scales as in H123, now with \(\Delta=U^{-2.63}+U^{-2.48}\) and relative error on a prescribed initial root. The multiplier \(10^5 X^2\) with prescribed slots retained in their sums and (S2) as in H17 is unchanged; SD's extra error was paid directly.

The old basic allowance \FitDisplay{10^8 X^6(2U^{-4}+U^{-3.84}+10U^{-4})
 +20U^3(4|F_{\rm exc}|/\kappa)/N<U^{-2.59}} uses only actual exceptional guests for the second term. With the actual weighted reversal and unmodified, already counted geometric charges, use \FitDisplay{\begin{aligned}
 L_P={}&U^{2.076}\omega_g+3U^{-2.24}+U^{-2.59}
    +U^{-2.97}+U^{-3.21}+U^{-2.92}+U^{-2.96}
    +10^8X^3U^{-4.42}\\
 &+10^4(U^{-2.19}+U^{-2.055})+
       10^5X^2\Delta+10^6X^2U^{-2.8891}/S+10U^{-2.52}
            <U^{-2.032}.
\end{aligned}} Take \(\omega_b=U^{-2.16}\), \(h_*=1.989\). The gains are \(4.4-4.32=.08\) and \(4.40-3.978-.376=.046\). Both use the actual jump and variance of H13, \(10X^2T,\ 10^3X^2TN\) on the full positive arrays; \(U^{.046}/4000>10^6\). For this \textbf{last centered full hit only}, the release is simply its stated absolute tolerance, not a new transition comparison. Give it \(10^4\) copies, much more than the old nonhub, free-pin and new hits, in each of the two directions on each sign (split also by zero, one or two earlier links, ordinary or exceptional, and the two secondary statuses). Every deterministic primary list can be summed at the same hit with its actual slot and common price, as in the H22 positive stop; one need not repeat the bound for each of its possible earlier labels. The larger release remains on the grouped and public precursors. Thus \FitDisplay{10^4U^{-1.989}+4\cdot10^{12}(\omega_b+L_P)<10^{-441},} \FitDisplay{4\cdot10^{12}\left[
 L_P+U^{2.30}\omega_g+10^3 X^2(\omega_b+U^{-2.14})
 +200 X U^{-1.99}+10^4 XYU^{-2.45}+U^{-2.05}
 +2X^4 U\omega_g+U^{-2.52}\right]<10^{-360}.} The latter suffices for S and unary tests. Including SD the P scalar and structural errors fit \(a/1000\) after the actual physical price. With \(2a\) and rounding the uniform deficit is below \(10^{-433}\). The separate integrated payment \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\), and \(100(V+C_*+W+|Z|+1),20U^{-3.11}N\) each below \(U^{-3.085}N/16\), give both list assumptions of EL. This is a comparison of remaining live addresses; a consumed direct is never counted as an empty physical hole.

\subsubsection*{4. Qualified real losses}

Use WC, WR, RSW and the actual supplementary (A) inputs specified in H123, with \(b=p^h u,\ B_*=\Gamma p^{h+1}u/10^3\) for the tested reference side. In particular the merged raw slot factors are distinct, the other physical addresses are distinct from the tested edge, and the preliminary backup trial is used with the \textbf{actual} own-mask and hub exclusions. Use the true raw conditional move, not an assertion of independence of an accepted position from any later raw indicator. We still have \(bN/Y^3>N^{.80}\). The deterministic WC guest family of size at most \(3V_b+3\) contributes \FitDisplay{10^5XY(3V_b+3)+U^{-2.20}N<10^{-492}N} to the unweighted primary pretest, with its actual incoming pin probe. The chord at jump \(10T\) gives \(10^{-490}N\); \(K(3V_b+3)<10^{-500}N\) for ordinary children. The larger ND families use their separate deterministic and postpilot costs, not the same pretest.

The receiver comparisons retain \(400XY U^{-2.20}<10^{-360},\
96XY^2K/T<1,\ XY^2(3\nu+4U^{-d})<1/4\), and \(2.2\cdot10^5\nu<.042 U^{-d}\) on both clocks. On P the previous numerical exponent .54 may be replaced by .53: \(.47(11.60)>1.965+2.439+.188+2(.38)\) and \(.47(11.60)>1.935+2.441\). These are unit and atom-start tests before the paid hit, with an unentered trial having value zero.

For P there are no raw direct costs. In the four directions of WC use, after division by \(bN\), respectively \FitDisplay{2\cdot10^4\nu,\qquad 192X\zeta,\qquad
  16(\nu+2U^{-d})+32X10^{-490},\qquad
  32\cdot10^4\nu+320X^2Y(3V_b+3)/N .} Here is the change in the second term. For a previously fixed secondary \(t\) and a later position to be sent to \(x\), the raw qualified support is at most \(8bN/Y\) by RSW (1). Each possible \(t\) has at most \(3\zeta N\) links. Use the PR earlier-parent probe \textbf{before the atom}, as in Raw-lower-123 §2: the hit at \(x\) has probability at most \(8XY/N\) after integrating the one ordinary parent factor, including its earlier legal guard. This is a unit jump by injectivity and one secondary per atom. The other terms use the original WC comparisons, including the bad-parent cost \(6hKXY^2/N<B_*/10^4\) separately.

If \(x\) is already the secondary and the later position is \(t\), a nonconflicting trial costs at most \(16Xb\) by the raw comparison on at most \(3\zeta N\) such incidences. For the remaining earlier-contact exceptions do \textbf{not} discard \(3(h+1)\zeta N\) outright. A conflict means that a secondary at \(x\) must have its special position's ordinary parent at a fixed companion center, or that a secondary at a companion center must have this ordinary parent at \(x\). This is the WR §2 split: a first position has no such secondary and the tested edge is not a companion. By Short-bridges these parents are ordinary. Charge the parent step itself whether or not the child is later used. There are at most \(6(h+1)\zeta N\) such prospective links for the bounded centers, each with conditional probability at most \(2XY^2/N\) at a given parent label. Allow a further factor four for labels and orientations; the resulting normalized compensator is \(<B_*/10^4\) even at \(B_*>10^{-682}\). The charged positions are distinct per contributing atom and the separate centered/positive tests are taken for each label. No later qualification is used at an earlier trial.

Each displayed nonexceptional compensator after division by \(bN\) is below \(1.2\cdot10^{-432}\), whereas \(B_*/b\ge1.12\cdot10^{-430}\). Take the four unit-jump chords at \(B_*N/12\) each, and separate auxiliary chords at \(B_*N/40\) for the bad-parent attempts, nonconflicting earlier-secondary and each of the at most eight exceptional parent labels or directions. The positive exponent in each upper tail is at least \(B_*N/100\). The already paid skeleton loss is \(<10^{-690}N\); combine with WE's accepted-secondary \(B_*N/20\). Thus the total actual loss is \(<B_*N\), not an unqualified upper for all repairs at a host.

\subsubsection*{5. The two raw marked sums}

Use WE on the actual G and backup probes and the separate classified earlier A3 lower. ND gives \(\sum_yG_i(y)C_x(y)\le2N\) on eligible nonhub \(x\); the additional fixed guards are those supplied there. Include the originally listed \(Q,Q^+\) with their own rates, supplemental uniforms, later mates, and impossible paired configurations; the extra independent uniforms are used as in H123. At a uniform tip use the actual \(N\)-scaled transition, \(2G_i(y)/N\) after integration, and \(\sum_{i\in J}G_i(y),\sum_{i\in J}W_i(y)\le2\lambda_+N\) for \(J_0,J_2\). With \(C_*/N<U^{-3.60}\) the original fractional comparisons have errors at most \FitDisplay{10^4(48\Delta+10XU^{-3.60}+\omega_g)<10^{-548},\qquad
 10^4(32X\cdot8\cdot10^{-270}\Delta+
              10XU^{-3.60}+\omega_g)<10^{-758}} on the two larger groups and the \(J_1\) columns respectively. Indeed the second minimum is at the geometric term; all rates are against their own raw means. SD's separate additional errors are below \(10^{-484}\) on rows, \(10^{-525},10^{-667}\) on columns. This still gives the required initial comparisons and the single-site upper used by WE (for the latter the added error in the unit-scaled integral is small \emph{before} restoring the slot by (6) with \(L_a\le X\)). Replacing the respective raw means by the target costs at most \(4ah_i\le1.6\cdot10^{-478}\) on a row. The accepted and repaired upper, complementary actual raw lower, and final terminal completion remain separate. \(\square\)
\subsection{Marked-Path Transfer at Height 11.60}\label{src:Height-116-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-116-path.md}\par\smallskip\noindent\emph{The marked and local terminal transfer at height \(11.6\)}\par\smallskip\noindent\textit{Scope. This is the source estimate at height \(11.60\). At height \(11.15\), use only the replacements specified in Section~\ref{sec:numerical-assembly}.}\par\smallskip
This is only a conditional prescribed-path handoff on the existing thicker paired stock. Keep the genuine prelisted raw, ordinary, independent parity and quota inputs. Take \(U=10^{224}\), \(U^{11.6}\le N=2n+1\le10^{8100}\), \(m=N-1\), \(\zeta=10^4U^{-2.43}\), \(K<U^{2.439}\), \(B<U^{2.441}\), \(T=U^{-4.40}N/\log N\), \(X=8.5\cdot10^{41}\), \(Y=10^{85}\), \(\nu=U^{-1.965}\), \(d=1.935\). For P retain the actual entered clock with \(\ell=U^{-7.9}\), \(J\ell<3\log U\), \(\beta_j=U^{-c_{\rm clock}}S_j^{-.82}\), \(S_J\le U^{-c_{\rm clock}}\) and \(\min S_j\ge U^{-2.22}\), where \(c_{\rm clock}\ge1.98\). Keep the original distinct-atom and chronological backup conditions. A sufficient finite cutoff to use the note is \(N\ge U^{11.6}\), \textbf{conditional on all of these actual exposure outputs}; it is not a geometry or common cutoff result.

\subsubsection*{1. The same positive relative entrance}

Apply \hyperref[src:Inhomogeneous-paired-entry]{Inhomogeneous-paired-entry} with its actual graph and mask laws and \(a_A=10^{-437}\), not its earlier sufficient bound \(10^{-441}\). The two original raw graphs are nested and each separately has independent per-address rates in \([p-2a_A,p+4a_A]\). In the same traceable model the error in their positive test expectations is bounded by \FitDisplay{100\left(a_A/\delta_-+(6a_A+3/N)/p_-\right)
                  <5.4\cdot10^{-351}<\Gamma/10^5.} The independently prelisted raw deviations are as in the earlier entrance. Require the actual qualified raw lower loss \(\Gamma p^k u(T)N/1000\) per factor, the same upper one-hole \(10^{-432}m'+10^{-683}N\) on its genuine masked support, and both double-hole and exceptional/omitted allowances \(10^{-683}N\). This includes the genuinely measured raw \(Q\), not an old or renamed physical color. Thus the previous relative A1/B.v proof and its full honest positivity domains apply with the same \(\Gamma/10\) comparison. The qualified-trim mean loss is now \(20a_A/\delta_- \le 4\cdot10^{-396}\) on the actual realized support, still much smaller than \(\Gamma\); retain the finite additive and deterministic charges separately.

Keep the same separate actual A2 and future-mate counts and every incompatible-index zero, along with the actual raw forecasts of both marked rows. An actual accepted/repair A4 error \(\le
10^{-521}N\) on each of \(J_0,J_2\) and \(\le10^{-660}N\) on \(J_1\), separately in each stage, is sufficient. The larger-group minimum bank is \(\Gamma\sigma_{0,-}\lambda_-\delta_-^2N/100
\ge4\cdot10^{-516}N\); \(J_1\) has at most one further free site in its retained A4 test, so even with that site the bank is at least \(\Gamma (2\sigma_{1,-}^2\delta_-)N/100
\ge5\cdot10^{-656}N\) (one may use the smaller \(\Gamma\sigma_{1,-}^2\delta_-N/100\)). These bank checks do not replace the already required independent preliminary marked accuracy or any future-mate test by a marginal. We do not claim a separate realized A4 estimate.

For A3 retain the actual upper loss at most \(10^{-474}N\) on \(H_A\setminus Q^+\), and the two initial raw forecasts at their own physical rates. The tested accepted-to-final raw count differs from its own initial raw prediction by at most \(5\cdot10^{-480}N\); the deterministic shift on a row with \(h_i\le h_*=4\cdot10^{-42}\) is at most \((4a_A+3/N)h_iN<1.7\cdot10^{-478}N\). These bounds lie well inside the unchanged \(10^{-474}N\) raw-row tolerance. They count one exact accepted-and-repaired endpoint set, not independent random draws of that row and the physical bits.

\subsubsection*{2. True lower A3 on the actual endpoint set}

Use \hyperref[src:Raw-lower-123]{Raw-lower-123} and \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} (ERL) with their actual prelists and legal chronology. The actual original sparse/earlier \(Q\) spend (apart from the ordinary accepted secondary attachments) is at most \(10^{-486}N\) on the tested host; the direct color is drawn outside \(Q\). For the remaining pre-repair raw spend use the \textbf{actual endpoint-qualified} comparison in \hyperref[src:Accepted-secondary-marked]{Accepted-secondary-marked}: at most \(10^{-483}N\) secondary accepts meet \(A_i^0\). Thus the pre-repair loss on that marked set is below \(10^{-482}N\). No unfiltered secondary degree assertion is made.

Retain ERL (A),(B), including its version with \textbf{only} one raw normalized backup tag \(Z^0(x,t)\) and no slot factor, tested before matching and evaluated afterwards on the actual accepted endpoints \(A_i^0\). Since \(x\) is eligible and not preplaced in \(i\), it is not a hub of \(i\). The separate true indicator bounds give \(\sum_{t\in A_i^0} Z^0(x,t)\le5h_*N\), including its mate exclusions. For the case where an earlier secondary in another repair guest has image \(t\in A_i^0\), keep this \textbf{actual} tag in the conditional atom-start bound \(8X Z^0(x,t)/N\); it is fixed before the repair trial. The factor four integrating a possible ordinary parent as in ERL and Predictable-repair acts only on the other backup probe. It does not change the factor on the address \(xt\). An impossible address gives zero and later erasures can only reduce this upper. Since each earlier \(t\) has at most \(3\zeta N\) possible secondary links on the actual stop, the total compensator is at most \(120X\zeta h_*N<10^{-537}N\). This argument does not assume independence between \(A_i^0\) and selected earlier labels.

Keep all other ERL stages, including the fixed \((t,x)\) primary offset divided by \(X\), its \(750N/X+2\) support, and true weighted centered and reached-parent tests. The three remaining compensators per \(N\) satisfy \FitDisplay{7500h_*\nu<2.1\cdot10^{-478},\qquad
 10h_*(\nu+2U^{-d})<2.91\cdot10^{-474},\qquad
 20\cdot10^4 h_*\nu<5.6\cdot10^{-477}.} They are applied to their separate trial families. In the new terminal clocks the centered missed-atom offset proof can use \(t=10^{-480}N/K\) on \(L=h_*N/K+2\): the variance exponent \(10^{-960}N/(4800J\ell B^2K h_*)>10^{32}\), the jump exponent is greater than \(10^{475}\), and \(\ell L>10^{240}\). The old survival and drift on that support are smaller than this centered tolerance because \(c_{\rm clock}
\ge1.98\). Thus at most \(4\cdot10^{-480}N\) endpoints can be new during this repair stage; a separately proved sharper bound also fits.

For the bad guest tests require the genuine \(U^{-2.75}N\) family size and at most \(U^{-2.20}N\) fixed-family unary error, or the direct chronological counterpart. If a supplementary guard depends on the pilot, use its actual conditional pilot-slot bill; it is not an initial prelist. The exceptional compensator \(10^5XY U^{-2.75}N+O(U^{-2.20}N)+3\zeta N\) and the narrow close comparisons fit the previous \(10^{-480}N\) exceptional charge. For the latter charge it suffices to have \(|Q_1(x)|\le U^{-.80}N\) in the term \(800XY\nu |Q_1(x)|\), or its directly tested weighted analogue; the other uses of geometry in ERL remain as stated. Keep the real exclusions, including own hub sites, mate and different raw addresses. These are unchanged structural requirements.

Use the genuine entered chords with thresholds, in the above four direction groups (primary, secondary, earlier \(x\), earlier ordinary parent), respectively \(4\cdot10^{-477}N,\ 10^{-478}N,\
6\cdot10^{-474}N,\ 2\cdot10^{-476}N\). In particular \((\mathrm e-1)2.91<6\): the largest term is not improperly charged to the former \(10^{-474}N\) threshold. At jump \(10T\) even \(10^{-480}N/(10T)>10^{503}\) at the floor, so all stopped unions fit, including first crossings. The sum of these thresholds, the true preliminary spend, the new endpoints and the actual exceptions is below \(10^{-473}N\). This gives the unchanged A3 weighted lower loss \(\lvert N_{Q\setminus H_A}(x)\cap A_i\rvert<10^{-473}N\). In particular no all-repair unfiltered raw loss is claimed.

\subsubsection*{3. The audited exact suffix}

If the supplied geometry verifies the six (DE) conditions with the actual witness leaves and \(c=\xi_{\rm path}=10^{-1350}\), in particular \(R_q+2R_q/\delta_-\le N^{.67}\) (or the same separate tighter edit budgets), and \(\Pi\le U^{2.25}\), use \hyperref[src:Path-2530-AF]{Path-2530-AF} and \hyperref[src:Tested-hub-G-2530]{Tested-hub-G-2530}. Here \(m\ge10^{2530}\), and \(K<U^{2.439}\). The positive test floor, independent and qualified-support \(10^{-1030}N\) comparisons, and separate counts/roundings of that A--F note fit. The larger \(a_A\) costs the proportional trim checked above, not an extra absolute \(4a_AN\); the true witness bound \(a_A\ll\delta_-^2 p_-/10^5\) still holds. No exact B--G count, reserved physical or slot resource, or parity witness changes. The class C and S orders are outside this local proof. \(\square\)

\clearpage
\section{Linked auxiliary proof texts}\label{app:prerequisites}
This section contains the proof texts reachable from the active
construction, including inherited local estimates. Unused research
branches, stand-alone audits and archival navigation copies have
been removed. Names of estimates identify internal proof text, not
separate required files. Where the manuscript
states a correction to an earlier estimate, the correction takes
precedence; in particular the actual link-degree charge stop is
required in Appendix~\ref{src:Lower34}. The historical calibrations
and ancillary arguments have their individual hypotheses and are not
extra conditions on the active argument.
\subsection{Price Pre-repair Secondary Spend Only at Accepted Path Endpoints}\label{src:Accepted-secondary-marked}
\noindent\emph{Archival source: }\nolinkurl{proof/Accepted-secondary-marked.md}\par\smallskip\noindent\emph{Price pre-repair secondary spend only at accepted path endpoints}\par\smallskip
Use the actual P matching of \hyperref[src:Expanding-light]{Expanding-light}, and the classified designated-slot tests of \hyperref[src:Weighted-excess]{Weighted-excess} at the height \(11.6\) stock. This is a pre-repair bound on one marked A3 row, not an unfiltered degree bound or a replacement for the genuine qualified raw losses of the other A tests. The result is for the single ordinary matching whose endpoint and physical-spend outcomes are tested.

Fix a tested larger-group row \(i\in J_0,J_2\) and a host \(x\) initially eligible for A3 (in particular \(x\) was not preplaced in \(i\)). For \(y\ne x\) let \(u_y=(i,y)\) be the designated slot token and \(e_y=xy\) the physical token when both exist. Let \(b_y\) be its original classified designation weight, \(c_y\) the original weight of proposals using \(e_y\) as a secondary attachment. These are fractional sums before ordinary marking. Only count genuinely eligible assignments in \(c_y\); any charge at a physical address used before that matching belongs to the separate original sparse/earlier spending.

\subsubsection*{1. A correlated initial product with actual tags}

Retain the actual one-site bound \(b_y\le2h_iG_i(y)\) for \(h_i\le h_*=4\cdot10^{-42}\). For each fixed \(i,x\) require the preliminary upper \FitDisplay{\sum_y G_i(y)C_x(y)\le2N,\quad\text{(1)}} where \(C_x(y)\) is the normalized actual raw secondary offer at \(xy\). Use both directional prelists if the two secondary orientations use different tags. The addresses are distinct on each candidate reference half: \(x\) is not a hub of \(i\); predetermined erased masks and incompatible indices have zero actual weight. This is a test before ordinary matching, not a test conditioned on later accepted labels.

For a secondary attachment with earlier fixed \(x\) and specified new label \(y\), its original assignment mass is at most \(2Z C_x(y)/N\) with \(Z=2X^2\), by the true stepwise conditional point bound. Keep the actual offer in that bound, not its maximum \(Y\). There are at most \(3\zeta N\) such attachments at the earlier \(x\). For the opposite orientation, for each fixed earlier label \(y\) there are at most \(3\zeta N\) attachments, and the corresponding bound at later \(x\) is \(2Z C_x(y)/N\) again, with the appropriate direction tag. Summing each orientation independently against \(2h_*G_i(y)\) and (1) gives \FitDisplay{\sum_y b_yc_y\le48h_*Z\zeta N
                                      < 10^{-495}N .\quad\text{(2)}} In particular the two later marks have not been assumed independent.

\subsubsection*{2. A backward upper credit and its product}

Require the ordinary absolute unit credit: while \(e_y\) is active, its current \(c_y\)-classified mass differs from \(c_y\) by at most \(\beta_j/8\). This is an additional \textbf{fixed} indicator test on incident assignments, allowed by Expanding-light §4, not conditioning on the secondary winning. Keep the already needed rare unit result with error \(\beta_j q_y/8\) for the designated part at \(u_y\), \(q_y=b_y+10^{-43}\). All lists are fixed before marking, on the common good entrance.

Set \(v_J=0\) and solve \FitDisplay{v_j=s_jv_{j+1}+\ell\beta_j/8 .} Define \(P_y(j)=\min(1,c_y+v_j)\) while \(e_y\) is active, and its actual secondary-acceptance indicator after retirement. At an active edge, acceptance with the secondary flag has conditional probability at most \(\ell(c_y+\beta_j/8)\): a qualifying mark is necessary, and its probability is bounded by the entered class sum. Hence \FitDisplay{\mathbb E_j[P_y(j+1)]
 \le \min\{1,\ s_j(c_y+v_{j+1})+\ell(c_y+\beta_j/8)\}
 \le P_y(j),} because \(s_j+\ell\le1\). This remains true when the active credit is clipped. Initially \(v_0\le U^{-1.98}/(8\cdot.18)\) by \(\sum_j\ell S_j^{.18}\le1/.18\). At \(u_y\) let \(A_y(j)=b_y\) while active and the actual designation-acceptance indicator after retirement, as in Weighted-excess. All these credits belong to \([0,1]\).

When both tokens are active, compare their next values to their deterministic next active values. Any departure requires their own retirement. The pair is light since \(x\) is not preplaced in \(i\); a visit to \(y\) does not cause a new attachment from \(x\) in this row. Exactly as for the genuine backward hole test, the absolute conditional covariance is at most \(\ell b_L S_j^{-5/4}+32\ell^2\), and is zero if either token has retired. This estimate covers the same-mark case even though the outcomes need not be independent. Since \(P_y\) is a supermartingale, the upper drift of \(P_y A_y\) is at most this covariance plus \(\ell(3\beta_j+8B\ell)q_y\) on active designation slots. No shrinking-support estimate with random \textbf{already accepted} endpoints as coefficients is required.

Use the original stopped support test \(\sum_{y:u_y\ {\rm active}}q_y\le
5\cdot10^{-42}S_jN+10^{-488}N\). The product's entire slot drift divided by \(N\) is at most \FitDisplay{5\cdot10^{-42}(3U^{-1.98}/.18+8B\ell)
 +10^{-488}(3J\ell\max\beta_j+8JB\ell^2)
 < 2.6\cdot10^{-484}.} The covariance sum per \(N\) is smaller than \(10^{-688}\), using the actual Expanding-light \(b_L,S_J\). The initial \(\sum_y b_y v_0\) term divided by \(N\) is smaller than \(10^{-485}\). Track the centered sum on the fixed test using the two-exposure proof of Pair-vacancies and Rare-endpoint-credits: each coordinate has distinct tokens and a single token change affects at most one term by at most one. Even dividing by 2, the same whole-run variance \(U^{4.91}N\), jump \(U^{4.89}\) and true \(\ell N/B>N^{.10}\) give a centered deviation \(10^{-488}N\), with exponent \(>10^{520}\) and all the original polynomial and first-crossing unions. There is no conditioning on the common success event.

At the end an active value is nonnegative; a pair of genuine accepted events contributes one. Therefore (2), the initial \(v_0\) term, the predictable drift and the fluctuation together give \FitDisplay{\big|\{y\in A_i^0: xy\text{ accepted as an ordinary secondary attachment}\}\big|
                  <10^{-483}N .\quad\text{(3)}} All accepted secondary spending on the actual raw \(Q\) in this marked row is a subset of (3). This uses the original matching and no new legal address, raw draw, edge, slot or path. \(\square\)
\subsection{The Actual Reserve Menu Gives Local Path Order 4,256}\label{src:Actual-reserve-menu-4256}
\noindent\emph{Archival source: }\nolinkurl{proof/Actual-reserve-menu-4256.md}\par\smallskip\noindent\emph{The actual reserve menu gives local path order 4,256}\par\smallskip
Keep the stock, all genuinely certified local inputs and the exact A--G maps of \hyperref[src:Thicker-path-4500]{Thicker-path-4500}. Use the same \(U=10^{224}\), \(\Pi\le U^{4.72}\), and separately require the true shorter atom order \(K\le U^{4.131}\). This bounds the within-row mate bias only; neither a common cutoff nor actual feasibility of the new early geometry is asserted. The conditional local sufficient order is \(m=N-1\ge10^{4256}\).

\subsubsection*{1. Use the actual C supports}

In A keep the independent-coefficient floor \(b_{\rm loc}=10^{-790}\) of Thicker-path-4500 and the previous raw and marked entrance tolerances. Only in C use \(b_C=10^{-665}\) in the independent-sign deviation \(d_C=\Gamma b_C/(10^{12}9^4)>10^{-1024}\). Indeed C's index tests have at most four physical factors \(p_-\), eight free fractions \(\delta_-/2\), and a leading order factor \(1/3\): their reciprocal cost is below 662 decades. The guest and anchor supports in C are larger. In particular the retained guest-status output has at most eight required free labels (a necessary pair counts twice here for a lower bound), one group count of at least \(\sigma_{1,-}N/2\), and the remaining bounded occupied statuses have density at least \(.9\). Anchor-side tests cost at most the old prescribed-anchor factor, a free fraction and a physical factor, or two such group/anchor factors and a bounded side factor. The 16-status input A2 still uses the \textbf{old A floor}, not \(b_C\). The old A deviations and deterministic C changes have ample room against this larger C tolerance.

Use the exact cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\); at the floor \(R<10^{2116}\), \(R+1<\lceil\sqrt N\rceil\), and \(4KR<10^{3042}<d_C N\). The C sign exponent satisfies \FitDisplay{d_C^2N/(128R)>10^{89} .} Both ratios to their union sizes improve above the floor using the same monotonic comparison. Split the finite deterministic charges as before: even \(O(N^{.7}+\sqrt N+1)\) edits fit the stricter \(\Gamma b_{\rm loc}N\) for A membership comparisons or \(a_A N\) for the raw supply, not their product. The corresponding independent A exponent \(N/10^{3676}\) is unchanged. The (DE) geometry and all parity requests and memberships are still separate premises.

\subsubsection*{2. Reserve candidates in the actual inputs, not in the output}

Retain the original \hyperref[src:Relative-pressure]{Relative-pressure} D/E fractional comparisons, including their original scale \(\tau_D,\tau_E\), \(h_D=10^{-329},h_E=10^{-297}\), and the actual independent reserve probability \(\sigma=10^{-7}\). Change only the reserve menu denominator \(L\) in \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} to \FitDisplay{L=\frac{10^3}{\delta_-p_-^2\sigma^3}.} In D the input is the post-C one-block graph, whose density \(d_C^{\rm phys}\) is \(p+O(1/N)\); its allowed free fraction after selecting terminal pairs is at least \(\delta_-\), up to rounding. In E the \textbf{input} block densities are \((1\pm5\gamma_D)d_D\) with \(d_D\ge12\lambda^2\), and the allowed free-side sizes are \((1\pm10\gamma_D)(\delta+6\lambda)m/2\). Thus each physical factor in these input tests is at least \(p_-/2\), and a free side at least \(\delta_-m/3\). The tiny \emph{target residual density} \(d'\) in E is not a constraint on a repair candidate in the full input graph.

For every forest and side, with \(j=0,1,2\) distinct specified neighbours, the RP input tests therefore give at least \FitDisplay{(\delta_-m/4)(p_-/2)^j} eligible sites, after omitting the fixed names. Reserving their own slot and all \(j\) distinct edges has independent probability \(\sigma^{j+1}\) over the candidate sites, as in Fixed-path-reserve. The expectation is at least \(\delta_-p_-^2\sigma^3m/16\). Chernoff gives at least \(\delta_-p_-^2\sigma^3m/32\) sites simultaneously over the old forest, side and fixed-name lists; the exponent is above \(m/10^{234}\). After the finitely many exclusions within one preliminary path there are at least \(m/L\) choices at every entered step.

Now set \(\mu=10^{-80}h/L^2\), keeping \(e_0=10^{-60}h\) and \(\zeta'=e_0\zeta/100\) exactly as before. All ordinary fractional and independent split forecasts use the \textbf{same} weights, reserve probability and normalization. Sequentially inside a path the actual density bound is \(L/m\) per prescribed position, so the repair argument applies verbatim: \(L\sqrt\mu=10^{-40}\sqrt h\) and \(L^2\mu=10^{-80}h\) are unchanged. This preserves quota rounding, each true repair hit bound and the exact old endgame edge/slot counts.

\subsubsection*{3. The shorter-rate numerical ledger}

Here \(\log_{10}L=232.20259\ldots\), and the reciprocal logs of \(\mu_D,\mu_E\) are \(873.40519\ldots,841.40519\ldots\). Use the unchanged rate divisor \(10^{53}(A+1)\). Then \(A+1<2121\), \(\ell/32>10^{-932}\), and the active pair inflation is below \(10^{922}\). The repair reserves, old \(\zeta=10^{-1060}\), and support tails all retain the conservative \(m/10^{3850}\) exponent. At this order the original \((\mathrm{W\!-\!D})\) requirement \([10^{10}9^4/(\Gamma\zeta_D)]^3\) costs \(4250.451\) decades and so still fits.

For both bounded paths take real-rank ceilings \(b_l=m^{-.680-.226(l-2)}\). The one-deficit requirement \(10^{375}\) is below \(m^{.094}\), and the larger-deficit power is at least \(.208d_{\rm lab}\) against \(10^{550d_{\rm lab}}\). The live proof of \hyperref[src:Real-rank-path]{Real-rank-path} uses jumps at most \(2B\,10^{922}m^{-.226}\) with \(B=14\) here, and its actual pair-incidence variance sum at most \(16B^2(A+1)10^{922}m^{-.226}\). It gives a Bernstein exponent above \(m^{.226}/10^{934}\) at tolerance \(1/4\). The unit proof with its unchanged larger variance bound \(10^{15}\bar b\), \(\bar b=10^{922}m^{-.680}\), gives exponent above \(m^{.680}/10^{2803}\) at tolerance \(\ell/32\). Both pay the original polynomial and entered-prefix unions: at the floor their logs exceed 27 and 91. The pair drift \(\bar b\ll\ell\), signed potential drift \((A+1)\ell=\mu/10^{53}\) with its original constants, and exact repair/vacancy conclusion all still hold.

For E retain the independently checked side-bit tolerance \(10^{-800}\); now \(.4\log_{10}m\ge1702.4\), which still pays its squared tolerance, exact flips and aggregate (23), and \(100\lambda_-^{-2}N^{-.4}<10^{-1350}\). The other (RP) finite tests, the thicker F conditions and the paired G floor \(<10^{4158}\) are unchanged.

If used at this local order, the separate rare-spending upper calculation of \hyperref[src:Thicker-path-4480]{Thicker-path-4480} §2 also only needs \(N>10^{4256}\) \textbf{under its actual ordinary matching hypotheses}. Its worst exponent is \(N/10^{4210}>10^{46}\). This does not extend the ordinary matching lemma to any smaller height on its own.
\subsection{A Pre-matching Load Test for Backup Assignments}\label{src:Backup-mass}
\noindent\emph{Archival source: }\nolinkurl{proof/Backup-mass.md}\par\smallskip\noindent\emph{A pre-matching load test for backup assignments}\par\smallskip
This supplies \textbf{only} the weighted test at entry to the ordinary matching. Use the anchors, actual erasures and physical colors of \hyperref[src:Reduced-spokes]{Reduced-spokes}, \hyperref[src:Late-secondary]{Late-secondary} (LS), \hyperref[src:Old-primary]{Old-primary} (OP) or any construction with the following same outputs. In particular no posterior independence of chosen labels and the backup colors is needed.

Let \(B(r,y)\) be the actual normalized \textbf{backup physical} tag (not the structural mass \(B(v)\)); it is at most \(U\). It is zero on prohibited pairs and is bounded by the corresponding dummy-completed raw subcolor divided by its unconditional probability. Require \(U\ge10^{250}, N\ge U^{45}, K\le101U^5, K/T\le U^{-8}, q_0\le3N/T,\ X\le U^{.22}\). Retain the original structural bounds, including at most \(2q_0\) meetings in a guest, the at-most-\(3T\) basic mass bound, the actual upper host estimates in §1, and the one-address public estimates below. These are weaker \textbf{local} requirements, not an extension of the order bounds of the cited sources.

For any position \(v\) of atom \(A\) of guest \(i\), put \(w_v=1+d_v\), including the attachment incidences in its atomic degree \(d_v\). With primary image \(p\) and, when present, secondary image \(q\), form \FitDisplay{d_{A,y}=\frac1{10^4 N}\sum_{v\in A} w_v\,1_{i,y\ {\rm far}}\,
               B(p,y)^{[v\text{ first}]} B(q,y)^{[v\text{ special}]} .} Here first denotes adjacency to the primary, special adjacency to the secondary, and an absent factor is one. Far is the same fixed smaller-relation condition as for a legal backup slot, determined before placing the new anchors. One can further restrict this nonnegative sum by any zero-one conditions necessary for a successful backup visit, determined before the matching. The test is included for each \(y\). Then \FitDisplay{0\le d_{A,y}\le \frac{4KU^2}{10^4N},\qquad
                  \sum_A d_{A,y}\le N .\quad\text{(1)}} In particular this assertion does not require a double-attached position to have small degree. It can be the center of a large pendant star.

\subsubsection*{1. The primary estimate}

At any anchor occurrence \(a\) take the deterministic basic mass \(b_a=\sum_{v:\ v\text{ first at }a} w_v\). It is at most \(3T\) and sums to at most \(10N\) per guest. Use one additional instance of each of the following \textbf{one-sided} tests, with this same predetermined array; they give, simultaneously for every host \(r\), \FitDisplay{\sum_{a:r_a=r} b_a\le 400N.\quad\text{(2)}} Indeed old nonhubs contribute at most \(100N\) by the \(4/N\) hit law and OP §2. For new anchors use \hyperref[src:Separate-shadow]{Separate-shadow} (SS) §2 (2) with outside factor one, \textbf{including} meeting anchors. Use its restored error at the calling scales, not its obsolete sufficient \(10^5 U^{12}\omega\) proxy. An additive error below one and the \(3\sum b_a/N^2\) bound suffice, giving at most \(61N\). A pin primary uses the fixed-host absolute-majorant (B) with the sums of \(b_a\) grouped at each hub. As in \hyperref[src:Exposure-and-errors]{Exposure-and-errors} §3(2), one actual injection at that hub can give at most one hit at \(r\), of weight \(\le3T\); the \(100N\) conditional majorant followed by the actual centered test gives at most \(101N\). No weight depending on the eventual matched or missed status occurs in these tests. One can alternatively use the already tested full nonnegative incident mass at each primary if it majorizes \(b_a\). The tests require no estimate on a fiber chosen after observing its eventual mass.

By the dummy-completed raw independent bits at distinct unordered pairs, the row and column sums of \(B\) are at most \(2N\) simultaneously, with failure at most \(2N\exp(-N/(4U))\). Actual unavailability can only decrease this bound. Therefore even without requiring \(i,y\) far, \FitDisplay{\sum_{A,v:\ v\text{ first}} w_v B(p,y)\le 800N^2.\quad\text{(3)}} Other positions without a primary tag have total basic mass at most \(20N^2\). This leaves the secondary factors to remove.

\subsubsection*{2. A later secondary}

A bridge with meeting secondary can be charged in full, even retaining both tags. There are at most \(4q_0\) such incoming bridges per guest, each of total charge at most \(4K\), for at most \(2N\) guests. Their combined contribution is at most \(96U^2(K/T)N^2<N^2\).

For a nonmeeting secondary the only earlier link is this bridge. Use the one-variable public tests of LS (1), now with a backup instead of secondary tag: \FitDisplay{\frac{1}{N}\sum_r O_{0,i}(r)U_i(r),\qquad
 \frac{1}{N}\sum_r O_{0,i}(r)U_i(r)B(r,y)
                          =1\pm .01} for each displayed sum, whenever the second is needed (\(i,y\) far). The shadow tag \(U_i\) is not the normal or backup slot. This uses the same separated addresses \((i,r),(y,r)\), the same prescribed coefficient, and the same range \(\le2XU\); use the actual restricted marginal when required. The backup mark is a subcolor of the physical protection across distinct pairs just as the secondary mark is. It is not multiplied by its own protection or by any different mark at that pair. Include the tests at public exposure and account for the same subsequent erasures as in LS. At the sampling step of the later endpoint, (A) has no earlier direct factor. Removing up to \(6\zeta N\) terms from the denominator, with \(\zeta=10^4 U^{-5}\), and dropping all nonnegative omissions in the numerator gives \FitDisplay{\mathbb E[B(q,y)\mid\mathcal F_{\rm before\ }q]
            \le \frac{1.01}{.99-12X\zeta}<2 .} Only this upper bound is needed. There is no corresponding assertion for a meeting.

The coefficient of this factor is \(f_q=w_v1_{i,y\ {\rm far}}B(p,y)^{[v\text{ first}]}\) at its unique special position. It is known before placing \(q\): in particular \(p\) is earlier, even if it is a free pin. For an unrestricted upper bound ignore any further desired restrictions. By (3) and the untagged mass bound, \(\sum f_q\le820N^2\). This estimate is needed only on successful paths and is \textbf{not} a conditioning event. Each summand \(Z_q=f_q B(q,y)\) is bounded by \(M=4KU^2\). The exponential chord inequality gives \FitDisplay{\mathbb E\exp\!\left(\sum_q[Z_q-2(\mathrm e-1)f_q]/M\right)\le1} on the usual stopped process, including the first crossing. Consequently the probability of \(\sum Z_q>4000N^2\) together with \(\sum f_q\le820N^2\) is at most \(\exp(-1000N^2/M)\). Use the same union over the \(N\) labels. Combining this, the meeting bound and the at most \(820N^2\) nonspecial contribution proves (1). The individual bound uses \(\sum_{v\in A}w_v\le4|A|\).

\subsubsection*{3. Interface}

After all anchor data and masks are fixed, use coefficients \(d_{A,y}\) on the individual missed-atom indicators. Their initial prediction is zero because the atom-token mass is one. A matching result controlling these tests at additive \(\nu N\) thus bounds the \textbf{unnormalized} displayed numerator over all missed atoms by \(10^4\nu N^2\) at each \(y\). There may be up to \(2N^2\) distinct tokens in one such test, so an older theorem requiring only \(2N\) nonzero terms cannot be invoked unchanged. This lemma provides their small individual and total weights, not the matching concentration or the subsequent variable-parent transfer. \(\square\)
\subsection{Balancing Ordinary Slots and Two Pin Surpluses}\label{src:Balanced-offers}
\noindent\emph{Archival source: }\nolinkurl{proof/Balanced-offers.md}\par\smallskip\noindent\emph{Balancing ordinary slots and two pin surpluses}\par\smallskip
This replaces \hyperref[src:Interior-occupancy]{Interior-occupancy} (IO) §§2--5, with the following changes also to its cuts and laws. Use the actual prelisted roles of IO and \hyperref[src:Frozen-child]{Frozen-child} (FC) and both directions of the separated signed comparisons. The scalar, pressure, inventory, companion, matching and terminal bounds are separate. Here \FitDisplay{U=10^{224},\qquad U^{15}\le N\le10^{8100},\qquad
 v=\log N\le N^{.0012},\quad x=5.52,\quad T=U^{-x}N/v,\quad
 w=3.08,\quad K=\lceil100U^w\rceil<U^{3.089}.} Indeed \(\log_{10}(3360\log10)<3.90\). Use the same \(X=8.5\cdot10^{41}\), true \(Y=10^{85}\), \(h=8\cdot10^{41}\), \(S\ge10^{-39}\), paired protection and auxiliary laws; \(a_A^{-1}\le U^{2.5}\) in P.

\subsubsection*{1. Offers and old counts}

Let \(m_i\) be the guest order less its free pins and, in S, the reserved terminal leaves, fixed before the trials. This upper bounds the number of ordinary positions and is at most the number of nonpin edges plus one. In the normal slot offer replace \(F_i(y)+\kappa/20\) by \FitDisplay{\max\{F_i(y),m_i/N\}+\kappa/20.} Here \(F_i\) is the old normal \emph{demand} before slack, not a transition. Use the new reciprocal everywhere in \(G_i\), the normalized normal slot tag. In particular \FitDisplay{0\le G_i(y)\le X,\qquad m_i G_i(y)\le N.} There is still room: in the second case pin plus terminal demand before slack is at most \((2-1.30\kappa)(n+1-m_i)/N\), by the one-site bound of \hyperref[src:Paired-bulk]{Paired-bulk} §1. Adding \(m_i/N\) gives at most \(1-.64\kappa\), using \(N=2n+1\). The first case is unchanged. Use the same actual conditional vacancy prices with this offer. The raw bit law and pin masks are unchanged by it, and the normalized color estimates use only the affine rule and the old upper ranges. Include the separated two-slot upper tests \FitDisplay{\sum_i m_i U_i(y)G_i(z)\le2SN^2} with the shadow \(U_i\), on admissible pairs, in the guest-variable lists; their unrestricted target is at most \(SnN+2N\). All pairing, index-collapse and mate exclusions remain in force.

Call a hub small if \(w_j\le NU^{-8}\), with \(w_j\) its number of free pins. Inflate by \(1+\mu_j\), with \FitDisplay{\mu_j=U^{-2.735}\ \text{if small},\qquad
                 \mu_j=U^{-3.11}\ \text{otherwise}.} Test using this same deterministic factor in each initial denominator, including in a sum over different hubs at one slot. Use the actual increased intensity in the affine color predictor. For the pointwise fit and raw protected margins one can use the larger increase throughout (\(20U^{-2.735}\ll a_A\) on P); the stronger unused-winner bound is proved separately below.

Take \FitDisplay{\begin{gathered}
 q_0=3U^{5.52}v,\qquad B_0,D\le U^{8.619}v,\qquad
 V_b=U^{5.77}N^{.0024},\quad V=U^{8.64}v,\quad R_h=U^{8.62}v,\\
 \epsilon_{\rm initial}=U^{-8.50},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)=
 (U^{-3.42},U^{-8.15},U^{-2.902}/D)N^{-.0002},\\
 (A_p,A)=(U^{3.46},U^{8.377})N^{.00030},\qquad
 (W_f,W)=(U^{2.942},U^{3.129})D N^{.00030}.
 \end{gathered}} Use the scores and \textbf{directed} first-role veto of IO §1. The same sums \(U^{.040},U^{.227}\) apply and \(4U^{8.50}+A+2<R_h<V/10\). Include the fixed mates as usual. The original hub sort and branch-first caps of \hyperref[src:Original-hubs]{Original-hubs} fit \(V_b/10\), including the voluntary parity cap and maximizing-prefix rule of IO. For the subsequent old nonbranches replace the coarse host stop by \(100 B_0\) in cumulative one plus hull degree, including the crossing step with possible overshoot three. Indeed all these increments are at most three, with at most \(2NB_0\) positions and conditional label probability at most \(4/N\) up to the stop. The exponential chord at \(1/3\) gives failure probability at a given host at most \(\exp(8(\mathrm e-1)B_0-100B_0/3)\). Use the same argument for provisional labels. The combined occupations and played degrees are below \(V/10\); the exceptional guest count fits it too. The exclusion estimate below verifies the conditional point bound through the first crossing, since branch vertices face the earlier branch cap and other vertices have at most two earlier old neighbors.

The resulting inequalities include \FitDisplay{\begin{gathered}
 e^2T>8K,\quad N>100(q_0+1)K^2,\quad D(q_0+2)<N,\quad
 B_0<N/(10K),\quad K/T,\ B_0/N<U^{-6.36},\\
 q_0+2U^{.2}q_0^2+2N/U^2<3U^{-2}N,\quad
 5V+q_0 V_b<U^{-3.65}N,\quad V/N\le U^{-6.342},\\
 A_pD/N<U^{-2.898},\quad W_f/N<U^{-3.416},\quad
 W/N<U^{-3.229},\quad C_*/N=(10^3 XV/a_A+10W)/N<U^{-3.20}
\end{gathered}} with the same S convention. For example the overlap exponents use \(8.619+.0015(15)-15=-6.3585\) before adding the corresponding \(3.46,2.942,3.129\).

\subsubsection*{2. Count and pin estimates}

Use IO's unmodified, direct and mixed classes. The sharper large-hub estimate below is needed only on the unmodified individual \textbf{count}, not on an incoming average. Keep FC's link-only preliminary lists with division by \(\eta\) of their deterministic masses before nonnegative omissions; restore the scale at once and use actual masses in stopped placements. Include the unmodified incoming winning count restricted to small hubs. In a slot that is one bounded indicator, not the sum of absolute ranges of individual mutually exclusive alternatives.

Take the per-exposure tolerances \FitDisplay{U^{-2.95},\quad U^{-2.73},\quad U^{-2.535}
 \quad\text{and on a large-hub count }U^{-3.16},} times \(N^{-.0002}\). The raw powers are at most \(\max\{2(3.16+.03),2(2.73+.49),2(2.535+.60)\}=6.44\). For the later powers use the same conditional stops and variances as IO, in particular \(20Y<U^{.39}\) and the stripped stop \(U^{.03}\). Thus \FitDisplay{\max\{5.90+.06,\ 5.46+.39,\ 5.07+.80\}+.227=6.187.} With the earlier constants, including \(10^{10}\) in the later bound, the exponents exceed \(N^{.999}/(U^{6.54}V_b)>N^{.15}\) and \(N^{.999}/(U^{6.233}D)>N^{.006}\). On a large-hub count alone the point and variance bounds use \(N/w_j\le U^8\) in place of \(D\); \(6.32+.06+.227+.046+8<14.66\) suffices. The exponents pay all polynomial unions. Use \(L+3\le300\) and \(1000 U^{20}N^{-8}<U^{-99}\).

Use \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE) with \(d_*=U^{-5.55}N^{-.001}\), final threshold \(U^{-5}\): \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and the two chord exponents exceed \(10^6v\). Initial omissions and actual old terms fit \(10^7U^{3.2}V/N<U^{-3.11}\) and \(10^5U U^{-5}\). On a large-hub count the initial ideal loss is at most \(20V/N\) by the at most \(10V\) unavailable labels and density bound two.

Use the following separate charges for the additional \(Q_p\) erasures, in initial normalization.

\begin{itemize}
\tightlist
\item
  For a single hub at most \(2A_p\) entries are erased (the two fixed names are the guest and its hub host), so the count costs at most \(2A_p D/N\), or \(2A_p U^8/N\) on a large hub. Consequently the relative errors on the actual counts are at most \(U^{-2.894}\) on all hubs and \(U^{-3.13}\) on large ones. In particular both surpluses pay their errors.
\item
  Unmodified general averages can still use \(10^5 A_pD/N\). On a direct comparison retain the aggregate-only erased-entry charge \(400 A_pD/N\) of \hyperref[src:Indexed-drift]{Indexed-drift} §2. No individual direct lower comparison is used.
\item
  On ordinary mixed averages use \(400 X^2 A_pD/N\). For a single hub this follows from the first bullet with the two modifiers of FC. At a fixed incoming target at most \(2A_p\) winners are erased, by distinct physical and slot tokens. The coefficient of each before the \(N^{-2}\) scaling is at most \(100s_j X^2/w_j\le100 D X^2\), by WE and FC. The unweighted link specialization does not require a signed mixed comparison with divided masses.
\end{itemize}

Thus, before the usual exterior restoration, use \FitDisplay{(\rho_{0S},\rho_{0L},\rho_D,\rho_E)
      =(U^{-2.77},U^{-3.13},U^{-2.70},U^{-2.50}).} Here \(\rho_{0S}\) works on the general unmodified averages; \(\rho_{0L}\) on large-hub counts. For instance in the mixed case the two leading costs \(400 X^2 A_pD/N\) and \(800 U^{.384}D\epsilon_1\) are both below \(U^{-2.507}\), using the unrounded \(-2.8985\) in the first. Use the actual count accuracy, not the general incoming error: the denominator corrections are at most \(40U^{-2.894}\) and \(10^3X^2 U^{-2.894}<U^{-2.506}\). Even after summing the stage errors these are within the stated budgets.

The number of small-hub winning incidences at each host is at most \(U^{-1}N\). At a hub center this follows from \(V_b\) and the actual count bound. As a target use the unmodified incoming test: per guest the total small \(w_j\) is at most \(q_0 U^{-8}N\), so the normalized forecast is at most \(8q_0 U^{-8}\), plus the general unmodified error. Both bounds have room for their sum. Conditional on the retained winners, uniform injection leaves any one winning entry unused with probability at most \(2\mu_j\). For incoming entries at a given host there is at most one trial per hub and the hub permutations are independent. The chord at one, with total conditional mean at most \(2(U^{-1}U^{-2.735}+U^{-3.11})N\), and the deterministic count at the hub centers give the combined bound \(20U^{-3.11}N\) per host. This is a simultaneous degree assertion, not a claim of independence after placement.

\subsubsection*{3. Messages, old smoothing and grouped errors}

Take \(\omega_g=U^{-4.98}\) and the five nonpin powers of \hyperref[src:Coin-reads]{Coin-reads} in order \FitDisplay{6.16,\quad 4.80,\quad 5.90,\quad4.30,\quad5.03} with the same \(N^{-.0002}\) multiplier. Keep its raw conditional direct-support argument and finite reads. The later squared-range power is at most \FitDisplay{\max\{2(6.16+.564),2(4.80+1.94),2(5.90+.54),
                    2(4.30+2),2(5.03)+2\}+.227<13.71 .} The raw remaining-list power uses \(2(5.03+1.22)\). The exponents exceed \(N^{.998}/U^{13.86}>N^{.07}\). At \(R\le U^{1.22}\) the bias \(10^5R U^{-8.50}\), drift \(800(L+1)R\epsilon_0\), and omission \(10^5 R V/N\) are all below \(U^{-5.09}\); the separate three-direct numerator is upper only. Pure direct keeps \(U^{-5.80}\) by \(100YV/N<U^{-5.95}\), and uniform backup keeps \(.01\) by \(100U^2(K+20)V/N<U^{-1}\).

Use the same prelisted transition scalings, including \(NS/10\) on ordinary P prescriptions and \(N\) for a uniform marked last transition. In a regular main step each nonsparse error is below \(U^{-6.14}\), and the same estimates at the exceptional range \(U^{1.94}\) give total error below \(U^{-4.36}\). Use IO's separate extra entrance charge. The summed tolerances are \FitDisplay{\begin{aligned}
 K[3U^{-6.14}+100 U^{.564}(K+20V)/N]+3U^{-4.36}
       &<U^{-2.65}=\Delta_0,\\
 800 U^{.752}\epsilon_p+100 U^{.752} W_f/N
       &<U^{-2.65}=\Delta_p.
 \end{aligned}} The leading regular omission costs at most \(U^{-2.674}\), and the entrance summands are each below \(U^{-2.655}\). Only forward neighbors of the guest and earlier pin are vetoed at this step. Retain FC's multiplicative prescribed-root rule, its additive variable-root rule, and the true all-order upper and prefix bounds. The two unnormalized S indicator drifts are below \(U^{-3.40}\).

Use independent smoothing \(U^{-5.80}\) in Early-directs §5, exponent \(>N/U^{13.90}>N^{.05}\). Use preliminary \(U^{-3.60}\), single-change threshold \(U^{-3.62}\) (rejection fraction \(2U^{-3.65}\)) and two-change threshold \(U^{-5.80}\) for the original degree-two boundaries, by \(400V/N<U^{-6.32}\). Thus the final old cost is bounded by \FitDisplay{10^4X^3\{Y U^{-3.62}
      +Y^2[3U^{-5.80}+10^6 Vv/N+V/N+U^{-5.80}]\}<U^{-2.65}.} The link-only variant with \(10\eta Y U^{-3.62}\) gives \(U^{-3.38}\), by the same deterministic mass scaling of IO. The reversal, exceptional and unweighted sparse bounds are \(3(T/N)V(V+R_h)/N<U^{-3.21},\ 3T|F_{\rm exc}|/N<U^{-4.92}\) and \(10U^{-6.34}\). The fixed-ball charge \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-5.34}\); the separate meeting charge \(10^3YX^6K/T<U^{-4.85}\). Use centered \(U^{-4.32}N\) on the later secondary and single-position losses: \(8.64+2(.38)+12(.188)+3.089+6/224,\ 9.96+5/224<.99(15)\). Thus (T2) including \(10^4(2X^3)W/N\) costs \(<U^{-2.48}\).

\subsubsection*{4. Integrated losses in P}

Keep IO §5, including the weak relation \(Q'\), with the fixed mate of each label included. Thus \FitDisplay{\epsilon'=U^{-1.30}N^{-.0002}/D,\qquad
   W'=U^{1.60}D N^{.00030}<U^{-4.75}N .} Here and below use nonexceptional guests. Exclude also the exceptional host set from the physical partners in the comparison, at cost at most \(|F_{\rm exc}|\) per row, so that the argument for the intermediate host \(y\) below uses only nonexceptional \(y\). For clarity, if a \textbf{fixed} \(y\) is exceptional, this last exclusion is not used: the fixed-\(y\) proof does not need the bound on the intermediate density. Use this convention separately in each direction. Retain the old sparse ideal omissions. The tests in this section are upper majorants for lost roles only.

\textbf{Modified weak tests.} Write \(m_a\) and \(d_a\) as in IO: counts of first positions under a pin \(a\), and of internal edges from such positions respectively. Each of their guest totals is at most \(m_i\), since each internal edge so counted has a distinct child. Also the second total is bounded by \(l_i\), the ordinary internal edge count. Keep IO (3) with \(H_i=1\). In the incoming test at \(p,y,z\) append the actual second transition density \(F_a(z\mid y)\) to its \(H_i=G_i(z)\) variant, using the actual roles separately when necessary. Test only with all three names outside \(Q'\) of each other and use the same base masks.

The extra factor is deterministic. The IO raw factorization and one-end pilot proof apply unchanged. The grouped range is at most \(100X^4 D/N<U^{.761}D/N\); the conditional variance is at most \(U^{1.57}D/N\) by the same stripped stop. At per-stage precision \(U^{-1}N^{-.0002}\) even \(N^{.998}/(U^{4.1}D)\) and \(N^{.998}/(U^{4.1}V_b)\) suffice as lower exponents, by IO's range proof with the extra \(X\) (raw range \(500X^4/N\)). The drift is at most \(800U^{.761-1.30}\); even allowing the old erasures, normalization and the two exterior physical factors \(X^2\) the total additive error is less than one on the normalized scale. At close pairs use no such estimate. This also proves the unchanged weaker tests with fewer factors. All are public before exposure, using the weak guards only to bound the realized drift.

We will use two refinements for primary attachments.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  At every fixed \(p\), for the actual injections, \FitDisplay{\sum_{\substack{a:p_a=p\\m_i\ge NU^{-2}}}
  \frac{m_a N}{m_i O_h(p)}\le100N,\qquad
   \sum_{\substack{a:p_a=p\\m_i< NU^{-2}}}m_a
           \le100U^{-2}N .\quad\text{(5)}} Here \(i=i(a)\), \(h\) is the pin's hub and \(O_h\) the pin density. To see this, use the unary incoming upper lists with masses \(m_a N/m_i\) and \(m_a U^2\) in the respective classes, zero if \(m_i=0\). Their totals per guest are at most \(N\). For the first class include the factor \(1/O_h(p)\le X\), dividing the list by \(X\) at exposure, exactly as for the unmodified incoming list with bounded guest total in FC §2. As there, omit nonnegative erasures and use the actual denominator against the positive sum. The first ideal mean cancels \(O_h(p)\), the second uses the bound two; both means are below \(5N\) including errors. Each independent hub permutation has at most one hit with jump at most \(10TU^2 X\). The chord at its reciprocal proves (5) simultaneously.
\item
  For \(m_i\ge NU^{-2}\) strengthen IO (4), outside \(Q'\) on \(i,y\), to \FitDisplay{\sum_{a\text{ in }i} m_a F_a(y\mid p_a) E(p_a,y)
                   \le 100m_i .\quad\text{(6)}} Each unit has pre-injection mean at most three, as in IO (4), so sum against the actual guest total, not \(N\). The same transposition argument gives squared jumps at most \(400TX^4 m_i\); \(NU^{-2}/(400TX^4)>10^6v\) suffices for the union. For smaller guests simply use \(X^3 m_i\le N\) including the slot factor.
\end{enumerate}

\textbf{A density bound for three labels.} Use the notation of \hyperref[src:Joint-pins]{Joint-pins} §1 and \hyperref[src:Paired-bulk]{Paired-bulk} §1 for the load array and tilted law. We claim there are deterministic \(g(p)\ge1\), common to all these nonexceptional sources, with \(\sum_p g(p)\le 2N\), such that \FitDisplay{O_h(p)F_a(y\mid p)E(p,y) F_a(z\mid y)E(y,z)
                 \le 10^4 g(p)/S^2\quad\text{(7)}} when \(y\) is nonexceptional. Only positive physical factors need be checked. At \(t_*\le1\) take \(g=1\). The first three factors are at most \(20/S\) by H19 (1), and the last two at most \(20/(S L'_h(y))\) by the same bound at the reversed orientation; \(L'_h\ge.499\). A uniform marked last step also satisfies this inequality directly.

At \(t_*>1\) let \(b\) be the maximizing pre-insertion load, \(d_h=t_{x(h)}\ge b\), \(\sigma=t_*-\tau>0\), and put \FitDisplay{g(p)=1+(\tau-t_p)_+/\sigma .} The sum bound follows since \(\sum_p(\tau-t_p)_+=
\sum_p(t_p-\tau)_+\le N\sigma\). Write \(a_0=1-S/2\) for the untilted parameter (not the physical price). For \(t_y\le\tau\), the formula \(L_h(y)=1+a_0(t_y-\tau)/d_h+(1-a_0)(\tau-t_y)/S\) gives \(L_h(y)\ge1-(\tau-b)/b\ge\sigma/b\), since \(t_y\ge b,\ t_*\le2b\). For \(t_y>\tau\) it gives at least \(1-(t_y-\tau)/2\); here \(t_y-\tau\le\sigma\). Quantitatively \(b\le\tau+\kappa/100\) by the retained prefix bound, so \(\sigma/b\le 1+\kappa/(100b)\), \(b>1/2\), and the latter lower bound is at least .49. The tilt costs at most \(\kappa/100\) and the permitted marginal is at least \(1.30\kappa\). Consequently \(L'_h(y)\ge\sigma/(4b)\). Also the untilted difference \(J_h(p,y)-L_h(y)\) equals \(a_0(\tau-t_p)/d_h\); hence \(J'_h(p,y)\le 6 g(p)L'_h(y)\). Use \(O_h(p)F_a(y\mid p)=J'_h(p,y)\), \(E(p,y)\le3/S\) and \(L'_h(y)F_a(z\mid y)E(y,z)\le20/S\) to prove (7). No lower bound on \(O_h\) at a forbidden placement is used.

Thus outside the three weak cuts the actual injected sum with weights \(d_a\) at \(p_a=p\) of \FitDisplay{F_a(y\mid p)E(p,y)G_i(y) F_a(z\mid y)E(y,z)G_i(z)} is at most \(10^5 g(p)N/S\). Indeed, after the weak comparison both slots have been averaged in the ideal sum. Multiply (7) by the guest masses of total at most \(\sum_i l_i\le SnN\) and divide by \(N\). Include the weak additive error on scale \(N\). For the actual injections use the independent hub chord as in IO (3), now with jump \(\le 10T X^6\). The physical factors were only bounded or multiplied back, not assumed independent. These tests, (5) and (6) all hold simultaneously, before selecting any subfamilies of lost roles.

\textbf{Paying the two directions.} As in IO remove a missing slot guard first on the ideal side for internal edges; a primary guard lost at an otherwise permitted slot is paid on actual suppressed terms. The slot at a first position here means the base normal tag; no tag is inverted at a zero.

\begin{itemize}
\tightlist
\item
  For a primary attachment \(p,y\), veto \(p\to y\) costs one per missing pair. For veto \(i\to y\) at fixed \(y\) use (6) and \(m_iG_i(y)\le N\), or the small-guest bound, on at most \(W\) guests. The \(Q'\)-close cases cost at most \(10X^3 W'\). At fixed \(p\) use (5): for each pin there are at most \(W_f\) lost labels, \(F_a(y\mid p)E(p,y)\le20/(S O_h(p))\), and \(G_i(y)\le N/m_i\) when \(m_i>0\). For small guests use \(X^3\) instead. After dividing by \(N\) this costs at most \(3000X W_f\).
\item
  On an internal edge out of a first position \(y\), veto \(i\to y\) at fixed \(y\) now costs only \(4W\): sum over \(z\) using FC (2), use the ideal pin-averaged first marginal at most two and \(m_i G_i(y)\le N\). At fixed \(z\) keep IO's \(100X W_f\), since each guest loses only its forward neighbors.
\item
  For actual losses from \(p\to y\) at fixed \(y\) keep IO's \(O(W)\) calculation with FC (2) and the unary (3), including its \(Q'\)-close charge. At fixed \(z\) discard \(Q'\)-close \(y,z\) and exceptional \(y\), each at cost one per physical partner. For close \(p,y\) or \(p,z\) pay \(200 X^6 W'\) as in IO. On the rest use the actual three-label sum following (7). For each \(p\) at most \(W_f\) values of \(y\) occur. Since \(\sum g\le2N\), the \(N^{-2}\) normalization gives at most \(2\cdot10^5 XW_f\).
\end{itemize}

All terms are positive majorants with the old scalar, message and exceptional-source costs separate. Including IO's base and comparison-only losses, the integrated geometric error in both directions is therefore bounded by \FitDisplay{\frac{10^{10}}{N}
   ( U^3 V+XV/a_A+W+XW_f+X^6W') < U^{-3.10}.} For example the exponents of the two large-relation terms including the constant are below \(-3.184\); the base \(V\) term is below \(-3.297\). This proves the stated public and geometric inputs only. \(\square\)
\subsection{Balanced S and P Scales: Charge the Live Degree, Not the Host Count}\label{src:Balanced-stock}
\noindent\emph{Archival source: }\nolinkurl{proof/Balanced-stock.md}\par\smallskip\noindent\emph{Balanced S and P scales: charge the live degree, not the host count}\par\smallskip
Keep the variable-stock convention of \hyperref[src:Stock-family]{Stock-family}, order four and all the bulk substitutions of \hyperref[src:Split-rates]{Split-rates} and \hyperref[src:Short-projection]{Short-projection}. This note affects \textbf{only} the common value of \(U\), S terminal accuracy, and the P stocks and error tolerances; it is not a source of stock or a new matching size argument. Assume \(96\le t\le537\), \(\theta=10^{-t}\). One may take \FitDisplay{u=\max(1100,8t+100),\quad U=10^u,\qquad X=10^{t+5}\le U^{1/8}.\quad\text{(BS)}}

\subsubsection*{1. S: use the degree bound in column repair}

In \hyperref[src:Effective-S-terminal]{Effective-S-terminal}, keep \(\delta=\delta_S=10^{-t-2},\ \chi=\delta/1000,\ \kappa=\delta/4\). Use \FitDisplay{\epsilon=10^{-26}\delta^8=10^{-8t-42}} in place of the accuracy in its (2). This is still above \(a_S=200/U\). The one-place bounds, \(R^0\) shift, double-slot counts, common-neighbor count, three-address test and array estimates up to the flow in §4 hold: they use \(\lambda\ge\delta\), errors bounded by \(\epsilon\le10^{-26}\delta^8\) and \(E=10^6\epsilon\delta^{-3}=10^{-20}\delta^5\), with \(1/N<\epsilon\). In particular \(\Delta(R)\le2.1\delta N\), the sum of absolute incident flow charges at any column is below \(8\cdot10^7 E/\delta\), and every pair of sites has at least \(\delta^4N/(8\cdot10^6)\) allowable transfer rows where required. No estimate before the individual entry change in §4 requires an extra factor of \(\delta\) in this accuracy.

The individual entry change in that transfer is now at most \FitDisplay{\frac{6.4\cdot10^{20}\epsilon}{\delta^8N}
                     =\frac{6.4\cdot10^{-6}}N .} Every original legal entry is at least \(1/(11N)\), and the initial normalization changed entries relatively by at most \(2E\). Thus the new \(p\) remains zero on illegal triples and satisfies \(p=(1\pm.001)P\) on legal ones. The \textbf{additive} charge on the sum for a fixed guest and tip \(x\) is at most \(6.4\cdot10^{-6}d_R(x)/N<\delta/3000\), since all transfers affecting this sum occur at tails adjacent to \(x\). Hence the final slot sum is still at most \(1-\delta/100\), by (4) and normalization. In the orientation step this weaker relative bound suffices: the oriented weight is at most \(1.001\cdot5000\delta^{-3}(30/\delta)/N<2\cdot10^5\delta^{-4}/N\), and the witness mean is at least \(.999\delta^4 N/(3\cdot10^6)\), leaving the same \(\xi N/10\) deviation for the old lower target \(\delta^4 N/(4\cdot10^6)\). Thus all later reservations, matching and transfer bounds of that note hold unchanged at \(N\ge10^{144t+624}\).

\subsubsection*{2. P: choose a larger correction stock}

Keep \(\kappa=\theta/10\), original \(N\)-based rounding and half-endpoint lower bounds throughout. Replace the reciprocal decimal exponents by \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D &h_E &a_A\\\hline
 -\log_{10}&t+4&2t+11&2t+16&5t+84&10t+180&10t+206&10t+246
 &10t+232&10t+200&26t+348 .
\end{array}} Thus \(d=\lambda_-\sigma_{0,-}=10^{-4t-27}/4\), \(p_-=7\lambda_-^2\), \(\gamma_F=10^{-40}d\) are unchanged. The first three rounded stocks and their ratios are unchanged. Use \hyperref[src:Live-free]{Live-free} with \(\Delta=\delta_-,\mu=\gamma_E\). Indeed \(d\le\Delta^2/100,\ 10^{-50}d\Delta=10^{-5t-81}/8>\sigma_{1,+}\), \(\sigma_{1,+}\le\sigma_{0,-}/10\), and \(\mu\le10^{-6}\sigma_{1,-}^2\). Its extra size requirement has decimal exponent below \(2(10+10t+180+8t+56+t+5)=38t+502\). The \hyperref[src:Relative-pressure]{relative pressures} have exactly the required ratios. We have \(\Gamma\le\min(\sigma_{1,-},\beta_{\rm path}/10^4)\), where \(\beta_{\rm path}=p_-\delta_-/100>10^{-5t-29}\). For \hyperref[src:Restricted-AB]{Restricted-AB} at \(D_{\rm path}=8\), \FitDisplay{\Gamma p_-^4/[10^5(D_{\rm path}+1)]>10^{-26t-340},\qquad
 \beta_{\rm path}^4\delta_-/10^9>10^{-21t-130}.} These are both larger than \(a_A\). Use \(b_*=p_-^{16}\delta_-^{16}\sigma_{1,-}^2>10^{-90t-602}\), \(c=\xi_{\rm path}=\min(a_A/100,\Gamma b_* /(10^8(D_{\rm path}+1)))\), so \FitDisplay{1/c<10^{100t+857}<U^{13}.} In particular all geometric inverse-scale tests at \(U^{20}\) remain true. With \hyperref[src:Proposal-survival]{Proposal-survival} at \(\Pi=U^6\), the coarse auxiliary test \(B_*^{20}\) is covered by \(N\ge U^{260}\).

Keep the nonbulk \(m\ge10^{1520(t+17)}\) size in \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} with \(m=N-1\), including \hyperref[src:Whole-paths]{Whole-paths}. To check the substitution, \(\sigma_{1,-}\) is still below each of \(\lambda_-^2,\delta_-/2,\lambda_-/2,\sigma_{0,-}/2\). Thus the support proof still works; \(\zeta_D=(\sigma_{1,-}/10)^{40}\) and \(\zeta_E=\min(\tau_E^{80},\sigma_{1,-}\tau_E/100)\) do not decrease. Both \(h\)'s, \(\Gamma,\gamma_D,\gamma_E,c,b_*,a_A\) increase; the two \(\tau\) and \(Q\) values and vacancy floors are unchanged. In particular \(h\le10^{-35}\), \(\mu_{\rm path}=10^{-80}h/L^2\) and the truncated supports are no smaller than before, so all reciprocal bounds there, the switched D concentration, and the A--C order comparisons continue to hold. The new size for (LF) fits this same order, and G depends on the unchanged \(d,\gamma_F\).

\subsubsection*{3. Checks shared by both branches}

In the common bounds replace \(h,X\le U^{.1}\) by \(h,X\le U^{.125}\); here \(h=200/\kappa\) for the applicable branch. Still \(100\log U<h\), \(L\le4.34\log h<U^{.1}\) for the layer count, and \(100(L+1)q(\ell+1)\le 10^5(\log h)^3h^4<U\) by \(q\le2h^3,\ \ell\le76h(\log h)^2\). The overloaded prefix count \(4/\kappa\) is below \(U^{.125}\), much smaller than the hub threshold \(U^{31}D\); also \(100/\kappa^3\le U\), and \(100e/\kappa^3\le1\) with \(e=U^{-5}/(1000K)\). Thus the exceptional union estimate of \hyperref[src:Clipped-pilot]{Clipped-pilot} and the prefix exclusion of \hyperref[src:Weighted-projection]{Weighted-projection} hold. The fixed-set compensator \(400XU^2\) still takes \(U^{-36}\) below \(\omega/10\), using \(\omega=U^{-26}\); \(p_-\delta_->10^{-5t-27}>U^{-1}\). The raw omissions in S satisfy \((4W+D^2)/N<\epsilon/100\) by the same bounds. All remaining geometric and matching estimates use the global \(U\) bounds, not the old tenth power.

In S, \hyperref[src:Separate-shadow]{Separate-shadow}'s entire charge is bounded by \(10^{13}X^7U^3\zeta\le10^{17}U^{-1.125}<a_S/1000\) at \(\zeta=10^4U^{-5}\). In P use \hyperref[src:Separate-charges]{Separate-charges}. With \(Y=100/p_-\) we still have \(10^{4t+23}<Y<10^{4t+24}<U/2,\ Y^2\ge X^5,\ \log(1/\zeta)<XY^2\). Its two estimates become \FitDisplay{\begin{aligned}
 10^{14}X^2Y^3\zeta &<10^{14t+100-5u}\le10^{-26t-400}<a_A/1000,\\
 10^{11}X^4Y\zeta &<10^{8t+59-5u}\le10^{-32t-441}
                       <10^{-22t-428}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
\end{aligned}} The second is also less than \(a_A\). Use this absolute estimate on rows and columns of the marked tests, \textbf{not} the superseded cubic comparison. As before \(4W/N+2\zeta+8YX^3\eta+2\nu+2U^{-6}<a_A/100\) by the first estimate with \(\nu=U^{-21}\) and \(4W/N<U^{-149}\). This completes the joint substitutions without changing raw mask or parity requirements. \(\square\)
\subsection{Both Orientations of a Secondary Edge on a Qualified Support}\label{src:Both-companions}
\noindent\emph{Archival source: }\nolinkurl{proof/Both-companions.md}\par\smallskip\noindent\emph{Both orientations of a secondary edge on a qualified support}\par\smallskip
Use the actual law of \hyperref[src:Endpoint-holes]{Endpoint-holes} with its entered unit, codegree and signed-support estimates and the real raw-mask and physical hypotheses of \hyperref[src:Raw-slot-witness]{Raw-slot-witness} (RSW). The parameters are \FitDisplay{U=10^{224},\quad U^{14}\le N\le10^{8100},\quad
 2.90\le w\le2.965,\quad \zeta=10^4U^{-w},\quad
 X=8.5\cdot10^{41},\quad Y\le10^{85},\quad
 B<U^{2.976},\quad a_A\le10^{-480}.} Keep \(p_-=1.12\cdot10^{-84}\le p\le2.112\cdot10^{-83}\), \(\Gamma=10^{-343}\), all actual triggered tags, the host cap \(3\zeta N\) on secondary links and the true ordinary point bound \(2YX^3/N\) for a special position. This note only bounds spending in the \textbf{accepted ordinary matching}; actual repairs, earlier direct payments and their conflicts are not charged by this proof.

Consider one of RSW's actual mixed raw tests, with the chosen physical factor written \(xt\), \(x\) fixed. On its eligible reference names let \(R_*(t)\) require all \(h\le3\) other raw physical factors, all free raw-mask factors (at most \(3-h\) effective rows), and no new conditions. Use both halves in an unpaired test and the actual prescribed orientation in a paired one, as there. Put \FitDisplay{u=\prod_{i\in T}u_i,\qquad b=p^h u,\qquad
 B_*=\Gamma p_-^{h+1}u/10^3 .} Counting both sides in one \(J_0\) row still uses its one bit. Keep all original physical distinctness, index, fixed-name, and mate exclusions. For the mixed test, constant exceptional labels may be omitted here and paid separately at unit cost as in RSW. Include also the full unfiltered test \(h=0,u=1\), including all eligible neighbors.

Prelist the secondary-color version of RSW (1) with center \(x\): \FitDisplay{\#\{t:R_*(t)=1,\ xt\text{ has secondary color}\}
                       \le 8bN/Y.\quad\text{(1)}} The colors are preliminary upper colors, not conditioned on placements or on a final intersection of events. In fact the secondary tag's unconditional probability is \(1/Y\), its physical address is distinct from the companion addresses, and the other raw slot addresses use exactly their actual bits. On either reference half the means are at most \(p^h\prod_i(u_i+a_A)/Y<1.01b/Y\), independently over the eligible indices. Thus the same chord gives (1) including the constant exceptions if needed, since \(bN/Y\ge p_-^3 N/Y>N^{.88}\). This works also for masks of the very guest later contributing a secondary; its normalized slot tag is not averaged here.

Before the first ordinary proposal bits, take the physical-token list \(xt\) with \(R_*(t)=1\), paying one precisely for a secondary assignment of that edge in \textbf{either} orientation. No token is counted twice. With \(x\) receiving the special ordinary position, there are at most \(8bN/Y\) contributing anchor images \(t\) by (1) and at most \(3\zeta N\) links at each. With \(x\) the earlier anchor there are at most \(3\zeta N\) links in all, and for each the same \(8bN/Y\) candidate receivers. Applying the genuine point bound at each permitted argument, the resulting starting weight obeys \FitDisplay{H_0/N\le96 bX^3\zeta
             <\min(10^{-511},10^{-70}B_*).} For the second inequality use \(p/p_-<19\) and \(96X^3\zeta\cdot10^3 19^3/(\Gamma p_-)<10^{-70}\) even at \(w=2.90\). The orientation with the fixed anchor therefore needs no unconditional \(3\zeta N\) error on a four-physical-factor test.

Use the stopped martingales of \hyperref[src:Decaying-companions]{Decaying-companions} with \(t_0=N\min(10^{-500},B_*/100)\). The entered survival correction satisfies \(8(2b_H+B^2b_L)/S_j<1/2\) by the clock and pairs in Endpoint-holes; use \(\lambda N/B>N^{.22}\) and \(2304\lambda B<1\). We have \(H_0<t_0\) and \(t_0/N>10^{-684}\). Thus through the first crossing the active and accepted variances are at most \FitDisplay{64J\lambda B^3t_0<U^{8.96}t_0,\qquad
 600J\lambda B^2N<U^{5.98}N.} Even using jumps \(8B^2\) for both martingales, their individual centered exponents at \(t_0\) exceed \(N/10^{2720}\): \(8.96\cdot224+684+\log_{10}8<2720\) and \(5.98\cdot224+1368+\log_{10}8<2720\). This pays all prefixes and prelisted supports simultaneously; the actual truncated-bit failure estimate is separately negligible. Telescoping the negative drift, the resulting \textbf{combined} accepted charge is \FitDisplay{A_J\le2H_0+3t_0
           <N\min(4\cdot10^{-500},B_*/20).} The original-law proof does not condition the upcoming proposals on the auxiliary stopping test, and retains all distinct real payment and clearance hypotheses. \(\square\)
\subsection{Bounded Reads and Sparseness at the Winning Entries}\label{src:Bounded-reads}
\noindent\emph{Archival source: }\nolinkurl{proof/Bounded-reads.md}\par\smallskip\noindent\emph{Bounded reads and sparseness at the winning entries}\par\smallskip
This supplement strengthens \hyperref[src:Tight-geometry]{Tight-geometry} (TG), with the same separate matching and terminal requirements. It does not change the coloring or the one-atom law. Use the hypotheses there with \FitDisplay{U\ge 10^{1100},\quad 120\le x\le 250,\quad \xi=U^{-x},\qquad
                    N\ge U^{4x+280}.\quad\text{(BR)}} In particular \(x=155\) needs \(N\ge U^{900}\). In place of the two TG overlap parameters take \FitDisplay{\varepsilon_*=U^{-195}/D,\qquad W=4D^3.} Retain the definitions of \(T,D,M\). The arithmetic used below is \FitDisplay{U^{x+30}\le D\le U^{x+31}N^{.0001},\quad
 M\le U^{47}D,\quad
 U^{150}D^4/N<N^{-.003},\qquad U^{285}D^3/N<N^{-.02}.\quad\text{(BR1)}} Indeed \(\log N\le N^{.0001}\); for the last two estimates use \(4x+274,\ 3x+378\) in the numerator exponents of \(U\). The other numerical assumptions on \(h,X,K\), the merge lengths and the paired exits remain valid: in particular \(60KD+2<2N/D,\ \xi\le1/[200(K+1)^4U^{12}]\), and \(\omega^2N/(10^5 U^{16}KT)>U^{23}\log N\) since \(\omega=U^{-35},K\le U^{10.01}\). All conditions on path inputs in TG continue to be assumed.

\subsubsection*{1. Public concentration}

Keep TG's radius-three calculation and grouping of public lists. In the projection of \hyperref[src:Realized-layers]{Realized-layers} (RL) §3, \(3U/\varepsilon_*+2D^3\le W\). On a surviving list the number of \textbf{variable names} affected in any one layer is at most \(400\varepsilon_* N\). As each group has absolute coefficient sum at most \(U^{20}/N\) and at most one normalized pin per product, the new (L2) bound is \FitDisplay{800(L+1)\varepsilon_*U^{40}D<U^{-150}.} This uses the groups of TG §1, not the maximum number of entries per slot.

For independent coordinates and quantities \(F_j\) each depending on a subset of the coordinates, suppose each coordinate occurs in at most \(k\) of these subsets. Then for nonnegative \(F_j\), \(\mathbb E\prod_j F_j\le\prod_j(\mathbb E F_j^k)^{1/k}\): integrate one coordinate at a time and apply Hölder with exponent \(k\) to the factors using that coordinate, padding by ones. For centered bounded variables with ranges \(r_j\), applying this to their exponentials and using Hoeffding's lemma yields the two-sided tail \(2\exp[-2s^2/(k\sum_j r_j^2)]\) at tolerance \(s\).

Use this conditionally at each RL exposure. At the preliminary trials a single copy trial can enter the prediction at either of its endpoints or at any neighbor thereof (overload rule); this is at most \(4D+2\) addresses. At the preceding raw exposure a bit enters only its own address or a neighbor's conditional mean, by TG §1, including raw multipliers. At each later conditional exposure any one coin occurs in at most \(U+1\) output addresses by RL §3. Since an address occurs at at most two variable names in the centered groups, \(k=U^2D\) suffices in every case. No independence after conditioning on the final near relation is used. Thus for the at most \(3N\) groups, \FitDisplay{k\sum_j r_j^2\le 12U^{82}D^3/N .} By (BR1) the exponent at \(s=U^{-100}\) exceeds \(N^{.02}\), as required for the same unions.

\subsubsection*{2. Old labels and repairs}

Use the same sorting, exceptional sets, stops and proposal law as TG. In \hyperref[src:Delayed-skeleton]{Delayed-skeleton} (DS) §2 require a nonhub mark to be far from its guest, but among nonhub marks require it far \textbf{only from its opposite boundary}, if already assigned, of any nonempty omitted interval in \hyperref[src:Paired-exits]{Paired-exits}. These boundary pairs are disjoint: their vertices are in the interiors of the original hull segments, at most one pair per segment. Retain distinctness inside a guest and all of TG's co-occurrence prohibitions.

Here is why this suffices. A two-old component is precisely such an interval with its offshoots. Two old direct predecessors in one calculation of (A) must be its two ends. In the other two-predecessor case a new mark already avoids the old images. With only one old predecessor one needs separation from the guest. A bridge cannot have two old ends; the meeting insertion supplies a new anchor. Keep the full new-anchor exclusions from all old images whenever required. Thus the list of \hyperref[src:Public-tests]{Public-tests} §2 and every direct-tag averaging step of SS remain valid. For the final old-label average use DS §4; projections in it come only from the two old ends of one component, not unrelated old labels. Raw parity marks need no pair separation. The estimate of a fixed small forbidden neighborhood uses only multiplicity.

At each old placement at most \(2(W+1)+D+2MD^2\) labels are forbidden. The number of changed independent proposals has compensator at most \(4D[2(W+1)+D+2MD^2]\); hence except with probability at most \(\exp(-H/2)\) its total is at most \FitDisplay{H=100D(W+MD^2)\le U^{48}D^4.} This uses the exponential moment at 1 through stopping. No reverse bound for the number of steps rejecting one prescribed label is needed: the multiplicity and degree estimates use the conditional point cap \(4/N\), and every comparison to independent proposals uses the total \(H\). For DS §4 the cost, charging a whole guest per altered direct factor, is at most \(U^{10}(8W+8MW+H)/N<U^{-80}\). The conditional averaging over the independent baseline is unchanged.

\subsubsection*{3. Pin losses and other sparse errors}

Use at most \(4W\) exceptions per name and \(8W\) lost candidates per individual hub as in TG. In a fixed-host incoming test distinguish \textbf{ideal} terms from the \textbf{winning indicators}, not all candidate entries. Against the ideal law at most \(16DW\) candidates have an omitted slot or physical pair, each with cost at most \(U^{40}/N\) after taking its mean (the normalized pin factor has mean one, or is replaced by one in the ideal comparison). Against the selected law the same prohibitions remove at most \(8W\) winning entries, since at fixed target \(y\) each forbidden slot \((i,y)\) and each forbidden physical pair \(\{r,y\}\) can contain at most \textbf{one} winner. This remains true for realized forbidden sets. Each such winning term costs at most \(U^{40}D/N\). If a non-pin factor is omitted, bound the entire affected group as in TG; only \(4W\) indices per spoke are involved. For a single-source average split by hub as there, so at most \(8W\) entries are touched before weighting and summing. The PT list for one hub or the local atom tests may also omit indices at any of the \(K+10\) prescribed names. Thus a common bound replacing TG §3's first display is \FitDisplay{400(K+20)W U^{40}D/N<U^{-90}.} The bound does not assume that the deleted entries have their expected values. Before exposure the public lists use only their public restrictions; for an additional removal after exposure use the winning bound and keep the full ideal sums, charging ideal omissions separately if needed. The normalizer comparison at one hub still costs at most \(4DW/N\) on the relative scale.

All the other sparse losses of TG §3 fit directly: the largest counts there are \(100(M+1)(W+1)\) affected guests or \(100(D+1)(W+1)+8N/T\) geometric exclusions, each below \(U^{49}D^4\). The small-neighborhood and fixed-skeleton estimates and the formal exceptional costs therefore meet their stated tolerances by (BR1). No adaptive direct-neighborhood or ordinary occupancy charge is replaced by a sparse count.

For S, \(4W/N<\epsilon/100\). For P use the same three caps of TG §4 except that total movement of leaves is at most \(2H\); thus \(2H+8M^2D<\delta_-p_-N/1000\). The relevant multiplicity exponent \(p_-\delta_-N/(1000M)>N^{.64}\) suffices for the same unions. Also \(4W+8W/\delta_-<N^{.7}\), \(4W<a_A N/100\), \(4M<cN/\log N\), and \((4M+2)/(\delta_- N m_0^2)<(p_-\delta_-/100)^2\) as before, using the lower bounds \(U^{-20}\) in TG and \(m_0=d_A\delta/2\) from Path-AB, where \(d_A\ge p_-\) is the prescribed Stage A density. This completes the size substitution. \(\square\)
\subsection{Direct Geometry and Sparse-error Ledger}\label{src:Bulk-geometry}
\noindent\emph{Archival source: }\nolinkurl{proof/Bulk-geometry.md}\par\smallskip\noindent\emph{Direct geometry and sparse-error ledger}\par\smallskip
Use \hyperref[src:Realized-layers]{Realized-layers} (RL), \hyperref[src:Public-tests]{Public-tests} (PT), \hyperref[src:Delayed-skeleton]{Delayed-skeleton} (DS), \hyperref[src:Delayed-masks]{Delayed-masks} (DM) with the structural choices in \hyperref[src:Common-inversion]{Common-inversion} §1, \hyperref[src:Paired-exits]{Paired-exits} and \hyperref[src:Tree-messages]{Tree-messages} (TM). The \textbf{ordinary matching} must separately allow the new \(\xi\); no pair or endpoint bound is inferred from the estimates here. All path sizes, including (TA-size), and the S endpoint size remain separately required. As in the stated path applications require \(D_{\rm path}\le10\) and \(a,c,\delta_-,p_-,\Gamma,b_*\ge U^{-20}\). In either bulk exposure the old (L0), (Q+), (Q) size comparisons in the geometry, concentration and sparse-error arguments are replaced by \FitDisplay{U\ge10^{10000},\qquad \xi=U^{-760},\qquad N\ge U^{24000}.\quad\text{(BG)}} No other numerical hypothesis on the kernel or tolerance changes. In particular \(X\le U^{1/10}\) and \(\omega=U^{-35}\). Set \FitDisplay{V=UM,\quad W=V^8,\quad R=V^{11},\quad R_*=V^{13},
    \qquad \varepsilon_* =U^{-300}D^{-2}.} Here \(D\) always denotes the hub bound, not the path order. We record a useful common margin \FitDisplay{U^{1000}V^{26}/N < N^{-.04}.\quad\text{(BG1)}} Indeed \(D\le10^5K^3\log N/\xi\le U^{791}\log N\), \(M\le U^{47}D\). Thus \(V\le U^{840} N^{.0001}\), using \(\log N\le N^{.0001}\) in this range. In (BG1), \((1000+26\cdot840)/24000+.0026<.96\). This also gives \(R_*<N^{.46}\).

\subsubsection*{1. Realized layers on the actual lists}

The initial hub ball contains fewer than \(2D^8\) names. The RL §3 projection contributes at most \(3U/\varepsilon_*\) additional names, so their total is below \(W\). The drift loss (L2), now at most \(3200(L+1)U^{47+40-300}\), remains below \(U^{-150}\).

Use only the PT and DS lists. At most \(4M\) terms occur at each variable name, hence at most \(12MN\) per list; the maximum occurrence count of any address in such a list is \(4M\) (or \(8M\) allowing both unordered readings). Group the masses at the same guest and hub as in PT. Every term interacts with at most \(20((4D)^8+U+1)\cdot8M\) terms in a conditional exposure. Thus \(V^{10}\) conditional dependency colors suffice. Each summand has range at most \(2U^{40}D/N\). The number of colors times the sum of squared ranges is below \(U^{82}V^{13}/N\). At tolerance \(U^{-100}\) per exposure, Hoeffding gives individual failure below \(N^{-300}\) by (BG1); for instance the exponent exceeds \(N^{.04}\). This also proves all preliminary TM (8) tests at the same accuracy. There is no use of a concentration bound on a set of \(K\)-tuples. The number of lists and layers is unchanged, so the union and drift bounds of RL stand.

\subsubsection*{2. Skeleton, erasures and anchor tests}

Paired-exits needs \(60KD+2<e^2T/2\), which follows from \(e^2T\ge4N/D\) and (BG1). The exceptional host, guest and hub-image counts remain bounded by \(2D^3,2D^4,2D^5\). All losses of the sorting step are at most \(100U^4D^5/N\) after normalization, hence fit inside \(\omega\). The bounds on forbidden sites, in either direction in DS §2, now fit \(R\): allowing \(10^4\) times \FitDisplay{(2M+1)^8+D^6+(W+1)(M+1)(D+1)} covers the short cycles, exceptions and distance tests. The change here to the probability estimates is to bound total changed first proposals by \(R_*\), not \(R^2\): its compensator is at most \(4DR\), less than \(R_*/10\). Thus the same exponential bound gives failure below \(\exp(-R_*/2)\). The host cap estimates are unchanged. The independent guest calculation in DS §4 still has the stated Hoeffding bound, using \(U^{140}/N\) as an upper bound on the inverse exponent there.

Per affected name the slot or physical losses in DS §3 are at most \(R\); per affected hub there are at most \(2R\) pin deletions, and per fixed endpoint at most \(4DR\). Thus a star average loses at most \FitDisplay{100(K+20)\,(4DR)\,(8M)} terms: use the bound for each fixed spoke and include the deterministic local restrictions in TM. This is also an upper bound for the sparse exceptions in the pin sums and for the initial public exclusions at those spokes (including the exceptional restrictions), allowing either orientation. Include separately \(R_*\) changed proposals, \(2R\) affected guest-slot terms and \(2MR\) old predecessor occurrences in the guest smoothing. Each of these counts is below \(V^{16}\). Multiplying by \(U^{40}D/N\) per term, or \(U^{10}/N\) per changed guest in the smoothing, gives error below \(U^{-100}\) by (BG1). This replaces the loose \(R_*^3\) and \(R^5\) estimates in PT and DS. A pin normalizer changes by at most \(2R/w_h\le RD/N\); use EE's absolute-majorant argument as before. At a TM step the extra cost \((K+10)R_*U^7/N\) is likewise below \(U^{-100}\). The true variable tests therefore have the required \(U^{-60}\) precision.

In SS §§1--4 one may use the bound \(R\) on each neighborhood, with no entropy cost because the small sets are now fixed before actual pin injections and new anchors. The \(R^2\) losses there are covered by (BG1). For clarity, the loose \(100U^4R^3/N\) allowance at the last average in SS §3 is unnecessary: each tested label has at most \(W+1\) near names, at most \(2M\) skeleton occurrences per name, at most \(R\) slot exclusions, and at most \(R\) affected physical partners with at most \(2M\) occurrences each. The corresponding terms cost a whole guest per affected occurrence as in DS §4. Even adding the \(R_*\) proposal changes, the cost is below \(U^{30} V^{16}/N\). The rest of that argument uses the separate adaptive charge controls, not the cardinalities of sparse sets. All stopped jumps of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} and SS still give the required tails, since \FitDisplay{\omega^2 N/(10^5 U^{16}KT)>U^{660}\log N.} The \(T\)-support bounds there hold by \(\xi=U^{-760}\). Thus no later geometric or fixed-order comparison relies on \(R_*^{100}\).

\subsubsection*{3. Terminal geometry}

For S, \(W+1\le\epsilon N\) and the erased rows have errors below the original allowances by (BG1) (here \(\epsilon\ge200/U\)); the (I), (J) and three-factor tests have just been checked at the public-list precision.

For P, retain \(R_*\) as the incidence cap in DM and \hyperref[src:Path-AB]{Path-AB} but use \(R_*<N^{.46}\) instead of \(N^{.01}\) or \(N^{1/20}\). Indeed \(R_*^2/N<U^{-1000}N^{-.04}\). This is enough for the raw-edge, parity-parent, trimming and deterministic exceptional-row losses: \(R_*^2\le aN/100\), \(R_* \le cN/\log N\), \(2R_*+R_*^2<\delta_-p_-N/1000\), and \(2R_*/\delta_-<N^{.5}\). In the Hall step \(m\ge p_-\delta_-/2\) and \((R_*+2)/(\delta_- N m^2)\) is smaller than \((p_-\delta_-/100)^2\). The concentration bounds with weighted multiplicity \(R_*\) still have \(p_-\delta_-N/(200R_*)>N^{.5}\); the \(N^{.9}\) deviation slack covers all column losses and the comparison-array estimates unchanged. The remaining tests with (TA-size) and \(\Pi\), and the exact path completion, are not supplied by (BG). \(\square\)
\subsection{The Clipped Pilot Comparison}\label{src:Clipped-pilot}
\noindent\emph{Archival source: }\nolinkurl{proof/Clipped-pilot.md}\par\smallskip\noindent\emph{The clipped pilot comparison}\par\smallskip
This replaces the \textbf{exposure and geometry size} in \hyperref[src:Bounded-reads]{Bounded-reads} (BR), keeping its list hypotheses and all separate matching, terminal and stock requirements. It does not replace the allocation, matching or atom laws. We only compare to a local pilot in the proof of one moment bound. The sufficient scales are \FitDisplay{U\ge10^{1100},\quad h\ge100\log U,\quad 105\le x\le155,\quad
 \xi=U^{-x},\qquad N\ge U^{3x+240}.\quad\text{(CP)}} In particular \(x=120\) gives \(N\ge U^{600}\); the additional lower bound on \(h\) holds on \hyperref[src:Stock-family]{Stock-family}'s interval with \hyperref[src:Separate-charges]{Separate-charges}.

\subsubsection*{1. Two-step separation rather than three}

Use BR's grouping and \hyperref[src:Realized-layers]{Realized-layers} (RL) with \textbf{radius two} in the original incidence graph. The sorting step of course keeps its own restrictions. Set \(\varepsilon_*=U^{-125}/D,\ W=1000D^2\). The overlap count and grouped (L2) loss now satisfy \FitDisplay{3U/\varepsilon_*+2D^2<W,\qquad
           800(L+1)\varepsilon_* U^{40}D<U^{-83}.} Use \FitDisplay{U^{x+30}\le D\le U^{x+31}N^{.0001},\qquad
 U^{143}D^3/N<N^{-.004},\qquad U^{265}D^2/N<N^{-.02}.\quad\text{(CP1)}} For the latter two bounds the \(U\) exponents before division are \(3x+236,\ 2x+327\), respectively, and the extra \(N\) powers are at most .0003. The initial \(\xi\) checks still hold; in particular \(\omega^2 N/(10^5U^{16}KT)>U^8\log N\).

Conditional on the raw arrays, let \(C_e\) be the untrimmed pilot count of copies of entry \(e\), with success probability \(p_e=w_e/(1-\rho)\), \(\rho=1/h\), and \(q\ge h^3\) copies. At an address \(v\) replace the predictor of RL §2, \textbf{for comparison only}, by one computed with \FitDisplay{\widehat Z_{e,v}=\frac{w_e}{\bar R_e}\frac{C_e}{q}
                 \mathbf1_{\sum_{f\ni v}C_f\le q}
             \quad(e\ni v),} with zero at zero denominator. Since \(w_e/\bar R_e\le1\), these sum to at most one at \(v\). They are at least the true \(Z_e(0)\); unlike those they need not agree between the two ends of \(e\). Predictions for the ordinary colors use the same affine functions of the total. These have absolute slope at most \(U\) and range in \([0,U]\), since they interpolate the two normalized color expectations for a vacant or occupied resource. Each normalized pin prediction uses just its one entry.

Suppose at most two specified successful pilot copies have been conditioned on. At any address the other trials are still independent and have total mean at most \((1-10\rho)q\). Hence the chance of overload there is at most \(\exp(2\rho-9\rho^2 q)\le e^{-8h}\), using the exponential moment at \(\rho\) as in \hyperref[src:Short-locality]{Short-locality} §2. For an ordinary color, the mean absolute change on replacing its prediction by the comparison is at most \(2Ue^{-8h}\), even conditional on \textbf{one} specified successful copy: sum \(C_e/q\) over neighboring entries lost by overload at the other end, exposing one summand's success as the second conditioning. The expected unconstrained sum of \(C_e/q\) under the first conditioning is at most two. For the pin normalized by \((1+\eta)A_e\), the mean comparison value is at most \(p_e/[(1+\eta)A_e]\le 3\) by the protection factors, and the mean absolute change is at most \(3e^{-8h}\). Also the expectation of either normalized pin times the absolute change of another color is at most \(6Ue^{-8h}\): dominate the pin by its untrimmed normalized count and condition on each successful copy in that sum. These estimates avoid paying \(D\) on a rare event.

For a product of up to 20 tags, at most one a pin, replace the factors successively. Since addresses of the same term have distance greater than two, the comparison predictions there are independent conditional on the raw bits: only incident trials are used. Replacing their individual means back by the true pilot means costs the same type of error. The discrepancy between the true product expectation and the product of true means is thus at most \(1000U^{20}e^{-8h}\), uniformly in the raw arrays. After summing the group majorants it is below \(U^{-100}\). The true means are exactly the RL raw conditional intensities and affine color expectations. Each uses raw bits at its address and neighbors only, so their products have the required raw factorization at distance greater than two, with the unchanged raw multiplier rule. Compare the raw list \textbf{of these products}, not the biased conditional pilot list.

\subsubsection*{2. Concentration, still using the actual pilot}

Apply BR's read bound \(k=U^2D\) to the raw lists just specified and to the \textbf{actual} conditional pilot lists. The read count of the actual lists has not changed. In one group the absolute value is bounded by \(U^{40}D/N\), and its mean absolute value by \(3U^{40}/N\). The latter follows by taking the first moment of the possible single pin conditional on raw bits, using only range bounds on the other factors; the same estimate is pointwise at the raw stage. The sum of variances is at most \(9U^{80}D/N\).

BR's Hölder argument with the ordinary bounded-variable Bernstein moment estimate gives exponent at least \FitDisplay{\frac{s^2}{2k(9U^{80}D/N+2U^{40}D s/N)}} at tolerance \(s\); indeed the independent-factor logarithmic moment bounds are evaluated at \(k\) times the argument and each divided by \(k\). At all later conditional layers one may use \(k=U^2\) and the squared-range bound \(12U^{80}D^2/N\) instead. At \(s=U^{-90}\) both exponents exceed \(N^{.02}\) by (CP1). Thus the same union, pilot comparison and grouped (L2) drift give RL's \(U^{-80}\) accuracy.

\subsubsection*{3. Physical neighbors at the old placements}

Keep the original \(M\) in unaltered formulas, but stop the nonhub proposals at the stronger multiplicity \(M_0=100D\), requiring that bound also on the independent baseline. This works because there are at most \(2DN\) steps of conditional probability at most \(4/N\), so the exponential moment at one bounds a cap hit by \(N\exp(-50D)\). Including hubs the multiplicities are below \(102D\).

Use BR §2's opposite-end test, and instead of forbidding \textbf{all co-occurrences} only require that each already assigned skeleton neighbor forms a pair not already played. All mutual hub edges have been played first, and the other skeleton edges are played when the later endpoint is assigned. Each host has at most \(102D^2\) such used pairs. New pairs at a step are distinct because labels within the guest are distinct. No subsequent step uses a prohibition on mere co-occurrence: PT uses the original hub graph and the realized relation, pair caps in ordinary placements concern links, and the old-edge and immutable deletions use only actual pairs. In particular the old image multiplicity estimate and independent-proposal comparison in BR do not require a reverse co-occurrence bound.

At a step with \(j\) previously assigned skeleton neighbors the exclusions number at most \(2(W+1)+D+102jD^2\), negligible against \(N\) by (CP1), giving the promised \(4/N\) cap. Summing, \(\sum j\le 2DN\) by the skeleton edge count, since each skeleton is a forest of order at most \(D\). Hence the compensator for changed proposals is below \(10^4D^3\), and one may take \(H=10^5D^3\), with failure at most \(\exp(-H/2)\). The other deterministic checks at the old placements of BR use \(D^2/N\) or less and are unchanged.

\subsubsection*{4. Sparse losses}

Use \(4W\) per name for the realized relation, exceptional sets, occupied slots and used pairs together. Indeed the exceptional union of hub images from TG §2 is bounded by \(UD^2\) there, but the sharper \(O(D^2)\) bound needed here follows as follows. In the overloaded prefix the count of exceptional hosts is at most \(100/\kappa^3\); their incident guests are at most \(100D/\kappa^3\). Each guest has at most \(3N/(eT)\) skeleton marks by \hyperref[src:Paired-exits]{Paired-exits}, and this is at most \(eD\) for \(e=\eta/(1000K)\). Since \(100e/\kappa^3\le1\) by \(200/\kappa\le U^{.1}\), the union in question has size at most \(D^2\). The original formal-law losses use precisely these sets and their normalizations: deleting a row/column set of size at most \(D^2\) costs at most \(100U^4D^2/N\), and deleting the exceptional guests in a fixed ideal ordinary density at most \(100U^4D^2/N\) as well. The weaker bound \(100U^4D^3/N\) is still enough at (CP1).

With \(W=1000D^2\), the pin loss bound of BR §3 is \FitDisplay{400(K+20)WU^{40}D/N<U^{-90}} by (CP1). The fixed-predecessor cost in BR §2 is at most \(U^{10}(8W+8M_0 W+H)/N<U^{-80}\); here and for multiplicities use \(102D\) in place of \(2M\). The other SS charges for sparse omissions are bounded as in BR using \(100(102D+1)(W+1)\) affected guests or \(100(D+1)(W+1)+8N/T\) exclusions. Both are below \(U D^3\). These estimates recover the former TM and SS tolerances.

In the terminal checks \(4W/N<\epsilon/100\) in S; in P \(2H+8M_0^2D<\delta_-p_-N/1000\), \(p_-\delta_-N/(1000M_0)>N^{.6}\), \(4W+8W/\delta_-<N^{.7}\), and all remaining multiplicity inequalities of BR follow from (CP1) with the unchanged \(U^{-20}\) input floors. Thus neither pre- nor post-trimming receives an error from the comparison pilot. \(\square\)
\subsection{Bypass Closed Triples When Tracking Joint Survival}\label{src:Closed-triples}
\noindent\emph{Archival source: }\nolinkurl{proof/Closed-triples.md}\par\smallskip\noindent\emph{Bypass closed triples when tracking joint survival}\par\smallskip
Use \hyperref[src:Rigid-six]{Rigid-six} (R6) with \hyperref[src:Continuous-credits]{Continuous-credits} (CC) and the same genuine inputs there. This is a matching substitution only: no public projection, assignment, pressure, conditional repair, or terminal input is inferred from the size. Use \FitDisplay{U\ge10^{235},\quad X\le U^{.2},\quad x=13,\quad
 N\ge U^{40},\quad v=\log N\le N^{.0005},\quad
 T=U^{-13}N/v .} Keep the actual cap \(\lfloor T/(UK^2)\rfloor\), \(K=\lceil100U^5\rceil\), \(B=2K+2\le U^{5.01}\), and the schedule, initial pair ceilings, entered-round convention and normalization \(S_j^{l-1}W_L(j)\) of R6. In particular \(S_J^{-1}<U^{6.13}\), the all-pair ceiling is \(b_H=U^{-12.35}/v\), light ceiling \(b_L=U^{-22.35}/v\), and restricted endpoint-pair ceiling \(U^5/N\). We prove the hierarchy for CC without additional sampling or a dependence on previously lost tokens.

\subsubsection*{1. Lists to be tracked}

Use the R6 higher ceilings with \FitDisplay{\alpha_l=.283\min(l-2,6)+.410\max(l-8,0).} For ordinary quadruples which are rigid as in \hyperref[src:Rigid-four]{Rigid-four} (R4), replace \(\alpha_4\) by \(.32\). In the restricted family replace \(\alpha_5,\alpha_6\) by \(.775,.95\), respectively, \textbf{only} on lists with two new labels. This is static: the atom, guest and designated nonattached endpoint image \(y\) are fixed, and any other label in the list not an anchor of the atom is new on every contributing assignment.

There is one further change. For each ordinary triple \(L\) track only its \textbf{open mass}: omit an assignment \(f\supset L\) from this particular sum if \(L\subset Q\subseteq f\) for a rigid quadruple \(Q\). Nothing is deleted from the assignment law, from any pair sum or from an endpoint observable. Each assignment is for one atom and contains at most one such quadruple, since both attachments must occur at the same ordinary position, which determines its slot. At the open triple, one-order extensions use the usual nonrigid quadruple ceilings, since no included assignment completes \(L\) to a rigid quadruple. For an ordinary pair its extension coefficients are bounded by the sum of: * the open mass through the extending token; * the masses of rigid quadruples completing that triple.

There are at most four such completions for any specified triple, by R4 §1. Moreover over \textbf{all} extending tokens, each assignment through this pair contributes to the second part at most twice: it must contain that unique quadruple and the extending token must be one of the two remaining tokens of the quadruple. This bound on the sum does not require a bound of four on the number of rigid quadruples containing a pair. Tracking open mass is legitimate for the same reason as tracking a full sum: it is a fixed subset of the original assignments, surviving or not under the identical marked process. Pair corrections to its one-step drift use the ordinary full pair bounds.

For a restricted four- or five-list extending to the exceptional two-label family, the second new name \(z\) is already visible: besides the atom and slot at \(y\) the only possible tokens on two labels are the slot at \(z\), \(yz\), and the two attachments at \(z\). In particular there are at most four possible exceptional extending tokens. The gaps into the two exceptional families are at least \(.775-2(.283)=.209\) and \(.95-.775=.175\); a five-list on more labels cannot extend into the two-label family. All extensions \textbf{out} to a nonexceptional level from either exceptional family have at least the usual gap.

\subsubsection*{2. Starting mass}

Keep the R6 initial ratios, substituting these powers and \(x=13\), with the refinements below. The unchanged pair bounds start below a quarter of their ceilings, since \(20X^3T/N,\ 2UX^3T/(UK^2N)\) still fit with room and \(U^{13}/N+U^{24}/N^2\ll b_L\). The restricted pair bound uses the same specified position as before.

For ordinary higher lists write \(t\) for the number of prescribed new labels and \(d=t-i\), with the atom count bounded at scale \(N^i\), as in R6. Retain the label split including its status factors. Thus \(d\ge1,\ l\le2d+2\), and \(l\le d+1\) when \(i=2\). At \(d=1,l=3,t=1,2\), use respectively \(U^{29.15}vN^{-.717}\) \textbf{only if the position is not otherwise forced}, or the sharper counts as follows. In fact the \(t=1\) position is always forced: the three tokens must include an attachment, and they either name the atom or give its guest and both anchors. In the latter case its unique link fixes the atom. So at \(t=1\) replace the generic \(K\)-choice bound by \(2^8U^{23.95}vN^{-.717}\) using \(2UX^3/N\) for one prescribed position. At \(t=2\) the \(2N\) count of R4 gives \(2^8U^{24.55}vN^{-.717}\). Both sharpened bounds are below \(1/4\). At \(l=4\) use \(2^9U^{24.55}vN^{-.68}\) for a rigid quadruple and \(2^9U^{24.55}(T/N)vN^{-.434}\) otherwise. Both fit; the latter again uses the incident-order sum through the named anchor, not \(N\).

For \(d\ge2,\ i\le1\) the generic numerator in the ratio is \(U^{23.45+5.7(d+1)}v\). For \(d\ge3\) the denominator power \(d-\alpha_l\) is at least \(.18d+.762\), sufficient since \(40(1.302-.0005)>46.25\) at \(d=3\) and the slack increases. At \(d=2,l\le5\) use \(2-\alpha_l\ge1.151\). At \(d=2,l=6,i=1\) the three new labels must have a slot and at least one attachment: there is no atom token, at most two internal edges and at most three slots. The guest is fixed, and for each atom through the prescribed anchor its attached position is fixed. Thus use \(\sum_{A\text{ in guest}}|A|^2\le NK\) instead of \(NK^3\). At \(i=0,t=2,l=6\) there must also be an attachment, so use at most \(K\) choices instead of \(K^3\) in the same generic numerator. A choice of which prescribed label is attached, if necessary, costs at most a factor six in either case. Even allowing this constant, the saving \(U^{10}\) suffices since \(40(.868-.0005)>40.55-10+1\). For \(i=2\) use \(U^{23.45+5.7(d+2)}v\) and \(d-\alpha_l\ge .59d+.41\); this fits from \(d=2\) on.

For restricted higher lists \(t\ge2,\ l\le2t+2\) the generic ratio is \(U^{5.7t-8.9}N^{-(t-1-\alpha_l)}\). At \(t=2,l\le5\) even the unexceptional power \(t-1-\alpha_l\ge.151\) suffices. At \(t=2,l=6\) both positions are forced and the R6 estimate \(2^{12}\cdot2UX^6U^{-5}N^{-.05}\) fits. At \(t\ge3\) use \(t-1-\alpha_l\ge.18t-.238\), since \(40(.18\cdot3-.238)>5.7\cdot3-8.9\) and the slack increases. All initial bounds include the fixed factors and give less than a quarter of the indicated ceiling.

\subsubsection*{3. Extension estimates and completion}

Use the R6 extension coefficients \(z_i\), i.e.~mass with the additional token times the current normalization divided by the tracked ceiling. At an ordinary pair, the second part of §1 has total at most two by the current pair ceiling and maximum at most \(4U^{12.26}N^{-.32}\); the latter uses \textbf{two} powers of \(S_j^{-1}\), since the contribution is estimated from the normalized quadruple rather than a triple. In the restricted exceptional steps the total is at most four, the maximum at most \(U^{6.13}N^{-.175}\). All ordinary increments have total at most \(B\) and maximum \(U^{6.13}N^{-a}\), where \(a=.283\) through \(l=7\), and \(a=.410\) for \(l\ge8\). Use the same auxiliary update ignoring loss of named tokens, with zeros beyond an inactive set or completed failure.

Thus in R6 §3 replace the starred coefficient bound by \FitDisplay{\delta_* = 4U^{12.26}N^{-.32}+U^{6.13}N^{-.175}} only at the indicated exceptional steps, and keep the appropriate ordinary slope everywhere. In detail the jump is at most \(2BU^{6.13}N^{-a}+8\delta_*\); the summed variance is at most \FitDisplay{2J\lambda\left(48BU^{6.13}N^{-a}+4B^2\bar b_L+
                         192\delta_*+64\bar b_L\right)} by the same two-part application of (M). There is no change to drift, as the set of heavy token pairs in each assignment is unchanged. Bernstein at \(1/4\) gives exponent greater than \FitDisplay{\min\{N^a U^{-11.22},\ U^6v,\ N^{.32}U^{-12.38},
                              \ N^{.175}U^{-6.25}\},} omitting the last two terms where there is no exceptional step. Even after division by \(v\), the respective first powers are at least \(.08\) and \(5.16\); the two exceptional powers exceed \(.39,.72\). These suffice for the polynomial union at \(l\le7\) (allow \(1000v\) in the exponent) and the \((10B+40)v\) union at larger orders.

The CC unit-credit bounds, parameter recursion, support and potential proofs apply without changing a rate. In the support exponent now use \(N/U^{37.8}>N^{.05}\). For PR, the linked fraction \(8UK^2/T<U^{-15.95}\), \(K/T<U^{-21}\) and \(T/Y_*>N^{.64}\) at \(Y_*\le U\) by \(\log_U(8\cdot101^2)<.021\) and \(v\le N^{.0005}\). In the backup-mass proof \(96U^2K/T<1,\ 12X\zeta<.01\) and \(4KU^2<10^4N\), with the polynomial unions paid by the \(N/(4U)\) and \(1000N^2/(4KU^2)\) exponents. These are size checks, not a source of the required actual prematching and conditional public tests. Hence the same \(\nu=U^{-5.95}\), signed and vacancy estimates, proposal bound \(U^6\) and actual S and P repair caps of CC follow under its genuine inputs at these scales. \(\square\)
\subsection{A Stopped Codegree Hierarchy for the Common Matching}\label{src:Codegree-hierarchy}
\noindent\emph{Archival source: }\nolinkurl{proof/Codegree-hierarchy.md}\par\smallskip\noindent\emph{A stopped codegree hierarchy for the common matching}\par\smallskip
Use \hyperref[src:Single-observable]{Single-observable} (SO) §1 with \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} (PN) in the \textbf{ordinary atom matching only}. This note changes the weight update for unequal ranks and proves a new admissible pair threshold and proposal estimate. It needs the all-order initial point bound in \hyperref[src:Tree-messages]{Tree-messages}; it is not valid for a general bounded-rank hypergraph on a pair hypothesis alone. All notation in §1, apart from the matching parameters, is that of \hyperref[src:Separate-shadow]{Separate-shadow} (SS).

\subsubsection*{1. Inputs and conclusions}

Use \(U\ge10^{10000},\ K=\lceil100U^{10}\rceil,\ \omega=U^{-35}\). In the bulk construction set \FitDisplay{\xi=U^{-10000},\qquad T=\xi N/\log N,\qquad N\ge U^{10^7}.\quad\text{(H)}} As elsewhere \(N\) is the host order. The separate exposure and geometry conditions must hold as well. We require the following conclusions at the start of the atom matching:

\begin{itemize}
\tightlist
\item
  maximum weighted degree at most one; the original bounds in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC) for test numbers, rank and incidences, and pair costs at most \(100(K+1)^4 U^{12}(1+T)/N\);
\item
  the probability of any \(t\) prescribed ordinary positions in a fixed atom at prescribed labels is at most \((U^4/N)^t\), for \(1\le t\le K\);
\item
  the actual atom hypergraph of Atom-bulk §7, with both ends of every unfinished path in different atoms, no designated endpoint adjacent to an attached anchor, and with the original forest of links in each guest.
\end{itemize}

We obtain all the bulk matching conclusions, with the same matching tolerance \(\alpha=\nu\), and the path multiplicity estimate using \FitDisplay{\Pi=U^{248}\quad\text{(H1)}} in \hyperref[src:Path-AB]{Path-AB} (1). Neither the original \(F_{\rm PN}\)-dependent pair bound for this call nor its original proposal prefactor is needed. The other application-specific conditions on \(\xi\) hold: \(\xi\le \omega^2/(200KU^{20})\) and \(\xi\le1/(200(K+1)^4U^{12})\).

Use the numerical SO and PN parameters through the definitions of \(A,\lambda,\beta,s,J,r,\nu_{\rm PN},a_\star,V_1,H_0\). \textbf{Do not pad}: an edge \(e\) retains its own size \(k_e\in[2,B]\). If still active in round \(j\), use weight \FitDisplay{w_e(j)=w_e(0)s^{-(k_e-1)j}.} Here \(0\le j<J\), and \(J\) in this note is always the matching-round count. The individual survival probability is \(s\), as in PN. We use \(B,C\le U^{10.01},\ A\le120\log U,\ J\le U^{128},\ 1/r\le U^{257}\), and \(N_{\rm PN}\le U^{1160}\), from SO §2. In particular \(s^{-J}\le \exp(2(A+1))\le U^{241}\), and \(s^{-B}<2\) by \(\lambda\le1/(10B)\).

\subsubsection*{2. The two families of codegrees}

For a set \(L\) of \(l\) different tokens, \(2\le l\le B\), let \(W_L(j)\) be the total active weight of edges containing it. Also use a restricted version: designate a particular unfinished-path endpoint \(v\) in an atom \(A\), and an image \(y\). Require \(L\) to include the atom token and the guest slot at \(y\), and count only edges assigning \(v\) there. The extra condition is static and is kept when enlarging \(L\). Write \(W\) for either version. Our target is \FitDisplay{\begin{aligned}
 Y_L(j)&=s^{(l-1)j}W_L(j)\ \le\ b_l,\\
 b_l&= \begin{cases}
         U^{-5000}(\log N)^{-1}N^{-(l-2)/100} &\text{ordinary},\\
         U^5 N^{-1}N^{-(l-2)/100} &\text{restricted}.
        \end{cases}
 \end{aligned}\quad\text{(H2)}} An inactive specified token gives zero. In particular active pair weights are at most \(\bar b=U^{-4700}/\log N\) by the ordinary tests.

\textbf{Initial bounds.} Both versions start below \(b_l/4\). For \(l=2\) use (H) and the assumed pair or one-position estimate. For \(l\ge3\) call a host name \emph{new} if these tokens specify it as the image of an ordinary position in the assignment: a slot specifies one new label, an internal edge two, an attachment just one. An atom token specifies none. Classify by the subset of named labels which are new. There are at most \(2^{2l}\) subsets. Within a valid assignment, attached anchors' names cannot also be ordinary positions of this atom. With \(t\) new labels, at most \(t\) slots, \(t-1\) internal edges, two attachment edges and one atom token occur, so \(l\le2t+2\).

\begin{itemize}
\tightlist
\item
  If \(t=1\), either the atom is specified or a slot specifies its guest and the remaining two tokens are two attachments. Their prescribed anchor images determine at most one such atom: the anchors are distinct in this guest and a second such link would give a cycle.
\item
  If \(t=2\), either the guest is specified or a physical token involves a specified anchor (three internal edges on two labels are impossible). There are at most \(N\) atoms in a guest. At any specified anchor host there are at most \(N\) attached atoms since each uses one incident edge and the capacities were proved before matching. One can allow \(2lN\) possibilities.
\item
  If \(t\ge3\), there are at most \(N^2\) atoms altogether.
\end{itemize}

Choose the positions of the new labels in at most \(K^t\) ways. The point estimate and the three bounds above give ordinary initial weight at most \FitDisplay{U^{30l}N^{-(l-2)/6}.} Indeed \(t-2\ge(l-2)/6\) for \(t\ge3\), and the first two cases save at least one power of \(N\). For the restricted test the atom is fixed. The case \(t=1\) is impossible once \(l>2\), because the designated endpoint is not on an attachment. Thus \(t-1\ge(l-2)/4\) and the analogous bound is \(U^{30l}N^{-1-(l-2)/4}\). Both are less than \(b_l/4\) by (H), including the \(\log N\) factor. For example \(\log N\le N^{.001}\) here and \(l\le3(l-2)\) for \(l\ge3\). The restriction excluding private padding is important in this calculation.

\subsubsection*{3. Evolution up to the first failure}

Stop on a first violation of (H2) or PN's ordinary degree/credit bounds. At any good history calculate the next normalized variable ignoring the removal of the vertices of \(L\) itself: \FitDisplay{Y_L^+=s^{(l-1)j}\sum_{e\supseteq L} w_e(j)\,
        s^{-(k_e-l)}
        {\bf1}\{\text{all vertices of }e\setminus L\text{ survive}\}.} Only active, selected-type edges are summed (the static restriction applies for a restricted test). This dominates the real next value, with equality if every token of \(L\) survives. PN's joint survival calculation, using the \textbf{current} pair bound \(\bar b\), gives \FitDisplay{\mathbb E_j Y_L^+\le(1+2B^2\lambda\bar b)Y_L(j).} This uses no conditioning on a later successful round.

Take the independent mark and extra-removal bits of this round. For a bit touching a set \(f\) of at most \(B\) tokens, changing it alters \(Y_L^+\) by at most \FitDisplay{c_f=2s^{(l-1)j}\sum_{x\in f\setminus L} W_{L\cup\{x\}}(j)
 \le 2B U^{241}N^{-1/100} b_l .} At \(l=B\) this is zero. We used \(b_{l+1}/b_l=N^{-1/100}\) within the same family and \(s^{-j}\le U^{241}\). If \(p_f\) is the bit probability, the total \(\sum_f p_f c_f\le 8\lambda B b_l\), because incident mark probabilities and the extra coin at each \(x\) sum to at most \(4\lambda\), and each counted edge has at most \(B\) vertices. Thus both the largest increment after division by \(b_l\) and the resulting variance proxy \(\sum p_fc_f^2/b_l^2\) are at most \(N^{-1/200}\), by (H).

The Bernstein bound of PN therefore gives failure at most \(2\exp(-N^{1/300})\) at additive tolerance \(U^{-200} b_l\) per step and test: \(U^{-400}N^{1/200}/4\ge N^{1/300}\). The relative drift allowance \(2B^2\lambda\bar b\) is less than \(U^{-200}\). Iterating the additive upper bound from \(b_l/4\) over at most \(U^{128}\) steps proves (H2) if these exceptional events do not occur. The total number of choices including rounds is below \(N^{10BC+20}\) (including the designated endpoints and labels). Since \(B,C\le U^{10.01}\) this extra failure probability is below \(N^{-10}\) by (H), for instance by \(\log N\le N^{1/1000}\).

\subsubsection*{4. Recheck of the matching and vacancy tests}

In the active-sum proof of PN replace \(b_\star\) by \(\bar b\) and the per-step factor \(F\) by 2. Indeed the actual inflation in one round is \(s^{-(k_e-1)}\le2\), and the pair masses used to estimate that step are already the \textbf{current} ones. For each incident edge the conditional expectation of survival of its other \(k_e-1\) vertices cancels its own inflation to relative error \(2B^2\lambda\bar b\). Therefore the active-sum drift for a function of absolute value \(\le C\) is at most \(4CB^2\lambda\bar b\le r\). A mark changes this sum by at most \(2CB\bar b\); the variance proxy is at most \(32\lambda B^2 C^2\bar b\) by the same incidence sum as PN. Since \(r\ge U^{-257}\) and \(a_\star\le U^{11}\), the Bernstein exponent at \(r\) is greater than \(a_\star\log N\). Thus the original active credit induction and error budgets hold through any first failure.

The survival estimate and the proposal/collision bounds for potential drift use the actual vertex sums and the fact that \(k_e\le B\), not equality of the ranks. In particular no product error is needed in SO's additive tests. Lipschitz changes still involve at most \(B^2+2B\) outcomes; the two-stage concentration and support-count estimates are unchanged. No padded vertex is used. Summing PN's failures as there gives less than \(1/10\) (indeed \(2J(BC+B+1)N^{C+1-a_\star}+6JN^{C-2a_\star}<1/20\)); the additional failure in §3 also fits. Thus the matching exists with all required estimates. The only use of (H2) at the next step is on histories before any failure, which is why no conditioning on future success was required.

\subsubsection*{5. Prescribed labels in different atoms}

For a specified endpoint and image, the restricted pair in (H2) bounds its \textbf{active} mass in every good history by \(U^{246}/N\). Its probability of a proposal in this round is at most \(\lambda U^{246}/N\). In a fixed collection of different atoms the proposal events are conditionally independent \textbf{in one round}, since every hyperedge has exactly one atom token; acceptance need not be independent. For a prescribed assignment of endpoint events to rounds, multiply the corresponding bounds in chronological order, counting a prior failure as zero success. Sum over the round choices. For any subset assigned to the later backup instead, use the conditional single-label estimate \(2U^4/N\) in backup order, again requiring the same distinct-atom condition. The cost per prescribed label after summing both choices is bounded by \FitDisplay{(J\lambda U^{246}+2U^4)/N\le U^{248}/N .} The argument counts a successful experiment having the given endpoints, not a conditional probability after fixing success. As in Path-AB §3, the \(r_0\) paths in the multiplicity test using one fixed host pair must lie in different guests and all \(2r_0\) of their endpoints therefore lie in different atoms. We have proved exactly the estimate needed for (H1). This does not assert the same spread for arbitrary unmarked vertices next to a prescribed anchor. \(\square\)
\subsection{Reading a Coin in Its Own Paired Union}\label{src:Coin-reads}
\noindent\emph{Archival source: }\nolinkurl{proof/Coin-reads.md}\par\smallskip\noindent\emph{Reading a coin in its own paired union}\par\smallskip
This recalibrates \hyperref[src:Separate-denominators]{Separate-denominators} (SD) for the public and signed probes, including the original support and stopping requirements, paired law, signs, true adjacency scope and the optional backup comparison, but not the matching, scalar propagation or terminal results. Use \FitDisplay{U=10^{224},\quad U^{18}\le N\le10^{8100},\quad v=\log N\le N^{.0011},
 \quad x=5.95,\quad T=U^{-x}N/v,\quad \alpha=3.55.} Here \(\log_{10}(4032\log 10)<3.969\). Keep \(K=\lceil100U^{3.55}\rceil<U^{3.559}\), \(X=8.5\cdot10^{41},Y=10^{105}\), and \(a_A^{-1}<U^{2.58}\) on P. Use pin surplus \(U^{-3.7}\) on both branches, requiring its actual margin and unfilled-edge payment separately. In particular divide out this deterministic inflation at the same place as in SD.

\subsubsection*{1. A smaller read constant}

Use \hyperref[src:Signed-probes]{Signed-probes} §1 (SP) with the same finite pilot parameters. In particular \(603(\ell+1)<U^{.226}\) and \(L+3\le300\); \(1000U^{20}N^{-8}<U^{-123}\). Use \FitDisplay{q_0=3U^{5.95}v,\quad B_0,D\le U^{9.519}v,\qquad
 (V_b,V,R_h)=(U^{6.20},U^{9.80},U^{9.755})N^{.0022}.} These dominate the cap expressions \(U^{.2}q_0v,U^{.2}B_0v\); the deterministic old construction has \(K/T,B_0/N<U^{-8.45},\ e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\). We have \FitDisplay{q_0+2U^{.2}q_0^2<U^{-5.84}N,\qquad 5V+q_0V_b<U^{-5.78}N,\qquad V/N\le U^{-8.160}.} Use the initial two-step threshold \(U^{-9.60}\) and the \hyperref[src:Indexed-drift]{Indexed-drift} (ID) thresholds and degree bounds \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-4.33},U^{-8.30},U^{-3.866}/D)N^{-.0002},
 \qquad (A_p,A,W)=(U^{4.557},U^{8.527},U^{4.093}D)N^{.00030}.} Thus \(4U^{9.60}+A+2<R_h<V/10,\ A_pD/N<U^{-3.898},\ W/N<U^{-4.36}\), using \(4.557+9.519+.0014(18)-18=-3.8988\) and likewise \(-4.3628\); \(C_*/N=(10^3 XV/a_A+10W)/N<U^{-4.35}\), as also in S without the reciprocal.

For concentration use \hyperref[src:Bounded-reads]{Bounded-reads} §1, not the maximum degree of a union of dependence graphs. A \textbf{single} fresh deletion, component phase or thinning coin occurs in just one paired union of the current merge. Conditional on the input, that union is a path/cycle system, and \hyperref[src:Realized-layers]{Realized-layers} §3 reads the coin only at addresses within distance \(2\ell+5\) there. Use the stated component phase convention, one coin indexed by a possible origin edge in that union. The separate probability correction for an entering copy is deterministic given the input. Hence at most \(100(\ell+1)\) output addresses can use the coin, not \(100q(\ell+1)\). The same holds at the final thinning and resource coloring. An address is tested at at most two variable names after the original grouping, also when one slot term sums different possible winners. Thus even \(k=U^{.227}\) suffices including the pilot step with the original one-end comparison. This argument does not restrict the number of indices a single \emph{test term} reads. Keep the old mean, clipping and drift calculations independently of this reduction.

For raw pin groups use \(24V_b\) in place of \(24V\). Indeed the raw read calculation of \hyperref[src:Weighted-erasure]{Weighted-erasure} §2 counts incident eligible entries through either resource at the raw stage. A guest has at most \(q_0\) original hubs; each host occurs at fewer than \(V_b\) such hubs by the branch-first cap. Nonhub old names occur later and generate no entry. The ordinary raw partners, paired slot bit and raw factors obey the same multiplicities as before. No conditional raw law given any later skeleton placement is used.

\subsubsection*{2. Pin errors}

Use SD's three pin classes, with per-exposure errors \(U^{-3.88},U^{-3.75},U^{-3.315}\) respectively times \(N^{-.0002}\). The raw power is bounded by \FitDisplay{\max\{2(3.88+.03),2(3.75+.49),2(3.315+.60)\}=8.48 .} Thus the raw exponent exceeds \(N^{.999}/(U^{8.58}V_b)>N^{.1}\). For the one-direct numerator the variance bound can use \(U^{.49} D/N\), since the stripped absolute stop 20 includes that tag and \(20Y<U^{.49}\). For the other two classes retain SD's variances, including the auxiliary lists through first crossing. Then \FitDisplay{\max\{7.76+.06,7.50+.49,6.63+1.43\}+.227=8.287.} The later exponent exceeds \(N^{.999}/(U^{8.336}D)>N^{.005}\), with room for \(10^{10}\) in the constants. The accumulated deviations are below \(U^{-3.86},U^{-3.73},U^{-3.295}\), respectively.

Use \(d_*=U^{-7.25}N^{-.001}\) and final thresholds \(U^{-6.65}\) in Weighted-erasure. Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and both chord exponents exceed \(10^6v\). Initial omissions and old losses are at most \(10^7U^{4.2}V/N<U^{-3.928}\) and \(10^5 U U^{-6.65}\). The entrance cost \(10^5 A_pD/N<U^{-3.875}\) precedes a possible mixed factor \(U^{.574}\); keep \(400A_pD/N\) on the aggregated direct lower. Use the \textbf{sum over layers} in ID §1: the score threshold bounds that sum for each pair of names, so that the factor \(L+1\) is unnecessary on the mixed drift. It is at most \(800U^{.5732} D\epsilon_1<U^{-3.279}\). Including SD's denominator costs \(40\rho_0\) and \(10^3X^2\rho_0\), respectively, we may take \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-3.83},U^{-3.71},U^{-3.27}).} In particular \(2\rho_0<U^{-3.7}\), \(6\rho_D+\rho_0<10^{-18}\eta\), and \(2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-2.70}\) at the grouped tolerance below. The smaller exterior cost \(6\rho_D\) for the \textbf{unweighted upper link precursor} requires its own scalar proof with the per-guest masses; no individual direct lower comparison after erasing winners is included.

\subsubsection*{3. Public and message scales}

Take \(\omega_g=U^{-6.85}\), retaining SD's extra unweighted two-slot tests and the \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS) §3 weighted unary and binary tests. Explicitly prelist also \FitDisplay{\sum_z E(y,z)G_i(z)\le2N} on P whenever \(i,y\) are eligible at the \textbf{base} separation, using the base normal masks before the pin-role veto. This is a two-name product of the ordinary normalized physical and slot tags, with range \(X^2\), already a one-step public comparison with coefficient one. Only an upper bound is used and subsequent ordinary omissions can only decrease it. No two distinct slot roles on mates are multiplied.

Use SD §3's tolerance order with \(N^{-.0002}\) times \FitDisplay{U^{-7.58},\qquad U^{-6.55},\qquad U^{-7.50},\qquad U^{-4.30},\qquad U^{-6.91}.} For the raw remaining lists use \(2(6.91+1.22)=16.26\) and keep the \hyperref[src:Early-directs]{Early-directs} (ED) conditional three-direct argument. The later bound is \FitDisplay{\max\{2(7.58+.564),2(6.55+1.94),2(7.50+.54),
               2(4.30+4),2(6.91)+2\}+.227=17.207.} Thus even \(N^{.998}/U^{17.40}>N^{.02}\) suffices as the lower exponent, including the earlier split constants. At \(R\le U^{1.22}\), the bias \(10^5RU^{-9.60}\), drift \(800(L+1)R\epsilon_0\), and two-sided omission \(10^5RV/N\) are below \(U^{-8.35},U^{-7.05},U^{-6.91}\). The single-address three-direct test remains upper only. Pure direct keeps \(U^{-7.10}\) by \(100UV/N<U^{-7.14}\); uniform backup and extra-tag tests keep \(.01\) since \(100U^4(K+20)V/N<U^{-.58}\).

Apply the same bias and drift estimates to main steps with \(R\le U^{.564},U^{1.94}\), respectively, and omissions \(100R(K+20V)/N\). This gives local errors \(U^{-7.53}, U^{-6.15}\), hence \FitDisplay{K U^{-7.53}+3U^{-6.15}<U^{-3.95}.} Use a \textbf{separate} additional allowance at the unique variable first position under a free pin: \FitDisplay{800(L+1)U^{.752}\epsilon_p+100U^{.752}W/N<U^{-3.54}.} As in SD, its range is \(X^4\), with at most one specified child, and the entrance does not occur elsewhere. The S raw-indicator request-row and witness drifts stay below \(U^{-4.30}\). In the unprescribed suffix and the scaled singleton or adjacent-pair telescope these are additive allowances before the fixed-tag restoration and the usual constant for normalization. The all-orders upper proof is unchanged. At a prescribed first position the weaker \textbf{variable-step} allowance enters only via normalization. A stronger charge of the entrance error on restored pressures needs the separate scalar comparison; here in particular it is not multiplied by a claimed uniform \(X^6\) budget.

\subsubsection*{4. Old and integrated losses}

Use ED §5 with independent smoothing threshold \(U^{-7.50}\), exponent \(>N/U^{17.30}>N^{.02}\). The preliminary and final scales \(U^{-5.74}\), \(U^{-4.18}\) fit by the earlier rejection bound and \FitDisplay{10^4X^3Y^2(U^{-5.75}+10^6Vv/N+V/N+U^{-7.50}+2U^{-7.10})<U^{-4.18}.} Keep \(3(T/N)V(V+R_h)/N<U^{-4.26}\), \(3T|F|/N<U^{-5.35}\), and the unweighted sparse allowance \(10U^{-8.15}\). The fixed-ball expression \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-6.95}\); the actual meeting term \(10^3 YX^6 K/T<U^{-6.80}\) is separate. Use centered \(U^{-5.35}N\) for the later secondary and the one-position loss. The exponents exceed \(N^{.02}\) by \(10.70+2(.47)+12(.188)+3.559+6/224,\ 13.70+5/224<.98(18)\). Hence (T2) costs \(<U^{-3.75}\), including \(10^4(2X^3)W/N\).

For the \textbf{integrated P} charge of lost first positions, keep SD §4's base, comparison-only and physical-pair conventions. A missing primary attachment uses the basic \(X^3\) charge. For an internal edge with first image \(y\) and adjacent image \(z\) neither specified endpoint is special by Short-bridges. At the actual earlier pin \(p_a\) the unscaled numerical majorant on the \(N^2\) scale is therefore \FitDisplay{2X^2 E(p_a,y)G_i(y) E(y,z)G_i(z),} using base tags and charging the already separated message errors only once. This uses both conditional densities at their global ceiling \(X\); no assertion of independence of the omitted roles is needed.

\begin{itemize}
\tightlist
\item
  At fixed \(y\), beyond base losses the pair \(i,y\) is base-separated. Use §3's additional upper sum to eliminate \(E(y,z)G_i(z)\) by averaging over \(z\), allowing all extra labels by positivity. The remaining cost is at most \(4X^4\) per unit. The prescribed first-position weights, including their internal degrees, have the two \hyperref[src:Role-local]{Role-local} §1 item 3 majorants with column sums at most \(100W\) each. They apply after actual pin injection.
\item
  At fixed \(z\), each realized pin and guest combination excludes at most \(2W\) first images \(y\) beyond the base. For each such term use \(E(y,z)\le3/S\) on P as in WS §3, where \(S\) is the nonpin fraction. Charge the rest by \(2X^4 G_i(z)\). For the number \(l_i\) of internal incidences counted as edges, \(\sum_i l_iG_i(z)\le4S N^2\) by WS §3's unary \(d_i\) bound. Thus the lost normalized row sum costs at most \(48X^4W\) before division by \(N\). This uses no slot average at a forbidden first image.
\end{itemize}

Including both directions, even with the earlier loose counts, the geometric part of the integrated loss is therefore at most \FitDisplay{10^7(10^3U^{4.4} V+10^3 X V/a_A+20 X^4 W)/N<U^{-3.50}.} Here the base slot and primary magnitudes retain SD's actual \(2YX^6\) or \(X^3\), both below \(U^{4.4}\); missing physical pairs and the comparison-only intensity discard still cost one per deleted partner. The largest power including constants is below \(-3.57\). These charges do not imply pointwise lower estimates at prohibited labels. The live pressure and repair, prior stock, and actual terminal comparisons remain separate inputs. \(\square\)
\subsection{Common Polynomial Ledger with Exact Short Pin Intensities}\label{src:Common-inversion}
\noindent\emph{Archival source: }\nolinkurl{proof/Common-inversion.md}\par\smallskip\noindent\emph{Common polynomial ledger with exact short pin intensities}\par\smallskip
This is a sufficient all-larger-orders replacement for \textbf{just} the common bulk size test, including the proposal prefactor. The leaf endpoint and the path thresholds besides that test remain mandatory. Natural logarithms are used except for \(\log_2\).

\subsubsection*{1. Substitutions}

Use the branch-specific hypotheses and estimates of \hyperref[src:Separate-shadow]{Separate-shadow} (SS) §§1--4 and §6, together with \hyperref[src:Short-locality]{Short-locality} (SL) §2, \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC) and the \hyperref[src:Exposure-and-errors]{exposure proof}. Where a separate scale \(a_A\) for the raw graph is certified, its hypotheses and error comparison rather than the original P comparison must be used. We take \(U\ge10^{10000}\), \(200/\kappa\le U^{1/10}\), and \FitDisplay{h=\max\{\mathrm e^{100},200/\kappa\},\quad \rho=1/h,\quad
 \boxed{\quad \log N\ge 2\cdot10^{13}(\log h)^3 h\log U,\qquad \Pi=U^{248}.\quad}\quad\text{(I)}} Retain \(\eta=b=U^{-5},\ \zeta=10^4\eta,\ K=\lceil100/\eta^2\rceil,\ \omega=U^{-35},\
 \nu=(b/(K^2 U^{12}))^2\). Use these substitutions \textbf{together}, not the new threshold with the old supremum bounds:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use \hyperref[src:Paired-exits]{Paired-exits} for the skeleton and meetings. Set \(\xi=U^{-10000}\), \(T=\xi N/\log N\), \(e=\eta/(1000K)\) and \(D=\lceil4e^{-2}\log N/\xi\rceil\). No dyadic multiplier is applied. Keep AC's \(M=\lceil10^4K(D+1)/\omega\rceil\).
\item
  For the pin merge in SL §2 set \FitDisplay{L=\lceil3\log_2 h\rceil,\quad q=2^L,\quad
   \ell=\lceil16Lh\log(16Lh)\rceil,\quad H=100(L+1)(\ell+1),\quad R=(UM)^{500H}.} Indeed \(\kappa\ge200\rho\), so inflating by \(1/(1-\rho)\) leaves at least \(10\rho\) preliminary degree slack. Given one successful copy, the conditional probability of overload at either of its endpoints together is at most \(2\exp(-9\rho^2 q)\le2\exp(-9h)\le\rho/4\). This is the \textbf{only} lower bound needed on \(q\) beyond the number of merge levels. The deletion and run calculation still gives loss at most \(\rho/(4L)\) per level. Thus the same conditional thinning restores each mean exactly. In particular no lower bound proportional to the reciprocal of the smallest positive entry is required, unlike deterministic rounding down. The locality, separation and conditional replacement arguments are unchanged. Here \(h\) is a numerical scale, not a pin center; \(D\) is not the later path order.
\item
  Use \hyperref[src:Tree-messages]{Tree-messages} in all three exposures. It gives the original low-order estimates \textbf{and} (TM), under \FitDisplay{N/\log N\ge U^{10^7}R^{100}.\quad\text{(B)}} This replaces the old \(U^{40K}\) bound. All remaining geometric omissions/caps and fixed-order estimates of SS, AC and Paired-exits follow at (B); in particular \(R\le N^{1/100}\). The stopped jump bound \(\omega^2N/(10^5U^{16}KT)\) exceeds \(300\log N\), since \(\xi=U^{-10000}\) and \(K\le U^{11}\). The support bound \(\xi\le1/(200(K+1)^4U^{12})\) also holds. This does not require the original PN pair threshold.
\item
  At the ordinary atom matching use \hyperref[src:Single-observable]{Single-observable} §1 and \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} with the \textbf{unpadded} atom hypergraph. The one-, two- and three-position estimates give AC's pair and degree inputs, (TM) supplies the higher-order inputs, and the designated endpoints in P have the two collars and different atoms as in \hyperref[src:Path-AB]{Path-AB} §2. This gives the original outputs and the per-label bound \(\Pi/N\) in the multiplicity test. Neither the rank-three terminal matching nor a later path matching uses this substitution. In Path-AB (1) use (I) for the bulk threshold and \(\Pi\) there, retaining \(B_*^{20}\) and every other applicable threshold. In S keep the actual shift \(\epsilon=10^{-24}\delta_S^9\) and the separate endpoint size test of \hyperref[src:Effective-S-terminal]{Effective-S-terminal}.
\end{enumerate}

\subsubsection*{2. Inversion}

Write \(u=\log N,\ t=\log U,\ z=\log h\); \(100\le z\le t/10\). By Paired-exits, \(D\le10^5K^3 u/\xi\le U^{10031}u\). Thus \(\log(UM)\le10100t+\log u\). We have \FitDisplay{L\le4.34z,\qquad \log(16Lh)\le1.09z,\qquad
 \ell\le76z^2h,\qquad H\le34000z^3h.} For instance \(\log(70z)/z\) decreases for \(z\ge100\) and is below .09 there. Consequently \FitDisplay{\log R\le1.7\cdot10^7 z^3 h(10100t+\log u).} At \(u_0=2\cdot10^{13}z^3 ht\) we have \(\log u_0\le2t\) since \(t\ge 10^4\log 10\). Thus \(10^7t+\log u_0+1.7\cdot10^9 z^3h(10100t+\log u_0)<u_0\). The right side grows faster for all \(u\ge u_0\) (differentiate in \(u\)), proving (B).

For reference \(h\le8\cdot10^{927}, U\le10^{60000}\) give \(z<2137,t<138156\). In that range \FitDisplay{2\cdot10^{13}(2137)^3(8\cdot10^{927})(138156)
                   <2.16\cdot10^{956}<(\log 10)10^{956}.} Thus \(n\ge10^{10^{956}}\), \(N=2n+1\), suffice for this part throughout that parameter box, subject to the scale and margin hypotheses above. This comparison does not by itself select parameters or certify the other branches. \(\square\)
\subsection{A Smaller Polynomial Envelope for Realized Layers}\label{src:Compact-layers}
\noindent\emph{Archival source: }\nolinkurl{proof/Compact-layers.md}\par\smallskip\noindent\emph{A smaller polynomial envelope for realized layers}\par\smallskip
Use the public experiment in \hyperref[src:Realized-layers]{Realized-layers} (RL) with \hyperref[src:Public-tests]{Public-tests}, \hyperref[src:Delayed-skeleton]{Delayed-skeleton} (DS) and \hyperref[src:Delayed-masks]{Delayed-masks}. This note recomputes its degree, geometry, active matching and size bounds. It makes \textbf{no change} to the kernel margin, terminal permissions, pressure budget, support lists, path matching or endpoint precision. Use the same \(U,h,L,q,\ell,\eta,K,\omega,\nu,W\) as there, in particular \(U\ge10^{10000}\), \(h\le U^{1/10}\), \(K=\lceil100U^{10}\rceil\). Here \(N\) is the host order and the letters \(D,\xi\) below are bulk quantities, not the path-stage parameters.

\subsubsection*{1. Revised ledger}

Replace the size and exclusion scales in (L0), (Q+) of \hyperref[src:Tree-messages]{Tree-messages} (TM) and (H) of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} (CH) by \FitDisplay{\xi=U^{-760},\quad T=\xi N/\log N,\qquad
 W=(UM)^{10},\quad R=(UM)^{13},\quad R_*=(UM)^{15},\qquad
 \frac{N}{\log N}\ge U^{25000} R_*^{20}.\quad\text{(L1)}} Here \(D=\lceil4(1000K/\eta)^2\log N/\xi\rceil\) from \hyperref[src:Paired-exits]{Paired-exits} and \(M=\lceil10^4K(D+1)/\omega\rceil\). The all-larger-orders sufficient condition is \FitDisplay{\boxed{\,N\ge U^{277000}\,}.\quad\text{(L2)}} Indeed \(D\le U^{791}\log N,\ M\le U^{837}\log N\). Hence (L1) follows if \(u=\log N\ge276400t+301\log u,\ t=\log U\). At \(u=277000t\) one has \(\log u<t\), and \(u-301\log u\) is increasing thereafter. We now check every strengthened use of these parameters.

\subsubsection*{2. Active weights and label spread}

In CH (H2) replace the ordinary base \(U^{-5000}\) by \(U^{-700}\) and in \textbf{both} families replace \(N^{-(l-2)/100}\) by \(N^{-(l-2)/10}\). Retain the restricted base \(U^5/N\), the ordinary logarithmic denominator and the normalized evolution at every rank. Use \(\bar b=U^{-455}/\log N\) in place of \(U^{-4700}/\log N\).

\begin{itemize}
\tightlist
\item
  Both initial pair bounds are valid with room for the factor \(1/4\): \(100(K+1)^4U^{12}(1+T)/N\le U^{53}\xi/\log N\), and the restricted cost is at most \(U^4/N\). For \(l\ge3\), CH §2's initial \(U^{30l}N^{-(l-2)/6}\) for ordinary and \(U^{30l}N^{-1-(l-2)/4}\) for restricted still suffice. Indeed \(l\le3(l-2)\), \(\log N\le N^{.001}\) and \(N^{1/6-1/10-.001}\ge U^{1600}\).
\item
  Until first failure the actual pair masses are at most \(U^{-700+241}/\log N<\bar b\), since \(s^{-J}\le U^{241}\) as before. In CH §3 the divided jump is bounded by \(2BU^{241}N^{-1/10}\); both it and the divided variance proxy are at most \(N^{-1/20}\) since \(B\le U^{10.01},\ 8\lambda B\le1,\ N\ge U^{25000}\). The drift per step is below \(U^{-200}b_l\). At the same additive tolerance, \(U^{-400}N^{1/20}/4\ge N^{1/30}\), so failure per step/test is at most \(2\exp(-N^{1/30})\), still summable with total below \(N^{-10}\) against \(N^{10BC+20}\) using \(C\le U^{10.01}\).
\item
  In CH §4 write \(r\) for the matching tolerance and \(\lambda\) for the proposal rate. Besides \(r\ge U^{-257},\ a_\star\le U^{11}\), note \(\lambda\le U^{-124}\) by \hyperref[src:Single-observable]{Single-observable} §1: \(\nu=(U^{-5}/(K^2U^{12}))^2\le U^{-74}\), and the matching drift constant \(100B^3(3C+3)^2\ge U^{50}\). Thus \(4CB^2\lambda\bar b<r\). The active-sum variance proxy \(32\lambda B^2 C^2\bar b\le U^{-538}/\log N\), and the maximum change times \(r\) is at most \(2CB\bar b\,r\le U^{-434}r/\log N\). The Bernstein exponent at \(r\) is at least \FitDisplay{\frac{r^2\log N}{2(U^{-538}+U^{-434}r)}
   \ \ge\ \tfrac14\log N\min(U^{24},U^{177})>a_\star\log N.} The remaining matching conditions, including \(N\ge U^{1160}\), are unchanged. In particular the first-hit convention, the distinct-atom conditioning in CH §5 and \(\Pi=U^{248}\) are exactly the same. This does not apply the new threshold to a general hypergraph or to the path calls.
\end{itemize}

\subsubsection*{3. Exposure and exclusions}

All definitions and claims in RL other than its size assumptions still apply. The degree bound \(W\) uses \(3U/\varepsilon_*+2D^8\le W\) with \(\varepsilon_*=U^{-300}D^{-5}\). The \(R^3\) color bound uses at most \(400R((4D)^8+U+1)\) conflicting terms. The variance proxy \(4R^4U^{80}D^2/N\) at tolerance \(U^{-100}\) still gives failure below \(N^{-300}\) by (L1); the drift uses \(M\le U^{47}D\) and is unchanged. The public term-count bounds hold with \(R\) since \(4M\le R\). All explicit sparse omission bounds hold: e.g.~both \(U^{100}R^5/N\) and \(R_*^3 U^{40}D/N\) are below \(U^{-100}\).

The two-direction counts in DS §2 are below \(R\). In detail the numbers of excluded choices and of excluded trials at a fixed name are each at most \FitDisplay{100\left[(1+W)(1+M)(1+D)+(2M+1)^8(D+1)
                               +(2M+1)(D+1)^6\right].} The first part counts near guests and near nonhub images with their multiplicities and the at most \(D\) trials in any such guest; the second uses the radius-eight incidence bound and includes co-occurrences. The last includes all exceptional guests and visits to \(Z\). This is less than \((UM)^{13}\). The stop at \(M\) remains in force. The only change to the repair argument is to count \textbf{at most \(R_*\)} changed proposals instead of \(R^2\). With compensator \(4DR\) the failure is at most \(\exp(-R_*/2)\) since \(R_*\ge100DR\). Replacing the proposals in (DS) therefore costs at most its previous bound, because \(R_*\le R^2\). Per-name erased incidences and the losses of at most \(4DR\) pin entries per endpoint fit \(R_*\); in particular all per-hub normalizer replacements are still valid.

Use the per-name bound \(R_*\) in place of any earlier geometric cap in the subsequent bulk estimates. The old full-tuple and long-radius arguments are not needed. For clarity:

\begin{itemize}
\tightlist
\item
  TM uses \(R_*^{10}U^{100}/N\) even in its coarser squared-range estimate and tolerance \(U^{-60}/10\); (L1) suffices. The extra labels in a local step cost at most \((K+10)R_* U^7/N\), and the normalization, low-order estimates and all-order (TM) are untouched. The deterministic inputs of Paired-exits use \(N\ge R_*^{20}\). For all earlier placement and stopped charge estimates, \(\omega^2N/(10^5U^{16}KT)>300\log N\) and \(\xi\le\min(\omega^2/(200KU^{20}),1/[200(K+1)^4U^{12}])\). Thus the anchor, prespecified neighborhood and adaptive-set calculations of \hyperref[src:Separate-shadow]{Separate-shadow} apply, in particular \(100XU^2R_*/N\) and \(20MR_*/N\) are below \(\omega/100\). These checks replace the previous uses of \(N\ge U^{10^7}\) and the larger geometry powers.
\item
  The resulting bound \(R_*\le N^{1/20}\), rather than \(N^{.01}\), is sufficient in Delayed-masks. In its notation \(a,\delta_-,p_-,\Gamma,b_*\ge U^{-20}\). Then \(R_*+2R_*/\delta_-<N^{.06}\), and \(2R_*+R_*^2<N^{.11}\). Thus the same \(N^{.9}\) addition tolerance, surplus, parity lower bounds and their exponential tail estimates remain valid. At most \(2R_*\) parity leaves change parent, the actual multiplicity cap is at most \(2M+2D\le R_*\), and all the other path inputs use at most \(R_*\le N^{1/20}\) as in \hyperref[src:Path-AB]{Path-AB} (1). The S terminal tests use \(R_*/N<\epsilon/100\) since their physical \(\epsilon\ge 200/U\). Neither the exact number of selected leaves nor the (P3) and pair-multiplicity tests have been weakened.
\end{itemize}

Consequently (L2) supplies the whole ordinary bulk conclusion with realized layers. For the S and P inputs of \hyperref[src:Lower8]{Lower8} we have \(U_S=10^{10000}\) and \(U_P<10^{35503}\), and \(277000\cdot35503=9\,834\,331\,000\). Hence \(n\ge10^{9\,835\,000\,000}\) covers both bulk requirements. The separate threshold of \hyperref[src:Direct-DE]{Direct-DE} is \(N-1\ge10^{7\,000\,000\,000}\); the other terms \(B_*^{20}\le U^{4960}\), the S terminal and C thresholds from Lower8 are smaller as well. This is a sufficient all-larger-orders comparison, not a resolution of the finite interval. \(\square\)
\subsection{Actual Companion Counts at Height Fifteen}\label{src:Companion-height-fifteen}\leavevmode\par
\noindent\emph{Archival source: }\nolinkurl{proof/Companion-height-fifteen.md}\par\smallskip\noindent\emph{Actual companion counts at height fifteen}\par\smallskip
This is a conditional parameter row for \hyperref[src:Decaying-companions]{Decaying-companions}, not a new ordinary matching, raw entrance or endgame lemma. Retain its actual laws, genuine distinct companion factors, one-sided accepted tests, unit and codegree inputs, real-repair opportunity assumptions, and separate raw spending charges. Take \FitDisplay{U=10^{224},\quad U^{15}\le N\le10^{8100},\quad
 B<U^{3.18},\quad w\ge3.07,\quad \zeta=10^4U^{-w},\quad
 X=8.5\cdot10^{41},\quad Y\le10^{85},
 \quad p\le2.112\cdot10^{-83}.} The counts use no stronger hypothesis on \(x\) than the actual prefix, link, and opportunity estimates of the calling law. Use \(\lambda N/B>N^{.20}\) in place of \(N^{.29}\); this is still far more than the actual polynomial truncation union requires. Keep \(2304\lambda B<1\), \(J\lambda<U^{.02}\) and the same entered \(d_j<\lambda/2\) in Decaying-companions. In particular the usual \(\lambda=U^{-7.9}\) meets these first three comparisons.

The true reciprocal logs of the initial accepted-test weights divided by \(N\) are greater than \(556.98\) (unfiltered), \(639.06\) (one actual companion), and \(721.73\) (at least two). These use \(8X^3\zeta\) and \(32p^hX^3\zeta\), not a conditional expectation given later successful repairs. For these three families take \(t/N=10^{-556},10^{-635},10^{-702}\) in the two auxiliary martingales. In every case \(H_0<t\). The same predictably stopped active variance is at most \(32J\lambda B^3(H_0+t)\), not \(64J\lambda B^3N\); the accepted variance is at most \(600J\lambda B^2N\). Since \(64J\lambda B^3<U^{9.57}\) and \(600J\lambda B^2<U^{6.393}\), the Bernstein exponents at the finest tolerance both exceed \(N/10^{2850}\). The jumps and true auxiliary failures are smaller requirements. Apply the same first-entered-prefix proof: negative active drift and nonnegative terminal weight give \(A_k\le2H_0+2M_H(k)+M_A(k)\), without a factor \(J\lambda\) multiplying the charge.

Thus actual accepted upper counts divided by \(N\) are, respectively, \(3.3\cdot10^{-556},10^{-634},10^{-700}\). If \(w\ge3.08\), use \(t/N=10^{-557}\) in the first test to improve its bound to \(3.02\cdot10^{-557}\). The corresponding \textbf{actual earlier-secondary} repair compensator \(48p^hXY\zeta N\) is at most \(10^{-637}N\) for \(h=1\) and \(10^{-720}N\) for \(h\ge2\) at \(w\ge3.07\). Use the at-least-two companion test where the actual qualified raw tuple has at least two other physical requirements, with the original distinct-address and mate rules. Do not use either filtered charge on the unfiltered order-one count. The ordinary graph, signs, receiver and all other raw costs must still be checked by the caller. \(\square\)
\subsection{Accepted Secondary Spending with an Actual Companion Test}\label{src:Companion-spending}
\noindent\emph{Archival source: }\nolinkurl{proof/Companion-spending.md}\par\smallskip\noindent\emph{Accepted secondary spending with an actual companion test}\par\smallskip
Use \hyperref[src:Rare-physical-spending]{Rare-physical-spending}'s one-token payment and its original entered proof, now conditional on the true \(x=6\) clocks and ordinary matching estimates with \(N\ge U^{18}\), \(B<U^{3.80}\), \(U=10^{224}\). This is not an extension of the ordinary matching theorem. The true \(X=8.5\cdot10^{41}\), \(Y=10^{105}\), \(w\ge3.55\), \(\zeta=10^4U^{-w}\), and paired raw physical graph are as in \hyperref[src:Relative-paired-entry]{Relative-paired-entry}.

At a fixed receiving host \(x\), count each accepted ordinary secondary edge \(xt\) whose ordinary position at \(x\) is special, with fixed companion coefficient \(R(t)\) or coefficient one. Here \(t\) is the previously assigned secondary anchor. For the companion version choose one or more of the required other \(Q(z_j,t)\) or \(Q(z_j,\bar t)\) indicators in the retained raw-spoke test, as in \hyperref[src:Witnessed-repairs]{Witnessed-repairs} §1. Fixed names, their indices and the singleton are omitted exactly as there. The target edge and companion addresses do not repeat. Require the same actual host-level link count at most \(2\zeta N\) and the true point cost \(2YX^3/N\).

The support of the unfiltered test is at most \(N\) fixed physical tokens. Its initial activated charge is bounded by \FitDisplay{\frac{2N}{Y}\,(2\zeta N)\,\frac{2YX^3}{N}
        =8X^3\zeta N<10^{-660}N .} For the filtered test apply WR's raw mixed probe with the extra secondary color at \(xt\) (the proof uses only the unconditional independent physical colors at distinct addresses). The possible anchor labels contributing are at most \(8p^hN/Y\), where \(h\) is the number of companion factors retained. Thus the actual initial signed payment is at most \FitDisplay{32p^hX^3\zeta N<10^{-743}N
                           \quad(h\ge1).} In particular using at least one companion suffices for the numerical improvement; the other coefficients may be retained since they are in \([0,1]\). These are tests fixed before the ordinary matching and may depend on its accepting assignment only through the originally specified special-position type. No condition on a later raw repair is asserted here.

Use the same nonpositive \(H_j\) drift and the same separate conditional accepted charge increment as in Rare-physical-spending. Now the larger whole-run variance is \(64J\lambda B^3N<U^{11.43}N\). Take centered tolerance \(t=10^{-713}N\) in both comparisons for filtered tests and \(t=10^{-630}N\) for unfiltered tests. Even for filtered tests the Bernstein exponent exceeds \(N/10^{3988}>10^{44}\); the same truncation, entered prefixes and unions apply. The bounds \(H_j\le H_0+t<2t\) and \(A_J\le t+2tJ\lambda\) therefore give accepted payments at most \(10^{-700}N\) in each filtered test, and \(10^{-610}N\) unfiltered. The proof still needs the independently verified matching support and pressure; it does not derive either from \(N\).

The opposite orientation with the fixed \(x\) itself the secondary anchor can be charged by its host-level link cap. For the analogous \textbf{real repair} case with fixed \(x\) the new image and variable \(t\) an earlier secondary anchor, the same raw support gives the conditional upper charge \((8p^hN/Y)(3\zeta N)(2XY^2/N)=48p^hXY\zeta N\) instead of the unfiltered term \(12XY\zeta N\). This last sentence just supplies that compensator input to the separate stopped real repair proof, not its conclusion.
\subsection{Separate the Fixed-host Compensator from Its Realized Error}\label{src:Compensated-basic}
\noindent\emph{Archival source: }\nolinkurl{proof/Compensated-basic.md}\par\smallskip\noindent\emph{Separate the fixed-host compensator from its realized error}\par\smallskip
This is a stopped scalar substitution for \hyperref[src:Two-tolerance-stops]{Two-tolerance-stops} (TS) and \hyperref[src:Meeting-basic-stops]{Meeting-basic-stops}, conditional on their actual resource laws and independently checked geometry/public tests. Use \hyperref[src:Original-hubs]{Original-hubs}, \hyperref[src:Old-primary]{Old-primary} (OP), \hyperref[src:Late-secondary]{Late-secondary} (LS), and the exact closed or local terminal comparisons only at independently verified scales. Set \FitDisplay{U\ge10^{235},\quad X\le U^{.2},\quad
 13\le x\le18,\quad T=U^{-x}N/\log N,\quad \eta=U^{-5},\quad e=\eta/1000 .} Use the same grouped tolerance \(U^{-11.5}\), restore the actual normalized pin, public precursor and message errors separately, and use the new basic tolerance \FitDisplay{\omega_{\mathrm b}=\begin{cases}U^{-6.40}&13\le x<14,\\ U^{-6.75}&14\le x\le18.\end{cases}} No thinner physical color, higher-order message result, or new number of placements is asserted here.

\subsubsection*{1. An absolute compensator bound without circular use of the hit test}

For an ungrouped basic per-host array with deterministic (or already fixed before its phase) nonnegative weights \(b_a\le10T\), total at most \(20N^2\), let \(A_y\) be the stopped sum of conditional expectations of \(b_a\mathbf1_{\{a\mapsto y\}}\). Signed or further predictable tests after dividing by their stated coefficient ceilings have absolute compensator at most this one. Old draws have probability at most \(4/N\), so cost at most \(80N\). At a pin injection a fixed host can occur once, and the absolute (B) test gives at most \(100N\); no independence within the permutation is needed. Meetings contribute at most \(N\) among the new draws by the tiny-meeting calculation of Meeting-basic-stops.

For all \textbf{other} new draws use the right-hand, conditional expression of \hyperref[src:Separate-shadow]{Separate-shadow} (SS) §2, without its first, realized-hit replacement. Fix the host \(y\) and consider a stopped prefix. Before any crossing the same denominator lower bound and actual admissibility restrictions hold. Relative error \(e_2\) of that denominator is \(o(1)\) in the already checked geometry; it suffices to use at most \(1+2e_2\). The normalized compensator is therefore at most \(1+2e_2\) times the sum (3) of SS without the optional slot \(W_i\). Drop other restrictions in this nonnegative \textbf{upper} sum, but keep the requirement that \(y\) be far from the earlier direct neighbors of a nonskeleton predecessor. An unentered child has no term; to upper-bound the sum extend to all predetermined children of each reached predecessor, \emph{only} after retaining that predecessor's eligibility indicator. A nonmeeting child has at most one direct predecessor; the coefficient on that predecessor is formed by its whole deterministic list, with at most \(10N\) basic mass per guest per array. We extend only that nonnegative list, not a value of any unchosen predecessor.

The replacement of its direct tag uses the \textbf{unrestricted all-guest} centered estimate with \(1/N\) scaling at that predecessor, or the corresponding scaled injection estimate. This is the other centered calculation in SS §2; it does not use any basic hit at \(y\). Center with its actual conditional law and the extra direct test before evaluating at the predecessor. After that replacement forget whether each predecessor was reached (upper bound), and apply the final slot/old-direct exposed-color averages. For old predecessors use the independent old-label smoothing and its prescribed ball tests; their constituent old-only basic estimates use \(4/N\) and are already valid by the first sentence. This gives the same \(3T_b+o(1)\) as the right-hand side of SS (2), on the normalized \(A_y/N\) scale, where \(T_b=N^{-2}\sum b_a\le20\). Keeping only the prefix uses the same comparisons, since the enlarged sums are positive and the grouped centered tests can be tested on every entered prefix. In particular the new-draw contribution is \(<100N\) simultaneously. This conditional comparison does not require the realized fixed-host errors whose variance is being bounded.

Formally add a predictable stop just before an eligible trial would make any of the desired basic absolute compensators exceed \(400N\), without changing the transition on earlier steps. Use the grouped prefix tests for this stopped process, retaining the first entered crossing of any of the original occupancy or weight caps. Their weights, one-step laws and variance bounds are unchanged under this extra stop. At a putative compensator stop the SS argument also bounds the compensator \textbf{including the contemplated step}: its coefficients and eligibility are already known, and each predecessor for that step has been reached. The sum \(80N+100N+100N+N<400N\) rules out the extra stop on the grouped good event. Thus no conditioning a basic martingale on that event occurs.

A normalized centered host hit consequently has jump at most \(40T\) and total conditional variance at most \(10^4 TN\), using the deterministic stopped absolute-sum bound and the bound per hit. The OP earlier-occupation and predictable second-hit tests use their own \(40(V+V_0)\), \(400B_0\) compensators and remain within this proxy. The per-guest one-site unrestricted tests retain the same squared-basic-mass bound and, for pins, its decreasing-mass permutation coupling. At basic tolerance \(\omega_{\mathrm b}N\), the resulting exponent is greater than \FitDisplay{\frac{\omega_{\mathrm b}^2N}{10^5 T}
                 \ge 10^{-5} U^{.2}\log N,} using \(x-2(6.40)\ge.2\) in the first range and \(x-2(6.75)\ge.5\) in the second. Both bounds exceed \(1000\log N\). These estimates leave the old basic link and occupancy margins unchanged, since \(\omega_{\mathrm b}\ll\eta\), and are taken through the originally specified first crossing.

\subsubsection*{2. Which scalar errors can use the looser basic tolerance}

A basic \textbf{unrestricted single-guest} comparison is needed for one specified ordinary label, as in \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE) §4. First average the later secondary in the sum as in LS §3, with its own centered test and signed distance loss. There is no remaining secondary reciprocal on the earlier centered error. At the primary the conditional marginal density costs \(X\), its possible physical tag \(X\), and the fixed normal slot \(X\). The actual combined cost is \(X^3\), not the product with the eventual sampling-law densities. Fixed raw coefficients and signed marks have modulus at most one. The designated endpoint is even cheaper: its last uniform transition leaves just the normal slot. For the \textbf{fixed-host} hits in EE §§5--6, the ordinary first-child coefficient satisfies \(b_a\le X m_a\), combines with the possible extra normal slot of cost \(X\), and restores the common physical tag of cost \(X\) once. The exceptional/special first children and pure secondary attachment terms are paid by the actual link counts, not multiplied by a secondary supremum on a first-child hit error. Fixed old occupancy restrictions and the OP two-hit corrections use these same costs. Thus \(2X^3\) covers each basic evaluation and its restoration; constants for short sums go in the original replication allowance.

The \textbf{two-position internal-edge} tests with full modulus \(2UX^6\) do not need a pointwise one-guest pressure bound. EE §6 uses only their sum across guests in each order, divided by \(N^2\), including the later use of the two specified slot tags. Center the actual comparison directly on this same scale. Fix the pair and orientation first, and include the two frozen slot factors and any fixed bounded sign/mask in each guest's coefficient, with the common physical tag restored at most once. Perform the LS replacement at the later anchor as previously. The coefficients left at an earlier primary are predictable, including the admissibility tests made before its trial and the ideal conditional marginal, and the covered edges are the same deterministic incidence list. Divide the basic mass by \(N\) before applying the martingale inequality, and the full variable coefficient by \(2UX^6\) (or \(U^{2.5}\)). The scaled jumps are at most 40 and sums of absolute scaled basic weights at most \(20N\); the same squared-range and decreasing-mass pin permutation proof as TS §2 bounds the cumulative variance by \(10^4N\). A stronger original bound on the per-guest error is not used. Its \(U^{-11.5}N\) tolerance therefore follows with exponent at least \(N/(10^5U^{23})\). Centered errors for ordinary all-guest predecessor averages keep the TS grouped divisor and exterior multiplier; prespecified ball and singleton tests keep their separate chord proofs. In particular the \(\omega_{\mathrm b}\) tolerance is \textbf{not} substituted into any full two-position or regrouped comparison.

The old-label and secondary restrictions which were estimated by actual changes of a mask, occupied position, proximity set or missing edge use their own paid geometric loss. In the crude OP §4 envelope only the previous \textbf{centered basic} contributions are replaced: the one-site and first-child terms have no extra \(U\) after the LS removal and special-first split just explained. The full two-site \(X^6\) contribution is paid at grouped accuracy. Its preliminary means and excluded fractions retain their independent upper bounds. For example if they are \(\le U^{-8.25}\), the supplementary sparse losses \(\le10U^{-14.2}\), and the old forbidden loss on the basic scale \(\le U^{-12}\), their envelope \(10^8 X^6(U^{-8.25}+10U^{-14.2}+U^{-12})+10^7 UX^3(U^{-8.25}+10U^{-14.2})\) is \(<U^{-6.5}\). Keeping the OP \(U^{-6.5}\) term here does not assert that the weaker centered basic error itself can be multiplied by \(UX^3\).

For instance, with pin accuracy \(U^{-9.38}\), weighted message accuracy \(U^{-12.65}\) in \hyperref[src:Secondary-messages]{Secondary-messages}, the actual OP sparse and preliminary allowances just stated, and the separately verified LS centered test at \(U^{-7}\), one may use \FitDisplay{4\cdot10^{12}\left(
       U^{.61}\omega_{\mathrm b}+U^{5.5}U^{-11.5}
       +U^{3.4}U^{-9.38}
       +8KX^6U^{-12.65}+U^{-6.5}+U^{-7}\right)
       <\begin{cases}U^{-5.65}&13\le x<14,\\ U^{-5.9}&14\le x\le18.\end{cases}} Here \(2X^3\le U^{.61}\). The pin-winning tolerance remains \textbf{separate} and well below \(U^{-7}\); the new basic tolerance is not used there. The first line is a deliberately larger scalar allowance; use it only with correspondingly verified terminal comparisons. In particular it may be charged in a marked scalar comparison, but it is not the actual spent-raw statistic in the tighter four-raw test. This is the common \textbf{scalar} bound only. All actual signed structural losses, integrated suppression, endgame witness sizes, matching and backup promises are still required at the chosen order. \(\square\)
\subsection{Stepwise Normalization of Legal Placements}\label{src:Conditional-steps}
\noindent\emph{Archival source: }\nolinkurl{proof/Conditional-steps.md}\par\smallskip\noindent\emph{Normalize the ordinary placements one step at a time}\par\smallskip
This is a conditional replacement for \hyperref[src:Weighted-old-balls]{Weighted-old-balls} (WOB), using \hyperref[src:Provisional-floor]{Provisional-floor} (PF), \hyperref[src:Balanced-offers]{Balanced-offers} (BO), \hyperref[src:Low-child]{Low-child} (LC), its Height-134 correction and \hyperref[src:Balanced-interior]{Balanced-interior} (BI) on P. Retain the same actual paired and raw comparisons, price and protection margins, allocation order, eligible prefixes and branch hypotheses. In particular a deterministic physical rebate depending on the two tested hosts is permitted on P, with minimum \(a_{\min}\ge U^{-2.16}\); use its actual conditional prices, and the corresponding lower or upper raw probabilities on the raw comparisons, retaining any required independent supplementary uniforms. Require \(E\le3/S\), the LC and BI price bounds and all structural and physical-fit hypotheses at these offers. No matching, adaptive pressure, activated-spending or path completion conclusion is assumed from the size alone. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{12.30}\le N\le10^{8100},\quad
 v=\log N\le\min(U^{.020},N^{.0015}),\\
 x=4.60,\quad T=U^{-x}N/v,\quad w=2.66,\quad
 \eta=U^{-w},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil<U^{2.669},\\
 X=8.5\cdot10^{41},\qquad Y=10^{85},\qquad S\ge10^{-39}.
 \end{gathered}} Indeed \(\log_{10}(2755.2\log10)<3.81\). Keep global \(K\) on the effective masses and earlier hull; on P use BI's actual \(K_i\) for the later size cuts. The proofs below only use \(K_i\le K\), the stated role and count bounds and the genuine resulting assignment laws, not an unweighted increase in allowed guest mass.

\subsubsection*{1. Counts, predictors and guards}

Use WOB §1 with \FitDisplay{\begin{gathered}
 q_0=3U^{4.60}v,\quad B_0\le D=U^{7.279}v,\quad
 D'=U^{-1.30}D,\\
 V_b=U^{4.85}N^{.003},\qquad V=U^{7.30}v,\qquad R_h=U^{6.60}v .
 \end{gathered}} Keep the frozen maximizing prefix including the true parity cap, the earlier-branch rule and BO's \(100B_0\) nonbranch estimate. The two mass thresholds \(T,eT\) exceed \(8K\), and \FitDisplay{\begin{aligned}
 N&>100(q_0+1)K^2,\quad D(q_0+2)<N,\quad B_0<N/(10K),
          \quad T/K-q_0-2\ge2N/D,\\
 B_0/N&<U^{-5.002},\quad K/T<U^{-5.012},\quad
 V/N\le U^{-4.98155},\quad 5V+q_0V_b<U^{-2.79}N,\\
 q_0&+2U^{.2}q_0^2+2N/U^2+100/\kappa^3<3U^{-2}N .
 \end{aligned}} Use true relative surpluses \(U^{-2.36}\) on \(w_j\le NU^{-5.59}\), \(U^{-3.11}\) otherwise. For the temporary experiment only, use PF's multiplicative increase \(M_j=\max(1,N/(D'w_j))\le U^{1.30}\). Even at the upper endpoint \(20V_b/D'<U^{-1.01}\ll\kappa^2/100\). Hence the same clipped, colored and merged predictors, followed by independent thinning to the true marginal and then final colors, have exactly the same cancellations of \(M_j\). Use the PF \textbf{full} overlap score with all cuts made without any final coins, retaining nonmates, initial nonadjacency, the true address grouping and the raw normalizations. Use \FitDisplay{\begin{gathered}
 \epsilon_{\rm initial}=U^{-6.57},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)=
 (U^{-3.29},U^{-6.25},U^{-2.635}/D')N^{-.0002},\\
 (A_p,A)=(U^{3.52},U^{6.48})N^{.0003},\qquad
 W_f=W=U^{2.87}D'N^{.0003}.
 \end{gathered}} Indeed the indexed degree factors are bounded by \(U^{.227}\), \(4U^{6.57}+A+2<R_h<V/10\), and \(A_pD'/N\le U^{-2.77886},\ W/N\le U^{-3.42886}\). The finite bounds \(L+3\le300,\ q<U^{.396}\) still apply, and \(1000U^{20}N^{-8}<U^{-78}\).

\subsubsection*{2. An incoming physical price}

Use WOB §2 including all its restrictions and positive majorants. In addition, at a fixed incoming label \(y\) and prescribed first ordinary label \(z\), prelist the comparison \textbf{with} the common deterministic physical reciprocal \(\bar E(y,z)\) as well as without. This is not a test conditioned on a tag being positive. Use the actual deterministic reciprocal at permissible names; impose the ordinary physical indicator separately on using the result. It is unnecessary to test an illegal physical token.

In this incoming pin sum the variable part besides the pin is one transition and its slot. The range with the price is at most \(10^4X^2D/N<U^{.402}D/N\) by LC (1), with \(D'\) in the earlier stages and without \(D\) at the true raw prediction, by the bounds \(100s_j\) of Weighted-erasure (WE) and the single slot winner. For the positive prediction at the last thinning the total first absolute moment is still at most \(10^5X\): on the initial mean use \(O_g(y)F_g(z\mid y)\bar E(y,z)\le20/S\) of Height-19 (1), the unit upper on the slot, and first-child weight at most \(10m_i\) per guest, \(\sum m_i\le SnN+2N\). For an exceptional guest one may instead allow \(10^4X^2/N\) for each guest using the permitted point bound; there are at most \(4|F_{\rm exc}|/\kappa\) such guests. In an upper list with no slot, simply omit the unit factor. Restrictions can only reduce these positive sums. Keep WOB's \(10^5X\) argument for the other mixed lists. On the one-hub comparison at a prescribed first site the transition at its prescribed child is still outside the pin test. Without a prescribed first site the two conditional position densities still have the same one-site absolute majorant after integrating the pin: BI changes which marginal occurs, not its bound by two.

Use per-exposure errors \(N^{-.0002}\) times \FitDisplay{U^{-2.52},\quad U^{-2.35},\quad U^{-2.20},
                   \quad U^{-3.145}} for unmodified, direct, mixed and large individual counts up to the last thinning. The raw bound has exponent at least \(N^{.999}/(U^{6.54}V_b)\). Up to final thinning the first three use \(N^{.999}/(U^{5.76}D')\): \FitDisplay{\max\{5.04+.06,4.70+.39,4.40+.85\}+.227+.046<5.76 .} The mixed variance allowance here includes the stripped \(U^{.03}\) auxiliary stopping and both occurrences of the larger point multiplier (\(2(.402)+.03<.85\)). For large individual counts throughout use \(6.29+.06+.227+.046+5.59=12.213<.994(12.30)\). These exponents exceed \(N^{.005}\); in particular the pre-final errors above are smaller than one on the positive majorants, as used in the absolute estimates.

For the final thinning and colors use true \(D\), zero drift and the constant read of PF §1, at tolerances \(N^{-.0002}\) times \(U^{-2.41},U^{-2.285},U^{-2.16}\). The corresponding powers before \(D\) are \FitDisplay{4.82+.06+.06,\qquad 4.57+\log_U(50Y),\qquad
                       4.32+.622+.03 .} For the first two use WOB's stripped estimate and one-hub variance \(20YD/N\), respectively. For the last, the centered Bernstein comparison needs only the conditional absolute sum \(10^5X<U^{.22}\) just proved and point bound \(U^{.402}D/N\). The factor \(U^{.03}>10^6\) more than covers the read at most four, the two signs, the absolute variance bound and the linear term in Bernstein; there is only this one final exposure. All three powers are at most \(4.972\), and \(4.972+7.279+.0019(12.30)<.998(12.30)\); in particular exponents \(>N^{.001}\) suffice. These arguments use the auxiliary stops through their first possible failure.

For erasures PF gives \(8A_p D'/N\) on retained weight with tail exponent at least \(A_p U^{-1.30}\); large counts may instead use \(2A_p U^{5.59}/N\). Keep \(1600A_pD'/N\) for \textbf{aggregated} direct erasures, not an individual direct lower. Use \(10^6 X^2 A_p D'/N\) for mixed lists, including the priced incoming list by the same point bound. In WE §3 use \FitDisplay{d_*=U^{-3.50}N^{-.001},\quad
 20qU^{.2+1.30}q_0/N<d_*/10,\quad d_*N/D>N^{.04}.} Indeed the fixed set there consists only of earlier hub neighbors in the old skeleton; all hubs are original, so \(q_0\) suffices. For the previous nonhub neighbors retain \(40 B_0/N<d_*/10\). The final threshold is \(U^{-3.38}\); the true incoming cost with earlier images is at most \(10^6\max(X^2,Y)U^{-3.38}\), or \(10^4U^{-3.38}\) on counts. Initial ideal omissions cost at most \(10^7 U^{.62}V/N\) or \(20V/N\) for counts.

Thus true count errors are at most \(U^{-2.395}\) and at most \(U^{-3.13}\) on large hubs. Use \FitDisplay{(\rho_{0,s},\rho_{0,l},\rho_D,\rho_E)
       =(U^{-2.385}, U^{-3.13}, U^{-2.275}, U^{-2.15}) .} Indeed \(800U^{.402}D'\epsilon_1<U^{-2.22}\); the denominator corrections are at most \(40U^{-2.395}\) and \(4\cdot10^5 X U^{-2.395}<U^{-2.18}\) by the actual positive lists. Add at most 300 earlier tolerances but only one last tolerance. The unmodified incoming small list has forecast \(8q_0 U^{-5.59}\). At centers use the sorted \textbf{hub occurrence} cap \(2U^{.2}q_0\), hence cost at most \(4U^{.2}q_0 U^{-5.59}\). Both are below \(U^{-.75}/10\) throughout. The true unused-winner incidence is therefore at most \(20U^{-3.11}N\) by BO's independent injection chord and the deterministic center count.

\subsubsection*{3. Public lists before visits}

Use WOB §3 with the five powers \(5.18,3.86,4.87,3.50,4.40\) multiplied by \(N^{-.0002}\). Its ranges apply to the actual laws since transitions have the same bounds, using the deterministic scaling \(S/10\) on a prescribed density, or 1 at a uniform last step, and for the old scaled lists \(1/X\). The later power is bounded by \FitDisplay{\max\{2(5.18+.564),2(3.86+1.94),2(4.87+.54),
            2(3.50+2),2(4.40)+2\}+.227<11.83.} Keep the separate three-direct comparison and \(2(4.40+1.22)\) for the other raw lists; \(N^{.998}/U^{11.98}>N^{.02}\) pays the unions. For \(R\le U^{1.22}\) the initial bias \(10^5R U^{-6.57}\) and drift \(800(L+1)R\epsilon_0\) are below \(U^{-4.99}\). Retain WOB's prelisted positive majorants and the delayed nonhub bounds using their actual totals, including the weighted partner sum at a host. Indeed \(V/((q_0+2)U^{1.22})>10^6v\), and \FitDisplay{10^6X^3 V/N<U^{-4.39},\qquad
 10^5U^{1.22}(R_h+V_b+1)/N<U^{-4.43}.} Use \(\omega_g=U^{-4.36}\). The pure direct cost \(100Y(R_h+V_b+1)/N+10^5V/N<U^{-4.95}\) allows the separate tolerance \(U^{-4.80}\). For uniform backup retain all previous-label separation and the same extra probes; \(100U^2(K+20)V/N<U^{-.29}\) suffices for the \(.01\) allowance.

\textbf{Further public arrays.} Keep WOB's marked, backup, preliminary feeder and raw masks, both original and supplementary, at the true individual probabilities and with the mate convention. All raw comparisons use distinct physical addresses, merging equivalent slot masks once and excluding the incompatible and own-index cases. The weighted chronology test with three auxiliary and three further companions still uses \(XY^6<U^{2.47}\) and one nonraw slot. Keep the separated (A) test of \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower}. For these and the following tests, on two variable-host slots require distinct guests with no common assigned hub and outside the supplementary full color-score relation at \(U^{-1.64}N^{-.0002}\), degree at most \(U^{1.88}N^{.0003}\). This is only a guard for comparisons, not an extra assignment veto.

For \hyperref[src:Direct-addresses]{Direct-addresses} prelist \FitDisplay{\sum_t U_i(t)U_j(t)D_r(t)D_y(t)\le10N,\qquad
 \sum_t U_i(t)D_r(t)D_y(t)D_z(t)\le10N} and every subproduct, for distinct physical centers which are nonhubs of all the indicated guests. Here \(U_i\) denotes a preliminary shadow and \(D_r\) a normalized raw direct tag. No distance between two different physical centers is needed. At the true raw means the direct bits are disjoint from the entire shadow vector over candidates outside the centers: the only physical bits read by the slot means are those joining the candidate to a hub of the corresponding guest. The two guests' own slot bits and raw physical partners are distinct under the stated guards, treating each paired index as one bit. At the pilot and merges there are at most two live factors; the one-ended calculation and the full-score guard give drift at most \(800U^{1.52}U^{-1.64}<1/100\) on the two-slot forms as in (A), and none on a single-slot form. The range \(X^2Y^3<U^{1.52}\) suffices throughout. The same raw oscillation, paired doubling and read estimates as for (A) give deviations below \(1/10\) in normalized units (the weaker exponent \(N^{.998}/(U^{3.2}\max(D,V_b))\) already suffices). The reference means are at most one per legal target. The upper uses preliminary visibility on still available addresses.

Keep the following two classes of exceptional groups distinct. The excluded guests sharing a hub with \(i\), or having a hub at one of the bounded number of specified centers, or equal to one of the fixed rows, are determined before the trials. Their number is at most \(1+q_0 V_b+10V_b+10\), less than \(U^{9.60}\) throughout since \(v<U^{.020}\) and \(N\le10^{8100}\); as a fraction even adding the supplementary guard this is below \(U^{-2.75}\). Prelist the restricted unary first-child and incoming pin groups exactly as for the full deterministic groups, with error \(\le U^{-2.25}N\) before any restoration, masking by these deterministic indicators. Include the total meeting weights of Direct-addresses §1 divided by \(10q_0/N\) and its restricted link weights divided by \(5\eta\). For the nonnegative \textbf{upper} these rescaled totals are at most \(N\) per guest, as in Frozen-child §2: use the initial unmodified forecast before any nonnegative erasure, true count denominators and restore the scale before applying the actual jumps. The extra postpilot guard is known only before actual placements, not at the raw step. For its restricted pin contributions use the true conditional hit upper \(2D/N\), giving at most \(20 D U^{1.88}N^{.0003}<U^{-2.25}N\) for basic weights of total at most \(10N\) in a guest and \(10\eta D U^{1.88}N^{.0003}\) for link weights. This argument does not treat the additional classes as fixed initial predictors.

Include \hyperref[src:Optional-slot]{Optional-slot} §1 with a shadow \(U_j(r)\) in place of the optional slot at a different tested host \(u\) outside both \(Q_0,Q_1\) at \(r\). This is a single fixed multiplier in the predecessor average, a second separated nonmate slot in the guest average, and at a free pin the mixed incoming test with just that slot. The prelisted upper with deterministic earlier-end link weights divided by \(5\eta\) uses the same nonnegative argument: mass at most \(N\) per guest, extra price at most \(X\), and no extra primary transition. Retain the one-hub comparison against \(D_y\) itself, with the usual earlier-neighbor eligibility and nonhub guard: its preliminary mean is at most two and hence its post-normalization positive upper is below ten. Use these also with the structural groups of prospective direct children at each predecessor in a guest. The actual entered chords, load and grouped upper tests must still be applied at their actual scales as in Direct-addresses; these preliminary bounds are not a claim of independence at a chosen used address.

\subsubsection*{4. The ordinary law and its messages}

In \textbf{main} atoms only use the rooted order and legal support of \hyperref[src:Local-messages]{Local-messages} (LM). At a position take its intended stochastic transition, multiply by all the variable tags due there (incoming edge, slot, and any extra secondary), zero the prohibited values, and divide by the sum at \textbf{this step}. Do not divide a whole atom product at the end. No prescription or future value enters this sampling rule; all earlier equalities are forbidden. Use the same anchor, entrance, external and geometric prohibitions, including the parent and grandparent rules of LM. Keep the separate backup rule unchanged.

For the one-variable tests of Tree-messages §2, prelist also the following functions for every single and adjacent prescription. In a component of unprescribed positions the only nonconstant ideal payoff is at the parent of the first prescribed position if that parent is variable: it is the scaled transition density to that prescribed label. In the ideal suffix all other unvisited branches integrate to one. For each variable ancestor \(v\) let \(f_v\) be the conditional ideal continuation of this payoff given the label at \(v\). In addition to \(f_v\) and one, test \((f_v-\min f_v)/\operatorname{osc}(f_v)\) when the oscillation is nonzero. Use extrema on the intended domain, with the same bounded stochastic extensions on unreachable rows. These are deterministic functions in \([0,1]\) fixed with the kernels. This adds only a constant factor to the fixed-order lists.

The following local bounds use the same tests for one and for the specified bounded function, before dividing by the local sum. On regular steps use \FitDisplay{3U^{-5.14}
 +100U^{.385}(K+20(R_h+V_b+1))/N+10^5 V/N
       < U^{-4.93}=:\delta .} Here \(200X^2<U^{.385}\) bounds the actual price and the last term is the WOB weighted old bill, not \(V\) times the full price. On the exceptional steps (a secondary, an edge to a prescribed child, or a prescribed-grandchild check) allow \(U^{-3.01}\): \(100U^{1.94}(K+20V)/N<U^{-3.02}\) and the bias, drift and summed errors at that range are smaller. At a genuine first pin entrance add \FitDisplay{800U^{.752}\epsilon_p+100U^{.752}W/N
                            <U^{-2.515}=:\delta_p .} This uses the indexed drift sum at that first step. There is at most one prescribed child and no secondary there, so four \(X\) factors suffice, including the ordinary connecting tag. The scaled transition to the prescribed child is a function bounded by one. The S request and auxiliary witness tests at the weaker entrance retain their indicator factors and drift below \(U^{-3.25}\). These estimates also apply with no prescription and show each actual denominator is positive and at least \(1/2\).

For all-order upper bounds use the true per-step bound \(2X^2/N\) from LC and BI, with the possible further \(Y\) only at the single secondary. A uniform marked tip has an incoming physical tag; the improved one-site estimate for it is proved below, not assumed conditionally. At unspecified positions the actual row is stochastic. Consequently the joint point upper for any \(t\) prescribed positions is at most \(2Y(2X^2/N)^t\), without \(Y\) if none is secondary. No use of a distant-pair approximation is made.

For the precise marginal calculation factor out the prescribed slot tags, prescribed secondary if any, physical tags with both ends prescribed or attached and fixed, and the deterministic prescribed-to-prescribed transition. Use the original scaling at each prescription: in particular \(NS/10\) for an ordinary P transition in probability units and \(N\) at a uniform designated last step. At the \textbf{earlier} end of any variable--prescribed pair enforce its equality and, when needed, its local separation test. This just enumerates the required outcomes: the original step denominators continue to use the original history without any such extra lookahead. A failed fixed restriction has mass zero. The parent of a prescribed vertex, if variable, takes the connecting edge factor and the scaled prescribed transition in the numerator, exactly as in LM. A prescribed position has its own conditional denominator; drop each of these at a multiplicative cost \(1\pm10(\delta+U^{-3.01}+
\delta_p)\) on the positive integral, using \(\delta_p\) only where applicable. There are at most two, regardless of the number of variable predecessors.

In the comparison by prefixes use the actual normalized variable steps up to the cut and the unrestricted ideal suffix afterwards. At the single parent with a prescribed child, the local comparison and the lower bound on the denominator give absolute error at most four times the local tolerance. Its total outgoing mass including the extra factor is less than two. All other variable prefix steps have mass at most one, since only additional restrictions have been imposed on their actual stochastic rows. Thus every prefix has mass at most two. At an ordinary variable step without an extra child factor and before any extra restrictions the constant part of the continuation cancels \textbf{exactly}. Its error is at most four times the local tolerance times \(\operatorname{osc}(f_v)\), using the two tested functions and the actual denominator. Extra equality restrictions against future prescriptions cost at most \(8KX^2Y/N\) in sum before the factor two for prefix mass; the at most two earlier ancestor checks for extra separation have the exceptional local allowance above. This includes histories interleaving other branches: their ideal continuations contribute a constant and do not create a further variable factor.

Only the chain to the prescribed child can have nonzero oscillation. Every ideal ordinary transition has common row overlap at least \(10^{-90}\) on its intended domain. For the old laws this follows from the joint lower margins of Joint-pins and Paired-bulk, including the positive allowed restriction in the exceptional convention: the original joint lower \(S/3\) in the overloaded case loses at most \(2\kappa/100\), and the underloaded joint stays above \(.49\), with row density at most two. After the first edge an exceptional guest uses a parent-independent marginal. For BI in the overloaded case the \(A/L'\) rows are bounded below by \(.4\) by the displayed rearrangement in its §2; \(H/R\ge.48/1.26\), and the \(B\) transition is parent-independent. The uniform last step is also parent-independent. Equivalently one only needs the transitions \textbf{between variable ancestors} here; a prescribed or attached starting source never requires overlap across different source laws. Subtracting the common part of any two rows contracts oscillation by \(1-10^{-90}\) per edge. Thus the sum of regular oscillations is at most \(10^{90}\), not \(K\).

Altogether, before restoring fixed prices the scaled error is bounded by \(8(\Delta_0+\Delta_p)\) where \FitDisplay{\Delta_0=U^{-2.85},\qquad\Delta_p=U^{-2.50}.} For instance \(10^{93}\delta+100U^{-3.01}+
100KX^2Y/N<\Delta_0\), and \(100\delta_p<\Delta_p\). At a prescribed first position (and possibly its child) there is no variable-to-prescribed edge. All ideal factors there are fixed: only the denominator changes and earlier equality exclusions can cost anything, so the same estimate is \textbf{relative} as in Frozen-child. Finally at a single uniform marked tip the scaled ideal integral before its fixed slot is one; the connecting edge was averaged at the parent. This proves the actual one-site upper \(2G_i(y)/N\), without assuming an unaveraged incoming physical tag is bounded by one.

\subsubsection*{5. Restore the paid factors at their own weights}

Use WOB §4 with preliminary old threshold \(U^{-2.74}\), rejection probability at most \(2U^{-2.79}\), and \(U^{-4.20}N\) per guest for changed basic weight (compensator \(200V\), jump \(3T\)). Keep its actual prospective incidence arrays, giving \FitDisplay{[3(T/N)V_b+10^5v](V+R_h)/N<U^{-4.64},\qquad
 3T|F_{\rm exc}|/N<U^{-4.04}.} For regrouped old costs use the changed threshold \(U^{-2.75}N^2\) as in WOB and \(U^{-4.80}\) both at the two nonbranch predecessors and for independent old smoothing. Indeed \(400V/N<U^{-4.96}\) and the latter, by Early-directs §5, has exponent \(>N/U^{11.7}\). In particular \FitDisplay{10^4 X^3Y^2[4U^{-4.80}+10^6Vv/N+V/N]<U^{-3.44}.} Adding the link-only \(10^5 X^3\eta Y U^{-2.75}\) still gives \(U^{-3.40}\). For the general one-old-direct charge \(10^4X^2Y U^{-2.75}<U^{-1.97}\) suffices on unpriced auxiliary or slot uses, not on the P physical comparison.

For the first-child physical test keep the actual \(O_0(y)F_0(z\mid y)\bar E(y,z)\le20/S\) of Height-19 (1); this covers either sign and the unmultiplied upper at a usable token where \(\bar E\ge1\). Here the structural masses are first-child counts of total at most \(10m_i\) per guest, so retain \FitDisplay{\sum_i m_i U_i(y)G_i(z)\le2SN^2} on the tested names, as in BO. The regrouped one-old-direct change with these slots has compensator at most \(40S U^{-2.79}N^2\) and jump at most \(10NX^2\); the chord at threshold \(S U^{-2.75}N^2\) still has exponent \(>10^6v\). Thus, allowing both versions of the changed direct tag, the normalized charge including the two-predecessor cost above is at most \(10^4Y U^{-2.75}+U^{-3.44}<U^{-2.35}\). Use only preliminary slots at the upper change test; later erasures have their own charges. Exceptional guest differences, if a source uses a fallback, retain their separate restricted-group bound.

The identical restoration at a free-pin predecessor costs \(400\rho_D\) per order from its one-hub comparison on the retained direct numerator: \(20/S\) times \(10(2S)\). Keep separately the integrated erasure cost of the aggregated direct array; do not apply a pointwise direct lower after arbitrary erasures. The first-site mixed error in an internal adjacent-pair test has exterior \(F(z\mid y)\bar E(y,z)\le100/S\) by BI (3) on P; then \(\sum_i l_iG_i(y)G_i(z)\le2SN^2\) gives cost at most \(200\rho_E\) per order. Without a first-site physical tag the two densities are already inside the mixed comparison; the exterior price is at most \(3/S\). For the incoming comparison the deterministic price was included in §2. These restorations are on eligible terms, after the separate late-secondary replacement, and not at a vetoed pair.

The remaining inputs are \FitDisplay{\begin{gathered}
 400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-4.00},\\
 10^3YX^6 K/T<U^{-3.49},\qquad
 10^4(2X^3)W/N+U^{-3.22}<U^{-2.83}.
 \end{gathered}} The first is the \textbf{already multiplied} fixed-ball estimate, and the last the one-site (T2) comparison. Use \(U^{-3.22}N\) on the late-secondary centered tests since \(6.44+.76+2.256+2.669+6/224\) and \(8.72+5/224\) are below \(.995(12.30)\). Unweighted sparse inputs fit \(10U^{-4}\) apart from the separate occupation and link bills.

Finally keep WOB §5 with the real missing intensities off the frozen \(Z\times Z\), replacing its cutoff by \(a_{\min}/2\). We have \FitDisplay{20U^2 V/N+1/N<a_{\min}/2,\qquad
 C_* = 10^3 X(V_b+q_0)/a_{\min}+10W+100V<U^{-3.38}N,} omitting the comparison-only term on S. Keep mates and the weak threshold \(U^{-1.30}N^{-.0002}/D'\), giving \(W'=U^{1.60}D'N^{.0003}<U^{-4.69}N\). The two weak powers of WOB exceed \(N^{.06}\); its injection, chord and transposition exponents still dominate the polynomial union since \(N/T=U^{4.60}v\). Use the actual base prices of True-tagged-cost and Frozen-child, not their larger proxy \(U^2\): two prescribed transitions, two slots, the primary and common edge give at most \(2X^6\) and at most one extra secondary \(Y\); the first-site-only cost is at most \(X^3\) before fixed constants. On P the BI laws retain the first joint and its next marginal; in BO §4 the next transition price on the weak comparison is now bounded by \(100/S\) directly, with the same slot sum and actual mixed guard. The integrals involving first positions with a nearby primary keep their tested positive majorants and the guards on both fixed slots. Hence the one-direction integrated bill is bounded by \FitDisplay{\frac{10^{10}}N\left[(2YX^6+X^3)V+
 X(V_b+q_0)/a_{\min}+W+XW_f+X^6W'\right]<U^{-3.10}.} Also \(100(V+C_*+W+|Z|+1)<U^{-3.085}N/16\). These are geometric prices only, not a statement about the subsequent matching or repair losses. \(\square\)
\subsection{A Deterministic Survival-dependent Credit Tolerance}\label{src:Continuous-credits}
\noindent\emph{Archival source: }\nolinkurl{proof/Continuous-credits.md}\par\smallskip\noindent\emph{A deterministic survival-dependent credit tolerance}\par\smallskip
This is a change to the \textbf{ordinary} matching analysis of \hyperref[src:Two-epochs]{Two-epochs} (TE), not to the assignment, geometry, path, or terminal construction. Keep the exact hypotheses of \hyperref[src:Predictable-repair]{Predictable-repair} (PR) on the input fractional matching, protected resources, actual public reserve tests, (PB), and all legal backup choices. Use \(U\ge10^{257}\), \(13\le x\le19\), \(N\ge U^{x+30}\), \(v=\log N\le N^{.0004}\), \(X\le U^{.2}\), \(T=U^{-x}N/v\), \(K=\lceil100U^5\rceil\), \(B=2K+2\le U^{5.01}\). The case \(x=13\) permits \(N\ge U^{43}\).

\textbf{Separate hierarchy obligation.} Retain normalized initial pair ceilings \FitDisplay{b_H=U^{-(x-.65)}/v,\qquad
                    b_L=U^{-(x+9.35)}/v} for all pairs and light pairs, respectively, and a normalized restricted endpoint-pair ceiling \(U^5/N\). Require the actual first-crossing proof of the applicable initial and higher-codegree bounds with the schedule below, with failure probability below .01 in the same stopped experiment. This is a proof obligation, not a condition imposed on earlier random outcomes. Here we prove all the remaining degree, credit, potential, missed-mass, proposal and conditional reserve conclusions of TE. No assertion is made that these pair and higher tests hold merely from \(N\ge U^{x+30}\).

\subsubsection*{1. Deterministic schedule and conditional survival}

Use \(\nu=U^{-5.95},\ \lambda=U^{-11.25},\
J=\lceil6.10\,\log U/\lambda\rceil\). Set \FitDisplay{S_0=1,\qquad \beta_j=U^{-6.03}S_j^{-.82},\qquad
 s_j=1-\lambda(1+\beta_j),\qquad S_{j+1}=s_jS_j .} For all listed \(j\) including \(J\), \FitDisplay{\beta_j\le U^{-1},\quad s_j^{-B}<2,\quad
          J\lambda<U^{.02},\quad U^{6.10}\le S_J^{-1}<U^{6.13}.} Indeed before a first possible crossing of \(S^{-1}=U^{6.13}\), \(\beta_j\le U^{-6.03+.82(6.13)}<U^{-1}\). Thus \(-\log s_j\le\lambda(1+2U^{-1})\) at every entered step of that deterministic recursion. Its sum through the possible crossing is at most \((6.10\log U+\lambda)(1+2U^{-1})<6.13\log U\); the lower bound follows from \(-\log s_j\ge\lambda\). Also \(\beta_j\le\beta_{j+1}<1.01\beta_j\).

As in TE, an active assignment of size \(k\) has weight \(w_f(0)S_j^{-(k-1)}\) in round \(j\); normalize each size-\(l\) codegree by \(S_j^{l-1}\). Stop after a first failed round of the hierarchy or the unit-credit/degree condition (change greater than \(\beta_j/8\) through round \(j\)). At a good entrance the degree cap is at most \(1+\beta_j/8\) since the allowable deviations increase. Hence the probability of no incident mark is at least \(1-\lambda(1+\beta_j/8)\ge s_j\); the same independent extra-removal coin at an untouched token attains survival exactly \(s_j\) at cost \(\le2\lambda\). The entire first entered failure still contributes to the centered processes. Inactive tracked sets have no further increments.

\subsubsection*{2. Credit at every prefix}

At round \(j\), the actual pair caps are \(b_H/S_j,b_L/S_j\). The unit-credit proof of TE/Marked-pairs applies per step: the absolute drift is at most \(8\lambda(2b_H+B^2b_L)/S_j\), the variance at most \(\lambda(256b_H+64B^2b_L)/S_j\), and the jump at most \(2B b_H/S_j\). Use the auxiliary next weighting that ignores loss of the unit token; it equals the true sum if that token survives. Use the whole entered round and center conditional on its own prior history, not on later survival.

For any fixed prefix endpoint \(k\), \FitDisplay{\sum_{j<k}\frac{\lambda}{S_j}\le \frac1{S_k}-1.} This follows from \(S_{j+1}^{-1}-S_j^{-1}
=\lambda(1+\beta_j)S_{j+1}^{-1}\ge\lambda/S_j\). Thus the drift, variance and maximum jump through \(k\) are at most \FitDisplay{8U^{.03} b_H/S_k,\qquad U^{.04} b_H/S_k,\qquad
                                       U^{5.02} b_H/S_k.} For the first two use \(B^2 b_L\le U^{.02}b_H\). At \(t_k=U^{-6.03}S_k^{-.82}/64\) the drift is less than \(t_k\), and the two relevant Bernstein ratios satisfy \FitDisplay{\frac{t_k^2}{U^{.04}b_H/S_k}
       \ge \frac{v}{4096}\,U^{x-12.75} S_k^{-.64},
 \qquad
 \frac{t_k}{U^{5.02}b_H/S_k}
       \ge \frac{v}{64}\,U^{x-11.70} S_k^{.18}.} The first is minimized at early times. The second is still \(\ge(v/64)U^{x-12.8034}\) by \(S_k^{-1}<U^{6.13}\). Even at \(x=13\), one fourth of the smaller ratio exceeds \(1000v\). Union over all unit tests and endpoints (fewer than \(N^{200}\)). On success any alive prefix has absolute credit change \(\le2t_k<\beta_{k-1}/8\), so there is no first credit failure. In particular no bounded-difference truncation is needed: the faster than square-root growth of \(\beta_j\) also covers the large single-mark jump at late times.

\subsubsection*{3. Test support and signed drift}

Write \(H_j\) for the absolute coefficient mass of active factors of a fixed test, as in TE §4. It starts at \(H_0\le4N\) (count each factor separately) and in each entered round its exact conditional expected next value is \(s_j H_j\). For large atom-only coefficients use the same PR offset-subset implementation, so first prove the stated estimates for the individual bounded tests. For each fixed \(k\le J\), multiply centered support differences at \(j<k\) by \(S_k/S_{j+1}\le1\); they telescope on any prefix actually reaching \(k\). The two-exposure jump and total variance remain at most \(U^{10.1}\) and \(U^{25.3}N\), since every bit probability and actual active-degree cap has the same bound used in TE. At tolerance \(U^{-6.20}N\) the Bernstein exponent exceeds \(N/U^{37.8}>N^{.12}\). With the same polynomial union over tests and all endpoints this gives \FitDisplay{H_k\le4S_kN+U^{-6.20}N\le5 S_k N .} The test probabilities above are in the original stopped experiment. No assumption of this future event enters their conditional laws.

Now pay the singleton part of the potential drift at each entered round by \((3\lambda\beta_j+8B\lambda^2)H_j\), exactly the TE expansion where a no-longer-active factor has zero change. Keep the original larger error from higher simultaneous hits, at most \(11N(\lambda b_H/S_j+16\lambda^2)\) per round. For \(q\in(0,1]\) the concavity bound \(1-s_j^q\ge q(1-s_j)\ge q\lambda\) gives \(\sum_j\lambda S_j^q\le1/q\). Therefore on the common support event the full drift is at most \FitDisplay{N\left(\frac{15 U^{-6.03}}{.18}
       +40B\lambda+\frac{11b_H}{S_J}+176J\lambda^2\right)
                                     <\nu N/10 .} In the last comparison \(b_H/S_J\le U^{-6.22}/v\) at \(x=13\) and \(B\lambda\le U^{-6.24}\). The same stopped centered test variance at tolerance \(\nu N/100\) gives the required all-test union, as before. At the final endpoint \(H_J\le5U^{-6.10}N\); changing still-active outcomes to uncovered therefore costs less than \(\nu N/50\) even allowing change two per factor. The result is the same \(\nu N\) signed, vacancy and missed-mass conclusions as TE. Integrate PR's subset tests only after the simultaneous success. There is one actual matching for all tests.

\subsubsection*{4. Endpoint proposals and true repair}

For fixed prescribed rounds and events in distinct atoms, the survival probability of an atom through the earlier rounds is \(S_j\); the surviving proposal has bound \(\lambda S_j^{-1}U^5/N\) by the restricted pair ceiling. Multiply chronological bounds as in \hyperref[src:Proposal-survival]{Proposal-survival}: mark/coin families remain disjoint for distinct atoms in a round, and no independence of accepted proposals is used. The factors \(S_j\) cancel, giving \(\Pi=U^6\) after summing rounds and the conditional backup alternatives.

At this \(T\) and \(N\), the strengthened linked-image fraction \(8UK^2/T\) is \(<U^{-18.95}\), \(K/T<U^{-24}\), and \(T/Y_*>N^{.59}\) if \(Y_*\le U\); these check the same size pieces of TE and PR. The actual opportunity, weight and backup tests remain independent inputs. Keep the PR uniform parent-first traversal and actual stops through a possible first failed repair; the companion pressure and incidence inputs are unchanged. In particular at \(a=5.3\) in S and \(5.7\) in P, the same prior-use inequality \(XU^2[\nu+2(\nu+2U^{-a})]<1/4\) and compensator \(2X(10^4+10^5)\nu<U^{-a}/10\) hold, and the two chord exponents exceed \(110\log N\). Thus each host's actual incidence remains at most \((\nu+2U^{-a})N\), including attachments. No physical resource, guest slot or terminal demand changed in this argument. \(\square\)
\subsection{A Cubic Universal Absorber and a Smaller Local P Endgame}\label{src:Cubic-absorber}
\noindent\emph{Archival source: }\nolinkurl{proof/Cubic-absorber.md}\par\smallskip\noindent\emph{A cubic universal absorber and a smaller local P endgame}\par\smallskip
Keep every input and conclusion of \hyperref[src:Stock-fifty-two-path]{Stock-fifty-two-path}, including the actual geometry (DE), A entry, rounded stock at \(t=52\), and conditional proposal cap \(\Pi\le U^6,\ U\le10^{300}\). The comparisons below allow \FitDisplay{m=N-1\ge10^{16000}.\quad\text{(R)}} This proves no ordinary-exposure, stock or matching input for P; it changes only its finite local A--G size comparison. The absorber change also applies to \hyperref[src:Local-greedy-G]{Local-greedy-G} at any of its stocks with \(s\le10^{-100}\).

\subsubsection*{1. Preassign the two hub paths for each potential final edge}

The last three classes of \hyperref[src:Smooth-G]{Smooth-G} have \(v\) vertices apiece with disjoint physical labels. Keep the auxiliary hub \(h\) and the role-respecting, freshly internal paths of \hyperref[src:Vortex]{Vortex} §1, but index them separately in the two directions. At a final vertex \(x\), build one \(x\to h\) path \(P_{z,x}\) for each potential predecessor \(z\) in the preceding final role and one \(h\to x\) path \(Q_{x,y}\) for each potential successor \(y\) in the following final role. There are \(v\) each way. Use the same original path lengths, between two and four, independent of the index. All internal physical labels are globally fresh in the same original complement. These paths exist by the same common-neighbor tests, with no need for every potential core edge to exist.

The menu consists of these directed cycles: * for each \textbf{existing} potential final edge \(x\to y\), the edge itself followed by \(P_{x,y}\) and \(Q_{x,y}\); * for each \(x\) and each pair \(z,y\) of its possible predecessor and successor, the two paths \(P_{z,x}\) and \(Q_{x,y}\) together.

Each cycle is simple and has the same role sequence and length six or nine as in Vortex. Its vertices are physically distinct: use the disjoint final roles, the hub outside them and fresh path interiors. Plant the same two-mode ring absorber for every cycle, with fresh ring labels across the entire menu. The rings need not have disjoint \textbf{input sides}, which are not reserved as new edges; every auxiliary ring edge has its own fresh endpoint. There are at most \(3v^2+3v^3\) cycles rather than \(3v^2+3v^4\).

For an arbitrary balanced final remainder \(H\), put the first kind of cycle in use exactly when \(x\to y\) lies in \(H\). No two use the same hub path. At each \(x\), this consumes one \(P\)-path for every incoming edge and one \(Q\)-path for every outgoing edge. The leftover counts are equal by balance. Pair the two sets of leftover indices bijectively at \(x\) and put the corresponding cycles of the second kind in use. This pays every hub-path edge precisely once, and every edge of \(H\) precisely once. Use the positive ring decomposition on these cycles, and the negative one on all others. Thus the very same universal property holds for the reserved graph \(A\) of paths and auxiliary edges. In particular the empty \(H\) also gives a balanced \(A\). All edges of \(A\) still meet the complement of \(V_1\).

There are at most \(6v^2\) paths of length at most four, and at most nine fresh ring vertices and 36 auxiliary edges per menu cycle. Consequently fewer than \(10^4v^3\) auxiliary labels or reserved edges are needed; in particular \(\Delta(A)\le10^4v^3\). The order in Smooth-G §3, with at most four previous distinct labels per ring choice, still applies verbatim.

\subsubsection*{2. Sample slightly more accurately and use the same local matching}

In the already checked G algorithm and bounds of \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} §4 and \hyperref[src:Shorter-fifty-five-path]{Shorter-fifty-five-path} §2, take \FitDisplay{M=\lceil s^{-28}\rceil,\qquad b\ge s^{-122}.} In the sequential nested sample of Smooth-G §3 use additive deviation \(u^{5/8}\) for a sample of size \(u\), instead of \(u^{2/3}\). The hypergeometric bound is now \(2\exp(-2u^{1/4})\). As \(u\ge M\) and the parent size is at most \(2u/\alpha\), this dominates the same polynomial list count, including the preceding level lists and the tracked guest masks. At the first split the three disjoint sets and the complement of their union are still marginally uniform. The previous geometric sum of relative-to-size errors is at most \(4M^{-3/8}\) since the sizes grow by a factor at least \(\alpha^{-1}\) backwards. After dividing by density products \(\ge s^8\), this is at most \(4s^{2.5}<10^{-34}s^2\). The same estimate covers the tested level differences. Keep the same successful-step choice, not one unconditional union over an unspecified number of levels.

The last \(v\le2M/\alpha\) gives \FitDisplay{\Delta(A)\le10^4v^3<10^{19}s^{-84}<s^{35}n_1,
                    \qquad n_1\ge\alpha b/2 .} The label usage bound satisfies the same inequality, hence it also fits the \(p^4b/3\) fresh-choice supply in the pretested complement. All orientation score exponents still suffice: \(s^{100}b\ge s^{-22}\). The unchanged whole-run rank-three arguments use actual pair bound \(s^{-14.6}/n\le s^{13.4}\) and the same centered exponents \(ns^{27}\), \(ns^{19.4}\); now they are at least \(s^{-1}\) and \(s^{-8.6}\), respectively. These dominate the identical polynomial unions at the first level size and at all larger sizes, using monotonicity of \(n/\log n\). The drift condition with \(\lambda_{\rm G}\ge s^{6.1}\) and the unchanged fixed constants still holds with room. All later greedy/next-inner/fibre tests likewise fit with their original exponent bound \(10^{-60}s^8n\) (or the existing larger global fibre scales). No triangle projection budget increases, since \(s^{35}n_1\) still pays the entire absorber. Thus the projected triangles and exact guest assignments retain their original proofs. At \(t=52\) \(s=10^{-117.5}/2\), so \(2s^{-122}+2<10^{14375}\); the two other (LG) host sizes are smaller.

\subsubsection*{3. The finite A–F comparisons at the actual t52 scales}

Keep the stock row and definitions in \hyperref[src:Stock-fifty-two-path]{Stock-fifty-two-path} §§1--2. In A/C only, take the finite absolute tolerance \FitDisplay{d_*=\frac{\Gamma\,10^{-1450}N}
                         {10^{12}(D_{\rm path}+1)^4},
                 \qquad D_{\rm path}=8 .} The \(10^{-1450}\) reference floor applies to the same retained tests as Fast-terminal-stock §1. In A, four physical or mask factors cost fewer than 920 decades, a single group and even sixteen free-mask factors fewer than 1251, and the two marked fractions with two free factors fewer than 804. In C, four physical factors and eight free-mask factors cost fewer than 1373 decades including the exterior factor \(1/3\). The separate guest/anchor counts have at most one group, one anchor fraction and eight statuses, or one marked fraction and one physical factor, all larger. Here use the actual \(p_-=1.75\cdot10^{-230}\), \(\delta_-/2=10^{-56}/4\) and marked/tag fractions at least \(\sigma_{1,-}/8\) where required. There is no density bound on arbitrary new tests. With these inputs the C transposition exponent is at least \(N^{.4}/10^{4470}\), and the independent A count exponent is larger. The actual finite deterministic errors \(O(N^{.7}
+\lceil\sqrt N\rceil+1)\) fit the same \(\Gamma10^{-1450}N\) budget at (R), and \(d_*\ll a_A N\). The proposal test uses \(N^{.3}\ge10^{4800}>4\mathrm e \Pi^2\). Actual spending, (P3), path counts and delayed/geometry tests are not charged to this tolerance.

In D/E retain \(\zeta=10^{-55v_0}\) for \(v_0=t+17=69\), and use the same fixed reserve, row law, live-codegree scheme and cleanup. From the exact bounds in Stock-fifty-two-path §2, \(\mu_{\rm path}>10^{-2328}\), \(1/e_0\le10^{812}\), \(1/\zeta'<10^{4610}\), and \(A_{\rm WP}+1<5480\), where \FitDisplay{A_{\rm WP}=1+\log(10^{10}(2\cdot260^{15}+1)/\mu_{\rm path}),\qquad
 \lambda_{\rm path}=\mu_{\rm path}/[10^{100}(A_{\rm WP}+1)].} Thus \(\lambda_{\rm path}>10^{-2433}\) and \(s_{\rm PN}^{-J}<10^{2410}\), using \(-\log s_{\rm PN}\le1.01\lambda_{\rm path}\) and \(J\lambda_{\rm path}\le A_{\rm WP}+1\). The initial codegree checks of Fast-terminal-stock §2 still hold: \(.32\log_{10}m\ge5120>\log_{10}(16Q)\); in the private case \(.16\log_{10}m\ge2560>36v_0+\log_{10}16\); for the other cases use \(.14\log_{10}m\ge2240>25v_0\) and \(.3\log_{10}m>25v_0\) for \(d\ge2\). All these bounds include the unchanged constants.

For the normalized codegrees the entered jumps are at most \(2B\,10^{2410}m^{-.18}\), and the variance proxy is at most \(8(J\lambda_{\rm path})B\) times that jump. Their exponent at tolerance \(1/4\) exceeds \(m^{.18}/10^{2420}\). For unit credit the entered bound is \(\bar b=10^{2410}m^{-.68}\), meeting the same drift and giving exponent at least \(m^{.68}/10^{7300}\) at \(\lambda_{\rm path}/32>10^{-2435}\). The still-active and potential test exponent is at least \(m/10^{9500}\), since \(\mu_{\rm path}^2\zeta'm/10^{185}\) already gives that. All repair, split and support exponents from Stock-fifty-two-path are bigger. These are the same stopped whole-run arguments, including the first failed round and the original conditional repair. None relies on survival conditioning.

The unchanged (W-D) requirement costs less than \(220v_0=15180\) decades; the density comparison \(100\lambda_-^{-2}N^{-.4}<c\) holds since \(6400>232.603+6041\). For the (RP) comparison with \(e=\gamma_D^2\tau_E^4\), \(\log_{10}(1/e)<2399\), so \(km^{-.4}\le e^2\) and \(e^4m\) beats the rounding union. All other inputs of its actual comparisons, including \(10^{14620}\), are smaller than (R). The F and live-set orders from Stock-fifty-two-path are also smaller. This completes the local assertion without replacing any exact count, parity, guest mask or ownership obligation. \(\square\)
\subsection{Telescope Actual Companion Spending at Height Sixteen}\label{src:Decaying-companions}
\noindent\emph{Archival source: }\nolinkurl{proof/Decaying-companions.md}\par\smallskip\noindent\emph{Telescope actual companion spending at height sixteen}\par\smallskip
Use the same real raw-color probes and order of operations as \hyperref[src:Companion-spending]{Companion-spending} and \hyperref[src:Witnessed-repairs]{Witnessed-repairs}. This proves upper counts on \textbf{accepted ordinary assignments} and the indicated companion input to the real-repair compensator. It does not prove the signed ordinary matching, geometry, backup availability, or A initialization.

Use \(U=10^{224}\), \(U^{16}\le N\le10^{8100}\), \(X=8.5\cdot10^{41}\), true auxiliary reciprocal \(Y\le10^{85}\), \(5.90\le x\le6\), \(w\ge3.18\), \(B<U^{3.34}\) and \(\zeta=10^4U^{-w}\). Keep the actual point and link caps, entered survival and unit bounds of \hyperref[src:Rare-physical-spending]{Rare-physical-spending}. The raw physical path color has \(p\le2.112\cdot10^{-83}\) on this paired stock. Assume the actual clock has \FitDisplay{\lambda N/B>N^{.29},\quad 2304\lambda B<1,\quad
 J\lambda<U^{.02},\quad d_j<\lambda/2,\quad
 d_j=8\lambda(2b_H+B^2b_L)/S_j .} The first three hold, for example, with the existing \(\lambda=U^{-7.9}\) and \(J=\lceil 2.62\log U/\lambda\rceil\). The last is a genuine entered-pair check of the caller.

\subsubsection*{1. The two stopped martingales}

Prelist the same nonnegative accepted test: at most \(N\) distinct physical tokens have an allowed assignment-type weight in \([0,1]\). Let \(c_f\le B\) be the sum of such weights in ordinary proposal \(f\), \(H_j=\sum_{f\ \rm active} w_f(j)c_f\) its active weight, and \(A_j\) the previously accepted amount. At each entered round the same true survival and one-token acceptance comparisons give \FitDisplay{\mathbf E_j(H_{j+1}-H_j)\le-\lambda H_j/2,\qquad
 \mathbf E_j(A_{j+1}-A_j)\le \lambda H_j .} Write \(M_H,M_A\) for the centered sums through an entered prefix. By nonnegativity of the remaining active weight, \FitDisplay{\lambda\sum_{j<k}H_j\le 2H_0+2M_H(k),\qquad
             A_k\le 2H_0+2M_H(k)+M_A(k).\quad\text{(1)}} Thus the bound uses total active-weight \textbf{decay}, not the cruder \(J\lambda\) times the greatest active weight in one round.

For a fixed allowed tolerance \(t\), impose an auxiliary stop on the \(H\)-test at the first entry with \(H_j>H_0+t\), not on the actual matching. Keep the entire entered round up to the first crossing. At a good entry put \(h_z=\sum_{f\ni z}w_f(j)c_f\). Then \(\sum_z h_z\le BH_j\) and \(h_z\le2B\) by the ordinary unit bound. Flipping a raw bit with affected token set \(g\) changes the next active weight by at most \(L_g=2\sum_{z\in g}h_z\): removal is by a touched token or its extra coin, and the next weight inflation is at most two. This bound also applies to the difference of conditional means under the same coupling. The entered bit-probability sum at a token is at most \(4\lambda\). It follows that \FitDisplay{\max L_g\le4B^2,\qquad \sum_g p_g L_g\le8\lambda BH_j,\qquad
 \sum_g p_gL_g^2\le32\lambda B^3 H_j.} This is exactly the Rare-physical-spending active-weight argument with \(H_j\) kept in its variance instead of replaced by \(2N\). Therefore the auxiliary martingale has variance at most \(32J\lambda B^3 (H_0+t)\) and jump \(4B^2\), even through an entered first failed round. On the event \(M_H\le t\) at every entered prefix the nonpositive drift rules out a crossing of \(H_0+t\).

For \(M_A\) use the separate actual accepted increments in \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} §§1--2, with conditional variance at most \(600J\lambda B^2N\), jump \(8B^2\), and auxiliary failure probability at most \(J\exp(-100\lambda N/B)\). The predicted increment remains that in (1); no mark that merely touched a token is called an accepted assignment. The two martingales need not be independent. On simultaneous success the upper bound in (1) is \(2H_0+3t\). Neither centering calculation conditions on that success.

\subsubsection*{2. Keep actual raw companions separate by their order}

At the receiving host use the raw support and across-guest link cap of Companion-spending. The unfiltered bound \(H_0/N\le8X^3\zeta\) is below \(2.4\cdot10^{-582}\). For the filtered tests retain \(h\) of the \textbf{actual distinct} other raw \(Q\)-indicators at the eligible fixed names (including the original permitted mate option and its exclusions). Do not invent an independent bit at a repeated address. From the raw mixed probe the candidate-anchor count is at most \(8p^h N/Y\); hence \(H_0/N\le32p^h X^3\zeta\). In particular it is below \(10^{-663}\) for \(h=1\) and below \(10^{-746}\) for \(h\ge2\). Required additional coefficients may be kept when in \([0,1]\).

Use centered tolerances \(t/N=10^{-580},10^{-650},10^{-702}\), respectively, in the unfiltered, one-companion, and at-least-two companion tests. In each case \(H_0<t\). For the smaller \(t\), the active centered Bernstein exponent (using \(8\max\{V,tD\}\) as denominator) is greater than \(N/10^{2956}\): \(64J\lambda B^3<U^{10.05}\) bounds its variance per unit \(t\). For the accepted test \(600J\lambda B^2<U^{6.713}\); the exponent is greater than \(N/10^{2910}\). Jump bounds are smaller requirements, and the auxiliary-truncation exponent \(100\lambda N/B\) pays the same polynomial union. These comparisons improve for larger tolerances and hold at every entered prefix. Thus there is one outcome with the following upper counts on accepted assignments: \FitDisplay{\begin{array}{c|c}
 \text{raw companion conditions used in the prelisted test}
                 &\text{accepted upper charge divided by }N\\ \hline
 0 &3.1\cdot10^{-580}\\
 1 &10^{-649}\\
 \ge2 &10^{-700}
 \end{array}\quad\text{(2)}} The opposite physical orientation retains the actual host-link cap. For a terminal lower test with \(k\) specified physical raw successes use \(h=k-1\) \emph{other} indicators on an originally successful candidate: the latter two lines of (2) fit the separate \(E_2\) and \(E_3,E_4\) of \hyperref[src:Relative-paired-entry]{Relative-paired-entry}. The unfiltered line uses raw total-loss slack, not order-four slack. All other earlier physical, slot, link and signed contributions keep their own allowances at the caller.

For an actual repair with variable earlier secondary anchor and fixed new image, the same raw support gives the compensator term \(48p^hXY\zeta N\) of Companion-spending. At \(h=1\) it is below \(10^{-662}N\), and at \(h\ge2\) it is below \(10^{-745}N\), using the true \(Y\) here without cancellation. Keep the distinct stopped real-repair charging proof and its weighted receiver bounds separately. This note shows exactly how much these actual companion tests can spend, not that the remaining raw budget was satisfied without its other charges. \(\square\)
\subsection{Degree-charged Atom Backup and Unit-credit Matching}\label{src:Degree-credit}
\noindent\emph{Archival source: }\nolinkurl{proof/Degree-credit.md}\par\smallskip\noindent\emph{Degree-charged atom backup and unit-credit matching}\par\smallskip
This replaces the \textbf{ordinary matching only} in \hyperref[src:Whole-credit]{Whole-credit} (WC), for S and P, including \hyperref[src:Mutable-Q]{Mutable-Q}. It uses the atom, incidence, collar and placement hypotheses of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} (CH) and \hyperref[src:Tree-messages]{Tree-messages} (TM), with the matching scales below. It does not prove exposure, geometric or later-stage bounds. In particular it is not a shortcut for the path or triangle matchings.

\subsubsection*{1. Actual tests and parameters}

It suffices here that \FitDisplay{U\ge10^{1100},\quad N\ge U^{900},\quad K=\lceil100U^{10}\rceil,\quad
 T=\xi N/\log N,\qquad 0<\xi\le U^{-155}.} Write \(b=U^{-5}\) as in \hyperref[src:Separate-shadow]{Separate-shadow}. The output tolerance \textbf{before} backup is now \(\nu=U^{-31}\) instead of the smaller tolerance of WC. Section 5 below proves the required \textbf{after}-backup bounds. Rank \(B=2K+2\le U^{10.01}\); no padding. Use \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} (PN)'s ordinary selection rule with \FitDisplay{\lambda=\beta=U^{-42},\qquad s=1-\lambda(1+\lambda),\qquad
 J=\lceil 32\log U/\lambda\rceil .} Thus \(J\le U^{43}\), \(J\lambda\le32\log U+1\), \(s^{-J}\le U^{33}\), \(s^{-B}\le2\). The lower-case \(\lambda\) here is unrelated to the terminal stock.

We do not invoke the generic PN parameter sufficient condition. In this call all matching tests sum at most \(2N\) distinct single-token observations in \([-1,1]\), with deterministic coefficients after the bulk data have been fixed. In \hyperref[src:Atoms]{Atoms} §7 use one test per guest and per host for uncovered atoms, one per host for physical incidence, and row or column sums of the marked slot values. The coefficient lists for (I), (J), (P3) and the subcolour counts of Mutable-Q are within this convention: a raw multiplier is not another matching outcome. As in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC), there are at most \(N^{140}\) tests. Each observed token-function and every token's degree are followed, fewer than \(N^{143}\) such sums; the number of individual assignments need not appear in this count.

\subsubsection*{2. Pair input and the two codegree families}

The actual initial pair cap is at most \FitDisplay{(U^{54}+4U^4 T)/N .\quad\text{(DC1)}} In AC's pair calculation all except the single-new-label contributions with unspecified atom already satisfy \(100(K+1)^4 U^{12}/N\). For a slot and a physical edge requiring just one new label the other endpoint is a specified anchor in that guest. There are at most \(T\) such attached atoms, since the anchor is a nonhub in the remaining guest. Within each, the position is determined by the attachment, \textbf{not} chosen in \(K\) ways. For two physical edges with one new label that label must be their common endpoint. The two specified anchors are linked by the atom; their pair occurs at most \(T\) times by \hyperref[src:Atoms]{Atoms} §4. In each link the common position is again determined. Each such event costs at most \(U^4/N\) by (TM). This proves (DC1), allowing both orientations. Pairs involving a specified atom are included in the first term.

Use CH §§2--3, including the designated endpoint restriction, with \FitDisplay{b_l=
 \begin{cases}
 U^{-147}(\log N)^{-1} N^{-(l-2)/8} &\text{ordinary},\\
 U^5N^{-1}N^{-(l-2)/8} &\text{restricted},
 \end{cases}
 \qquad \bar b=U^{-113}/\log N.} These are upper bounds on \(Y_L(j)=s^{(l-1)j}W_L(j)\); the active weights are \(w_e(0)s^{-(k_e-1)j}\) for actual ranks \(k_e\). The initial pair values are below \(b_2/4\) by (DC1) and (TM). For \(l\ge3\) use (W3) of WC for ordinary and \(U^{30l}N^{-1-(l-2)/4}\) for restricted. They are below \(b_l/4\): in the first comparison \(N^{3(l-2)/8}\) covers \(4U^{147+30l}\log N\), in the second \(N^{(l-2)/8}\) covers \(4U^{30l}\), using \(l\le3(l-2)\) and \(\log N\le N^{.001}\). In particular the actual active pair cap before the first failure is \(\bar b\).

\subsubsection*{3. Whole-run concentration}

Stop at the first failed round of the normalized bounds above, or active degree/credit deviations exceeding \(\lambda/8\). At an entered round keep the \textbf{whole round}, even if the process fails or some tracked token is lost during it. For each normalized codegree use the auxiliary \(Y_L^+\) of CH ignoring removal of its own specified tokens. Enter a round only while all its specified tokens are active and the process has not stopped. Follow the centered Doob differences from all the independent mark and extra-removal bits in that round, concatenated across rounds as in WC §3, with zeros after exiting. This is predictable at entry, and a prefix ending with all specified tokens active uses exactly the actual sums. If any are lost the true next codegree is zero. The same construction applies to one-token credit, ignoring removal of that token. We do not condition on ultimate survival.

\begin{itemize}
\tightlist
\item
  For codegrees divide throughout by \(b_l\). By CH §3, summed upward drift is at most \(2B^2(J\lambda)\bar b<1/8\). The largest jump is at most \(c=2BU^{33}N^{-1/8}\le U^{44}N^{-1/8}\); the predictive variance sum over the \textbf{whole} run is at most \(8(J\lambda)Bc\le U^{55}N^{-1/8}\). Indeed the sum of bit probabilities times their change bounds is at most \(8\lambda B\) per live round. At tolerance \(1/4\) the martingale Bernstein exponent exceeds \(N^{1/8}/U^{56}\ge N^{.06}\).
\item
  For unit credit and degrees use WC §3 with observable bound one. Total absolute drift is at most \(4B^2(J\lambda)\bar b\le U^{21}\bar b<\lambda/16\), largest jump at most \(2B\bar b\), and cumulative variance at most \(32B^2(J\lambda)\bar b\le U^{21}\bar b\). Thus at tolerance \(\lambda/16\ge U^{-43}\) the exponent is at least \(U^{-86}/(4U^{21}\bar b)>1000\log N\).
\end{itemize}

These conditional variance proxies follow from \(p_fc_f^2\) for each independent bit of probability \(p_f\) and change bound \(c_f\), including when exposed within a round. Union over all round ends: fewer than \(N^{10B+20}\) codegree tests with times since the token universe has size at most \(8N^2\) and a restriction names only a position and a label, and fewer than \(N^{144}\) unit-credit tests with times. The combined failure bound is below \(N^{-10}\) since \(N^{.06}\gg B\log N\) (indeed \(N^{.06}\ge U^{54}\), \(\log N\le N^{.001}\)). These successes prevent a first failure, including the degree condition needed for the removal coins.

\subsubsection*{4. Potential errors and endpoint spread}

The unchanged single-observation calculation of PN gives conditional potential drift at most \(12B(1+1)\lambda(\lambda+\lambda/8+\lambda)\) per active term. The whole drift over at most \(2N\) terms and \(J\) rounds is below \(\nu N/10\), since \(144B\lambda(32\log U+1)<\nu/10\). No product estimates are used. In each of PN's two exposures the Lipschitz bound is \(2(B^2+2B)\le U^{21}\) per bit because every changed outcome affects at most one term of a given test. The exposed probability sum is at most \(16(B+1)^2N\le U^{21}N\) by the support of at most \(2N\) vertices and the provisional matching argument there. Thus variance is at most \(U^{63}N\). At tolerance \(U^{-76}N\) the exponent is at least \(U^{-216}N\ge N^{.7}\); the same bound applies to the number of active support tokens. Conditional failure bounds here only concern entered rounds. Their sum is below \(N^{-10}\) over all tests and rounds.

The accumulated centered error is at most \(2JU^{-76}N\). The final active support count is at most \(2s^J N+JU^{-76}N\le3U^{-32}N\) by its conditional mean recursion. Converting each to the uncovered value costs at most two, leaving total error below \(\nu N\). Thus in particular at most \(\nu N\) atoms in any guest or attached to any given host are missed. For P apply \hyperref[src:Proposal-survival]{Proposal-survival} to our restricted hierarchy, using \(\Pi=U^6\), once the conditional backup bound below is included.

\subsubsection*{5. Charge backup by actual degree}

Give each \textbf{new} position of a missed atom charge one plus the number of its incident edges inside the atom or to its anchors. In an atom the total is at most \(4K\) by the tree count, and per position at most \(K+2\). Take the previous backup law of (TM), conditional on no collision and avoiding every host whose preceding new-position charge is already at least \(U^{-6}N\). The charge at any host is therefore at most \(2U^{-6}N\), including the last jump, since the injection places at most one position of the atom at that host.

Prior to an insertion there are at most \(2\nu N^2\) missed atoms altogether, hence at most \(8K\nu U^6 N\) capped hosts and \(4K\nu N^2\) spent backup edges. There are at most \(K\nu N\) used backup slots in this guest. Each host sees at most \((\nu+2U^{-6})N\) spent backup incidences: the first term counts atoms attached at that host, the other is covered by the charge. By the one- and two-position bounds of (TM), the chance of any prohibited event before conditioning is at most \FitDisplay{8K^2\nu U^{10}+K^2\nu U^4+
      2(\nu+2U^{-6})U^4+8K^2\nu U^8<1/2 .} These terms correspond to capped hosts, occupied slots, the at most two attachments, and internal edges (both orders). All nonbackup colors are disjoint from these choices. Thus each repair exists with conditional one-position cost at most \(2U^4/N\).

The matching errors, row changes \(K\nu N\), column changes at most \(2U^{-6}N\) and per-host edge changes at most \((\nu+2U^{-6})N\) fit the existing \(10bN\) combined allowance of Separate-shadow and Mutable-Q, including the extra subcolour test. For the latter note replace the backup term in its final raw-deletion calculation by \((\nu+2U^{-6})N\), leaving it below \(a_A N/100\) under the same (Q+) spending hypothesis. This restores the original terminal interfaces without invoking the old, smaller matching tolerance or the old square-root saturation rule. \(\square\)
\subsection{Trimming and Parity with Delayed Exclusions}\label{src:Delayed-masks}
\noindent\emph{Archival source: }\nolinkurl{proof/Delayed-masks.md}\par\smallskip\noindent\emph{Trimming and parity with delayed exclusions}\par\smallskip
Use this supplement with \hyperref[src:Restricted-AB]{Restricted-AB} and \hyperref[src:Tuned-AB]{Tuned-AB} when some exclusions are chosen \textbf{after} the protected arrays or the provisional skeleton. It does not require the forbidden sets to be independent of any of the exposed tags.

Write \(R_*\) for an upper bound on all exceptional row and column counts, with \(R_*\le N^{.01}\). We use \(N/\log N\ge U^{10^7}R_*^{100}\), \(U\ge10^{10000}\) and (TA-size). For convenience assume \(a,\delta_-,p_-,\Gamma,b_*\ge U^{-20}\), as in the joined applications. Here \(a\) means the path tolerance, and \(b_*\) is the path floor of (TA-size). For skeleton multiplicities and erasures in this variant use \hyperref[src:Delayed-skeleton]{Delayed-skeleton}. A trial drawn independently but left unexposed until later can equivalently be sampled before the raw colours. The following are required inputs:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The raw \(Q\), its immutable half, and raw \(Z_i\) are sampled as in \hyperref[src:Path-AB]{Path-AB}; the original slot bits are mutually independent and independent of these raw physical colours. The actual forbidden sets in the raw slots omit at most \(R_*\) per row and column. All surviving protected slots are physically unused. All decisions about exclusions, nonterminal positions and endpoint images precede the trimming coins.
\item
  The withheld parity leaves, their guest identities and \textbf{provisional} parent images are fixed before the raw draws. The images need not be distinct, but their total multiplicity at one host is at most \(R_*\). At most \(2R_*\) of the leaves subsequently change parent image. The final multiplicity is also bounded by \(R_*\) or by \(3R_*\); in the latter case use \(3R_*\) in the parity proof. The immutable half of \(Q\) remains present apart from at most \(R_*\) deletions at each site.
\item
  The initial masked tests, including the two raw (P3) estimates for all required indices, and the \(4aN\) physical replacement bound still hold. Keep the previous conditional spread guarantee used for test 5.
\end{enumerate}

\subsubsection*{1. An independent comparison array}

Take independent uniform orderings of the successes in each raw row \(Z_i\). First use the initial \(u_iN\) successes in these orderings, without exclusions, as a comparison row. For a row too small use an independent uniform subset of this size from the full host as comparison, but charge this outcome as failure. On the original, unconditioned probability space these comparison rows are independent uniform subsets of the host and independent of \(Q\). No conditioning on favourable placements is made for this assertion.

For the actual output take the first \(u_iN\) successes \textbf{outside the final forbidden set}. The raw size tests of Path-AB and \(R_*\ll aN\) give surplus between \(aN/2\) and \(2aN\). Thus at most \(R_*\) comparison successes per row are removed and at most \(R_*\) are added. At any column, at most \(R_*\) are removed. Given the raw data and the exclusions before the orderings, additions in one column are independent over rows. In each row every allowed success is symmetric, and there are at least \(\delta_-N\) of them, so the addition probability is at most \(R_*/(\delta_-N)\). Consequently each column has at most \(2R_*/\delta_-+N^{.9}\) additions simultaneously, except with probability at most \(2N\exp(-N^{.8}/2)\) by Hoeffding. This is a conditional failure estimate, not a statement of uniformity of the final columns.

Apply the original raw-degree and product tests 1 and 2 to the comparison array, with its exact full-universe symmetry. To pass to the actual arrays, a common-neighbour count with at most \(D\) masks changes by at most \(2DR_*\); a guest-pattern count with at most \(2D\) specified labels changes by at most \(2D(R_*+2R_*/\delta_-+N^{.9})\). Both extra errors are at most \(10(D+1)N^{.9}<\Gamma b_*N/100\) by the stated size requirements. All original physical replacements stand.

The actual row output is uniform on the allowed successes \textbf{conditional on all the pre-trimming data}. Hence test 4, which only bounds deletion of initially qualifying rows, keeps the full Tuned-AB proof: first charge at most \(2R_*\) rows for forbidden entries and then conditional deletion probabilities at most \(4a/\delta_-\) per surviving qualified row. The bound \(10aN/\delta_-\) on changes per column from the raw rows also stands. Test 3 is applied only to a surviving, hence allowed label; test 5 has no trimming requirement. This proves the same test entrance without treating the actual permitted universe as deterministic at raw sampling.

\subsubsection*{2. Witnesses for real parity leaves}

Run the first two concentration tests of Path-AB §4 using the \textbf{provisional} parent images. At a fixed target \(y\) put aside occurrences with provisional image \(y\); this costs at most \(R_*\). Immutable incidences to the other images have independent colours at different physical pairs, and each image has weight at most \(R_*\). Their mean is at least \(.47pN\). Thus the same bounds give at least \(pN/4\) provisional leaves with immutable edges and at least \(\delta pN/8\) with both an immutable edge and an appropriate raw slot at \(y\). Here \(\delta\) is the actual rounded fraction, and the second bound uses at most two withheld leaves per guest. These two unconditioned bounds hold for all \(y\) together with the rest of the construction; neither uses the eventual images.

Now discard all leaves whose parent moved and all remaining leaves whose provisional edge was deleted, losing at most \(2R_*+R_*^2\) incidences for this \(y\). Filtering by the final trimmed masks costs at most \(20aN/\delta_-\) more. This leaves at least \(\delta pN/10\) as before, since \(a\le\beta^4\delta_-/10^9,\ \beta=p_-\delta_-/100\) and the other losses are negligible by the displayed power bounds. The same ordinary parity and orientation argument then uses \textbf{actual} parents with the final multiplicity cap. The extra failure probabilities here fit the former slack: compare \(2N\exp[-pN/(100R_*)]\), \(2N\exp[-\delta pN/100]\) and the ordering failure above with \(.01\), using \(p,\delta\ge U^{-20}\). All these arguments use simultaneous success, not a new exposure of protected colours after conditioning on the placements. \(\square\)
\subsection{Delayed Skeleton and Fixed-predecessor Smoothing}\label{src:Delayed-skeleton}
\noindent\emph{Archival source: }\nolinkurl{proof/Delayed-skeleton.md}\par\smallskip\noindent\emph{Delayed skeleton and fixed-predecessor smoothing}\par\smallskip
Use \hyperref[src:Realized-layers]{Realized-layers} (RL), in particular (L0) and its \(U,W,R,R_*,D,M\), and the substitutions of \hyperref[src:Common-inversion]{Common-inversion} §1 \textbf{without} its \(H,R\), (I) or the old radius proof. This replaces the order of the matching, color and nonhub skeleton steps in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC) and \hyperref[src:Separate-shadow]{Separate-shadow} (SS). It is for the atom proof in S and P, not for the separate terminal in \hyperref[src:Joint-pins]{Joint-pins} (JP) §§5--6. Use \hyperref[src:Delayed-masks]{Delayed-masks} for the other public tests and path masks. All references to a direct tag below use \(D(r,y)\), distinct from the numerical cap \(D\).

\subsubsection*{1. Public data first}

Freeze \hyperref[src:Paired-exits]{Paired-exits}, structural separators and anchor order, the sorted hub assignment and exception sets, and the S leaf or P crop choices before any trials. The hubs play their mutual skeleton edges now. The images of all \textbf{nonhub} old skeleton marks (including any such parity parents) are still unknown. The kernel laws, normal demand functions, structural masses and exceptional-guest restrictions depend only on public structural data and the hub placement. In particular use the ordinary-square correction in \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE) §1, not a correction conditioned on the eventual skeleton. Its prescribed bounded fallback for an exceptional primary at a forbidden old host is tested for every label and treated as an exceptional-primary charge. Full-domain skeleton sampling uses the original \(O_0\) marginal, bounded by 2 even in an exceptional guest.

Use the usual raw protection arrays and run RL for the pin matching and preliminary colors, ignoring nonhub skeleton images. Initially use only public exclusions, including occupied hub slots, hub--hub edges, loops, exceptional restrictions, and distances at most eight in the hub-incidence graph wherever separation is needed. Preserve the original distinction between a pin (permissible slot and unused physical edge) and a physical tag (physical admissibility). Sample protections for every pin resource, even if not available for tags. The upper load checks use the unrestricted positive majorants, hence do not need losses to a nonhub skeleton. As in AC the exceptional restriction affects permitted entries by at most \(100U^4D^3/N\); keep the correction in the actual means. Use preliminary vacancies from these preliminary intensities when allocating colors, and \textbf{do not recolor} after any of the deletions below.

After RL let near mean equal or related by \(\mathcal Q^*\), and far mean otherwise. All forbidden-neighborhood estimates here use the realized relation directly, not its transitive closure. Retain all the one-variable estimates of \hyperref[src:Tree-messages]{Tree-messages} (TM), including every possible label tuple in (8). Include the single-coordinate tests \FitDisplay{\frac1N\sum_r O_0(r)D(r,y)=1\pm 2U^{-80}} for each required full-domain marginal and each \(y\), using \textbf{preliminary} tags. The deterministic omissions here cost at most \(U R/N\) times an absolute constant. Include guest-coordinate averages with the predetermined grouped coefficients of §4 and slots only. These all fit RL: group at a given guest when the remaining factors agree, giving at most two distinct slot factors in §4, and at most six mutually separated fixed names in (8). All extra raw products are subject to the stated intensity-bit rule. This does not use any moments conditional on the final relation.

\subsubsection*{2. Independent proposals and sparse repair}

Generate independent proposals for all nonhub skeleton marks, each with probabilities \(O_0(r)/N\), independently of all preliminary trials. They may equivalently be generated first and left unread. Process the marks in fixed order, accepting the proposal if permitted, otherwise drawing afresh from its law conditioned on eligibility. Keep host labels distinct within the guest. Require each image far from the guest and every other nonhub image in that guest. Prohibit a host that co-occurred with any previous skeleton label of this guest, including a hub label, in an earlier skeleton. This enforces edge-disjointness. One may in addition forbid closing any incidence cycle of length at most eight, require guests using a host for a nonhub mark mutually far, and enforce JP §3's two exceptions (at most one exceptional guest for nonhub use of a given host, at most one nonhub use in \(Z\) per guest). Impose these as well. No color, pin or protection condition is used in this placement.

Stop on reaching \(M\) nonhub assignments at a host, counting the last assignment. Before stopping, at most \(R\) labels are forbidden per step. For example, distance tests use at most \((D+1)(W+1)\) partners for the guest and its prior images, and at most \((W+1)D\) more via the other guests. Short cycles and co-occurrences exclude at most \((2M+1)^8\) additional names using the skeleton-incidence graph of maximum degree \(2M\), and exceptions use at most \(2D^5+2D^4D\). In reverse each fixed host is forbidden at at most \(R\) steps: use its at most \(W\) near guests or near prior images of multiplicity at most \(2M\), guests near those already represented there, or guests in the final radius-eight incidence ball, multiplying guest counts by \(D\). For the exceptional rules one has at most \(2D^4\) exceptional guests and at most \(2M|Z|\) guests ever visiting \(Z\), where \(|Z|\le2D^5\). No deterministic quota exclusions are imposed before the stop.

There are at most \(2DN\) steps. Conditional point probabilities are at most \(4/N\). The exponential moment at 1 gives probability at most \(N\exp(-M/2)\) for a hit and the same upper bound for any baseline host multiplicity exceeding \(2M\). The conditional chance of rejecting the first proposal is at most \(2R/N\) per step. The corresponding compensator is at most \(4DR\); the same moment bound gives at most \(\exp(-R^2/2)\) for more than \(R^2\) changed proposals through stopping. These bounds hold with the preliminary trials frozen, but without conditioning on later tests of the baseline proposals.

By Paired-exits the sum of \(K\deg(v)\) over old nonhub marks is at most \(\eta N\) per guest, each increment at most \(KT\). The conditional mean sum at a fixed host is at most \(8\eta N\); AC's stopped inequality at tolerance \(\omega N\) puts the charge below \(100\eta N\) simultaneously. As in SS the new-anchor, meeting and pin-link classes are separate. Nothing about the colors or protections at a chosen old image was assumed in this charge bound.

\subsubsection*{3. Delete, never refill}

Zero slot tags at occupied skeleton slots and near pairs. Zero physical tags at played skeleton edges and near pairs. In S this includes zeroing terminal colors there, retaining the underlying raw bits for the original tests. Thus \(R^0\) and the terminal masks, not the entire underlying arrays, are protected for the final remainder. In P keep the raw graph as prescribed, charging skeleton edges and any separate mutable payments by the path estimates; a bare conflict in \(\mathcal Q^*\) need not remove a raw edge. Delete each preliminary pin choice whose slot is now forbidden or whose edge was used in the skeleton. Neither freed partner is made newly available to colors. All remaining choices of each hub, \textbf{including surplus}, continue to bar their two resources until final subtraction. Only now inject the actual free pins independently at the different hubs. In particular no occupied slot or skeleton edge can be picked later, and pin placements are far from their guest. Any additional deterministic geometry requirements on an ordinary position are taken as restrictions of its law, as in TM.

The new lost slot and edge incidences number below \(R\) at each name, by \(W\), the multiplicity \(2M\) and skeleton size \(D\). At most \(2R\) candidate pin entries per hub, \(2DR\) per guest and \(4DR\) at any one endpoint are affected: as source there are at most \(D\) hubs; as target use the lost slots and physical pairs with at most \(2D\) incident choices each. This also controls the loss in \(W_h\) before injection since \(w_h\ge 2N/D\). Consequently normalized pin counts and the absolute-majorant replacements of EE §2 persist. More explicitly, for a centered variable sum with at most 20 fixed names, each spoke loses at most \(R\) partner incidences, or \(4DR\) for candidate entries, with at most \(4M\) terms per variable name. Each term costs at most \(U^{40}D/N\). Even with the original sparse exceptional omissions, these changes are bounded by \(U^{100}R^5/N<U^{-80}\) by (L0). This estimate is for the \textbf{averaged} factors; use the actual surviving values of any fixed factors, not their means. Additional exclusions of \((K+10)R\) labels at a local variable step are charged as in TM §1. Thus the local tests still have the required tolerance \(U^{-60}\).

The fresh trials for pin injections, new anchors and atom laws use the realized relation. At (A) the earlier direct predecessors and guest are pairwise far: two predecessors require a meeting adjacent to an old end, and the opposite one is another old image or a new anchor avoiding the old images. A free pin is in a one-old component and needs only to be far from its own guest at this step. Apply SS §3's small-neighborhood estimate to the realized neighborhoods, now determined before these fresh trials. For the skeleton part deterministic multiplicity bounds the count by \(2M(W+1)\) even for a posteriori neighborhoods. The entropy bound for larger adaptive sets is unchanged. All geometric and sparse contributions fit the original incidences with \(R_*\) as the cap and TM's (Q+) with \(R_*\); this uses no long-radius ball in the hub graph.

\subsubsection*{4. Smoothing the old labels in the guest average}

It remains to justify the last average in SS §2 (3) and EE §5, since products at different actual old labels do \textbf{not} form a public centered list. Use SS's stopped upper extension by nonnegativity and its replacements at a nonskeleton predecessor first. These use ordinary centered lists for every possible earlier tuple. For the lower estimate use SS §3's loss accounting before the last average. The remaining full structural sums have the form \FitDisplay{\frac{1}{N^2}\sum_i\sum_{c\in i}
      b_c O_{0,i}(y) U_i(y) W_i^\circ
          \prod_{v\in J_c} D(r_v,y),\qquad
    W_i^\circ=1\ \text{or}\ G_i(z),\quad z\text{ far from }y.\quad\text{(DS)}} Here \(U_i\) is the shadow tag, \(G_i\) the normal tag, \(r_v\) the actual label of an old nonhub occurrence, and \(J_c\) lists at most two \textbf{distinct occurrences} in this guest. The coefficient \(O_{0,i}\) is the prescribed anchor marginal (with restriction where applicable), not the full-domain proposal law of the old labels. The structural masses in each class sum to at most \(10N\) per guest, chosen before tags; split the same bounded list of classes as in SS. Any exceptional or forbidden terms removed only on account of realized geometry are paid separately there, not built into these weights.

First restore the preliminary tags. Slot changes affect at most \(2R\) guests at fixed \(y,z\), and at most \(2MR\) old occurrences have a changed direct tag at \(y\), by actual multiplicity. Then replace every actual old label by its baseline proposal; at most \(R^2\) occurrences change. Charging a whole guest for each incidence still costs less than \(U^{30}R^3/N\) in (DS).

Now condition only on the preliminary trials. Guest contributions under the independent proposals have absolute value at most \(U^{10}/N\); by Hoeffding all required sums differ from these conditional means by at most \(U^{-60}\), with individual failure below \(N^{-300}\) by (L0). Within a product the proposal variables are independent even though the proposed \textbf{values} can agree. Each direct factor has conditional mean \(1\pm 2U^{-80}\) by §1. Replacing these factors by one costs at most \(1000 U^2 U^{-80}\) in the sum. The remaining centered list in variable \(i\) has at most the slots with fixed names \(y,z\), with coefficients aggregated before exposure. RL applies directly, incurring at most \(U^{-80}\) plus the deterministic sparse omissions of §3. Thus (DS) reduces to the ideal mass within \(\omega\), for both the upper charge and the two-sided primary estimate. No conditional independence of accepted images and deleted colors is asserted.

All additional probability estimates use union bounds on the original space, never conditioning the preliminary law on a later successful test or treating \(\mathcal Q^*\) as fixed before the mergers. The original SS host and pressure bounds, TM estimates and matching inputs therefore persist with realized layers, subject to the separate public-mask checks. \(\square\)
\subsection{Denser Primary Masks on Regular Blocks}\label{src:Dense-masks}
\noindent\emph{Archival source: }\nolinkurl{proof/Dense-masks.md}\par\smallskip\noindent\emph{Denser primary masks on regular blocks}\par\smallskip
This replaces the \textbf{regular-block} calculation of \hyperref[src:Fallback-masks]{Fallback-masks} (FM), without changing the conclusion, except for new parameters. At \(n\ge10^{1800}\) take \FitDisplay{\begin{array}{llll}
 \eta=10^{-4},&\delta=5\cdot10^{-8},&\beta=10^{-20},&\gamma=10^{-45},\\
 \rho=10^{-16},&\theta_h=10^{-17},&C_g=10^{13},&K=500,\\
 \alpha=5\cdot10^{-6},& e=3\cdot10^{-14},&\lambda=1.5\cdot10^{-16},&z_m=\rho^8.
\end{array}} In FM's setting the width is \(10^{-9}n\), with fewer than \(1.41\cdot10^{-9}n\) exceptions. Within each block all internal edges are paid and the residual host and guest degrees are within \(\delta t\) of the actual mean size \(t\), with a \(\lfloor .65t\rfloor\)-regular spanning subgraph. The proof adapts the two routes separately: only the primary mask needs enough room to pay the deterministic and random balancing errors; the sparse fallback mask costs very little in the terminal intersection bound.

\subsubsection*{1. Groups and masks}

Use FM §1 with \(A_0=10^{-10}n\). There are at most \((2\cdot10^9+1)70\) classes; the short groups plus the original \(<10^{388}\) pruning fit the exception budget. Indeed \(L=100(4/\theta_h)^3>10^{54}\) suffices for the same union bound with \(10^{215}\) buckets. The quota and spread bounds use \(4\theta_h n+b<\rho n/2,\ 4\theta_h n+T+4t/C_g<.01 A_0\). The mean and weight estimates hold with \(4/C_g=4000\rho\), \(1000/b<\rho\), sampler scale \(\alpha\) and \(j=0,\dots,44\) since \(2^{44}>C_g\). In particular use the same balanced pool permutations, giving FM (1) and sample weight at most \(2\alpha qt\) per pool.

In diffuse blocks take primary probability \(\sigma=.032\), fallback \(\sigma'=.001\), independent as in FM. Keep concentrated masks full, there \(\sigma=\sigma'=1\). Require FM §2's primary and fallback tests with their respective densities, with the mixed two-label bound \(2\sigma\sigma'qt\) in place of \(2\sigma^2qt\). The corresponding mixed mean is at most \(1.1\sigma\sigma'qt\). In diffuse blocks require the intersection of each \(k\) distinct union masks to have size at most \(2b(.033)^k\), now through \FitDisplay{k_*=\lceil 4\log(1000\log n/e^2)\rceil .} Indeed the union density lies between .032 and .033, and \FitDisplay{z_m^2b\ge 10^{-256} n^{.9},\qquad
 b(.032)^{k_*}\ge .032 b(e^2/(1000\log n))^{14}\ge n^{.58}.} For the last inequality use \(e^2\ge n^{-28/1800}\), \(1000\log n\le n^{.005}\). Thus Chernoff beats \(b^{k_*+1}\); all the single, terminal and simultaneous all-cuts bounds follow as before (\(\sigma e/2>z_m\)).

\subsubsection*{2. Charge caps and prefix safety}

Use the four ledgers of FM §2, but sample primary thresholds \((100,100,.01)\) and bad primary thresholds \((50,50,50)\), keeping both fallback rows unchanged. Choose primary for sample if at least \(.95\sigma q\) hosts remain, for bad if at least \(.79\sigma q\) remain, otherwise fallback. The primary saturated proportions are at most \FitDisplay{3.02/100+2\alpha/.01=.0312,\qquad 7.03/50=.1406.} Under the base exclusions \(\lambda q\), a fallback therefore requires hitting the corresponding final prefix saturated set in at least \(.049\sigma q\) or \(.209\sigma q\) places, respectively. The simultaneous all-cuts test implies fewer than \(z_m q/(.01\sigma)<10^{-120}q\) such guests, per pool and role. As before, fallback thresholds cost fewer than \(10^{-110}q\) labels and leave at least \(.99\sigma'q\) choices. The argument holds through an attempted first failure. The final sample load is still at most \(.011t\); bad load is at most \((60/C_g+4\rho)t\). The sample and bad charges for both degree and child coordinates, including the last crossings of both routes, are at most 113 and 63 in their respective units.

Use the same adjusted targets, random regime and stop as FM §3. The primary minimum among subsequent deterministic placements gives actual load at most \FitDisplay{(1/(.99\sigma)+4)\mu_j+2\rho t\le 36\mu_j+2\rho t.} Hence the later good charges including any first crossing of a random stop are at most \(36\cdot8.1+2(2^{45}-1)(5e+2\rho)<303\). Adding \(113+63+10+1\) gives less than \(K\). With \(T/b\le4.01\cdot10^{-25}\) both FM bounds \FitDisplay{22(T/b)(1+K+14000+2001K),\qquad
 22(T/b)(2K+2+32000K+K^2)} are below \(1.44\cdot10^{-16}<\lambda\). These justify base exclusions and the fixed-host weight estimate throughout the prefix induction. Also \(11KT<10^{-10}b\).

\subsubsection*{3. Expansion, balancing and internal payment}

For sample expansion the small-set probability bound is still \(23000h/b\) since both denominators are at least \(.99\cdot.001q\). For \(10^{-6}b<h\le b/2\), the predictable total at the tested set from primary sample placements is at most \FitDisplay{\frac{1.001\alpha t}{.95\sigma b}
      (\sigma h^2+z_m b^2)<.53\alpha th.} Here \((\alpha+2\rho)/21+2\rho<1.0001\alpha/21\). The fallback contribution is at most \(2\alpha t\,10^{-120}b<.01\alpha th\) as in FM. Thus use \(.54\) in the large-set chord bound: \(.54(\exp(.2)-1)-.16<-.04\) and \(.08\alpha/(2\rho)>10\). This retains expansion \(.2\alpha th\).

For deterministic subtypes apply \hyperref[src:Weighted-reach]{Weighted-reach} §2 with \(r_0=5\cdot10^{-17}\): \FitDisplay{r_0<\sigma e/15,\quad \lambda<\sigma e/6,\quad
 2z_m/(\sigma r_0)<e,\quad 2\lambda/\sigma\le .313e .} The monotonicity loss is at most \((1.01+.313+1)et+2\rho t+2\rho t/q<2.4et\). The lower and upper errors are respectively \(5et\) and \((10e/\sigma+2\rho)t<320et\), with \(120et\) still covering an omitted adjustment. For the tiny random regime, FM §3's displayed predictable-error bound is \(<.6et\), using \(z_m+4.04\rho^4<10^{-62}\) and \(1.02\cdot3.2\lambda/(\sigma-2\lambda)<.52e\). The two-label bound for either mask combined becomes \FitDisplay{1.02\cdot2\sigma(\sigma+\sigma')t/(.95\sigma)<.071t.} The same \(et\) chord error therefore prevents a first stop and gives both the \(2et\) error and absence of exceptional tips in this regime.

The total host error in units \(t\), including the tiny class and width, is bounded by \FitDisplay{90\cdot440e + 70/C_g+2\cdot10^{-9}+2\cdot10^{-10}
            +10^6\rho+100\rho<\delta/10.} The guest estimates and internal costs fit as \(2T+2b<10^{-19}t\). For the deterministic intersection proof take \(k=\lceil4\log(1/\tau)\rceil\le k_*\); \(k\tau<.05\) since \(\tau\le2\rho\). Applying \hyperref[src:Variable-linear]{Variable-linear} §4 to the union masks gives at most \FitDisplay{2b(22\cdot.033)^k\le 2b\tau<\tau t} exceptional tips per tail since \(.726^4<\exp(-1)\). Owner expansion and ordinary Hall payment are unchanged (\(.049t\) per guest-cell and at least \(.90t\) ordinary mass per host). The concentrated diagonal payments retain their spare \(b\), and the nonsampled reserve is unchanged. For the sampled reserve take \(z=12\delta\) again: \(.35z\ge4\delta\) and \(.65z<2(.2\alpha)/3-2\delta\). This gives all claimed internal payments and residual demands. \(\square\)
\subsection{Charge Paid Direct Addresses in Chronological Order}\label{src:Direct-addresses}
\noindent\emph{Archival source: }\nolinkurl{proof/Direct-addresses.md}\par\smallskip\noindent\emph{Charge paid direct addresses in chronological order}\par\smallskip
This is a signed-pressure supplement to \hyperref[src:Low-child]{Low-child} (LC) and \hyperref[src:Height-15]{Height-15} (H15), \textbf{not} an estimate for a set chosen after unrestricted random placement. It uses the entered, cumulative-load and earlier-exposure conventions of \hyperref[src:Separate-shadow]{Separate-shadow} (SS), \hyperref[src:Matched-spokes]{Matched-spokes} (MS), \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS) and \hyperref[src:Height-13]{Height-13}. Work on P with \FitDisplay{U=10^{224},\quad U^{12.30}\le N\le10^{8100},\qquad
 x=4.60,\quad T=U^{-x}N/v,\quad v=\log N<U^{.020},
 \quad\eta=U^{-2.66},\quad\zeta=10^4\eta,} \FitDisplay{X=8.5\cdot10^{41},\quad Y=10^{85},\quad
 S\ge10^{-39},\quad q_0=3N/T,\quad V\le U^{7.30}v .} Write \(U_i,G_i\) for preliminary normalized shadow and ordinary slots, and \(D_b(t)\) for the normalized direct physical subcolor at \(\{b,t\}\), including its dummy draws. Actual eligibility only removes positive terms. The order is all old placements and free pins, then the new anchors \textbf{one whole guest at a time}, in the usual legal order within each. Marks and conditional offers are not changed. No linked-pair saturation is imposed. All omissions involving initial bans, erased colors, prespecified balls, later secondary factors and comparison-only exceptions retain their \textbf{own} charges. The estimates here concern already played direct edges and earlier new guest occupancy.

\subsubsection*{1. Inputs and short lists}

Retain the actual unweighted link stop \(2\zeta N\) per host including a crossing, at most \(5\eta N\) link and occurrence charges per guest, and the two-direct meeting structure of \hyperref[src:Short-bridges]{Short-bridges}. At old nonhub, free-pin and new sites the individual link and first-neighbor charges are at most \(3T\); there are no new links incident at true hubs. Keep the true laws and preliminary tests on separated labels. In particular require \FitDisplay{\sum_t U_i(t)U_j(t)D_r(t)D_y(t)\le10N,\qquad
 \sum_t U_i(t)D_r(t)D_y(t)D_z(t)\le10N\quad\text{(1)}} and subsets, for distinct nonhub probe centers of the indicated guests, with the two guests separated and with disjoint hubs on the first test. These are upper lists with the paired-address guards; no independence at a repeated physical or slot address is used. For a fixed guest the number of other guests failing this separation or having a hub at either prescribed center is at most \(U^{9.60}\); include the guest itself and every guest sharing a hub. Here \(q_0 V_b\) is sufficient for the latter, \(V_b\le U^{4.85}N^{.003}\); deterministic smaller base guards and the centers fit too. For this purpose only the supplementary full color--color threshold of \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} with degree \(\le U^{1.88} N^{.0003}\) is needed after the pilot. We only use the first test on this complement. Retain the raw MS upper intersections up to three distinct direct centers. All estimates allow the standard prelisted deterministic upper classes and stop through a first failure.

We use two consequences of the link tests.

\begin{itemize}
\tightlist
\item
  The actual incidence of direct edges \textbf{entering a two-direct meeting}, counted at either endpoint of a played edge, is at most \(U^{-4.3}N\) per host. The same bound holds for the earlier-endpoint count of prospective links into such meetings, including before the latter plays. Also, for each of the fixed excluded guest groups above, all its direct incidences at a host are at most \(U^{-4.3}N\). Indeed the weights are fixed structural upper lists, with totals at most \(10q_0\) per guest for the former and \(5\eta N\) per included guest for the latter. Use the \(4/N\) old law, the new \(3XY^2/N\) ceiling, and the free-pin unary upper at fixed hosts. For the last, use the prelisted nonnegative incoming weights on each of these lists with the appropriate scaling: divide the entire meeting list by \(10q_0/N\), the other by \(5\eta\); on the latter list the estimate on the restricted guest group has additive error at most \(U^{-2}N\) \textbf{before multiplying back}. The ideal terms, in units of counts, are at most \(100q_0\) or \(100\eta U^{9.60}\). The other compensators are at most \(100XY^2(q_0+\eta U^{9.60})\). Injections hit a fixed label at most once per hub. Jumps at actual scale are at most \(10T\); the positive chord at these thresholds has exponent greater than \(10^6v\). These bounds apply also if a deterministic class is enlarged to its original pre-cropping majorant.
\item
  For a host \(u\) and another host \(r\) outside both \(Q_0,Q_1\) at \(u\), the actual earlier-endpoint link count at \(u\), weighting each guest \(j\) by \(U_j(r)\), is at most \(10^5\zeta N\). Use SS (2) and \hyperref[src:Optional-slot]{Optional-slot} §1 with the extra \textbf{shadow} slot, prelisting the deterministic link weights divided by \(5\eta\). For old positions the \(4/N\) law and \(\sum_j U_j(r)\le3N\) suffice, and for pins use the prelisted mixed upper with this slot. For new positions use the same nonnegative conditional comparison before the centered hit, including the upper with three direct tags at a meeting. Normalized preliminary upper sums below \(10^3N\) per class suffice. In this argument apply the rescaling only to the public and grouped upper, not to the individual jump in the final actual hit: the latter is \(\le10TX\) with compensator at most \(10^4\eta N\) per class. The exponent again exceeds \(10^6v\). A removed slot can be restored for this upper only. For the old redraw and grouped comparisons with these lists an error below one at normalized scale suffices.
\end{itemize}

Here and below these public versions are required before their respective trials. No auxiliary stop, including the weighted link count, is assumed in the proof of the original unweighted link cap.

\subsubsection*{2. A used edge against an unexposed guest}

Let \(A_r^{<i}\) be the partners of \(r\) actually used by direct links \textbf{in earlier guests} before starting guest \(i\). For \(r\) not a hub label of \(i\) and an optional distinct \(y\) also not a hub label of \(i\), \FitDisplay{\sum_{t\in A_r^{<i}}U_i(t)D_y(t)^\epsilon
                   \le10^8\zeta N,\qquad \epsilon=0,1.\quad\text{(2)}} For (2), omit two-direct meetings and the fixed excluded guests at cost at most \(2XYU^{-4.3}N\) by §1. If \(r\) is earlier, each remaining contemplated choice of \(t\) in guest \(j\) has point law at most \(3U_j(t)D_r(t)/N\) by SS (1). Thus (1) here prices the conditional increment by at most 30. There are at most \(2\zeta N\) such choices. If \(t\) is earlier, the point law at \(r\) costs \(3U_j(r)D_r(t)/N\). For each \(t\) use the second bullet in §1; then sum by (1) with just \(U_i(t)D_r(t)D_y(t)^\epsilon\). This costs at most \(3\cdot10^6\zeta N\). Inside the two close relations use instead the unweighted link count and all point maxima: the extra normalized expense is at most \(6X^2Y^2\zeta (|Q_0(r)|+|Q_1(r)|+1)/N<\zeta\), using a combined fraction below \(U^{-3}\). At actual jumps \(\le XY\) these compensators imply (2) by the positive chord. The full conditional law was bounded \textbf{before} sampling the later end. All comparisons with selected neighborhoods are pathwise consequences of the simultaneous preliminary or stopped estimates.

For earlier new guest occupancies \(B_i\) within guest \(i\) use the following cruder bound for any one or two distinct fixed centers \(r,y\): \FitDisplay{\sum_{t\in B_i} U_i(t)D_r(t)D_y(t)^\epsilon
                        \le 10^4 X^2\eta N .\quad\text{(3)}} Indeed two-direct trials cost at most \(4q_0XY^2\). At most \(6T\) choices have an earlier direct neighbor equal to one of the centers, by injectivity and the degree bound, costing \(6TXY^2\). In all remaining choices the conditional point upper \(3X/N\) times a possible one direct factor and the raw intersections give conditional increment at most \(6X^2\), with jump \(XY^2\). The positive chord proves (3) even for the full guest. Zero direct factors may also be used in (3). The same-guest portion of a spent-edge prohibition is already an occupation; it costs nothing further.

\subsubsection*{3. Before a first-child hit}

Fix a normal physical test \(y,z\) (the new primary is to be at \(y\)). Exclude the meeting classes and their charged children on the lower side as in \hyperref[src:Height-19]{Height-19}. A remaining primary \(a\) with earlier direct predecessor \(p\) has no other earlier link, and \(p\) has at most one earlier direct neighbor. Write \FitDisplay{c_a=m_aU_i(y)G_i(z),\qquad \sum_a c_a\le 20S N^2 ,} using H15 (1), the deterministic \(m_i\) and the first-child lists with total \(\le10m_i\) per guest. Keep the real upper masks at this step. Conditional on all preliminary masks, the following nonnegative comparison holds: \FitDisplay{\sum_{a:p\ {\rm entered}} c_a D_y(p)
                     \le 10^4 S N^2.\quad\text{(4)}} Here \(D_y(p)\) means the direct tag on the image of \(p\). Keep only the prespecified earlier-distance-eligible groups as in SS. These are determined before the choice of \(p\). For old nonhubs the \(4/N\) bound and direct row sum suffice; for pins use the prelisted upper (B) against \(D_y\) at most 10; for new \(p\) use (1) with one shadow and at most two direct tags. Thus the compensator is at most \(30\sum c_a\). Grouping children at \(p\), or using a whole hub injection as one trial, the jump is at most \(10NX^2Y\). The positive chord proves (4). Groups not reached contribute zero. For the terms with no earlier direct predecessor allow the same total by using 1 instead of \(D_y(p)\).

First pay those lost because \(y\) has already been occupied in this guest. There are at most \(2\zeta N\) affected guests. If a new \(p\) is not yet sampled at first occupation, discard its group predictably at its \textbf{ideal} cost before the \(D_y\) test. This costs at most \(20X\zeta N^2\) before (H19 (1)), using \(m_iG_i(z)\le N\). This also pays the versions without a direct predecessor. For an old or pin \(p\), or a new \(p\) already sampled, pay the running sum in (4) for that guest at the first new hit of \(y\). The compensator of this hit indicator in \textbf{one guest} totals at most \(10^5 X\zeta\), by the following explicit test.

For the count \(d_p\) of prospective direct children of each predecessor, prelist in that guest the sum \(\sum_p d_p D_y(p)\), with the same earlier-neighbor eligibility guard. Each contributing \(p\) has at most two direct predecessors. When they are present the guard requires their distance from \(y\); these centers and \(y\) are distinct and nonhubs of the guest (otherwise \(U_i(y)=0\) or the role is impossible). Hence (1), the old \(4/N\) law and the pin (B) bound give a compensator at most \(30\sum d_p\le150\eta N\). Each old or new jump costs \(3TY\). For a pin injection expose the nonzero weights in decreasing order, with implicit zeros on unused entries. In the conditional expectation martingale of the weighted permutation the jump at weight \(d\) is at most \(2dY\): subtract the average of the remaining weights in the usual interchange of two entries. Thus the variance bound from squared jumps is at most \(60TY^2\eta N\). These martingale and chord bounds give the simultaneous threshold \(10^4\eta N\), since \(\eta N/(TY^2)>10^8v\). The two-direct meeting hits at \(y\) itself use the direct ceiling \(3XY^2/N\) on at most \(2q_0\) trials. The other new placements, with at most one predecessor, now use \(3X/N\) times the incidence sum or the unweighted count; this proves the claimed per-guest compensator bound. One can stop also at the indicated incidence threshold, including its crossing. Distinct roles and repetitions at a pin are charged by their total fixed weight, not by assuming independent pin assignments.

Consequently by monotonicity in each guest and (4) the total compensator of the charged running sums is at most \(10^9 X\zeta S N^2\). Their jumps cost at most \(10NX^2Y\). Use the chord to obtain \(10^{10}X\zeta S N^2\). It is essential here that the sum charged just before a hit uses only predecessors already exposed. No independent shadow at an actually occupied slot was assumed.

It remains to pay loss at \(a\) from a direct address already used at \(y\) in an earlier guest. If \(p\) is new, the set of such partners is fixed before entering guest \(i\). By (2) its conditional probability at \(p\) is at most \(3\cdot10^8\zeta\), using the optional factor at its one possible earlier direct neighbor. The direct tag to \(y\) costs another \(Y\). The compensator after multiplication by the \(c_a\)'s is therefore at most \(6\cdot10^9 Y\zeta S N^2\); the preceding grouped jump gives upper \(10^{11}Y\zeta S N^2\).

For old and free-pin predecessors this order is reversed. After those placements let \(M(t)\) be their total in (4) at \(p=t\), \textbf{including} \(D_y(t)\). Thus \(\sum M\le10^4SN^2\). Also \(\max M\le10^5X^2Y D v N\), where \(D=U^{7.279}v\) bounds the true inverse relative size of a pin pool up to a factor two. Indeed without fixed prices the compensator at \(t\) is at most \(100DN\) by \(4/N\) and \(2D/N\) on pins; the jump per anchor or independent injection block is at most \(10N\). A chord proves the assertion simultaneously. Whenever a new direct edge \(yt\) plays, charge \(M(t)\); overpayment from later guests does no harm. For \(y\) earlier, sum the point bound \(3XY/N\) on \(2\zeta N\) attempts against \(\sum_t M(t)\). For \(t\) earlier, use the same bound on \(2\zeta N\) attempts \textbf{at each} \(t\), against \(M(t)\). For two-direct trials in each calculation use instead \(3XY^2/N\) with the earlier-incidence bound \(U^{-4.3}N\) of §1. Their sum costs at most \(2\cdot10^5XY\zeta SN^2\). Through a crossing one may test the two arms separately. The jump bound above still gives a chord exponent greater than \(10^6v\) at the threshold \(10^7XY\zeta SN^2\).

Finally in replacing \(D_y(p)\) itself at a new \(p\), the omitted earlier-guest part associated to its earlier direct neighbor costs at most \(2\cdot10^8Y\zeta\) by (2), retaining the extra factor at \(y\). The same-guest part is covered by (3), at cost \(2\cdot10^4X^2\eta\). Skeletal or pin occupation has zero shadow. If \(y\) is seen before \(p\), use the already paid predictable ideal omission above. These are upper bounds for the missing \textbf{numerator} terms in the lower estimate; the normalization there uses an upper bound on the full denominator. The unchanged geometric charges pay other prohibitions.

\subsubsection*{4. Restoration}

Restore \(20/S\) in the primary calculation by H19 (1). On internal edges, after the same late-secondary comparison, the sum lost in integrating a new nonmeeting primary with one possible direct predecessor has shadow/direct product at most \(10^8Y\zeta+10^4X^2\eta\) on the normalized scale by (2),(3); with no direct factor use (3) alone. Retain LC (2), or its actual substitute bounded by \(10^5/S^2\), and the two ordinary slots whose weighted sum with internal position counts is at most \(2SN^2\). The positive denominator corrections are still at most \(20XY\zeta\), paid on the nonnegative ideal majorants. Hence the total of all these adaptive physical corrections in both orders is at most \FitDisplay{10^{16}XY\zeta<10^{-448}.} Here \(1/S<X\), \(X^2<Y\); even the separate ideal omissions of cost \(400 X\zeta/S\) fit. Positive structural and sparse costs, including exceptional and special first terms, still use their own comparisons. No clock, terminal or geometric conclusion follows from this lemma alone. \(\square\)
\subsection{Direct Size Comparison for the Two Path Matchings}\label{src:Direct-DE}
\noindent\emph{Archival source: }\nolinkurl{proof/Direct-DE.md}\par\smallskip\noindent\emph{Direct size comparison for the two path matchings}\par\smallskip
Keep the \textbf{first column} of \hyperref[src:Lower4]{Lower4} and its actual path fractions, also used in \hyperref[src:Lower8]{Lower8}. With these inputs, both instances of (D1) are satisfied by \FitDisplay{m=N-1\ \ge\ 10^{7\,000\,000\,000}.} This replaces the coarser comparison using \(R,L\) in \hyperref[src:P-through-F]{P-through-F} §2. It changes neither the algorithm nor its test precision. In particular we use the scaled reserves of \hyperref[src:Relative-pressure]{Relative-pressure} (RP) in both calls, not the ordinary-atom codegree hierarchy.

\subsubsection*{Inputs}

In D and E take respectively \(k=5,8\), \(h_D=10^{-20582}\), \(h_E=10^{-20550}\) by (RP), and \(h_0=h\zeta\). From \hyperref[src:Tuned-D]{Tuned-D} and \hyperref[src:Tuned-E]{Tuned-E}, with the order adjustments of \hyperref[src:Total-order]{Total-order}, we have \FitDisplay{\begin{aligned}
  \tau_D,\tau_E&\ge10^{-3721},\quad Q=(100k/\tau)^{10}\le10^{37240},\\
  \zeta_D&\ge10^{-60(928+1858+1863+10261+2)}=10^{-894720},\\
  \zeta_E&\ge\min(10^{-3721\cdot80},10^{-10261-3721-2})=10^{-297680}.
 \end{aligned}} The D line uses the actual lower endpoints for \(\delta,\lambda,\sigma_0,\sigma_1\). In particular \(h_0\ge10^{-e}\) for \(e=916000,319000\), respectively. Apply \hyperref[src:Path-PN]{Path-PN} (D1) with \(Z=Qh_0^{-2k}\) and \(\mu=(h_0/(100kZ))^4\). Hence \FitDisplay{\log_{10}(1/\mu)\le 4((2k+1)e+37240+4)<R,
 \qquad R=\begin{cases}41\,000\,000&\text{D},\\22\,000\,000&\text{E}.\end{cases}} Here \(R\) is simply a logarithmic upper bound, not a geometric exclusion count.

\subsubsection*{Matching ledger}

In \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} take \(B=4k+4,\ C=20k+100,\ \alpha=\mu\) without changing its constants. Use subscript PN implicitly for this paragraph; \(\lambda,\xi\) are the matching parameters, not path fractions. Since \(B\le36,C\le260\), \(L_0,L,M,V_1<10^{250}\). Its definitions give \FitDisplay{\begin{gathered}
 A/\log 10\le R+500,\qquad
 1/\lambda\le10^{R+1000},\quad J\le10^{R+2000},\quad
 1/r=16J/\lambda\le10^{2R+4000},\\
 a_\star<10^9,\qquad 1/\nu\le10^{2R+4000},
 \quad H_0\le10^{4R+10000},\qquad m_{\rm PN}\le10^{9R}.
 \end{gathered}} Indeed \(A\le10^9\) and the log-base-two term in \(a_\star\) is at most \(4(R+2010)\). As \(B\ge24,\ \beta=\lambda\le1/240\), the survival probability \(s=1-\lambda(1+\lambda)\) satisfies \(-\log s\le\lambda(1+\lambda)/s\le1.01\lambda\). Therefore, with the two respective values of \(R\) and \(B\), \FitDisplay{\log_{10}F\le1.01(B-1)(R+501)<10^9
 \quad\text{since }(B-1,R)=(23,41\,000\,000),(35,22\,000\,000).} Now \(B_0\le10^{10^9+10},\ V_0\le10^{2\cdot10^9+20}\). For the reciprocal minimum defining \(\kappa_{\rm PN}\), the last term, including the outside factor, satisfies \FitDisplay{F\cdot 2a_\star(V_0+B_0r)/r^2
           \le 10^{3\cdot10^9+4R+10000}<10^{3\,200\,000\,000}.} The three terms \(F/\beta,\ FB^2\lambda,\ 4FCB^2\lambda/r\) are smaller than this common bound as well. Consequently \((8Q/\kappa_{\rm PN})^2<10^{6\,401\,000\,000}\); also \((Z/h_0)^{10}\le10^{10(37240+(2k+1)e)}<10^{200\,000\,000}\). This proves (D1) at the stated size for both calls.

All \textbf{nonmatching} size tests used in Lower4 §2 continue to fit this single-power threshold with its same first column. Here (TD-size) uses the sharper \(\zeta_D\) above, so its exponent on \(N\) is below \(10(20+20596+2\cdot894720)<20\,000\,000\). The (RP-size) exponent stays below \(2\,300\,000\), and the dominant \(d^{-350000}\) in (S1) is below \(10^{1\,302\,000\,000}\). The separate bulk bound, \(B_*^{20}\) including the proposal prefactor, and terminal leaf bound still have to be checked in the selected join. \(\square\)
\subsection{Track the Labels and Truncate Exceptional Unit Jumps}\label{src:Direct-labels}
\noindent\emph{Archival source: }\nolinkurl{proof/Direct-labels.md}\par\smallskip\noindent\emph{Track the labels and truncate exceptional unit jumps}\par\smallskip
This changes the ordinary matching proof of \hyperref[src:Global-links]{Global-links} (GL). Keep its algorithm, §1 cap at \(\lfloor T/K^2\rfloor\), global heavy classification, conditional first-failure convention and all-order initial point bound (1), with the following scales: \FitDisplay{U\ge10^{300},\quad X\le U^{.2},\quad N\ge U^{74},\quad
 \xi=U^{-28},\quad T=\xi N/\log N,\quad K=\lceil100U^{10}\rceil,
 \quad B=2K+2\le U^{10.01}.} Use the constants \FitDisplay{\nu=U^{-8.56},\qquad\beta=U^{-8.65},\qquad\lambda=U^{-18.8},
 \quad s=1-\lambda(1+\beta),\quad
 J=\lceil8.75\log U/\lambda\rceil .} Thus \(s^{-B}<2,\ s^{-J}\le U^{8.77},\
s^J\le U^{-8.75},\ J\lambda<U^{.02}\). Use \(\log N\le N^{.00025}\). All costs outside this ordinary matching, including the multiplicity cap test when assigning anchors, must be checked independently. \hyperref[src:Direct-side-roots]{Direct-side-roots} retains the input bounds used here: each anchor incident to atoms is a nonhub of degree at most \(T\), and all primary and secondary resources keep their type.

\subsubsection*{1. Refined lists}

At size \(l\ge3\), split each ordinary and each restricted endpoint list by \textbf{exactly which named host labels in it are new positions}. This is a static subfamily of assignments, not a probabilistic conditioning. On extending a list the status of the previous labels is unchanged. There are at most \(2^{2l}\) parts; for extension by a single token at most four parts extend a specified part. Leave pairs unsplit as in GL. For \(t\) new labels and \(l\ge3\) put \FitDisplay{\alpha(l,t)=.125\min(l-2,4)+.133\min(l-2,t-1,4)+.395\max(l-6,0)} and take \(\alpha=0\) at pairs. Track \(s^{(l-1)j}W_L(j)\) as in GL, now within each part, with bounds \FitDisplay{b_L=\begin{cases}
 U^{-26.3}/\log N&\text{all pairs},\\
 U^{-46.3}N^{-\alpha}/\log N &\text{light pairs or ordinary }l\ge3,\\
 U^5 N^{-1-\alpha}&\text{restricted endpoint lists}.
 \end{cases}} The entered pair caps are \(\bar b=U^{-17.53}/\log N\) and \(\bar b_{\rm L}=U^{-37.53}/\log N\).

Here are the initial checks, retaining GL's factors for taking a maximum over label splits even when unnecessary. Each initial value is below \(b_L/4\).

\begin{itemize}
\tightlist
\item
  Heavy pairs cost \(2UX^3T/N\); light pairs with a single new label and two attachments cost \(2UX^3T/(K^2N)\). For all other ordinary pair contributions use GL §2 with this sharpening at \(t=3\): across all atoms \(\sum_A |A|^3\le K^2 N^2\), where \(|A|\) counts new positions. This is because every such position uses one guest vertex and the aggregate ordinary position count is at most \(N^2\). The other bounds in GL (\(K^t\) choices in a fixed atom, \(NK^2\) for \(t=2\) without a fixed atom, \(N^2K^4\) for \(t=4\)) give in total at most \(U^{23}/N+U^{45}/N^2\), including the at most 16 splits.
\item
  For ordinary \(l\ge3\) write \(d=t-r\) as in \hyperref[src:Pair-types]{Pair-types} §2. Thus \(d\ge1\), \(r\in\{0,1,2\}\), \(l\le2d+2\), and \(l\le d+1\) if \(r=2\). The generic ratio by GL (1) is at most \FitDisplay{U^{47.4+10.7t}(\log N)N^{-d+\alpha}.} For \(d\ge2,\ r\le1\), \(d-\alpha\ge .21d+1.08-.133\min(d,4)\). This pays the displayed ratio: subtracting \(47.4+10.7(d+1)\) from \(74(d-\alpha-.00025)\) leaves over one at its minimum \(d=4\). For \(r=2\) we have \(t=d+2,d\ge2\). At \(d=2\) use \(\alpha\le .258\); for \(d\ge3\) use \(\alpha\le 1.032+.395\max(d-5,0)\). These give more room still.
\item
  At \(d=1,\ t=1,\ l=3\), the ratio is below \(U^{58.1}(\log N)N^{-.875}\). If \(l=4\), the atom and its attachment position are now fixed, so the ratio is below \(2^9 U^{47.9}(\log N)N^{-.75}\). Such a quadruple can indeed be forced by its sublist.
\item
  At \(d=1,\ t=2,\ l=3\) there are at most \(2N\) position choices per split. With a slot and no attachment there must be an internal edge, with at most \(2|A|\) choices in an atom in the fixed guest. With a slot and one attachment the latter fixes one position; summing \(|A|\) in that guest costs at most \(N\). Two attachments with a slot would give \(r=0\). With physical tokens alone there must be two attachments: their anchor labels allow at most \(T/K^2\) atoms and there are at most \(K\) choices after fixing one incident position. Thus use ratio \(2^8 U^{48.5}(\log N)N^{-.742}<1/4\).
\item
  At \(d=1,\ t=2,\ l=4\) use the forced-attachment count of GL §2 with the stronger total \(T\) rather than \(N\). There are two slots, an internal edge and one attachment. The anchor is fixed in that guest. In each atom attached there the first position is fixed and the other has at most \(|A|\) options. Different atoms use different first neighbours; \(\sum_A |A|\le B(v)\le T\) by \hyperref[src:Mass-exits]{Mass-exits} §2, where \(B(v)\) counts each branch truncated at \(K\). This applies to the new side roots too. The ratio is at most \(2^9 U^{48.5}(T/N)(\log N)N^{-.617}<1/4\).
\item
  For the restricted family the pair uses the single-position bound directly. For \(l\ge3,\ t\ge2,\ l\le2t+2\) the ratio is at most \(U^{10.7t-13.9}N^{-t+1+\alpha}\). Use \(t-1-\alpha\ge .21t+.08-.133\min(t-1,4)\), which pays this at every \(t\), with the least slack at \(t=5\).
\end{itemize}

\subsubsection*{2. A factorial bound at each entered round}

We record a device for controlling a few very large possible jumps. It does \textbf{not} delete or condition any bit in the matching. For \(k=24000\) prescribed distinct tokens the total current mass of assignments containing them is at most \FitDisplay{2^{2k}U^{8.77(k-1)} N^{-.395(k-6)}
          \le N^{-.18k}} by the ordinary entered \(k\)-list tests (or zero above the rank). For nonnegative \(z_x\) fixed on entry with \(\sum_x z_x\le 24,\ k\max z_x\le h/2\), call a possible bit with support \(f\) exceptional for this test if \(\sum_{x\in f}z_x>h\). Singleton extra coins cannot be exceptional. An exceptional mark has \FitDisplay{\sum_{\text{distinct ordered }x_1,\ldots,x_k\in f}
                   \prod_i z_{x_i} \ \ge (h/2)^k} by selecting the next token after discarding at most \(k-1\) previous weights. Thus the sum of probabilities of its exceptional bits is bounded by \FitDisplay{\lambda N^{-.18k}(48/h)^k
                    \le\lambda N^{-1200}} both at \(h=N^{-.002},\ \max z_x\le N^{-.006}\) and at \(h=U^{-9}/\log N,\ \max z_x\le\bar b\). For the latter use \(48\le N^{.0001}\) and \(9/74+.00025+.0001<.123\).

For the within-round Doob calculation of one normalized test, replace the exceptional bits by zero \textbf{only in the random variable} whose centered increments are being estimated. Which bits are exceptional was fixed at entry. The variance proxy using the ordinary influence bounds on the remaining bits can only decrease. The difference between the two conditional means is bounded by \(100\lambda N^{-1200}\), since the one-step output range of the normalized auxiliary variable is below 100 by one-step inflation and the degree or codegree stop. The variables agree unless an exceptional bit actually occurs. Pay the unconditional probability of that event by summing the conditional bounds up to and including the first failed round. Only the unit and low-order tests below need this device; \(N^{200}\) covers their counts including rounds. The compensator error over all rounds is \(<N^{-1100}\). In particular we have not assumed survival in later rounds.

\subsubsection*{3. Entered deviations}

For the survival drift use GL §3 with \(\Delta=2\bar b+B^2\bar b_{\rm L}\): \(8J\lambda\Delta<\beta/32\). This also applies inside a static part of a list. Use the auxiliary updates ignoring removals of the listed tokens and the stopped, concatenated increments of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy}. For a normalized codegree, write \(z_x\) for the normalized mass extended by \(x\) as in \hyperref[src:Pair-moments]{Pair-moments} §2. The influence of bit \(f\) is at most \(2\sum_{x\in f}z_x\). For \(l\le5\) distinguish two portions of \(z_x\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In assignments in which the extra token adds \textbf{no new position label}, the next-bound ratio is at most \(N^{-.125}\). Here even for a pair, the old list already prescribes at least one new label and the new triple has \(t\ge1\). Therefore \(\max z_x\le64U^{8.77}N^{-.125}\le N^{-.006}\); the 64 pays all splits of a triple extending an unsplit pair. The sum of these coefficients is at most 22: in one assignment at most \(2l\) already named new positions can contribute a slot or internal edge (at most \(2l\) slots and \(2l-1\) such edges), and there are at most two attachments and one atom token. This count allows a token to introduce a previously unnamed \textbf{old} host label. Apply §2 with \(h=N^{-.002}\) to this portion.
\item
  For the remaining contributions the exponent increases by at least \(.258\), since for \(l\le5\) each of \(l-2,t-1\) then increases by at least one and the old minimum is below four. The ratio factor is thus at most \(64N^{-.258}\), and the sum of coefficients is at most \(B\).
\end{enumerate}

For \(l\ge6\) use only the second calculation with slope \(.395\) instead of \(.258\), without any exceptional bits. If \(a\) denotes the applicable second slope, the jump is at most \(128B U^{8.77}N^{-a}+2N^{-.002}\) and the cumulative variance by \hyperref[src:Marked-pairs]{Marked-pairs} (M), splitting the square by a factor of two, is at most \FitDisplay{2J\lambda\left[
   48 B\cdot64 U^{8.77}N^{-a}+4B^2\bar b_{\rm L}
       +48\cdot22 N^{-.006}+4\cdot22^2\bar b_{\rm L}
 \right].} Omit \(2N^{-.002}\) and the last two variance terms at high order. At tolerance \(1/4\) the Bernstein exponent exceeds \FitDisplay{\min\{N^a U^{-19},\ U^{17.4}\log N,\ N^{.001}\},} omitting the final term at high order. This pays the low-order union since \(74(.258-.00025)-19>.07\); it pays the high-order union since \(74(.395-.00025)-19>10.2\), including the status choices in \(N^{10B+20}\). The estimates hold at maximum rank as well, where there is no extension.

For unit tests at a token \(v\), use §2 on \(z_x=W^{\rm H}_{v,x}\), with sum at most four and \(h=U^{-9}/\log N\). The light part still has pointwise influence at most \(2B\bar b_{\rm L}\), so use total jump \(2h+2B\bar b_{\rm L}\) and the original variance bound \FitDisplay{(J\lambda)(256\bar b+64B^2\bar b_{\rm L})
                      <U^{-17.47}/\log N.} At tolerance \(\beta/16\) the exponent exceeds \(1000\log N\). This establishes the unit tolerance \(\beta/8\), including drift and the negligible compensation. Extra coins, first failure and the actual matching are consequently valid as in GL.

\subsubsection*{4. Tests and backups}

The potential proof of GL §4 applies: its drift inequality holds with the new \(\beta,\nu,\lambda\) since \(8.65>8.56\) and \(18.8-10.01>8.56\), with \(J\lambda<U^{.02}\). At tolerance \(\nu N/100\), the same variance \(U^{50.3}N\) and jump \(U^{20.1}\) give exponent above \(U^{-68}N>N^{.08}\); the final active support has \(4s^JN+\nu N/100<\nu N/50\). Thus the signed, vacancy and actual missed-mass conclusions hold at the new \(\nu\). Retain \(\Pi=U^6\) and the same two backup procedures as in \hyperref[src:Weighted-spokes]{Weighted-spokes}. In S the leading collision term is now \(8\nu U^{5.3+3.2}=8U^{-.06}\); in P it is at most \(8\nu U^{6.25+2}=8U^{-.31}\) if the stated \(X^2Y^2\le U^2\) bound holds. Both remaining terms and the final jump \(K+2\) fit the earlier estimates, giving actual new-position caps \(2U^{-5.3}N,\ 2U^{-6.25}N\), respectively. \(\square\)
\subsection{Direct Finite Path Requirements, Without the Envelope}\label{src:Direct-path-size}
\noindent\emph{Archival source: }\nolinkurl{proof/Direct-path-size.md}\par\smallskip\noindent\emph{Direct finite path requirements, without the \(B_*^{20}\) envelope}\par\smallskip
Use the restricted order-four stock family of \hyperref[src:Small-paths]{Small-paths}, with integral \(96\le t\le537\), \(u=t+17\), host order \(N=2n+1\) and active order \(m=N-1\). Keep all its rounded fractions, tolerance choices, \hyperref[src:Restricted-AB]{Restricted-AB}, \hyperref[src:Relative-pressure]{Relative-pressure} and the \hyperref[src:Crossing-F]{Crossing-F} and \hyperref[src:Relative-G]{Relative-G} variants. Use \hyperref[src:Whole-paths]{Whole-paths} (WP), \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} (FR), and \hyperref[src:Local-greedy-G]{Local-greedy-G} (LG) with the explicit adaptations below.

\textbf{Conclusion.} All additional finite conditions for stages A--G, \textbf{including} the proposal and auxiliary check previously packaged as \(B_*^{20}\), fit \FitDisplay{m\ge 10^{800u}.\quad\text{(DP)}} This does not supply any of the ordinary matching, exposure, geometry or small-core hypotheses. In particular it does not remove the separate bounds on the old actual parent multiplicity, local mask restrictions or delayed counts. State those bounds for the chosen exposure construction, as follows.

\subsubsection*{1. Required exposure and atom outputs}

Keep the current conditional exposure interface: the raw physical edges and slot bits have the Path-AB law, the independent comparison rows may be trimmed even with delayed restrictions as in \hyperref[src:Delayed-masks]{Delayed-masks} (DM), and all geometric deletions leave physically unused protected slots. Require the original scalar and (P3) bulk errors, the \(4aN\) physical-loss comparison, a pool with the original buffered path supply and the per-guest exclusion counts used to crop it. Retain separated endpoint atoms. Use the endpoint-spread statement, not a bare unconditional expected count: for simultaneous prescriptions in distinct atoms it gives cost \(\Pi/N\) each in successful experiments, with \(\Pi\le U^6\) as in \hyperref[src:Proposal-survival]{Proposal-survival}, where \(U\le10^{10u}\) (in particular the Separate-charges choice \(U=10^{\max(1100,10t+50)}\) fits).

For the delayed comparison let \(R_q\) bound the forbidden labels in each row and column, \(P_0\) bound provisional parity-parent multiplicity, \(P_1\) bound final multiplicity, \(H\) the number of moved witnesses, and \(E\) the number of deleted immutable neighbors per host. These are \textbf{separate} geometric outputs. Use the following sufficient forms of the bounds in the current exposures (for example Clipped-pilot §4): \FitDisplay{\begin{gathered}
  R_q+2R_q/\delta_-\le N^{.7},\qquad
  H+P_0E+P_0<\delta_-p_-N/1000,\qquad
  p_-\delta_-N/(1000P_0)>N^{.5},\\
  P_1<cN/\log N,\qquad
  (P_1+2)/(\delta_- N m_0^2)\le \beta/100,\qquad
                 \delta_-p_-N/(200P_1)>N^{.5}.
 \end{gathered}\quad\text{(DE)}} Here \(m_0=d_A\delta/2\), \(\beta=p_-\delta_-/100\), and any division by zero parent cap means its bound is vacuous. For the Hall comparison one can use the stronger geometric estimate against \(\beta^2\). The cap on final parents is only used against the true already assigned witnesses. The immutable-neighbor count refers to the geometry's deterministic deletions; regular quota changes are instead charged through the row/column comparison. An exposure with different power comparisons may supply the same errors directly. The geometric bounds are \textbf{not inferred} from (DP). Likewise the needed supply of ordinary and reserved guests and tolerance comparisons are not weakened.

Use the original choices \(c=\xi_{\rm path}=\min(a/100,\Gamma b_* /[10^8(D+1)])\), not the atom parameter \(\xi_{\rm bulk}\). From Stock-family and Separate-charges, \FitDisplay{\begin{gathered}
 p_-\ge10^{-4u},\quad \delta_-\ge10^{-u},\quad
          \lambda_-\ge10^{-2u},\quad \sigma_{1,-}\ge10^{-9u},\\
 a\ge10^{-34u}, \quad \Gamma\ge10^{-18u},\quad
 b_*\ge10^{-98u}, \quad c^{-1}=\xi_{\rm path}^{-1}<10^{116u},
                  \qquad \Pi\le10^{60u}.
\end{gathered}\quad\text{(P0)}} In particular \(D=8\), \(u\ge113\). No bound on the size of the ordinary matching is estimated with this list.

\subsubsection*{2. A, B and C at their actual concentration scales}

In Tuned-AB and DM, replace each \(N^{.9}\) deviation for sums of independent indicators, uniform-subset intersections or independent thinning columns by \FitDisplay{d_A^*=\frac{a\Gamma b_*N}{10^{12}(D+1)^4}.} Before the exclusions are chosen, use the same uniform comparison row argument of DM. After raw arrays and the delayed exclusions are fixed, use the conditional independent row orderings there. At a column their additions have the same conditional mean bound \(2R_q/\delta_-\); only the allowed deviation changes. For each such test the failure exponent is at least \((d_A^*)^2/(100N)\); the family is bounded by a fixed constant times \((4N)^{6D+20}\). This includes the tuned test 4 after fixing its initially qualified rows. Apply the conditional estimate uniformly on the good raw inputs, without conditioning the comparison rows on final success. The deterministic errors from the geometry, row differences and omitted names are at most \(100(D+1)^2(N^{.7}+1)\), and the aggregate errors from at most \(100(D+1)\) deviations are also below \(a\Gamma b_*N/100\) by (DP) and (P0). The much larger baseline errors from the allowed \(4aN\) physical perturbations and the already bounded (P3) expenses remain exactly those of Restricted-AB; none are charged to this finite budget. The unmatched or conditional concentration requirements on the atoms are separate.

Keep the two witness selection experiments in Path-AB §4 and DM §2. The maximum provisional weight is \(P_0\); the deletions and moves cost at most \(P_0+P_0E+H\). Column changes from trimming spend at most \(20aN/\delta_-\) leaf incidences with the new \(d_A^*\) error, since \(N^{.7}+d_A^*\ll aN\). The three failure sums for provisional immutable edges, slot witnesses and the later orientation at real parents are below .01 at the (DE) exponents and the raw \(\delta_-p_-\) exponent. There is no replacement of the true witness leaves by abstract parity tokens.

For clarity, the other scalar requirements from Path-AB (1), §§2--5 that were previously hidden by \(B_*^{20}\) fit (DP) directly: * Integer roundings have \(N\ge 2/x\) for every upper interval endpoint \(x\) and the inverse tolerances in (P0); \((4D+3)/N\le\xi_{\rm path}\), \(3/N\le a/100\) and \(cN/\log N\ge2\). The actual geometry and supply hypotheses of §1 cover the exclusions when reserving the guests. * The raw Hoeffding and original trimming bounds use \(a^2 N/1000\) or larger exponents, which dominate their polynomial union sizes. The improved independent A checks use \((d_A^*)^2/(100N)\ge N/10^{303u}\) and do so as well. * The paired multiplicity test has \(r_0=\lceil N^{.3}\rceil\ge4\mathrm e\Pi^2\), so \(N^2 2^{-r_0}<.01\). This still uses the same factorial count over distinct guests and no conditioning of the proposal result on success. * Orienting the physical edges for the Hall test has the same disjoint draws and failure exponent \((\beta/100)^2m_0^4 N/10\) for lower degrees and upper cross-guest codegrees. It is at least \(N/10^{31u}\) by (P0) and \(m_0\ge p_-\delta_-/2\). The remaining weighted orientation bound uses \(P_1\) in (DE). The exceptional codegrees in the Hall calculation are paid by (DE). With \(P_1<cN/\log N\), the edge/occurrence cap through the paired insertions is \(4cN\); the exclusion \(4+8cN+2/c<.9p^2\delta^2N\) follows from the existing bound on \(a\) and (P0). The \(8D\) rounding loss in B.v costs \(o(\Gamma b_*N)\) here.

For Stage C use the identical Hall and greedy maps, with variance estimates at their actual target scale rather than the exponent \(N^{.9}\). In its three numerical consequences (C0), replace the \(N^{.9}\) contribution in the first by \(d_C^*+\lceil\sqrt N\rceil\), where \FitDisplay{d_C^*=\frac{\Gamma b_*N}{10^{12}(D+1)^4}.} The deterministic edits and the full versus active rounding change, including the \(1000(D+1)\lceil\sqrt N\rceil\) allowance, fit the first inequality at (DP). In its second inequality use the actual exponent \((d_C^*)^2/(128N^{1.6})\), since every transposition changes a tested count by at most \(8N^{.3}\) and there are at most \(N\) revelations. It is at least \(N^{.4}/10^{235u}\) by (P0), enough for the original test count and for every larger \(N\). The third inequality and all displayed \(100\sqrt N\) feasibility conditions remain true at (DP). For the C Hall ratio use \(r\ge p\delta N/2,\ W\ge r\delta\), so \(3r/(pW^2)\le6/(p^2\delta^3 N)<\Gamma\). The same bounds prove \(\sigma_{1,-}N/2\) survives a loss bounded by \(N^{.6}\). All statistical and actual output tolerances are unchanged.

\subsubsection*{3. D support and the actual E size comparisons}

In WP §1 one can use \(\zeta_D=10^{-55u}\) for the support \textbf{in D}, without changing any of its target forecasts. Here is a count by the actual list, including the signed expansion terms before cancellation.

\begin{itemize}
\tightlist
\item
  An index prediction has at most four physical factors, at most eight free-label factors if every terminal eligibility is written using two sites, and at most four chosen-index fractions \(2\rho\) after thinning. Use \(\lambda_-^2\ge10^{-4u}\) for each physical factor, \(\delta_-/2\ge10^{-u}/2\) for each usable free-site factor, \(\lambda_-\ge10^{-2u}\) for \(2\rho\), and exterior order \(N/3\). Extra kept vacancy factors, at most four and each \(\ge.9\) in D, cost less than a factor two. This includes the nonnegative principal terms in the signed calculation; the net target uses \(w=F-2\rho\ge\delta_-\) in place of \(F\).
\item
  Old row patterns use at most eight statuses by Total-order §2, and carry one guest group factor. The new guest tests use at most four free/occupied or marked restrictions, with the two-anchor/free comparison using the old anchored count and one free or one marked site. Even bounding these by eight old factors \(\delta_-/2\), four new terminal factors \(\lambda_-/2\), two anchor fractions \(\sigma_{1,-}/8\) and one group \(\sigma_{1,-}/2\) at once gives a bound above \(2\zeta_DN\). Occupied fractions in nonzero model terms are at least .9. The marked-row subsets in J0 have size \(|J_0|=\sigma_0N\); this count also permits the unchanged smaller J1 group. If a pattern is impossible it has zero expectation and causes no division. In the relative falling-factorial comparisons the smallest separate denominators remain at least \(\min(\lambda_-/2,\delta_-^2/5)N\).
\item
  A positive single-star support (retained anchor side, free pair side, or newly selected pair side) before neighbor and vacancy factors has size at least the minimum of \(\sigma_{1,-} N/8,\delta_-^2 N/5,\lambda_-N/2\). The W-D proof needs at most two physical factors and at most four D vacancy factors. A zero class remains empty.
\end{itemize}

Thus the unchanged W-D proof uses only \(N\ge[10^{10}(D+1)^4/(\Gamma\zeta_D)]^3\), costing less than \(220u\). When Stage-D bounds an \(O(1/N)\) or \(O(\sqrt N/N)\) error by \(N^{-.1}\) via old (C0), charge it directly to \(\Gamma\zeta_D\) by (W-D) instead. Keep the independently needed estimated density (23): its error \(100\lambda_-^{-2}N^{-.4}\) is below \(\xi_{\rm path}\) by (DP) and (P0). Its exact integer equality is unchanged.

In RP replace the sufficient order proxy (RP-size) only by its used consequences. With \(\gamma_D,h_D,h_E\ge10^{-18u}\), \(\tau\ge10^{-4u}\), \(k\le8\), and \(e=\gamma_D^2\tau_E^4\), the original \(m\ge(10^5/\gamma_D)^{20}\), \(k m^{-.4}\le e^2\), \(N^{.4}\ge 2/\sigma_{1,-}\), \(k/(\tau^3m)\le h\), and the projection \(\exp(30 L_E/(\delta_-N))-1\le\gamma_D\) all hold at (DP). The E side-label choice failure \(100m^3 e^{-e^4m/10^4}\) is less than .01 there. These are precisely the uses of (RP-size) in RP §§1,4; the other size-dependent count and side-bit errors are bounded by those or the finite ratio terms there. Leave the E support \(\zeta_E\ge10^{-320u}\) unchanged. Stage F and Crossing-F have the unchanged smaller orders (F1) and (CF).

\subsubsection*{4. Both bounded matchings and G}

Use FR for the D and E calls with their actual supports and no change to its numerical \(\sigma,L,e_0,\mu\). Its reserve and local support exponents are \(m/10^{500u}\) or larger, and its weighted and active-credit exponents are \(m/10^{760u}\) or larger. Their union bounds, drift inequalities, and repeated-token comparisons therefore hold at (DP); the sole earlier need for the larger \((\mathrm{FR})\) order was retaining the old A--C and RP comparison envelopes. In particular the reserve remains physically segregated from matched edges and guest sites. All repair and carry-forward tolerances are unchanged. LG's conditions require at most \(N\ge10^{741u}\) with the retained \(10^{-2u}\le s\le10^{-100}\), so are covered. This gives the asserted path-sector threshold, with only the separately stated effects of the ordinary construction and its geometry assumed. \(\square\)
\subsection{Direct Side Roots Instead of Small Auxiliary Hubs}\label{src:Direct-side-roots}
\noindent\emph{Archival source: }\nolinkurl{proof/Direct-side-roots.md}\par\smallskip\noindent\emph{Direct side roots instead of small auxiliary hubs}\par\smallskip
This replaces a structural threshold in \hyperref[src:Mass-exits]{Mass-exits} (ME) and the size calculations of \hyperref[src:Ideal-pin]{Ideal-pin} (IP). Use the same two cases, crops, weights, hypotheses and notation as IP, except for \FitDisplay{U\ge10^{300},\quad X,h\le U^{.2},\quad
 26\le x\le31,\quad N\ge U^{2x+22},\quad
 \xi=U^{-x},\quad T=\xi N/\log N.} Use \(\omega=U^{-13},\ \rho_{\rm pin}=U^{-10},\ \tau_{\rm main}=U^{-21}\), or weaker precision requirements. The geometric estimates also allow \(p_-\delta_->U^{-1.2},1/c<U^{23},\ 1/a_A\le U^{15}\). This lemma \textbf{does not} establish the stopped scalar exponents, the ordinary matching, the terminal stock or terminal order at the new inputs. All scale-specific conditions there remain separate.

\subsubsection*{1. Change the type of a bounded number of edges}

Form the exact old hull, marks and boundaries of ME with \hyperref[src:Side-exits]{Side-exits}, using its \(B(v)\) and the directional low test. Keep all old skeleton positions. At a nonboundary position require \textbf{ordinary degree} \(>e^2T\), not just \(B(v)>e^2T\), to become a hub. This retains every initial hub since \(K e^2<1\), and every demoted site has \FitDisplay{e^2T<B(v)\le T,\qquad d(v)\le e^2T.} All hull neighbours of such a site are already old. The retained hubs have exactly the same property and disjoint pendant branches as before. Use \FitDisplay{B_0=7N/(eT),\quad q_0=3N/T,\quad
 D=\left\lceil16 e^{-2}\log N/\xi\right\rceil.} Then \(B_0<eD,\ B_0<N/(10K),\ e^2T>4K^2,\ 40K^2T<\eta N/10\); at every remaining hub \(w_j\ge e^2T-q_0-2\ge2N/D\) by the original hull degree bound, even after parity leaves are paid. In fact \(\log N\le N^{.00025}\) at \(N\ge10^{22200}\) and above, so \(D\le U^{x+10.1}N^{.00025}\) and \(D(q_0+2)<N\).

For each demoted site \(v\), make \textbf{every remaining off-hull neighbour} \(a\) a new anchor, with direct link \(v\to a\), not a free pin. This costs at most \(e^2T B_0=7eN\) new anchors per guest. For the pruning count only, cut these direct links and treat the new roots \(a\) as already marked: on deleting \(a\), every remaining component of its former side branch is incident only to \(a\). In particular no component has two of these roots as attachments or one of them and another old attachment. This follows from uniqueness of the path back to the hull. Now perform the ordinary size cut, meeting insertion and branching closure in the remaining components, and the spine promotions of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC). The \(2N/K\) bound on preliminary marks \textbf{apart from the side roots} still holds: size marks cost at most \((n+1)/(K+1)\), the original meetings at most \(2q_0\), and branching closure at most doubles their sum. Preliminary bridges still number at most \(4N/K\): any component with two attachments already has its meeting, and the cut links themselves are direct. The spine promotions thus give the original special-position bound and at most \(\eta N/10\) further new anchors. Even with the \(7eN\) side roots the total is below \(\eta N\).

Restore each cut link as a genuine direct link. The root \(a\) uses the ordinary new-anchor shadow slot and direct edge from the old nonhub, with no second earlier neighbour. Its remaining descendants use the usual new-anchor rules, not the retained-hub law. Thus no new meeting, old--old link, or extra slot test has been introduced. Each such \(a\) satisfies \(B(a)\le T\), since all vertices of larger mass were on the original hull. The old nonhub charge at \(v\) can use \(d(v)\) instead of \(B(v)\): all its surviving nonskeleton edges are direct links, with \textbf{no} ordinary atom attached there. Count the incidence of each link as usual. Consequently the old nonboundary charge is still at most \(e^2TB_0\), and the boundary, meeting and side-of-meeting charges are unchanged. The actual basic-mass, link and regrouped-mass proofs of ME §2 apply, grouping the new roots by their fixed old predecessor as in \hyperref[src:Separate-shadow]{Separate-shadow}. Perform this change before selecting S leaves or P paths: the new roots count toward the already budgeted \(\eta N\) discarded parents or spoiled paths; no cut converts a direct link at such an excluded position into an unpaid path. Use the new retained hubs in the load, laws and protected colors from the outset. No pin mass for a demoted site is included. Incorporated direct links use exactly the existing direct and shadow budgets.

\subsubsection*{2. Remove multiplicity from raw concentration}

For each \textbf{nonpin} public list at the raw stage use the true pilot means as in \hyperref[src:Weighted-projection]{Weighted-projection} (WP), with absolute group range \(R/N\) before averaging, where \(R=U^2,U^4,U^8\) respectively for the main and direct means, backup, and other lists in IP. We may use these same ranges with the following oscillation calculation. Count all factors with their deterministic ceilings, whether or not a probability turns out to be zero.

At a resource \(a\), a nonraw normalized mean of ceiling \(J_a\) has oscillation at most \(J_a\) in its own raw variable. A different raw variable \(b\) affects it by at most \(5J_a p_{ab}\), where \(p_{ab}=w_j/N\) for a prospective entry between these resources and zero otherwise. Indeed the conditional color slope is at most \(J_a\) since its prescribed probability is no larger than the available vacancy share, and WP §2 bounds the one-entry intensity by \(5p_{ab}\). Each matrix row and column of \(p\) has sum at most two: at a slot use the single guest's total pin mass, at a physical pair use the total normalized hub mass at both endpoints. A raw multiplier itself needs only its own diagonal term.

In each variable-name group, sum the absolute coefficients times all factor ceilings, as in IP, and charge this product to each address in that term. Each address has a variable name as an endpoint. Thus at most two different variable-name groups can charge the same address, even when some underlying terms have repeated addresses in different summands. There are at most 20 factors per term and at most \(3N\) groups. By telescoping each product, the coordinate oscillations \(c_b\) of the full sum satisfy \FitDisplay{\max_b c_b\le 10^3 R/N,\qquad
               \sum_b c_b\le10^3R.} This uses respectively the column and row bounds for \(I+5p\). Consequently bounded differences gives exponent at least \(s^2N/(10^6 R^2)\) at tolerance \(s\), with no incidence-degree multiplier. The same telescoping in WP's \textbf{covariance} estimate uses the product of the actual ceilings: at initial separation \((P^2)_{ij}<U^{-25}\) the bias is at most \(10^5 R U^{-25}\). In particular use \(R=U^2\), not \(U^8\), for the main messages. These assertions concern the raw means only; their comparison with clipped pilot predictors and the later exposures are unchanged.

\subsubsection*{3. Numerical inputs to the IP geometry}

Take \FitDisplay{\begin{array}{ll}
 B_0\le U^{x+5.013}N^{.00025},& V_0=U^{x+5.25}N^{.0006},\\
 V=U^{x+5.95}N^{.0006},& R_h=U^{25.1}N^{.0006},\\
 A=U^{24.5}N^{.0006},& W=U^{12.5}D N^{.001}.
 \end{array}} The two \(U^{.2}\) host caps and the nonhub stop of IP give the required multiplicities as before: \(U^{.2}B_0\log N<V_0/100\), \(2U^{.2} B_0\cdot100/\kappa^3<V/100\) and \(3V+q_0V_0<U^{-16.66}N\). Every original sort conflict and changed-proposal compensator therefore meets its target, using the sharper weighted change calculation below. Use initial adjacency and \(P^2\) threshold \(U^{-25}\), with IP's same \(\varepsilon_0,\varepsilon_1\). The raw log bound above gives \FitDisplay{L+3\le U^{.03}N^{.0001},\qquad
 100(L+1)q(\ell+1)\le U^{.9}N^{.00029}} by \(16\cdot10^6(\log U)^3<U^{.1}\) and \(1.15\cdot.00025<.00029\). Thus the realized additions fit \(A/10,W/10\) and the host-host degree is below \(R_h\) since adjacency is bipartite. Use all IP per-step tolerances. For nonpin raw concentration §2 gives exponent at least \(N^{.999}/U^{47.5}>N^{.02}\); the same conclusion holds after the raw step by the smaller conditional read counts, including the \(U^{.9}N^{.00029}\) factor (the largest squared scale is \(U^{46.6}\); allow \(U^{48}\) in the denominator there). Raw pin groups have range at most \(U^2/N\), so \(N^{.999}/(U^{25}V)>N^{.02}\) suffices for them. The stopped pin calculation still gives \(N^{.998}/(U^{27}D)>N^{.09}\). All the drift and auxiliary-list estimates of IP remain in force.

The tight erasure and small-set checks are \FitDisplay{\begin{aligned}
 W/N&\le U^{-25.30},&
 AD/N&\le U^{-13.33},&
 V^2/N&\le U^{-9.99},\\
 20q U^{.2}B_0/N&<d_*/10,&d_*N/D&>N^{.04},&
 d_*&=U^{-32}N^{-.001}.
 \end{aligned}} For example \(x+22.6-(2x+22)\cdot.99875<-25.30\) at \(x=26\) and decreases; \(2(x+5.95)-(2x+22)\cdot.9988\le-9.9992\). Thus all IP §2 message and pre-injection pin tolerances hold. In particular the weighted erasure argument pays \(10^5 U^{1.1}(U^{-30}+AD/N)<U^{-10.2}\); the earlier small-branch clustering has not been costed by the maximum possible weight at all incident names.

For (DS) use \hyperref[src:Host-balls]{Host-balls} §3's proposal tests with \(U^{-16.66}\) instead of \(U^{-19.6}\) and deviation threshold \(U^{-16.6}N^2\) instead of \(U^{-19.5}N^2\). The same moment pays every test, and the normalizing cost is below \(U^{-13.9}\) since \(3(.2)+2-16.6+4/300<-13.98\). Independent guest tolerance \(U^{-17}\) and the direct means are unchanged. Finally \FitDisplay{400XU^2[100(V+1)(R_h+1)+8NK^2/T]/N<U^{-14.5};} for the first term \(26+5.95+25.1+2.2+.0012\cdot74+5/300<59.5\), and the second term uses \(8NK^2/T\le U^{x+20.1}N^{.00025}\). All the individual geometric fractions are below \(U^{-15}\) and the saturation allowances of \hyperref[src:Global-links]{Global-links} are available.

Use IP §3's absolute pin argument without alteration. In IP §4, \(C_*\le10^3 UV/a_A+10W<U^{-25}N\) since \(1/a_A\le U^{15}\); in S use the version without this multiplier. The two integrated pressure losses and the (T2) comparison therefore fit. For the parity and mask checks \(2H+4V^2\le1604V^2<p_-\delta_-N/1000,\ N^{.4994}>U^{x+7.2}\), and \(400U^{23}V\log N<N\). These and the original \(H=800V^2\) imply the remaining (DE) bounds and parent Hall comparison exactly as in IP. This proves only the stated changes to the exposure and geometry. \(\square\)
\subsection{Read the Actual Support of Direct Spokes}\label{src:Direct-support}
\noindent\emph{Archival source: }\nolinkurl{proof/Direct-support.md}\par\smallskip\noindent\emph{Read the actual support of direct spokes}\par\smallskip
Use \hyperref[src:Local-messages]{Local-messages} (LM) with unchanged ordinary and backup separation laws and prescribed-position scopes, the paired P tests of \hyperref[src:Mate-pilots]{Mate-pilots} and the S law. This is just the geometry/public/entry comparison. The stopped scalar and actual link bounds, matching, paired terminal demand estimates and terminal size hypotheses are \textbf{separate}; neither row asserts these. In particular the second row can lie below a previously sufficient S order.

Assume \FitDisplay{U=10^{224},\quad x\in\{8,9\},\quad r=x+19,\quad N\ge U^r,\quad
 v=\log N\le N^{.00070},\qquad 100\log U<h\le X\le U^{.188}.} Indeed \(\log_{10}(6048\log10)<4.15\). Use LM's constants with \FitDisplay{\eta=U^{-\alpha},\quad 4.70\le\alpha\le5,\quad
 e=\eta/1000,\quad K=\lceil100/\eta\rceil,\quad \bar K=\lceil100U^5\rceil,
 \qquad T=U^{-x}N/v.} Use the three true auxiliary physical probabilities \(10^{-120}\) per color in \textbf{both} laws, inside the mutable part, with unchanged immutable protection and genuine conditional load assumptions. Write \(Y=10^{120}<U^{.536}\) for these reciprocals. The independent upper envelope used for structural comparisons may of course be larger; in the following range calculations use \textbf{actual} reciprocals. Take \(|F|\le U^{.60}\) for the exceptional host set, \(1/a_A<U^4\) in P and surplus at least \(U^{-6}\) on pins, with all other load, normalized marginal and joint eligibility hypotheses supplied separately.

\subsubsection*{1. Counts}

Take LM's \(q_0,B_0,D\) and \FitDisplay{(V_b,V,R_h)=(U^{x+.25},U^{x+5.25},U^{13.175})N^{.0015}.} All original-hub size inequalities there persist, with \(B_0\le U^{x+5.018}v,\ D\le U^{x+5.019}v\). Use \(e^2T\ge8K\), not \(4K^2\), for the mass count. We have \(K/T,B_0/N<U^{-13.95}\), \(q_0+2U^{.2}q_0^2<U^{-9}N\), \(5V+q_0V_b<U^{-9.60}N\), and \(V/N<U^{-13.70}\). Keep LM's separate first-crossing charge requirements and no linked-pair saturation.

Use \(U^{-13.05}\) in the initial two-step thresholds and \(\epsilon_0=U^{-12.90}N^{-.0002}\); take \(A=U^{13.143}N^{.00030}\). Then \(4U^{13.05}+A+2<R_h<V/10\). Retain LM's exact \(\epsilon_p,\epsilon_1,A_p,W\). The quadratic pilot and the indexed drift calculation hold with \FitDisplay{1000U^{20}N^{-8}<U^{-195},\quad L+3\le U^{.03}N^{.0001},
 \quad 603(\ell+1)\le U^{.240}N^{.00007},\quad
 100(L+1)q(\ell+1)\le U^{.64}N^{.00081}.} In the last bound \(1.15(.00070)<.00081\). The ratios \(A_pD/N,W/N,C_*/N\) remain below \(U^{-6.250},U^{-7.508},U^{-7.46}\) respectively, using \(7.702+5.019+.001(28)-19=-6.251\) and \(6.444+5.019+.001(28)-19=-7.509\).

\subsubsection*{2. The high-range direct terms}

Keep the LM §2 count of normalized lists. In particular the remaining anchor-variable tests with a normal physical edge have at most one earlier direct tag (meetings are exceptional primaries). Their range before division by \(N\) is at most \(2X^4Y\); guest-variable lists use \(100X^5\) with fixed physical factors outside. Both ranges are below \(U^{1.30}\). For the anchor-variable lists with two or three direct tags, the only possible nonraw factor is the shadow. This is the classification in Quadratic-pilot §2: the (A) denominator has at most two incoming direct tags, and the upper comparison at a predecessor can append a direct tag to the queried host. The larger three-tag comparison is upper only. The corresponding ranges are \FitDisplay{R_2=2X^3Y^2<U^{1.64},\qquad R_3=2XY^3<U^{1.80}.} One additional observation reduces the \textbf{later} variance of these last two lists.

For every fixed tuple of \(k=2,3\) distinct direct names, count the labels having all \(k\) required raw auxiliary subcolors. Include only labels outside that tuple; we may enlarge the actual list to all these labels. For each label the probability is \(Y^{-k}\). The physical pairs for two different such labels are disjoint, so even in the paired P law the count is bounded by the sum of independent bits of that probability on \(N\) labels. Thus with failure at most \(\exp(-N/(3Y^k))\) per tuple it is \(\le2N/Y^k\). This holds simultaneously for the possible fixed names, not just names chosen before subsequent stages. It uses no conditional statement about the raw shadow; the latter's predictor is treated by the original oscillation bound before this estimate is used.

At the raw exposure retain the full ranges \(R_k\): the one-variable shadow has exact factorization with the distinct raw multipliers by the disjointness hypotheses, and the paired oscillation pays its factor two. The raw exponent at tolerance \(U^{-11.60}N^{-.0002}\) is \(>N^{.999}/U^{26.90}>N^{.002}\), using \(2(11.60+1.80)=26.80\); there is \textbf{no} merge read factor in the initial raw bounded-differences test. At every subsequent exposure, count only these nonzero labels: the direct colors are already fixed. The squared ranges then sum to at most \FitDisplay{\frac{2R_k^2}{N Y^k}\le\frac{U^{2.23}}{N},} using \(8X^6Y^2,8X^2Y^3<U^{2.23}\). This is for an anchor-variable sum with one term per label; the fixed-slot coefficients and the predecessor weights of the stopped test are not part of this public test. Apply the same conditional read inequality; the weights before each exposure are fixed even though the graph locations within a layer need not be. This is a conditional estimate on already observed raw bits, never a conditioning on a later successful placement. No direct tag in a pin list is being replaced by its unconditional mean here.

\subsubsection*{3. Accuracies}

Use per-exposure tolerances \(N^{-.0002}\) times \FitDisplay{U^{-11.75},\,U^{-10.70},\,U^{-11.90},\,U^{-4.5},\,U^{-11.60}} for regular main, exceptional main (including the single entrance), pure direct, uniform backup and remaining nonpins. The regular and exceptional ranges are \(U^{.564},U^{1.94}\), pure direct at most \(2Y\) and uniform backup at most \(U^4\). In the remaining group use §2. Thus \(2(11.60+1.30)+.64=26.44\) bounds the squared-range power including the full read coefficient, apart from the just-treated separate raw estimate. The remaining exponents exceed \(N^{.998}/U^{26.60}>N^{.01}\); allow the doubled raw cost in P. For nonpin terminal products of raw indicators keep the entrance and witness bounds as in LM, with their own tolerances.

With multiple nonraw addresses in the remaining anchor or guest groups the range is at most \(U^{1.30}\), since the two- and three-direct terms have only one nonraw address. The initial bias and merge drift \FitDisplay{10^5 R U^{-13.05},\qquad800(L+1)R\epsilon_0} are then below \(U^{-11.72}\) and \(U^{-11.55}\), respectively. With a single nonraw address use the exact prediction identity. Sparse omissions are at most \(10^5(100X^5+2X^3Y^2)V/N<U^{-12}\) in two-sided averages, with the positive three-direct numerator handled as in LM. Thus \(\omega_g=U^{-11.5}\) still works. Pure direct means retain \(U^{-11.68}\), and uniform backup has error below \(.01\), keeping all earlier-label restrictions and additional tag means.

Use the two bounds with \(R=U^{.564},U^{1.94}\) for ordinary main. The LM omissions \(100R(K+20V)/N\) remain below \(U^{-13.10},U^{-11.72}\). Consequently the local errors \(U^{-11.55},U^{-10.5}\) and once-only \(U^{-6.45}\) still apply, the last with LM's \(W\) and \(\epsilon_p\). This retains \(\tau_{\rm main}=U^{-11.4}\), with \(8\bar K X^6\) only in this restoration. S raw-indicator helper and request comparisons keep their original weaker entrance, with \(\epsilon_p\) unchanged. Keep the same all-orders, distinct-atom and backup conventions as LM.

For pins retain LM §3 without changing thresholds. The actual normalized ranges only decrease, and \FitDisplay{\frac{N^{.999}}{U^{13.48}V}>N^{.005},\qquad
 \frac{N^{.998}}{U^{13.75}D}>N^{.004}.} At \(x=8\) the exponents on \(U\) are at least \(.2025,.1581\); at \(x=9\) they are at least \(.200,.1554\). The erasure tests still have \(20qU^{.2}B_0/N<d_*/10\), \(d_*N/D>N^{.02}\) at \(d_*=U^{-12}N^{-.001}\). The stronger ideal cancellation bound \(10^7 U^{4.2}V/N<U^{-9.4}\) persists, as do the grouped direct erasure proof and mixed drift (using \(\epsilon_1\), not \(\epsilon_0\)). Thus the same \(\rho_0,\rho_D,\rho_E\) and restored pin budget \(U^{-4.74}\) apply.

\subsubsection*{4. Remaining scales}

The unweighted sparse fraction remains below \(10U^{-13}\) and the weighted fixed-ball expression in LM §4, using \(Y\), is below \(U^{-11.90}\). In the (T2) centered test take \(U^{-9}N\), at the final scale only, since \(18+2+6(.188)+5+6/224<.98(27)\); its allowance \(U^{-6.8}\) is unchanged. Use old independent smoothing at \(U^{-11.6}\), with per-guest range \(100X^3Y^2/N\), hence exponent \(>N/U^{26.65}>N^{.01}\). Even LM's single (DS) budget, using \(Y^2\) and these ordinary and pure direct powers, gives \FitDisplay{10^4X^3Y^2
 (U^{-7.66}+10^6Vv/N+V/N+U^{-11.6}+2U^{-11.68})< U^{-5.97}.} Keep the preliminary \(U^{-7.65}\) on the same nonexceptional old terms. The reverse loss \(3(T/N)V(V+R_h)/N\) is below \(U^{-8.40}\); the distinct forbidden-domain term \(3T|F|/N<U^{.60-x}\) uses its own bound. The grouped and late-secondary exponents exceed \(N^{.13}\) as \(23+5/224,\ 14+2+12(.188)+5+6/224<.87\cdot27\). This proves only the conditional geometry and exposure assertions. \(\square\)
\subsection{Filter the Earlier Anchor and Both Endpoint Rows}\label{src:Earlier-anchor}
\noindent\emph{Archival source: }\nolinkurl{proof/Earlier-anchor.md}\par\smallskip\noindent\emph{Filter the earlier anchor and both endpoint rows}\par\smallskip
This is the height-fourteen extension of \hyperref[src:Raw-slot-witness]{Raw-slot-witness} (RSW). Use \hyperref[src:Endpoint-holes]{Endpoint-holes} (EH), including its genuine ordinary, missed and signed test assumptions; retain the actual physical, backup and optional-slot hypotheses of RSW at the new rates. This does not supply the separate application of the decaying accepted-secondary tests, the bulk pressure or the terminal relative comparisons.

Here \(U=10^{224}, U^{14}\le N\le10^{8100}\), \(5.07\le x\le5.90,\ 2.90\le w\le2.965\), \(K<U^{2.974}, B<U^{2.976}, \zeta=10^4 U^{-w}\), \(X=8.5\cdot10^{41},Y=10^{85}\), \(\nu=U^{-2.201},d=2.171,\ a=10^{-481}\). Use \(Q\) for the original raw graph at \(p-2a\), \(p_-=1.12\cdot10^{-84}\le p\le2.112\cdot10^{-83}\), \(\Gamma=10^{-343}\). The preliminary larger neighborhood has size at most \(U^{-2.20}N\) per host, and earlier sparse costs, apart from the separate link/secondary charges below, are at most \(10 U^{-3.35}N\).

\subsubsection*{1. Genuine raw losses}

Use the actual RSW reference-side lists and original bit conventions, \(h=k-1,\ b=p^h u,\ B_*=\Gamma p_-^{h+1}u/10^3\). Here \(u\) is the product of the retained free fractions; their actual raw bits, merged where required, are included in \(R_*\). The simultaneous upper list estimate RSW (1) still holds, also with normalized direct tags replacing the backup tags: \(bN/Y^3>N^{.80}\). Prelist all such instances at the raw experiment, with the same omitted fixed indices and singleton, and retain any subset of the companions. When a chosen direct or backup address coincides with a companion, \textbf{remove the companion}, never multiply independent probabilities for it. The remaining extra tags are at distinct addresses. For charging real previous direct edges use the same raw upper lists with direct masks, prior to further erasures.

The weighted calculations and stopped opportunities through RSW §1 are valid: \(400XY U^{-2.20}<10^{-360}\ll p_-^3\), \(96XY^2K/T<1,\ XY^2(3\nu+4U^{-d})<1/4\). The two receiver exponents exceed \(N^{.54}\), since \FitDisplay{.46(14)>2.201+2.974+.188+2(.38),\qquad
  .46(14)>2.171+2.975 .} As in EH, \(2.2\cdot10^5\nu<.042U^{-d}\). Every coefficient in RSW (2), after removing \(b\), is below \(10^{-442}\), whereas \(\Gamma p_-(p_-/p)^h/10^7>10^{-439}\). The same bad-parent compensator \(6hKXY^2/N\) per unit \(N\) is below \(B_*/10^4\). Keep the step and atom-start proofs of RSW with the genuine missed-atom comparison, not a condition on future success.

For \(h\le2\), the old deterministic fallback \(3(h+2)\zeta<B_*/4\) holds: even at \(h=2\), \(u\ge\delta_- =.5\cdot10^{-40}\) and \(B_*>7\cdot10^{-639}\). For \(h=3\) there are no slot requirements. Make the following replacements of that fallback.

\begin{itemize}
\item
  \textbf{Previously paid direct links.} The fixed center is \(x_0\) and the other end is called \(t\). A direct link paid at a new-anchor placement uses one or two earlier direct contacts, the normalized shadow, and the ordinary leading marginal. Its conditional point upper bound is \(4XY^j/N\) with \(j\le2\) earlier direct contacts, including the true stopped denominator. Old internal skeleton costs are in the sparse bound. If \(x_0\) was earlier and \(t\) is being placed, one of the contacts is \(x_0\), whose address is distinct from all companions. At most one other contact can clash. Keep any two nonclashing companions; the raw upper test with the \(j\) additional direct colors gives conditional probability at most \(32 Xp^2\). At most \(3\zeta N\) such link trials occur by the actual across-guest incidence cap at \(x_0\) through the stop. If instead \(x_0\) is being placed, at most \(8p^3 N/Y\) earlier labels \(t\) satisfy the three companions and the required direct color at \(x_0t\). At each such label there are at most \(3\zeta N\) earlier link incidences. Thus the compensator is at most \(96XYp^3\zeta N\), by the two-contact point bound. The two contributions have step jumps at most two, including the step at the first crossing. These counts concern links to already placed contacts only; a later direct edge is charged at its own later trial.
\item
  \textbf{Actual earlier contacts in backup.} In the second case of \hyperref[src:Witnessed-repairs]{Witnessed-repairs} §2 keep the \(3(h+1)\zeta N\) bound on exceptional \textbf{opportunities}, not on successes. In particular if \(x_0\) is the earlier secondary, charge there regardless of the ordinary parent; otherwise a repeated address requires another earlier secondary at one of the companion centers. At the trial assigning \(t\) there is only one other earlier contact besides \(x_0\), since a first position is a root and double attachments have been eliminated. Drop at most one companion and use two nonclashing companions as above, now with the backup colors. The conditional probability is at most \(16Xp^2\); the exceptional compensator is at most \(192Xp^2\zeta N\), with a unit jump.
\end{itemize}

Each of these extra compensators is below \(10^{-730}N\). The exponential chord at the reciprocal jump and threshold \(B_*N/40\) pays all polynomial unions, just as for RSW (2). Require the separately tested \textbf{accepted} secondary loss at both orientations on each actual qualified support to be at most \(B_*N/10\) in total, including the case \(h=0,u=1\). No anchor-side accepted-secondary use is paid by an unfiltered link count at \(h=3\). These bounds and the preceding sparse costs give the true one-sided loss \(<B_*N\) of \hyperref[src:Wider-masked-entry]{Wider-masked-entry} §3. For the unfiltered degree use separately an accepted secondary bound \(10^{-490}N\) at \(h=0,u=1\), the full anchor bound \(3\zeta N\), and the actual base repair comparison: \FitDisplay{10U^{-3.35}+3\zeta+10^{-490}+2\nu+2U^{-d}<10^{-485}.} This last estimate is one-sided only. The genuine immutable witness is unchanged.

\subsubsection*{2. The extra upper graph in the marked row}

Use the coupling of \hyperref[src:Height-22]{Height-22} §4, preassigning independently the uniform for the supplementary physical omission test even at unused addresses. Thus \(Q^+=Q\cup\{e:\xi_e\le2Xa\}\) has independent edges with mean \(p_+=(p-2a)+(1-p+2a)2Xa\le p+2\cdot10^{-439}\). The assignment of these uniforms to actual unprotected, vacant physical edges uses exactly the old conditional law. Keep the original (P3) row of \hyperref[src:Path-tilt]{Path-tilt} on \(Q\), and prelist the same row also on \(Q^+\). It uses the \textbf{slot}, not the final physical tag. In the public estimate the eligible fixed center is not a hub image of the row guest, so the original raw bit of the tested edge and the pin-intensity bits at the slot are separate, as in the original (P3). For the additional part freeze the original raw bits, preliminary pins and baseline slot colors before the final physical uniforms. Then the summands with factors \((1-1_Q)\) and the preliminary normalized normal slot are fixed coefficients bounded by \(X\), and the additional Bernoulli bits have mean \(2Xa\) independently over the row. A deviation of \(10^{-800}N\) on the unscaled row has exponent greater than \(10^{1400}\). Combine the original row, the unweighted slot test, and this centered comparison. Use the same actual erasure and marked fractional estimates separately; at no point average a final physical tag jointly with its own uniform.

Consequently, given the ordinary fractional row estimates with error \(<10^{-482}N\), the extra row has the same comparison to \(p_+h_iN\) up to twice that allowance. The EH signed and missed tests cost at most \(2\nu N\) per actual row. Thus one may use \(10^{-481}N\) relative to each row's \textbf{own} raw density at \(h_i\le4\cdot10^{-42}\), and pay the separate shift \(2Xa h_i\le6.8\cdot10^{-481}\) when comparing to \(ph_i\). The additional actual holes on \(Q^+\) are bounded by EH §3, and original losses on \(Q\) by §1 above.

\subsubsection*{3. Signed and repaired marked columns}

For every retained A4 column, prelist the slot tests with the real raw coefficients, including the paired zeros and collapsed indices of \hyperref[src:Paired-bulk]{Paired-bulk} §4. Use the genuine endpoint law, maximum \(2X/N\) per position at the tested site, and the original group and row counts. The initial active marked payments divided by \(N\) are bounded by \(10^{-40}\) on \(J_0,J_2\) and \(10^{-225}\) on \(J_1\): indeed the total number of endpoints is at most \(4\cdot10^{-42}\lambda_+N^2\) in the first comparison, \(2\sigma_{1,+}^2N^2\) in the second, where \(\lambda_+=8\cdot10^{-43},\ \sigma_{1,+}=2\cdot10^{-135}\).

Apply the proof of \hyperref[src:Rare-marked-slots]{Rare-marked-slots} with the auxiliary stop of \hyperref[src:Decaying-companions]{Decaying-companions}. Write \(\epsilon=10^{-540},10^{-670}\) respectively. For each test stop the active martingale at \(H_j>H_0+\epsilon N\), retaining the crossing round. Use both unit and endpoint discounts \(S_k/S_{j+1}\). The active variance is at most \(32J\lambda B^3(H_0+\epsilon N)\); the accepted variance is at most \(600J\lambda B^2N\), both jumps at most \(8B^2\). Here \(32J\lambda B^3<U^{8.95}\) and the second coefficient is below \(U^{5.98}\); even the tighter tolerance has both exponents greater than \(10^{12}\) by \(3136-8.95(224)+225-1340>16\). Keep the actual auxiliary truncation and prefix unions. The unweighted centered prefix with nonpositive active drift excludes a crossing. As in Rare-marked-slots, put \(D=\sum_j d_j/s_j\) with its same pair correction \(d_j\). Then \FitDisplay{D\le16(2b_H+B^2b_L)/S_J<U^{-2.25},
 \qquad h'=H_0/N+\epsilon/S_J .} The discounted comparisons and telescoping therefore give \FitDisplay{|A_J-H_0|/N \le 2\epsilon+
      2h'(S_J+\beta_0/.18+D+2B\lambda)
       <\begin{cases}10^{-530}&(J_0,J_2),\\10^{-665}&(J_1).\end{cases}} These are actual marked payments of accepted assignments, not all proposals touching the slot.

For missed atoms keep the endpoint coefficients \(m_A W_i(y)\) of \hyperref[src:J1-small-support]{J1-small-support} §2, now on both families, with \(m_A\) counting their marked positions in the atom. The total normalized by \(N^2\) is below \(10^{-40},10^{-225}\), respectively, by the same count and \(W_i\le X\). Divide by the corresponding bound times \(N\); \(KX/(10^{-225}N)<1\). The translated unit tests gain a factor \(\nu\), and the actual parent-integrated point estimate \(8W_i(y)/N\) applies through the entered atom stop. Thus the compensators are at most \(8\nu N\) times the respective bound. The chord with jump \(K\) gives actual payments \(<10^{-529}N,10^{-665}N\) simultaneously. Keep separate the fractional prediction, real paired requirements and conditional trimming. \(\square\)
\subsection{Earlier Positions at the First Shorter Clock}\label{src:Earlier-short}
\noindent\emph{Archival source: }\nolinkurl{proof/Earlier-short.md}\par\smallskip\noindent\emph{Earlier positions at the first shorter clock}\par\smallskip
Use \hyperref[src:Earlier-anchor]{Earlier-anchor} (EA) with the actual laws and exposures there, \hyperref[src:Raw-slot-witness]{Raw-slot-witness} (RSW), and the first row of \hyperref[src:Shorter-clocks]{Shorter-clocks}, including its genuine missed-set, signed, offer and opportunity hypotheses. This note does \textbf{not} infer a later-selected missed-set estimate, nor any accepted secondary comparison from an exposure mean. Here \FitDisplay{U=10^{224},\quad U^{13.4}\le N\le10^{8100},\quad
 T=U^{-4.94}N/\log N,\quad w=2.78,\quad
 \zeta=10^4U^{-w}=10^{-618.72},\quad K<U^{2.789}.} Keep \(X=8.5\cdot10^{41},Y=10^{85}, a=10^{-481}\), \(\nu=U^{-2.201},d=2.171\), the genuine raw P laws and both reference halves of EA, with \(|Q_1(y)|\le U^{-2.20}N\) and the previous sparse bill \(10U^{-3.35}N\) apart from the explicitly charged edges. Write \(h=k-1,\ b=p^h u,\ B_*=\Gamma p_-^{h+1}u/10^3\) as in EA. A raw upper test is always on the actual addresses; if two of them coincide, retain just the one filtering factor specified below, never a product of nominal probabilities.

\subsubsection*{1. Both three- and four-factor tests need filtering}

RSW (1) including the direct additions in EA still applies: \(bN/Y^3>N^{.80}\), with the same fixed-index exceptions. Include each of its sublists and the corresponding sublists obtained by omitting companions. For receiver and missing weights use EA §1; in particular \(400XYU^{-2.20}<10^{-360}\), \(96XY^2K/T<1,\ XY^2(3\nu+4U^{-d})<1/4\). The two receiver exponents exceed \(N^{.54}\) since \(.46(13.4)>2.201+2.789+.188+2(.38)\) and \(.46(13.4)>2.171+2.791\). The four RSW (2) costs divided by \(b\) are all below \(10^{-442}\), including \(48XY\zeta\). This is below \(B_*/(10^4 b)\), and the original bad-parent cost \(6hKXY^2/N\) is below \(B_*/10^4\).

For \(h=0,1\), \(3(h+2)\zeta<B_*/4\): the smaller budget is at least \(3\cdot10^{-595}\). For \(h=2,3\) apply the alternative proof in EA §1, \textbf{also when one raw free mask is present}. It suffices to drop this mask for these extra exceptions. With fixed host \(x_0\), at the direct trial placing \(t\) there are at most two earlier contacts, one the prescribed \(x_0\). Hence at most one of the other \(h\) companions clashes. Restore all other restrictions from above, retaining \(h-1\) nonclashing companions and all the required direct colors. The cost at the trial is at most \(32Xp^{h-1}\), and there are at most \(3\zeta N\) such trials through the stopped link test. When instead placing \(x_0\), retain all \(h\) companions on the earlier \(t\) together with the required direct color at \(x_0t\). There are at most \(8p^h N/Y\) such earlier labels, each with at most \(3\zeta N\) relevant link incidences; use the conditional point price \(4XY^2/N\). This costs \(96XYp^h\zeta N\). In the corresponding earlier-contact exceptions of the actual backup, keep \(h-1\) nonclashing companions at the trial assigning \(t\) with all the backup contacts. The allowance at a trial is \(16Xp^{h-1}\), on at most \(3(h+1)\zeta N\) opportunities including every case with \(x_0\) itself secondary. These estimates hold at the original times through first crossing, not conditional on a final list of trials being realized.

Each of these extra compensators divided by \(N\) is below \(10^{-652}\) at \(h=2\) and \(10^{-730}\) at \(h=3\). Indeed \(p\le2.112\cdot10^{-83}\), while \(B_*\ge7\cdot10^{-639}\) and \(B_*\ge10^{-682}\), respectively. Use the same EA chords at \(B_*N/40\) with jumps at most two. Require the separate two-orientation accepted-secondary comparison with actual total budget \(\min(B_*/20,4\cdot10^{-489})N\) on each support. Thus the total genuine loss is below \(B_*N\) on every qualified support. For the unweighted raw lower comparison one also has \FitDisplay{10U^{-3.35}+3\zeta+4\cdot10^{-489}+2\nu+2U^{-d}
      <10^{-485}.} All of this is one-sided, on \(Q\) itself.

\subsubsection*{2. Keep the upper law and the column inputs separate}

Repeat the additional EA §2 test on \(Q^+\), with the same independent supplemental physical uniforms after the raw, pilot and preliminary slot experiment. At scale \(10^{-800}N\) on the row of bounded coefficients \(X\), the exponent exceeds \(10^{1250}\) since \(13.4(224)-1600-2\log_{10}X>1317\). Apply the fractional tests separately against both row laws, and \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits} for the real classifications and holes. The allowance \(10^{-481}N\) in EA at each own density and its separate density shift are unchanged when each initial error is \(<10^{-482}N\).

For the separate A4 tests prelist \(\sum_{i\in J}G_i(y),\sum_{i\in J}W_i(y)\le2\lambda_+N\) for \(J=J_0,J_2\) individually, with the preliminary upper normal and backup tags and \(\lambda_+=8\cdot10^{-43}\). These are the original single-label tests with the fixed guest masks restricting the coefficients (mean at most \(\lambda_+N\); use the public absolute error \(<\lambda_+N/2\)). Retain the one-position bound \(2G_i(y)/N\) at each designation, using the prelisted unit destination and the same genuine continuation-one estimate. Thus, per listed group with \(h_i\le4\cdot10^{-42}\), the initial classified mass per \(N\) is at most \(4\lambda_+\max h_i<2\cdot10^{-83}\) and the missed-test coefficient sum per \(N^2\) before multiplication by \(\nu\) is at most \(2\lambda_+\max h_i\). On \(J_1\) use EA's \(10^{-225}\) bound for both. These are inputs to the separate signed and repaired column comparison, not an estimate on a family defined by future survival. \(\square\)
\subsection{Conditioning on the Direct Spoke Colors at Height 24}\label{src:Early-directs}
\noindent\emph{Archival source: }\nolinkurl{proof/Early-directs.md}\par\smallskip\noindent\emph{Conditioning on the direct spoke colors at height 24}\par\smallskip
This is a conditional exposure improvement to \hyperref[src:Height-seven]{Height-seven}, retaining the conventions and duties of \hyperref[src:Three-scales]{Three-scales}. Use \FitDisplay{U=10^{224},\quad x=7,\quad N\ge U^{24},\quad v=\log N\le N^{.0008},
 \qquad X=8.5\cdot10^{41},\quad Y=10^{120}.} Here \(\log_{10}(5376\log10)<4.10<5376(.0008)\). Allow \(4.45\le\alpha\le4.735\) in the geometric estimates only, and retain the same actual \(\eta,e,K,T=U^{-7}N/v\), true auxiliary colors on both branches, fixed stock and normalized support assumptions as in Height-seven, pin surplus \(U^{-5}\), and all genuine centered and first-crossing tests. No change is made to actual assignment support, the earlier-prefix rules, marked or ordinary token payments. In particular this proof is not an inference of a matching, scalar transfer or local threshold.

\subsubsection*{1. Counts}

Use \(B_0,D\le U^{11.754}v,\ q_0=3N/T\), and \FitDisplay{(V_b,V,R_h)=(U^{7.25},U^{12.12},U^{12.08})N^{.0017}.} As in original-hub insertion these absorb \(U^{.2}q_0v,U^{.2}B_0v\) with slack. We have \(K/T,B_0/N<U^{-12.20},\ e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\). Further, \FitDisplay{q_0+2U^{.2}q_0^2<U^{-9}N,\qquad
 5V+q_0V_b<U^{-9.60}N,\qquad V/N\le U^{-11.8392}.} These are for the original-hub case without pair saturation. Keep the pilot and layer length bounds of Height-seven, including \(U^{.64}N^{.00093}\) for the full later read factor. Only \(1000U^{20}N^{-8}<U^{-171}\) is needed. With the same \(U^{-12}\) initial host threshold use the indexed drift choices \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-6.50},U^{-11.80},U^{-5.50}/D)N^{-.0002},
 \qquad (A_p,A,W)=(U^{6.742},U^{12.043},U^{5.744}D)N^{.00030}.} The old indexed count gives \(4U^{12}+A+2<R_h<V/10\) and \FitDisplay{A_pD/N<U^{-5.477},\qquad W/N<U^{-6.475},\qquad C_*/N<U^{-6.43}} using \(6.742+11.754+.00110(24)-24=-5.4776\) and \(a_A^{-1}<U^4\) in P.

\subsubsection*{2. The direct lists}

We detail the \textbf{public list} cost, not the maximum of the full stopped summands. The lists are still predeclared for every possible fixed tuple. Use the same inventory as Direct-support §2, and retain only the estimates used by the callers.

\begin{itemize}
\tightlist
\item
  A remaining test without any direct color has range at most \(U^{.96}\) before division by \(N\): use \(100X^5\) for guest groups, and \(2X^4\) for anchor-variable sums with a shadow, a conditional one- or two-position coefficient, and an optional normal physical tag. Here and below this inventory excludes the separately counted tree messages and uniform backups. With \textbf{one} direct factor use the old \(2X^4Y<U^{1.30}\).
\item
  With \textbf{two} direct factors at a variable new anchor, the needed range is \(2XY^2<U^{1.27}\). Indeed if both are incoming, this is the (A) denominator with multiplier \(O_0(u)U_i(u)\). A meeting was already excluded from ordinary averaging of its offspring with transition coefficients: the exceptional mass and the actual first-edge charge are handled separately in the stopped argument. In the predecessor use of Separate-shadow §2 (3), the coefficient on the child at the tested host and the optional slot are \textbf{outside} the predecessor average. The only variable factors in that average are the predecessor's pivot \(O_0(u)U_i(u)\), its incoming direct factors, and the further direct to the child. Thus one incoming factor gives the same \(2XY^2\) range; two give \(2XY^3<U^{1.80}\), for the already one-sided three-direct comparison. This classification also covers the link compensator and the comparison weighted by an optional backup slot. Late-secondary (1) uses no earlier direct at a nonmeeting secondary. An ordinary primary in the other variable-anchor tests, including an internal edge test, has at most one earlier direct, with any other variable physical factor \textbf{normal}, not direct. The only surviving two-fixed-old factors use the separate delayed-label smoothing below.
\end{itemize}

For the raw stage of the three-direct test fix its three centers \(z_1,z_2,z_3\) and its guest \(i\). Omit variable names among the centers. All centers are nonhub images \textbf{for this guest}, by the tested admissibility; no proposed term with a center at a hub of this guest is needed. In the true raw mean of the shadow at \((i,u)\), the only raw physical bits read are on pairs \(\{x_h,u\}\) with \(x_h\) a hub image of \(i\). The raw direct marks on \(\{z_j,u'\}\), for \(u'\) outside the centers, are therefore disjoint from \textbf{the entire vector} of these shadow means over the permitted \(u\). The own-slot raw variables, including the paired copies in P, are different resources. This is a statement about the true raw means (Weighted-projection §2), not the clipped pilot or realized shadows. Keep the latter comparison as in Height-seven.

Thus after revealing this vector the product of the three raw direct tags at each \(u\) is a \(Y^3\)-multiple of a bit of probability \(Y^{-3}\), independently for different \(u\). Use the pre-erasure raw subcolors, with positivity in the upper estimate. Center the resulting weighted sum conditionally, with weight at most \(2X/N\). Its variance is at most \(4X^2Y^3/N\), its jump at most \(2XY^3/N\). For the remaining vector sum after taking this mean, the original raw oscillation calculation uses just the range \(2X\), including the paired doubling. This proves the stronger raw bound below and does not assert independence of final labels. Only this three-direct term requires the extra conditioning.

At subsequent stages use the support count of Direct-support for \textbf{one, two, or three} direct tags: for a fixed tuple of \(k\) centers at most \(2N/Y^k\) candidate labels have all the required colors, outside events of probability \(\exp(-N/(3Y^k))\) per tuple. The same argument with \(k=1\) uses just one raw bit per label. Thus the conditional squared ranges in these three cases sum to at most \(U^{2.23}/N\), using \FitDisplay{8X^8Y,\quad 8X^2Y^2,\quad 8X^2Y^3 < U^{2.23}.} Read costs are unchanged. These support bounds are used \textbf{after} the raw draw; the preceding raw argument has its own separate tail bound.

\subsubsection*{3. Tolerances}

Take per-stage errors \(N^{-.0002}\) times \FitDisplay{U^{-10.94},\quad U^{-9.50},\quad U^{-10.80},\quad
 U^{-4.30},\quad U^{-10.47}} for regular main, exceptional main, pure direct, backup and remaining nonpins, respectively. For raw three-direct use half the last tolerance in each of the two comparisons. Outside that case the full raw remaining-list range is \(U^{1.30}\) and \(2(10.47+1.30)=23.54\). For later stages the largest exponents in squared estimates including reads are bounded by \FitDisplay{\max\{2(10.94+.564),2(9.50+1.94),2(10.80+.54),2(4.30+4),
                         2(10.47)+2.23\}+.64=23.81 .} Thus the exponents exceed \(N^{.998}/U^{23.90}>N^{.001}\) with the same constants and the paired factor two. The raw three-direct conditional Bernstein exponent satisfies this also, since \(4X^2Y^3<U^2\); the direct-mean oscillation is smaller.

For the remaining nonpins, use \(R\le U^{1.30}\) for every product with two or more nonraw factors. The raw bias \(10^5R U^{-12}\) and drift \(800(L+1)R\epsilon_0\) are below \(U^{-10.67},U^{-10.457}\). A single nonraw prediction retains the separated exact identity. All sparse two-sided omissions here cost at most \(10^5 U^{1.30}V/N<U^{-10.51}\); the three-direct numerator remains upper only. This yields \(\omega_g=U^{-10.40}\). With \(100UV/N\) omitted the pure-direct precision is \(U^{-10.65}\). The uniform backup and extra-tag errors fit \(.01\) since \(100U^4(K+20)V/N<U^{-3}\).

For the two main ranges \(R\le U^{.564},U^{1.94}\), use the same bias and drift formulas and the omission \(100R(K+20V)/N\), giving local errors \(U^{-10.84},U^{-9.40}\). At the unique entrance \FitDisplay{800(L+1)U^{.94}\epsilon_p+100U^{.94}W/N<U^{-5.50}.} The weaker first-row and witness tests in S have raw-indicator drift \(<U^{-6.45}\). Hence \FitDisplay{K U^{-10.84}+3U^{-9.40}+U^{-5.50}<\bar K U^{-10.40}} and we may use \(\tau_{\rm main}=U^{-10.4}\), with the same support and prescription scopes as before.

\subsubsection*{4. Three pin deviations}

Use the unmodified lists of Pin-deviations §2, the restored direct tests of Indexed-drift (ID) §2, and the other mixed lists separately. Take their per-stage errors \(N^{-.0002}\) times \(U^{-5.55}, U^{-5.12}, U^{-4.90}\), respectively.

\begin{itemize}
\tightlist
\item
  On the first class use the same \(U^{.1}\) raw range and \(U^{.1}D/N\) later range. Tighten the absolute auxiliary stop to \(U^{.1}\). Indeed the raw sum of the stripped positive majorants is at most \(10^4\): at one hub it is at most five, and for an incoming label each guest contributes at most \(500/N\) by the bound \(100s_j\) per hub, raw entry means \(\le5w_j/N\) and \(\sum_{j\in i}s_j\le N\). The terminal lists have the same bound by the selected-parent cancellation and the sum of raw entry means at one slot. The stripped lists use a single pin prediction; all stripped indicators cost at most one in this class. Thus at an entered stage the sum of expected absolute values is at most \(U^{.1}\), and \(U^{.20}D/N\) suffices for the variance. Apply the same estimate to the stripped lists through the crossing; their total error is less than one, ruling out a crossing.
\item
  For a direct multiplier at a variable pin target the only multiplier is the one already known direct tag. Keep ID's stop 20 including the tag. Raw range at most \(5Y\) and conditional point range at most \(YD/N\) allow \(U^{.60}\) at raw and \(U^{.62}D/N\) for the variance. Fixed structural and exterior factors are not inserted into the one-hub average.
\item
  For the other mixed tests the raw range is at most \(U^{.60}\): \(5X^3\) for one hub, \(500X^2\) per incoming guest group by the same cancellation. Retain the \(U^{1.43}D/N\) variance and all auxiliary stops of ID. This includes the optional backup slot away from the two prohibited relations, never a mixed product with a second direct on a pin list.
\end{itemize}

The raw and later exponents exceed \(N^{.999}/(U^{11.55}V)>N^{.006}\) and \(N^{.998}/(U^{12.03}D)>N^{.005}\) respectively: use \(2(5.12+.60)=11.44\) and \(\max(11.10+.20,10.24+.62,9.80+1.43)+.64=11.94\). The errors sum to less than \(U^{-5.51},U^{-5.08},U^{-4.86}\). These estimates use the same predictable-stopping and deterministic-denominator conventions, and all exponents pay polynomial unions.

Take \(d_*=U^{-11}N^{-.001}\), final thresholds \(U^{-9}\) in Weighted-erasure. Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.02}\), with both chord exponents \(>N^{.0009}\). Initial ideal omissions cost \(10^7U^{4.2}V/N<U^{-7.60}\); earlier actual erasures cost at most \(10^5 U\cdot U^{-9}\). The entrance and mixed drift bounds of Three-scales still apply, including \(400A_pD/N\) on the aggregated direct comparison. Thus the same three pin conclusions \((\rho_0,\rho_D,\rho_E)=(U^{-5.42},U^{-5.02},U^{-4.80})\), stripped link bound and \(U^{-4.08}\) total restored bracket term hold.

\subsubsection*{5. Old smoothing and final arithmetic}

The independent preliminary old-image comparison uses variance rather than the largest squared range. With the same deterministic structural majorants as in (DS), the contribution of one guest is at most \(100 X^3Y^2/N\). Its \textbf{expected absolute} contribution, given the colors, is at most \(10^4 X^3/N\): the two old factors, if present, are at distinct independently proposed images, each proposal has point density at most \(2/N\), and the raw direct column sum is at most \(2N\). Restore the full raw tag for this absolute upper bound only. The total variance is therefore at most \(2\cdot10^6 X^6Y^2/N\); the centered Bernstein exponent at \(U^{-10.50}\) is \(>N/U^{23.30}>N^{.02}\). Keep preliminary \(U^{-7.65}\) and the previous changed-image argument. The final (DS) term \FitDisplay{10^4X^3Y^2(U^{-7.66}+10^6Vv/N+V/N+U^{-10.50}+2U^{-10.65})} is \(<U^{-5.97}\). Use \(3(T/N)V(V+R_h)/N<U^{-6.65}\), \(3T|F|/N<U^{-6.40}\) separately.

The unweighted geometric fraction is \(<10U^{-11.80}\); the fixed-ball expression \(400XY^2[10^6(R_h+1)v+100(V+1)]/N\) is \(<U^{-10.54}\). For (T2) use centered \(U^{-7.8}N\), since \(15.6+2+6(.188)+4.735+6/224<.98(24)\); this and \(10^4(2X^3)W/N\) fit \(U^{-5.8}\). The grouped and late-secondary exponents exceed \(N^{.02}\), using \(20.8+5/224,\ 14+2+12(.188)+5+6/224<.98(24)\). In counting the exceptional secondary mass use the \textbf{actual} multiplier \(10^3 Y X^6 K/T<U^{-10.54}\) from Late-secondary §2. The aggregate terminal ledgers and all matching promises require their own verification. \(\square\)
\subsection{C with Explicit Constants: Polynomial-size Heavy-role Scheduling}\label{src:Effective-C}
\noindent\emph{Archival source: }\nolinkurl{proof/Effective-C.md}\par\smallskip\noindent\emph{C with explicit constants: polynomial-size heavy-role scheduling}\par\smallskip
\textbf{Purpose.} A quantitative supplement, not a replacement of the older files. Use the construction in \hyperref[src:Aggregate-core]{Aggregate-core} (C), with the \hyperref[src:Mixed]{Mixed} (M) and \hyperref[src:Variable-linear]{Variable-linear} (VL) sections invoked there. Below, two changes to VL are specified and proved: bucket-local permutations instead of exponential profile classes and offsets, and an earlier switch to deterministic placement of very small weights. Both changes matter: removing the heavy offsets alone would still leave the profile-count restriction and the random tiny-weight concentration scale.

Write \(s(F)\) for the number of nonleaves of a tree \(F\). For every integer \(n\ge n_C\) and \(N=2n+1\), a finite family of trees with at most \(n\) edges each and at most \(nN\) edges in total packs into \(K_N\) if \FitDisplay{\sum_F\max\{s(F)-1,0\}\le \Gamma n^2,\qquad
      \Gamma=\gamma^5/4,\qquad n_C=\gamma^{-6},\qquad
      \gamma=\rho^{115},\qquad \rho=10^{-1000}.} In particular \(\Gamma=10^{-575000}/4\) and \(n_C=10^{690000}\) are \textbf{sufficient}, not necessary. This is the C case only. The other branches of an asymptotic proof have their own thresholds, depending on \(\Gamma\).

\subsubsection*{1. Parameter and dependency ledger}

All parameters in this note are numerical. Reused letters in different files are local; in particular \(\varepsilon=\sqrt\rho\) in VL is not \(\epsilon\) in C. All logarithms are natural.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Step
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Constants or inputs
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
VL §§1--5 & \(\eta=10^{-100},\ \delta=10^{-140},\ \rho=10^{-1000},\ \theta=\rho^2,\ \alpha_{\rm sample}=10^{-10}\) as there; choose \(\beta=\rho^5,\ b=2\lfloor\beta n/2\rfloor,\ \gamma=\beta\rho^{110},\ T=\lceil4\gamma n\rceil,\ \gamma'=T/n\). Replace only the heavy classification, preassignment and consequences by §2 below, and the two tiny-weight thresholds and mask intersection range by §3 below. \\
VL §§6--8 and M §§1--4, 5.2--5.3, 6--7 & Keep all displayed constants, in particular \(\xi=10^{-30}, J=10^{30}, K_0=10^{50}, H=10^4\). The ordinary forest and induced-matching construction is C's, not M §5.1. \\
C §§1--7 & \(c=\gamma/4,\ \epsilon=\gamma^4,\ \sigma=10^{-4},\ B_*=10^{-302}\beta n,\ a=10^{-305}\beta,\ D_0=\lceil64/\gamma\rceil,\ \zeta=10^{-7}\gamma^3,\ \alpha=(1000D_0)^{-1},\ \delta_*=10^{-12}\). \\
Finite inputs & Integral max-flow/min-cut (including Hall); bipartite multigraph edge coloring by regularization and Hall; Galvin via the stable-matching proof in VL; Vizing for simple graphs; elementary concentration as quantified below. No asymptotic graph theorem or nonquantified finite-design existence theorem is required. \\
\end{longtable}

Throughout, \FitDisplay{\beta n/2\le b\le\beta n,\quad b\ge n^{.98},\quad
 \beta^{-1}\le\ell=|R|/b\le6/\beta,\quad
 T\le5\gamma n,\quad T/b\le10\rho^{110}<\rho^{100}/1000.} The \(\ell\) bounds are used after \(s=|S|<.01n\) is obtained. For elementary comparisons, \(\rho\ge n^{-1/690}\) and \(1000\log n\le n^{.005}\) throughout our range (check the lower endpoint, then differentiate). In particular all \(1/b,1/n\) rounding errors times \(10^{100}\) are below \(\rho^{20}\). We retain the substantially stronger actual bounds in comparisons involving \(\gamma\).

\subsubsection*{2. Removing both costs of the heavy profiles}

\textbf{Classes and pruning.} Classify regular candidates by size in intervals of width \(\rho n\) and by diffuse or concentrated as in VL. For concentrated candidates additionally record the integer part of their \emph{total} heavy weight divided by \(\rho n/10\). There are at most \(100\rho^{-2}\) classes. In each concentrated class order the heavy sites within each guest by decreasing weight, breaking ties in any fixed way. A heavy site of rank \(j\) belongs to the bucket \FitDisplay{(j,\lfloor w/(\theta^2n)\rfloor).} Here \(r=2/\theta\) is an upper bound on the number of such sites per guest and there are at most \(10\rho^{-6}\) buckets per class. Guests need \textbf{not} have the same list of buckets.

Set \(L=100r^3\). In each such class iteratively remove all guests touching a nonempty bucket of current size less than \(100L/\beta\), declaring them exceptional. Each removal step empties its triggering bucket forever, so this discards at most \(100\rho^{-2}\cdot10\rho^{-6}\cdot100L/\beta\le10^8\rho^{-19}\) guests over all classes. In every surviving class take a uniformly random ordering and divide into full groups of \(b\), discarding the short last group as exceptional. Do this also for diffuse classes, without the pruning. The exceptional count is at most \FitDisplay{10^8\rho^{-19}+100\rho^{-2}b <\rho^2n.} Each surviving nonempty bucket in a class of size \(M\) has at least \(100L/\beta\) members. If that class has a full block, the expected count in each such block is at least \(b(100L/\beta)/(3n)\ge 16L\), since \(M\le3n\). The chance of fewer than \(L\) members is at most \(\exp(-2L)\) by the hypergeometric lower tail. For example, the product moment of \(j\) marked indicators in sampling without replacement is \((m)_j/(M)_j\le(m/M)^j\) for a marked population of size \(m\); applying this to the complementary indicators and expanding gives the independent lower-tail Chernoff bound. There are at most \((6/\beta)10\rho^{-6}\) block-bucket tests, so a grouping exists with every nonempty bucket in each block of size at least \(L\). All host labels of a block are still precisely its guest labels.

\textbf{Permutation lemma.} In one concentrated block preassign a primary site at the label of its own guest. For every bucket of rank \(j\ge2\) permute the labels of the guests having that bucket and place their rank-\(j\) sites at the permuted labels. The permutations can be chosen so that within every guest labels are distinct, and no unordered pair of labels occurs in two guests' preassignments.

Process the buckets in any order. Write \(S_i\) for guest \(i\)'s previously placed labels. Each \(S_i\) has at most \(r\) labels and each label occurs in at most \(r\) guests: at each rank the buckets have disjoint label sets and a label is used at most once at that rank. For the new bucket \(I\) first obtain a permutation \(\pi:I\to I\) with \(\pi(i)\notin S_i\), by Hall on the balanced bipartite graph missing at most \(r<|I|/2\) edges at any vertex. Consider all current label sets including this preliminary permutation. The graph joining labels occurring together has maximum degree at most \(r^2\).

If an unordered pair is repeated across guests, one occurrence must involve a new assignment \(v=\pi(i)\). Swap this with \(u=\pi(k)\) in another guest \(k\in I\). Require \(u\) to lie outside \(S_i\) and its graph neighbors, and require \(v\) to lie outside \(S_k\) and its graph neighbors. The first test excludes at most \(r(1+r^2)\) choices of \(k\) by bijectivity; the second at most that many by the incidence bound. Including \(i\) this excludes fewer than \(L\) choices. The new pairs avoid \textbf{all} old pairs, and the two families of new pairs cannot conflict with one another: such a conflict would require \(v\in S_i\) and \(u\in S_k\), both false. Thus the sum over pairs of their multiplicity excess above one decreases. Iteration proves the lemma. Nonreciprocity follows because each primary is at its own label. The initial incidence and edge-freshness bounds in VL §§1--2 are unchanged.

\textbf{Loads and reserve.} At host \(i\) there is exactly one heavy occupant at every rank present in guest \(i\), in the same weight bucket at that rank. Thus the total heavy weight there differs from guest \(i\)'s heavy weight by at most \(r\theta^2n=2\theta n\), and guest heavy sums within the block differ by at most \(\rho n/10\). This replaces the error from the common block mean heavy sum in VL §§1.2 and 3.3 by at most \((\rho/10+2\theta)n\), negligible against their \(\delta t/10\) allowance since \(t\ge n/2\). Sampling still occurs unless a reference guest has heavy sum at least \(.70t\); the \(.28t\) and \(.69t\) lower bounds are unchanged.

In the nonsampled case the primary alone pays the internal noncore edges as in VL §4. For each nonprimary bucket keep its \textbf{minimum weight} copies of the permutation on that bucket. At each index \(i\) the off-diagonal row and column sums now agree, say \(d_i\), and are at most the original nonprimary sum in guest \(i\). Write \(a_i\) for the remaining diagonal primary weight and \(H_{\min}\) for the minimum original heavy sum. Then for every \(i\), \FitDisplay{d_i\le H_{\min}+\rho n/10-\rho n,\qquad
 d_i+a_i\ge H_{\min}-2\theta n-b.} The imposed class width and primary weight \(>\rho n\) are essential here. Take the common integer \(D=\min_i(d_i+a_i)\). We have \(\max_i d_i\le D\) and \(D\ge .69t-2\theta n-b>.65t\). Keep precisely \(D-d_i\) diagonal edges at each index. This gives an actual regular bipartite subgraph, not just lower bounds on the individual degrees. Splitting into perfect matchings gives the reserve of VL §4. The sampled case uses the untouched expansion proof there.

\subsubsection*{3. Quantifying the regular-block choices}

\textbf{Owners.} For the owner graph of VL §1.1 the prior degree cap excludes at most \(8b/2000\) of the \(\lfloor b/100\rfloor\) owners, so \(b/200\) choices remain even after excluding the seven earlier selections. A fixed host pair shares three owners with probability at most \(\binom83 (8\cdot200/b)^3\). The sum over pairs is below \(10^{12}/b\). For expansion the sum displayed in VL is at most \FitDisplay{\sum_{j\ge1}(10^{25}b^{-2})^j+\sum_{j\ge1}(10^{-15})^j<.01} by splitting at \(\sqrt b\). This is separate from the heavy construction.

\textbf{Tiny-weight change.} In VL §§3.1--4 use the random rule just when \(\tau<\rho/(1000\log n)\); otherwise use the deterministic rule. In mask property 4 of VL §2 test all \(1\le k\le k_*=\lceil\log(1000\log n/\rho)\rceil\). No other use of the old threshold is needed.

Here are explicit probability estimates for VL §2, with \(\sigma_m=.001\) and \(z_m=\rho^8\) the diffuse mask probability and discrepancy tolerance. Pools have \(b/22\le q\le b\) and the remaining palette-size roundings in VL §1.2 cost at most \(1000t/b\) per mean. The chance of failing any cut in (1) of VL §2 is at most \(42\cdot4^b\exp(-2z_m^2 b^2/22^4)\) by Hoeffding. For the single-host, two-host and terminal segment tests of properties 1--3, group by guest; the range per guest is at most \(1.01t\) in weighted tests. The mean two-host occupancy weight is at most \(1.1\sigma_m^2 qt\) and the terminal mean at least \(\sigma_m\sqrt\rho\,qt\). Thus every required tolerance is at least \(z_m qt\) in the weighted tests and \(z_m q\) in the unweighted tests. Their joint failure probability is at most \(10^4 b^3\exp(-z_m^2 b/1000)\). In property 4 the mean of each intersection is at least \FitDisplay{b\sigma_m^{k_*}
       \ \ge\ .001b\left(\frac{\rho}{1000\log n}\right)^7
       \ \ge\ n^{.9}.} Chernoff bounds total failure by \(\exp(2(\log n)^2-n^{.9}/3)\), counting at most \(b^{k_*+1}\) tests. Each displayed failure bound is below \(.01\) by §1. In concentrated blocks these estimates are unnecessary.

\textbf{Expansion.} In VL §2.2 and M §3.2 the small-set failure sum after counting pairs of sets is at most \(\sum_{1\le j\le10^{-6}u} [8(j/u)^8]^j\), where \(u=b\) or the number \(d\) of spread labels. This is below \(.01\) by direct geometric comparison. In the larger range the bound is at most \(\sum_{j\ge1}\exp(-(100-31)j)<.01\). The numerical exponents in VL §2.2 hold already at \(b/h=10^6\): in the small range \(.4\log(b/(24000h))-\sqrt{24000h/b}\ge .08\log(b/h)\), with increasing difference. In the larger range \(.52(e^{.2}-1)-.16<-.04\). M has the analogous \(.535(e^{.2}-1)-.16<-.04\). All sampling and mask choices can be fixed one block at a time; no simultaneous probability over all blocks is required.

\textbf{Random ordinary rule.} For adapted nonnegative increments bounded by \(u\) with sum of conditional means at most \(A\), the two-sided probability of departing from \emph{their own} conditional means by \(d>0\) is at most \FitDisplay{2\exp\{(-vd+v^2 A)/u\},\qquad 0<v\le1.} Use the chord estimate at \(\pm v/u\) and \(e^{\pm v}-1\mp v\le v^2\), including stopped sequences. In VL §3.2 take \(u=\tau t,\ A=2t,\ d=\sqrt\rho\,t,\ v=\sqrt\rho/4\). Failure is at most \(2\exp(-\rho/(8\tau))\le 2n^{-125}\) for each of fewer than \(3n^2\) tests. In the deterministic regime the choice \(k=\lceil\log(1/\tau)\rceil\) of VL §4 satisfies \(k\le k_*\), and \(k\tau\le 2\rho(1+\log(1/(2\rho)))<.05\) by \(\tau\le2\rho\). Also \(2b(22\sigma_m)^k\le\tau t\) by \(t\ge n/2\). All other deterministic steps of VL §§2--4 use only the displayed fixed constants, the incidence bounds from §2 here, \(q\ge b/22\), and \(T/b\) as in §1. In particular the degree and load errors \(10^6\rho t\), \(10^5\sqrt\rho\,t\) and the heavy error of §2 remain strictly within the required \(\delta t/10\) bound even when added.

\subsubsection*{4. Exceptional hosts and secondary colors}

The following bounds cover both the VL-only and the modified M routes. For the latter take \(p\le\epsilon n+1\le 2\gamma^4 n\) and \(|D|\le 2\gamma^4 n\). Thus the fixed M requirements \(10^6D_0\epsilon<10^{-300}\beta,\ 10^6J\epsilon<\rho^3\) hold. In VL §5 and M §1 the far donor supply is sufficient even with the modified mean: by averaging, at least \((\eta/8-1/n)M_0/(1+\eta/8)\ge \eta n/10\) bins have load at most \((1+\eta/8)n\). Removing \(|D|\) and the exceptions leaves more than enough, and the width \(\rho n\) qualifies every member of their blocks. Near, all regular candidates have first guest size above \((1-\eta)n\) and the bound on original special guests is \(f+22\eta M_0+3\) besides the giant bins. Since \(b\le\rho^5n\), the donor block unions of C §1 exist in the stated intervals; their rounding to whole blocks costs at most \(b\) per set. Consequently \(s\le3\cdot10^{-200}n\) far and \(s\le3\cdot10^{-60}n\) near, as used in §1. The donor charge and whole-block exclusions of VL §6.2 and M §3.1 use \(F\le f\) far or \(F\le f+22\eta M_0+3\) near for those original special guests, with \(f\le\rho^2 n\), \(T\le5\gamma n\). In particular \(F/5+2F/\chi<h/100\) in either case, and \(15T+b+J10^{-100}f+2500\gamma'f<h/100\). The additional \(.2m\) and \(.001q\) tests of M and C fit inside the remaining \(5h/8\) donor supply. The bounds for special placements in \(W_D\) also hold, since \(401|D|+15T+b<h/20\).

Whenever the three-cell construction is actually required, its residual size \(m\) satisfies \FitDisplay{m\ge1/(30\gamma')\ge1/(150\gamma)>10^{10000}.} This follows from the leaf count and maximum pile \(<9m\); if \(p=0\) VL has the stronger bound. One must \textbf{not} infer this by merely taking \(n\) large. In these steps \(p\le8m\), and \(\gamma'\le5\gamma\) makes the degree and membership bounds of VL §6 and M §§2--4 hold: for instance \(100\gamma'(10209m+(J+200)p)<10^{-100}m\). The heavy multiplicity at a host and the number of labels used per heavy guest, restricted to the selected and auxiliary layer on \(Z\), are each bounded by \(L_m=10^{32}m^{.01}\), since each such occurrence weighs more than \(m^{.99}\) and the individual and host weight caps are below \(10^{32}m\). This counts the preassigned auxiliary pairs too. The extra \(Q\)-centers in C do not lie in \(Z\). Pair and injection losses are at most \(2L_m^3<10^{-100}m\) choices per insertion and at most \(2L_m^3\cdot10009m<10^{-100}m^2\) lost weight for any fixed label: there are at most \(L_m^2\) co-occurring other labels, each in at most \(L_m\) relevant guests. In pure VL the corresponding bounds are smaller. Thus the minimum eligible counts \(.33m\) in VL and \(.333m\) in M hold with the donor losses specified there, and the \(o(m^2)\) terms in the two lower-load estimates may be bounded by \(10^{-100}m^2\). Cell rounding errors in those comparisons are at most one label per cell.

For VL §6.3 and M §4 the light-incidence and pair tests of §3 here apply with \(u=m^{.99}, A=11000m,d=.4m,v=10^{-5}\). The total failure probability is at most \(4m^2\exp(-10^{-6}m^{.01})<.01\): the inequality holds at \(10^{10000}\) and the ratio \(m^{.01}/\log m\) increases thereafter. Use the prescribed stops so these estimates apply without any presumption of success. The restriction \(d_{\rm spread}\ge p/20>K_0/20\) in M §3.2 makes its separate sampling bound in §3 here valid, and the ordinary cardinality errors \(1/m\) in VL §§6.3--6.4 and M §4 are below \(10^{-100}\). This discharges the large-\(m\) estimates \textbf{even if \(m\) stays fixed}.

In the assisted cases of C §§2--3, \(d>0\) implies \(q>K_0\). Every stock cost involving \(p,q,m\) is small even before dividing by a cell size: \((H+18)m+(J+102)p+3\cdot10^6 q<10^{-6}n\) because \(m\le\rho^2n,\ q\le 9p/8\). Here, in the smaller remainder, \(m\) need not meet the previous large-\(m\) bound and no three-cell argument is used. The two additional charges cost fewer than \(.001q\) each since \(100\gamma'\cdot3\cdot10^6qd/(10^{-6}q)<.001q\) and \(3\cdot10^6qd/(10^{10}q)<.001q\), respectively. The bad-test expectation in C §3.2 needs no lower bound growing with \(n\): \(q/L\ge1000\) implies \(q e^{-60q/L}<L/10\). There is no global union bound over the \(d\) systems. Each is fixed after the previous one. For \(d=0\) the assisted construction is skipped.

\textbf{Finite coloring input.} If preferred, Vizing's simple-graph bound used in C §3.3 follows by this short argument. Given all but one edge \(xy_0\) colored with \(\Delta+1\) colors, extend a maximal fan of distinct neighbors \(y_0,\ldots,y_k\) of \(x\), the color of each \(xy_i,\ i>0\), missing at a previous \(y_j\). If a color is missing at \(x\) and any \(y_i\), follow the predecessor indices back to zero, shift their colors toward the uncolored edge and finish \(xy_i\) with this color. Otherwise let \(\alpha\) be missing at \(x\) and \(\beta\) missing at \(y_k\). Maximality forces the \(\beta\)-edge at \(x\) to be \(xy_i\) within the fan; \(\beta\) is missing at some \(y_j\) with \(j<i\). The two vertices \(y_j,y_k\) are each endpoints of an \(\alpha,\beta\) alternating path. If the path from \(y_j\) avoids \(x\), swap its two colors; the fan prefix through \(y_j\) remains valid since neither color was used on that prefix at \(x\). Otherwise this path ends at \(x\), and the path from \(y_k\) avoids both \(x\) and \(y_j\); swap there. The full fan remains valid in this latter case since \(y_j\) still certifies the only \(\beta\) predecessor requirement. In either case \(\alpha\) is now missing at \(x\) and the chosen endpoint, permitting the shift. Induction from the empty coloring proves the bound. Equitability is obtained as in VL. For integral flows, augment by integral amounts in a finite network until no augmenting path remains; the reachable set then gives a saturated cut. This also proves the Hall instances used here.

\subsubsection*{5. Unrestricted guests and the exact final cut}

The \hyperref[src:Aggregate-core]{ordinary slot supply in C §1} gives \(D_0=\lceil64/\gamma\rceil\) and at least \(10^{-4}\gamma^2 n\) slots. This also gives the weaker fraction \(\zeta=10^{-7}\gamma^3\) in the parameter ledger of this supplement. We have \(D_0\le65/\gamma<an\) and \(2\epsilon n/a<h/20\), as required for high placements. For \(p\) and \(B_*\) of C §§4--5, explicit comparisons are \FitDisplay{\begin{aligned}
 p&\le2\gamma^4 n<\zeta n,\qquad D_0p\le130\gamma^3 n<B_*,\\
 \frac{4\epsilon n}{B_*}+\frac{2D_0p}{\alpha n}+\frac{2p+1}n
 &\le4\cdot10^{302}\gamma^4/\beta+2\cdot10^7\gamma^2
                         +4\gamma^4+1/n<.001,\\
 \frac{2D_0^2p}{.03n}&\le 6\cdot10^5\gamma^2<10^{-12},\qquad
 \frac{2D_0 n^{2/3}}n\le130\gamma<.001 .
\end{aligned}} Thus the small-\(p\) alternative excluding whole neighbor sets does not exhaust the \(.03n\) slack. If \(p>n^{1/3}\) then \(p>100\), and \(h_0\le100\log n\) in C §5.1 gives a total bad-label probability at most \(2n\exp(-.00019n^{1/3}/\log n)<.01\). For \(h_0>100\log n\), the protected-slot tail of §5.2 has total failure probability at most \(2n\exp(-.099h_0)<.01\), compatible with the Chebyshev and Markov bounds there. The \(O(p)\) exclusions at \(Z,Q\) satisfy \(10209m+(J+200)p+(10^{10}+1)q<.01n\) and the stronger far bound \(<10^{-190}n\). The donor palette margins in C §7 then follow as written. No secondary reserve has been counted twice.

Finally, the failure probability \(6\ell\exp(-10^{-11}\eta^2\ell)\) in M §5.2 is below \(.01\) since \(\ell\ge\beta^{-1}\ge10^{5000}\); likewise the VL-only orientation test. The \(R\) blocks omit at most \(s\) original bin labels and in the far case the bin mean is between \(n\) and \(n+1\), so the mean error bound of M §7 is valid with \(1+2ns/|R|\) as stated. For clarity, \(\ell/(2n)\le3/(\beta n)
<10^{-200}\), \(1/b<10^{-200}\), and \(B_*/b\le2\cdot10^{-302}\). Hence the corrections in M §7 really are at most \(.001\eta n\) far and \(10^{-45}n\) near, using also \(\delta t_i+s+2b\) for the block losses. After floors, \((\ell/2-2)\lfloor .005\eta b\rfloor>.004\eta n\) and \((\ell/2-2)\lfloor10^{-40}b\rfloor>10^{-41}n\); this supplies the claimed integral cuts. Similarly \(5/b+20/\ell<.01\eta\) in VL §8. Rounding the equitable matching sizes loses at most one edge per matching. Since \(1/b<10^{-200}\) and \(k\ge(\eta/6)b\) on the far side or \(k\ge.43b\) near in M §7, the two boundary matchings and discrepancies there obey both the strict \(<b\) and \(\le(1+10^{-6})k\) bounds. The undamaged VL §8 bound follows by the same calculation. All list-coloring and final conservation arguments are finite and unchanged. Finally, C's aggregate corollary uses \(c\epsilon=\gamma^5/4\) exactly. This proves the claimed effective C parameter choice.

\subsubsection*{6. Baseline comparison: no change to VL}

For a benchmark using \textbf{neither} improvement, instead set \FitDisplay{\beta_0=e^{-12/\theta},\quad \gamma_0=\beta_0\rho^{110},\quad
  \Gamma_0=\gamma_0^5/4,\quad n_{C,0}=\lceil\gamma_0^{-6}\rceil .} Use these \(\beta_0,\gamma_0\) everywhere instead of \(\beta,\gamma\). In VL §1 the rounded heavy profile is a nonincreasing tuple of positive integers of sum at most \(2/\theta^2\). Its number of possibilities is at most \FitDisplay{e^{2/\theta}\prod_{j\ge1}(1-e^{-j\theta})^{-1}\le e^{4/\theta},} by expanding the product and using \(\sum_{j\ge1}1/(j(e^{j\theta}-1))\le2/\theta\) for its logarithm. Including size classes and diffuse blocks gives \((B+1)\beta_0<\rho^2\). Moreover \(b\ge\beta_0 n/2>2^{2/\theta+2}\), so the original heavy offsets fit strictly inside \(b/2\). Use the original nonsampled coordinate minima, not §2 of this supplement.

Here \(b\ge n^{.8}\) in place of \(n^{.98}\), enough in §3 even with the old intersection range \(k\le\lceil4\log\log n\rceil\): \(b(.001)^k\ge.001 b/(\log n)^{28}\ge n^{.6}\), which still beats the union over \(\exp(2(\log n)^2)\) tests. In the old random regime \(\tau<1/\log^2 n\) the stated tail is at most \(2\exp[-\rho(\log n)^2/8]\le2n^{-125}\) because \(\log n\ge72/\theta\). All remaining estimates use \(\beta\le\rho^5\), \(T/b\le10\rho^{110}\), \(\gamma\le\rho^{115}\) and \(n\ge\gamma^{-6}\) and apply here too. This verifies the unmodified baseline separately. The improvement is in the actual hypothesis \(\Gamma\) as well as the threshold \(n_C\): the larger C window allows a larger common abundance parameter \(\Gamma/162\) in the other two branches.
\subsection{Charge Realized Branch Mass, Not the Worst Atom at Every Incidence}\label{src:Effective-mass}
\noindent\emph{Archival source: }\nolinkurl{proof/Effective-mass.md}\par\smallskip\noindent\emph{Charge realized branch mass, not the worst atom at every incidence}\par\smallskip
Use the two branch experiments of \hyperref[src:Separate-shadow]{Separate-shadow} with \hyperref[src:Short-separators]{Short-separators}. Change the first dyadic depth, the incidence parameter and the rule for recognizing hubs as follows: \FitDisplay{J=\lceil 4000/\eta\rceil,\qquad
    D=\left\lceil 4K\,2^J\log N/\xi\right\rceil,\qquad
    T_{\min}=T/2^J\ge 4KN/D.} Keep the definitions of \(M,R\) in terms of this \(D\), the remaining parameters, and condition (Q) of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}. In particular \(N\ge R^{20}\), so \(60KD+2<T_{\min}/(2K)\), and \(40T\le\eta N/10\) by the formula for \(\xi\). This supplement replaces the old bound on \(|B_i|KT_i\), not the atom-size or special-position estimates.

\textbf{Effective degree.} In each original batched guest before cropping let \(C(v,x)\) be the component at the neighbor \(x\) after deleting \(v\). Define \FitDisplay{W(v)=\sum_{x\sim v}\min(K,|C(v,x)|).} Thus \(\deg v\le W(v)\le K\deg v\). For \(H^*=\{W>T_{\min}\}\) the degree sum gives \(|H^*|\le KN/T_{\min}\le D/4\). In fact \FitDisplay{\sum_{H^*} W(v)\le 2N .} In the minimal subtree spanning \(H^*\), suppress degree-two vertices outside \(H^*\). There are fewer than \(2|H^*|\) edges when nonempty; thus at most \(4|H^*|\) directions from marked vertices along that subtree, costing at most \(4K|H^*|\le N\). The off-subtree directions at the marked vertices lead to pairwise disjoint branches, costing at most the order of the guest. The empty and singleton cases are immediate.

Sum \(T'\#\{W>T'\}\) over the dyadic list \(T,\ldots,T_{\min}\). Each contributing vertex lies in \(H^*\) and contributes at most \(2W(v)\), so some \(T_i\) gives \FitDisplay{H_i=\{W>T_i\},\qquad |H_i|T_i\le\eta N/1000.} Use these as the hubs. Every nonhub has degree at most \(T_i\), every hub has degree greater than \(T_i/K\). In particular no degree-two interior position becomes a hub.

\textbf{Skeleton and charges.} Use exactly the short skeleton, its extra separating marks, and its meeting adjacent to an old end. Then \FitDisplay{|B_i|\le20(|H_i|+2)\le60KD,\qquad
 |B_i| T_i\le .02\eta N+40T\le .12\eta N,\qquad
 w_h\ge T_i/(2K)\ge 2N/D.} The last inequality for the free pin count follows by losing at most \(60KD+2\) incident edges. These bounds give the same multiplicity \(D\) for sorted insertion, reciprocal pin scale and exceptional label estimates. Also \(|B_i|\le N/(10K)\), so pruning, link counts, spine promotions and terminal supply are unchanged.

Wherever the nonhub skeleton or meeting class would charge \(K\deg(v)\), charge \textbf{\(W(v)\)} instead. This is a predetermined mass, at most \(T_i\) per such vertex, and at most \(\eta N\) per guest in each class by \(|B_i|T_i\). It dominates the actual ordinary role masses with the same factor three: each incident atom entering through \(x\) is contained in \(C(v,x)\) and has at most \(K\) vertices. Its sum of \(1+d\) over ordinary positions is at most three times its order (at most two external attachments), and distinct incident atoms use distinct first neighbors. Thus the mass with exceptional primary is still at most \(6\eta N\); primary counts themselves are at most \(\deg v\). Deleting positions does not increase these bounds. At a fixed host apply the old skeleton martingale and Separate-shadow (2) to these new charges, which satisfy the same totals and smaller increment bounds. The exceptional-primary estimates in \hyperref[src:Exposure-and-errors]{Exposure-and-errors} and Separate-shadow therefore hold with their stated constants. Regrouped predecessor bounds, special positions and the link-degree charges do not use the substituted mass. Nothing in this change requires a cap on the total mass incident via children of a single predecessor. \(\square\)
\subsection{A Star of Holes Tested Against Its Own Row of Endpoints}\label{src:Endpoint-holes}
\noindent\emph{Archival source: }\nolinkurl{proof/Endpoint-holes.md}\par\smallskip\noindent\emph{A star of holes tested against its own row of endpoints}\par\smallskip
This note gives an ordinary clock at height fourteen and a replacement for the \textbf{unfiltered graph} step of A3. It is conditional on the same geometry, public estimates, fractional pressure, genuine matching pretests and opportunities as \hyperref[src:Larger-allowance]{Larger-allowance} (LA) with the row below. It neither pays actual repairs nor supplies the raw predictions or subsequent terminal stages.

\subsubsection*{1. A conditional clock and its starting inequalities}

Keep the rule of \hyperref[src:Moving-ceiling]{Moving-ceiling} (MC) and use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{14}\le N\le10^{8100},\quad
 v=\log N<U^{.020},\quad T=U^{-x}N/v,\qquad 5.07\le x\le5.90,\\
 2.90\le w\le2.965,\quad \eta=U^{-w},\quad
 K=\lceil100/\eta\rceil\le K_+=\lceil100U^{2.965}\rceil<U^{2.974},
 \quad B=2K+2<U^{2.976},\\
 X=8.5\cdot10^{41},\qquad Y\le10^{85}.
 \end{gathered}} Use true \(Y\), true pre-deletion (S), actual prefix continuation-one bounds and both short-bridge promotions. Take \FitDisplay{\begin{gathered}
 \lambda=U^{-7.9},\qquad J=\lceil2.216\log U/\lambda\rceil,
 \quad\beta_j=U^{-2.216}S_j^{-.82},
 \quad s_j=1-\lambda(1+\beta_j),\qquad S_{j+1}=S_j s_j,\quad S_0=1,\\
 \nu=U^{-2.201},\qquad b_H=U^{-4.48}/v,\quad b_L=U^{-10.43}/v,
                    \quad b_{\rm des}=U^{2.20}/N .
 \end{gathered}} Then \(S_J^{-1}<U^{2.217},\ \beta_j<U^{-.39},\
s_j^{-B}<2\), as in MC. In the localized heavy multiplier use \(U^{-2.995}\): \(8X^3<U^{.59}\), \(2U/T\ll U^{-2.995},\ KX^3/T\ll1\), \(BU^{-2.995}<1\). The extension divisor is \(U^{-2.955}\). The latest-name light estimate is \FitDisplay{512[(K+Y)X^3+(1+10^4\eta K)YX^6]/N
             < U^{3.548}/N < b_L/8 .} Indeed the coefficient is at most \(513K_+X^3\), \(\log_U X<.187185\); at \(N=U^{14}\) one has \(\log_U v<.01723\) and \(3.548+10.43+.01723+\log_U 8<14\). Use the decrease of \(v/N\), not its separate coarse bounds. The original designated pair again costs at most \(2YX^3/N\).

Keep all MC status parts through length 99 with \FitDisplay{\alpha=.168(l-2)+.221(d-1)\le .557d-.221.} Use the same \(d=t-i\) and true atom and guest cases; the initial generic ratios are \FitDisplay{U^{10.82+3.55t} vN^{-d+\alpha},
 \qquad U^{3.55t-4.78}N^{-(t-1-\alpha)}.} Here \(16K_+X^3<U^{3.55}\) and \(32Y/(K_+U^{2.20})<U^{-4.78}\). The actual counts of MC and LA give the following checks including the factor four:

\begin{itemize}
\tightlist
\item
  \(d=1\): for the two-slot internal triple \(14(.832)>10.43+1.128+.020+\log_U(4\cdot404)\). The atom-slot-attachment case uses \(2YX^3\) in place of \(404X^6\). The nonsparse triples and length four use \(14(.664)>10.43+.380+1.128-5.07+\log_U(4\cdot 2^{10})\).
\item
  \(d=2,i=1\): use \(14(1.611)>21.47+.020\) at three, \(14(1.275)>21.47-5.93+.020\) at four and five by \(O(NK_+)\), and \(14(1.107)>21.47-5.93-5.07\) at six by \(6K_+T\). With \(i=0\) use \(14(1.275)>17.92-2.965+.020\) at five, \(14(1.443)>17.92+.020\) at smaller lengths. With \(i=2\) the ordered edge gives \(14(1.611)>25.02-2.965+.020\).
\item
  \(d=3,i=0\): \(14(1.550)>21.47+.020\). With \(i=1\) use \(14(1.550)>25.02-5.93+.020\) above six and \(14(1.886)>25.02+.020\) otherwise. At \(d=4,i\le1\), through length nine use \(14(2.161)>28.57+.020\); at ten use \(14(1.993)>\max(28.57-5.93,25.02)+.020\), as the \(i=1\) case has a slot and ordered edge. For \(d\ge5,i\le1\) use \(14(2.436)>32.12+.020,\ 14(.443)>3.55\). At \(i=2,d\ge3\) use \(14(.611d+.389)>10.82+3.55(d+2)+.020\).
\item
  Restricted: \(14(.275)>2.32\) at \(t=2\) and \(14(.443t-.779)>3.55t-4.78\) for \(t\ge3\).
\end{itemize}

\subsubsection*{2. Entered bounds}

The MC one-sided martingale uses \(.389\) on new names, \(.168\) otherwise, treating a heavy start by the separate extension divisor. Its low variance bound is \FitDisplay{10^7\{U^{-.253}+2U^{-.114}+U^{-2.261}/v\},} by \(14(.389)-2.976-2.217=.253\), \(14(.168)-2.217-.021=.114\), and \(10.43-2(2.976)-2.217=2.261\). This pays \(10^4 v\) at \(1/4\), including the positive jump \(4\lambda\). The small drift is absorbed as in MC.

The high exponents stay exactly as in MC. Here \(K\le N^{.213}\); the high starting check \(14(.11t-1.89)>1+.564t\) holds from \(t=49\). Also \(N^{-.17}S_J^{-1}<U^{-.163}\); the true position gain is at least \(.17+.53-.213\); the length-99 exit obeys \(2+.168(97)-17-49(.53-.213-.221)<-3\). The discount \(1-.05\lambda t\) still works by \(v\ge14\log U,\ J\lambda<3\log U\). The high variance \FitDisplay{(20/t)(96B S_J^{-1}N^{-.48}+4B^2 b_L/S_J)<U^{-1.50}/t} pays the union by \(t\). All bit and coefficient estimates are through the first failed entrance, not conditioned on passing.

For unit credits \(B^2 b_L/b_H<U^{.002}\). Use 450 for the variance multiplier and 40 for the drift in units of \(b_H/S_k\); retain \(U^{.04}\) for the jump by genuine weighted deletion. At \(\beta_k/64\) the variance ratio is at least \(vU^{.048}S_k^{-.64}/(4096\cdot450)\), and the jump ratio at least \((v/64)U^{4.48-.04-2.216-.18(2.217)}\). Each divided by four pays \(1000v\). Thus the unchanged credit and degree conclusions hold.

For signed tests \(2304\lambda B<1,\ \lambda N/B>N^{.22}\), \(600J\lambda B^2N<U^{5.98}N\), jumps \(<U^{5.97}\). At \(U^{-2.45}N\) the full exponent exceeds \(N/U^{10.92}>N^{.21}\). Use the same active prefix estimate, and \FitDisplay{15U^{-2.216}/.18+40B\lambda+11 b_H/S_J+
       176J\lambda^2<\nu/10,\qquad 10U^{-2.216}<\nu/10.} These are the bounds for products on at most two distinct tokens as well as singletons, with the same \hyperref[src:Continuous-credits]{continuous} exposure and \hyperref[src:Thin-signed-exposure]{thin} support proof. The genuine matching spread stays below \(U^{2.22}\) under the separately supplied chronological assumptions. At a proposed receiver rate \(d_{\rm rep}=2.171\), \(2.2\cdot10^5\nu<.042U^{-d_{\rm rep}}\).

For the physical vacancy lists take \(Q_{\rm def}=U^{-1.955}\), the same prelisting and per-list allowances \(2U^{-3.085}N\) for deficits and deterministic omissions, and centered \(U^{-3.30}N/2\). The exponent is now \(>N/U^{12.62}>N^{.09}\); use \(S_J+2U^{-2.216}/.18+4B\lambda\ll Q_{\rm def}\). This gives the one-hole coefficient \(U^{-1.945}\) and additive and two-hole bound \(U^{-3.065}N\). Here \(Q_{\rm def}^2\ll U^{-3.065}\) and \(2(J\lambda+1)U^{-.020}<.11\).

\subsubsection*{3. The endpoint row needs no global symmetric-difference bound}

Let \(Q_{\rm raw}\) denote the true raw graph, not the preceding deficit. Take an eligible fixed guest \(i\) in \(J_0,J_2\) and fixed host \(x\) of an A3 test, with at most \(h_iN\) prescribed endpoints in that row. For every label \(y\ne x\) where both genuine tokens exist, prelist the product \FitDisplay{1_{\{\text{physical }xy\text{ is uncovered}\}}\,
  1_{\{\text{slot }(i,y)\text{ is covered by a designated endpoint}\}} .} These are tests of the \textbf{same matching}. Each coordinate has distinct tokens and slot tokens are not physical tokens. The second factor is the actual label of the accepting proposal, not merely coverage. While active use the original fractional means, after retirement the actual value. Keep the unit tests of these two factors. On expanding a term in the entered round, the product of changes is bounded by the two-retirement indicator, with mean at most \(\lambda b_H/S_j+16\lambda^2\) by the shared-bit and distinct-bit calculation. Single changes use the same prior conditional estimate as the individual factors; multipliers are bounded by one. Changing a token outcome affects only its own term. Thus §2's signed argument, including the support and final conversion, applies with error \(\nu N\). This is just the two-factor case of the original test law; there is no conditioning on the endpoint set.

Write \(b_y\) for the second factor's fractional mean. Then \(\sum_y b_y\le h_iN\), since the assignment weights of each atom sum to at most one and each designated position is counted once in an assignment. If on the tested star the initial fractional physical degree is at least \(1-Q_{\rm def}-d_{xy}\) with \(\sum_y d_{xy}\le 2U^{-3.085}N\), the initial product sum is at most \FitDisplay{Q_{\rm def} h_iN+2U^{-3.085}N.} One may omit absent slot tokens, as a matched designation cannot occur there. Separately require that every actual remaining edge outside the upper coupled raw graph \(Q^+\) is an unfilled normal token apart from an exceptional graph of maximum degree \(2U^{-3.085}N\). Also require at most \(\nu N\) designated endpoints of this row in the missed atoms. The actual endpoint set \(A_i\) after repair therefore satisfies, for the pre-parity graph \(H_A\), \FitDisplay{|N_{H_A\setminus Q^+}(x)\cap A_i|
 \le (Q_{\rm def} h_i+4U^{-3.085}+2\nu)N .} This includes the change of endpoint set in repairs by charging every newly inserted endpoint. Filling any previously uncovered physical token cannot hurt this upper bound. At \(h_i\le4\cdot10^{-42}\) the whole right hand side is below \(10^{-478}N\).

For the \textbf{lower} side use the separately established \(\Delta(Q_{\rm raw}\setminus H_A)\), not the preceding upper inequality. The raw endpoint tests at \textbf{both} \(Q_{\rm raw}\) and \(Q^+\) must be supplied, including their density shifts and genuine conditioning conventions. In particular this does not infer any difference estimate on a chosen endpoint set by assuming it independent of the graph. \(\square\)
\subsection{A3 Lower Comparison Against the Realized Path Row}\label{src:Endpoint-raw-lower}
\noindent\emph{Archival source: }\nolinkurl{proof/Endpoint-raw-lower.md}\par\smallskip\noindent\emph{A3 lower comparison against the realized path row}\par\smallskip
This is a \textbf{conditional} lower entrance lemma for P, not a new exposure or ordinary clock. The unfiltered raw degree may now exceed the A3 tolerance. Its proof tests the actual matched endpoints and pays newly inserted endpoints separately.

Use \(U=10^{224},\ U^{13}\le N\le10^{8100}\), \(X=8.5\cdot10^{41},Y=10^{85}\), \(K,B\le U^{2.80}\) and the same genuine paired stock, original raw graph \(Q\), palette, link rule and backup law as \hyperref[src:Earlier-anchor]{Earlier-anchor} (EA). Write \(h_iN\) for the exact number of designated endpoints in \(i\in J_0,J_2\) and take \(h_i\le h_*=4\cdot10^{-42}\). Assume \(w\ge2.78,\ \zeta=10^4U^{-w}\), \(\nu\le U^{-1.975}\), \(d\ge1.945\), true ordinary matching credit and signed estimates, \hyperref[src:Predictable-repair]{Predictable-repair} (PR) with actual \(2XY^2/N\) step ceiling and \((\nu+2U^{-d})N\) opportunities at an earlier fixed contact, and its actual weighted missed cap \FitDisplay{\sum_{A\in\mathcal M}\sum_{v\in A}
      c_v W_{i(A)}(x) k_v(x)\le10^4\nu N^2,\qquad c_v=1+d_v .} Keep separately its normalized extra-tag test and true \(\mathcal M\)-conditions. In the actual clock with mark rate \(\ell\) require \FitDisplay{\ell=U^{-7.9},\quad J\ell<U^{.020},\quad
 \beta_j=\beta_0 S_j^{-.82},\quad
 \beta_0,S_J\le\nu U^{-.015},\quad
 \min_jS_j\ge U^{-2.22},\quad
 \max_j\beta_j<U^{-.15}.} Small perturbations of these inequalities only require rechecking the explicit tails below.

\subsubsection*{1. The tagged supports used after matching}

An A3 row \((i,x)\) is tested only for its actual raw-permitted available \(x\), so \(x\) is not a hub/skeleton image of \(i\). Let \(A_i^0\) be the set of designated endpoints actually embedded by accepted ordinary proposals. The superscript does not indicate a fractional or proposed image.

Before ordinary proposals, prelist the indicator of designation on each \((i,t)\), multiplied by \FitDisplay{W_j(t)\prod_{b\in C} Z^0(b,t),\qquad |C|\le3} for distinct real physical centers \(C\) not hubs of either row, and also with the \(W_j\) absent. Here \(W_j\) is the preliminary normalized backup slot tag and \(Z^0\) the independent raw physical backup subcolor times \(Y\). Use no more than one factor per physical address. When \(W_j\) is present require \(i\ne j\), no common hub image, and the two guests outside the supplementary weak relation described below. The case \(j=i\) is not used, since a new repair position there cannot reoccupy \(A_i^0\), and those ordinary endpoints were never preplaced anchors. Fixed names/indices may be excluded and charged as in the original law. Use the actual raw side/mate rules; only read distinct addresses within each product.

The following true public upper test suffices: \FitDisplay{\sum_t G_i(t) W_j(t)\prod_{b\in C}Z^0(b,t)\le2N .\quad\text{(A)}} With \(W_j\) absent require its analogous single-slot test. For implementation use a symmetric guest-only extra guard on the color--color score \(c_o\) of \hyperref[src:Interior-occupancy]{Interior-occupancy} (not the directed pin/color score). At threshold \(U^{-1.64}N^{-.0002}/D\) its guest degree is at most \(U^{1.69}D N^{.0003}\): sum the fixed-address score over the common host first, using the \(U^{.040}\) \textbf{color--color} bound in either direction. The conditional pilot terms use raw \((i,t),(j,t)\) bits and physical bits at disjoint addresses: a shared physical pin bit would require a common hub, or a probe center equal to a hub of one of the rows. Both are excluded here. Group mate-coupled raw slots within each fixed reference index, and split the unpaired candidates over the two reference halves. The final slot coins are independent conditional on the selected pin occupations; the predictors for the merge exposure are the usual affine ones. The extra raw products are fixed coefficients through that exposure. Their range \(X^2Y^3<U^{1.52}\) gives overlap bias at most \(800U^{1.52}D\epsilon^\star<1/100\). Use the same fixed one-end pilot and color concentration with this range; for example a normalized variance exponent \(N^{.998}/(U^{3.2}\max(D,V_b))\) suffices for all these lists. This last concentration and original small deterministic omission allowance are separate exposure requirements if not included in a specific geometry lemma. The reference product is one per admissible target before nonnegative restrictions. Neither (A) nor its use assumes actual final matching independence.

Use the actual one-slot fractional bound from the designated last-transition law: every designated position has mass at most \(2G_i(t)/N\) at a permitted \(t\), before any nonnegative matching-support erasures. This is a true one-position upper input, including its prior message and normalization proof, not inferred from the average over all \(t\). Together with (A), it gives a leading bound \(4h_iN\) on the initial weighted designations. Divide the coefficient by \(XY^3\) and apply the ordinary signed tests, so their real marked charge satisfies \FitDisplay{\sum_{t\in A_i^0} W_j(t)\prod_{b\in C}Z^0(b,t)
                         \le5h_*N .\quad\text{(B)}} The same holds without \(W_j\). The signed error \(XY^3\nu N<10^{-145}N\) is negligible here; the test is prelisted rather than conditioned on any future \(A_i^0\). In applications all three centers are truly distinct and within-row legal. One may still \textbf{upper} bound a known qualification by omitting any nonnegative restrictions other than the raw probes in its own listed test.

\subsubsection*{2. Rare missed endpoints in a fixed row}

Let \(C_A\le K\) count the designated positions of atom \(A\) in row \(i\), so \(\sum C_A=h_iN\). Use the PR offset implementation for the weights \(C_A/K\). Each unit test has at most \(L=h_*N/K+2\) atom tokens, and it suffices to measure its centered error at \(t=10^{-477}N/K\). Preliminary ordinary support deletion costs at most \(N^{-400}\) of any one atom law as in the entered matching input. Follow the unit vacancy test on this set of atoms, with an active atom's original frozen unfilled prediction and its real accepted/unfilled outcome upon retirement.

For each unit test, the two-stage proof of \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} applies with \(L\) in place of \(N\): at most \(4\ell L\) is the incident probability sum; a marked proposal meets \textbf{at most one} atom token and its support weight is thus at most one. The truncation at marked support \(128\ell L\) fails with probability at most \(\exp(-100\ell L)\) per entered round, even without using \(B\) in the denominator. Following exactly that proof gives \(600J\ell B^2 L\) for the variance and \(8B^2\) for the jump of a signed test; the active-support test is cheaper. At \(t\), Bernstein exponents exceed \(10^{100}\) from \FitDisplay{\frac{10^{-954}N}{4800\,J\ell\,B^2 K h_*},\qquad
 \frac{10^{-477}N}{32\,B^2 K}.} Here \(\ell L\) also exceeds \(10^{400}\); the finite polynomial and entered-prefix unions fit. In the discounted active-support test use \(S_k/S_{j+1}\) as usual. On every reached good prefix its active number is at most \(S_j L+t\). The vacancy drift is bounded by \(\ell(3\beta_j+8B\ell)(S_jL+t)\). Thus the full drift is at most \FitDisplay{L(3\beta_0/.18+8B\ell)+
                   t(3J\ell\max\beta_j+8JB\ell^2).} Conversion of the surviving atoms at the end costs at most \(S_JL+t\). The weighted offset integral then gives \FitDisplay{\sum_{A\in\mathcal M} C_A <4\cdot10^{-477}N .\quad\text{(C)}} The argument uses centered bounds through the first entered failure, not conditioning on survival. It controls even endpoints backed by a whole missed atom and does not estimate a random selected row by multiplying unconditional densities.

\subsubsection*{3. Actual loss at the given \(x,i\)}

Spend every edge already in the skeleton, earlier direct links and the accepted ordinary matching that lies in \(Q\) against their own unfiltered losses. Require their total incident bill at \(x\) at most \(10^{-486}N\); no normal accepted edge is in \(Q\). For example the accepted-secondary part is bounded by the actual unfiltered decaying test with initial scale \(96X^3\zeta N\); its value is below \(10^{-490}N\) at \(w\ge2.78\), so a final bound \(10^{-487}N\) is enough. Do not use the weaker generic all-repair degree here. The edges with a newly backed endpoint in this row cost only (C) candidates at \(x\).

For the rest test \(t\in A_i^0\). Include the following actual exception bounds at \(x\); we give ways to check them, keeping their numerical geometry hypotheses explicit.

\begin{itemize}
\tightlist
\item
  Bad guests \(j\) sharing a hub with \(i\), or in its supplementary weak guard, number at most \(U^{-2.82}N\). Bound their \emph{entire} repair incident charge at \(x\) below \(10^{-490}N\). For \(x\) new, roots and nonsecondary positions have point cost \(2XY/N\). If a secondary position also has a parent, the original PR extra-tag estimate at that parent integrates its contribution at x at cost \(8XY/N\) as an atom-start bound. This keeps the one \(Y\) for the attached secondary, not a second \(Y\) for the parent. Use \(\sum c_v\le4N\) per guest and a chord on entered atom trials with jump at most \(K+3\), by injectivity at \(x\). For \(x\) preplaced, the secondary incidence cap \(3\zeta N\) fits. Prelist the incoming first-child weights of these \textbf{fixed} exceptional guests at each \(x\). Old labels and free-pin injections have their original unary estimates (require absolute error at most \(U^{-2.25}N\) on these fixed restricted guest lists as well as the stated small reference means). A new nonmeeting anchor has at most one earlier direct factor, giving conditional hit cost \(4XY/N\); two-direct meetings only have off-hull first children of mass at most \(6eN\) per guest by Short-bridges and Side-exits. The latter enter with \(4XY^2/N\). The resulting means are bounded by \(10^5XY\) times the number of these guests, hence \(<10^{-499}N\). A chord with jump \(10T\) (or the original smaller unary range) proves the bound whenever \(10^{-490}N/(10T)\) beats the polynomial union. Use counts through the first possible cap crossing. No claim of one edge per exceptional guest at \(x\) is used.
\item
  Probe centers that are hubs of the path row can be paid separately within \(10^{-490}N\). A repair position \(t\) whose earlier neighbors include both \(x\) and a hub of \(i\) as auxiliary contact either has \(x\) as secondary, paid by \(3\zeta N\), or has its own ordinary parent at \(x\): a first position has no such extra attachment. At most \(3q_0\zeta N\) relevant secondary links have that hub as a preplaced center. Apply the true point bound at the ordinary parent, before trying its child. For a repair child at \(x\) with a parent at \(t\), if \(t\) has any earlier contact at a hub of \(i\), predeclare this bad before assigning \(t\). The actual number of reached child attempts then is at most \(3q_0 K N\) by simplicity of previously paid incident edges, as in Witnessed-repairs §2. Its conditional compensator is at most \(6q_0 K XY^2\). The preceding parent-first exception has compensator at most \(6q_0\zeta
  XY^2\). These estimates beat the stated chord threshold, for example if \(q_0\le U^{5.02}\) at \(N\ge U^{13}\). All probe centers are automatically nonhubs of the repair guest, by the old hub/ordinary attachment classification; using the same image as another vertex in that guest is excluded by injectivity.
\end{itemize}

For four types of edges the remaining conditional estimates are as follows. Constants below are upper bounds on counts, not claimed asymptotic rates.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Suppose an earlier primary contact at \(t\) is preplaced and \(x\) is a new first position. As in \hyperref[src:Raw-slot-witness]{Raw-slot-witness} §1, use the actual \(750N\) incoming weight at \(t,x\) outside \(Q_1(x)\), with the backup slot at \(x\) and before the factor \(Z^0(t,x)\). Prelist the missing-set test separately for \textbf{each} fixed \(t,x\). Each atom contributes at most one first-position primary incidence, of weight \(W_j(x)\le X\); a degree weight is unnecessary here. Divide by \(X\), not by the constant \(750\). The PR offset tests then each have size at most \(750N/X+2\), and the proof in §2 at centered tolerance \(\nu N/X\) gives their missing-set estimate: the Bernstein ratio is at least a constant times \(\nu^2N/(J\ell B^2 X\cdot750)\), with the stronger true \(\nu\) and tails supplied by the calling clock (the two rows of \hyperref[src:Shorter-clocks]{Shorter-clocks} each have exponent \(>10^{600}\) at their floors). Here \(\ell(750N/X+2)\) also beats all auxiliary unions. The same active-support, drift and final conversion proof, now with \(\beta_0,S_J\le\nu U^{-.015}\), costs less than \(750\nu N\) after multiplying the offset integral back by \(X\). This does not require a constant backup-slot offer. Thus it is legitimate to now sum only over \(t\in A_i^0\). Equation

  \begin{enumerate}
  \def\labelenumii{(\Alph{enumii})}
  \setcounter{enumii}{1}
  \tightlist
  \item
    without \(W_j\), times \(2/N\), gives step compensator at most \(7500h_*\nu N\). For close \(t\) the per-\((t,x)\) unweighted \(400N\) cap uses the same translation after dividing by \(X\), split into at most \(400\) unit tests of size at most \(N\); hence its \(XY\) multiplier and missed factor \(\nu\) give \(800XY\nu |Q_1(x)|\); e.g.~\(|Q_1(x)|\le
    U^{-1.98}N\) makes it negligible. This is a fixed real pretest on each t, not a missed test on a later-selected set.
  \end{enumerate}
\item
  An earlier secondary \(t\) followed by a new \(x\) costs at most the whole unfiltered compensator \(12XY\zeta N\) and its step chord, by the original backup-color degree and actual links. At \(w=2.78\) this is less than \(10^{-490}N\); allow actual \(10^{-486}N\).
\item
  If \(x\) is the earlier label and \(t\) new, all required placement auxiliaries are among the \textbf{at most two} probe colors in (B). A fixed earlier secondary at \(x\) has already been paid separately. The actual slot mask can only remove terms from (B), and the stopped denominator is \(>1/2\), so the conditional upper probability is \(10h_*\). Multiply by \((\nu+2U^{-d})N\) reached opportunities. This is a step estimate for the same repair law, not a uniform selection from the realized row.
\item
  Finally \(t\) is the ordinary parent of the new child at \(x\). At the step assigning \(t\), insert the extra \(Z^0(t,x)\) probing its prospective later edge; together with at most two of \(t\)'s actual earlier physical contacts the list has at most three distinct probe factors. Restrict to \(I_t(x)=1\) (the usual PR guard for such a later child), so they are indeed distinct; the previously declared hub-contact exceptions have been paid. The step estimate of \({\bf1}_{t\in A_i^0}I_t(x)Z^0(t,x)\) is at most \(10h_*\) by (B). Multiply by the child's remaining \(2W_j(x)k_v(x)/N\) point bound and integrate at atom start. The total atom compensator is at most \(20\cdot10^4 h_*\nu N\). The full atom contribution has jump at most one by injectivity at \(x\). All tower estimates allow a step not reached to contribute zero, including the first base charge crossing.
\end{enumerate}

The first, third, and fourth compensators are \(<10^{-476}N,\ <10^{-474}N,\ <10^{-478}N\), respectively; more sharply the third is \(<10^{-475}N\). Separate positive chords at \(10^{-474}N\) for the relevant step and atom families (including the strictly smaller exceptional thresholds above) give the simultaneous bounds. All their exponents beat the polynomial unions, with finite jumps as stated. Together with (C) and the earlier obligations, this gives \FitDisplay{|N_{Q\setminus H_A}(x)\cap A_i|<10^{-473}N.} It is the true lower A3 loss, well below \(\Gamma p_-\lambda_-N/100\). The upper A3 actual endpoint/physical comparison is independent of this argument, as are the actual quota, parity, A4/A5 and all real-spending inputs for the other mixed physical tests. For those latter tests a witness bank \(\Gamma p^k u(T)N/10^3\) with realized \(p\) may replace the conservative \(p_-^k\): \(q_A\ge p,\ M\ge N/3\) still give the same \(.012\Gamma Mq_A^ku(T)\) total charge over all four factors. \(\square\)
\subsection{Transfer of the Entrance Estimates}\label{src:Entrance-transfer}
\noindent\emph{Archival source: }\nolinkurl{proof/Entrance-transfer.md}\par\smallskip\noindent\emph{Entrance-height transfer, x = 13 and r = 35}\par\smallskip
Use \hyperref[src:Spokes-36]{Spokes-36} (final parity-only version) with \textbf{the same} stock, colors, protections, J0--2 masks and terminal parameters, \(U=10^{224},\ N\ge U^{35}\), and the actual \hyperref[src:Short-bridges]{Short-bridges} and \hyperref[src:Pin-entrances]{Pin-entrances} (PE) hypotheses. Require as before the separate matching, repair, scalar and terminal conclusions. This note does not lower the independent local path order.

Use \(v=\log N\le N^{.00056}\), \(V\le U^{18.25}N^{.0012}\), \(R_h\le U^{16.3}N^{.0012}\). For §1 the sorted geometric exclusion is now below \(U^{-8.74}\), still smaller than \(\delta_S^2/100\); keep the same maximizing-prefix argument. PE gives old-proposal exclusions below \(U^{-8.68}<U^{-8.25}\), and the old reverse term is below \(U^{-11}\) rather than \(U^{-12}\). Thus the old primary comparison reads \FitDisplay{10^8X^6(U^{-8.25}+2U^{-11})+
 10^7UX^3(U^{-8.25}+10U^{-9.30})+10^3U^{-7}<U^{-6.5}.} Retain PE's once-only \(U^{-7.65}\) first-position exception: neither a shared nor adjacent secondary tag occurs there after the pre-crop promotion. This exception is already incorporated into the message comparison. The signed one-site (T2) charge after the late-secondary replacement can now be \(U^{-8.70}\); (DS) after exterior factors can be \(U^{-6}\). Count them once in the replicated bracket, not as earlier hit or exposure accuracies. In particular \(4\cdot10^{12}(U^{-5.73}+2U^{-6}+U^{-8.70})<U^{-5.65}/2\). Use PE's separate two-direction integrated estimate \(4U^{-6.25}\) in (R), not a bound inferred from the new \(C_*/N<U^{-9.30}\). The preliminary marked term \(10XU^{-9.30}\) also leaves the first §4 comparison below \(10^{-1263}\); there is no actual raw spend here.

The actual links, special positions and counts after promotion satisfy the budgets of Short-bridges, including \(a+\#\mathrm{special}<3N/K\) and fewer than \(3N/K\) links per guest. Use \(K/T,B_0/N<U^{-16}\), and \(8\zeta U^{.95}K^2/T<U^{-15.98}\) through first crossing, so \(10U^{-15}\) still works. We have \(T/Y_*>N^{.59}\) for \(Y_*\le U\); grouped and late-secondary powers exceed \(N^{.33}\) since \(23+5/224,\ 14+2+12(.188)+5+6/224<.67\cdot35\). Also \(N^{.3}>4\mathrm e\Pi^2\) at \(\Pi\le U^{5.1}\). All other §2 comparisons persist: in particular \(N/(4Y^4)>N^{.9}\) and \(12B_0XY^2<10^{-10}X\zeta p_-^2N\) follow at \(Y<10^{168}\), \(p_->10^{-166}\), \(B_0/N<U^{-16}\).

For (DE) the §3 parity-only proof is unchanged, as parity parents are chosen before promotion and the \(U^{-8.25}\) exclusion allowance still holds. In particular \(P_0,P_1<U^{13.22}v,\ H\le U^{-6}N,\ E\le V,\ R_q\le4V\). Here \(P_0E/N\le U^{31.47}N^{-.99824}<U^{-3.46}\), \((.5-.00056)35>13.22+1+3/224\), \(4V+8V/\delta_-<N^{.7}\) and \(P_1<cN/v\). With \(p_-\delta_->U^{-1}\) and \(m_0\ge p_-\delta_-/2\) these give all five §3 comparisons, including the final one since \((P_1+2)/(\delta_-Nm_0^2)< 8U^{16.22}N^{-.99944}<U^{-2}/10^4\). All remaining §4 structural, measured, and S and P entry inequalities are identical. \(\square\)
\subsection{Fallback Masks and Balanced Charges on the Regular Blocks}\label{src:Fallback-masks}
\noindent\emph{Archival source: }\nolinkurl{proof/Fallback-masks.md}\par\smallskip\noindent\emph{Fallback masks and balanced charges on the regular blocks}\par\smallskip
This replaces the regular-block input of \hyperref[src:Weighted-reach]{Weighted-reach} with the same conclusion and new parameters. Work at \(n\ge10^{1800}\), with \FitDisplay{\begin{array}{llll}
 \eta=10^{-7},&\delta=10^{-11},&\beta=10^{-29},&\gamma=10^{-60},\\
 \rho=10^{-20},&\theta_h=10^{-21},&C_g=10^{17},&K=2000,\\
 \alpha=10^{-9},& e=10^{-18},&\lambda=10^{-21},&z_m=\rho^8 .
\end{array}} As in \hyperref[src:Dyadic-C]{Dyadic-C}, let \(b=2\lfloor\beta n/2\rfloor,\ T=\lceil4\gamma n\rceil\). For at most \(3n\) trees of sizes in \([n/2,2n]\) and at most \(T\) nonleaves each, group into full own-label blocks of \(b\) guests with fewer than \(2\cdot10^{-14}n\) exceptions and within-block size width \(10^{-13}n<\eta n/8\). Embed the cores and pay every internal edge, using no outside edge. The remaining host versus guest leaf-demand multigraph has all degrees within \(\delta t\) of the actual block mean size \(t\) and has a \(\lfloor .65t\rfloor\)-regular spanning subgraph.

We keep the notation and steps of Dyadic-C and \hyperref[src:Variable-linear]{Variable-linear} (VL) except as specified. The point is to charge a cap failure only to labels in the \textbf{primary mask} of a guest. Very few guests can see many saturated labels; only they need the extra mask. Neither primary independence after placement nor a fresh random permutation at a stopped time is assumed.

\subsubsection*{1. Groups, roles and pool permutations}

Use Dyadic-C §1 with the new width and tiny remainder threshold \(A_0=10^{-14} n\). There are at most \((2\cdot10^{13}+1)\cdot70\) classes and the short groups cost less than \(1.41\cdot10^{-14}n\). The rank, bucket and permutation estimates hold: \(r=4/\theta_h,\ 10^{66}<L=100r^3<10^{94}\), the bucket upper bound \(10^{215}\) remains valid, and pruning costs less than \(10^{388}\). In particular the sparse preassignments still give at most two contacts per residual component in a concentrated block. The reserve quota and spread estimates hold since \FitDisplay{4\theta_h n+b<\rho n/2,\qquad 4\theta_h n+T+4t/C_g<.01 A_0 .} Keep the diffuse owner graph and preassignments of VL. Keep Dyadic-C §2's sample prefixes, good and bad rules and preliminary allocation of the sample and two diffuse good families to 21 pools. The diffuse mean estimate \(10^6\rho t\) still holds (\(4/C_g=4000\rho\)); the ordinary mean is at least \(.92t\) and the total from any one guest in any one pool remains at most \(.049t\), counting preassignments and all bad weight pessimistically.

In each diffuse guest, independently permute the names of the 21 pools for all its \textbf{not preassigned} roles together. This preserves the stated weight bounds by the original discrepancy estimates. Totals within each subsequent good family are divided into dyadic subtypes as before, now \(j=0,\ldots,57\) since \(2^{57}>C_g\). Fix permutations so that in every pool of size \(q\) the following holds: \FitDisplay{\sum d_v/T\le2.01q,\qquad \sum P_v/t\le1.01q,\qquad
 \sum_{\rm bad} C_g w_v/t\le4.01q,\qquad
 \sum_j 2^j\mu_j/t\le8.1 .\quad\text{(1)}} The first two sums concern all later placements; the last uses the means of both families of subsequent good subtypes. In the first three tests and the last multiplied by \(q\), the block totals are at most \(2b,b,4b,8b\), respectively, by the degree, child, bad-weight and dyadic calculations of Dyadic-C. Contributions of an individual guest are at most \(2,1.01,4,8.1\); each total has expectation its block total divided by 21. Hoeffding at deviation \(.005q\) gives failure at most \(84\exp[-2(.005q_{\min})^2/(8.1^2 b)]<.01\), with \(q_{\min}\ge b/22\). The one-pool concentrated case is deterministic. In either case the sample weight assigned to a pool is at most \(2\alpha qt\).

\subsubsection*{2. Two masks, four ledgers}

For each diffuse guest take independent primary and fallback masks \(M_i,N_i\) with independent inclusion probability \(\sigma=.008\) each. Write \(A_i=M_i\cup N_i\), of density at most .016. In a concentrated block take both masks full and \(\sigma=1\). Require:

\begin{itemize}
\tightlist
\item
  On the primary masks all cardinality, all-cuts, one-label and terminal tests of VL §2 and Dyadic-C §2, with tolerance \(z_m\) and terminal scale \(e\), including tests on each subsequent good subtype. Require the same cardinality bound on fallback masks.
\item
  In a diffuse pool, for ordinary good weight aggregated by guest as in VL, require for distinct \(x,y\) with \(x\) in the pool the upper bound \(2\sigma^2 qt\) both for \(x\in M_i,y\in M_i\) and for \(x\in M_i,y\in N_i\).
\item
  In diffuse blocks, every \(k\) distinct union masks intersect in at most \(2b(.016)^k\) hosts for \(1\le k\le k_*=\lceil\log(1000\log n/e^2)\rceil\).
\end{itemize}

The masks can be fixed at the outset: the two-label estimates are independent over guests with expectation at most \(1.1\sigma^2qt\), weights at most \(1.01t\); for the intersection test actual marginal density \(1-(1-\sigma)^2\) exceeds .001. Thus the same Hoeffding and Chernoff unions as Dyadic-C apply, with at most 116 subtypes, since \(z_m^2 b\ge10^{-320}n^{.9},\ \sigma e/2>z_m,\ .001 b(e^2/(1000\log n))^7\ge n^{.68}\). Here \(b\ge n^{.9},\ e^2\ge n^{-36/1800},\ 1000\log n\le n^{.005}\).

Always enforce injectivity, nonreciprocity or owner protection, and fresh edges as in VL §2.1. Call these the base exclusions; §3 verifies the following induction uses at most \(\lambda q\) base exclusions per insertion. Subsequent good sites use only primary masks and no extra caps. Sample and bad sites each have \textbf{separate ledgers at each host for primary and fallback}, recording only the placements of that role using that route. The following are the tests on the prior sums: \FitDisplay{\begin{array}{c|c|ccc|ccc}
 &&\multicolumn{3}{c|}{\text{primary}}&\multicolumn{3}{c}{\text{fallback}}\\
 \text{role}&\text{units}&1&2&3&1&2&3\\\hline
 \text{sample}&(d/T,P/t,w/t)&600&600&.01&10&10&.0005\\
 \text{bad}&(d/T,P/t,C_g w/t)&200&200&200&10&10&10
\end{array}} Forbid prior sums above any listed threshold on the route used. Use primary if at least \(.99\sigma q\) choices remain after all tests for sample or \(.95\sigma q\) for bad, otherwise use fallback. Choose the sample uniformly from the resulting choices, bad arbitrarily.

To justify fallback, consider an arbitrary prefix, including the next attempted insertion. The sets of hosts above primary thresholds are increasing. By (1) their union for sample is at most \((3.02/600+2\alpha/.01)q<.0051q\), and for bad at most \(7.03q/200<.036q\). If a guest ever needed fallback in this prefix in this pool, its primary mask meets the corresponding final saturated set in at least \(.009\sigma q\) sample positions, or \(.049\sigma q\) bad positions, by cardinality and the base exclusions. The simultaneous all-cuts bound therefore limits such guests, per pool and role, to \(z_m q/(.003\sigma)<10^{-150}q\). Thus every fallback charge coordinate sums to at most \(4.01\cdot10^{-150}q\) by the individual guest bounds, so the fallback caps block at most \(10^{-140}q\) labels. At least \(.99\sigma q\) choices remain there. This applies even at a putative first failure, since the only charges counted are from earlier insertions.

Including the last crossing on each route, sample load is at most \((.0105+4\rho)t<.011t\), bad load at most \((210/C_g+4\rho)t\). The sample and bad charges in the first two units are at most 613 and 213 respectively, since one placement adds at most 1 and 1.01 respectively.

\subsubsection*{3. Prefix safety, sample and balancing}

Keep the adjusted targets \(c_i,c_{ij}\) of Dyadic-C §3, incl.~no adjustment in the tiny remainder class. The same proof gives \(-3\mu_j\le c_{ij}\le .8\mu_j\) for every deterministic subtype. Keep the random ordinary regime \(\tau<e^2/(1000\log n)\), proportional weights \(b_x=1-c_x/\mu\), and the stop at a random subtype exceeding \(2\mu_j+5et\). Each deterministic insertion minimizes adjusted load over at least \(.99\sigma q\) choices, so its actual resulting subtype load is at most \((1/(.99\sigma)+4)\mu_j+2\rho t\le132\mu_j+2\rho t\). Including a possible first crossing of the random stop, (1) gives a bound on subsequent good core degree and child-weight charges at each host in their units of \FitDisplay{132\cdot8.1+2(2^{58}-1)(5e+2\rho)<1073.} Adding 613 sample, 213 bad, 10 preassigned, and one for a possible isolated occupant, gives less than \(K\). Consequently Dyadic-C §3's two base exclusion bounds are \FitDisplay{22(T/b)(1+K+14000+2001K),\qquad
 22(T/b)(2K+2+32000K+K^2),} both less than \(6.1\cdot10^{-22}<\lambda\), as \(T/b\le4.01\cdot10^{-31}\). The second bounds total subsequent good weight excluded at a fixed host in units \(qt\); also \(11KT<10^{-10}b\). These are prefix inductions: prior charges imply base eligibility for the next placement, then §2 and the present estimates bound the updated charges.

Verify VL §2.2's sampled expansion up to \(h=b/2\). For \(h\le10^{-6}b\), the probability of hitting a particular set of \(h\) hosts in any sample choice is still at most \(22h/(.99\sigma b)<23000h/b\). For larger \(h\), the primary contribution to the predictable total sent there by the sample of any \(h\) guests is at most \FitDisplay{\frac{1.001\alpha t}{.99\sigma b}
           \left(\sigma h^2+z_m b^2\right)<.51\alpha th .} Indeed each diffuse guest has at most \(((\alpha+2\rho)/21+2\rho)t<1.0001\alpha t/21\) sample weight in a pool, and the primary all-cuts test applies. On every history the fallback contribution to that predictable sum is at most \(2\alpha t\cdot10^{-150}b<.01\alpha th\) by summing the exceptional counts over pools. Hence the same chord proof with \(u=.52\) or \(24000h/b\), and \(.08\alpha/(2\rho)>10\), gives simultaneous expansion \(.2\alpha th\) outside the tested set. Fix such a sample.

For deterministic subtypes use Weighted-reach §2 with \(r_0=5\cdot10^{-22}\): \(r_0<\sigma e/15,\ \lambda<\sigma e/6,\ 2z_m/(\sigma r_0)<e\). In its notation the missing earlier weight is at most \(B\le 2\lambda qt/\sigma\le .25eqt\). The monotonicity error is \((1.01+.25+1)et+2\rho t+2\rho t/q<2.4et\). Thus the same terminal contradiction and last-insertion argument give lower error \(5et\) and upper error at most \((10e/\sigma+2\rho)t<1300et\).

For the tiny random regime, the integrated primary all-cuts test leaves at most \(4\rho^4q\) exceptional guests whose weighted primary mask sums deviate by more than \(\rho^4q\) from \(\sigma q\), since \(b_x\in[.98,1.02]\). Others have denominators within \(2\lambda q\) of \(\sigma q\), and all have at least \(.95\sigma q\). For any ordinary subtype the predictable total at \(x\) differs from \(b_x\mu_j\) (upper bound up to a stop, both bounds on completion) by at most \FitDisplay{1.02t\left[\frac{z_m+\lambda+4.04\rho^4+2.2\lambda}{\sigma-2\lambda}
            +\frac{4.04\rho^4}{.95\sigma}\right]<.5et .} Here the one-label test gives the numerator before base exclusions; the terms allow those exclusions, omitted exceptional guests, the shift of the denominator using \(\mu_j\le1.1t\), and exceptional guests at the crude denominator. At \(x\) the aggregate conditional total restricted to guests also masking \(y\ne x\) in \textbf{either} mask is at most \(1.02\cdot4\sigma^2t/(.95\sigma)<.035t\). As in Dyadic-C §4 the \(et\) chord deviations fail with probability at most \(2n^{-125}\) each and hence simultaneously can be avoided. They exclude a first stop and give the two-sided subtype error \(2et\).

\subsubsection*{4. Exact payment}

Each omitted adjustment costs at most \(120et\). As in Dyadic-C §4 the host error in units \(t\), including the tiny class, all means and rounding, is at most \FitDisplay{116\cdot1420e+220/C_g+2\cdot10^{-13}
       +2\cdot10^{-14}+10^6\rho+100\rho <\delta/10 .} The guest estimates and internal costs still fit by the size width and \(2T+2b<10^{-27}t\). Every site of a nonowner diffuse guest is in its union mask. The random regime therefore has no exceptional arcs by the two-label bound. In the deterministic regime with \(k=\lceil\log(1/\tau)\rceil\le k_*\), \(k\tau<.05\). Using union masks in VL §4 gives at most \(2b(22\cdot.016)^k\le 2b\tau<\tau t\) exceptional tips per tail since \(.352<\exp(-1)\). The owner expansion and ordinary Hall payment are unchanged (\(11KT<10^{-10}b,\ .049\) guest mass per cell and at least \(.90t\) ordinary mass per host); concentrated payments use the primary diagonal. Finally the nonsampled quota proof is unchanged and \hyperref[src:Capacity-cuts]{Capacity-cuts} in the sampled case uses \(z=12\delta\): \(.35z\ge4\delta\) and \(.65z<2(.2\alpha)/3-2\delta\). This proves the claimed residual degrees and regular reserve. \(\square\)
\subsection{Aggregate-core Stock with the Actual Finite-site Floor}\label{src:Far-reserve-43}
\noindent\emph{Archival source: }\nolinkurl{proof/Far-reserve-43.md}\par\smallskip\noindent\emph{Aggregate-core stock \(10^{-43}\) with the actual finite-site floor}\par\smallskip
Use the regular-block theorem of \hyperref[src:Larger-regular-43]{Larger-regular-43} with \FitDisplay{\gamma=8\cdot10^{-35},\quad \eta=2.5\cdot10^{-4},\quad
 \delta=2.5\cdot10^{-6},\quad b=2\lfloor10^{-15}n/2\rfloor,
 \quad n\ge10^{1800}.} In particular its width is \(10^{-6}n\) and its regular exception count is below \(6.201\cdot10^{-8}n\). Keep the exact block interface of \hyperref[src:Far-reserve-45]{Far-reserve-45} (FR45), not just its degree estimates. Use the same \hyperref[src:Two-tier]{Two-tier} bin rule with \FitDisplay{\gamma_L=10^{-19},\quad T_L=\lceil4\gamma_L n\rceil,\quad
 \gamma'=T_L/n<4.001\gamma_L,\quad
 \epsilon=\gamma_L/128,\quad \Gamma_C=10^{-38}/512.} Then the aggregate-core branch packs at \(\sum_G(s(G)-1)^+\le\Gamma_Cn^2\), where \(s(G)\) counts nonleaves. Indeed the forced intermediate exceptions are at most \(\Gamma_Cn/(4\gamma)<6.104\cdot10^{-8}n\), so the full count satisfies \(f<1.24\cdot10^{-7}n\). This gives \(\Gamma_C/162=10^{-38}/82944>10^{-43}\). The bound applies to C, not the orders or actual input hypotheses for S/P.

\subsubsection*{1. Donors and low forests}

Far take the whole-block donor pool up to \(h\ge3.4\cdot10^{-6}n\) with overshoot below \(b\). The bin supply \(\eta(N-p)/(8+\eta)-O(1)\) still exceeds this after all exceptional deletions. The total special set size satisfies \(s<3.53\cdot10^{-6}n\); the dedicated far heavy-only and small pools are unchanged in relative size. The two ordered choice loss bounds are \(4f+b<.15h\) and \(8.862f+.001q+\) previous core terms \(<.33h\), against at least \(.2h\) and \(.425h-b\), respectively. The largest far degree at a donor combines at most \((1+\delta)(1+\eta/4)n\) from its own guest block and \(\max(.75,1-\eta/2)n\) from the additional sites, below \((2-.23\eta)n\).

Near take whole donor blocks up to \(h\ge .0058n\), again with overshoot below \(b\). Use the exact extra-bin argument of \hyperref[src:Wider-downstream]{Wider-downstream}: the extra-edge mass is at most \(\eta (N-p)n+n\), with at most one extra of size \(\le n/2\). Pairing adds at most one first guest of size \(\le n\) per extra, so \(|U_0|\le4.01\eta n\), \(F<8.01\eta n\), and the original special donor mass is \(<6.01\eta n^2\) including the small \(f\) exceptions. Thus \(s<.006803n\). At \(W_0\), and the corresponding pure-VL donors, raise the \textbf{near only} prior weight cap to \(.475n\). Its final value is at most \(.975n\) since an individual secondary near site weighs at most \(.5n\). The resulting donor-choice exclusions total less than \FitDisplay{F/5+(6.01\eta/.475)n+.662f+.001q+10^{-13}n
                               <.003564n<.625h .} The former \(.25n\) prior cap would not fit this pool. The separate \(Y\) and \(W_D\) choices and degree caps are not changed. For the minor donor terms in both cases use the updated \(15T_L+b+J(4\cdot10^{-12})f+2500\gamma'f<10^{-13}n\) and \(401|D|+15T_L+b<10^{-13}n\).

Take \(B_*=4\cdot10^{-14}n,\ a=1.8\cdot10^{-14},\ B^\dagger=4\cdot10^{-10}b\). The two-sided forest exclusion is still at most \(6b B_*/B^\dagger=.0006n\). With \(D_0=64,D_1=64/\gamma_L,\ p\le1.01\epsilon n<\gamma_Ln/100\) we have \(D_1p\le.505n\), \(D_1<an<B_*/2,\ D_0p<B_*\) and \(2\epsilon n/a<8.69\cdot10^{-8}n<h/20\). Also \(4\epsilon n/B_*<7.82\cdot10^{-8}\), \((2D_0p/\alpha+2p+1)/n<6.5\cdot10^{-15}\) for \(\alpha=(1000D_0)^{-1}\), and \(2D_0^2p/(.03n)<2.2\cdot10^{-16}\); \(2D_0n^{-1/3}<130\gamma_L\). Together with the safe-partner count below these give the same low-forest and deferred-head bounds.

\subsubsection*{2. The finite exceptional-clique step}

Keep \(J=10^4,\xi=1/J,H=300\) and take \(K_0=10^{16}\). Here \(K_0T_L<.004001n\), the bad-degree sites lose at most \(.02n\), and a guest of size at least \(n/2\) has at least \((n/2-T_L)\) leaves. Thus even after these losses and both halvings (an independent bipartition class, then a weight class) the good stock exceeds \(.1n\). The remaining FR45 leaf and injectivity conditions hold: \(Jp<7.9\cdot10^{-18}n\), \(3\cdot10^6q<2.7\cdot10^{-15}n\), \(((H+18)+8(J+102))/K_0<10^{-10}\). The guard and short-assisted overrides are unchanged.

At the \(400m\) stop the \(Z\)-core cap uses \(100\gamma'[409+8(J+200)]<4\cdot10^{-12}\). The moving-guard cap is \(200\gamma'(10^{10}+1)<8.01\cdot10^{-7}\). Thus the blocked fixed-label donor-child weight is below \(8\cdot10^{-6}m^2\), and the light injectivity loss below \(4\cdot10^{-12}(309)m^2\). The two light pair means still sum to less than \(.01m\), using \((4\cdot10^{-12}m+1)309/.333\) and \(409m\cdot309/(.333K_0)\). For spread placement use \(20000\gamma'p(101p+1200p)<2.083\cdot10^{-10}dp\) and the separate \(10^{-10}d\) donor threshold, which excludes fewer than \(.00081d\) donor choices (using the actual \(100\gamma'101p\) degree sum and \(p\le20d\)). The label-edge loss stays \(2\cdot10^{-10}d\); one update is \(101p/K_0\le2.02\cdot10^{-13}d\). These leave the same label probability, chord and \(p\)-factor. The assisted threshold \(10^{-6}q\) excludes fewer than \(.000121d\) donors and one update at most \(3\cdot10^{-10}q\), still within its own margins. In particular spread loads are already in \(100p\pm.001p\) before any selected placement.

The crucial finite comparison is \textbf{not} to assert a light-weight deviation at the smallest \(m\). When the three cells are used \(m>6.6\cdot10^{16}\). Keep the light class \(w\le m^{.875}\). Every selected and auxiliary nonsingle site already has \(w\ge K_0\) by eligibility. For the heavy class the count of noncyclic occurrences at a label or in a guest, through any prefix, is therefore at most \FitDisplay{c_m=\frac{1212m}{\max(K_0,m^{.875})}+2 .} This uses the actual spread cap \((100+.001)p\), \(p\le8m\), selected cap \(409m\) and at most two single occurrences as in FR45, not any supposition that \(m\) tends to infinity. The same cyclic interval argument bounds the number of labels or fixed-label excluded guests by \(\mathcal B=(J+c_m)(1+2J+2Jc_m+c_m^2)\).

Put \(m_*=K_0^{8/7}=1.9306977\ldots\cdot10^{18}\). On \([6.6\cdot10^{16},m_*]\), \(\mathcal B/m\) is a sum of nonnegative multiples of \(m^{-1},1,m,m^2\), convex as a function of \(\log m\), so its maximum occurs at the two endpoints. Their values are below \(.000062\) and \(.007512\). Above \(m_*\), \(\mathcal B/m\) decreases, as its numerator is a polynomial of degree at most three in \(m^{.125}\) with nonnegative coefficients. Hence the eligible count is at least \(.32m\) and fixed-label lost weight is less than \(309(.007512)m^2+8\cdot10^{-6}m^2<2.322m^2\). The heavy upper and lower \(\mu_H+22m,\mu_H-20m\) thus both hold (the lower loses \(9m+3(2.322)m\), plus at most \(954\)). The light estimates are vacuous below \(m_*\), since no selected/auxiliary site has a light weight. At and above it, \(.55m^{.125}>\log(800m^2)\) by \(106.18>90.90\) at \(m_*\) and monotonicity of the difference. The actual light means of FR45 and deviations \(20m,3m\) apply unchanged. Thus the crossing cannot occur, successful selected load is at most \(363m\) and at least \(259m\), \(Q_{xy}\le20m\), and the \(238m>230m\) eligibility proof pays \(K_Z\) exactly.

\subsubsection*{3. Crossing and balanced block shares}

Early at \(I=Q\cup C\) the pending tail and guest bounds are now below \(4.502\cdot10^{-5}n\): the larger tail contribution is \((10^{10}+1)q+363m+(J+200)p\), and the guest contribution is at most \(3\cdot10^6q+(H+18)m+(J+102)p\). The list size still exceeds \(.49n\). Delete earlier heads only for their own guest in the later palettes. Far \(s+4.502\cdot10^{-5}n<.23\eta n\), so the same Galvin step works. Near for \(W_0\) and the other original special guests first color those having at most \(.99n\) outstanding demands (not the former \(.9n\)): tail degree is at most \(.975n\) except a peeled tail belongs to its sole guest, and \(|R|-n>.993n\). The remaining guests have used at most \(.01n\) heads apiece in \(R\); after the first step their lists are at least \(|R|-.01n-.975n>1.008n\), including no prior colors at a peeled label of such a guest. Original donor block guests there finally have lists of size at least \(|R|-.975n>1.018n\). The \(Y,W_D\) and their associated special-guest palettes retain the old, disjoint choices and are not exposed to the enlarged \(W_0\) cap.

Use the same M and NS random directions; in both cases allow row perturbation \(.002\eta n=5\cdot10^{-7}n\) rather than the former narrower one. Since \(\ell\ge1.99\cdot10^{15}\) and the larger of the two bounded ranges is \(.38b\), its Hoeffding exponent is at least \(2(.002)^2\eta^2\ell/(9(.38)^2)>760\) at the minimum \(\ell\); this dominates \(6\ell\) and the slack grows. Safe-degree and second-load tests have larger exponents. The safe neighbors are \(>.53|R|>1.05n\). This check uses the actual larger \(b\); keeping the former row tolerance at this \(b\) would not justify the union.

Far \(s/\eta n<.01412\) and the same exact FR47 row \(t_i-s-2.5b\le T'_i/b\le t_i\) give a mixed row error \(<.04\eta n\), including the relaxed perturbation, and a pure-score span at most \((1-\eta/2)n+s+2.5b\). Thus the same \(.05\eta b\) cut capacity, adjusted share min \(.189\eta b\) and second-load bound work, including the pure VL case. The first-graph degree excess is \(<8.531\cdot10^{-6}n\). With \(P_i\ge.19n\), \(d_f=4.6\cdot10^{-5}<.189\eta\) covers the matching deficit, and \(B^\dagger< (6\cdot10^{-5})(\eta/6)b\) fits the far damaged lists. The two boundary matchings in a chunk are negligible compared with \(b\).

Near the original \(x_{ij}/b\) is within .000126 of \(1/2\). The share-row reference differs from \(t_i\) by at most \(s/2+\eta n+O(b+1)<.003652n\). By the exact total-row estimate, adding at most \(s+2.5b\), the relaxed perturbation, \(B_*\) and rounding gives required correction \(<.01046n\). Use capacity \(\lfloor.0107b\rfloor\) per direction; the smaller-side \(j(\ell/2-2)\) cut gives more than \(.01066nj\). On a safe pair the adjusted first share is still at most \(.325b\), since the shift is \(.19b\); all adjusted shares are in \([.299b,.701b]\) including the two boundary errors. After damage use \(k\ge .298b\) in the first chunks. The NS second mean factor \(.607\) still holds; the correction adds at most \(.0214n\) so \FitDisplay{D_i\le .607t_i+.607(.003652n)+.01n+.0214n+\ell/2+2<.641t_i.} The untouched regular reserve is at least \(.65t_i-s-2b-1>.643t_i\), enough for these \(D_i\) copies. Consequently \(P_i>.352n\) and the exact degree excess \(\delta t_i+s+2.5b<.006806n\) gives relative deficit \(d_n=.0195\), including rounding. In particular \(2+k/(1-d_n)<b\) for \(k\le .701b\), and it is at most \(1.02k\) for safe chunks, since \(k\ge.298b\). The NS damaged recoloring at tolerance \(.02\) depends on the safe \textbf{upper} share \(.325b\), unchanged here, and \(B^\dagger<.02k\). In the pure near VL return there is no damage and the actual score span is at most \(\eta n+s+2.5b\), so its unshifted \([.49b,.51b]\) shares and regular-split margin survive. No other modification is made to the congruence, reserved-resource ownership, or final \(D_i\)-regular Galvin lists. Undo the same mergers and fillers. \(\square\)
\subsection{Aggregate-core Stock : Downstream Calibration}\label{src:Far-reserve-45}
\noindent\emph{Archival source: }\nolinkurl{proof/Far-reserve-45.md}\par\smallskip\noindent\emph{Aggregate-core stock \(10^{-45}\): downstream calibration}\par\smallskip
This is a conditional quantitative supplement to \hyperref[src:Far-reserve-47]{Far-reserve-47} (FR47), not a regular-block proof or a joined cutoff. Assume the same regular-block outputs as \hyperref[src:Larger-regular]{Larger-regular}, but at \FitDisplay{\eta=10^{-4},\quad \delta=5\cdot10^{-7},\quad
 b=2\lfloor 1.4\cdot10^{-17}n/2\rfloor,\quad
 \gamma=1.15\cdot10^{-36},} width \(10^{-7}n\), and at most \(8.7\cdot10^{-9}n\) regular exceptions. In particular the internal edges and all regular cores are spent, the individual remaining degrees are within \(t_i\pm\delta t_i\), and each donor or regular block has an untouched \(\lfloor.65t_i\rfloor\)-regular reserve. Apply \hyperref[src:Two-tier]{Two-tier}, \hyperref[src:Two-tier-49]{Two-tier-49} (T49), and FR47 with these substitutions and the following checks.

For \(n\ge10^{1800}\), take \FitDisplay{\gamma_L=10^{-20},\quad T_L=\lceil 4\gamma_L n\rceil,\quad
 \gamma'=T_L/n\le5\gamma_L,\quad \epsilon=\gamma_L/128,\quad
 \Gamma_C=\gamma_L\epsilon/4=10^{-40}/512.} The resulting C theorem packs under \(\sum_G(s(G)-1)^+\le\Gamma_C n^2\), with \(s(G)\) the number of nonleaves. Hence the quotient \(\Gamma_C/162=10^{-40}/82944>10^{-45}\).

\subsubsection*{1. Donors, high cut and ordinary forests}

TT's count of additional forced exceptions is bounded by \(\Gamma_C n/(4\gamma)<4.246\cdot10^{-8}n\), hence \(f<5.2\cdot10^{-8}n\). Keep the FR47 far donor pool \(h\in[1.5\cdot10^{-6}n,1.5\cdot10^{-6}n+b)\) and the old near pool. Their available regular blocks still outnumber these choices: the bin argument supplies the same \(\eta(N-p)/(8+\eta)-O(1)\) light bin labels far, and near the larger regular exception threshold does not change the donor eligibility. With \(s<1.553\cdot10^{-6}n\) far and \(s<.00481n\) near, the FR47 heavy-only budget \(4f+b<.15h\) and small-pool budget \(8.862f+.001q+\) minor terms \(<.34h\) are conservative. The near addition \(10f+.001q\) is still within its prior slack. In particular there is no joint charge of heavy and small donor roles at one host.

The larger \(\delta\) leaves \FitDisplay{(1+\delta)(1+\eta/4)+(1-\eta/2)<2-.23\eta .} The separate \(Y\) and \(W_D\) palettes have the same demand sizes and head bounds as before (their block degrees increase only to \((1+\delta)(1+\eta/4)n<1.001n\)). The donor ceilings on core and parent-edge charges use \(15T_L+b+J(5\cdot10^{-13})f+2500\gamma'f <3\cdot10^{-16}n\) and \(401|D|+15T_L+b<3\cdot10^{-16}n\), rather than the old smaller upper bound; neither loses a positive fraction of the donor pool.

Use \(a=4\cdot10^{-15},B_*=10^{-14}n,B^\dagger=10^{-10}b,\ D_0=64,\ D_1=64/\gamma_L\) as in FR47. With \(p\le1.01\epsilon n<\gamma_Ln/100\), \(D_1p\le.505n\), \(D_1<an<B_*/2\), \(D_0p<B_*\) hold. The two-sided forest exclusion is still \(.0006n\). We now have \(2\epsilon n/a<3.91\cdot10^{-8}n<h/20\), \(4\epsilon n/B_*<3.13\cdot10^{-8}\), \((2D_0p/\alpha+2p+1)/n<6.5\cdot10^{-16}\) for \(\alpha=(1000D_0)^{-1}\), \(2D_0^2p/(.03n)<2.2\cdot10^{-17}\), and \(2D_0 n^{-1/3}<130\gamma_L\). These leave the same low-forest caps, safe-pair codegrees and deferred-head choices. No ordinary-demand bound has been inferred from \(f\).

\subsubsection*{2. Special finishing and its finite selected-label count}

Keep \(J=10^4,\xi=1/J,K_0=10^{15},H=300\). Then \(K_0T_L\le5\cdot10^{-5}n\), still negligible compared with the independent \(.1n\) viable leaf stock; this lower estimate loses \(K_0T_L\) in the small weights and \(2n/100\) at the bad-degree sites before taking the bipartition and heavy/light partition. The \(J\)-cap is used only for cyclic and spread prefixes, \(Jp<7.9\cdot10^{-19}n\). Assisted prefixes use the separate \(3\cdot10^6q<2.7\cdot10^{-16}n\) charge. Guards and centers on \(Q\) not \(Z\), the single outside site of weight \(<p\), and the C §2 override when \(m<p/8\) are unchanged. For \(p=0\) use the same cell step with empty auxiliary set when needed.

For the temporary \(400m\) selected stop, the degree caps replacing FR47 §2 are \FitDisplay{100\gamma'[409+8(J+200)]<5\cdot10^{-13},
 \qquad 200\gamma'(10^{10}+1)<1.01\cdot10^{-7}.} Thus \(J(5\cdot10^{-13})m\) earlier mixed neighbors and \(1.01\cdot10^{-7}q\) guard incidence are absorbed by the donor counts. The corresponding fixed-label donor-child weight loss is at most \(10^{-6}m^2\), and the fixed-label light injectivity loss at most \((5\cdot10^{-13})(309)m^2\). The earlier-\(y\) and earlier-\(x\) light pair compensators sum to less than \(.01m\), using \FitDisplay{(5\cdot10^{-13}m+1)\,309/.333,\qquad
 409m\cdot309/(.333K_0).} For spread labels \(20000\gamma' p(101p+1200p)<2.603\cdot10^{-11}dp\); the donor threshold \(10^{-10}d\) excludes at most \(1.01\cdot10^{-4}d\), still below \(.001d\). As before, a single update \(101p/K_0\le2.02\cdot10^{-12}d\) and the label's edge cap \(2\cdot10^{-10}d\) fit the \(10^{-8}d\) eligibility loss, independently of the donor-choice count. The FR47 sample chord is unchanged, so the spread auxiliary step finishes with every load in \(100p\pm.001p\) \textbf{before any selected placement}. Assisted guard exclusions are at most \(1.5\cdot10^{-5}d\) donors at the \(10^{-6}q\) test and one update is \(\le3\cdot10^{-9}q\); no assisted edge or common-neighbor test changes.

In the three cells \(m\ge1/(150\gamma_L)>6.6\cdot10^{17}\). Use light weights up to \(m^{.875}\). At every selected-placement prefix the number of \textbf{noncyclic} selected and auxiliary occurrences of a heavy guest, or at a fixed label, is at most \(c_m=1212m^{.125}\). Indeed spread labels and guests have at most \((100+.001)p\) previous placed auxiliary weight (apply the already successful spread conclusion, \textbf{not} its old temporary \(200p\) stop); the selected caps are \(\le409m\) and \(\le309m\), respectively. We have \(p\le8m\). Nonspread, noncyclic exceptions contain at most two further single occurrences, and guards on \(Q\) are disjoint. All counted nonsingle weights exceed \(m^{.875}\) in the heavy class. Cyclic auxiliary windows are still exactly those of LEF, possibly empty. In the same pair-avoidance formula, \FitDisplay{\mathcal B=(J+c_m)(1+2J+2Jc_m+c_m^2),\qquad \mathcal B/m<.014946 .} The ratio decreases since its numerator is a polynomial in \(m^{.125}\) of degree at most three. Thus heavy eligibility exceeds \(.318m\); the exact upper bound \((m\mu_H/3+9m)/(.318m)+9m\) is below \(\mu_H+24m\). The fixed-label accumulated excluded weight is \(309m\mathcal B+10^{-6}m^2<4.619m^2\), so M §4 gives a lower bound \(\mu_H-23m\): subtract \(9m+3(4.619)m\) and at most \(954\) for rounding the cell sizes and their weights. The light means between \(\mu_L-.01m\) and \(\mu_L+12m\) follow from the same T49 numerators with the new caps above. Keep light deviations \(20m,3m\) from LEF. At the lower \(m\) endpoint the relevant \(.55m^{.125}\) exceeds \(92.85\), whereas \(\log(800m^2)<88.75\); the margin increases. Thus \(8m^2\exp(-.55m^{.125})<.01\) through the first crossing and beyond. Successful selected load is at most \((309+24+12+20)m=365m<400m\) and at least \(256m\), with \(Q_{xy}\le20m\) as in T49. The Hall eligibility \(235m>230m\) pays the complete remaining \(K_Z\).

\subsubsection*{3. Shared palettes and integral return}

The early tail bound at \(I=Q\cup C\) is now \((10^{10}+1)q+365m+(J+200)p<1.9\cdot10^{-5}n\), and the guest bound \(3\cdot10^6q+(H+18)m+(J+102)p\) is smaller. Both hold using \(m\le f, q\le9p/8\); \(D_1p\) remains paid only there. Thus the early lists still exceed \(.49n\); \(s+1.9\cdot10^{-5}n<.23\eta n\) proves the common far list bound, and the near \(.1n\) earlier-head allowance is still counted by outstanding degree. The separate \(Y,W_D\) and other donor resource sets do not share an edge with that color.

The FR47 exact mean-row bounds use \(t_i-s-2.5b\le T'_i/b\le t_i\), with no \(\delta t_i\) term. Increasing \(b/n\) to at most \(1.4\cdot10^{-17}\) leaves all its rounding, fair direction, cycle and flow margins, with the new strictly smaller \(s\). Hence the same shares, including the safe damaged-pair quotas, apply. The pointwise degree excess in the first graph is now \(\delta t_i+s+2.5b<2.554\cdot10^{-6}n\) far, using \(t_i\le2n\), and \(<.004811n\) near. This distinction uses one \(\delta t_i\) only in the \textbf{max} via the exact mean row; it does not rely on a two-sided individual degree bound after spending. Take \(d_f=1.4\cdot10^{-5}\) since \(P_i\ge.19n\), and retain \(d_n=.014\) since \(P_i>.36n\), including rounding. Far \(d_f<.189\eta\) gives \(2+k/(1-d_f)<b\) on undamaged chunks and \(2+k/(1-d_f)<(1+6\cdot10^{-5})k\) on safe damaged chunks, which have \(k\ge(\eta/6)b\). Near use the existing \(\chi_0=.02\) only on safe chunks and \(k\ge.30b\). The actual per-pair \(B^\dagger\) is below both allowances. All other head counts and the exact second-graph Galvin couplings are those of FR47, including the pure VL far return, and no internal or crossing edge is spent twice. Undo the same mergers and fillers. \(\square\)
\subsection{Aggregate-core Stock by Enlarging the Far Reserve}\label{src:Far-reserve-47}
\noindent\emph{Archival source: }\nolinkurl{proof/Far-reserve-47.md}\par\smallskip\noindent\emph{Aggregate-core stock \(10^{-47}\) by enlarging the far reserve}\par\smallskip
Use the already proved regular \hyperref[src:Larger-regular]{Larger-regular} interface unchanged, including \(\gamma=9\cdot10^{-39}\), \(\delta=2.5\cdot10^{-7}\), \(\beta=10^{-18}\), \(\eta=10^{-4}\), and fewer than \(1.41\cdot10^{-9}n\) regular exceptions. Keep \hyperref[src:Two-tier]{Two-tier} (TT), \hyperref[src:Large-exceptional-finish]{Large-exceptional-finish} (LEF), \hyperref[src:Two-tier-49]{Two-tier-49} (T49) and \hyperref[src:Short-stock-87]{Short-stock-87} (SS87) with the substitutions below. At \(n\ge10^{1800}\) set \FitDisplay{\gamma_L=10^{-21},\quad T_L=\lceil4\gamma_L n\rceil,\quad
 \gamma'=T_L/n\le5\cdot10^{-21},\quad\epsilon=\gamma_L/128,\quad
 \Gamma_C=\gamma_L\epsilon/4=10^{-42}/512 .} Then the same aggregate C theorem applies at \(\sum_G(s(G)-1)^+\le\Gamma_Cn^2\), where \(s(G)\) counts nonleaves. In particular \(\Gamma_C/162>10^{-47}\). This is not a bound on an independently prescribed exceptional mass or on the order of S and P.

\subsubsection*{1. Available donor labels and actual crossing degrees}

TT's forced intermediate exception count is at most \(\Gamma_Cn/(4\gamma)<5.426\cdot10^{-8}n\). With the regular exceptions take \(f<5.57\cdot10^{-8}n\). In the \textbf{far} branch enlarge the donor union to whole blocks of total size \(h\in[1.5\cdot10^{-6}n,1.5\cdot10^{-6}n+b)\). There are at least \(\eta (N-p)/(8+\eta)-O(1)\) eligible light bin labels before deleting \(D,E\), so this requires no change to the donor guests' upper size \((1+\eta/4)n\). The near choice \(h\ge.0044n\) is unchanged. Use the same allocated fractions for the heavy-only pool, \(W_0,W_D,Y\), and the near paired labels. As the unrestricted and giant counts are at most \(2\epsilon n\), the special union satisfies \FitDisplay{|S|=s<1.556\cdot10^{-6}n\quad\hbox{far},\qquad
   s<.00481 n\quad\hbox{near}.} In the near case the standard \(|U_0|\le4.01\eta n\) bound and the existing \(h\) give this even adding \(f\). The far heavy-only pool loses at most \(4f+b<.15h\) labels; the small pool has at least \(.425h-b\) positions and loses at most \((8.662+.2)f+.001q+\) the negligible contact/block terms, below \(.34h\). These are the same individual charges as in \hyperref[src:Split-far-donors]{Split-far-donors} §1; the donor slack no longer requires \(f/h\le .02\). Near the extra regular and forced exceptional rows add at most \(10f+.001q\) to the underlying near donor estimate, still negligible compared with its \(.37h\) bound. The giant-donor and high-vertex lists remain disjoint from these lists.

Keep \(D_0=64,D_1=64/\gamma_L,\ p\le1.01\epsilon n<
\gamma_Ln/100,\ D_1p\le.505n\). In the low forests take \(a=4\cdot10^{-15},B_*=10^{-14}n\), \(B^\dagger=10^{-10}b\). Then \(2\epsilon n/a<
3.91\cdot10^{-9}n<h/20\), \(D_1<an<B_*/2\), and \(D_0p<B_*\). The two-sided cap excludes at most \(6bB_*/B^\dagger=.0006n\) labels. The other bounds are \(4\epsilon n/B_*=3.125\cdot10^{-9}\), \((2D_0p/\alpha+2p+1)/n<6.5\cdot10^{-17}\) for \(\alpha=(1000D_0)^{-1}\), \(2D_0^2p/(.03n)<2.2\cdot10^{-18}\) and \(2D_0n^{-1/3}<130\gamma_L\). Thus the same \(.03n\) forest choices and compatibility bounds apply. Changing \(B^\dagger\) here changes neither the safe-partner sets nor any edge spent in a guest.

After §2 below the \textbf{successful}, completed selected load at \(Z\) is at most \(363m\). Use that bound for the crossing palettes, not the temporary \(409m\) cap. Indeed the two early pending degree tests of \hyperref[src:Early-tail-palettes]{Early-tail-palettes} use \FitDisplay{\begin{aligned}
 (10^{10}+1)q+363m+(J+200)p&<2.023\cdot10^{-5}n,\\
 3\cdot10^6q+(H+18)m+(J+102)p&<2.023\cdot10^{-5}n.
 \end{aligned}} They hold with \(q\le9p/8,\ m\le f\). At the early \(I=Q\cup C\) color only its lists pay \(D_1p\), and they still exceed \(.49n\). Far \(s+2.023\cdot10^{-5}n<.23\eta n\) gives the original \((2-.23\eta)n\) degree comparison in the remaining palette. Near the \(.9n\) outstanding-degree split uses the original \(.1n\) count of earlier same-guest heads, including this color, not an additional uniform early-head subtraction. All actual leaves, passive heads and special/donor palettes therefore rejoin as before.

\subsubsection*{2. Smaller finite remainder at the larger exceptional scale}

Use \(J=10^4,\xi=10^{-4},K_0=10^{15},H=300\). Then \(K_0T_L\le5\cdot10^{-6}n,\ Jp<7.9\cdot10^{-20}n\), and \(((H+18)+8(J+102))/K_0<10^{-10}\). Use the T49 split of assisted and cyclic prefixes: \(3\cdot10^6q<2.7\cdot10^{-17}n\) is paid to the \(.1n\) stock, not to the smaller \(J\)-budget. The guard/center sites live in \(Q\), not \(Z\), and the single outside site has weight \(<p\). The \(m<p/8\) case uses C §2 and no selected step on \(Q\); \(p=0\) has no auxiliaries and uses the same selected-cell test with empty auxiliary set.

With the \(400m\) stop, the local caps are \FitDisplay{100\gamma'[409+8(J+200)]<5\cdot10^{-14},\qquad
 200\gamma'(10^{10}+1)<1.01\cdot10^{-8}.} The previous \(Z\) degree and donor-child caps thus keep their original margins. Previous \(J\) earlier contacts and up to two earlier guards cost at most \(5J\cdot10^{-14}m+1.01\cdot10^{-8}q\); together with the whole-block exclusion and leaf-core terms this is below \(10^{-15}n\). In spread auxiliaries the fixed-label weight loss \(20000\gamma'p(101p+1200p)\) is at most \(2.602\cdot10^{-12}dp\), and the \(10^{-10}d\) donor test costs at most \(1.01\cdot10^{-5}d\) choices. The single update \(101p/K_0\le2.02\cdot10^{-12}d\) still gives the \(2\cdot10^{-10}d\) parent-edge and \(10^{-8}d\) combined label exclusion. The T49 sample chord remains stronger than \((j/d)^{10j}\) for \(j/d\le10^{-6}\) and \(e^{-100j}\) otherwise: at \(v=.2\) the exponent is at most \(-.041j/\xi\), and at \(v=\frac12\log(d/j)\) it is at most \((1.07\sqrt{j/d}-.4\log(d/j))j/\xi\). The mean and overrun bounds \((\xi+10^{-8})p\) down, \((\xi+10^{-6}/10)p\) up and mean at most \((100+\xi)p\) still give \(100p\pm.001p\), hence the same exact \(p\)-factor. The assisted \(10^{-6}q\) test excludes at most \(1.5\cdot10^{-6}d\) donors and one update is at most \(3\cdot10^{-9}q\), within the same margins. Its star forests are unchanged.

In the mixed three cells \(m>6.6\cdot10^{18}\). Use light weights up to \(m^{.88}\) and \(c_m=2201m^{.12}\) in the LEF cyclic interval bound \(\mathcal B=(J+c_m)(1+2J+2Jc_m+c_m^2)\). Here \(\mathcal B/m<.01036\) at the lower endpoint and decreases. Thus heavy choices have at least \(.32m\) eligible labels and the loss in the fixed-label inequality is \(\le 309m\mathcal B+10^{-7}m^2<3.202m^2\). This keeps the T52 bounds \(\mu_H+22m,\mu_H-20m\): the lower loses less than \(9.606m\) above the \(9m\) overshoot and negligible cell rounding. The light \(.333m\) choices and fixed-label means of T49 apply with \(K_0=10^{15}\); in particular its pair means are still below \(.01m\), and all means below \(350m\). The union \(8m^2\exp(-.55m^{.12})<.01\) at \(6.6\cdot10^{18}\) since the exponent exceeds \(99.70\) and the log prefactor is below \(88.75\); it decreases thereafter. Thus the successful upper selected load is \((309+22+12+20)m=363m\); the lower is \(259m\) and pair loss \(20m\). The old exact Hall payment with \(238m>230m\) remains valid.

\subsubsection*{3. Far balancing, both with and without damage}

In the mixed far return keep M §5.2's preliminary directions and safe-pair rule. The original span of \(t_i\) is at most \((1-\eta/2)n\), so \(|R|=N-s\) with the new \(s\) still gives \(x_{ij}/b\in[.24\eta,1-.24\eta]\). The safe \(>.53\ell\) condition supplies \(>.53|R|>1.05n\) partners. Use SS87's exact row \(t_i-s-2.5b\le T'_i/b\le t_i\), not an additional \(\delta t_i\) allowance there. The preliminary mean debit is at most \(s/2+1+2ns/|R|+2b\). Adding \(s+2.5b\), \(10^{-4}\eta n,\ B_*\) and rounding \(\ell/2\) gives row error below \(.04\eta n\). Use far correction capacity \(\lfloor.05\eta b\rfloor\) per direction per block pair instead of \(\lfloor.005\eta b\rfloor\). A cut of smaller side \(j\) has at least \(j(\ell/2-2)\) edges, so its capacity exceeds \(.049\eta n j\). Thus the integral row adjustment works with the same cycle and complementary shares. The final shares are in \([.189\eta b,(1-.189\eta)b]\), including rounding, and safe first shares remain below \(.49b\). Even subtracting \(B^\dagger=10^{-10}b\) from a first share gives actual \(k\ge(\eta/6)b\). The second total is still \(D_i\le .56t_i+.011n\): the added correction uses no more than \(.05\eta b\ell\), and the preliminary mean and round terms are as above. Thus the same regular reserve fits \(D_i\), and \(P_i\ge.19n\).

In the pure VL far return use its \(x_{ij}\) calculated with the \textbf{actual} row scores \(w_i=T'_i/b\), not the mixed balancing. Their span is at most \((1-\eta/2)n+s+2.5b\), as one end may lose \(s+2.5b\). At the new \(s\) the initial shares lie between \(.237\eta b\) and \((1-.237\eta)b\); the VL rounds and cycle correction \(\lceil4+20b/\ell\rceil\) still leave the weaker \(.189\eta\) interval. Its unchanged fair directions and \(P_i,D_i\ge.22n\) still follow from the row totals. There are no damaged pairs on this return.

In either far case the exact row gives degree excess at most \(\delta t_i+s+2.5b<2.057\cdot10^{-6}n\). Thus \(d_f=1.1\cdot10^{-5}\) bounds the relative first matching deficit, including rounding at these sizes. For undamaged chunks \(2+k/(1-d_f)<b\) using \(k\le(1-.189\eta)b\). For safe damaged chunks this quantity is at most \((1+6\cdot10^{-5})k\) by \(k\ge(\eta/6)b\). The enlarged pair cap \(B^\dagger=10^{-10}b\) fits the prescribed color errors \(\chi_0 k\): use \(\chi_0=6\cdot10^{-5}\) far (its minimum allowance is \(10^{-9}b\)) and \(\chi_0=.02\) on safe near chunks \(k\le.325b\), with the original near \(k\ge.30b\). The near orientation, exact row error \(.00732n\), capacity \(.008b\), degree and rounding bounds are unchanged. All heads left after these prescribed first-color counts are used by the same Galvin lists for the second graph. Thus all block and special payments remain exact before undoing the mergers. \(\square\)
\subsection{Direct Prescribed-path Endgame with Live Finite Codegrees}\label{src:Fast-terminal-stock}
\noindent\emph{Archival source: }\nolinkurl{proof/Fast-terminal-stock.md}\par\smallskip\noindent\emph{Direct prescribed-path endgame with live finite codegrees}\par\smallskip
This is a local size replacement for \hyperref[src:Large-stock-path]{Large-stock-path} at its \(60\le t\le96\) stock (or either of its separately justified initial A accuracies). Write \(v=t+17,\ m=N-1\), and keep its rounded parameters, exact demands and all independently verified branch input conditions. In particular keep \hyperref[src:Direct-path-size]{Direct-path-size} (DP) and its (DE), retained test order, parity and raw spending bounds. Use \(\Pi\le U^6\) with \(U\le10^{9v}\) here. No ordinary matching or geometric size is inferred. The sufficient additional size for \textbf{all A--G}, including the auxiliary conditions, is \FitDisplay{m\ge10^{400v}.\quad\text{(FP)}} Keep \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} (FR), \hyperref[src:Whole-paths]{Whole-paths} (WP), and the exact fractional laws and repairs there. We only replace the finite-error and matching size comparisons as stated below.

\subsubsection*{1. Actual retained supports in A, C and E}

In DP §2 take the two finite deviation tolerances both equal to \FitDisplay{d_*=\frac{\Gamma b_{\rm loc} N}{10^{12}(D+1)^4},
                 \qquad b_{\rm loc}=10^{-40v}.} Do not change \(c,\xi_{\rm path}\), the definition of \(b_*\) in their choices, or any systematic raw, trimming, bulk or physical-loss allowance. These new deviations apply to the actual retained statistical tests, as follows.

\begin{itemize}
\tightlist
\item
  In A test 1 there are at most four density or mask factors. Test 2, although unrestricted in these labels, uses at most eight free labels, eight occupied labels, and one group. A group's fraction is at least \(\sigma_{1,-}/2\); mask factors are at least \(\delta_-/2\) and occupied factors at least .8. Tests 3 and 4 use respectively one adjacency and one per-row anchor fraction, or group and column-anchor fractions and at most two additional free labels. Thus even the two \(\sigma_{1,-}\) factors with two free factors, or one group with sixteen mask factors, give a positive reference well above \(b_{\rm loc}N\). Test 5 is the unchanged factorial bound. Actual normalization of the raw trimmed comparison and the bounded deterministic errors are as in DP. In particular \(d_*\ll aN\) by the stock exponents and \(\Gamma\le1\), so the per-column availability budget for the original parity leaves and the original loss bounds on initially qualified rows are unchanged. The \(4aN\) physical loss and original (P3) cost still use the restricted-AB separate comparisons, not \(d_*\).
\item
  For C an index count has at most four physical factors and eight mask factors, by the total-order condition; their product, including an exterior factor at least \(N/3\), is well above \(b_{\rm loc}N\). Anchor-side counts use at most one \(\sigma_{1,-}\)-sized row fraction, one density factor or one \(\sigma_{1,-}\)-sized group fraction, and the fixed factor 1/4. Guest counts including C.v use at most one group, one anchor fraction and eight site statuses. These lower targets all exceed \(b_{\rm loc}N\). We used \(p_-\ge10^{-4v},\ \delta_-\ge10^{-v},\ \sigma_{1,-}\ge10^{-9v}\), active and full denominators differing by one, and the fact that only \(J_0\) contributes a marked-index test. The original \(4cN\) comparison remains in place.
\item
  In E a paired-index forecast has at most four physical factors of size at least \(\lambda_-^2\), at most eight free-label factors of size \(\delta_-/2\) or more, at most four marked fractions at least \(\lambda_-/2\), an outside factor \(\ge m/3\), and at most four physical vacancy factors of size \(10^{-8}\) or more. The pre- and post-vacancy forecasts exceed \(2\cdot10^{-55v}m\). All surviving single-star forecasts use a nonempty anchor-side or indexed-side set initially of size at least \(\min(\sigma_{1,-}/8,\lambda_-/2)m\), a density factor and a vacancy factor. With restricted AB the smallest J1 star is not needed. Use \(\zeta_D=\zeta_E=10^{-55v}\) in FR. D's positive forecasts and W-D inequalities were verified in DP §3. Nothing here asks for a new small-support statement about an arbitrary weighted count.
\end{itemize}

The finite A and C deterministic losses listed in DP, including the \(N^{.7}\) term from geometry, and the combined \(d_*\) deviations are less than \(\Gamma b_{\rm loc} N/100\) at (FP). For A the exponent \(d_*^2/(100N)\ge N/10^{119v}\) suffices; for C the transposition exponent \(d_*^2/(128N^{1.6})\ge N^{.4}/10^{119v}\) suffices. Thus the second and third conditions of the adapted (C0) and every output error in DP still hold, with \(b_{\rm loc}\) used only for the finite comparison. The original witness, stock and parity arguments are unchanged, as are the full input tests and output identities.

\subsubsection*{2. Initial finite path codegrees}

Use FR's reserved split and normalized ordinary law in both D and E. The rank is at most \(B=14\), padded to equality with private tokens if necessary. A path on five to eight vertices has \(3\le b\le6\) interior positions. For a given path, requiring any \(j\) distinct free positions at distinct specified legal sites costs at most \(2\tau^{-3j}m^{-j}\) up to \(j=b\). This extends (D2) without a new pattern test: in the quotient of completion counts, expose remaining free labels in any order and use the one- or two-neighbor counts with the already specified labels fixed, omitting at most \(k\) earlier sites per step. The extra prescribed-edge factors only occur at edges with both endpoints specified. Each given site costs its free-set denominator \(\ge\tau m\); relative to unconditioned sampling it accounts for at most two more forced edges with densities \(\ge\tau\). An incompatible forcing has zero weight. The product of the at-most-two completion approximations per position has ratio at most two since \(k\le8\) and \(h\le10^{-35}\), \(k/(\tau^3m)\le h\). After reserving and normalizing the weight bound is \(4\tau^{-3j}m^{-j}\).

For a specified collection of \(l\) tokens put \FitDisplay{b_l=m^{-.68-.18(l-2)},\qquad 2\le l\le B .} All its initial joint masses are at most \(b_l/4\). For \(l=2\) use the old \(4Q/m\). If there is a private token, the collection lies in just one hyperedge, of weight at most \(4\tau^{-3b}m^{-b}\). Since \(b\ge3,\ b_l\ge m^{-2.84}\) and \(\tau\ge10^{-4v}\), this fits (FP).

Otherwise \(3\le l\le B\). Split by which of the named physical or slot labels are used as new interior labels (\(\le2^{2l}\) choices), and let \(j\) be the number of such distinct labels. Choose which positions carry them in at most \(14^j\) ways for any candidate path. The number of possible paths after these restrictions is at most \(m^r\), where: * \(r=0\) if a path token is specified or if a slot (fixing the forest) and an attachment (fixing a prescribed endpoint) occur. The latter fixes at most one path by injectivity of the prescribed endpoints within a forest. * \(r=1\) if there is a slot but no attachment or if only physical tokens occur and at least one is an attachment. In the latter case there is at most one path in each of the at most \(m\) forests at the given anchor name. * \(r=2\) if there are only internal physical edges.

There are at most \(j\) slot tokens, at most \(j-1\) internal edges if the interiors are nonempty, at most two attachments, and at most one path token. If \(r=0\), \(l\le2j+2\); at \(j=1\) only one attachment can occur, as no interior position meets both fixed endpoints, so \(l\le3\). For \(r=1\) with a slot \(l\le2j-1\), and in the other case \(l\le j+1\). For \(r=2\), \(l\le j-1\). Thus for \(d=j-r\), always \(d\ge1,\ j\le2d,\ l\le2d+2\), and \(d=1\) forces \(l\le3\). The total initial mass is bounded by the worst of these terms with the factor \(2^{2l}14^j\cdot 4\tau^{-3j}\), at most \(10^{25dv}m^{-d}\). When \(d=1\) the spare power of \(m\) is at least .14, and when \(d\ge2\) it is at least \(.64d-.68\ge.3d\). Both cover the constants and \(b_l/4\) at (FP). The label split is static; no future independent placements are presumed.

\subsubsection*{3. Grow one degree of a live set at a time}

Use WP's \(\lambda,s_{\rm PN},J,A,\mu\) and potentials, but jointly stop on a failure of a normalized codegree condition \FitDisplay{Y_L(j)=s_{\rm PN}^{(l-1)j}W_L(j)\le b_l .} Here \(W_L(j)\) is the current joint mass. Before failing, the active pair cap is \(\bar b=10^{48v}m^{-.68}\), since \(s_{\rm PN}^{-J}\le10^{48v}\). The normalized one-step argument of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} §3 ignores removal of the named tokens themselves and upper bounds the true next sum, with equality if they all survive. Using actual current pair mass in the survival law gives total relative drift at most \(2B^2(J\lambda)\bar b<1/8\), summing only entered rounds while those tokens are still present. A changed mark or coin reads at most \(B\) one-order extensions of \(L\); therefore the normalized jump is at most \(2B s_{\rm PN}^{-J} b_{l+1}/b_l\le10^{49v}m^{-.18}\). At the largest order no such extension exists. The sum of probabilities times normalized bit-change bounds is at most \(8\lambda B\) before a stop, by the incidence count of CH; hence the entered-round cumulative variance is below \(10^{50v} m^{-.18}\). Treat an entered first failed round as in WP's and \hyperref[src:Whole-credit]{Whole-credit}'s stopped analysis. The exponent at tolerance 1/4 exceeds \(m^{.18}/10^{51v}\). There are at most a polynomial number of sets, including private tokens and times: at most \(m^{1000}\) suffices even if each individual legal assignment receives fourteen distinct private names. The exponents suffice at (FP). Starting below \(b_l/4\), these caps exclude any first codegree failure on its surviving named tokens. This is not a conditioned-on-survival probability estimate.

Use WP's whole-run active-credit and product potential argument with \(\bar b\) above. The active degree/credit exponent at \(\lambda/32\ge10^{-48v}\) exceeds \(m^{.68}/10^{146v}\), and \(\bar b\) also suffices for the drift comparison at \(\lambda/64\). The local variance and jump estimates are unchanged. Now the FR retained scale is at least \(s_0\ge \zeta'm\ge10^{-75v}m\); \(\mu\ge10^{-45v}\) still. Thus even the smaller of the two potential and support exponents is at least \(m/10^{168v}\). The reserve mass, local forecast and repair exponents of FR are smaller requirements as well: its local split exponent uses \(e_0^2\zeta'm/8\) with \(e_0\ge10^{-19v}\). Hence all the previous error and recovery guarantees, including one set of matching and repairs for all tests, hold at (FP).

\subsubsection*{4. Whole-run rank-three matching for G}

Keep the construction, tests and parameters of \hyperref[src:Local-greedy-G]{Local-greedy-G} (LG), including \(\mu=s^5\) with \(s=\sqrt{\lambda_-\sigma_{0,-}}\le10^{-100}\). Use \(M=\lceil s^{-40}\rceil\) and \(b=(N-1)/2\ge s^{-200}\), retaining the other two host-size terms of (LG). The size changes for orientations, nesting, substrate and the exact absorber are the same as in \hyperref[src:Tighter-G-floor]{Tighter-G-floor} except for the two exponents: the nested relative error is at most \(4s^{16/3}<10^{-34}s^2\) and \(\Delta(A)\le10^4v_{\rm abs}^4\le10^{22}s^{-160}<s^{35}n_1\), where \(v_{\rm abs}\le3M/\alpha\) and \(n_1\ge\alpha b/2\). Using the bound \(v_{\rm abs}\le2M/\alpha\le3s^{-40}/\alpha\) gives the displayed constant \(10^{22}\). No change to the integral switch or fresh-choice exclusions is made. At \(b\ge s^{-200}\) the same score concentration, fibre cut estimates and \(.008D\) final fibre tests still hold. One uses \(2s^{100}b\) in orientation and \(D\ge25s^3m_{\rm chest}\) in the final fibres, with \(m_{\rm chest}\ge b\).

At a level of size \(n\ge M\), use the same fractional triangle law, with weights at most \(2/(p^2n)\). Use WP §§2--4's \textbf{whole-run} analysis with \(B=3,C=8,\ L_0=2C^4=8192\), \(\mu=s^5\), \(A=1+\log(10^{10}(L_0+1)/\mu)\), \(\lambda=\mu/[10^{100}(A+1)]\), \(z=1-\lambda(1+\lambda)\), \(J=\lceil A/\lambda\rceil\). At this point \(z\) is the matching survival fraction, not the physical scale \(s\). With \(x=\log(1/s)\ge100\log 10\), one has \(A+1<5.2x\le s^{-.05}\), \(\lambda\ge s^{6.1}\), \(-\log z\le1.01\lambda\) and \(z^{-2J}\le s^{-10.6}\). Two edge tokens determine at most one triangle. Thus the \textbf{actual} entered pair mass is deterministically bounded by \(\bar b=s^{-14.6}/n\), even giving each individual triangle the full inflation and using \(p\ge2s^2\).

For unit credit WP gives cumulative drift \(4CB^2(A+1)\bar b<\lambda/64\); variance \(32C^2B^2(A+1)\bar b\le s^{-.12}\bar b\); and jump \(2CB\bar b\le s^{-.03}\bar b\). Bernstein at \(\lambda/32\ge s^{6.12}\) gives exponent at least \(n s^{27}\). Use the original entered-round version, ignoring removal of the chosen token only to compute the auxiliary credit and charging the first failed round. Tracking its actual surviving prefix proves the same degree cap needed by the extra-removal coin. These inequalities follow, for example, from \(\bar b\le s^{25.4}\), \(18432\le s^{-.07}\) and \(48\le s^{-.03}\). The relevant tests and round ends have a polynomial union since \(J\le s^{-6.2}\le n\).

For each LG test use its original support scale \(q=\max(s^9 n,\min(s_0,n))\), or \(q=n\) for a projection. The WP potential drift is unchanged: the constant \(100B^3(3C+3)^{B+1}<2\cdot10^9\) times \(q(J\lambda)(\lambda+\lambda/8+\lambda+\bar b)\) is below \(\mu q/10\). In the two exposures the probability sums are at most \(96\lambda q\) and \(144\lambda q\), since all provisional isolated triangles meeting the support are disjoint. The Lipschitz constant \(L_0(B^2+2B)\le122880\) is unchanged. After summing entered rounds both variance sums are together at most \(s^{-.25}q\), using \(J\lambda\le A+1\). The centered maximum jump is at most \(s^{-.06}\). At tolerance \(\mu q/(100L_0)\ge s^{5.06}q\) the exponent is at least \(s^{10.4}q\); in particular it is at least \(n s^{19.4}\). The still-active support test uses the same first exposure with the weights \(z^{J-1-j}\), so the conversion to uncovered after the last round costs \(<\mu q/50\), just as in WP. This gives LG's simultaneous precision \(\mu q\) directly at \(M\), not a new claim of independence between its two vacancies.

All LG greedy, veto, next-inner and projection computations can now be reused. As in Tighter-G-floor, their conditional exponents are at least \(10^{-60}s^8n\) when invoked and beat \(100\log(10n)\) at \(n\ge s^{-40}\). All exact edge, slot and guest assignments are the same. Since \(\log_{10}(1/s)=2t+13.5+\log_{10}2\), the alternative host floor \(2s^{-200}+2\) is less than \(10^{400t+2764}\), and the other two host requirements are smaller. This is below (FP).

\subsubsection*{5. Remaining finite comparisons}

At \(m\ge10^{400v}\), the unchanged proposal \(r_0=\lceil N^{.3}\rceil\) is greater than \(4\mathrm e\Pi^2\) since \(\Pi\le10^{54v}\). The direct D estimate (W-D) uses \(\zeta_D=10^{-55v}\) and costs less than \(220v\). The remaining actual (RP) size comparisons of DP §3, including \(km^{-.4}\le e^2\) with \(e^2\ge10^{-104v}\), hold at (FP); \((10^5/\gamma_D)^{20}\le10^{360v+100}\). The F and live-set comparisons fit \(10^{110v}\). No geometric or raw empirical loss was charged to the enlarged finite deviation, and no omitted physical family has been reinstated. \(\square\)
\subsection{Smaller Original-hub Geometry}\label{src:Faster-hubs}
\noindent\emph{Archival source: }\nolinkurl{proof/Faster-hubs.md}\par\smallskip\noindent\emph{Smaller original-hub geometry}\par\smallskip
Use \hyperref[src:Original-hubs]{Original-hubs} (OH), including the old-primary and late-secondary interfaces of \hyperref[src:Old-primary]{Old-primary} (OP) and \hyperref[src:Late-secondary]{Late-secondary} (LS). Here are alternate \textbf{geometry and public-test} hypotheses; no stopped scalar, matching, repair or terminal conclusion follows from this note alone. Keep the kernel, colors, stock and coefficient hypotheses there, in particular \(1/a_A\le U^8,\ 1/c<U^{23},\ p_-\delta_->U^{-1.2}\) in P. Set \FitDisplay{\begin{gathered}
   U\ge10^{275},\quad X,h\le U^{.2},\quad 18\le x\le23,\qquad
   N\ge U^{x+36},\\
   v=\log N,\quad \xi=U^{-x},\quad T=\xi N/v,\quad
   \eta=U^{-5},\quad e=\eta/1000,\quad K=\lceil100U^5\rceil.
 \end{gathered}} The public precisions are \(\tau_{\rm main}=U^{-16}\), \(\rho_{\rm pin}=U^{-10}\), and \(\omega_G=U^{-11.5}\) for the other normalized means except where otherwise specified. This is not a requirement to realize individual basic-hit deviations at precision \(\omega_G\). Use the link cap \(\lfloor T/(UK^2)\rfloor\); omitting the extra \(U\) in the denominator only weakens the geometric restrictions.

\subsubsection*{1. Skeleton and proximity}

At \(N\ge10^{14850}\), \(v\le N^{.00032}\). In OH §1 use \FitDisplay{q_0=3N/T,\qquad B_0=7N/(eT)\le U^{x+5.014}v,\qquad
 D=\lceil100Kv/\xi\rceil\le U^{x+5.015}v .} All initial and paired-exit size inequalities there hold. In particular \(40K^2T<\eta N/10\) even at \(x=18\); \(K/T<U^{-30}\), \(e^2T>4K^2\), \(q_0< eD\), and \(D(q_0+2)<N\), so the free-pin lower bound follows as before. Use the two old placement stages with \FitDisplay{V_b=U^{x+.25}N^{.0007},\qquad V=U^{x+5.25}N^{.0007}.} The caps with \(v^2\) fit by \(.00064<.0007\). The sorted insertion losses satisfy \(q_0+2U^{.2}q_0^2<\omega_G N/10\) and the delayed placements through first crossing have \FitDisplay{5V+q_0V_b<U^{-12.67}N.} Indeed \(2x+.25+.00102(x+36)+\log_U3-(x+36)<-12.68\) at \(x=23\), the worst endpoint. The old full-domain redrawing law, all earlier-neighbor and opposite-boundary checks, and the actual incidence accounting are unchanged.

Take the initial \(P^2\) threshold \(U^{-19.5}\), retaining adjacency, and the realized thresholds \FitDisplay{\varepsilon_0=U^{-18.37}N^{-.0002},\qquad
 \varepsilon_1=U^{-11.35}D^{-1}N^{-.0002}.} The estimates on \(L\) from OH still hold; replace \(.00032\) in its read bound by \(.00038\), using \(1.15\cdot.00032<.00038\). The two realized additions are thus at most \(3U^{.9}N^{.00038}/\varepsilon_j\). For them and the total smaller \textbf{host-host} degree respectively use \FitDisplay{A=U^{19.40}N^{.0007},\quad W=U^{12.5}D N^{.001},\quad
       R_h=U^{19.6}N^{.0007}.} Initial adjacency is bipartite and the sum of a row of \(P^2\) is at most four. The smaller-relation total degree fits \(V/10\), since the initial adjacency costs at most \(2U^{.2}q_0\). In particular \(V_0=V\) and \(R_h\) fit both OP geometry hypotheses.

\subsubsection*{2. Ranges and public estimates}

Add the one-variable LS test with backup rather than secondary physical factor, \(O_{0,i}(r)U_i(r)B(r,y)\), for legal \(i,y\). This still costs \(2XU\), has the same shadows and disjoint addresses, and has no product of two colors at one address. Also include the uniform backup average at a moving label with at most one backup slot and \textbf{three} distinct backup physical factors; its other names must be pairwise far, including the guest. Its prescribed full mean is one up to the deterministic omissions; each address is distinct. The range is \(U^4\), and the ordinary backup estimate below gives error less than \(.01\), in particular an upper bound of two. Missing labels, actual prohibitions and actual unavailable colors cannot increase a nonnegative average. All these lists, absolute majorants and fixed-host tests for the basic mass at first children are specified in advance. The latter use the same \(\le3T\) per anchor and \(\le10N\) per guest in the unary pin test and in each basic-hit test; realized concentration for the latter is a separate requirement.

In OH §2 let \(R=U^2,U^4,U^{6.45}\) for the main/old/direct, backup and remaining nonpin lists. The last refinement follows from \hyperref[src:Host-balls]{Host-balls} §2: when the anchor varies, two earlier direct factors and one additional physical factor cost at most \(U^3\) and the other modifiers at most \(2X^3\). When the guest varies, two slots and the entire former coefficient bound cost at most \(100X^2U^6\). Fixed factors stay outside. The OP means and extra one-variable LS mean fit \(U^2\). Use the same per-exposure tolerances as OH: \FitDisplay{N^{-.0002}\cdot
       \begin{cases}
          U^{-16.3}&\text{main, old, direct},\\
          U^{-11.8}&\text{remaining nonpins including backup},\\
          U^{-10.3}&\text{pins}.
       \end{cases}} The initial nonpin bias \(10^5 RU^{-19.5}\), the overlap drifts \(800(L+1)\varepsilon_0 R\) (terminal pins use \(R=U^2\)) and \(800(L+1)\varepsilon_1U^{1.1}D\) for the other pins, and the accumulated deviations give before omissions errors below \(U^{-16.2},U^{-11.7},U^{-10.15}\) respectively. For instance the drift exponent for the largest remaining nonpin list is at most \(-18.37+6.45+.03+\log_U800<-11.87\). The raw oscillation and later read exponents for nonpins exceed \(N^{.998}/U^{38}>N^{.02}\), as \(2(11.8+6.45)+.9<38\). For raw pins the exponents exceed \(N^{.999}/(U^{25}V)>N^{.02}\); after the raw step they exceed \(N^{.998}/(U^{27}D)>N^{.05}\) using the same \(U^4 D/N\) stopped variance sum. The last check uses \(59(.998-.00032-.05)>23+5.015+27\).

At the worst endpoint \(x=23\), \FitDisplay{\begin{aligned}
 W/N&\le U^{-18.407},\\
 AD/N&\le U^{-11.524},\\
 V^2/N&\le U^{-2.41}.
 \end{aligned}} Indeed the first two exponents are at most \(12.5+5.015+.00132\cdot59-36\) and \(19.40+5.015+.00102\cdot59-36\). In \hyperref[src:Weighted-erasure]{Weighted-erasure} §§3--4 use \(d_*=U^{-25}N^{-.001}\) and final weight threshold \(U^{-23}\) in both comparisons. We have \(20qU^{.2} B_0/N<d_*/10\), \(d_*N/D>N^{.08}\), and the second moment-comparison exponent still exceeds \(N^{.0009}\). The additional pin costs obey \FitDisplay{10^5U^{1.1}(U^{-23}+AD/N)< U^{-10.3},\qquad
     10^7U^{12.2}V/N<U^{-18}.} Thus the pin normalizers and incoming tests, including extra slots, retain their precision. The nonpin omissions cost at most \FitDisplay{\begin{aligned}
 100U^2[W+(K+20)V]/N&<U^{-16.3},\\
 100U^4(K+20)V/N&<U^{-21},\\
 10^5 U^{6.45}(V+W)/N&<U^{-11.9}.
 \end{aligned}} The first is the main/old/direct estimate, with the larger relation charged on the finitely many tested spokes only. The second is the backup estimate, including the added uniform test, since the larger relation suppresses no backup. The last pays other nonpin omissions. These give the claimed public estimates simultaneously.

\subsubsection*{3. Substitutions and placement}

Use the OH changed-proposal comparison with \(-12.67,-12.65\) in place of \(-11.68,-11.66\); in particular \(U^{.02}>10^5\). In (DS) the restored loss \FitDisplay{10^4X^3U^2(U^{-12.65}+10^6Vv/N+W/N)<U^{-10}} is on the \textbf{last predecessor product only}. The \(U^{-17}\) independent smoothing retains exponent \(N/U^{40}\); the two direct-mean substitutions obey \(1000X^3U^2\tau_{\rm main}<\omega_G/100\). The extra saturated partners at a step total at most \(8NUK^2/T\), using \(T/(UK^2)>2\) and the same integer-floor allowance. In fact \(8UK^2/T<U^{-24}\). Consequently \FitDisplay{400XU^2[10^6(R_h+1)v+100(V+1)+8NUK^2/T]/N<U^{-20}.} This is the OH §3 fixed-ball comparison with unchanged weighted trigger tests and no entire guest charged repeatedly per old name. Separate actual per-step exclusions \(10(V+1)+8NUK^2/T\) remain below \(U^{-15}N\). We also have \(B_0/N<U^{-30}\), hence \(12B_0XY^2<10^{-10}X\zeta p_-^2 N\) at \(Y=100/p_-\le U\), and \(8UK^2/T\) fits \(\zeta/Y,10\zeta/Y^2\) for \(\zeta=10^4\eta\). In the OP geometry charges \(3T|F|<U^{-17}N\), \(3(T/N)V(V+R_h)/N<U^{-20}\). The LS centered secondary sum at \(U^{-7}N\) still has exponent \(>N^{.55}\), since \(.45\cdot54>14+2+2.4+5+6/275\). None of this asserts the old-primary or ordinary scalar accuracy at a new basic-hit tolerance.

\subsubsection*{4. Integrated comparison and parity}

Use the OH intensity comparison with \FitDisplay{C_*\le 10^3 UV/a_A+10W<U^{-18.3}N,\qquad
  100U^6W/N<\omega_G/100.} In S one omits the inverse \(a_A\). For clarity, in the \textbf{additional geometric losses only}, use \(10^7 U^9 C_*/N<U^{-9}\) in place of the old \(10^5U^{12}C_*/N\) sufficient proxy. Here is the count at this scale. A missing tested physical pair costs at most \(U^6\) on its ideal scale, once per missing partner. In either orientation of an internal edge, a lost normal slot costs at most \(U^6/N\) per contributing guest, with at most \(2C_*\) such guests per tested pair. These are the same bounds as \hyperref[src:Tiered-projection]{Tiered-projection} §5. For a suppressed primary-to-first factor inside an internal comparison, use (T2) there with the internal-edge weights. The remaining restoration after those actual anchor images are fixed uses the scaled two-position density, two slots, the common physical tag, and at most the primary and secondary tags. The absolute bound \(2Y_* X^6\le U^3\) from LS applies to this whole term, not once per endpoint. Even allowing the previous \(U^6\) coefficient before that restoration therefore costs at most \(U^9\). For the loss of an extra slot in a primary-edge average, the fixed-anchor coefficient is at most \(X m_a\), with the slot and restored physical tag each at most \(X\); for the lower comparison bridges were discarded beforehand. Thus the same bound applies. Neither calculation reintroduces a direct sampling weight after the actual image has been fixed.

Explicitly, the majorant \(N^{-1}\sum_{a\in i}m_a1_{\{u_a\in Q_1(y)\}}\) has row and column sums at most \(10W\) and \(100W\) respectively for the free-pin primaries, by guest totals and the unary actual host bound. For the extra slot the majorant \(N^{-1}\sum_{i\in Q_1(z)}\sum_{a\in i:u_a=y}m_a\) has the same bounds in the opposite order. If all primaries are used together, a host bound \(400N\) suffices instead. Summing over the other guest index and dividing by \(N\) where the internal-edge comparison requires this, and allowing both orientations, stays within the displayed \(10^7\) constant. This proves only the integrated geometric charges; all other scalar, signed and structural losses are separate. The physical comparison is not a pointwise lower bound at suppressed entries.

Finally take \(P_0,P_1\le4V,\ H=800V^2,\ E\le V,\ R_q\le4V\) in (DE). Then \FitDisplay{1604V^2<p_-\delta_-N/1000,\qquad
 p_-\delta_-N/(10^5V)>N^{.49},\qquad 400Vv<cN.} For the middle inequality use \(59(.51-.0007)>23+5.25+1.2+5/275\). The actual moved count, parity concentration and Hall checks are unchanged from OH §4: \(4V+8V/\delta_-<N^{.7}\), \(4V<a_A N/100\), \((16V+2)/(\delta_-N m_0^2)<\beta^2\) at \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). All power comparisons improve above the corresponding endpoint. \(\square\)
\subsection{A Smaller Count Suffices for the Last Old-label Smoothing}\label{src:Final-smoothing}
\noindent\emph{Archival source: }\nolinkurl{proof/Final-smoothing.md}\par\smallskip\noindent\emph{A smaller count suffices for the last old-label smoothing}\par\smallskip
Use \hyperref[src:Direct-side-roots]{Direct-side-roots} (DSR), with the same definitions, shadow side roots and absolute pin estimates. Take \FitDisplay{U\ge10^{300},\quad X,h\le U^{.2},\quad
 26\le x\le31,\quad r=\max(x+46,2x+18),\quad N\ge U^r ,} \FitDisplay{\omega=U^{-12},\quad \rho_{\rm pin}=U^{-10},\quad
 \tau_{\rm main}=U^{-21},\quad 1/a_A\le U^{15},\quad
 p_-\delta_->U^{-1.2},\quad 1/c<U^{23}.} Keep the same geometric and structural hypotheses. This only changes the estimates below. It requires that the stopped ledger allow \(U^3\omega\) for a restored ordinary scalar comparison before its exterior factors, as in \hyperref[src:Moderate-stops]{Moderate-stops}. The stopping exponents themselves, matching and terminal calculations are separate.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Initial sets.} Use the same DSR powers \(V_0,V,A,W,D\) with \(\log N\le N^{.00025}\) (at the smallest floor \(10^{21600}\), the left side is below 50,000 and the right side above 250,000). The first section still applies: in particular \(D(q_0+2)/N\le4U^{2x+10.1}N^{-.9995}<1\), \(e^2T>4K^2\) and \(40K^2T<\eta N/10\). Replace the initial \(P^2\) threshold by \(U^{-24.4}\). The corresponding raw bias \(10^5 R U^{-24.4}\) from DSR §2 is below \(U^{-22.3}\) for main/direct and below \(U^{-16.3}\) for the other nonpin lists. Retain both realized thresholds and take \(R_h=U^{24.55}N^{.0006}\), which covers the initial host-host degree plus \(A/10\) and equality. The initial adjacency cap and sorting calculation hold with the new tolerance: \(B_0+2q_0U^{.2}B_0<\omega N/10\).
\item
  \textbf{Exposure and erasures.} The nonpin exponents from DSR, \(N^{.999}/U^{48}\), still exceed \(N^{.02}\). The raw pin exponents \(N^{.999}/(U^{25}V)\) do too; the stopped pin exponents \(N^{.998}/(U^{27}D)\) exceed \(N^{.09}\), since \(r(.998-.00025-.09)>x+37.1\). The pilot comparison still gives \(20q U^{.2} B_0/N<d_*/10\) and \(d_*N/D>N^{.04}\), with \(d_*=U^{-32}N^{-.001}\). In the tight cases \FitDisplay{\begin{array}{ll}
   W/N\le U^{-23.30},&AD/N\le U^{-11.33},\\
   V^2/N\le U^{-6.004},&3V+q_0V_0<U^{-12.68}N.
   \end{array}} Indeed the first two use \(r-x\ge46\) and \(r\le80\) at the floor with inflations \(.00125r,.00085r\) respectively. The last two use \(r-2x\ge18\) with inflations \(.0012r,.00085r\), and \(3< U^{.002}\). Thus \FitDisplay{10^5 U^{1.1}(U^{-30}+AD/N)<U^{-10.2},\quad
   100U^2[W+(K+20)V]/N<U^{-21.2}.} The other nonpin, direct, and backup bounds of \hyperref[src:Ideal-pin]{Ideal-pin} §§2--3 hold directly; in backup \(100U^4(K+20)V/N<U^{-24}\) is already enough. For the fixed small-set charge \FitDisplay{400XU^2[100(V+1)(R_h+1)+8NK^2/T]/N<U^{-13.1},} using \(x+5.95+24.55+.0012r+2.2+5/300<r-13.1\). Without the multiplier the exclusions occupy less than \(U^{-15}\) of the names; this is for the \textbf{ordinary} local tests, not the probability of having to change an old-skeleton proposal.
\item
  \textbf{Pay changed proposals only at their last use.} The probability of a needed old proposal change at any step before stopping is at most \(2U^{-12.68}\), leaving the same \(4/N\) point bound. For the basic weights \(a_v\) in \hyperref[src:Host-balls]{Host-balls} §3, the compensator for changed weight is at most \(80U^{-12.68}N^2\); the same moment at \(1/(10N)\) gives the simultaneous bound \(U^{-12.66}N^2\), since \(U^{.02}\ge10^6\). The separate global count \(800V^2\) for parity and the per-name \(10^5 N\log N\) hit tests are unchanged. In (DS) the full cost of changes is now at most \FitDisplay{10^4X^3U^2\big(U^{-12.66}+10^6V\log N/N+W/N\big)<U^{-10}.} This loss enters \textbf{only} when replacing the final structural sum, after dealing with any other predecessor as in \hyperref[src:Delayed-skeleton]{Delayed-skeleton} §4. All previous tests use the actual labels and their actual point or multiplicity bounds, not a conditional expectation given proposal agreement. Thus charge (DS) to the scalar budget \(U^3\omega=U^{-9}\), not a new bare \(\omega\) test. Independent smoothing at tolerance \(U^{-17}\), direct means and final slot comparisons are unchanged. The pre-adaptive normalizers, pin tests, singleton tests and conditional concentration tolerances have not been changed by this accounting.
\item
  \textbf{Terminal geometry.} As \(1/a_A\le U^{15}\), the intensity-based \(C_*<U^{-23}N\) in both cases and \(10^5U^{12}C_*/N<U^{-10}\); \(100U^6W/N<\omega/100\). Here the \(V^2\) bound is used only on the parity side: \(1604V^2<p_-\delta_-N/1000,\ N^{.4994}> U^{x+7.2}\) and \(400U^{23}V\log N<N\). Hence the same (DE) and Hall checks as DSR still hold. Each order comparison improves above its floor. \(\square\)
\end{enumerate}
\subsection{Separating the First Ordinary Position at a Retained Pin}\label{src:First-position}
\noindent\emph{Archival source: }\nolinkurl{proof/First-position.md}\par\smallskip\noindent\emph{Separating the first ordinary position at a retained pin}\par\smallskip
Work under \hyperref[src:Three-accuracies]{Three-accuracies} (TA), including the original-hub convention of \hyperref[src:Sliding-hubs]{Sliding-hubs} (SH), the raw subcolors, kernel and auxiliary hypotheses and the actual order of the replacements. Now set \FitDisplay{U\ge10^{235},\quad 100\log U<h\le X\le U^{.188},\quad
 x=13,\quad N\ge U^{39},\quad v=\log N,\quad
 T=U^{-13}N/v,\quad z=.95.} Use \(K=\lceil100U^5\rceil,\ e=U^{-5}/1000\), cap \(\lfloor T/(U^zK^2)\rfloor\) and in P require \(p_-\delta_->U^{-1},\ 1/c\le U^{20},\ 1/a_A\le U^6,\ Y\le U\). This is conditional on the same separate ordinary, stopped, matching and terminal estimates as TA. It changes the retention rule for winning pins, \textbf{not} the initial prohibitions, actual occupancy, played-edge restrictions or mutually disjoint color classes.

\subsubsection*{1. Where to permit the extra winners}

Use three nested realized relations \(Q_p\subseteq Q_0\subseteq Q_1\) by the same rule as \hyperref[src:Tiered-projection]{Tiered-projection} (TP), starting with identical adjacency and \(P^2\) prohibitions. The thresholds, in this order, are \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=
 (U^{-12.405},U^{-13.57},U^{-6.936}D^{-1})N^{-.0002}.} Use \(Q_p\) rather than \(Q_0\) at the late geometric deletion of a winning entry: check its slot and physical pair against this relation. Still remove all entries lost through old occupancy and played pairs. Keep \(Q_0\) elsewhere, including the direct, secondary, backup, shadow and terminal filters, with the \hyperref[src:Raw-spoke-geometry]{Raw-spoke-geometry} convention of zeroing normal factors \(E,G\) on \(Q_1\). A retained winner still consumes both resources, including all surplus. A resource newly permitted to that winner cannot be spent as another color: the winner and the zeroed colors are not reassigned, and initial protected pairs and slots have never been available to that winner.

Here is the full separation exception. For a free pin of guest \(i\) at \(p\), its own pair of names \(i,p\) need only be outside \(Q_p\); the original hub edge itself is already paid. In particular the shadow at \(i,p\) is zero, as required. Other separation tests on earlier images for legal steps still use \(Q_0\), and on normal factors \(Q_1\). The following checks refer to simultaneous prelisted estimates, never to the distribution conditional on the final relation.

\begin{itemize}
\tightlist
\item
  A free pin is the entrance to an off-hull component, never one of two old ends of a meeting component. It can be the earlier endpoint of a bridge to a new anchor; such a bridge supplies no earlier direct factor in (A), and the first ordinary position may have a secondary tag as allowed below. The one earlier direct factor from it in an anchor-placement test is raw. In an average over \(u\), the tag \(D(p,u)\) with shadow \(U_i(u)\) therefore needs only initial separation of \(i,p\), already enforced. A further raw factor does not alter this fact. With a further normal physical factor the possible overlap is between the shadow and that normal factor, at the same fixed names and separation as before. In particular this relaxation does not apply between the two earlier names of a meeting. Eligibility at a prescribed target, extra neighbor filters at the new anchor, and upper comparisons by extending omitted groups are unchanged.
\item
  In \hyperref[src:Tree-messages]{Tree-messages} the first ordinary position attached to this pin may call for \(E(p,u)G_i(u)\). At \textbf{that variable position only} use the weaker drift bound with \(\epsilon_p\). The remaining fixed child and secondary tests may be retained: the other names are separated as before, including the filtering of prescribed labels, and the range at this position is at most \(UX^5\). Allow local error \(U^{-9}\). There is at most one such entrance per atom: removing a free pin separates its branch from the entire connecting hull. If the first label itself is fixed there is no variable average there; its actual tags are restored. At all other steps use \hyperref[src:Quadratic-pilot]{Quadratic-pilot} (QP), with local errors \(U^{-12.75}\) at regular positions and \(U^{-11.2}\) at its at most three exceptional positions. The sum is at most \FitDisplay{KU^{-12.75}+3U^{-11.2}+U^{-9}< KU^{-12.65}.} Thus the same prefix and telescoping estimates hold. The all-order upper bound disregards later prescriptions and uses at most one first and one secondary exception. Uniform backup, including an optional extra physical tag, needs only the original raw disjointness and its .01 tolerance. The fixed-label primary averages with a pin and a further varying normal tag still have their \(Q_1\) guard as in TP §5.
\item
  In S the request row at a free-pin parent may now have \(i,p\) close in \(Q_0\). Use the first line of (I) of \hyperref[src:Atoms]{Atoms} for all \(i,p\) outside \(Q_p\), on the same coefficients. The range \(U^2\) of the terminal tests gives drift at most \(800(L+1)U^2\epsilon_p<U^{-10.35}\); the two ordinary geometric omission counts at this variable sum still use \(Q_0\). The second line of (I) still distinguishes host pairs by \(Q_0\), and the last line retains its slot guard by \(M_i\). The witness tests (J) use the same raw protections. Explicitly extend also \hyperref[src:Effective-S-terminal]{Effective-S-terminal} §2 item 3, (3), to triples \(y,i,j\) pairwise outside \(Q_p\). This is the same prelisted deterministic test, with factors \(R^0_{yz},M_i(z),M_j(z)\) of modulus at most one and the same \(U^2\) range and weaker drift bound above; its coefficient is fixed before the colors. In its §3 request witness \(W_{yix}\), both \(i,y\) and every actual helper pair \(j,y\) are outside \(Q_p\); discarding \(j\)'s equal or \(Q_0\)-near to \(i\) still leaves \(\delta^3 N/(2\cdot10^4)\) helpers as the excluded count is at most \(1+V\). Thus (3) applies even if the request being repaired is at a retained pin. In the binary completion keep the close-pair convention on physical edges, not the relaxed pin relation. In P there is no new marked ancestor at a free pin. In neither application does an ordinary test call for the already paid hub-to-pin edge.
\end{itemize}

\subsubsection*{2. Do not pay a worst-case direct loss in each hub}

In \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE) §§3--4 charge the lost \textbf{winning indicators} against the realized additions to \(Q_p\). Keep the old-neighbor and occupied-slot estimates for both the pin and its multiplier. The following changes refer only to \textbf{additional geometric} zeroings, not to initial prohibitions, actual unavailable tags or played pairs.

For a normal multiplier in an average against a pin, restore all late geometric zeroings in that multiplier for purposes of the public comparison, including additions to \(Q_0\). This is exactly the proof in TP §5 since the entire restored set is in \(Q_1\): extend nonnegative upper estimates and count the loss in the signed and integrated versions by (T2) and its incoming-slot counterpart. In (T2) itself only one site is prescribed, costing \(2UX^3\) by \hyperref[src:Separate-shadow]{Separate-shadow} (SS) §4: one transition or density, one slot, one primary factor, at most one extra secondary. This is a bound on summed slot errors, not on every realized pin set. For the integrated two-position comparison use the full allowance as in TA.

For a direct multiplier \(D(u,y)\) of a pin predecessor restore its late geometric deletions \textbf{in this comparison only}. Use the resulting upper bound as in SS (3). For the reverse comparison charge the difference on the actual injections. In detail, this predecessor average occurs in the all-guest, \(N^{-2}\)-scaled grouped tests of SS §§2--3, not the single-guest normal primary comparison. In the latter, direct means at a fixed earlier pin have the variable neighbor averaged, not the pin. For each predetermined structural upper array of SS §3 denote by \(b_a\) the mass carried by a pin predecessor \(a\); the grouping includes children and depth-two majorants, with total at most \(10N\) per guest per array. At prescribed \(y\) the new discrepancy is bounded before normalization and multipliers by \FitDisplay{\sum_a b_a{\bf1}_{p_a\in Q_0(y)}\le\omega_{\rm g}N^2,
             \qquad\omega_{\rm g}=U^{-11.5}.} Indeed the ball of hosts is fixed before injections. The unary test (B) on the unmodified structural weights, without any direct multiplier, gives conditional mean at most \(100N\) per label, as in SS §3. There are at most \(R_h\) hosts in the ball. One independent hub contribution is at most \(10N\), so the same exponential moment as in SS gives failure at most \(\exp(-\omega_{\rm g}N/20)\). The estimate holds for every entered subset by nonnegativity. Equivalently, use the restored tag in the grouped injection martingale and subtract this bound from its realized value. The restoration does not authorize any step with a prohibited edge. Including the direct factor itself and the exterior factors of TA, this error is at most \(2UX^4\omega_{\rm g}\) before common replication. No assumption of uniform relative retention of a direct neighborhood in a small winning set is used.

Keep the ideal denominators of \hyperref[src:Ideal-pin]{Ideal-pin} until these comparisons. Use \FitDisplay{\rho_0=U^{-7.55},\quad \rho_D=U^{-6.61},
           \quad \rho_E=U^{-6.30}.} The second bound concerns the restored direct average, the third the restored mixed normal averages; their actual geometric differences were accounted for separately. The denominator substitution still costs at most \(10^3X^2\rho_0\) by TA's absolute majorants. The public pin term, \textbf{before} the common \(4\cdot10^{12}\), satisfies \FitDisplay{2X^4(\rho_D+U\omega_{\rm g})+2X^3\rho_E<U^{-5.73}.} The coefficients here use exactly the single-slot direct and normal counts of TA §1. Actual injection estimates and basic-mass stopping are not relaxed.

\subsubsection*{3. Arithmetic at the new floor}

Use \(v\le N^{.0005}\) at \(N\ge10^{9165}\) and write \FitDisplay{\begin{aligned}
 q_0&=3N/T,\quad B_0=7N/(eT)\le U^{18.017}v,\quad
 D=\lceil100K v U^{13}\rceil\le U^{18.018}v,\\
 V_b&=U^{13.25}N^{.001},\quad V=U^{18.25}N^{.001},
 \quad R_h=U^{16.3}N^{.001}.
\end{aligned}} Thus \(B_0\le D,\ q_0<eD,\ D(q_0+2)<N,\ B_0<N/(10K),\ e^2T>4K^2\). Keep SH §1's original-hub proof and branch-first ordering: \(q_0+2U^{.2}q_0^2<\omega_{\rm g}N/10,\ 5V+q_0V_b<U^{-11.68}N\). The two caps absorb \(v^2\). The QP pilot has \(L+3\le U^{.03}N^{.0001}\) and \FitDisplay{100(L+1)q(\ell+1)\le U^{.64}N^{.00058}} by \(16\cdot10^6(\log U)^3<U^{.067}\) and \(1.15(.0005)<.00058\). The common pilot comparison costs \(1000U^{20}N^{-8}<U^{-290}\). Use the following degree bounds for the realized additions and the entire large relation, respectively: \FitDisplay{A_p=U^{13.06} N^{.0008},\qquad A=U^{14.23}N^{.0008},
      \qquad W=U^{7.59}D N^{.001}.} Each addition fits three times the read bound divided by its threshold, with room in \(W\) for the initial degree. In particular \FitDisplay{A_pD/N<U^{-7.871},\qquad W/N\le U^{-13.3335},
                 \qquad V^2/N\le U^{-2.422}.}

Use TA's per-exposure tolerances except for pins, now \(U^{-7.8}N^{-.0002}\). With raw range \(U^2\), late stopped variance \(U^4D/N\), the read exponents are above \(N^{.999}/(U^{19.9}V)>N^{.01}\) and \(N^{.998}/(U^{20.5}D)>N^{.006}\), by \(2(7.8+2)=19.6,\ 15.6+4+.64=20.24\). Nonpin exponents still exceed \(N^{.998}/U^{33}\). The accumulated pin deviations are below \(U^{-7.75}\). The unmodified and raw direct products have zero overlap drift. The normal pin drift is at most \(800(L+1)U^{.573}D\epsilon_1<U^{-6.320}\). Terminal pin groups keep their bounded range from TP §3.

In WE take \(d_*=U^{-19}N^{-.001}\), final thresholds \(U^{-17}\): \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\) and the second exponents exceed \(N^{.0009}\). The late costs in §2 have upper bounds \FitDisplay{10^5(U^{-17}+A_pD/N)\cdot
     \begin{cases}
       1&\text{unmodified},\\
       U&\text{direct},\\
       U^{.573}&\text{other nonterminal}.
     \end{cases}} These are below \(U^{-7.84},U^{-6.84},U^{-7.26}\) respectively. The initial cost is bounded by \(10^7 U^{12.2}V/N<U^{-8.47}\). Terminal pin products charge the counts directly as in WE §4. The three claimed accuracies now follow including the denominator correction.

The regular and exceptional message omission costs \(100R[W+(K+20)V]/N\), with \(R=U^{.564},U^{1.94}\), are below \(U^{-12.760},U^{-11.38}\); the usual drifts are below \(U^{-12.96},U^{-11.58}\). For the special first step use \(800(L+1)U^{1.94}\epsilon_p<U^{-10.42}\). The backup omission \(100U^4(K+20)V/N<U^{-11}\) suffices. Other nonpins pay \(10^5(U^{3.61}V+U^{1.76}W)/N<U^{-11.55}\) by QP §2; products with only raw direct tags and one shadow have no \(W\) term. Together with the \(U^{-11.528}\) drift for the \(U^2\) range, the QP raw bias and accumulated deviations, these preserve grouped precision. The pure-direct omissions cost \(100UV/N\); independent-proposal smoothing at \(U^{-16}\) retains exponent \(N/U^{37}\) and the final \(U^{-9}\) comparison. Both the grouped and late-secondary exponents exceed \(N^{.40}\), the latter using \(14+2+12(.188)+5+6/235<.60\cdot39\).

\subsubsection*{4. Remaining transfers}

Here \(K/T,B_0/N<U^{-20},\ 8U^{.95}K^2/T<U^{-15.009}\) by \(\log_U(8\cdot101^2)<.021\). The geometric per-step fraction stays below \(U^{-15}\); SH's distinct fixed-ball compensator is \(<U^{-12.78}\). In OP use \(3T|F|<U^{-12}N,\ 3(T/N)V(V+R_h)/N<U^{-15}\). We have \FitDisplay{C_*\le10^3 UV/a_A+10W<U^{-13.31}N,\qquad
 10^7U^6 C_*/N<U^{-7.27},\qquad
 10^4(2UX^3)W/N<\omega_{\rm g}/100 .} The last bound pays (T2). The preceding one retains the full two-position integrated costs of TA; use \(4U^{-7.25}\) in (R) and \(10XU^{-13.3}\) for the separate preliminary normal slot omission on marked tests. These are not additional paid resources. In (DE) keep \(4V,4V,800V^2,V,4V\), since \(1604V^2<p_-\delta_- N/1000,\ 400Vv<cN,\ .509\cdot39>18.25+1+5/235\) and the remaining PP Hall checks hold with the displayed bounds. This concludes the conditional geometry and public-test proof. \(\square\)
\subsection{Four-owner Regular Tiles at Larger Size Width}\label{src:Four-owner-tiles}
\noindent\emph{Archival source: }\nolinkurl{proof/Four-owner-tiles.md}\par\smallskip\noindent\emph{Four-owner regular tiles at larger size width}\par\smallskip
\textbf{Explicit regular-block bound.} Use \hyperref[src:Dense-masks]{Dense-masks} (DM), \hyperref[src:Fallback-masks]{Fallback-masks} (FM), and their dependencies. With the following substitutions they give the same regular-block conclusion at \(n\ge10^{1800}\): \FitDisplay{\eta=10^{-4},\quad\delta=2.5\cdot10^{-7},\quad
 \beta=10^{-18},\quad\gamma=10^{-41},\quad
 \rho=10^{-16},\quad\theta_h=10^{-17},\quad
 C_g=10^{13},\quad b=2\lfloor\beta n/2\rfloor,\quad
 T=\lceil4\gamma n\rceil .} The size width is \(10^{-7}n\). Fewer than \(1.41\cdot10^{-9}n\) candidates are exceptional; every full block uses its own labels, pays all internal edges, leaves both degree families within \(\delta t\) of its actual mean, and has an integral \(\lfloor.65t\rfloor\) reserve. Below \(e=3\cdot10^{-14},\ \alpha=3\cdot10^{-5},\
 K=300,\ \lambda=2.5\cdot10^{-16}\) and \(z_m=\rho^8\). All \(n\)-asymptotic comparisons used in DM still apply at the same floor, except those explicitly replaced below.

\subsubsection*{1. Smaller owner graph and nine pools}

The former class bound becomes \((2\cdot10^7+1)70\) (same tiny remainder threshold and remainder flags). Short groups plus the original \(<10^{388}\) pruning fit the asserted exception bound. Same preassignments and spread for concentrated blocks.

For a diffuse block use the original threshold \(\tau t\) at which descending weight first totals \(.05bt\). At least \(.03b\) guests have weight at least \(.02t\) above or at this threshold: otherwise the total at those sites is below \([.03(1.01)+.97(.02)]bt<.05bt\). Choose \(\lfloor.03b\rfloor\) of them as owners. Each can supply 200 pairwise nonadjacent such sites since each site has weight \(\le2\rho t\). Give each host four distinct owners and each owner at most 200 hosts. Forbid any pair of owners appearing together twice. To obtain the design, choose four owners sequentially at each host, uniformly among the eligible owners. At most \(.02b\) owners have reached cap. An earlier choice at this host forbids at most 600 old partners and one repeat. Thus at least \(b/110\) choices remain at each draw. For a set of \(j\le10^{-10}b\) hosts, the chance its neighbor set has size \(<2j\) is bounded by the union over containing sets of size \(2j\), with all \(4j\) choices falling in one such set. The simultaneous failure bound is \FitDisplay{\sum_{j\le10^{-10}b}\binom bj\binom{\lfloor.03b\rfloor}{2j}
         (220j/b)^{4j}
 \ \le \sum_{j\le10^{-10}b}[1.1\cdot10^7(j/b)]^j<.01 ;} split at \(\sqrt b\). Two distinct hosts have at most one common owner. Preassign independent sites and forbid new co-occurrence in the placement as in VL. Then for each tail and different tip at most \textbf{one} of its four owners has a site at that tip. These are feasibility conditions, not assumptions on random placement after choosing the owners.

Use nine pools of sizes \(q=b/9+O(1)\), hence \(q\ge b/10\). Within each guest divide its sample and the two subsequent good families greedily between the pools, and randomly permute pool names exactly as in FM. Its total at one pool is at most \((1.01/9+4000\rho+6\rho+4/C_g)t<.115t\), even charging all preassignments and bad weight there; rounding fits the same strict bound. The ordinary mean is \(>.918t\) since the excluded weight over threshold is at most \(.05bt+2\rho t\), owner guests cost at most \(.0303bt\), and samples and all other weights/rounding cost below \(.001bt\). The \(\,10^6\rho t\) aggregate mean bound and the four DM pool permutation bounds (FM (1)) are unchanged: the per-guest amount still does not increase, and the pool capacity is larger. The same-sample amount per pool is at most \(2\alpha qt\), and per guest \(((\alpha+2\rho)/9+2\rho)t < 1.0001\alpha t/9\).

\subsubsection*{2. Primary masks and prefix caps}

Use independent primary probability \(\sigma=.08\), fallback \(\sigma'=.001\); in concentrated blocks keep full masks. Primary and mixed two-label ordinary sums can be bounded respectively by \(1.02\sigma^2 qt\), \(1.02\sigma\sigma'qt\): the aggregate ordinary mean is at most \(1.001t\) by the nonnegative total-mean bound of §1. After fixing the pool permutations these sums are independent over guests with weights at most \(1.01t\), so Hoeffding gives these bounds simultaneously, including the two types of ordered pairs. All other tests remain unchanged at these mask densities. For the union-mask intersection use \(k_*=\lceil10\log(1000\log n/e^2)\rceil\) and the upper bound \(2b(.081)^k\); the actual union density is between \(.08\) and \(.081\). As \(10\log(1/.08)<26\), the smallest mean is at least \(.08b(e^2/(1000\log n))^{26}>n^{.36}\) at the stated floor, so the Chernoff union still succeeds. All-cuts and terminal estimates continue to have \(z_m^2 b\ge10^{-256}n^{.9}\) and \(\sigma e/2>z_m\).

Keep separate route ledgers as in FM. For sample use primary caps \((80,80,.01)\) with fallback threshold trigger \(.95\sigma q\). For bad use \((30,30,30)\) with trigger \(.74\sigma q\). Keep earlier fallback caps. The primary saturated-set proportions are \(\le3.02/80+2\alpha/.01=.04375\) and \(\le7.03/30<.235\). A needed fallback therefore meets the final prefix saturated set in at least \(.049\sigma q\) or \(.259\sigma q\) positions. The all-cuts bound gives fewer than \(z_m q/(.005\sigma)<10^{-120}q\) such guests per pool and role. As in FM this prefix bound, through a putative first failure, leaves \(.99\sigma'q\) fallback choices. Final sample load is at most \(.011t\); bad load at most \((40/C_g+4\rho)t\). Sample and bad degree and child charges including both crossings are bounded by 93 and 43 in their units.

Subsequent good choices cost at most \((1/(.99\sigma)+4)\mu_j+2\rho t<17\mu_j+2\rho t\). As in DM §2, including a random crossing the total charge is at most \(17\cdot8.1+2(2^{45}-1)(5e+2\rho)<149\). Add 93, 43, 10 and one more for total charge \(<300\). Here owner exclusions at a fixed insertion cost at most \(600T\) because there are at most \(3\cdot200\) conflicting owners. At a fixed host use the \(KT\) occupying guests and the same at most 600 conflicting owners per one, each contributing at most \(1.01t\) future weight. The inherited co-core exclusion and edge-collision estimates therefore give, on exactly the same prefix and normalizations as FM, \FitDisplay{10(T/b)(1+K+600+201K),\qquad
 10(T/b)(2K+2+1200K+K^2).} The latter charge has room for \(2\cdot600\) owners per occupying guest, including their \(1.01t\) factor. The dilute preassigned neighbor count is now at most 200 instead of 2000, and the concentrated count is still at most two. With \(T/b\le4.01\cdot10^{-23}\) both bounds are \(<1.81\cdot10^{-16}<\lambda\); also \(11KT<10^{-10}b\). No load assumption after the stop is used.

\subsubsection*{3. Balance, internal Hall and reserve}

In the sample the same \(.95\sigma q\) primary and \(.99\cdot.001q\) fallback bounds apply. For the small sets \(10h/(.99\cdot.001b)<23000h/b\); for larger \(h\) the same all-cuts conditional mean calculation with the nine-pool guest bound gives \(<.53\alpha th\), with \(<.01\alpha th\) more from fallback. Thus the original sample expansion \(.2\alpha th\) holds on all cuts, using the DM large-set coefficient .54 and small-set coefficient \(24000h/b\).

For deterministic weighting retain DM's proof with \(r_0=5\cdot10^{-17}\); \(\lambda<\sigma e/6,\ r_0<\sigma e/15,\
 2z_m/(\sigma r_0)<e,\ 2\lambda/\sigma<.21e\). The same \(5et\) lower and \(320et\) upper allowances are valid. For the tiny regime the FM predictable error is below \(.4et\) since \(1.02\cdot3.2\lambda/(\sigma-2\lambda)<.35e\). Use the combined two-label coefficient \(1.02^2(\sigma+\sigma')/.95<.089\); after the \(et\) chord deviation this gives no exceptional tips. Since its \(\tau\) range is unchanged, all subtype and ordered-pair union bounds are as in FM. The sum of absolute load errors, including width, is at most \FitDisplay{90\cdot440e+50/C_g+2\cdot10^{-7}+2\cdot10^{-10}
       +10^6\rho+100\rho <.9\delta .} The width directly controls the guest errors as well, and \(2T+2b\) does not exhaust the remaining \(.1\delta t\) before internal payments.

In the deterministic tip argument keep \(k=\lceil10\log(1/\tau)\rceil\le k_*\). Because \(\tau\le2\rho\), we have \(k\tau<.001\), so each step of the ordered moment retains at least \(.099t\) ordinary weight instead of the old \(.05t\). Hence at most \FitDisplay{2b\big(1.1(.081)/.099\big)^k=2b(.9)^k
                    \le2b\tau<\tau t} exceptional tips leave any tail. The incoming cap \(11KT\) still follows by counting at most \(KT\) cores containing the tip, each contributing at most \(1.01t\) over all tails. Match the exceptional tails to owners by \(2j\) expansion, losing at most one owner per tail. For ordinary arcs use nine cyclic cells: require orientations at forward differences \(2,3,4\) and choose the rest arbitrarily. A tip receives tails from at most six cells, counting its own. Each tail has \(>.90t-.10t-b>.75t\) eligible ordinary weight after its compensation and the used leaves; any guest contributes at most \(6(.115)t=.69t\) to those cells. Hall pays them exactly as in VL §4. The compensated ordinary load exceeds \(.90t\) by its mean \(>.918t\), adjustment at most \(.011t\) and the stated subtype errors excluding width. Owners and ordinary guests remain disjoint. Concentrated payments and the non-sampled factor are unchanged. For the sampled factor take \(z=12\delta=3\cdot10^{-6}\) again: \(.35z\ge4\delta\) and \(.65z=1.95\cdot10^{-6}<2(.2\alpha)/3-2\delta=3.5\cdot10^{-6}\). The exact claimed interface follows. \(\square\)
\subsection{Local Transport from Approximate Masked Laws to Exact Completion}\label{src:Fractional-transfer}
\noindent\emph{Archival source: }\nolinkurl{proof/Fractional-transfer.md}\par\smallskip\noindent\emph{Local transport from approximate masked laws to exact completion}\par\smallskip
This is the deterministic front end to \hyperref[src:Masked-endpoints]{Masked-endpoints.md}. It tolerates fixed small errors and works with nonuniform physical edge and guest masks. A dense regular example is given in §2.

\subsubsection*{1. Transfer lemma}

Use the setup of \hyperref[src:Masked-endpoints]{Masked-endpoints.md} §1: at most \(2N\) guests, integer requests \(w_{yi}\) at host \(y\) from guest \(i\), forbidden tips \(C_i\), \(D_y=\sum_i w_{yi}\), \(\sum_y w_{yi}\le N\), and \(\sum_y D_y=e(R)\) for a simple residual graph on \(N\) hosts. A legal triple satisfies \(w_{yi}>0,\ yx\in R,\ x\notin C_i\).

Fix \(0<d<1\). Suppose \(w_{yi}\le cN/\log N\) and:

\begin{itemize}
\tightlist
\item
  Every two distinct hosts have at least \(dN\) common neighbors in \(R\). For all \(y,i,j\) the neighborhood of \(y\) outside \(C_i\cup C_j\) has size at least \(dN\).
\item
  For all \(x,z\in N_R(y)\), including \(x=z\), we have \FitDisplay{\sum_{j:x,z\notin C_j} w_{yj}\ge dN.}
\item
  There is an array \(P_{yix}\) zero off legal triples, and between \(d/N\) and \(1/(dN)\) on them. Write \(B_{yx}=\sum_i w_{yi}P_{yix}\). Require \FitDisplay{\sum_x P_{yix}=1\pm\eta\quad (w_{yi}>0),\qquad
   B_{yx}+B_{xy}=1\pm\eta\quad(yx\in R),\qquad
   \sum_y w_{yi}P_{yix}\le 1-d\quad(i,x).}
\end{itemize}

Then for sufficiently small \(\eta,c>0\) in terms of \(d\), and sufficiently large \(N\), all requests can be placed on the edges of \(R\), using each edge once and respecting every guest's occupied set and tip distinctness.

\textbf{Proof.} First divide each positive row \((y,i)\) by its sum. This alters its entries by \(O_d(\eta/N)\), and changes \(B\) by \(O_d(\eta)\): indeed \(D_y\le (1+\eta)N/(1-\eta)\) by summing the approximate equations. Continue to call the corrected array \(P\) with aggregate \(B\).

On each residual edge put \(r^0_{yx}=B_{yx}/(B_{yx}+B_{xy})\). These fractions are bounded away from zero and one, and their row sums differ from \(D_y\) by \(O_d(\eta N)\). The total imbalance is zero. Match positive row errors to negative errors as a nonnegative real transportation plan. For each match of mass \(b\) from \(u\) to \(v\), split \(b\) equally over all common neighbors \(w\). Reduce the directions \(u\to w,w\to v\) by the corresponding share and increase their reversals. The intermediate rows do not change. Each direction is touched by \(O_d(\eta)\) total mass, since the match must have an endpoint at one end of the edge and has at least \(dN\) intermediates. Thus the new \(r\) have row sums \(D_y\), sum to one on each edge, remain bounded below, and differ from \(B\) by \(O_d(\eta)\).

At each \(y\), match surplus columns \(x\) of \(B_{yx}-r_{yx}\) to deficits \(z\) at the same host. For each matched amount \(b\), decrease \(P_{yix}\) and increase \(P_{yiz}\) by \(b/\sum_{j:x,z\notin C_j} w_{yj}\) for \emph{each} positive row \(i\) permitting both tips. This moves aggregate mass \(b\), preserves all row sums, and changes any individual entry by \(O_d(\eta/N)\) in total, by the second condition. For small \(\eta\) the resulting \(p\) stays positive on its entire legal support, between \(d/(2N)\) and \(2/(dN)\), and each guest-tip load is at most \(1-d/2\).

The exchange margin in \hyperref[src:Masked-endpoints]{Masked-endpoints.md} §1 follows: at least \(dN\) rows by weight permit \(x\), and in each such row the mass also permitted by \(i\) is at least \(d^2/2\). Also \(p_{yix}\le O_d(1)r_{yx}/N\). Apply that lemma with fixed constants, reducing \(c\) accordingly. \(\square\)

\subsubsection*{2. A uniform planted leaf reservoir}

For example, let \(h=(q+o(1))N\) guests each reserve \(\ell N+o(N)\) leaves at distinct parents in an \(N\)-host graph, where \(0<q<2\) and \(0<\ell<.1\) are fixed. Let \(A_i\subseteq C_i\) be their anchor sets, \(w_{yi}={\bf1}_{y\in A_i}\), and \(C_i\) the occupied or forbidden set of size \(.8N+o(N)\). Put \(b=.2\). Require \(\sum_i |A_i|=e(R)\), hence \(p=e(R)/\binom N2=2q\ell+o(1)\). The following tests suffice (uniformly, and small enough fixed errors depending on \(q,\ell\) may replace the little-ohs):

\begin{itemize}
\tightlist
\item
  Distinct hosts have \(p^2N+o(N)\) common neighbors in \(R\). Each \(y\) has \(pbN+o(N)\) neighbors outside \(C_i\), and at least \((pb^2/2)N\) outside \(C_i\cup C_j\).
\item
  For distinct hosts \(y,x\), \(\#\{i:y\in A_i,\ x\notin C_i\}=h\ell b+o(N)\). For distinct \(y,x,z\) at least \(h\ell b^2/2\) guests have \(y\in A_i,\ x,z\notin C_i\).
\item
  For every \(i,x\) with \(x\notin C_i\), \(|N_R(x)\cap A_i|\le(p\ell+o(1))N\).
\end{itemize}

Set \(P_{yix}=1/(pbN)\) on every legal triple. Its rows sum to \(1+o(1)\), each directed column totals \(h\ell b/(pbN)+o(1)=1/2+o(1)\), and each guest-tip load is at most \(\ell/b+o(1)<.5+o(1)\). This verifies §1. A maximum-degree perturbation of \(o(N)\) in \(R\) affects neighborhood counts by only \(o(N)\); the exact edge-count identity is still required. Neither a random model nor any independence assumption is needed once the tests hold.
\subsection{Pin Tests After Freezing the Next Transition}\label{src:Frozen-child}
\noindent\emph{Archival source: }\nolinkurl{proof/Frozen-child.md}\par\smallskip\noindent\emph{Pin tests after freezing the next transition}\par\smallskip
This is the public, geometric and signed-omission part of \hyperref[src:Coin-reads]{Coin-reads} (CR) at \FitDisplay{U=10^{224},\quad U^{17}\le N\le10^{8100},\quad x=5.95,\quad
 v=\log N\le N^{.0011},\quad T=U^{-x}N/v,\quad w=3.40,\quad
 K=\lceil100U^w\rceil<U^{3.409}.} Here \(\log_{10}(3808\log 10)<3.95\). Use the same \(X=8.5\cdot10^{41}\), now with \textbf{actual} physical auxiliary reciprocal \(Y=10^{85}\) on both branches. Require the protective, price and actual unfilled-edge margins with pin inflation \(1+U^{-3.43}\), and \(a_A^{-1}<U^{2.58}\) on P. Retain all the actual occupancy, pairing, activation, ordering, upper/lower and common-prefix hypotheses of CR except where changed. Below we bound a coefficient with its actual \(X,Y\) factors or by the previous larger \(10^{105}\) in a concentration \textbf{range} only. We do not use \(2X^5<Y^2\), which is false now. The separate scalar, entry, matching, and terminal proofs are still required.

\subsubsection*{1. Counts and overlap}

Keep CR's read argument with \(q_0=3U^{5.95}v\), \(B_0,D\le U^{9.369}v\), and \FitDisplay{(V_b,V,R_h)=(U^{6.20},U^{9.61},U^{9.585})N^{.0022}.} These absorb \(U^{.2}q_0v,U^{.2}B_0v\). The finite read powers are unchanged with \(1000U^{20}N^{-8}<U^{-115}\). We have \(K/T,B_0/N<U^{-7.61}\), \(e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\) and \FitDisplay{q_0+2U^{.2}q_0^2<U^{-4.84}N,\quad
 5V+q_0V_b<U^{-4.78}N,\quad V/N\le U^{-7.352}.} Take the initial \(P^2\) threshold \(U^{-9.50}\), and \FitDisplay{\begin{aligned}
 (\epsilon_p,\epsilon_0,\epsilon_1)&=(U^{-3.875},U^{-8.20},U^{-3.272}/D)N^{-.0002},\\
 (A_p,A,W)&=(U^{4.102},U^{8.427},U^{3.499}D)N^{.00030}.
 \end{aligned}} Then \(4U^{9.50}+A+2<R_h<V/10\). As \(4.102+9.369+.0014(17)-17=-3.5052\), and likewise \(-4.1082\), the operative bounds are \FitDisplay{A_pD/N<U^{-3.505},\quad W/N<U^{-4.108},\quad
        C_*/N=(10^3XV/a_A+10W)/N<U^{-4.10}} with CR's separate S convention.

\subsubsection*{2. Which factors belong to the pin prediction}

Keep the unmodified, one-direct and mixed classes of CR. In the mixed class take the actual point range \(100X^2 D/N<U^{.384}D/N\) as follows.

\begin{itemize}
\tightlist
\item
  At a single hub with variable pin \(p\), an extra normal edge \(E(p,y)\) occurs only when the \textbf{first} position has prescribed image \(y\). The conditional density there costs at most \(X\). In an adjacent two-position comparison with the next ordinary image \(z\) prescribed too, its ideal transition \(F(z\mid y)\) is deterministic given the guest, originating hub, role and those two labels. Keep it \textbf{outside} this pin comparison. The conditional law on a single rooted component uses the same kernel type for fixed roles; if necessary split off a uniform marked last step. No secondary is prescribed on this edge by Short-bridges. Thus this is the same one-hub list, with only \(F(y\mid p)E(p,y)\) varying. In a two-position calculation with no such edge at the pin, both conditional densities together cost at most \(X^2\). The unnormalized terminal filters cost at most one.
\item
  At a fixed primary image and variable guest there is at most the first-child density and its one extra normal or backup slot, at most \(X^2\), with \(100s_j\) as the original structural majorant. The extra slot test is used only with its separated names. A direct on a pin is always a \textbf{different list}, with its own absolute stop, not multiplied by either of the preceding modifiers.
\end{itemize}

In particular a per-hub comparison does not give an arbitrary bound \(\rho_E\) \textbf{after} restoring \(F(z\mid y)\). The subsequent scalar calculation must include the latter factor.

Also prelist the following nonnegative specializations.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use the unmodified unary incoming comparison on the underlying link-only lists and the two small exceptional meeting lists of Height-28 and Height-26, with their basic charges divided by \(\eta\). Their total per guest is at most \(5N\) (or \(6eN/\eta\)). For this \textbf{upper} comparison only, dominate by the initial predictions before any nonnegative erasure. No extra \(s_j\)-based weighted erasure is needed: the bound \(5N\) in a guest replaces \(\sum_j s_j\le N\) in the absolute and point estimates of \hyperref[src:Unweighted-links]{Unweighted-links} §2, still below the unmodified \(10^4\) total, \(500/N\) raw, \(U^{.03}D/N\) later bounds. For example one slot has predicted total entry mass at most one, with weight at most \(5N\) before scaling by \(1/N\) and the pin denominator. Restore \(\eta\) on this error. The actual denominator change can be charged multiplicatively on the positive sum. In the one-direct conditional calculation the same link-only mass per guest is at most \(5\eta N\); the exterior slot factor is still frozen.
\item
  At fixed \(p,z\) outside the larger relation on P, include the ordinary incoming pin comparison with just the extra slot \(G_i(z)\). Give each pin \(a\) in guest \(i\) the deterministic weight \(d_a\) counting internal edges incident to the first positions below that pin (one count per such edge). Then \(d_a\le10T\) by the basic charge bound and \(\sum_{a\text{ in }i}d_a\le l_i\), the number of internal ordinary edges in that guest. For the \textbf{actual} pin images, simultaneously \FitDisplay{\sum_{a:p_a=p}d_a G_{i(a)}(z)\le 100S N.\quad\text{(1)}} Here \(S\ge10^{-39}\) is the nonpin fraction. Indeed the conditional pre-injection expectation is at most \(2\sum_i l_i G_i(z)/N\) plus the additive mixed comparison and pin normalization errors on the \(N\) scale: use the density cap two, and the nonnegative upper before erasures as in CR. The unary test of Weighted-spokes §3 (WS) bounds the main term by \(8SN\), using \(l_i\le d_i\) for the guest's ordinary incidence count. The errors below are \(<SN\), even allowing \(10^6\) copies. At most one hit occurs per independent hub permutation; its weight is at most \(10TX\). The exponential chord at \(1/(10TX)\) gives (1), with exponent at least \(SN/(10TX)>10^6v\). This is the same actual injection as the other pin comparisons. For the unweighted version at each \(p\), without separation, retain the ordinary \(100N\) unary bound.
\end{enumerate}

\subsubsection*{3. Concentration}

Take per-exposure pin errors \(U^{-3.52}, U^{-3.435}, U^{-2.90}\), each times \(N^{-.0002}\). The largest raw exponent cost is \(2(3.435+.49)=7.85\); hence the raw exponent exceeds \(N^{.999}/(U^{7.95}V_b)>N^{.1}\). Use \(20Y<U^{.39}\) for the direct variance in the units \(D/N\), retaining the old mixed variance upper even though the range improved. Thus \FitDisplay{\max\{7.04+.06,\;6.87+.39,\;5.80+1.43\}+.227=7.487.} Allowing the same \(10^{10}\) factor, the later exponent exceeds \(N^{.999}/(U^{7.535}D)>N^{.003}\). Each exponent exceeds \(10^6v\). Summed stage errors are below \(U^{-3.50},U^{-3.42},U^{-2.88}\).

Use Weighted-erasure with \(d_*=U^{-6.33}N^{-.001}\), final thresholds \(U^{-5.74}\). Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and both chord exponents exceed \(10^6v\). Old-image losses cost at most \(10^5 U U^{-5.74}\). In the \textbf{initial} omissions use \(10^7U^{3.2} V/N<U^{-4.12}\) instead of \(10^7U^{4.2}V/N\). Indeed in the calculation of Token-roles §2 a formal density costs at most \(U\), one variable modifier costs at most \(\max(Y,X^2)\le U\), and on incoming terms the omitted \(30VU^{.2}N\) mass has only one marginal and the same modifier. Unmodified and terminal cases are smaller. This is an ideal charge, not a count times a normalized winner.

The entrance loss \(10^5A_pD/N<U^{-3.482}\) is before the possible mixed multiplier \(U^{.384}\). Retain the \(400A_pD/N\) aggregate one-direct comparison and the separate ball charge. By CR the mixed drift is at most \(800U^{.384}D\epsilon_1<U^{-2.875}\). With the normalization costs \(40\rho_0,10^3X^2\rho_0\) we have \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-3.48},U^{-3.415},U^{-2.865}).} In particular \(2\rho_0<U^{-3.43}\). The unmodified upper specialization of §2 needs only the pre-erasure centered error, with no change of order. Restoring the other modifiers and paying the new surplus are separate obligations.

\subsubsection*{4. Public messages and old images}

Use \(\omega_g=U^{-6.00}\). Take CR's five nonpin tolerances, in order, to be \FitDisplay{U^{-6.74},\quad U^{-5.84},\quad U^{-6.90},\quad
       U^{-4.30},\quad U^{-6.065}} times \(N^{-.0002}\). As \(Y\) decreased, the range, oscillation and later squared-support powers from CR still hold: in a direct list use the \textbf{actual} \(Y^k\) when bounding a product on its support of size \(2N/Y^k\), then bound the remaining nonnegative powers of \(Y\) by the old reciprocal. This includes the three-direct upper-only calculation. Raw remaining lists use \(2(6.065+1.22)\), and the later power is at most \FitDisplay{\max\{2(6.74+.564),2(5.84+1.94),2(6.90+.54),
            2(4.30+4),2(6.065)+2\}+.227=16.827.} The backup term here can use \(2(4.30+2)\), since its true uniform slot and at most three auxiliary tags cost \(XY^3<U^2\). Thus even allowing \(U^{.12}\) for constants the exponents exceed \(N^{.01}\). The two-sided remaining bias, drift and omissions at \(R\le U^{1.22}\), namely \(10^5R U^{-9.50},800(L+1)R\epsilon_0,10^5RV/N\), are below \(U^{-8.25},U^{-6.95},U^{-6.10}\). Pure direct retains \(U^{-6.30}\) by \(100UV/N<U^{-6.34}\); the uniform backup errors fit \(.01\) by \(100U^2(K+20)V/N<U^{-1}\).

For the main regular and exceptional ranges \(U^{.564}, U^{1.94}\), use the same bias and drift and \(100R(K+20V)/N\), giving local errors \(U^{-6.68},U^{-5.34}\). Their sum is at most \FitDisplay{\Delta_0=U^{-3.24},\qquad
             K U^{-6.68}+3U^{-5.34}<\Delta_0.} At the single entrance retain CR's \(X^4\) range. Using the layer-summed drift as in §3, \FitDisplay{800U^{.752}\epsilon_p+100U^{.752}W/N<U^{-3.10}=\Delta_p.} The raw-indicator S request and witness drifts stay below \(U^{-3.84}\). Include the deterministic transition-weighted test \FitDisplay{\sum_z F(z\mid y) E(y,z)G_i(z)\le2N\quad\text{(2)}} where \(F\) is the ideal transition density for a child of a first position, and \(i,y\) have the legal base separation. This is the same main unprescribed regular test, with \(F\) already fixed independently of the pin image (include each role and kernel type). Use base tags for this upper bound. Also include the uniform marked last-step lists with the true scaling \(N\), not \(N/X\).

For the empty prescription and \textbf{each} one- or adjacent-two-position calculation, apply the scaled Tree-messages telescope with \(\Delta_0+\Delta_p\). In particular all-order and uniform prefix upper bounds still hold. When the first position of a component is itself prescribed, every prescribed position is in the initial rooted subtree: the only possible other prescribed label is its child. Every remaining step then has continuation-one, with the fixed tags entirely outside, so \textbf{all} these errors can be charged multiplicatively to the positive leading prescription. This follows by iterated upper and lower conditional mass bounds \(1\pm\epsilon_j\) at the variable steps and the same empty-prescription reciprocal; with \(\sum\epsilon_j\le\Delta_0+\Delta_p\) the total relative error is at most \(8(\Delta_0+\Delta_p)\). A fixed invalid prescription is zero, not a denominator exception. In other cases the usual additive \(8(\Delta_0+\Delta_p)\) error is on the scaled comparison \textbf{before} the fixed tags. The primary edge is not among these fixed tags. No approximation at distant ordinary pairs is used.

Take the independent old smoothing threshold \(U^{-6.8}\) in Early-directs §5, exponent \(>N/U^{16}>N^{.02}\). Use the preliminary \(U^{-4.74}\) and final \(U^{-3.68}\) allowances. In the latter use ID §3's distinction: a single changed proposal costs one \(Y\) and uses the \(U^{-4.75}\) threshold; two fixed old predecessors are interior boundaries and use the nonbranch proposal threshold \(U^{-6.30}\) by \(400 V/N<U^{-7.33}\). In particular \FitDisplay{10^4 X^3 [ Y U^{-4.75}+Y^2(U^{-6.30}+10^6 Vv/N+V/N+U^{-6.8}+2U^{-6.30}) ]<U^{-3.68}.} For the other old costs \(3(T/N)V(V+R_h)/N<U^{-3.65}\), \(3T|F_{\rm exc}|/N<U^{-5.35}\). The unweighted sparse fraction is below \(10U^{-7.35}\); \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-6.3}\). The meeting term \(10^3 Y X^6 K/T<U^{-6.08}\) is separate. Use centered \(U^{-5.1}N\) on the later secondary and the one-position loss, since \(10.20+2(.38)+12(.188)+3.409+6/224,\ 12+5/224<.99(17)\). The signed (T2) cost including \(10^4(2X^3)W/N\) is then \(<U^{-3.52}\).

\subsubsection*{5. Losing only the first-position roles in P}

For the additional integrated comparison of CR §4, keep the base omissions and the fixed-primary \(X^3\) charges, including the real unmodified counts. We improve the internal part at the extra forbidden roles. Write \(p=p_a\) for the earlier pin, \(y\) for the first ordinary label, \(z\) for the adjacent ordinary label. Neither position is special. Remove the two additional vetoes in the following order \textbf{in the comparison only}, without changing the actual assignment support.

\begin{itemize}
\tightlist
\item
  If \(i,y\) are not base-separated the role is in the old base loss. For a fixed \(y\) on the remaining terms, sum over \(z\) using (2). The possible term is at most \(4X^3\) per unit: only the first transition, its attachment and its slot remain. Apply CR's actual two role-majorant sums, \(100W\) each, or their ideal versions. This uses only the base \(i,y\) guard.
\item
  For fixed \(z\) and a missing \(i,y\) \textbf{slot} guard, drop the entire corresponding pin-first summand when applying the mixed comparison. The missing summand on the ideal side has first density at most two after averaging the pin, not the product of two worst tags. More explicitly the pin density times the first transition averaged over \(p\) gives the original one-site marginal at \(y\); the primary tag has been replaced in the other, eligible mixed averages only. Do not perform any pin averaging at a prohibited slot. Keep \(G_i(y),G_i(z)\), the next transition and the physical factor \(E(y,z)\le3/S\) of WS §3. At most \(W\) such \(y\) occur per guest. Thus the normalized summed loss is at most \(48X^2W\), using \(\sum_i l_i G_i(z)\le4SN^2\) as before. Exceptional guests can be omitted in the lower calculation at the separate sparse ideal cost.
\item
  At a fixed \(z\) for slots \(i,y\) passing the extra guard, the mixed comparison is permitted. For the missing \textbf{primary} guard \(p,y\), charge the actual suppressed terms before the one-hub replacement. There are at most \(W\) possible \(p\) per \(y\), or \(W\) possible \(y\) per \(p\). If \(p,z\) are outside the larger relation, use (1) for each such \(p\) to sum the actual terms with \(G_i(z)\). Besides \(E(y,z)\) and that slot we pay at most \(2X^3(3/S)\): the two transition densities, \(G_i(y)\) and \(E(p,y)\). Sum \(\sum_y E(y,z)\le2N\) by the base single-physical upper test (include it explicitly). With the \(N^{-2}\) normalization this costs at most \(1200 X^3 W\). If \(p,z\) are inside the relation there are at most \(W^2\) pairs \(p,y\) for the fixed \(z\); the unweighted \(100N\) majorant per \(p\) and the old \(2X^6\) bound give at most \(200 X^6 W^2/N\).
\end{itemize}

These are loss bounds on positive majorants, with both orientations taken and the message errors already paid. In the first bullet one can use the same order as the next two: on a discarded slot use the ideal first marginal, and for a discarded primary guard use (2) on the actual roles. The preliminary restrictions are held fixed at the injection comparison; none of the estimates conditions the pilot on an eventual injection. Counting the base slot and primary costs by \(U^3>2YX^6+X^3\), the integrated geometric allowance therefore fits \FitDisplay{10^7\big(10^3U^3 V+10^3 XV/a_A+20X^3 W+20X^6W^2/N\big)/N<U^{-3.50}.} The largest exponent including constants is less than \(-3.50\) since \(3\log_U X+\log_U(2\cdot10^8)-4.108<-3.509\). No lower estimate on a forbidden mixed comparison, or actual sign, scalar, degree or terminal assertion, is inferred. \(\square\)
\subsection{Averaged Slots and Two Extra Raw Spokes}\label{src:Further-spokes}
\noindent\emph{Archival source: }\nolinkurl{proof/Further-spokes.md}\par\smallskip\noindent\emph{Averaged slots and two extra raw spokes}\par\smallskip
This changes only the S/P entry comparisons of \hyperref[src:Matched-spokes]{Matched-spokes} (MS) for \FitDisplay{t=55,\quad u=335,\quad U=10^u,\quad X=10^{60},\quad
 \eta=U^{-5},\quad\zeta=10^4\eta,\quad e=\eta/1000.} Require the same single- and two-position laws, stopping and correction tests of MS §1 and its dependencies, at the following \textbf{output} scales. Use \(N\ge U^{105}\), \(X,h\le U^{.2}\), \(\omega\le U^{-16}\), total scalar and tag error at most \(U^{-5.9}\), the sparse per-host, per-step, skeleton and charge estimates in MS §1, integrated loss (R) of \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN) at most \(4U^{-8}\) for the four factors, and \(\nu\le U^{-8.65}\) with actual new-position charge at most \(2U^{-5.3}N\). Matching must support the same bounded token tests, including the ordered triple tests below. These are separate hypotheses, not consequences of this calculation; likewise the final finite-stage lemmas and the source of the stock. The older example input floors of MS are not imposed as well.

Use the path stocks and rounded half-endpoints as in MS, in particular \FitDisplay{\delta_-=10^{-59}/2,\quad\lambda_-=10^{-121}/2,\quad
 \sigma_{0,-}=10^{-126}/2,\quad \sigma_{1,-}=10^{-359}/2,\quad
 \Gamma=10^{-796},\quad p_-=7\lambda_-^2,\quad Y=100/p_-<10^{244}.} Set \(a=a_A=10^{-1169}\), \(b_0=10^{-1049}\), and retain P pin inflation \(1+U^{-7}\). Then \(p_-\delta_->U^{-1}\), \(X^4\le Y\), \(a\le200/U\). Keep MS §1's meanings of \(D_x,C_x,Q_x\). All estimates in MS §§1--2 hold with these output bounds: \(20XY^2\zeta<.001,\ 12 B_0XY^2\ll X\zeta N/Y,\ \lceil Y/\zeta\rceil\omega<\zeta,\ \log(1/\zeta)<X\), and the ideal and chord exponential bounds still dominate polynomial unions. Here \(B_0/N\le U^{-15}\).

\subsubsection*{1. Do not bound two final slots twice}

For each permitted physical pair \(y,z\) include, on the same admissible guest indices as the two-slot average, the unweighted test \FitDisplay{\sum_i G_i(y)G_i(z)\le 3N .} There are at most \(2N\) guests. This is the existing two-slot public comparison with the coefficient one and zero on forbidden indices: the two tag addresses are separated, with product mean one on allowed indices. Equivalently use the same upper test on the full admissible indices before suppression; later exclusions only decrease the sum. The additional tests number at most \(N^2\). One can use the nonnegative unsuppressed bound even if a later restriction is adaptive.

In the internal-edge lower comparison of RN §2 keep the final product \(G_i(y)G_i(z)\) \textbf{outside} the primary integration in a fixed guest. The standard omission and denominator charge there for a nonmeeting primary is at most \(100YX\zeta\) times the bound for its integrand. Indeed the normalized weight of an omitted site before integration is at most \(2XY/N\), the number of omissions is at most \(6\zeta N\), and MS uses the one-direct denominator bound. Two fixed transitions, at most one first-child physical factor and the restored physical edge cost at most \(X^4\) besides the two slots. There are at most \(n\) internal edges of a guest. Consequently this contribution to normalized pressure in either order is bounded by \FitDisplay{100YX^5\zeta\,(n/N^2)\sum_i G_i(y)G_i(z)
                            \le300 YX^5\zeta .} This does not replace any test on a realized forbidden site: the separate fixed-neighborhood terms, sparse suppression, scalar costs and additional restrictions in RN §2 are unchanged. Exceptional-primary and special edges can be discarded on the lower side at their \textbf{ideal} costs (\(\le X^2\) per internal edge in the scaled two-position law), using the same masses as MS. The primary-edge part of MS (5) already costs at most \(10^{12}X^3Y\zeta\) times the three exterior factors of size \(X\), per direction. Hence replace (5) by \FitDisplay{10^{13}X^6Y\zeta<10^{-1054}.} After adding the scalar budget and \(X(a+2/N)\) this is below \(b_0\), apart from the separately allowed (R). MS (6) is unchanged at \(10^{14}X^4Y\zeta<10^{-1173}\); together with the scalar, ordinary matching and backup errors it is below \(a/1000\). The endpoint proof uses the same final uniform transition, and \FitDisplay{100U^{-5}=10^{-1673}<\Gamma \sigma_{1,-}^2\delta_-^2/100.} Here \(2U^{-5.3}+\nu\) still fits the former \(10b\) budget for \(b=U^{-5}\).

\subsubsection*{2. Four physical spokes}

For \(s_0=4\) physical factors use \textbf{two} other raw spokes on the lower side. Require simultaneous upper bounds as in MS §2 for at most two direct or secondary masks and two \(Q\)-masks with all centers distinct: twice the product of the bounds \(1/Y\) and \(p\) times \(N\). As before this uses independent underlying pairs at distinct variable sites, now with exponent at least \(N/(4Y^4)\) and at most \(100N^4\) tests. At no point are two colors at one physical pair treated as independent.

For three distinct hosts \(x,y,z\), the direct edge positions used at \(x\) satisfy \FitDisplay{|A_x\cap Q_y\cap Q_z|\le1000X\zeta p^2N.} Use MS (2) with \(r_F=p^2\). If \(x\) is earlier, the trial has probability \(\le6Xp^2\) by the new intersection test. A second direct predecessor equal to \(y\) or \(z\) costs at most \(4U^{-15}N\) trials in total, by the old-skeleton meeting count in MS. If \(x\) is later with one predecessor, sum over the at most \(2Np^2/Y\) names in \(D_x\cap Q_y\cap Q_z\), each with at most \(2\zeta N\) links and conditional probability \(\le3XY/N\). The two-predecessor contribution is bounded by \(12B_0XY^2\ll X\zeta p^2N\). The same chord argument gives the stated simultaneous conclusion. All distinctness restrictions involve centers of the test, not the histories of other successful tests.

Add one physical-token test per ordered distinct triple for matched secondary edges \(xw\) with \(w\in Q_y\cap Q_z\). On \(C_x\cap Q_y\cap Q_z\) there are at most \(2p^2N/Y\) labels, each with at most \(4\zeta N\) relevant links over the two attachment directions at point cost \(2YX^3/N\). Their predicted count is at most \(16p^2X^3\zeta N\). Thus for \(j=0,1,2\) other distinct raw centers \FitDisplay{\frac{|L_x\cap Q_{y_1}\cap\cdots\cap Q_{y_j}|}{N}
     \le 10^5p^j X^3\zeta+10U^{-15}+2\nu+2U^{-5.3},
 \qquad L_x=N_{Q\setminus H_A}(x).} The cases \(j=0,1\) are MS (7). These are ordinary one-token tests with deterministic coefficients after the raw bits, using at most \(N\) tokens in one test. A further \(N^3\) tests fit the same polynomial allowance. Backup and sparse losses here were not divided by a raw probability.

For \(s_0=1,2,3,4\) use respectively \(j=0,1,1,2\) other raw physical successes. The reference product is at least \(p^{s_0}\delta_-^{4-s_0}\). The four resulting lower comparisons follow from \FitDisplay{10^5X^3\zeta=10^{-1486}
 <\frac{\Gamma}{10^8}
       \min\{p_-\delta_-^3,p_-\delta_-^2,p_-^2\delta_-,p_-^2\},
 \qquad
 10U^{-15}+2\nu+2U^{-5.3}<\Gamma p_-^4/10^8 .} There is no physical deletion for \(s_0=0\). For the upper comparison RN uses the \textbf{pre-repair} vacancy products and the P pin excess, so \FitDisplay{120U^{-7}+16(\nu+4U^{-8})<\Gamma p_-^4/10^5,\qquad
 (2Xa+b_0+3/n)/p_-+a/\delta_-<\Gamma/10^6 .} These bounds retain the independent-array and finite errors separately. The other entry conditions \(12a/\delta_-<\Gamma/10^5\) and \FitDisplay{a<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
 \Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,
 \Gamma p_-\lambda_-/10^5\}} hold for \(\theta=10^{-55},\ \kappa_P=\theta/10\). This proves the indicated P comparison.

\subsubsection*{3. Leaf branch}

With \(\delta_S=10^{-57},\ \chi=10^{-60},\ \epsilon_S=10^{-482}\), retain the original S inflation. Its structural bound \(10^{14}X^2U^3\zeta=10^{-532}\), scalar error, sparse costs and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) together fit \(\epsilon_S/1000\). The same transfer of MS §5 therefore works; its separate terminal order and geometric requirements have not been inferred here. \(\square\)
\subsection{Classify Slot-attachment Pairs Globally}\label{src:Global-links}
\noindent\emph{Archival source: }\nolinkurl{proof/Global-links.md}\par\smallskip\noindent\emph{Classify slot–attachment pairs globally}\par\smallskip
We sharpen \hyperref[src:Marked-pairs]{Marked-pairs} (MP) for the \textbf{ordinary} matching. There is one change to the bulk algorithm: impose a stricter cap on the multiplicity of a pair of linked images. The other changes below are only in the analysis or in the rates. Keep the fractional laws, upper probabilities, mask tests, unpadded ranks and entered-round stops of MP and \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} (CH). Use \FitDisplay{\begin{gathered}
 U\ge10^{335},\quad X\le U^{.2},\quad N\ge U^{87},\quad
 K=\lceil100U^{10}\rceil,\quad B=2K+2\le U^{10.01},\\
 T=U^{-31}N/\log N,\quad
 \nu=U^{-8.65},\quad \beta=U^{-8.72},\quad\lambda=U^{-18.85},\\
 s=1-\lambda(1+\beta),\qquad
 J=\lceil8.8\log U/\lambda\rceil .
 \end{gathered}} In this note \(\beta,\lambda\) are rates of the ordinary matching. Thus \(J\lambda<U^{.02}\), \(s^{-B}\le2,\ s^J\le U^{-8.8}\), \(s^{-J}\le U^{8.82}\), by \(-\log s\le(1-s)/s\). Use \(\log N\le N^{.0002}\) throughout.

\subsubsection*{1. Linked images and the heavy set}

In \hyperref[src:Atom-bulk]{Atom-bulk} §4 use the cap \(\lfloor T/K^2\rfloor\) on the number of links between the same two host images. A direct or bridged link is tested when its later anchor is exposed. This includes the split at a meeting in every two-old component; after the old skeleton has been paid there is no untested two-old link. At that choice there are at most two earlier linked neighbors, with distinct names, so this test prevents any excess. Up to and including the possible first load crossing, the number of saturated partners to exclude for the two earlier labels together is at most \(8NK^2/T\). Here each label has incurred at most \(2N\) links, \(T/K^2>2\), and saturation is monotone. Use this bound also on the final list of partners in the negative terms of the pressure tests. In particular \FitDisplay{8NK^2/T\le U^{51.1}N^{.0002}
          <\min(U^{-15}N,\ 10\zeta N/Y^2)} for \(Y\le U,\ \zeta=10^4U^{-5}\). Thus \hyperref[src:Matched-spokes]{Matched-spokes} §§2--3 use the same small-set estimates; the single-site bound in the numerator loss, \(\zeta N/Y\), holds too. This is a required change \textbf{before} fractional matching, not a deletion of candidate assignments after they have been balanced. All other exposure, supply and terminal conditions are to be checked independently.

Now call a pair of tokens heavy if it is the slot \((i,y)\) of an ordinary position in guest \(i\) and the physical edge \(yz\) to an already placed anchor at \(z\) of \textbf{that same guest}. This is a property of the tokens after exposure, independent of the assignment containing them. In any such assignment the edge really is an attachment: no new position can occupy the anchor label of that guest, and the slot forces guest \(i\). Hence \textbf{every assignment has at most two heavy pairs altogether}, one per attachment. All other pairs are light, including two attachments meeting at one new position. In particular MP (M) and the heavy-incidence degree bounds continue to hold; crucially the same two-pair count holds when bounding the pair masses on a \emph{different} surviving assignment. The resource distinction between primary, secondary and internal edges is unchanged.

\subsubsection*{2. Initial hierarchy}

Write \(W_L(j)\) for the active mass on a token list \(L\) at entry to round \(j\). Track \(s^{(l-1)j}W_L(j)\), \(l=|L|\), with bounds \FitDisplay{\begin{aligned}
 \alpha_l&=.22\min(l-2,4)+.35\max(l-6,0),\\
 b_l&=
 \begin{cases}
 U^{-29.3}/\log N &\text{all pairs},\\
 U^{-46.4} N^{-\alpha_l}/\log N&
       \text{light pairs and all ordinary }l\ge3,\\
 U^5N^{-1-\alpha_l}&\text{restricted endpoint lists, }l\ge2 .
 \end{cases}
 \end{aligned}} The entered total and light pair bounds are therefore \(\bar b=U^{-20.47}/\log N,\ \bar b_{\rm L}=U^{-37.56}/\log N\), respectively. We verify initial values below one quarter of the bounds.

For \(t\ge1\) prescribed new positions at prescribed names in one atom, use \FitDisplay{2U X^{3t}N^{-t}.\quad\text{(1)}} Indeed use \hyperref[src:Tree-messages]{Tree-messages} §3 in parental order, not a \(t\)-point approximation. At a prescribed position pay its marginal or transition, normal slot and possible incoming normal edge, each bounded by \(X\) on its natural scale. At most \textbf{one} secondary factor in the whole assignment costs \(U\). At other positions ignore future prescriptions and use the continuation-one upper estimate. The product of these corrections and the reciprocal normalizer is below two, since \(K\tau_{\rm main}\le101U^{-11}\). This argument also covers prescriptions at a special first position.

For a heavy pair the single-position label together with its attachment selects at most \(T\) possible atoms, with the position fixed within each: use the nonhub degree bound of \hyperref[src:Mass-exits]{Mass-exits}. The cost is at most \(2UX^3T/N\). Two physical edges specifying just one new position now cost at most \(2UX^3T/(K^2N)\), since the shared new label fixes both attachments and the two anchor images are linked. The positions in such an atom are again forced. These bounds fit even one eighth of the appropriate pair ceilings.

For the other pair contributions with \(t\) new labels there are at most \(2^4\) choices for the subset of names that are new. If the atom is prescribed, use \(K^t\) choices and (1). With at least one slot and no atom, use \(t\ge2\) unless already counted, and at most \(NK^t\) choices. With two physical tokens and \(t=2\) there must be an attachment at some prescribed host, which has at most \(N\) attached atoms by the initial weighted degree bound there; use \(NK^2\). For \(t\ge3\) use \(N^2K^t\), since the number of atoms is at most the number of guest edges. In these bounds \(t\le4\), and together they cost at most \(U^{34}/N+U^{45}/N^2\), less than one eighth of the light ceiling. In particular no old \(U^{54}/N\) proxy is needed.

For ordinary lists \(l\ge3\) use \hyperref[src:Pair-types]{Pair-types} §2: split the named labels into new and old in at most \(2^{2l}\) ways, take at most \(N^r\) possible atoms for a split and write \(d=t-r\). Then \(d\ge1,\ t\le2d,\ l\le2d+2\). The generic numerator factor in (1), including \(K^t\) and the label split, is at most \(U^{10.7t+1.1}\). As usual this factor already pays the number of splits when taking the maximum over them.

\begin{itemize}
\tightlist
\item
  For \(d\ge2\), \(d-\alpha_l\ge.30d+.52\); the ratio to the bound is at most \(U^{47.5+21.4d}(\log N)N^{-.30d-.52}<1/4\).
\item
  For \(d=1,l=3\), \(t=1\) already fits by the generic count. At \(t=2,r=1\) with a slot, the atoms are in a fixed guest, so the number of ordered position choices is at most \(\sum_A |A|^2\le KN\), not \(K^2N\). With physical tokens only, both attachments are forced, so one position at least is fixed within each of at most \(N\) atoms. Thus the ratio is below \(2^7K U^{46.4+2.2}(\log N)N^{-.78}<1/4\).
\item
  At \(d=1,l=4\) use the forced-attachment observation of \hyperref[src:Pair-moments]{Pair-moments} §1. If \(t=1\) the atom and incident position are fixed. If \(t=2\) there are two slots, an internal edge and one attachment; over the fixed guest the sum of possibilities for the other position is at most \(N\). The ratio is at most \(2^9 U^{48.6}(\log N)N^{-.56}<1/4\), since \(87\cdot.5598>48.70\).
\end{itemize}

For restricted lists the atom and the designated position and label are fixed. For \(l=2\) use (1), and for \(l\ge3\) we have \(t\ge2\) since the designated position is not attached. Use \(K^{t-1}\) choices in place of \(K^t\); the numerator including the splits is at most \(U^{10.7t-8.9}\). Now \(t-1-\alpha_l\ge .30t-.48\) gives ratio at most \(U^{10.7t-13.9}N^{-.30t+.48}<1/4\), including \(t=2\).

\subsubsection*{3. Survival and centered deviations}

For any subset of the tokens of a current assignment, divide the probability of joint survival by the product of the marginal survival probabilities. The extra coins cancel. In the logarithm a mark of probability \(p\) meeting that subset \(q\ge2\) times contributes \((q-1)(-\log(1-p))\le2\binom q2 p\). Put \(\Delta=2\bar b+B^2\bar b_{\rm L}\). Summing on the pairs of that \textbf{assignment} gives logarithm in \([0,2\lambda\Delta]\) by §1. Hence relative error is at most \(4\lambda\Delta\), including for a subset obtained by deleting the named list. In either a normalized codegree or a unit credit the absolute drift, summed up to the first failed round, is bounded by \(8J\lambda\Delta<\beta/16<1/8\), after dividing codegrees by their listed bounds. Here unit observables may have both signs, but the total incident weight is at most two on entry.

Use the auxiliary updates of CH and \hyperref[src:Degree-credit]{Degree-credit} that ignore removal of the specified tokens, without conditioning on their survival. Include the first failing round in the stopped concatenation. If those tokens survive, the auxiliary update is the real update. The one-step inflation is below two. For an extension ratio \(N^{-a}\), take \(a=.22\) when \(2\le l\le5\) and \(a=.35\) thereafter. The normalized jump and the cumulative variance proxy by MP (M) are at most \FitDisplay{2BU^{8.82} N^{-a},\qquad
  J\lambda(48 BU^{8.82} N^{-a}+4 B^2\bar b_{\rm L}).} At tolerance \(1/4\) the Bernstein exponent exceeds \(\min(N^a U^{-19},U^{17.4}\log N)\). This covers the two unions: \(87\cdot.2198-19>.12\) for \(1000\log N\), and \(87\cdot.3498-19>11\) for \((10B+40)\log N\). At maximum rank there is no extension.

For degrees and unit credits the heavy/light estimate of PM §2 still gives cumulative variance at most \FitDisplay{(J\lambda)(256\bar b+64 B^2\bar b_{\rm L})
                              < U^{-17.50}/\log N .} The jump is at most \(2B\bar b\). Bernstein at \(\beta/16\) gives exponent above \(1000\log N\) since \(2\cdot8.72=17.44\). These bounds and the drift estimate give the required \(\beta/8\) entry tolerance and exclude a first failure on simultaneous success. In particular the extra coins exist with the same parameters as in \hyperref[src:Split-rates]{Split-rates}.

\subsubsection*{4. Potentials, repairs, and proposals}

For the unit tests, the weighted atom tests and the four-vacancy tests, retain the drift proof of MP with the present rates: \FitDisplay{JN[4(3\lambda\beta+8B\lambda^2)+11(\lambda\bar b+16\lambda^2)]
                                                    <\nu N/10 .} Keep MP's jump \(U^{20.1}\) and the probability bound \(16\lambda BN\) for each of the two exposures. Concatenate their centered differences over the whole stopped run, rather than adding absolute tolerances. For the still-active absolute support use the first-exposure increments with deterministic coefficients \(s^{J-1-j}\) as in \hyperref[src:Whole-credit]{Whole-credit}; on no failure this is precisely the centered error in the final active mass. Each cumulative variance proxy is at most \(32(J\lambda)B U^{40.2}N<U^{50.3}N\). At tolerance \(\nu N/100\) the exponent is greater than \(U^{-68}N>N^{.2}\), enough for every polynomial test union. The remaining active mass is at most \(4s^J N+\nu N/100<\nu N/50\), and changing surviving values to uncovered costs at most twice that. This proves all matching estimates to tolerance \(\nu N\).

Keep MP §4's unchanged backup, threshold \(U^{-5.3}N\), actual cap \(2U^{-5.3}N\), and proposal bound \(\Pi=U^6\). Indeed \(N\ge U^{87}\) still covers a last jump \(K+2\), the collision inequality is unchanged, and the restricted-pair bound and survival rate meet \hyperref[src:Proposal-survival]{Proposal-survival}. Neither a later physical endgame nor its accuracy follows solely from this lemma. \(\square\)
\subsection{Average Secondary Tags in the Largest Initial Ordinary Pairs}\label{src:Heavy-primary-pairs}
\noindent\emph{Archival source: }\nolinkurl{proof/Heavy-primary-pairs.md}\par\smallskip\noindent\emph{Average secondary tags in the largest initial ordinary pairs}\par\smallskip
\textbf{Local matching input.} Use the ordinary law and the admissible raw, singleton and secondary means of \hyperref[src:Late-secondary]{Late-secondary} (LS), with the same paired exits, capped anchor placement and continuation-one estimates. \hyperref[src:Original-hubs]{Original-hubs} is allowed: the argument uses the old-anchor locations but not their distribution. Assume \(U\ge10^{275}\), \(X\le U^{.2}\), \(N\ge U^{54}\), \(Y_*\le U\), \(T=U^{-x}N/\log N\) for \(x\le26\), and the actual LS admissibility losses, point law and normalization. All other codegrees, matching and repair rates are separate. The conclusion is that every global heavy pair of \hyperref[src:Global-links]{Global-links} (GL), a slot and an attachment to a preplaced anchor of its own guest, has initial total mass at most \FitDisplay{20X^3 T/N.\quad\text{(H)}} This replaces the \(2UX^3T/N\) term for those pairs only. In particular it does not improve the bound for two physical attachments whose two anchor images are already prescribed.

\subsubsection*{1. A predictable bound at one structural anchor}

Fix a guest \(i\), one of its possible ordinary primary anchors \(a\) (a structural position, not a chosen host), and a host \(y\) with positive normal slot \(G_i(y)\). Freeze the exposed public colors as in LS. Consider the atoms having a special first position and primary \(a\). Their later attached anchors \(q\) are distinct: an atom with two attachments is a link in the guest's contracted tree, so it is impossible to have two links joining \(a\) and \(q\). The number of such links is at most the number of first-neighbor directions of \(a\), bounded by \(T\) because \(d(a)\le B(a)\le T\) at an ordinary anchor. Retained hubs are not ordinary attachment anchors. All these roles, including the following exceptions, are fixed before the actual placements.

Except for a meeting anchor, a later \(q\) has only this one earlier link, which is a bridge, and no earlier direct factor. By LS (1)--(2), whenever this trial is entered, \FitDisplay{0\le C(q,y)\le Y_*,\qquad
 \mathbf E[C(q,y)\mid\text{past}]\le1+20XY_*\zeta < 1.01 .} Here \(q\) in the argument of \(C\) denotes its sampled image. The statement concerns a given \(y\), not the subsequently assigned tip of the atom. The test \(G_i(y)>0\) was decided with the colors before these placements and supplies the LS public separation. Put zero for trials not entered after the usual stops, retaining an entered crossing.

The conditional exponential chord at scale \(Y_*\), with parameter one, gives \FitDisplay{\Pr\!\left(\sum_{\substack{q\text{ counted}\\q\ \mathrm{not\
 meeting}}} C(q,y)>2T\right)
 \le \exp\!\left( [-2+1.01(\mathrm e-1)]\,T/Y_*\right)
 <\exp(-.26\,T/Y_*).} Since \(\log N\le N^{.0004}\) at \(N\ge U^{54}\ge10^{14850}\) and above, the size assumption gives \(T/Y_*\ge U^{-27}N^{.9996}\ge N^{.4996}>N^{.49}\). There are fewer than \(3N^3\) choices of these structural anchor and guest labels and of \(y\). Thus all the sums are at most \(2T\) with a failure allowance below \(N^{-10}\). This estimate joins the other placement tests on their simultaneous success event; it conditions neither on eventual success nor on one of the images of these links.

A fixed primary anchor can have at most \textbf{one} later meeting on a link. Indeed before the size cuts the relevant components are the components after deleting the original old skeleton and its free pins. A two-old component lies on one omitted interval of the paired exits and has its one designated meeting. A new anchor lies in at most one such component. For an old skeleton anchor only an interior boundary of that one interval can attach to a two-old component; an original branch vertex or a free pin cannot attach to more. Cropping may split these components but cannot create another two-old interval. This shows that any exceptional meeting term at \(a,y\) can be bounded by \(Y_*\) without a probabilistic estimate.

\subsubsection*{2. Convert the tag sum to a heavy-pair bound}

A positive heavy pair consisting of slot \((i,y)\) and physical edge \(yz\) fixes the unique structural anchor \(a\) of \(i\) with image \(z\). Within each eligible atom its attached position is fixed. Each atom whose attachment to \(a\) is primary contributes at most \(2X^3/N\) to this pair if its first position is not special, and at most \(2X^3 C(q,y)/N\) if it is special. For the latter, the first specified position is exposed at its specified label in the parent-first continuation proof of GL (1). Keep its actual secondary factor, which is a known number, rather than replacing it by a ceiling. Its ideal transition, normal slot and primary edge cost at most \(X^3/N\) together. All unprescribed variables and the normalization cost a factor below two under the same GL hypotheses. If the address or attachment is prohibited the contribution is simply zero. The nonspecial assertion has no specified secondary factor in this calculation.

At most \(T\) atoms contribute the nonspecial bound. By §1, the special factors with nonmeeting late anchor sum to at most \(2T\); a remaining meeting costs at most \(Y_*\). Finally \(a\) can itself be the secondary anchor of at most two atoms, because each such atom is an earlier incoming link at \(a\). Their individual one-position bound from GL (1) is at most \(2Y_* X^3/N\) with the physical secondary ceiling \(Y_*\) in place of \(U\). Thus the whole mass is at most \FitDisplay{(6T+6Y_*)X^3/N\le12 X^3T/N} since \(Y_*\le U\ll T\). This proves (H) with room for rounding the fractional laws within the stated normalization margin. The heavy classification is still global and static \textbf{after} the ordinary positions and anchor images defining the matching are fixed. The matcher's constraints are not tested on an independently resampled set of secondary anchors. \(\square\)
\subsection{Relative Physical Reserve and the Split Scalar Handoff}\label{src:Height-123}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-123.md}\par\smallskip\noindent\emph{Relative physical reserve and the split scalar handoff}\par\smallskip
Use \hyperref[src:Height-13]{Height-13} (H13) and its earlier actual laws, with the substitutions below. This is conditional on \hyperref[src:Conditional-steps]{Conditional-steps} (CS), including the initially listed marked and ordinary tests, the genuine \hyperref[src:Balanced-interior]{Balanced-interior} (BI) construction on P, \hyperref[src:Direct-addresses]{Direct-addresses} (DA), the actual weighted and classified inputs of \hyperref[src:Split-rates-123]{Split-rates} (SR), and the separate raw, clock, quota and terminal comparisons. Use the old interior law on S. All ceilings in the comparison are for the available sites at their specified times; none makes the surviving mask an independent sample. Put \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{12.30}\le N\le10^{8100},\quad
 v=\log N< U^{.020},\quad v\le N^{.0014},\quad
 T=U^{-4.60}N/v,\quad \eta=U^{-2.66},\\
 e=\eta/1000,\quad \zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil<U^{2.669},\quad B=2K+2<U^{2.671},\\
 X=8.5\cdot10^{41},\quad Y=10^{85},\quad
 S\ge\theta=10^{-39},\quad \kappa=\theta/4 .
\end{gathered}} Use SR's actual clocks, \((\nu,d)=(U^{-1.985},1.955)\) on P and \((U^{-1.885},1.855)\) on S.

\subsubsection*{1. A relative rebate}

On P take \(a=10^{-441}\). At an ordinary physical address with deterministic target \(r=r(y,z)\), use \FitDisplay{a_{yz}=ar,\qquad
 \Pr(Q_{yz})=p-2ar,\qquad
 \Pr(\text{normal physical offer})=r-p+ar.} Here \(r\ge.49S\), \(r\le1\), and \(p\le2.112\cdot10^{-83}\); on dummy addresses without such a comparison, the initial raw draws use any fixed \(r\) in this range, with no new legal site created. Retain independent raw draws, the immutable half and the three disjoint auxiliary subcolors, each of probability \(1/Y\) inside the total raw protection (not inside the immutable half). Keep the paired slot rule at \(u_i+a\), with its same merged bits and ordinary exclusions. All prior one-slot, one-physical inflation and capacity checks are unchanged: the physical protection is at most \(p\), \(a\ll\kappa^2\), and the physical normal reciprocal on a usable site is at most \(3/S\). In particular there is room for the subcolors since \(3/Y<(p_--2a)/2\). This is a deterministic address convention fixed before the raw draws; it does not change the tilt or the ideal symmetrized sum \(r-p\) in BI.

Use \(a_0=10^{-481}\le\min a_{yz}\) in the bad-pair comparison of H13 §3. The CS restricted-law error \(20U^2V/N+1/N<a_0/4\) and the inflation cost \(2U^{-2.36}<a_0/4\) permit the total offer \(r-ar\); initially forbidden nonnegative intensities only increase vacancy. The exceptional square, disallowed physical pairs and the old separate omissions use the same exclusion and restricted-domain conventions as H13. In particular this does not ask for a new normal token at a site without a supported law. Away from the comparison omissions, including pairs with \(l_{yz}>a_0/2\), the preliminary vacancy \(v_f\) is at most \(r+a_0\). On an unprotected vacant site the conditional nonnormal mass is therefore at most \FitDisplay{\frac{v_f-r+ar}{v_f-p+2ar}\le
             \frac{2ar}{r-p+ar}\le4a.} As in H22 §4, couple by independent supplemental uniforms at the same addresses. Use \(Q^+\) formed by adding to \(Q\) every other address passing the \(4a\) uniform threshold. Thus \(Q\subset Q^+\), each graph has independent physical indicators separately with rates in \([p-2a,p+4a]\), and the comparison covers the actual nonnormal remainder with the stated omissions. It does not require mutual independence of the two graphs. Prelist both marked comparisons as in Earlier-short, including the supplemental uniforms: they are disjoint from the normal slot trial at the tested name, with the original exclusions on own hub addresses and mates. The immutable lower witnesses use the half of the true lower rate.

For a positive physical token normalize by the \textbf{actual} \(r-p+ar\). The ideal headroom is \(ar/(r-p+ar)\ge a\), and the corresponding deficit including the \(2/N\) rounding is at most \(2a\). The following estimates pay errors \textbf{after} multiplying by the common reciprocal, not by comparing an additive \(a\) on unscaled and scaled tests interchangeably.

\subsubsection*{2. Geometry, fixed groups and parity}

Use CS §§1--5 at its displayed values, with the actual floors of H134 and the corrected low-child sign there. The H13 hull estimates use only the global \(T,eT\) and \(K\), not a test at \(e^2T\); the later cuts in P are those of BI. In particular \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0\le D=U^{7.279}v,\quad D'=U^{-1.30}D,\\
 V_b\le U^{4.85}N^{.003},\quad V\le U^{7.30}v,\quad
 R_h\le U^{6.60}v,\quad V/N<U^{-4.98},\\
 K/T,\ B_0/N<U^{-5},\quad W/N<U^{-3.428},
 \quad C_*/N<U^{-3.38},\quad A_pD'/N<U^{-2.7788}.
\end{gathered}} For the adaptive estimates take \(m_0=\lceil10^5Y\rceil\) in H18 §1: \(m_0\omega_g<10^{-290}\zeta\), \(12B_0XY^2/(X\zeta p_-^2N)<10^{-188}\), \(N/(4Y^4)>N^{.87}\), and \(10\log(\mathrm e/(10\zeta))<36000\). At the cutoff \(NU^{-5.59}\), with true surpluses \(U^{-2.36},U^{-3.11}\), use the actual center cap \(2U^{.2}q_0\), not the larger branch-incidence bound. Both \(8q_0U^{-5.59}\) and \(4U^{.2}q_0U^{-5.59}\) are below \(U^{-.75}/10\). Hence CS gives the real unused-winner bill \(20U^{-3.11}N\).

Keep DA's chronological order and all its probes, in particular CS §3's optional shadow at a different site, its dual shadows and direct colors with the stated guards, and the normalized prospective lists. In DA §1 the prelisted restricted unary tests are \textbf{only} on the deterministic exceptional families (including cohub exclusions). The supplementary full-score guard of degree \(U^{1.88}N^{.0003}\) is known before actual placements, not before prediction. Charge its pin contributions directly by \(2D/N\) conditionally, as in CS §3: at most \(20DU^{1.88}N^{.0003}<U^{-2.25}N\) on basic weights, \(10\eta DU^{1.88}N^{.0003}\ll U^{-4.3}N\) on link weights. Old and new visits use the ordinary point upper on this additional fixed-at-placement family. Thus the same actual chords work without any assertion of predictability of a postpilot subset at the raw step.

For the retained parity parents keep the maximizing-prefix cap and the separate provisional and actual nonhub tests. The Spokes-36 §3 rejection chord with probability at most \(2U^{-2.79}\) gives \(H<U^{-2.50}N\); indeed its exponent in the upper probability is at most \(2(\mathrm e-1)U^{-2.79}N-U^{-2.50}N/2\). Use \(P_0,P_1\le2U^2,\ E_{\rm edit}\le V,\ R_q\le8V\). Then \FitDisplay{P_0E_{\rm edit}/N<U^{-2.97},\qquad
 10^4(R_q+2)/\delta_-<N^{.62},\qquad
 (.5-.0014)12.30>2+1+4/224,\qquad P_1<cN/v} with \(c=10^{-1350}\). In particular the closure allowance is \(<N^{.7}\), the sum \(H+P_0E_{\rm edit}+P_0\) is below \(p_-\delta_-N/1000\), and both parity concentration quotients \(p_-\delta_-N/(1000\max(P_0,P_1,1))\) exceed \(N^{.5}\). The remaining (DE) ratio \((P_1+2)/(\delta_-Nm_{\rm DE}^2)\) is below \((p_-\delta_-/100)^2\) already at \(m_{\rm DE}=p_-\delta_-/2\). These are immutable-witness and raw-slot estimates only.

\subsubsection*{3. The two physical directions}

In the P structural comparison use DA §§2--4 on each order. BI retains the first law and gives LC (2) with \(2000/S^2\) for the later propagated weights. Thus the adaptive price in both orders including the denominator corrections is at most \(10^{16}XY\zeta\). For exceptional internal edges after Late-secondary, keep the two frozen slots in their actual summed test. The remaining product costs at most \(X^3\): at the first ordinary position use \(F_1\bar E\le X^2\) by the LC high and low bounds, and \(F_2\bar E\le100/S<X\) by BI. At later positions the first marginal is bounded by \(X\), and the next priced transition still by \(100/S\). The old \(36X^3\eta\) per order thus includes the common edge. The first attachment has no extra secondary by the short bridge rule and costs at most \(2X^2/N\) per incident position on the exceptional list of size \(200\eta N\). Keep the sparse ideal changes of H16 and H19 at these same ceilings. For the BI identity use the entire ideal sum before omissions; do not replace any one \(A\)-edge by its symmetrized average. For the exceptional guest changes of LC retain \textbf{their actual count}, so the separate ideal error is bounded by \(20U^3(4|F_{\rm exc}|/\kappa)/N\), not a formal \(20U^3V/N\) budget. The total P structural allowance on either sign, apart from this separate error, is \FitDisplay{10^{16}XY\zeta+10^7(X^3+XY)\zeta<2\cdot10^{-448}.} The slot and aggregate structural bill \(10^8X^2Y\zeta\) is below \(10^{-414}\). Keep H16's original S structural bound \(10^{11}X^3Y\zeta<10^{-369}\) and its genuine measured \(2\zeta+8YX^3\eta+2\nu_S+2U^{-d_S}<10^{-383}\).

For centered arrays use the evaluated ceilings and single restoration of H13, with \(\omega_g=U^{-4.36}\). The fixed-ball error \(U^{-4}\) has \textbf{already} included \(400XY^2\). Require the CS late-secondary \(U^{-3.22}N\), meeting \(U^{-3.49}\), (T2) \(U^{-2.83}\), and the old costs there (including the independent smoothing). The unweighted test at \(\rho_0=U^{-2.385},\rho_D=U^{-2.275}\) is \FitDisplay{4\cdot10^{12}\big[U^{1.20}(\omega_g+U^{-4})+
  100\eta\rho_0+60\eta\rho_D+U^{-3.40}+U^{-3.22}\big]
           <\eta/100 .} Use the actual weights \(\le10m_i\) in the first-child comparison, and keep \(\sum m_i U_i(y)G_i(z)\le2SN^2\). Thus the old single direct change and one-hub direct comparison in CS §5 cost \(U^{-2.35}\) and \(400\rho_D\) per order \textbf{with} the physical price. This uses \(O_0 F\bar E\le20/S\) before taking the sum. A free pin has no second direct predecessor. The one-hub internal error on P restores \(200\rho_E\) per order by BI and the weighted two-slot sum, where \(\rho_E=U^{-2.15}\). With no first tag the common reciprocal is at most \(3/S\), paid against that same sum. For incoming tests the \textbf{deterministic} price \(\bar E\) is inside the prediction; only the indicator of eligibility is left outside. On S or unpriced unary tests the coarser \(200X\rho_E\) of H17 suffices. The direct predecessor exterior there can be taken as \(10^3X^3\rho_D\): a shadow and an optional extra slot with first-child density but no physical factor already fit; if physical, use \(O_0 F\bar E\le20/S\) before multiplying by those two slots. The same bound holds for S by H16. No further direct error is incurred on a secondary already removed.

Apply the CS stepwise law and actual continuation tests, \(\Delta=\Delta_0+\Delta_p\le U^{-2.85}+U^{-2.50}\). The \(S/10\) scaling of a density toward an ordinary prescription applies in particular at a variable parent of a prescribed child; a prescribed first root with fixed source instead keeps its actual price outside the relative comparison. The uniform marked last step has unit scaled transition. Use the H17 \(10^5X^2\Delta\) comparison, with the same frozen slots and no primary tag restored on an unprescribed first position.

The old basic and exceptional allowance \FitDisplay{10^8 X^6(2U^{-4.20}+U^{-4.04}+10U^{-4})
       +20U^3(4|F_{\rm exc}|/\kappa)/N<U^{-2.28}} is separate from the weighted signed reversal \(10^8 X^3 U^{-4.64}\). Take \FitDisplay{\begin{aligned}
 L_0&=U^{2.30}\omega_g+3U^{-2.35}+U^{-2.28}
             +U^{-3.22}+U^{-3.49}+U^{-2.80},\\
 L_P&=L_0+10^4(\rho_D+\rho_E)+10^5X^2\Delta
           +10^6 X^2U^{-2.7788}/S+10^8X^3U^{-4.64}
            <U^{-2.059}.
\end{aligned}} This allows the actual eightfold erasures, the separate fixed-ball exterior and the old thresholds of CS. Take \(\omega_b=U^{-2.27}, h_*=2.07\); the basic and restored positive gains are \(.06\) and \(4.60-4.14-.376=.084\) by the same H13 jump \(10X^2T\) and variance \(10^3 X^2TN\). The smaller power already gives \(U^{.06}v/4000>10^6v\). Substitution gives \FitDisplay{\begin{aligned}
 4\cdot10^{12}(U^{-2.07}+\omega_b+L_P)&<10^{-448},\\
 4\cdot10^{12}(U^{.61}\omega_b+L_P+10^3X^3\rho_D
     +200X\rho_E+2X^4 U\omega_g+U^{-1.97})&<10^{-359}.
\end{aligned}} The second includes the unpriced old use and fits \(\epsilon_S/1000\) and the ordinary slot reserves. The physical sum with the structural bill is below \(a/1000\) on the positive side, and with \(2a\) and rounding easily gives \(Q_{\rm def}=10^{-433}\). The separate integrated cost \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\), and \(100(V+C_*+W+|Z|+1)\) and \(20U^{-3.11}N\) each fit \(U^{-3.085}N/16\). Thus the two actual \(2U^{-3.085}N\) list hypotheses of SR apply without discarding all cohub pairs.

\subsubsection*{4. Masked losses at the split P rate}

Use \hyperref[src:Weighted-chronology]{Weighted-chronology} (WC) with its actual fixed lists, stopped opportunities, and preliminary backup comparison (1) as in CS §3. Take \(b=p^h u\) and \(B_*=\Gamma p^{h+1}u/10^3\) as in WC on each qualified reference side. Use distinct physical addresses, each effective mask once and each actual law in its stated interval. The raw sublists and the extra direct comparisons still fit with slack since \(bN/Y^3>N^{.80}\). The fixed exceptional set for WC (1) has size at most \(3V_b+3\); its deterministic restricted unary error is \(\le U^{-2.25}N\), and the two means in WC §1 still fit \(10^{-500}N\), with \(K(3V_b+3)\) also below this bound. The same \(10^{-490}N\) true upper therefore applies. For the larger families in ERL keep CS's \textbf{separate} postpilot estimate from §2 above.

The receiver comparison retains \(400XY U^{-2.20}<10^{-360}\), \(96XY^2 K/T<1,\ XY^2(3\nu+4U^{-d})<1/4\) and \(2.2\cdot10^5\nu<.042 U^{-d}\). The powers use \(.46(12.30)>1.985+2.669+.188+2(.38)\) and \(.46(12.30)>1.955+2.671\). For the four WC step or atom charges, after removing \(bN\), use respectively \FitDisplay{2\cdot10^4\nu,\qquad48XY\zeta,\qquad
 16(\nu+2U^{-d})+32X10^{-490},\qquad
 32\cdot10^4\nu+320X^2Y(3V_b+3)/N.} Each is below \(10^{-435}\), and \(B_*/b\ge1.12\cdot
10^{-430}\). The unconditional bad-parent cost \(6hKXY^2/N\) fits the minimum \(B_*/10^4\) directly.

Do \textbf{not} simply discard the raw masks on the exceptional earlier contacts. For \(h\ge1\) repeat Earlier-short §1's exceptional argument keeping all effective free masks, also at \(h=1\). The masks are raw bits independent of the retained raw physical factors. There is no backup or shadow slot in this public product: use its point upper \(X\) outside, even if the actual slot would be impossible. With \(x_0\) earlier, keep \(h-1\) nonclashing physical companions and all required direct colors; the trial costs at most \(32Xp^{h-1}u\) on at most \(3\zeta N\) incidences. With \(x_0\) later use \(8p^huN/Y\) possible earlier names each with at most \(3\zeta N\) such links and conditional point price \(4XY^2/N\). In the backup exceptions keep \(h-1\) nonclashing physical companions and the masks with the backup contacts, for price at most \(16Xp^{h-1}u\) on \(3(h+1)\zeta N\) opportunities. This includes \(x_0\) secondary. Only one companion can clash at the step with \(x_0\) already prescribed, as in Earlier-anchor; none of the extra raw masks is conditioned to be a fresh bit of the actual placement. The sum divided by \(bN\) is at most \(400X\zeta/p_-+96XY\zeta<10^{-461}\). At \(h=0\), \(6\zeta<B_*/4\) directly. The old stopped chords at \(B_*N/40\), with \hyperref[src:Tighter-rows]{Tighter-rows} (TR) §1 on accepted links, give the required actual loss \(<B_*N\) on every qualified support.

\subsubsection*{5. Marks and terminal inputs}

For both \(Q,Q^+\) use the actual preliminary slot tests and supplementary uniforms, with their own physical rates. At a marked last step use CS's \(2G_i(y)/N\), retaining the \(2\lambda_+N\) upper tests for normal and backup slots on each of \(J_0,J_2\). The initial marked comparisons against the respective raw laws have errors below \FitDisplay{10^4(48\Delta+10XU^{-3.38}+U^{-4.36})<10^{-553},
\quad
 10^4(32X\cdot8\cdot10^{-270}\Delta+
        10XU^{-3.38}+U^{-4.36})<10^{-706}} for the larger groups and \(J_1\) respectively. Replacing the true rates by \(p\) in the marked row costs at most \(4a h_i\le1.6\cdot10^{-482}\). Preserve all mate and incompatible-index rules. Keep TR's A4 tests and A3 upper and signed comparisons, and \hyperref[src:Raw-lower-123]{Raw-lower-123} for the actual A3 lower with its own prelisted weighted tests and pre-repair cost \(10U^{-3.35}+3\zeta+4\cdot10^{-489}<10^{-486}\). No unfiltered all-repairs bound at this scale is asserted. These furnish the entry budgets in \hyperref[src:Inhomogeneous-paired-entry]{Inhomogeneous-paired-entry} together with SR's actual one- and two-hole conclusions. Terminal completion and matching are separate from this conditional transfer. \(\square\)
\subsection{The Genuine Second Shorter Scalar Row}\label{src:Height-13}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-13.md}\par\smallskip\noindent\emph{The genuine second shorter scalar row}\par\smallskip
Use \hyperref[src:Height-134]{Height-134} (H134) including its correction to \hyperref[src:Low-child]{Low-child} (LC), and their earlier laws and chronological tests. This is conditional on the genuine public, shifted-proposal, signed-replacement and actual classification inputs below. No physical alignment or matching estimate is inferred from the order alone. Put \FitDisplay{U=10^{224},\quad U^{13}\le N\le10^{8100},\qquad
 v=\log N\le N^{.0014},\quad v<U^{.020},\qquad
 T=U^{-4.86}N/v .} Retain \(X=8.5\cdot10^{41},Y=10^{85},w=2.78,\eta=U^{-w},
e=\eta/1000,\zeta=10^4\eta,\ K=\lceil100/\eta\rceil
<U^{2.789},\ B=2K+2<U^{2.791},\ a=a_A=10^{-481}\). Use the second row of \hyperref[src:Shorter-clocks]{Shorter-clocks} with \(\nu=U^{-2.025},d=1.995\) and all actual support, pre-deletion and prefix conditions.

\subsubsection*{1. Hull and placement inputs}

Use \hyperref[src:Original-hubs]{Original-hubs}. The older numerical requirement \(e^2T>8K\) is neither assumed nor valid here. The effective mass count is needed only at \(a'=T,eT\), both \(>8K\): with \(H=\{u:B(u)>a'\}\), in its spanning subtree at most \(4|H|\) directions from marked sites are internal, and the off-subtree directions are disjoint. Thus \(\sum_H B\le N+4K|H|\), giving \(|H|\le2N/a'\). This includes the singleton and empty cases. The two additional parity marks, the two low tests of Side-exits and their meeting count therefore have the old bounds. Only \(B>T\) creates a hub, so an interior degree-two position of a chosen path with \(B\le2K\) is never promoted. The swallowed old nonhubs use the old averaging proof, not a claim that their total mass is negligible because their individual \(B\)'s are \(\le e^2T\). Their basic bound \(3T\) persists. As \FitDisplay{q_0=3N/T,\quad B_0\le D=U^{7.659}v,\quad
 N>100(q_0+1)K^2,\quad B_0<N/(10K),\quad D(q_0+2)<N,} the same true hub lower bound \(T/K-q_0-2\ge2N/D\) holds.

Require the exposure inputs of H134 at \FitDisplay{\begin{gathered}
 V_b\le U^{5.11}N^{.0028},\quad V\le U^{7.68}v,\quad
 R_h\le U^{7.1}v,\quad D'=U^{-1.10}D,\\
 W/N\le U^{-3.45},\quad C_*/N\le U^{-3.40},
 \quad A_pD'/N\le U^{-2.74},\quad
 \text{integrated geometric loss}\le U^{-3.10},\\
 \rho_{0,s}\le U^{-2.45},\quad \rho_{0,l}\le U^{-3.13},
 \quad \rho_D\le U^{-2.43},\quad \rho_E\le U^{-2.25},
 \quad\omega_g\le U^{-4.54}.
\end{gathered}} Apply the actual full overlap and final thinning proof at the changed provisional scale. Use the cutoff \(NU^{-6.15}\), retaining the same true relative surpluses \(U^{-2.40},U^{-3.11}\). The first bound on the small incoming and outgoing fractions can now be \(U^{-.90}\), since \(8q_0 U^{-6.15},4V_b U^{-6.15}<U^{-.90}/10\) throughout. Hence the unused-winner incidence remains below \(20U^{-3.11}N\). We require normalized analogues of all unary lists including the fixed restricted groups of \hyperref[src:Weighted-chronology]{Weighted-chronology} and \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} (ERL): in particular the \textbf{preliminary} backup slot at the variable label against up to three further raw auxiliary and up to three companion marks, with those notes' same-address exclusions, and ERL's separate two-slot comparison and supplementary bad groups.

Use \(U^{-2.925}\) for the preliminary old comparison and \(U^{-4.30}\) on per-guest basic old changes, with aggregate at most twice that. Require the unmultiplied physical, signed and link-only regrouped old costs \(U^{-2.31},U^{-2.10},U^{-2.92}\), respectively, with actual frozen-slot weights at the altered proposals. For signed old reversal one may use \FitDisplay{[3(T/N)V_b+10^5v](V+R_h)/N<U^{-4.85}} with the actual weighted earlier-incidence stop; this is not the square of a maximum old degree. Keep (T2) at \(U^{-2.31}\), unweighted sparse at \(10U^{-4}\), the previously multiplied fixed-ball errors at \(U^{-4.30}\) before a further exterior allowance \(U^{1.20}\), the centered late loss at \(U^{-3.48}N\), and the messages of §2. Indeed \(V/N<U^{-5.30},\ K/T,B_0/N<U^{-5.32}\), \(3T|F_{\rm exc}|/N<U^{-4.24}\). The \(m_0\) and size comparisons in H134 §1 other than the replaced \(e^2T\) hold with the tail term \(12B_0XY^2/(X\zeta p_-^2N)<10^{-230}\) and \(N/(4Y^4)>N^{.88}\).

The parity-only cap and (DE) give \FitDisplay{P_0,P_1\le2U^2,\quad H<U^{-2.70}N,\quad
 P_0E_{\rm edit}/N<U^{-3.29},\quad
 (.5-.0014)13>2+1+4/224,\quad P_1<cN/v,\quad
 10^4(R_q+2)/\delta_-<N^{.62}} by the same rejection chord, \(E_{\rm edit}\le V,\ R_q\le8V,\) and \(c=10^{-1350}\). This in particular fits the required \(R_q+2R_q/\delta_-\le N^{.7}\); no comparison to a smaller random deviation is being used.

\subsubsection*{2. Costs including the signed restoration}

All LC structural charges are unchanged. For S the true measured bill \(2\zeta+8YX^3\eta+2\nu+2U^{-d}<10^{-410}\) still holds. With \(\rho_0=\max(\rho_{0,s},\rho_{0,l})\) the unweighted link check is \FitDisplay{4\cdot10^{12}\big[U^{1.20}(\omega_g+U^{-4.30})+
 100\eta\rho_0+60\eta\rho_D+U^{-2.92}+U^{-3.48}\big]
       <\eta/100 .} The centered allowances are valid since \(6.96+2(.38)+12(.188)+2.789+6/224,\ 9.08+5/224<.995(13)\); use \(10^3YX^6K/T<U^{-3.8}\) on meetings. Apply the same actual two-slot weighted comparisons and \(S/10\) and unit-destination prescriptions as H134 at \(\Delta=\Delta_0+\Delta_p\le2U^{-2.43}\). The old basic bracket \(10^8X^6(2U^{-4.30}+U^{-4.24}+10U^{-4})\) and the ideal exceptional bill \(20U^3 V/N\) are together \(<U^{-2.28}\). With the separate old costs above, take \FitDisplay{\begin{aligned}
 L_0&=U^{2.30}\omega_g+3U^{-2.31}+U^{-2.28}
             +U^{-3.48}+U^{-3.8}+U^{-3.10},\\
 L_+&=L_0+200(X\rho_D+\rho_E)+10^5X\Delta<U^{-2.219},\\
 L_-&=L_0+U^{-2.10}+200(X^2\rho_D+X\rho_E)+10^5X^2\Delta\\
    &\hspace{2em}+10^6 X^2U^{-2.74}/S+10^8X^3 U^{-4.85}
             <U^{-2.031}.
\end{aligned}} In the last summand of \(L_0\) the fixed-ball test has \textbf{already} included the \(400XY^2\) multiplier; it is not a centered public test to be multiplied again by \(U^{2.30}\). The physical upper is before the common price as always.

Take \(\omega_b=U^{-2.38},\ h_*=2.22\). The basic and full positive gains are \(.10\) and \(4.86-4.44-.376=.044\). Even on the full payment with variance \(10^3X^2TN\) and jump \(10X^2T\) the centered exponent is greater than \(U^{.044}v/4000>10^6v\). The actual expressions give \FitDisplay{\begin{aligned}
 4\cdot10^{12}(U^{-2.22}+\omega_b+L_+)&<U^{-2.1618}<a/1000,\\
 4\cdot10^{12}(U^{-2.22}+\omega_b+L_-)&<U^{-1.975},\\
 4\cdot10^{12}(U^{.61}\omega_b+L_-+2X^4(\rho_D+U\omega_g))
                                       &<U^{-1.623}.
\end{aligned}} Thus the S and slot costs still fit, and the uniform physical deficit is at most \(X(a+2/N)+10U^{-1.975}+2\cdot10^{-443}+N^{-300}
<U^{-1.955}\). Separately, the integrated two-direction losses and old-slot term cost at most \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\).

\subsubsection*{3. A weighted obstruction in the comparison graph}

Do \textbf{not} discard every cohub pair at cost \(V_bq_0\). Use \hyperref[src:Host-balls]{Host-balls} §4 with the following actual terms. Keep the frozen \(Z\times Z\) exception, \(|Z|\le4q_0 |F_{\rm exc}|/\kappa\), public physical bans, and the actual single-name and erased-edge exclusions. For a remaining pair \(y,z\), define \(l_{yz}\) to be the sum, in both directions, of the formal \emph{unmodified} pin intensities missing because a hub entry is initially forbidden, before protection and inflation. They are nonnegative off the discarded low square. At this time a hub's own unavailable targets due to the guest are its other hub labels and the possible exceptional restriction, at most \(q_0+|F_{\rm exc}|+1\). At a fixed incoming target at most \(V_b+4|F_{\rm exc}|/\kappa\) guests cause this restriction. The exceptional terms are already covered by the frozen square when relevant. The formal permitted density is at most two, and the same absolute cap \(X\) suffices on all these formal arguments by Joint-pins and the maximizing-prefix inequalities. Each hub contributes its pin weight divided by \(N\); these weights sum to at most one at a given source host, or within a fixed guest for the incoming direction. Hence \FitDisplay{\sum_z l_{yz}\le100X(V_b+q_0).} Here played physical addresses are separate bans, and later vetoes and erasures are not defined as initial cohub conflicts. Discard for this comparison only pairs where \(l_{yz}>a/2\); their degree is at most \(200X(V_b+q_0)/a\). By H15's restricted-law estimate \(20U^2V/N+1/N<a/2\), so the preliminary vacancy elsewhere is at most \(r(y,z)+a\), as needed for the same independent supplementary uniforms. Retain the actual colors whether or not a site was discarded from this comparison.

Consequently \(C_*=(10^3 X(V_b+q_0)/a+10W+100V)\) suffices, with the S convention on the first term. One has \FitDisplay{100(V+C_*+W+|Z|+1)/N<U^{-3.085}/16,
 \qquad20U^{-3.11}<U^{-3.085}/16.} Thus the list bounds of H134 for integrated deficits and deterministic omissions remain valid. Use the separate masks and holes of the second shorter clock.

\subsubsection*{4. Mixed and classified supports}

Both marked rows and all columns are tested as in H134. Use the preliminary slot law on both \(Q,Q^+\); the supplementary physical uniform comparison of ES §2 still has exponent \(>10^{1200}\). The larger groups' initial errors against their own raw laws are below \(10^4(48\Delta+10XU^{-3.40}+U^{-4.54})<10^{-538}\); on \(J_1\) use instead \(10^4(32X\cdot8\cdot10^{-270}\Delta+
10XU^{-3.40}+U^{-4.54})<10^{-680}\). The unit upper, actual group slot sums and prelists are retained. Use \hyperref[src:Shorter-companions]{Shorter-companions} for actual accepted spending and both marked column comparisons, and Weighted-chronology with ERL's separate public and entered inputs for the masked lower and the actual A3 lower loss. The replacement \(p^k\) in the lower bank costs at most \(.012\Gamma F\) in total on the true forecast \(F\), by ERL, with all other upper comparisons unchanged. Keep \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits} for the actual rows and the upper hole comparison. In particular the lower loss is on the actual endpoint row, not all raw edges. The A3/A4 input and the true quota, parity, S and local hypotheses are thus used as in H134 at this second clock. \(\square\)
\subsection{First Shorter Scalar and Endpoint Transfer}\label{src:Height-134}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-134.md}\par\smallskip\noindent\emph{First shorter scalar and endpoint transfer}\par\smallskip
Use \hyperref[src:Height-14]{Height-14} (H14), with its actual ancestry and order of tests, at \FitDisplay{U=10^{224},\quad U^{13.40}\le N\le10^{8100},\quad
 v=\log N\le N^{.0013},\quad v<U^{.020},\quad T=U^{-4.94}N/v,} \FitDisplay{\eta=U^{-2.78},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-618.72},\quad
 K=\lceil100/\eta\rceil<U^{2.789},\quad B=2K+2<U^{2.791}.} Keep \(X=8.5\cdot10^{41},Y=10^{85},a=a_A=10^{-481}\) and all actual supports, masks and precedence constraints. This is a conditional transfer requiring the actual pilot, geometry and signed-erasure tests of \hyperref[src:Provisional-floor]{Provisional-floor} (PF), the new laws and point bound of \hyperref[src:Low-child]{Low-child} (LC), the earlier-anchor tests including \hyperref[src:Earlier-short]{Earlier-short} (ES), and the separate clock, rare, companion and terminal proofs. Use the actual preliminary slot offer \textbf{after} taking both maxima of LC and H15, not two extra additive offers. For the low-child calculation in LC §1, the maximizing prior load satisfies \(b\le\tau+h_*\) with \(2h_*\le S\) as in Marginal-overlap. Hence \(d_h\le t_*\le 2b\le
2\tau+2h_*\le1+\tau=2-S\) in the overloaded case, using the maximizing weight at most \(b\). So the coefficient in \(J-O\) is nonnegative, and \(J-O\le0\) at \(t_y<\tau\) before perturbation: the bound three there does not require dividing \(S/4\) by a comparable lower bound on \(O\). Take \(200X^2\) as the simultaneous step price on the permitted roles, with the possible extra secondary factor left out just as in LC. Keep its exceptional guest product convention throughout, including in the prelists.

\subsubsection*{1. Substitutions}

Use PF at \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0\le D=U^{7.739}v,\quad D'=U^{-.90}D,\quad
 V_b\le U^{5.19}N^{.0026},\quad V,R_h\le U^{7.76}v,\\
 W/N\le U^{-3.61},\quad C_*/N\le U^{-3.26},\qquad
 \text{integrated geometric loss}\le U^{-3.10},\\
 \rho_{0,s}\le U^{-2.45},\quad \rho_{0,l}\le U^{-3.13},
 \quad \rho_D\le U^{-2.435},\quad \rho_E\le U^{-2.25},\quad
 \omega_g\le U^{-4.545}.
\end{gathered}} Use (T2) at \(U^{-2.50}\) and \(A_pD'/N\le U^{-3.089}\), with the \textbf{eightfold retained} erasure charge of PF, not a \(D'\) point bound after the thinning. The preliminary old price is \(U^{-3.15}\), the old unweighted link price \(U^{-3.02}\), and unweighted sparse costs \(10U^{-4}\) apart from the actual separate charges. Here \(V/N<U^{-5.622},\ K/T,B_0/N<U^{-5.643}\), \(3(T/N)V(V+R_h)/N<U^{-2.75}\), \(3T|F_{\rm exc}|/N<U^{-4.34}\) and all four H14 size comparisons remain valid, in particular \(e^2T/(8K)>10^{14}\). At \(m_0=\lceil10^5Y\rceil\), \(m_0\omega_g<10^{-300}\zeta,\ 12B_0XY^2<10^{-10}X\zeta p_-^2 N\), \(N/(4Y^4)>N^{.88}\) and \(10\log(\mathrm e/(10\zeta))<36000\).

The cutoff is \(NU^{-6.35}\), with relative surpluses \(U^{-2.40},U^{-3.11}\). The small-pool upper tests and true counts of PF support H14's two comparisons: \(4V_bU^{-6.35}<U^{-1}\) throughout, \(2U^{-2.40}<a/1000\); the independent injections have incident unused-winner bill \(<20U^{-3.11}N<U^{-3.085}N/16\). No provisional excess enters that bill.

At old rejection probability at most \(2U^{-3.15}\) the same parity-only chord gives \(H<U^{-2.95}N\). Retain the heavy-prefix bar and true parity-parent cap: \FitDisplay{P_0,P_1\le2U^2,\quad P_0E_{\rm edit}/N<U^{-3.61},\quad
 (.5-.0013)13.4>2+1+4/224,\quad P_1<cN/v,\quad
 10^4(R_q+2)/\delta_-<N^{.60}} by \(E_{\rm edit}\le V,\ R_q\le8V,\ c=10^{-1350}\). This suffices for the six (DE) comparisons of H14 and its actual parity and ordinary exclusion counts.

\subsubsection*{2. Signs and the two physical prices}

Use \textbf{all} the LC structural charges. In particular in the positive P upper before the common tested physical reciprocal, the slot/aggregate comparison and S respectively, they are below \(10^{-485},10^{-441},10^{-396}\). In the signed lower the propagated comparison gives \(2\cdot10^{-443}\). The genuine S measured payment \(2\zeta+8YX^3\eta+2\nu+2U^{-2.171}<10^{-410}\) uses \(\nu=U^{-2.201}\).

The ordinary and unweighted link dividers \(U^{2.30},U^{1.20}\) persist. Keep the \(\eta\)-scaled link prelist and use \(\rho_0=\max(\rho_{0,s},\rho_{0,l})\). Then \FitDisplay{4\cdot10^{12}(U^{1.20}\omega_g+100\eta\rho_0+
        60\eta\rho_D+U^{-3.02}+U^{-3.70})<\eta/100.} The late-secondary centered allowance \(U^{-3.70}N\) has powers above \(N^{.005}\) as in PF; use \(10^3YX^6K/T<U^{-4.12}\) on meetings.

Use the H15 \(S/10\) scaled tests and the uniform \(NP_{\rm dest}=1\) test, with \(\Delta=\Delta_0+\Delta_p\le2U^{-2.43}\). For the old comparison use PF's \(U^{-4.50}\) on the basic guest sum and its aggregate, since the extra \(j_v V_b\) cost at branches is charged with \(\sum b(v)j_v\le6Tq_0\), not a maximum previous degree. This does not price every grouped charge by \(3T\). In the regrouped direct comparison before the common positive physical price, the earlier-contact tests retain their \(N/m_i\) weights when needed for the extra slot; thus the old allowance includes \FitDisplay{10^8X^6(2U^{-4.50}+U^{-4.34}+10U^{-4})+
 10^7YX^2(U^{-3.15}+10U^{-4})+10^3U^{-3.70}
           <U^{-2.35}.} For the regrouped signed comparison use PF's separate \(U^{-2.18}\) rate. The fixed-host reversal is \textbf{additional} and the restricted exceptional ideal error in LC is below \(20U^3V/N<U^{-2.60}\). The latter is also absorbed here, not taken as an integrated geometric loss. Thus use \FitDisplay{\begin{aligned}
 L_0&=U^{2.30}\omega_g+3U^{-2.35}+U^{-3.70}+U^{-4.12},\\
 L_+&=L_0+200(X\rho_D+\rho_E)+10^5X\Delta<U^{-2.219},\\
 L_-&=L_0+U^{-2.18}+200(X^2\rho_D+X\rho_E)+10^5 X^2\Delta\\
    &\hspace{2em} +10^6 X^2U^{-3.089}/S+10^8X^3U^{-2.75}
       <U^{-2.031}.
\end{aligned}} The increased \(10^6\) includes the factor on the retained erasure sum. We use H22's full positive predictable estimate, not a sum of centered slot errors. Take \(\omega_b=U^{-2.43},\ h_*=2.225\). The basic gain is \(4.94-4.86=.08\); with LC's true jump and variance \(10^3X^2TN\) the full gain is \(4.94-4.45-.376=.114\). Using the actual expressions for \(L_\pm\) gives \FitDisplay{\begin{aligned}
 4\cdot10^{12}(U^{-2.225}+\omega_b+L_+)&<U^{-2.162}<a/1000,\\
 4\cdot10^{12}(U^{-2.225}+\omega_b+L_-)&<U^{-1.975},\\
 4\cdot10^{12}(U^{.61}\omega_b+L_-+2X^4(\rho_D+U\omega_g))
                                       &<U^{-1.628}.
\end{aligned}} The last sum and true S charges fit \(\epsilon_S/1000\); the uniform physical deficit is below \FitDisplay{X(a+2/N)+10U^{-1.975}+2\cdot10^{-443}+N^{-300}
                      <U^{-1.955}.} For the additional \textbf{nonuniform} loss use PF §4 in both directions (including the exceptional intermediate-label allowance in the moving direction), with the old-slot integrated payment, for a total \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\). Separately the omitted square uses \(|Z|\le4q_0|F_{\rm exc}|/\kappa\), with \(100(V+C_*+W+V_bq_0+|Z|+1)<U^{-3.085}N/16\). These and the unused winners give the required list allowances of \(2U^{-3.085}N\) each. No estimate from the scalar bracket is used instead of the integrated one.

\subsubsection*{3. Rejoin to the physical tests}

As \(20U^2V/N+1/N<a/2\), keep the H14 restricted-law comparison and the ES couplings of the two row laws. Use first-row Shorter-clocks, including the masked vacancy lists at \(Q_{\rm def}=U^{-1.955}\), with separate \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits}, \hyperref[src:Shorter-companions]{Shorter-companions} and ES. In particular the one-hole coefficient remains \(U^{-1.945}\) and the additive and two-hole prices \(U^{-3.065}\). For every retained initial marked forecast the larger groups' fractional error against its \textbf{own} raw law is bounded by \(10^4(48\Delta+10XU^{-3.26}+U^{-4.545})<10^{-538}\); for the \(J_1\) columns the identical H14 count gives \(10^4(32X\cdot8\cdot10^{-270}\Delta+10XU^{-3.26}
+U^{-4.545})<10^{-680}\). Apply the actual A3 and A4 supports of ES including the public restricted group sums; in particular no global upper graph-distance requirement is substituted for the signed mixed designated comparison. Use the genuine path hypotheses, actual quota, parity, trim and S witness requirements separately, exactly as in H14. \(\square\)
\subsection{Rejoin the Actual Endpoint Exposure at Height Fourteen}\label{src:Height-14}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-14.md}\par\smallskip\noindent\emph{Rejoin the actual endpoint exposure at height fourteen}\par\smallskip
Use the proof of \hyperref[src:Height-15]{Height-15} (H15) with its cited tests, weights, stops and actual price conventions, subject to the changes here. In particular this is a \textbf{conditional} transfer; the geometry, matching, real spending and path hypotheses named below must be established separately. Put \FitDisplay{U=10^{224},\quad U^{14}\le N\le10^{8100},\quad
 v=\log N\le N^{.0013},\quad v<U^{.020},\quad T=U^{-5.07}N/v,} \FitDisplay{w=2.92,\quad\eta=U^{-w},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-650.08},\quad K=\lceil100/\eta\rceil<U^{2.929},
 \quad B=2K+2<U^{2.931}.} Keep true \(X=8.5\cdot10^{41},Y=10^{85}\), and use \(\nu=U^{-2.201}, d=2.171,\ a=a_A=10^{-481}\) throughout, with the corresponding actual P laws, trim and raw tests, including the additional row in \hyperref[src:Earlier-anchor]{Earlier-anchor} (EA).

\subsubsection*{1. Slot, winner and geometric inputs}

Retain H15's normal slot floor, including \(m_iG_i(y)\le N\), the public upper test (1), and the actual chronological nonnegative majorants there. Small hub pools now have size at most \(U^{-7}N\), and the respective winner inflations are \(U^{-2.46},U^{-3.11}\). Even \(2U^{-2.46}<a/1000\). Use the H15 inputs at \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{8.009}v,\quad
 V_b\le U^{5.32} N^{.0026},\quad V,R_h\le U^{8.03}v,\\
 W/N\le U^{-3.12},\quad C_*/N\le U^{-3.16},
 \qquad \text{integrated geometric loss}\le U^{-3.10},\\
 \rho_{0,s}\le U^{-2.50},\quad \rho_{0,l}\le U^{-3.13},
 \qquad \rho_D\le U^{-2.455},\quad \rho_E\le U^{-2.25},\quad
 \omega_g\le U^{-4.58}.
\end{gathered}} Use (T2) at \(U^{-2.24}\), \(A_pD/N\le U^{-2.62}\), old preliminary and final at \(U^{-3.40},U^{-2.24}\), unweighted link final at \(U^{-3.02}\), unweighted sparse \(10U^{-4}\) and §2's message tolerances. Here \(V/N<U^{-5.95},K/T,B_0/N<U^{-5.97}\), \(3(T/N)V(V+R_h)/N<U^{-2.70}\), \(3T|F_{\rm exc}|/N<U^{-4.45}\), and \(e^2T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K),\ Dq_0<N\). At \(m_0=\lceil10^5Y\rceil\), \(m_0\omega_g<10^{-280}\zeta,\ 12B_0XY^2<10^{-10}X\zeta p_-^2N\), \(N/(4Y^4)>N^{.89}\) and \(10\log(\mathrm e/(10\zeta))<36000\).

For the public small-pool upper test the mean is at most \(4V_bU^{-7}N\ll U^{-1}N\), and the outgoing weight is at most \(V_bU^{-7}N\). At the lower end these comparisons hold literally; if \(v\) grows use the actual logarithmic cap on the number of occurrences (or note directly \(N^{.0026}\le U^{.095}\) throughout the interval). Use the same incoming chord and outgoing deterministic comparison, now with \(U^{-1}U^{-2.46}\) and \(V_bU^{-7}U^{-2.46}\) both below \(U^{-3.40}\). The total incident unused winners are therefore \(<20U^{-3.11}N<U^{-3.085}N/16\).

Retain the actual parity-only cap and maximizing-prefix argument. At old rejection probability at most \(2U^{-3.40}\) its chord gives \(H<U^{-3.20}N\). For (DE) one has \FitDisplay{P_0,P_1\le2U^2,\quad P_0 E_{\rm edit}/N<U^{-3.94},
 \quad (.5-.0013)14>2+1+4/224,\quad P_1<cN/v,\quad
 10^4(R_q+2)/\delta_-<N^{.60}} using \(E_{\rm edit}\le V,\ R_q\le8V,\ c=10^{-1350}\). In particular \(R_q+2R_q/\delta_-<N^{.66}\).

\subsubsection*{2. Pressure at positive, signed and aggregated sites}

H15 §2 gives the unmultiplied upper, slot/aggregate and S structural charges \FitDisplay{10^8(X^3+XY)\zeta<10^{-515},\quad
 10^8X^2Y\zeta<10^{-473},\quad 10^{11}X^3Y\zeta<10^{-428}.} The same true S auxiliary payments remain below \(\epsilon_S/1000\). In the \textbf{signed} lower keep the first-child weights \(m_aN/m_i\) for the adaptive antecedent capture, the two frozen weighted slots in the earlier-anchor replacement, and both physical orientations. Thus the internal component \(14400XY\zeta/S^2<1.02\cdot10^{-441}\) dominates: even \(4.1\cdot10^8 XY\zeta/S+4\cdot10^5 X^2Y\zeta<10^{-475}\). Including denominator and sparse ideal charges, the total signed structural loss is below \(2\cdot10^{-441}\).

The same product divisors \(U^{2.30},U^{1.20}\) apply to the ordinary and unweighted link tests respectively. Keep the unweighted link prelist scaled by \(\eta\), and write \(\rho_0=\max(\rho_{0,s},\rho_{0,l})\). The early link test pays \FitDisplay{4\cdot10^{12}(U^{1.20}\omega_g+100\eta\rho_0+
        60\eta\rho_D+U^{-3.02}+U^{-3.95})<\eta/100 .} The centered late-secondary allowance \(U^{-3.95}N\) has powers greater than \(N^{.005}\): \(7.90+2(.38)+12(.188)+2.929+6/224,\ 9.16+5/224<.995(14)\). Use \(10^3YX^6K/T<U^{-4.1}\) for the meeting charge.

Keep the actual weighted mixed bounds and the \(S/10\) scaled prescription tests in H15, with \(NP_{\rm dest}=1\) on designated last transitions. Use \(\Delta_0,\Delta_p\le U^{-2.45}\), \(\Delta=\Delta_0+\Delta_p\). Keep the common physical factor \textbf{off} only for the unmultiplied P upper and the true integrated slot-erasure comparison separate. The old comparison now satisfies \FitDisplay{10^8X^6(U^{-3.40}+U^{-4.45}+10U^{-4})+
 10^7YX^3(U^{-3.40}+10U^{-4})+10^3U^{-3.95}<U^{-2.24}.} Including the signed fixed-host reversal separately gives \FitDisplay{\begin{aligned}
 L_0&=U^{2.30}\omega_g+2U^{-2.24}+U^{-3.95}+U^{-4.1}
                      +U^{-2.24},\\
 L_+&=L_0+200(X\rho_D+\rho_E)+10^5 X\Delta<U^{-2.23},\\
 L_-&=L_0+200(X^2\rho_D+X\rho_E)+10^5 X^2\Delta
       +10^5 X^2U^{-2.62}/S+10^8 X^3 U^{-2.70}<U^{-2.045}.
\end{aligned}} Use \(\omega_b=U^{-2.50}, h_*=2.22\) in the H22 positive compensator proof. Its two gains are \(5.07-5=.07,\ 5.07-4.44-.564=.066\). As before the weighted full predictable estimate is used on the physical row, not a sum of individual slot errors. Hence \FitDisplay{\begin{aligned}
 4\cdot10^{12}(U^{-2.22}+\omega_b+L_+)&<U^{-2.162}<a/1000,\\
 4\cdot10^{12}(U^{-2.22}+\omega_b+L_-)&<U^{-1.985},\\
 4\cdot10^{12}(U^{.61}\omega_b+L_-+2X^4(\rho_D+U\omega_g))
                                       &<U^{-1.64}.
\end{aligned}} The last line suffices for S and slot tests. The uniform physical deficit is bounded by \FitDisplay{X(a+2/N)+10U^{-1.985}+2\cdot10^{-441}+N^{-300}
                <Q_*=U^{-1.955}.} The integrated losses and old-slot term cost at most \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\) per row.

\subsubsection*{3. Actual graph and designated endpoints}

Require the heavy-prefix exception rule in the geometry: on overload the final low set \(F_{\rm exc}\) is frozen at the maximizing heavy insertion, with no further hub placements in it. Thus at most \(4/\kappa\) hub occurrences at each of these hosts suffice, and use \(|Z|\le4q_0 |F_{\rm exc}|/\kappa\), not the old squared cap. Then \(100(V+C_*+W+V_bq_0+|Z|+1)<U^{-3.085}N/16\). Retain H15's restricted-law computation: \(20U^2V/N+1/N<a/2\), giving the EA §2 coupling with upper density at most \(p+2Xa<p+2\cdot10^{-439}\).

Prelist the genuine masked vacancy supports of \hyperref[src:Marked-A3-entry]{Marked-A3-entry} and the designated mixed tests on both \(Q\) and \(Q^+\) in EA and \hyperref[src:Endpoint-holes]{Endpoint-holes} (EH). The integrated deficits and the omissions are each below \(2U^{-3.085}N\) per pair list. Use EH with \(Q_*\), one-hole coefficient \(U^{-1.945}\), additive and two-hole bound \(U^{-3.065}N\). The unfiltered degree comparison required on the lower side is now one-sided only. Use EA with the separately verified \hyperref[src:Both-companions]{Both-companions} and true chronological tests, including the missed and entered repairs. This gives the real qualified support losses and \(\Delta(Q\setminus H_A)
<10^{-485}N\). The mixed upper at the actual endpoints requires EH §3, not the unweighted graph difference.

Use H15's uniform designated last-position proof at the actual slot. Include the second upper graph row of EA §2. The larger-group fractional error, relative to each own raw law, is bounded before EH by \(10^4(48\Delta+10XU^{-3.16}+U^{-4.58})<10^{-540}\). On a retained \(J_1\) column the actual number of marked positions summing over all such guests is at most \(2\sigma_{1,+}^2N^2=8\cdot10^{-270}N^2\). Use the unit-scaled telescope with the pointwise slot maximum on \textbf{these positions}, leaving all raw and geometric exceptions on their original scale. This gives \FitDisplay{10^4(32X\cdot8\cdot10^{-270}\Delta+
                  10XU^{-3.16}+U^{-4.58})<10^{-660}.} These preserve EA's raw and signed entrance tolerances; the exact paired zeros and all retained unrestricted columns remain as in EA. Use the separate real trim, parity and terminal hypotheses of Marked-A3-entry. \(\square\)
\subsection{A Slot Floor for the Signed Loss at Height Fifteen}\label{src:Height-15}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-15.md}\par\smallskip\noindent\emph{A slot floor for the signed loss at height fifteen}\par\smallskip
This is a conditional transfer over \hyperref[src:Height-16]{Height-16} (H16), with \hyperref[src:Height-19]{Height-19} (H19), \hyperref[src:Height-22]{Height-22} (H22) and \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS). Keep their actual laws, tests, charges and conventions except where changed below. It requires the stated geometry, \hyperref[src:Larger-allowance]{Larger-allowance} with the vacancy parameters below, and the separate terminal proofs. Put \FitDisplay{U=10^{224},\quad U^{15}\le N\le10^{8100},\quad
 v=\log N\le N^{.0012},\quad v<U^{.020},\quad T=U^{-5.52}N/v,} \FitDisplay{w=3.08,\quad\eta=U^{-w},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-685.92},\quad K=\lceil100/\eta\rceil<U^{3.089},
 \quad B=2K+2<U^{3.091}.} Keep \(X=8.5\cdot10^{41},Y=10^{85}\), true on both branches. Use \(\nu=U^{-2.425},d=2.395\) and \(a=a_A=10^{-529}\) on P throughout, including the actual \(p-2a,u_i+a,r-p+a\) laws and the real parity and trim tests.

\subsubsection*{1. Floor, geometry and unused winners}

Freeze \(m_i\) before any of the placement and tag tests: take guest order less free pins and, in S, the reserved terminal leaves. This upper bounds the number of ordinary sites and is at most one plus the guest's number of nonpin edges. For the normal slot replace the forecast \(F_i(y)\) by \(\max(F_i(y),m_i/N)\), retaining its additional \(\kappa/20\). Indeed if the floor binds, pin and terminal positions account for at most \((2-1.30\kappa)(n+1-m_i)/N\); adding \(m_i/N\) still gives less than \(1-.64\kappa\). Otherwise use \hyperref[src:Spokes-36]{Spokes-36} §1 as before. The protections \(\le.433\kappa\), two slacks of \(\kappa/20\) and two of \(\kappa/100\), and the small inflation below fit this clearance. This only increases the normal offer; use that offer also in the actual normal tag \(G_i\), which now obeys \(m_iG_i(z)\le N\). Retain the same joint, not independent, conditional slot-color law. Prelist on admissible distinct nonmate \(y,z\) also \FitDisplay{\sum_i m_i U_i(y)G_i(z)\le2SN^2,\quad\text{(1)}} with \(U_i\) the shadow slot. This is WS §2's public test with deterministic weights \(m_i/N\in[0,1]\), using \(\sum m_i\le S nN+2N\) and the same negligible additive error. Use preliminary upper tags before nonnegative deletions.

Use small hub pools of size at most \(U^{-8}N\), others large. Take the relative winner inflations \(U^{-2.735},U^{-3.11}\) respectively. They fit the original one-slot and one-physical denominator comparison, \(2U^{-2.735}<a/1000\). Require the H16 signed, mixed, positive, optional and actual support tests at \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{8.619}v,\quad
 V_b\le U^{5.77}N^{.0024},\quad V\le U^{8.64}v,\quad R_h\le U^{8.62}v,\\
 W/N\le U^{-3.229},\quad C_*/N\le U^{-3.20},
 \qquad \text{integrated geometric loss}\le U^{-3.10},\\
 \rho_{0,s}\le U^{-2.77},\quad \rho_{0,l}\le U^{-3.13},
 \qquad \rho_D\le U^{-2.70},\quad \rho_E\le U^{-2.48},\quad
 \omega_g\le U^{-4.98}.
\end{gathered}} Use (T2) at \(U^{-2.48}\), \(A_pD/N\le U^{-2.89}\), old preliminary and final at \(U^{-3.60},U^{-2.48}\), unweighted link final at \(U^{-3.18}\), unweighted sparse \(10U^{-6}\) and §3's message tolerances. Then \(V/N<U^{-6.34},K/T,B_0/N<U^{-6.35}\), \(3(T/N)V(V+R_h)/N<U^{-3.15}\), \(3T|F_{\rm exc}|/N<U^{-4.9}\). Also \(e^2T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K),\ Dq_0<N\). Use \(m_0=\lceil10^5Y\rceil\) in H18's small-center proof: \(m_0\omega_g<10^{-330}\zeta,\ 12B_0XY^2<10^{-10}X\zeta p_-^2N\), \(N/(4Y^4)>N^{.89}\) and \(10\log(\mathrm e/(10\zeta))<36000\).

Include the public upper bound \(U^{-1}N\) on small-pool winners arriving at any host: use the pre-injection single-host test restricted to small pools. Its mean is at most \(4V_b U^{-8}N\) by the permitted pin densities and the at most \(V_b\) hub occurrences per guest; outgoing small-pool weight at any host is itself at most \(V_b U^{-8}N\). After the two winner estimates the unused outgoing excess is at most \(2(U^{-3.11}+V_bU^{-8}U^{-2.735})N\). For incoming excess, given the retained lists, there is at most one entry per hub at this target, with independent injections across hubs. Its total compensator is at most \(2(U^{-3.11}+U^{-1}U^{-2.735})N\). The positive chord at \(10U^{-3.11}N\) and the host union thus give total incident unused winners \(<20U^{-3.11}N<U^{-3.085}N/16\).

Keep the parity-only cap and maximizing-prefix proof of H16. At old rejection probability \(\le2U^{-3.60}\) its chord gives \(H<U^{-3.40}N\). For (DE) \FitDisplay{P_0,P_1\le2U^2,\quad P_0 E_{\rm edit}/N<U^{-4.33},
 \quad (.5-.0012)15>2+1+4/224,\quad P_1<cN/v,\quad
 10^4(R_q+2)/\delta_-<N^{.61}} with \(E_{\rm edit}\le V,\ R_q\le8V,\ c=10^{-1350}\). In particular \(R_q+2R_q/\delta_-<N^{.66}\).

\subsubsection*{2. Physical structural charges}

Keep the unmultiplied P upper comparison of H16 §2 before the common \(E(y,z)\) at a positive token. The upper, slot/aggregate and S structural costs there are now \FitDisplay{10^8(X^3+XY)\zeta<10^{-550},\qquad
    10^8X^2Y\zeta<10^{-509},\qquad
    10^{11}X^3Y\zeta<10^{-463}.} All actual S auxiliary costs of H16 are still below \(\epsilon_S/1000\). For the signed P lower use the following sharper components rather than the old combined ceiling.

For first-child mass \(m_a\) sent through an earlier direct predecessor in H19 §1, the adaptive capture of WS §2 may now include \textbf{both} exterior factors \(U_i(y)G_i(z)\) at the same \(10^7X\zeta N^2\) allowance. To see this, apply its unweighted old/free and shadow-weighted new proofs to the predetermined structural upper weights \(m_a N/m_i\) (zero if \(m_i=0\)). Their per-guest sum is at most \(10N\): first-child positions in the uncut majorant are distinct, outside pins and terminal leaves; even charging the two possible directions at an earlier contact preserves this bound. These are the original pre-placement majorants, not a sublist chosen after the trials. The new weight dominates \(m_a G_i(z)\) pointwise. In particular the old/free chord still has jump \(10N\), and the new-predecessor chord has jump \(10XN\), compensator at most \(10N\cdot3N\cdot300X\zeta\) on good trials. For the exceptional centers one may even use the original unscaled singleton majorants followed by both maxima: \(X^2m_0\omega_g<X\zeta\). Small saturated sets and the entropy bound are unchanged. No independence is asserted between a selected set and two realized slots.

Using H19 (1) inside the conditional mean, the resulting primary loss is at most \(2\cdot10^8XY\zeta/S\) per order. Earlier new occupancy at \(y\) has at most \(2\zeta N\) guests with \(m_iG_i(z)\le N\), so costs \(40XY\zeta/S\). For the preceding-anchor replacement of \hyperref[src:Matched-spokes]{Matched-spokes} §3, keep its numerator \(5000X^2Y\zeta\), but sum the exterior slots on the deterministic majorant in (1) before paying \(20/S\). This gives \(2\cdot10^5X^2Y\zeta\) per order. All other omissions, including rejected bridge primaries, meetings and their exceptional children, have the same small ideal charges as H22 §3.

For internal edges take the actual factors in H19 §1: after the late-secondary replacement there are at most \(6\zeta N\) omitted summands at a nonmeeting earlier primary, of shadow/direct cost \(XY\). Besides the frozen slots and these two factors, the price is at most \(600/S^3\): use either \(2(10/S)^2(3/S)\), or \((20/S)(10/S)(3/S)\) if there is a first position. The two-slot sum is at most \(2SN^2\), so the normalized loss over \textbf{both} orders is at most \FitDisplay{14400XY\zeta/S^2<1.5\cdot10^{-477}.} The denominator correction \(20XY\zeta\) is still relative to the positive majorant below two per order. The entire signed structural loss, adding the primary terms and sparse ideal omissions above, is below \(2\cdot10^{-477}\). This is the actual combined loss, not a proposed tolerance for each of a further family of tests.

\subsubsection*{3. Conditional and centered prices}

Use the actual product accounting of H16 §3. Even \(10^3\max(2X^5Y^2,4X^{10}Y)<U^{2.30}\); the unweighted link multiplier \(10^3\cdot4X^2Y^2<U^{1.20}\). Keep the link-only unary prelist divided by \(\eta\). With \(\rho_0=\max(\rho_{0,s},\rho_{0,l})\), \FitDisplay{4\cdot10^{12}(U^{1.20}\omega_g+100\eta\rho_0+
        60\eta\rho_D+U^{-3.18}+U^{-4.32})<\eta/100 .} The centered late-secondary allowance is \(U^{-4.32}N\); the two powers exceed \(N^{.01}\) since \(8.64+2(.38)+12(.188)+3.089+6/224,\ 9.96+5/224<.99(15)\). Keep the meeting term \(10^3YX^6K/T<U^{-4.8}\).

Use H16's mixed estimate on the unmultiplied P upper, and its actual terms also on the signed \textbf{physical} lower: a pin direct predecessor is sole earlier direct; multiplying the \(60X\rho_D\) comparison by the common \(E\le X\) costs \(60X^2\rho_D\), not a four-factor maximum. This bounds both signs of the actual prelisted error by the nonnegative slot sum, not by reversing the upper inequality. The incoming and one-hub errors similarly cost \(200X\rho_E\) in total. In paying for a suppressed pin term at a direct predecessor in this physical calculation, H19 (1) again bounds the child's primary density, transition and physical tag by \(20/S\). Even with both slot maxima the \(400A_pD/N\) loss therefore fits \(10^5 X^2 U^{-2.89}/S\). Keep these lower omissions separate from the integrated losses at suppressed sites. Slot and S comparisons may keep the larger \(2X^4\) direct-error multiplier.

Use the H16 and H17 prescription and continuation tests scaled by \(S/10\), with \(NP_{\rm dest}=1\) for marked last transitions. Require \(\Delta_0,\Delta_p\le U^{-2.65}\); write \(\Delta=\Delta_0+\Delta_p\). A primary-edge test has its root prescribed. The variable-root physical case is internal: after the (S2) weighted sum the two densities give the same \(10^5 X\Delta\) before \(E\), or \(10^5 X^2\Delta\) with it. Unary slot tests can use the latter bound. Use the old comparison on actual old labels: the larger \(W\) veto concerns a free-pin entrance, not an old nonhub. Other erasures of the additional slot are paid in the integrated version of H22 §3, not by a pointwise \(W\) charge. The old bracket on either side therefore fits \FitDisplay{10^8X^6(U^{-3.60}+U^{-4.9}+10U^{-6})+
 10^7YX^3(U^{-3.60}+10U^{-6})+10^3U^{-4.32}<U^{-2.441},} with an additional \(10^8 X^3 U^{-3.15}\) for signed fixed-host reversal on the lower side.

Put \FitDisplay{\begin{aligned}
 L_0&=U^{2.30}\omega_g+2U^{-2.48}+U^{-4.32}+U^{-4.8}
                      +U^{-2.441},\\
 L_+&=L_0+200(X\rho_D+\rho_E)+10^5 X\Delta<U^{-2.436},\\
 L_-&=L_0+200(X^2\rho_D+X\rho_E)+10^5 X^2\Delta
       +10^5 X^2U^{-2.89}/S+10^8 X^3 U^{-3.15}<U^{-2.24}.
\end{aligned}} For H22 §2 take \(\omega_b=U^{-2.715},h_*=2.445\). The basic and full positive predictable physical tests have gains \(5.52-5.43=.09,\ 5.52-4.89-.564=.066\). In the latter use the same full restored jump and variance in both signs, or remove the common physical factor on the upper. The individual slot estimates are not summed as errors in this physical comparison. Thus \FitDisplay{\begin{aligned}
 4\cdot10^{12}(U^{-2.445}+\omega_b+L_+)&<U^{-2.379}<a/1000,\\
 4\cdot10^{12}(U^{-2.445}+\omega_b+L_-)&<U^{-2.18},\\
 4\cdot10^{12}(U^{.61}\omega_b+L_-+2X^4(\rho_D+U\omega_g))
                                       &<U^{-1.88}.
\end{aligned}} The last line suffices for S and slot comparisons. The signed P physical lower, including §2, has uniform deficit at most \FitDisplay{X(a+2/N)+10U^{-2.18}+2\cdot10^{-477}+N^{-300}
           < Q_*=U^{-2.125}.} The two integrated losses and H22's old-slot payment cost at most \(2U^{-3.10}+10^5X^3V/N<U^{-3.085}\) per row.

\subsubsection*{4. Actual graph, witnesses and entrance}

In H22 §4 use \(|Z|\le2U^{.2}q_0^2 |F_{\rm exc}|\). Then \(100(V+C_*+W+V_bq_0+|Z|+1)<U^{-3.085}N/16\). In the restricted-law correction the full signed density is at most \(U^2\); the mass change is at most \(2U^2V/N\) and the row change before normalization at most \(U^2 V/N\). At a permitted argument the original marginal is at most two. Hence the change after normalization is at most \(6U^2V/N\), since the divisor exceeds .99. Both ends and rounding thus cost \(20U^2V/N+1/N<a/2\). The independent \(Q^+\) coupling of H22 applies with density at most \(p+2Xa<p+10^{-476}\).

Apply \hyperref[src:Wider-masked-entry]{Wider-masked-entry} §3 using \hyperref[src:Raw-slot-witness]{Raw-slot-witness}, including all actual mask companions, real entered repairs and the separate unfiltered degree test. For its optional-slot estimate \(400XYW/N<10^{-590}\). Keep the full witnessed support, accepted and missed tests there. Prelist every masked one-hole support and the actual two-hole lists as in H16. The unused winners and exceptional graph fit §1 and the omissions and integrated deficits are each below \(2U^{-3.085}N\) per such pair list. Require the vacancy conclusion with \(Q_*\), single coefficient \(U^{-2.120}\) and additive and two-hole bound \(U^{-3.065}N\). The leading relative term is at most \(192 U^{-2.120}/p_-<\Gamma/10^5\). The unfiltered degree comparison, adding the \(10^{-535}N\) real loss, gives \(\Delta(H_A\triangle Q)<U^{-2.119}N<10^{-474}N\).

For designated endpoints use the actual uniform last transition as in \hyperref[src:Matched-spokes]{Matched-spokes} §4: there is no factor for the probability of winning a pin. The allowed one-site leading term is exactly \(G_i(y)/N\), even at an exceptional primary. Pin winners only affect actual eligibility, paid by the prescribed-ball and occupied-slot tests. Use the unit-scaled telescope, including the actual tag and the earlier measured restrictions. Summing the slot for the larger groups gives fractional error bounded by \(10^4(48\Delta+10XU^{-3.20}+U^{-4.98})<10^{-580}\). On a retained \(J_1\) column even the slot maximum over its \(2\cdot10^{-135}N\) guests gives \FitDisplay{10^4(32X\cdot 2\cdot10^{-135}\Delta+
                  10XU^{-3.20}+U^{-4.98})<10^{-665}.} Keep the separate actual signed, missed, repair, raw, conditional trim, parity and terminal hypotheses as in H16 with the stated changes. \(\square\)
\subsection{Pricing Pressure at Its Normal Capacity, Height Sixteen}\label{src:Height-16}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-16.md}\par\smallskip\noindent\emph{Pricing pressure at its normal capacity, height sixteen}\par\smallskip
This is the scalar, vacancy and entrance transfer replacing \hyperref[src:Height-17]{Height-17} (H17); retain the actual lists, laws, truncations, terminal quotas, and proof components there except as changed here. It requires the geometry below, the matching with \hyperref[src:Moving-ceiling]{Moving-ceiling}, and the local completion bounds separately. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{16}\le N\le10^{8100},\quad
 v=\log N\le N^{.0011},\quad T=U^{-5.90}N/v,\quad
 w=3.20,\quad \eta=U^{-w},\\
 e=\eta/1000,\quad \zeta=10^4\eta=10^{-712.80},\quad
 K=\lceil100/\eta\rceil<U^{3.209},\quad B=2K+2<U^{3.211}.
\end{gathered}} Keep \(X=8.5\cdot10^{41}\), true \(Y=10^{85}\) on both branches, \(\nu=U^{-2.61}\), repair exponent \(d=2.58\). Use \(a=a_A=10^{-556}\) on P throughout, in particular protection \(p-2a\) and normal physical offer \(r-p+a\). Use pin inflation \(U^{-3.145}\) on both branches. Here \(3/Y<(p-2a)/2\) and \(20U^{-3.145}<\min(a/1000,U^{-3.085}/16)\). These changes retain the affine fit and protection margins.

\subsubsection*{1. Exposure and parity}

Require the signed, positive, optional-slot and mixed tests with the ordering of H17, including the tests spelled out below. Use \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{9.119}v,\quad
 (V_b,V,R_h)\le(U^{6.15},U^{9.36},U^{9.335})N^{.0022},\\
 W/N\le U^{-3.511},\quad C_*/N\le U^{-3.50},\qquad
 \text{integrated geometric loss}\le U^{-3.11},\\
 (\rho_0,\rho_D,\rho_E)\le(U^{-3.175},U^{-3.035},U^{-2.70}),\quad
 \omega_g\le U^{-5.33}.
\end{gathered}} Use (T2) at \(U^{-2.91}\), old preliminary and final at \(U^{-3.84},U^{-2.855}\), unweighted link final at \(U^{-3.36}\), unweighted sparse \(10U^{-6.60}\), and §3's message tolerances. Then \(2\rho_0<U^{-3.145}\), and \FitDisplay{V/N<U^{-6.60},\quad K/T,B_0/N<U^{-6.86},\quad
 3(T/N)V(V+R_h)/N<U^{-3.10},\quad
 3T|F_{\rm exc}|/N<U^{-5.30}.} Also \(e^2 T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K)\) and \(Dq_0<N\). For the small-center proof of \hyperref[src:Height-18]{Height-18} use \(m_0=\lceil10^5Y\rceil\), \(m_0\omega_g<10^{-380}\zeta,\ 12B_0XY^2<10^{-10}X\zeta p_-^2N\), \(N/(4Y^4)>N^{.90}\), and \(10\log(\mathrm e/(10\zeta))<36000\).

In P at sorted hub placement cap the number of preselected parity children of hub parents at each host: disallow further such charges at \(U^2\) (overshoot at most two). At most \(2N/U^2\) more hosts are excluded. This does not affect fresh hosts. In the maximizing-prefix proof the coarse exclusions, including \(16U^{-.2}N\), are still much smaller than \(\kappa/4\) so the possibly overflowing prefix has piles of weight at least \(\kappa/2\), hence at most \(4/\kappa\) occurrences per host. The new cap is inactive there. Thus the sharp geometric-only estimate at the critical insertion is unchanged; one does not need the coarse exclusions to fit that sharp estimate.

This gives \(P_0,P_1\le2U^2\) in (DE): keep the separate \(1000v\) nonhub concentration of \hyperref[src:Spokes-36]{Spokes-36} §3, on both provisional and actual labels. At rejection probability at most \(2U^{-3.84}\) the same parity-only chord gives \(H<U^{-3.50}N\). With \(E_{\rm edit}\le V,\ R_q\le8V\) we have \FitDisplay{P_0E_{\rm edit}/N<U^{-4.59},\quad
 (.5-.0011)16>2+1+4/224,\quad P_1<cN/v,
 \quad 10^4(R_q+2)/\delta_-<N^{.61}.} In particular \(R_q+2R_q/\delta_-<N^{.66}\); \(1/c=10^{1350}<U^{6.03}\), \(p_-\delta_->U^{-1}\). These use only the retained parity tests.

\subsubsection*{2. A one-sided price}

On a normal P physical token let \(E=E(y,z)=1/(r-p+a)\), so \(1\le E\le3/S\). On this address alone compare the upper pressure \textbf{before} multiplying by this common factor. Indeed the combined ideal incidence on this scale is at most \(r-p\), up to the already separate rounding and exceptional-law errors: after normalization this is \(1-aE\). It suffices to pay \(a/1000\) on the unmultiplied scale for each of the error budgets below. We neither condition the exposures on the token nor divide a vanishing tag: use the same prelisted tests with their common constant outside, and only apply this comparison at a positive normal token. Other signs and slot tests keep their actual factors.

Follow \hyperref[src:Height-19]{Height-19} (H19) §1 with \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS). The exceptional internal contribution after \hyperref[src:Late-secondary]{Late-secondary} (LS) now costs \(36X^3\eta\) per order: two transitions and a possible primary edge besides the two frozen slots. At a special first position the WS bound \(100X\zeta N/Y\) on the relevant secondary intersections is multiplied by at most \(2YX^2/N\) (one density and the slot besides the secondary). Other exceptional attachments without secondary cost at most \(200\eta N\) times \(2X^2/N\). Use the same \(20XY\zeta\) multiplicative correction on positive totals below two per order, with the LS replacement before averaging the earlier primary; meeting errors are separate below. Thus the structural P upper bill, with both orders, fits \FitDisplay{10^8(X^3+XY)\zeta<10^{-577}.} For the signed P lower keep H19 (1) \textbf{inside} the conditional mean, the single-shadow capture, and all four lower charges of H17 §1. Use \(10^8X^2Y\zeta<10^{-535}\) on slot and aggregate tests and \(10^{11}X^3Y\zeta<10^{-490}\) on the lower comparison. The former is not asserted to be below \(a\).

On S use the same H19 calculation rather than the crude \(X^7Y\) ceiling. The unperturbed oriented law has symmetrization \(J^*=r/S\) in the same convention, so its entries are at most \(2J^*\); its normal physical denominator is at least \(r/2\). Thus H19 (1) holds also here. Use the same unweighted and weighted frozen-slot prelists on all admissible pairs and the same single-shadow adaptive test. The exceptional internal sum after LS costs \(36X^4\eta\) per order with the actual edge, the special-first bound \(200X^4\zeta\); the signed aggregate incidence calculation uses \(10^9XY\zeta,3\cdot10^4X^2Y\zeta,4\cdot10^4XY\zeta/S\) and \(400X^2Y\zeta\) as in H19. These use no path-specific tilt or index identity: in the lower calculation drop the same bridge, meeting and two-direct-child classes and compare the remaining positive terms before the same actual omissions. The two-slot sums here are over fixed weights only, not an adaptive two-slot capture. All these bounds, including the signed primary and internal costs of H19, fit \(10^{11}X^3Y\zeta\ll\epsilon_S/1000\). The additional actual S bill \(2\zeta+8YX^3\eta+2\nu+2U^{-d}\ll\epsilon_S/1000\) uses raw indicators, not inverse raw offers.

\subsubsection*{3. Local and grouped errors}

In the grouped proof of H17 §2 restore a factor only once. More explicitly, for each centered array divide the evaluated modifier by its own pointwise ceiling; leave the not yet evaluated factors outside and multiply their ceilings by that divisor to release the error. This is the same unit-range argument with the same \(10N\) mass condition and the same stopping times. For a primary/predecessor group the complete product fits \(2X^5Y^2\): the basic density, shadow and optional slot, at most two direct tags, and at most three further ordinary factors. The next direct predecessor comparison is a separate release. For an internal or one-site group the full ordinary product fits \(2YX^6\) (two densities, two slots, primary and tested edges, secondary). After LS there is no retained secondary at a nonmeeting earlier primary, so including its shadow and one direct costs at most \(2YX^7\). Even allowing an extra \(2X^3\) for an earlier evaluated ordinary average in this last estimate fits \(U^{2.60}\). There is no second copy of the predecessor's direct tags when its evaluated modifier is restored. These bounds also cover the empty and unary products. Thus use \(U^{2.60}\omega_g\), and \(U^{1.95}\omega_g\) on the unweighted link precursor (at most \(2XY^2\) and one further slot).

Use the link-only unary (B) prelist of H17 divided by \(\eta\) before nonnegative erasures. This restores \(100\eta\rho_0\), including the normalization on the positive upper total; the direct replacement retains \(60\eta\rho_D\). These unweighted precursor tests do not prescribe a subsequent ordinary position and have no (T2) error. Accordingly \FitDisplay{4\cdot10^{12}(U^{1.95}\omega_g+100\eta\rho_0+60\eta\rho_D+
                  U^{-3.36}+U^{-4.62})<\eta/100.} The LS centered error is \(U^{-4.62}N\); the LS and grouped powers exceed \(N^{.01}\) by \(9.24+2(.38)+12(.188)+3.21+6/224,\ 10.66+5/224<.99(16)\). The meeting term \(10^3YX^6K/T<U^{-5.35}\) remains separate.

For the P upper mixed estimate a free-pin direct predecessor is the sole earlier direct. At the prescribed primary \(y\) leave \(O_0(y)\le2\), the shadow \(U_i(y)\), optional \(G_i(z)\) and a first transition of density at most \(X\) outside. The prelisted \(\sum_i U_i(y)G_i(z)\le3N\) on admissible pairs and \(10N\) per guest give \(60X\rho_D\) before \(E\). In the internal upper one first averages the earlier primary; its unweighted predecessor normalizer is paid on the positive majorant, not on a prescribed hit at two labels. In the incoming (B) comparison the first transition and optional slot are inside; the tested physical factor is common. In the one-hub internal comparison keep the second transition outside as in H17. Its price \(10/S\) times \(\sum_i l_iG_i(y)G_i(z)/N^2\le2S\) gives \(20\rho_E\) per orientation before \(E\). Pay \(200(X\rho_D+\rho_E)\) in total. Other comparisons retain \(2X^4(\rho_D+U\omega_g)+30X\rho_E\).

Require H17 §3's prescribed and continuation-one estimates at \(\Delta_0\le U^{-2.785},\ \Delta_p\le U^{-2.82}\); write \(\Delta=\Delta_0+\Delta_p\). Use scaled densities with \(S/10\) on ordinary prescriptions, and \(N P_{\rm dest}=1\) at designated last transitions. At a prescribed root keep the multiplicative \(8\Delta\) bound on positive totals of H17. At a variable root there is no fixed primary tag. The same (S2) refinement there gives the summed oriented coefficient with secondary and two slots at most \(50SN^2\); hence the remaining two scaled densities cost at most \(8(10/S)^2\,50S\Delta\) before \(E\). This and the one-site bound fit \(10^5 X\Delta\) in the P physical upper comparison. The other estimates keep \(10^5 X^2\Delta\). This argument uses the actual special degrees as in H17, not a small-degree assumption at meetings.

At old primaries one may drop missing nonnegative terms in the upper comparison. The larger-relation free-pin veto is not a restriction on that old draw. Its fixed-host reversal is paid on the lower side only, as in H17. The two old brackets are consequently bounded by \FitDisplay{\begin{aligned}
 &10^8X^6(U^{-3.84}+U^{-5.30}+10U^{-6.60})
 +10^7YX^3(U^{-3.84}+10U^{-6.60})+10^3U^{-4.62}<U^{-2.65},\\
 &10^8X^6(U^{-3.84}+10U^{-3.50}+U^{-5.30})
 +10^8X^3U^{-3.10}
 +10^7YX^3(U^{-3.84}+10U^{-3.50})+10^3U^{-4.62}<U^{-2.32}.
\end{aligned}} Keep the integrated erasures separate. With \(L_0=U^{2.60}\omega_g+U^{-2.91}+U^{-2.855}+U^{-4.62}+U^{-5.35}\) one can therefore take \FitDisplay{\begin{aligned}
 L_+&=L_0+200(X\rho_D+\rho_E)+U^{-2.65}+10^5X\Delta<U^{-2.57},\\
 L_-&=L_0+2X^4(\rho_D+U\omega_g)+30X\rho_E
                    +U^{-2.32}+10^5X^2\Delta<U^{-2.27}.
\end{aligned}} For \hyperref[src:Height-22]{Height-22} (H22) §2 use \(\omega_b=U^{-2.90},h_*=2.62\); the two exponent gaps are \(5.90-5.80=.10\) and \(5.90-5.24-.564=.096\). Keep the full positive predictable bound on the actual physical tests (or omit the common \(E\) on both sides, which only decreases the jump and positive compensator). Then \FitDisplay{\begin{aligned}
 4\cdot10^{12}(U^{-2.62}+\omega_b+L_+)&<U^{-2.51}<a/1000,\\
 4\cdot10^{12}(U^{-2.62}+U^{.61}\omega_b+L_-)&<U^{-2.20}.
\end{aligned}} The latter gives, for the signed physical lower test, \FitDisplay{X(a+2/N)+10(U^{-2.20}+10^{-490})+N^{-300}<Q_*=U^{-2.15},
 \qquad 2U^{-3.11}+10^5X^3V/N<U^{-3.085}.} Here \(Q_*\) is the uniform allowance, not the raw graph. The first bound pays the upper slack of §2; multiplying back by \(E\) consumes the same fraction of \(aE\).

\subsubsection*{4. Witnesses and entry}

Use \hyperref[src:Masked-relative-paired-entry]{Masked-relative-paired-entry} (MRPE). As in H19, \(|Z|\le2U^{.2}q_0^2|F_{\rm exc}|\), hence \FitDisplay{100(V+C_*+W+V_bq_0+|Z|+1)<U^{-3.085}N/16,\qquad
 200U^4V/N<a/2.} Thus H22's independent \(Q^+\) coupling works with \(p+2Xa<p+10^{-500}\); the unused-winner chord uses \(20U^{-3.145}N\). Prelist \textbf{all} the masked single-hole supports of MRPE in addition to the two-hole and pure raw lists. These are fixed from actual raw masks and distinct indices before matching; each coordinate reads distinct tokens. The signed and integrated calculation and exceptional graph give at most \(2U^{-3.085}N\) each on a pair list for the deficit and deterministic omissions. Apply Moving-ceiling with \(Q_*\), single coefficient \(U^{-2.14}\) and additive and two-hole allowance \(U^{-3.065}N\), not independence of holes. In particular the pure unfiltered upper together with the actual spending below gives the coarse \(\Delta(H_A\triangle Q)\le U^{-2.13}N\) for A3. No symmetric \(4aN\) assertion is needed here.

For the witnessed tests \(400XYW/N<10^{-650}\). The two receiver exponents exceed \(N^{.55}\) by \(.45(16)>2.61+3.209+.188+2(.38)\) and \(.45(16)>2.58+3.21\); \(p^hN/Y^3>N^{.8}\) for \(h\le3\). Use \hyperref[src:Decaying-companions]{Decaying-companions} with the actual witnesses: the accepted caps for zero, one, and at least two companion conditions are respectively \(3.1\cdot10^{-580}N,10^{-649}N,10^{-700}N\). Use the corresponding real earlier-secondary estimates \(48p^hXY\zeta<10^{-662},10^{-745}\) for \(h=1,h\ge2\). Otherwise keep the receiver and chronological tests of \hyperref[src:Witnessed-repairs]{Witnessed-repairs}, with \(10U^{-6.60}N+3\zeta N\) for the earlier bill apart from secondary costs. The unfiltered raw loss is at most \FitDisplay{(10U^{-6.60}+3\zeta+3.1\cdot10^{-580}+2\nu+2U^{-d})N
                 <2.5\cdot10^{-578}N .} These bounds supply the one-sided and filtered losses of MRPE, retaining the separate immutable half.

Finally use H17's unit-scaled marked tests with all actual mate-zero and collapsed-index conventions. Summing the last ordinary slot before estimating gives on the larger groups \(10^4(48\Delta+10XU^{-3.50}+U^{-3.145})<10^{-600}\). On a retained \(J_1\) column there are at most \(2\cdot10^{-135}N\) guests, with at most \(N\) positions each. Even using the slot maximum gives \FitDisplay{10^4(32X\cdot 2\cdot10^{-135}\Delta+
                  10XU^{-3.50}+U^{-3.145})<10^{-690}.} There is no prescribed first position at this uniform last transition. These are fractional errors only. Keep the separate signed, actual repair, independent raw, conditional within-support trim and parity-intersection tests of the calling proof, including its actual proposal cap and the local path and S completion conditions. This proves the transfer, not the independent matching or completion estimates. \(\square\)
\subsection{Summed Secondary Incidences at Height Seventeen}\label{src:Height-17}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-17.md}\par\smallskip\noindent\emph{Summed secondary incidences at height seventeen}\par\smallskip
This changes the scalar, pressure and entrance comparisons of \hyperref[src:Height-18]{Height-18} (H18) with \hyperref[src:Height-19]{Height-19} (H19) and the signed \hyperref[src:Height-22]{Height-22} (H22) hypotheses. Keep the same actual quota, law and weighted-support conditions, now requiring \hyperref[src:Matching-seventeen]{Matching-seventeen} and the local terminal and exposure estimates separately. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{17}\le N\le10^{8100},\quad
 v=\log N\le N^{.0011},\quad T=U^{-5.95}N/v,\\
 w=3.40,\quad\eta=U^{-w},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-757.6},\quad
 K=\lceil100/\eta\rceil<U^{3.409},\quad B=2K+2<U^{3.411}.
\end{gathered}} Keep \(X=8.5\cdot10^{41}\), \(a=3\cdot10^{-576}\) on P and take the three disjoint physical auxiliary offers \(1/Y=10^{-85}\) on both branches. In P their union fits \((p-2a)/2\), and in S it fits the same mutable part of the protection. The other tags and immutable witness do not change. On each branch take pin surplus \(U^{-3.43}\). The new prices obey all protection margins and \(20U^{-3.43}<\min(a/1000,U^{-3.40}/8)\).

\subsubsection*{1. Exposure inputs and structural bills}

Require the same eligibility, prelisting, classes and ordering including all earlier signs and the optional slot. Use \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{9.369}v,\quad
 (V_b,V,R_h)\le (U^{6.20},U^{9.61},U^{9.585})N^{.0022},\\
 W/N,C_*/N\le U^{-4.10},\qquad
 \text{integrated geometric loss}\le U^{-3.50},\\
 \omega_g\le U^{-6},\quad
 (\rho_0,\rho_D,\rho_E)\le(U^{-3.48},U^{-3.415},U^{-2.865}).
\end{gathered}} Use (T2) at \(U^{-3.52}\), old preliminary and final at \(U^{-4.74},U^{-3.68}\), unweighted sparse \(10U^{-7.35}\), and the messages in §3. Then \FitDisplay{V/N<U^{-7.35},\quad K/T,B_0/N<U^{-7.61},\quad
 3(T/N)V(V+R_h)/N<U^{-3.65},\quad
 3T|F_{\rm exc}|/N<U^{-5.35}.} Also \(e^2T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K)\), and the sorted-prefix and crop-spoil guards still hold. The smaller-center proof of H18 uses \(m_0=\lceil10^5Y\rceil,\ m_0\omega_g<10^{-490}\zeta\), \(12B_0XY^2<10^{-10}X\zeta p_-^2N\) and \(N/(4Y^4)>N^{.90}\).

Use H19 §1's component bounds with these explicit consolidations: \FitDisplay{\begin{array}{ll}
 {\rm P\ upper,\ slot,\ aggregate}&10^8X^2Y\zeta<10^{-580},\\
 {\rm P\ lower}&10^{11}X^3Y\zeta<10^{-535},\\
 {\rm S}&2\cdot10^{14}X^7Y\zeta<2\cdot10^{-364}.
\end{array}\quad\text{(1)}} For clarity, the special and exceptional upper terms \(200X^4\zeta,36X^4\eta\) fit since \(X^2<Y/10\). The multiplicative terms and \(10^9XY\zeta\) are smaller than \(X^2Y\zeta\); the other upper/aggregate terms are \(3\cdot10^4X^2Y\zeta,4\cdot10^4XY\zeta/S\) and \(400X^2Y\zeta\) with \(1/S\le10^{39}<X\). These and the exceptional terms fit the stated bound even with both orders and the rounding factor ten. In the lower comparison (1) of H19 is used inside the conditional mean as there: the largest capture charge is \(2\cdot10^8X^2Y\zeta/S\) per order; the others cost \(40X^2Y\zeta/S,\ 3\cdot10^5X^2Y\zeta/S,\ 2\cdot10^4XY\zeta/S^2\) or the smaller aggregate and ideal omissions. These fit the second line. For S do \textbf{not} assume \(2X^5<Y^2\). Instead use \hyperref[src:Separate-charges]{Separate-charges} §1 with \(\max(X^2Y^3,X^7Y)=X^7Y\), also dominating \(XY^2,YX^4,X^3Y^2\). This is the original factor-by-factor estimate; no term needs their product. Its doubled logarithmic cost is \(-364.793\ldots\), sufficient for the unchanged S ledger. The actual S repair, sparse and scalar bills remain separate.

\subsubsection*{2. Stopped and mixed estimates}

Use H18's grouped normalization proof. With this \(Y\), \(10^3\max(2X^2Y^2,2YX^6,X^2)<U^{1.55}\). H19's actual exterior \(\max(2YX^6,2X^5Y^2,3X^4Y)<U^{1.75}\). Thus use \(U^{3.30}\omega_g\) on ordinary grouped tests and \(U^{2.5}\omega_g\) on unweighted link precursors: for the latter the evaluated coefficient is at most \(2XY^2\) and the single-slot exterior costs at most \(2X\). For the latter precursors only, a free-pin direct replacement costs \(60\eta\rho_D\). In H18's one-shadow argument the actual link or small meeting and child masses are at most \(10\eta N\) \textbf{per guest}, not \(10N\); the prelisted upper average of \(U_i(y)\) is unchanged. For a direct hit at the pin itself prelist the corresponding unary (B) upper list divided by \(\eta\), just for these arrays. This leaves at most \(10N\) per guest in that test, before any nonnegative omissions. Even allowing the unscaled \(\rho_0\) as well, \FitDisplay{4\cdot10^{12}(U^{2.5}\omega_g+\rho_0+60\eta\rho_D+
               U^{-3.68}+U^{-3.52}+U^{-5.10})<\eta/100 .} For \hyperref[src:Late-secondary]{Late-secondary} (LS) take centered \(U^{-5.10}N\); the LS and grouped exponents exceed \(N^{.01}\), by \(10.20+2(.38)+12(.188)+3.41+6/224\) and \(12+5/224\), both below \(.99(17)\). Also \(10^3YX^6K/T<U^{-6.08}\).

For the ordinary mixed pin comparisons use \hyperref[src:Three-accuracies]{Three-accuracies} §1 with \FitDisplay{2X^4(\rho_D+U\omega_g)+30X\rho_E<U^{-2.66}.} Here is the improved exterior on \(\rho_E\). A one-hub comparison at a variable pin with just a tested site has at most that normal slot outside, after removing any secondary by LS. A fixed-host incoming (B) comparison already has the first-child coefficient and optional slot inside; outside is only its physical tag. In an internal orientation leave the conditional transition of the second prescribed label given the first \textbf{outside} the one-hub comparison. This is deterministic given the prescribed labels, and is bounded by \(10/S\). The common physical tag costs at most \(3/S\). Use the prelisted frozen-slot majorant \(\sum_i l_iG_i(y)G_i(z)\le2SN^2\) of \hyperref[src:Weighted-spokes]{Weighted-spokes} §3 (WS), on the same permitted pairs; \(l_i\) counts the internal edges. Thus these exterior factors cost at most \(60/S<X\) per orientation after summation, not a maximum over two slots. The unary column uses the corresponding unary test. No later secondary tag is restored on this error. These uses require the stated mixed tests with just the first marginal and possible primary tag inside, and the actual normalizer correction in their \(\rho_E\).

\subsubsection*{3. A variable prescription and its incidence}

Require continuation-one, singleton and adjacent-pair message errors summing to \(\Delta_0\le U^{-3.24}\) outside the pin entrance and \(\Delta_p\le U^{-3.10}\) there, before fixed factors, with the same all-orders upper proof. Put \(\Delta=\Delta_0+\Delta_p\). We use \(10^5X^2\Delta\) inside the usual restoration allowance.

When the first position is prescribed, the prescribed vertices form an initial rooted subtree: one vertex, or that vertex and one child. In the actual sum with these values fixed, process this subtree first, putting its factors aside. Equivalently in the tree telescope the prescribed factors are now constants; there is no variable ancestor of a prescription. All remaining variable equations use continuation one with the required restrictions. The prescribed tags and transitions consequently multiply both the leading positive term and its additive telescope error. With the denominator the error is at most \(8\Delta\) times that leading term, even for a suppressed zero. This uses the same permitted-prefix law: distinctness and all required separations to prescribed labels are enforced at the remaining steps, not a new conditioning on future success. Apply H18's positive majorants exactly as there.

When the first position is variable, no fixed primary tag is paid, on \textbf{any} local error of the same telescope. For a single site the \(X^2\) bound including the slot suffices with (S2) of \hyperref[src:Secondary-messages]{Secondary-messages}. For an internal pair refine (S2) as follows. Simultaneously on the required guest-label pairs with nonzero normal slot, \FitDisplay{\sum_{v\ {\rm special}} d_v C(q_v,y)
                     \le 10l_i+\theta N,\qquad \theta=10^{-39}.} Here \(d_v\) is ordinary internal degree, \(q_v\) the actual later anchor and \(C\) the normalized secondary tag. In the original (S2) argument the nonmeeting compensator is at most \(4l_i\), since \(\sum_v d_v=2l_i\). The positive chord at jump scale \(4KY\) gives threshold \(10l_i+\theta N/2\) with exponent at least \(\theta N/(8KY)\); meeting bridges add at most \(4q_0KY<\theta N/2\). Use the original eligibility and first crossing, not a conditional law given success. The old (S2) with \(1+d_v\) is also retained.

For each oriented pair the sum of coefficients including the optional actual secondary is therefore bounded by \(22l_i+2\theta N\) in guest \(i\). Multiplying by the two frozen slots and summing gives at most \(50SN^2\) from the weighted and unweighted tests of H19 and \(S\ge\theta\). The remaining factors are at most \(X^2\) for the specified densities and \(3/S\) for the common normal edge. This proves the claimed envelope, including orientation and normalization. There is no group at an earlier predecessor to evaluate on this already released error.

The old bracket of H18 may now be bounded by \FitDisplay{10^8X^6(U^{-4.74}+10U^{-4.10}+U^{-5.35})
 +10^8X^3 U^{-3.65}
 +10^7YX^3(U^{-4.74}+10U^{-4.10})+10^3 U^{-5.10}
 <U^{-2.90}.} Indeed the reversal of a blocked old label in \hyperref[src:Old-primary]{Old-primary} §3 is a \textbf{fixed-host primary} loss, with only a first-child coefficient, the extra slot and the physical tag to restore; the bridge primary is dropped in this lower estimate. It is not a six-factor internal-edge loss. The actual \(Y\) suffices on a secondary charge. Old erasures of the extra slot retain the separate integrated accounting. Consequently \FitDisplay{L\le U^{3.30}\omega_g+U^{-2.66}+U^{-3.52}+U^{-3.68}
       +U^{-5.10}+U^{-6.08}+U^{-2.90}+10^5 X^2\Delta
       <U^{-2.655}.} Use H18's same compensated \(\omega_b=U^{-2.90},h_*=2.66\). Then \(4\cdot10^{12}(U^{.61}\omega_b+L)<U^{-2.22}\) and \(4\cdot10^{12}(U^{-2.66}+\omega_b+L)<U^{-2.59}<a/1000\). The second inequality uses the actual sum (the two leading terms are both of size at most \(U^{-2.655}\)). By (1) the lower comparison still gives H22's original \(Q=U^{-2.375}\) and \(U^{-3.40}N\) integrated allowance: \FitDisplay{X(a+2/N)+10(U^{-2.59}+10^{-535})+N^{-300}<Q,\qquad
 2U^{-3.50}+10^5X^3V/N<U^{-3.40}.}

\subsubsection*{4. Coverage and endgame}

The same \(Z\) and cohub calculation as H18 gives \(100(V+C_*+W+V_b q_0+|Z|+1)<U^{-3.40}N/16\) and \(200U^4V/N<a/2\). Hence the coupled upper graph and one- and two-hole proof are unchanged. For the witnessed repairs take \(|Q_1(t)|/N\le U^{-4.10}\), so \(400XY|Q_1(t)|/N<10^{-780}\). The two receiver exponents exceed \(N^{.58}\) by \(.42(17)>2.61+3.409+.188+2(.38)\) and \(.42(17)>2.58+3.41\). The raw mixed-probe union still uses \(p^h N/Y^3>N^{.8}\).

Use \hyperref[src:Companion-spending]{Companion-spending} under the new actual matching and clocks. The initial unfiltered and filtered weights are at most \(8X^3\zeta N<10^{-630}N\) and \(32p^h X^3\zeta N<2\cdot10^{-713}N\) for \(h\ge1\). Use centered thresholds \(10^{-620}N,10^{-708}N\) respectively. Since \(64J\lambda B^3<U^{10.26}\), even the smaller threshold gives exponent \(>N/10^{3720}>10^{87}\) with the same two centered tests and truncation. Thus the accepted scales remain \(10^{-610}N,10^{-700}N\). The filtered earlier-secondary compensator is \(48p^hXY\zeta N<10^{-711}N\); all other terms of \hyperref[src:Witnessed-repairs]{Witnessed-repairs} and H18 still fit, with \(10U^{-7.35}N+3\zeta N\) as the earlier bill apart from secondary costs.

For designated positions prelist the unit-scaled uniform last transition as in H18. In the telescope term sum the one remaining slot \(G_i(y)\) \textbf{before} estimating: the fixed column uses \(\sum_iG_i(y)\le3N\) and at most \(N\) positions per guest, and the fixed row uses the prelisted \(\sum_yG_i(y)\le3N\). Raw coefficients only decrease these nonnegative sums. Keep the separate geometric and raw omissions. Thus the fractional error is at most \FitDisplay{10^4(48\Delta+10XU^{-3.52}+U^{-3.43})<10^{-680}.} This fits the retained \(J_1\) test with at most one other raw vacancy, together with its signed and repair errors, and the larger-group allowances as before.

For (DE) use \(P_0,P_1\le U^{6.17}v,\ E\le V,\
R_q\le8V\); the old change probability \(2U^{-4.74}\) puts \(H<U^{-4.40}N\) by the same chord. Here \(P_0 E/N\le U^{15.78}N^{-.9967}<U^{-1.16}\), \((.5-.0011)17>6.17+1+3/224\), and \(10^4(R_q+2)/\delta_-<N^{.59}\). These give the same parity tests. Use the actual \(\Pi\le U^{3.72}\) and independent raw, conditional within-support trim, local path and S completion bounds of the calling proof; no local floor is asserted here. \(\square\)
\subsection{One Incoming Equation at Height Eighteen}\label{src:Height-18}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-18.md}\par\smallskip\noindent\emph{One incoming equation at height eighteen}\par\smallskip
This is a conditional amendment of \hyperref[src:Height-19]{Height-19} (H19), with the same actual signed witnesses and endgame conditions. Write \FitDisplay{U=10^{224},\quad U^{18}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-5.95}N/v.} Keep H19's \(w=3.55,\eta,\zeta,K,B,X,Y\), all its stocks, \(\nu,d,Q=U^{-2.375}\), and the same relative graph and actual coverage requirements. In P take pin surplus \(U^{-3.70}\). The true new surplus and its errors fit the same slot margin, and \(20U^{-3.70}<\min(a/1000,U^{-3.40}/8)\). Require the following actual exposure inputs, with signs, ordering, mask eligibility, optional slots and companions as in H19: \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{9.519}v,\qquad
 (V_b,V,R_h)\le (U^{6.20},U^{9.80},U^{9.80})N^{.0022},\\
 W/N,C_*/N\le U^{-4.35},\qquad
 \text{integrated geometric deficit}\le U^{-3.50},\\
 \omega_g\le U^{-6.80},\qquad
 (\rho_0,\rho_D,\rho_E)\le(U^{-3.83},U^{-3.71},U^{-3.27}).
\end{gathered}} Use (T2) at \(U^{-3.67}\), the old preliminary/final errors at \(U^{-5.74},U^{-4.18}\), unweighted sparse \(10U^{-8}\), and the message errors of §2 below. The actual stock counts satisfy \FitDisplay{K/T,B_0/N<U^{-8.45}, \quad 3(T/N)V(V+R_h)/N<U^{-4.24},
 \qquad 3T|F_{\rm exc}|/N<U^{-5.35}.} Also \(e^2T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K)\); the same sorted and crop-spoil comparisons hold.

\subsubsection*{1. Small center sets and unweighted links}

Keep H19 §1 including (1) and (2). To apply the adaptive estimates there replace the exceptional-center threshold of \hyperref[src:Matched-spokes]{Matched-spokes} (MS) §2 by \(m_0=\lceil10^5Y\rceil\). Indeed for a fixed set of \(m_0\) centers and a fixed set of at most \(10\zeta N\) sites, a violation would require \(50\zeta Nm_0/Y\) distinct unordered successes of mean sum at most \(10\zeta Nm_0/Y\). Its probability is at most \((\mathrm e/5)^{50\zeta Nm_0/Y}\). This beats the entropy \(36000\zeta N+m_0v<36001\zeta N\), using the actual set size, not \(4^N\). Thus the same prespecified singleton test pays \(m_0\omega_g<10^{-500}\zeta\) before weighting. Also \(12B_0XY^2<10^{-10}X\zeta p_-^2N\) and \(N/(4Y^4)>N^{.89}\). These are simultaneous tests before the choices; the predictable restrictions and the two capture scales of MS and \hyperref[src:Weighted-spokes]{Weighted-spokes} are unchanged.

For grouped deviations use \hyperref[src:Two-tolerance-stops]{Two-tolerance-stops} §2 with the actual evaluated coefficients normalized by \(U^{1.7}\) instead of \(U^{2.5}\). Indeed the predecessor summand has at most the evaluated shadow, optional slot and two evaluated direct tags; in a one-site or internal summand even two densities, two slots and both normal edge tags together with one secondary fit: \FitDisplay{10^3\max(2X^2Y^2,2YX^6,X^2)<U^{1.7}.} A further incoming direct belongs to the subsequent conditional comparison, not to the actual summand being centered. As in H19 the exterior multiplier is at most \(U^2\). Use \(U^4\omega_g\) for the full restored grouped error. For the unweighted link precursor of \hyperref[src:Unweighted-links]{Unweighted-links} §5 the outside cost is at most \(2X\) on a specified host, or the evaluated multiplier itself at most \(2XY^2\) with the direct factors inside the test. Thus \(U^3\omega_g\) suffices there. Keep the prespecified singleton and ball charges unscaled.

In the latter precursor only, the one-direct error from a free pin can be charged at \(60\rho_D\), rather than \(2X\rho_D\). There is no second direct at this off-hull predecessor, and the extra normal slot is absent. The outside factor at fixed \(y\) is \(O_0(y)U_i(y)\le2U_i(y)\); use the uncut \(10N\) structural mass per guest and the prelisted \(\sum_i U_i(y)\le3N\) before any nonnegative omissions. The unmodified injection error still has its own \(\rho_0\) charge. Thus on the same two meeting and meeting-child precursor arrays as H19, \FitDisplay{4\cdot10^{12}\left(U^3\omega_g+\rho_0+60\rho_D+
 U^{-4.18}+U^{-3.67}+U^{-5.40}\right)<\eta/100 .} In \hyperref[src:Late-secondary]{Late-secondary} (LS) use centered \(U^{-5.40}N\), with the actual \(Y\) ceiling. The LS and grouped exponents exceed \(N^{.01}\) by \FitDisplay{10.80+2(.47)+12(.188)+3.56+6/224<.99(18),\qquad
 13.60+5/224<.99(18).} The meeting loss \(10^3YX^6K/T<U^{-6.84}\) is a separate final additive charge.

\subsubsection*{2. The single pin entrance}

Use \hyperref[src:Tree-messages]{Tree-messages} §2 as in \hyperref[src:Secondary-messages]{Secondary-messages} §1, with one change of accuracy. Require the sum of local errors for the equations other than the first ordinary position attached to a free pin to be \(\le\Delta_0=U^{-3.94}\) on the scaled tests, both for the empty prescription and for the one- and adjacent-two-position tests. The possible single such entrance may have error \(\Delta_p=U^{-3.42}\). Keep all continuation-one point bounds. The usual telescoping proof charges \(8X^6\Delta_0\) as before. For the entrance use the following finer accounting.

\begin{itemize}
\tightlist
\item
  A prescribed first position contributes no summed entrance equation in the numerator. Charge its normalization error by \(8\Delta_p\) times the positive unnormalized comparison, not by the maximum joint entry. This comparison before normalization is bounded by the same positive upper proof: the ideal term and other errors on each normal pressure sum are below two per order, and one-site guest bounds are at most \(10X\) with the slot restored. Equivalently apply the uniform reciprocal correction after summing the upper estimates. This is only a magnitude estimate, including for the lower tests. Any full edge at a secondary attachment has its separate actual link capacity.
\item
  When the entrance is variable, the fixed primary edge tag is absent: it is inside the entrance average. In a one-site comparison there is at most one specified ideal density and one specified slot besides a possible secondary. In a two-site internal comparison the remaining factors besides the secondary cost at most \(X^3G_i(y)G_i(z)\): the two specified densities and the common tested edge, with the two slots displayed separately. The optional fixed secondary at a special position is charged by (S2) of Secondary-messages, first per guest and each fixed endpoint, using ordinary incidence weights for the oriented pairs. This is needed only where its normal slot is nonzero. The per-guest coefficient is at most \(210N\) counting both possible endpoints. For a permitted pair sum the two \emph{frozen} slot factors using \(\sum_iG_i(y)G_i(z)\le3N\); no adaptive selection is claimed. Hence \(10^4 X^3\Delta_p\) inside the common replication allowance covers these errors, including the reciprocal correction. These are full marginal errors, not errors on a conditional mean to which a further direct predecessor is attached.
\end{itemize}

All actual structural corrections from H19 remain in force. The supplementary old bracket of \hyperref[src:Height-20]{Height-20} is below \(U^{-2.72}\), even with \FitDisplay{10^8X^6(U^{-5.74}+10U^{-4.35}+2U^{-4.24}+U^{-5.35})
 +10^7UX^3(U^{-5.74}+10U^{-4.35})+10^3U^{-5.40}.} The restored pin term \(2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-2.70}\). Thus one may use \FitDisplay{L\le U^4\omega_g+U^{-2.70}+U^{-3.67}+U^{-4.18}
       +U^{-5.40}+U^{-6.84}+U^{-2.72}
       +8X^6\Delta_0+10^4X^3\Delta_p<U^{-2.68}.} Keep \hyperref[src:Height-22]{Height-22} (H22) §2's compensated basic and full nonnegative pressure tests with \(\omega_b=U^{-2.90}, h_*=2.66\). The two exponent gaps are \(5.95-5.80=.15\) and \(5.95-5.32-.564=.066\), both sufficient with the same constants. In particular \FitDisplay{4\cdot10^{12}(U^{.61}\omega_b+L)<U^{-2.22},\qquad
 4\cdot10^{12}(U^{-2.66}+\omega_b+L)<U^{-2.60}<a/1000.} H19 (2) and the separate initial \(X(a+2/N)\) still give the uniform allowance \(U^{-2.375}\), while \(2U^{-3.50}+10^5X^3 V/N<U^{-3.40}\) gives the integrated allowance in H22 (1) for each row and column.

\subsubsection*{3. Actual graph, repairs and entry}

Use the exceptional graph of H19 §3, with \(|Z|\le2U^{.2}q_0^2|F_{\rm exc}|\) and \(|F_{\rm exc}|\le U^{.60}\). Then \(100(V+C_*+W+V_b q_0+|Z|+1)<U^{-3.40}N/16\), and \(200U^4V/N<a/2\). This and the separate unused-winner bound above give exactly the same independent augmentation and one- and two-vacancy comparisons. For the witnessed repair tests take \(|Q_1(t)|\le U^{-4.30}N\), so \(400XY|Q_1(t)|/N<10^{-800}\). The two RC exponents exceed \(N^{.59}\) since \FitDisplay{.41(18)>2.61+3.559+.188+2(.47),\qquad .41(18)>2.58+3.56 .} The witness supports \(p^hN/Y^3\) exceed \(N^{.8}\) for \(h\le3\). Use \hyperref[src:Companion-spending]{Companion-spending} at the new \(x=5.95\): the proof uses the same \(B<U^{3.80}\), clock, exposures, link counts and initial charges, so is unchanged. The accepted companion and unfiltered bounds remain \(10^{-700}N,10^{-610}N\), and the actual filtered repair term is at most \(48p^hXY\zeta N<10^{-725}N\). Apart from the secondary costs, earlier physical deletions are at most \(10U^{-8}N+3\zeta N\). This proves H19's actual upper and all the companion losses with its same \(L_h\).

At a designated endpoint in the marked tests the last ideal transition is exactly uniform. In the one-site telescoping use scaling \(N\), not \(N/X\), and restore only the normal slot: there is neither a specified second label nor a specified secondary there. Thus the fractional row and column errors as in MS §4 are bounded by \FitDisplay{10^4(16X(\Delta_p+\Delta_0)+10XU^{-3.67}+U^{-3.60})
      <10^{-710}.} Here the last term covers preliminary raw and grouped mark averages and the winner error; the supports use the same mate-zero or collapsed raw factors. Keep the separate signed \(J_1\) and actual repair bounds, and the larger-group comparison for \(J_0,J_2\) as before.

For parity the provisional change probability \(2U^{-5.74}\) gives \(H<U^{-5.40}N\) by the same stopped chord. Use \(P_0,P_1\le U^{6.17}v,\ E\le V,\ R_q\le8V\). Then \(P_0E/N\le U^{15.97}N^{-.9967}<U^{-1.96}\), \((.5-.001)18>6.17+1+3/224\) and \(10^4(R_q+2)/\delta_-<N^{.6}\), sufficient for (DE). Use \hyperref[src:Path-4032]{Path-4032} with \(\Pi\le U^{4.22}\) and \(m=N-1\ge10^{4032}\). Its independent raw allowance \(10^{-1570}N>10^6N^{.6}\) has squared exponent after division by \(100N\) above \(10^{890}\); it is not used instead of the separate conditional within-support trim allowance. All actual quota, parity-intersection, matching and completion hypotheses of that note remain required. \(\square\)
\subsection{Absorb the Incoming Transition at Height Nineteen}\label{src:Height-19}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-19.md}\par\smallskip\noindent\emph{Absorb the incoming transition at height nineteen}\par\smallskip
This replaces the structural ceilings in \hyperref[src:Height-22]{Height-22} (H22), retaining its signed, two-hole and real-occupation proof. It is conditional on the actual matching and on the exposure estimates below. Use \FitDisplay{U=10^{224},\quad U^{19}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-6}N/v,\qquad
 w=3.55,\quad\eta=U^{-w},\quad e=\eta/1000,\quad
 \zeta=10^4\eta=10^{-791.20}.} Use \(K=\lceil100/\eta\rceil<U^{3.559}\), \(B=2K+2<U^{3.561}\). Keep \(X=8.5\cdot10^{41}\), \(Y=10^{105}\) on both branches, \(a=3\cdot10^{-576}\) on P, all other H22 stocks, and the actual costs of \hyperref[src:Height-20]{Height-20} except as changed here. The new pin surplus \(U^{-4}\) costs even after doubling less than \(a/1000\); it fits the same protection, nominal price and unused-winner comparison.

\subsubsection*{1. Structural improvement on P}

The upper computation used to allow \(400X^6\zeta\) for an entire class of special internal edges. The following uses \hyperref[src:Late-secondary]{Late-secondary} (LS) on those edges and the actual oriented kernel in the adaptive \textbf{lower} losses. It does not reduce the tolerance charged to an individual evaluated marginal or infer a sign from an upper bound.

Write \(S>\theta=10^{-39}\) for the nonpin fraction. For a nonexceptional guest, a new primary has ideal density \(O_0(u)\), and given this primary the first ordinary child has transition density \(F(y\mid u)=J'_0(u,y)/O_0(u)\). It cannot be a designated endpoint. Write \(E(u,y)\) for the normalized ordinary edge tag (zero on a forbidden edge). Then \FitDisplay{O_0(u)F(y\mid u)E(u,y)\le 20/S .\quad\text{(1)}} Indeed \(J'_0\) is nonnegative, its symmetrization is \(J^*+D_{\rm tilt}\), and \(J^*=r/S\ge.49\). The bounds on the tilt in \hyperref[src:Paired-bulk]{Paired-bulk} §1 give \(J'_0\le 4J^*\); the normal denominator \(r-p+a\) is at least \(r/2\). This argument applies only to allowed positive terms. An exceptional \textbf{guest} can be left out of each lower comparison at its sparse ideal cost as in H22 §3: at most \(2U^{.2}q_0 |F_{\rm exc}|<V\) guests, each with at most \(N\) edges and scaled joint entries bounded even by \(U^2\). A meeting \textbf{primary} is a different exception, handled below. No exceptional-source signed entry is being divided by a formal marginal in (1).

Use the two-slot test of \hyperref[src:Further-spokes]{Further-spokes} §1, \(\sum_iG_i(y)G_i(z)\le3N\), and the weighted tests in \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS) §§2--3, only on their admissible distinct nonmate labels. Use preliminary upper masks before nonnegative deletions for these majorants. The adaptive all-set and small-set tests of WS §2 still apply: \FitDisplay{\lceil Y/\zeta\rceil\omega_g<10^{-70}\zeta,\quad
 12B_0XY^2<10^{-10}X\zeta p_-^2 N,\quad
 N/(4Y^4)>N^{.9},\quad 10\log(\mathrm e/(10\zeta))<36000.} Use the same single-shadow weighted capture, not an adaptive capture assertion for a product of two frozen slots.

\textbf{Signed primary edges.} In the lower calculation of WS §3, apply (1) \emph{inside the conditional mean} at a new primary, including in its predictable loss at the tested image. The slot \(G_i(z)\) is still fixed and costs at most \(X\). For the direct collision and small-set term use the WS capture \(10^7 X\zeta N^2\) including the shadow. The other factors besides this capture cost at most \(20XY/S\): the one earlier direct factor, (1), and the extra slot. Earlier new occupation at \(y\) costs at most \(2\zeta N\) guests; here include both slot maxima, giving at most \(40X^2Y\zeta/S\) per direction. The separate distance and geometric restrictions keep their previous signed charges. In the preceding-anchor replacement of \hyperref[src:Matched-spokes]{Matched-spokes} §3 retain its \(5000 X^2Y\zeta\) numerator correction. The remaining \(O_0\), transition and normal physical factor now have combined cost \(20/S\); sum the two frozen slots against the per-guest \(m_a\) bound as in WS. This costs at most \(3\cdot10^5 X^2Y\zeta/S\) per order. These estimates are on the same nonnegative predictable majorants as in WS; they do not alter the stopped hit bound on a realized image. Omit the same bridge, meeting and two-direct-meeting-child primary classes on the lower side, at their old ideal costs.

\textbf{Signed internal edges.} First use LS on \emph{all} prescribed internal edges at a special position, in both orientations with the same actual signed restrictions and through the same stops as H22. At an earlier nonmeeting primary the ordinary lost numerator has at most \(6\zeta N\) terms, each carrying at most \(XY\) in shadow and direct factors. Keep the two normal slots outside the primary integration. An internal edge can have at most one first position. If it has one, that is its earlier vertex in the rooted order; (1) handles its transition from the primary and the primary edge tag, leaving a transition and the common tested edge. Otherwise there is no primary edge tag and one can simply bound both conditional densities by \(10/S\), the tested edge by \(3/S\) and \(O_0\) by two. Thus in either case \(10^3/S^3\) suffices besides the two slots, shadow and direct. With \(\sum_i l_iG_i(y)G_i(z)\le2SN^2\) as in WS, the lost numerator costs at most \(2\cdot10^4 XY\zeta/S^2\) per order. A denominator correction at a nonmeeting primary has size at most \(20XY\zeta\); one may charge it multiplicatively on the positive majorant as in WS §4. The two-sided signed restrictions, including a missing pin role, still have their own scalar and integrated costs. In particular, the physical test is not performed at vetoed addresses.

\textbf{Upper and aggregate costs.} LS §4 replaces the late factor before the earlier-primary calculation, including in the upper comparison. For the exceptional-primary part after that replacement use its deterministic internal mass \(\le6\eta N\) per guest, and leave the last two slots outside. Even without (1), each remaining prescribed joint term costs at most \(2X^4\) besides those slots (two transitions, the primary and tested edge). Thus the upper cost is at most \(36X^4\eta\) per order, by the unweighted two-slot test. This does not use any small incidence bound at special positions. The nonexceptional positive total before paying LS errors is bounded as in WS §4 by the ideal main term and its multiplicative, sparse and scalar costs, hence below two per order; the LS multiplicative error is consequently at most \(80XY\zeta\) for the two orders. The separate meeting-secondary term retains H22's \(10^3YX^6K/T\). The other primary, slot and degree estimates of WS §§3--4 are unchanged: \(200X^4\zeta\) on special first positions, the actual link and meeting bounds on exceptional attachments without secondary, the multiplicative \(20XY\zeta\) normalizer comparison, and the signed incidence costs \(10^9XY\zeta\), \(3\cdot10^4 X^2Y\zeta\) and \(4\cdot10^4 XY\zeta/S\) before bounded replication. LS's one-site and column costs are at most \(400X^2Y\zeta\). The separate secondary capacity \(4\zeta YX^3\ll1\) is not a normal pressure loss.

Since \(1/S\le X\), these comparisons including both orders fit the following deliberately larger budgets: \FitDisplay{\begin{array}{ll}
 \text{P upper and aggregate}&10^{13}X^2Y\zeta<10^{-589},\\
 \text{P lower}&10^{13}X^3Y\zeta<10^{-547},\\
 \text{S unchanged}&2\cdot10^{14}X^2Y^3\zeta<10^{-378}.
 \end{array}\quad\text{(2)}} Here \(X^4<X^2Y\), and \(2X^5<Y^2\) as before. The lower estimate is for structural losses, not the initial raw slack \(Xa\) or the integrated deficit.

\subsubsection*{2. Counts and stopped tolerances}

Require the actual signed exposure and ranges at \FitDisplay{\begin{gathered}
 q_0=3U^6v,\quad B_0,D\le U^{9.569}v,\quad
 (V_b,V,R_h)\le(U^{6.25},U^{9.82},U^{9.80})N^{.002},\\
 W/N\le U^{-5.0},\quad C_*/N\le U^{-4.96},\quad
 \text{integrated geometric deficit}\le U^{-3.62},\\
 \omega_g=U^{-7.86},\quad \tau_{\rm main}=U^{-8.93},\quad
 (\rho_0,\rho_D,\rho_E)\le(U^{-4.14},U^{-3.89},U^{-3.45}),
 \quad\text{restored pin bracket}\le U^{-2.87}.
 \end{gathered}} Keep the same role, two-sign, lower-order and optional-slot tests as H22. Take (T2) at \(U^{-4.35}\), old preliminary and final at \(U^{-6.65},U^{-4.90}\), and the same prespecified-ball comparisons. The power bounds give \(K/T,B_0/N<U^{-9.41},\ e^2T>8K,\ N>100(q_0+1)K^2\), \(B_0<N/(10K)\) and the same two Direct-stock spoil bounds. Also \(3(T/N)V(V+R_h)/N<U^{-5.20}\) and \(3T|F_{\rm exc}|/N<U^{-5.40}\). Keep the two small meeting arrays for the unweighted link precursor with the \(U^4\) multiplier in \hyperref[src:Unweighted-links]{Unweighted-links} §5; even \FitDisplay{4\cdot10^{12}\left(U^4\omega_g+\rho_0+2X\rho_D+
 U^{-4.90}+U^{-4.35}+U^{-5.95}\right)<\eta/100.} Use centered \(U^{-5.95}N\) in LS. The LS and grouped exponents exceed \(N^{.01}\) since \FitDisplay{11.90+2(.47)+12(.188)+3.56+6/224,\qquad
   15.72+5/224<.99(19).} Charge \(10^3 YX^6 K/T<U^{-7.80}\) as a final additive term, not as part of an unscaled singleton test.

For all other grouped tests retain the normalization \(U^{2.5}\) of \hyperref[src:Two-tolerance-stops]{Two-tolerance-stops} §2, but use the actual exterior costs of \hyperref[src:Restored-factors]{Restored-factors} §2.1--2.2. The full counted exterior there is at most \FitDisplay{\max(2YX^6,2X^5Y^2,3X^4Y)<U^2.} Indeed there are at most two direct tags in the predecessor expression, each with actual cost \(Y\); the further direct on evaluating that predecessor's conditional mean is inside the public comparison. The \(X^5\) already counts the shadow, optional slot and three supplemental factors. A fixed joint marginal with earlier and later tags has at most one secondary. This also bounds the actual near-predecessor loss; a raw sign or a future restriction gives no further reciprocal. Prespecified-set masses use their own unscaled comparisons. The multiplier \(U^5\) therefore suffices on \(\omega_g\), leaving all pin, basic and late-secondary contributions separate.

Keep H22's basic \(400N\) and restored \(10N\) stops, and the single-guest and grouped distinction, with \(\omega_b=U^{-2.90}, h_*=2.66\). The supplementary bracket of H20 remains \(<U^{-3.25}\) with the displayed changes (use \(10U^{-4.96}\) for the larger-relation fraction). Thus \FitDisplay{L\le U^5\omega_g+U^{-2.87}+U^{-4.35}+U^{-4.90}
       +8\bar K X^6 U^{-8.93}+U^{-3.25}
       +U^{-5.95}+U^{-7.80}<U^{-2.79}.} Here \(\bar K=\lceil100U^5\rceil\) is only a numerical allowance. Consequently the H22 §2 budgets \(U^{-2.22},U^{-2.60}\) still hold. Together with (2) and the true \(Xa\) this proves H22 (1) on the retained pairs with the \textbf{same} uniform \(U^{-2.375}\) and integrated \(U^{-3.40}N\) allowances: \FitDisplay{X(a+2/N)+10(U^{-2.60}+10^{-547})+N^{-300}<U^{-2.375},
 \qquad 2U^{-3.62}+10^5X^3V/N<U^{-3.40}.}

\subsubsection*{3. Actual upper graph and witnessed transfers}

Use H22's exceptional graph and independent augmentation. For its exceptional square use the actual \(\lvert Z\rvert\le 2U^{.2}q_0^2|F_{\rm exc}|\) with \(|F_{\rm exc}|\le U^{.60}\), rather than \(Vq_0\). Thus \(100(V+C_*+W+V_b q_0+|Z|+1)<U^{-3.40}N/16\); the unused winners add at most \(20U^{-4}N\), and \(200U^4V/N<a/2\). This gives the same coupled \(Q^+\) and Pair-vacancies upper comparisons under the actual entered matching and deletion hypotheses of H22.

Keep all \hyperref[src:Witnessed-repairs]{Witnessed-repairs} (WR) pretests, translated missed tests, genuine earlier-label rules and compensators at \(\nu=U^{-2.61}, d=2.58\). For the larger relation use \(|Q_1(t)|/N\le U^{-4.95}\); hence \(400XY|Q_1(t)|/N<10^{-950}\), sufficient in (3). The two RC exponents remain above \(N^{.6}\), by \(.4(19)>2.61+3.559+.188+2(.47)\) and \(.4(19)>2.58+3.56\). Use \hyperref[src:Companion-spending]{Companion-spending} with the \textbf{actual} secondary subcolor and its predeclared companions. The accepted count at a receiving host is at most \(10^{-700}N\) with a companion, \(10^{-610}N\) without. For the first bullet of WR §2 with an earlier secondary anchor, include the companion requirement in the possible labels of that anchor, using (2) of WR on the actual raw backup subcolor. This gives \(48p^hXY\zeta N<10^{-725}N\) instead of the unfiltered \(12XY\zeta N\). Use WR's \(L_1,L_2,L_3\) from H20 (\(10^{-610},10^{-655},10^{-688}\) times \(N\)). All other comparisons hold directly, in particular \(3(h+1)\zeta N<L_h/100\). The earlier physical deletions apart from these secondary costs are at most \(10U^{-9}N+3\zeta N\), counting the anchor orientation. The overall actual raw upper remains \(2.5\cdot10^{-578}N\), and the companion losses satisfy RPE at every order.

For the marked tests use the H20 calculation with \FitDisplay{10^4(16\bar K X^2 U^{-8.93}+10XU^{-4.10}+U^{-4})
                      <10^{-780}.} Use the separate signed \(J_1\) support and genuine repair estimates as before. On parity, use the old provisional correction probability at most \(2U^{-6.65}\) so that \(H<U^{-6}N\) by the same stopped chord. Then \(P_0,P_1\le U^{6.22}v\), \(E\le V,\ R_q\le8V\), \(P_0 E/N\le U^{16.04} N^{-.997}<U^{-2.90}\); the other (DE) inequalities follow from \((.5-.001)19>6.22+1+3/224\) and \(10^4(R_q+2)/\delta_-<N^{.58}\). For independent A deviations take \(10^{-1750}N\): it exceeds \(10^6 N^{.58}\), lies below \(a\Gamma 10^{-790} N/(10^{12}9^4)\), and its squared exponent after division by \(100N\) exceeds \(10^{750}\). Use the actual \(.58\) bound for delayed corrections, not a requirement that \(N^{.6}\) fit this deviation. The larger deterministic changes are paid separately as in \hyperref[src:Actual-reserve-menu-4256]{Actual-reserve-menu-4256}, which applies at \(m=N-1\ge10^{4256}\) with the actual \(\Pi\le U^{4.72}\) and the same thicker stock. \(\square\)
\subsection{Two-hole Transfer at Height 20}\label{src:Height-20}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-20.md}\par\smallskip\noindent\emph{Two-hole transfer at height 20}\par\smallskip
Use \hyperref[src:Height-22]{Height-22} (H22), including its \textbf{signed} lower calculation, \hyperref[src:Witnessed-repairs]{Witnessed-repairs} (WR) and \hyperref[src:Relative-paired-entry]{Relative-paired-entry} (RPE). Keep their actual requirements on the ordinary law, earlier incidences, link/bridge, prelisting, coupled mask, disjointness, paired exposure and supported repair tests, changed only as specified here. The conditional matching input is row A of \hyperref[src:Matching-twenty]{Matching-twenty}. This note does not provide the exposure, entered-round high/low hierarchy or either terminal completion.

Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{20}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-6}N/v,\quad w=3.77,\\
 \eta=U^{-w},\quad e=\eta/1000,\quad \zeta=10^4\eta=10^{-840.48},
 \quad K=\lceil100/\eta\rceil<U^{3.779},\
 B=2K+2<U^{3.781}.
 \end{gathered}} Keep \(X=8.5\cdot10^{41},Y=10^{105}\), the actual \(1/Y\) physical auxiliary offers, RPE's \(a=3\cdot10^{-576}\), and the other H22 stock, clock and scaled quantities including \(\nu=U^{-2.61}\), \(d=2.58\), and \(\bar K=\lceil100U^5\rceil\) for numerical allowances only. Take the pin surplus \(U^{-4.30}\), with the same actual winning and conditioning guarantees. It is below \(10^{-963}\), so the changed inflation still obeys both slot and physical probability margins (in particular \(2U^{-4.30}<a/1000\)); in P use it also for the unused retained-winner bound of H22 §4. No other guest or physical probability changes.

\subsubsection*{1. Required local estimates}

Use the following sufficient upper bounds in H22: \FitDisplay{\begin{gathered}
 q_0=3U^6v,\quad B_0,D\le U^{9.79}v,\qquad
 (V_b,V,R_h)\le(U^{6.25},U^{10.20},U^{10.16})N^{.002},\\
 |F|\le U^{.60},\quad
 W/N\le U^{-5.20},\quad C_*/N\le U^{-5.16},\quad
 \text{integrated geometric row deficit}\le U^{-3.50},\\
 \omega_g=U^{-8.43},\quad \text{unweighted precursor}\le U^4\omega_g,
 \qquad \tau_{\rm main}=U^{-9.27},\\
 (\rho_0,\rho_D,\rho_E)\le(U^{-4.55},U^{-4.14},U^{-3.84}),
 \qquad \text{restored pin bracket}\le U^{-3.25}.
 \end{gathered}} For example \(2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-3.25}\). Use the same actual two-sided lists and weighted fixed-ball tolerance, unweighted sparse costs \(\le10U^{-9.60}\), (T2) at \(U^{-4.10}\), old preliminary and final at \(U^{-7.65}\), \(U^{-4.20}\), respectively, with the genuine optional-slot, suppression, first-position and ordered probes. The unweighted multiplier requires the comparison of \hyperref[src:Unweighted-links]{Unweighted-links} §5; the remaining tests still allow \(U^{5.5}\).

We have \(e^2T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K)\), \(K/T,B_0/N<U^{-10.18}\). The two Direct-stock spoil bounds of Height-24 still hold. All H22 §1 adaptive inequalities persist; in particular \(\lceil Y/\zeta\rceil\omega_g<10^{-100}\zeta\). The three structural costs now satisfy \FitDisplay{2\cdot10^8 X^6\zeta<3\cdot10^{-581}<a/1000,\qquad
 2\cdot10^{14}X^2Y^3\zeta<10^{-427},\qquad
 2\cdot10^{10}X^4Y\zeta<4\cdot10^{-558}.} The lower bound uses the \textbf{actual} \(Y\), not the upper consolidation envelope.

\subsubsection*{2. Signed pressure}

Keep both small meeting arrays and the two separate basic/full stops of H22 §2. The link expression after multiplication by \(4\cdot10^{12}\) is below \(\eta/100\) using \(U^4\omega_g+2X\rho_D+\rho_0+U^{-4.10}
+U^{-4.20}+U^{-6.35}\) in its bracket. Use \(U^{-6.35}N\) for the centered late-secondary tolerance; its exponent and the grouped one exceed \(N^{.01}\), since \FitDisplay{12.70+2(.47)+12(.188)+3.78+6/224,\quad16.86+5/224<.99(20).} The true meeting term \(10^3YX^6K/T<U^{-8.55}\) fits the final scale. Now \FitDisplay{3(T/N)V(V+R_h)/N<U^{-5.50},\qquad
 3T|F|/N<U^{-5.40}.} Use OP's actual integrated treatment in H22 §3 for old-primary occupied slots, as before. The supplementary bracket is bounded by \FitDisplay{10^8X^6(U^{-7.65}+10U^{-5.16}+2U^{-5.50}+U^{-5.40})
 +10^7UX^3(U^{-7.65}+10U^{-5.16})+10^3U^{-6.35}
      <U^{-3.55}.} Consequently H22's \(L\), with the displayed replacements and \(8\bar K X^6 U^{-9.27}\) on main messages, is \(<U^{-2.92}\). The unchanged \(\omega_b=U^{-2.90}, h_*=2.66\) therefore give the same \(U^{-2.22},U^{-2.60}\) conclusions at the two final budgets.

For H22 (1) use \FitDisplay{2U^{-3.50}+10^5X^3 V/N<U^{-3.40},\qquad
 X(a+2/N)+10(U^{-2.60}+4\cdot10^{-558})+N^{-300}
    < U^{-2.375}.} The H22 §4 exceptional graph bound holds, since \(Vq_0/N\le3U^{16.20}N^{-.997}<U^{-3.73}\); include also \(20U^{-4.30}N\) unused winners. The normalization correction \(200U^4 V/N<a/2\) still fits the same \(Q^+\) coupling. Thus the actual Pair-vacancies tests apply with the unchanged single and pair upper bounds; distinct physical tokens are light.

\subsubsection*{3. Relative spending and marks}

Use all WR tests, proofs and stops on this matching. The larger-relation near fraction is now below \(U^{-5.15}\), so \(400XY|Q_1(t)|/N<10^{-1000}\) still fits (3). The initial, translated and weighted missed tests, and the total \(2.2\cdot10^5\nu\) compensator retain their comparisons: \(10^3\nu N^2/(KXY^2)>N^{.6}\), \(U^{-d}N/(2(K+2))>N^{.6}\). In WR (4) keep \(L_1,L_2\) but take \(L_3=10^{-688}N\). This adjustment pays the larger secondary charge in the first bullet: \FitDisplay{12XY\zeta<4\cdot10^{-693}<10^{-690}.} The other bounds are unchanged, including the conflicting case of an earlier secondary at the fixed center itself, since \(3(h+1)\zeta N<L_h/100\). Use \hyperref[src:Thicker-path-4480]{Thicker-path-4480} §2's \(10^{-700}N\) accepted-secondary threshold: \(8X^3\zeta<10^{-713}\). Consequently \FitDisplay{L_h+(10U^{-9}+3\zeta+10^{-700})N<E_{h+1}
 \quad(1\le h\le3).} The total raw cap \(2.5\cdot10^{-578}N\) persists, with \(10^{-700}\) instead of \(10^{-735}\), so the same \(4aN\) order-one comparison applies.

For the designated endpoints the fractional term is at most \FitDisplay{10^4(16\bar K X^2 U^{-9.27}+10X U^{-4.10}+U^{-4})
                    <10^{-865}.} Use H22's signed and repair estimates with this replacement; in particular \(J_1\) still uses the true small-support signed bound and the separate missed-marker receipt. All RPE forecast and trim requirements are unchanged.

For (DE) use the same preliminary and actual parity caps; \(P_0E/N\le U^{16.42}N^{-.997}<U^{-3.51}\) and \((.5-.001)20>6.22+1+3/224\). The other parity inequalities of H22 hold directly. Even retaining \(b_{\rm loc}=10^{-835}\) for the independent errors only, take \(10^{-1778}N\): it exceeds \(10^6N^{.6}\), lies below \(a\Gamma b_{\rm loc}N/(10^{12}9^4)\), and its square divided by \(100N\) exceeds \(10^{920}\). Use the actual \(b_{\rm loc}=10^{-790}\) for the path and paired-sign support as in Thicker-path-4480 §1. This requires \(N-1\ge10^{4480}\); the C and S local requirements are smaller. \(\square\)
\subsection{Reviving the Signed Normal Pressure at the Two-hole Heights}\label{src:Height-22}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-22.md}\par\smallskip\noindent\emph{Reviving the signed normal pressure at the two-hole heights}\par\smallskip
This is a substitution in \hyperref[src:Height-26]{Height-26} (H26), \hyperref[src:Height-27]{Height-27} (H27) and \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN), with extra inputs described below. It transfers the actual pressure and entry arguments. It does \textbf{not} supply the separate geometry, matching hierarchy or path finish. Use the thicker \(J_1\) stock and nominal probabilities of \hyperref[src:Height-23]{Height-23}, except on P use \hyperref[src:Relative-paired-entry]{Relative-paired-entry} (RPE) with \FitDisplay{a=a_A=3\cdot10^{-576},\qquad \Gamma=10^{-343},\quad
 c=\xi_{\rm path}=10^{-1350},\qquad p_-=1.12\cdot10^{-84}.} Use the actual \(p-2a\) raw physical law and actual \(u_i+a\) paired or single raw slot probabilities. The change in \(a\) is below \(10^{-575}\), so all protection margins of H26 §1 persist, including the \(.433\kappa\) comparison, \(1/a<U^4,\ 3/Y<(p-2a)/2\). Unsplit raw masks, extra P3 tests and the free singleton keep their exact law. As in H26 the pin inflation is \(1+U^{-5}\) on both branches. Keep the unchanged S supplies, law and charged tests.

\subsubsection*{1. Required inputs and arithmetic}

Use \FitDisplay{U=10^{224},\quad U^r\le N\le10^{8100},\quad
 v=\log N\le N^{.00090},\quad x=6,\quad T=U^{-6}N/v,\qquad
 X=8.5\cdot10^{41},\quad Y=10^{105}.} Thus the three auxiliary physical offers on both branches are \(1/Y\) and \(2X^5<Y^2\). Put \(\eta=U^{-w}, e=\eta/1000,\zeta=10^4\eta,\ K=\lceil100/\eta\rceil\); keep \(\bar K=\lceil100U^5\rceil\) only for numerical message allowances. Use either of the following geometries, including all actual sign, support, averaging and stopping conditions of \hyperref[src:Signed-probes]{Signed-probes} (SP), with separate proof of the changed powers if using the lower row. \FitDisplay{\begin{array}{c|ccccc}
 r&w&\omega_g&\text{link precursor allowance}&\tau_{\rm main}
       &\text{restored pin bracket}\\\hline
 22&[4,4.12]&U^{-9.45}&U^{5.5-9.72}&U^{-9.80}&U^{-3.72}\\
 21&4&U^{-8.90}&U^{4-8.90}&U^{-9.52}&U^{-3.58}
 \end{array}} In the second row the smaller link multiplier requires a proof on the unweighted link precursor itself; the full slot-weighted tests still use \(U^{5.5}\). Assume \(2X\rho_D+\rho_0<10^{-20}\eta\), \(({\rm T2})\le U^{-5.24}\), preliminary old and final (DS) \(\le U^{-7.65},U^{-5.97}\), respectively, \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0,D\le U^{10.139}v,\qquad
 V_b\le U^{6.25}N^{.0019},\qquad
 V,R_h\le U^{11.04}N^{.0019},\qquad
 W/N,C_*/N<U^{-5.80},\\
 B_0/N,K/T<U^{-10.83},\qquad
 3(T/N)V(V+R_h)/N<U^{-5.80},\quad
 |F|\le U^{.60},\qquad 3T|F|/N<U^{-5.40}.
 \end{gathered}} The reversal condition is separate; the low row uses \(V,R_h\le U^{10.45}N^{.0019}\), not the larger envelope, to prove it. Require the same fixed-ball comparisons, unweighted sparse costs \(\le10U^{-10.50}\), the integrated geometric row loss \(\le U^{-3.65}\) in SP §4, \hyperref[src:Optional-slot]{Optional-slot} §1, and the compatible full backup law. The predeclared occupied-slot, orientation and single-slot tests always refer to the same experiment as the actual eligible proposals. Require genuine matching with the schedule of \hyperref[src:Matching-six]{Matching-six}, including its initial deletion allowance, entered credit, light physical pairs, active and signed estimates, actual proposal bound \(\Pi\le U^{4.8}\), and \(\nu=U^{-2.61}\). Require \hyperref[src:Pair-vacancies]{Pair-vacancies}, \hyperref[src:Rare-physical-spending]{Rare-physical-spending}, \hyperref[src:J1-small-support]{J1-small-support} §1, and all translated atom-token tests of \hyperref[src:Witnessed-repairs]{Witnessed-repairs} (WR). In the low row supply these with the corresponding changed rank and the same actual clocks.

The original-hub and spoil guards follow as in H26: \(e^2T>8K,\ N>100(q_0+1)K^2,\ B_0<N/(10K)\); the exceptional guest count \(200U^{.2}q_0/\kappa^3\) is below \(\lambda_-N/2\), and the old positions, cuts and meetings fit \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply}'s two loss budgets. The new adaptive and structural inequalities are \FitDisplay{\begin{aligned}
 &\lceil Y/\zeta\rceil\omega_g<10^{-40}\zeta,\quad
 12B_0XY^2<10^{-10} X\zeta p_-^2N,\quad N/(4Y^4)>N^{.9},
 \quad20XY^2\zeta<.001,\\
 &2\cdot10^8 X^6\zeta<2\cdot10^{-632},\quad
 2\cdot10^{14}X^2Y^3\zeta<10^{-478},\quad
 2\cdot10^{10}X^4Y\zeta<2\cdot10^{-609}.
 \end{aligned}} Here \(10^{-918.88}\le\zeta\le10^{-892}\). Use actual \(Y\) throughout, except for dominating it by \(X^4\) in the \textbf{upper} P consolidation. In particular the lower term is the direct weighted calculation of \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS) §3, not an estimate with \(X^4\) substituted for its last \(Y\). Indeed its ordinary internal and degree products use the common nonpin mass \(S\ge10^{-39}\), and \(1/S\le X\) suffices at the doubled constants as in Spokes-36 §4. Retain the adaptive-set chord and entropy of WS §2; \(10\log(\mathrm e/(10\zeta))<36000\). No link saturation bound is needed.

\subsubsection*{2. Ordinary estimates through the stopped process}

Keep \hyperref[src:Height-28]{Height-28} §1 for the nonnegative link caps, including H26's two additional small arrays for meetings and children of two-direct meetings, using their \(6eN\) first-child masses. Its displayed \(4\cdot10^{12}\) budget with the link precursor of §1, \(2X\rho_D+\rho_0\), (DS), (T2) and \(U^{-6.7}\) is below \(\eta/100\) in both rows. The exponent gain for the small-charge chord is at least \(\eta N/T\ge U^{1.88}v\). Use the genuine stopped \(2\zeta N\) link cap on \textbf{host images}. Keep the basic \(400N\) tests with \(\omega_b=U^{-2.90}\). The \(10N\) predictable stop of H27 §2 for the full positive amplitude \FitDisplay{g_a=b_aG_i(z)E(y,z),\qquad
       b_a=N\sum_{\text{tested first children }v}\pi_v(z\mid y)} has the same noncircular proof, jump \(10X^3T\) and variance \(10^3X^3TN\). Use it also on the predetermined subclasses in §3 and their earlier measurable restrictions: each compensator is bounded by the corresponding positive upper list, before replacing its fixed-host hits. The contemplated step is included. Center on this \textbf{restored} scale at tolerance \(U^{-2.66}N\); both gains \(6-2(2.90)=.20\) and \(6-2(2.66)-3(.188)=.116\) beat the variance constants and \(1000v\). The individual slot upper test still uses the coarser tolerance, and the degree estimate uses directly grouped incidence, not a sum of coarse individual errors.

In \hyperref[src:Late-secondary]{Late-secondary} (LS) use centered \(U^{-6.7}N\) at the actual \(K,Y\). The grouped and LS exponents exceed \(N^{.01}\), since \FitDisplay{19.44+5/224,\qquad 13.4+2(.47)+12(.188)+4.13+6/224
                       <.99(21).} The meeting term \(10^3YX^6 K/T<U^{-9.20}\) is paid at the final scale. The two temporal old-occupancy charges retain their \(40(V+V_0),400B_0\) compensators; see also §3 for the extra slot when taking lower bounds. The old bracket is at most \FitDisplay{10^8X^6(U^{-7.65}+10U^{-5.80}+2U^{-5.80}+U^{-5.40})
 +10^7UX^3(U^{-7.65}+10U^{-5.80})+10^3U^{-6.7}<U^{-4.15}.} Consequently with \(L\) the sum of \(U^{5.5}\omega_g\), the restored pin bracket, the two (DS),(T2) allowances, \(8\bar KX^6\tau_{\rm main}\), \(U^{-4.15}\) and \(U^{-6.7}\), we have \FitDisplay{L<U^{-3.34},\qquad
 4\cdot10^{12}(U^{.61}\omega_b+L)<U^{-2.22},\qquad
 4\cdot10^{12}(U^{-2.66}+\omega_b+L)<U^{-2.60}<a/1000.} These give the H26 slot/S and physical upper/degree estimates respectively. The structural terms of §1 are paid separately, within the same margins. The actual S repair charges at the rates below and the changed S physical colors remain far inside the same S leaf allowances. In P the general upper does not by itself give RPE.

\subsubsection*{3. The lower physical credit}

Use the \textbf{initial}, unsampled ordinary load on an admissible normal pair \(y,z\), including both orders. We show that, outside the small set of §4, its deficit is at most \FitDisplay{U^{-2.375}+d_{yz},\qquad
       d_{yz}\ge0,\qquad \sum_z d_{yz}\le U^{-3.40}N.\quad\text{(1)}} In particular the lower bound is on a physical token and not the average of its row. Use RN §2 in its row-error form, with SP §4 and both signs of WS §3 as follows.

\begin{itemize}
\tightlist
\item
  For oriented internal edges do \textbf{not} discard positions meeting a secondary attachment at a supposed small total incidence. Use LS first, on each prescribed orientation, with its actual predictable first-label terms. The meeting secondary, later-distance and normalization errors are exactly those of LS §§2--4 with §2's rates. In particular count forbidden later images on the actual later trial, not as predictable coefficients at the primary. After that replacement retain the corresponding ordinary incidences in the earlier-primary average, including the full old-primary integration of \hyperref[src:Old-primary]{Old-primary} (OP) §2. The signed omission of a primary's earlier direct predecessor near either label uses the predeclared fixed-neighborhood majorant before the tested primary draw. These grouped arrays have at most \(10N\) mass per guest per split; the contribution on the normalized two-position scale is bounded by \(2YX^6\) per unit. The same outside tags and paired masks are averaged only at distinct nonmate labels. This is the internal comparison of RN, with exceptional-primary status referring to meetings, \textbf{not} all old nonhubs. The ideal loss for exceptional guests is bounded by the actual \(O(V)\) guest count and \(O(X^2/N^2)\) per ordered edge, hence covered by §2.
\item
  For an attachment with primary at \(y\) keep the actual \(G_i(z)\) in the fixed-host comparison. Omit every bridge \textbf{only for this primary-edge lower contribution}: at most \(4\eta N^2\) primary edges at ideal pair cost \(\le X^2/N^2\) before the physical reciprocal. Omit also the meetings and children of two-direct meetings at their ideal costs from H26. This makes every remaining predecessor comparison two-sided, using at most two direct factors; it does not reverse a three-direct upper bound. For a free-pin primary keep the optional slot inside the injection test. For a new primary keep it outside its predecessor average, but inside the final two-slot test. If a direct predecessor is near \(z\), remove that predictable part at the sampling of this primary: the coefficient has ceiling \(X^3m_a\), the conditional point bound is \(3XY/N\), and the total affected grouped mass is at most \(\omega_g N^2\). This is covered by the grouped allowance. Restore the signed used-edge and prior-occupancy losses by the weighted adaptive-set estimate of WS §§2--3; use its \(U_i(y)G_i(z)\) average on the deterministic weights, not on a realized adaptive sublist. This gives the lower structural term in §1.
\item
  For old primaries use OP §3, including the single tested preliminary slot. Occupation of \(y\) or a forbidden guest at the hit costs the actual prior guest count; a prohibited skeleton edge or opposite-boundary comparison uses \(3(T/N)V(V+R_h)/N\), not a guest's whole mass per incident attempt. Center the signed hit with the full \(g_a\) as in §2. Pay actual occupied-slot erasures at \(z\) in the \textbf{integrated} version of OP §3: sum over \(z\) using the at most \(10V\) lost slots per guest with at most \(100N\) actual basic hits at \(y\), or over \(y\) using \(10V\) guests with at most \(10N\) weight each. This costs \(\le10^4 X^3 V/N\) after normalizing the row. Thus no unweighted centered error \(\omega_b\) is followed by three crude suprema. The same convention pays a later preliminary-to-final erasure in a slot factor by the corresponding row or column estimate; a suppressing mask is not resampled.
\end{itemize}

Use SP's separate geometric row bound for additional erased roles, including the missing pin or slot tests on the larger relation and the intensity discard. In particular do not assert the mixed pin average where that test was suppressed. Take \(d_{yz}\) equal to the nonnegative normalized lost terms in both orientations. With the extra integrated old cost their row sum divided by \(N\) is at most \(2U^{-3.65}+10^5X^3 V/N<U^{-3.40}\). The remaining ideal contribution in (P1) is \((1-1/N)(r(y,z)-p)\) before division by the normal intensity \(r(y,z)-p+a\), up to the separately charged structural and scalar terms. Here \(r(y,z)\) denotes the ideal vacancy, not the height parameter. Its normal inverse is at most \(X\). Allow even \FitDisplay{X(a+2/N)+10\left(U^{-2.60}+2\cdot10^{10}X^4Y\zeta\right)
             +N^{-300}< U^{-2.375}=10^{-532}.} This includes the negligible preliminary deletion in the matching. It proves (1) and uses only actual two-sided test hypotheses; the upper estimates alone would not do so.

\subsubsection*{4. Actual upper graph and product tests}

Revive the coupling of RN §1 on P. Discard as a separate exceptional graph all basic geometric exclusions and later normal erasures, played skeleton pairs, pairs sharing a guest's hub labels, and \(Z\times Z\), where \(Z\) is the union of the hub images of exceptional guests. The relevant bound per host for the cohub pairs is \(V_b q_0\): first choose a hub occurrence at that host, then another hub of its guest. The bound on \(|Z|\) is \(V q_0\) by the actual exceptional guest cap (indeed \(2U^{.2}q_0|F|\) guests suffice). Do \textbf{not} use the square of the maximum old-site count. With the public and erased-role incidence bounds the total exceptional degree is bounded by \FitDisplay{100(V+W+C_*+V_b q_0+Vq_0+1)<U^{-3.40}N/16 .} For the potentially largest term even the common envelope gives \(Vq_0/N\le3U^{17.04}N^{-.9972}\). This discard concerns the upper graph, not a change to hub placements or pin selection.

On every remaining pair each prospective pin from a hub at one end may aim at the other end before raw protection: no cohub obstruction, played hub edge, or exceptional target remains. Guest-to-host prohibitions at this stage are as in RN §1, not the later ordinary first-slot conditions. The full pre-inflation pin loads sum to \((1-1/N)(1-r(y,z))\). In the exceptional convention of Exposure-and-errors §1 at most \(|F|\) exceptional labels are removed on either coordinate of the formal ordinary law. Its total mass changes by at most \(2U^2|F|/N\) and a fixed allowed marginal density by at most \(U^2|F|/N\) before renormalizing, using the full absolute density bound \(U^2\) also on signed entries. After renormalization allow \(100U^4V/N\) in density. The hub weights at each end sum to at most \(N\), so even allowing both ends and the usual rounding, \FitDisplay{v_f\le r(y,z)+1/N+200U^4 V/N<r(y,z)+a} for the preliminary vacancy: inflation only decreases it. The original lower fit for the color draw is unchanged, since \(2U^{-5}\) and the restricted-law errors are far below \(a\). Thus off \(Q\) on a provisionally vacant pair the probability of omitting the normal color is at most \FitDisplay{\frac{v_f-r(y,z)+a}{v_f-p+2a}\le2Xa.} Use the same independent physical-site uniforms with this alternative first. Augment \(Q\) by every uniform at most \(2Xa\), also at sites where the coin was unnecessary. The resulting \(Q^+\) has independent pairs with density between \(p-2a\) and \(p+2Xa<p+10^{-500}\), independent of the raw site masks. This is a coupling with the original conditional color law, not a condition on a later matching.

Count unused retained pin winners by RN §1 at the \textbf{pin} surplus \(U^{-5}\), not the changed atom threshold. The outgoing excess is at most \(2U^{-5}N\). Conditional on the retained lists, for a fixed incoming host at most one entry per hub feeds it and the injections at different hubs are independent. Each such entry is unused with probability at most \(2U^{-5}\), so the chord at \(10U^{-5}N\) and the host union give total incident loss \(<20U^{-5}N\). Adding it to the exceptional graph keeps the degree below \(U^{-3.40}N/8\). Outside that graph every actual leftover edge outside \(Q^+\) must be a hole at a normal token.

Use raw mixed tests on \(Q,Q^+\) as in RPE §1. On either reference side distinct variable indices use distinct raw addresses, after removing indices of fixed names. Split ordinary tests into both sides too; a fixed singleton costs one. Paired raw bits are taken once on each consistent index. The independent deviations \(10^{-1830}N\) used below give the RPE bounds \(E_k\), and \(2(2p)^{k-1}N\) for the pure \(k-1\) companion lists. This is before adaptive deletions.

Now prelist the actual one- and two-hole tests of RPE. Each coordinate of a hole list reads distinct physical tokens; the repeated-address exclusions and distinct sides are exactly those of WR §1. Each list has at most \(N\) candidates, so (1) supplies the deterministic allowance \(2U^{-3.40}N\) on a pair list and no more on a single list. The entered-degree and light-pair conclusions of the matching give the hypotheses of Pair-vacancies including the \(\beta_j/8\) credit change. This gives item 2 of RPE, without independence of holes.

\subsubsection*{5. Physical spending, endpoint tests and sizes}

Use WR with the actual \(\nu,d=2.58\) and both true physical laws. The following relaxations are harmless: use \(|Q_1(x)|\le U^{-5.70}N\) for its larger-relation near term, so \(400XY|Q_1(x)|/N<10^{-1100}\); and \(10U^{-9}N\) instead of \(10U^{-11}N\) for basic physical deletions in its final raw budget, still negligible beside \(L_3\). Retain the RC estimates for the weighted primary test, including the optional slot in its true guest and index, and the actual \(2\zeta N\) link cap. In particular public support and stopped compensators are verified before each later probability comparison. The new-position threshold is \(U^{-d}N\); total new charges are at most twice this, with the anchor contacts counted by the separate missed bound.

For the accepted secondary payment at the ordinary end use Rare-physical-spending. Its initial mean is at most \((2N/Y)(2\zeta N)(2YX^3/N)=8X^3\zeta N<10^{-765}N\) by the actual link and raw degree caps, and its accepted count is at most \(10^{-735}N\). Thus WR §2 gives RPE item 3. The overall raw spending satisfies \FitDisplay{10U^{-9}+3\zeta+10^{-735}+2\nu+2U^{-d}
                     <2.5\cdot10^{-578}<a/100.} The signed degree estimate of §2 and the same raw degree concentration as in Mutable-Q now give \(\Delta(H_A\triangle Q)<4aN\). This estimate is \textbf{not} used as an absolute order-four comparison. The immutable half and real parity witnesses are untouched by repairs.

Retain the marked endpoint calculation of Height-28 §2 with the uniform final transition, paired contradiction and collapsed-index rules. The earlier public pretests use the raw factors before trims. They include every distinct unpaired \(J_1\) pair, also future mates. For a prescribed endpoint only the normal slot remains outside the final ordinary average; neither the physical pair tolerance nor the individual slot tolerance is used. Even with the weaker \(U^{-4}\) additive allowance on the preliminary marked comparison, the fractional error divided by \(N\) is at most \FitDisplay{10^4(16\bar K X^2 U^{-9.52}+10XU^{-5.24}+U^{-4})
                                   <10^{-880}.} Use the direct single-slot tests, including preliminary mask and fixed-ball costs, at this allowance. Initial nonnegative weight deletion costs below \(N^{-300}\) in these units. For \(J_1\), J1-small-support §1 and WR §3 give total error \(<10^{-715}\), within its RPE allowance. For \(J_0,J_2\) actual row and column errors including repairs are bounded by \(10^{-880}+N^{-300}+3\nu+2U^{-d}<10^{-577}\), before the separately allowed \(4a\) change in the row adjacency. Both fit RPE §3 with its stated trim.

For (DE) retain Spokes-36 §3's actual parity comparison, with \(P_0,P_1<U^{6.22}v\), rejection at most \(2U^{-7.65}\), \(H\le U^{-6}N,\ E\le V,\ R_q\le8V\). Then \(P_0 E/N\le U^{17.26}N^{-.9972}<U^{-3.68}\) and \((.5-.0009)21>6.22+1+3/224\). Also \(P_1<cN/v,\ 8U^{9.22}N^{-.9991}<U^{-2}/10^4\) and \(10^4(R_q+2)/\delta_-<N^{.6}\), as required. Use \(10^{-1830}N\) even for the smaller independent deviations: it exceeds \(10^6N^{.6}\), is below \(a\Gamma\cdot10^{-835}N/(10^{12}9^4)\), and has squared exponent after division by \(100N\) greater than \(10^{1040}\). Keep the true proposal cap, separated \(N^{.7}\) costs, actual paired reference signs and all reserved-slot conditions. Thus RPE applies. At the lower height invoke \hyperref[src:Thicker-path-4500]{Thicker-path-4500}'s local support version, not the old \(10^{4900}\) requirement. This proves only the entry and scalar transfer. \(\square\)
\subsection{Height 23: Ordinary Credits and Low Lists at X=7}\label{src:Height-23-low-x7}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-23-low-x7.md}\par\smallskip\noindent\emph{Height 23: ordinary credits and low lists at x=7}\par\smallskip
Use \hyperref[src:Height-24-low-x7]{Height-24-low-x7} (H24) under the same actual conditional matching law, Short-bridges, true incident counts, weighted support and pretests, with the following changed parameters: \FitDisplay{U=10^{224},\quad U^{23}\le N\le10^{8100},\quad v=\log N\le N^{.0008},
 \quad T=U^{-7}N/v,\quad X\le U^{.188},\quad Y=10^{105},
 \quad w=4.28.} In particular \(K=\lceil100U^w\rceil<U^{4.289}\) and \(B=2K+2<U^{4.291}\). The logarithm bound holds at \(10^{5152}\). The point bound \(2YX^{3t}/N^t\), with \(Y\) only if a specified position pays the secondary tag, must hold for the actual support. This note does not supply exposure, a new physical color law, mark transfers, or terminal estimates.

\subsubsection*{1. Pairs and low normalization}

Keep H24's unit and signed schedule and heavy ceiling \(b_H=U^{-6.35}/v\), including its actual local multiplier \(\min(1,m_i(z)/T+U^{-4.8})\). Set \(b_L=U^{-16.25}/v\); the light-to-minimum-local-heavy divisor is \(U^{-5.10}\). In the light pair proof the leading wedge is \(128KYX^9<U^{6.460}\), while the other \(1/N\) costs together are \(<U^{5.90}\). Thus \FitDisplay{U^{6.47}/N+U^{24}/N^2 < b_L/8} using \(v\le8100\log 10\). The actual \(U^{4.70}/N\) designated pair still has its old margin. The same positive heavy and negligible deletion bounds hold: \(8X^3<U^{.65},\ 2U/T\ll U^{-4.8},\ KX^3/T\ll1\).

Use the same ordinary and restricted ceilings and \(\alpha=.327(l-2)\) through length 99 except for the two sparse triangles (\(.21\)), the rare ordinary four-list (\(.54\)), and the restricted five/eight-lists (\(.88,1.90\)). Keep the exact survival normalization and genuine support subset for each test, not a resampled lower-rank law.

\subsubsection*{2. Initial ordinary and restricted counts}

Write \(t\) for the new names, \(i\) for the atom-count scale \(N^i\), \(d=t-i\). In H24's generic formulas use \FitDisplay{U^{16.73+4.860t} v N^{-d+\alpha},\qquad
 U^{4.860t-8.48}N^{-(t-1-\alpha)}} respectively. Indeed \(32Y<U^{.48}\), \(16KX^3<U^{4.860}\) and \(32Y/(U^{4.70}K)<U^{-8.48}\). The same status and orientation choices are included.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\), the sparse numerator is \(2^8U^{17.85}v\) against \(N^{.79}\), using the same fixed-guest internal edge or forced position. The other triple has \(T/N\) and denominator \(N^{.673}\). At \(l=4\), the actual primary incidence without a secondary tag, or \(2KY<T\) for a secondary, gives \(2^{10}U^{10.38}\) against \(N^{.46}\).
\item
  At \(d=2,l\le3\) the generic bound suffices, as it does at \(l=4,i=0\). At \(l=4,i=1\) use H24's extra \(K\) saving (its full three cases, including both distinct attachments in the purely physical case), so \(23(1.346-.0008)>31.31-4.28\). At lengths five and six retain \(4NK\), the fixed two-label attachment, and \(6KT\) as appropriate: \FitDisplay{23(1.019-.0008)>31.31-8.56,\qquad
     23(.692)>31.31-8.56-7+\log_U24 .}
\item
  For \(3\le d\le6,\ i\le1\) at full length \(2d+2\) the two fixed position savings and the extra \(N/T\) for \(i=1\) give \(23(1.038-.0008)>31.31-8.56\) at \(d=3\); slack increases. At \(d=3,l=7,i=1,t=4\) a slot is necessary, fixing the guest. There must also be at least one internal edge, because at most four slots and two attachments occur. Its two ordered positions have at most \(2|A|\) choices in atom \(A\), and the other two at most \(|A|^2\). The sum over this guest is at most \(2\sum_A |A|^3\le2NK^2\), saving two powers of \(K\) relative to \(NK^4\). This pays the ratio via \(23(1.365-.0008)>36.17-8.56\); at \(i=0\) the exact unsaved numerator \(31.31\) fits the same denominator. Through length six the generic bound suffices. At \(d=4,l=9,i=1\) the compulsory slot still saves one \(K\), giving \(23(1.711-.0008)>41.03-4.28\); at \(i=0\) the unsaved numerator is \(36.17\). The remaining \(d=4\) lists with \(l\le8\), and the \(d=5,6\) lists with \(l\le2d+1\), fit generically. For \(d\ge7\) use the \textbf{unrounded} \(23(.346d-.0008)>16.73+4.860(d+1)\). For \(i=2,d\ge2\) use \(d-\alpha\ge.673d+.327\).
\item
  In the restricted family use \(23(.12)>1.24\), \(23(.365)>6.10\), \(23(.711)>10.96\) off the largest lengths for \(t=2,3,4\). At maximum \(t=3,4\) save the two distinct fixed attachments separately from the designation and use \(23(.10)>6.10-8.56,\ 23(.384)>10.96-8.56\). For \(t\ge5\) use \(23(.346t-1)>4.860t-8.48\).
\end{itemize}

These are strict quarter bounds, including the fixed bounded constants. The starting masses are not conditioned on the subsequent first-crossing events.

\subsubsection*{3. Entered comparisons and the high interface}

The rare four-list gains \(.330>.327\) from the sparse triangle, and \(.213>.21\) with at most four completions from a usual triangle. Its outgoing ordinary gap is \(.441\). The restricted incoming gaps are \(.226,.265\); their outgoing gaps are \(.428,.389\). Thus the usual two-piece Bernstein argument gives the minimum exponent \FitDisplay{\min\{N^{.327}U^{-7.460},\ U^{4.48}v,\
                          N^{.21}U^{-3.200}\}} at tolerance \(1/4\) for the low updates, with the sparse term only as needed. Here \(B^2b_L/S_J<U^{-4.547}/v\), and the error divided by \(v\) gains \(U^{.0426}\) in the worst ordinary term.

For the high updates use \hyperref[src:Smaller-position]{Smaller-position} with unchanged static data and \(.14l+.645(t+u)\). The numerical light requirement \(B^2b_L/S_J\le U^{-4.66}/v\) there can be relaxed \textbf{here} to \(U^{-4.547}/v\): use its displayed variance directly, replacing the second exponent \(U^{4.60}v\) by \(U^{4.48}v\), still more than sufficient for \((10B+40)v\). All of its other comparisons are unchanged: \(K\le N^{.203}\), \(3.121+.02\le.14(23)\), the length-99 exponent is \(\le.335\cdot97\), and \(23(.58-.001)-3.121-4.291-.048=5.857>4.60\). Use the same normalized drift \(8J\lambda(2b_H+B^2 b_L)/S_J<1/8\) and the same underlying entered process on both sides of size 99.

Finally \(B^2b_L/b_H<U^{-1.318}\) keeps the exact \(257b_H/S_k\) unit variance. The signed first- and second-exposure bounds of H24 apply since \(2304\lambda B<1\), \(\lambda N/B>N^{.44}\), and the exponent at tolerance \(U^{-3.36}N\) exceeds \(N/U^{16.82}>N^{.26}\). The active-support and signed drift comparisons use exactly H24's \(\nu=U^{-3.11}\). All test unions are across the same actual matching and the first entered round, with the localized pre-deletion without renormalization. This proves only the matching input at this height. \(\square\)
\subsection{The Thinner Physical Coloring at Height 23}\label{src:Height-23}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-23.md}\par\smallskip\noindent\emph{The thinner physical coloring at height 23}\par\smallskip
Use the \(x=7\) row of \hyperref[src:Height-26]{Height-26} and the \hyperref[src:Height-24]{Height-24} substitutions as follows. This transfers the scalar, receiver and terminal calculations only, conditional on the corresponding actual exposure, separate ordinary matching bounds and the thicker-\(J_1\) path lemmas. Take \FitDisplay{U=10^{224},\qquad U^{23}\le N\le 10^{8100},\qquad
 v=\log N\le N^{.0008},\qquad T=U^{-7}N/v.} Indeed \(\log_{10}(5152\log10)<4.08<5152(.0008)\). Allow \(4.27\le j\le4.29\) with H24's \(X,\eta,e,\zeta,K,\bar K\) formulas. Use \(Y=10^{105}\) for the three true physical reciprocals in \textbf{both} branches. The larger offers still satisfy \(3/Y<\min(\chi/2,(p-2a)/2)\). We have \(2X^5<Y^2\), so the S estimate of Weighted-spokes §5 still applies. Use \(X^4\) only to dominate the actual \(Y\) in the P upper condensation, never to calculate an actual sampling density. No other stock, charged mask or pin surplus changes.

Require the H24 geometry with \FitDisplay{\begin{gathered}
 V,R_h\le U^{11.60}N^{.0017},\qquad
 B_0,D\le U^{11.309} v,\qquad
 K/T,B_0/N<U^{-11.65},\quad |F|\le U^{.60},\\
 W/N,C_*/N\le U^{-6.24},\qquad
 \omega_g=U^{-10.02},\quad \tau_{\rm main}=U^{-10.1},\\
 \rho_0\le U^{-5.15},\quad\rho_D\le U^{-4.73},
 \quad\text{restored pin bracket}\le U^{-3.72}.
 \end{gathered}} Use unweighted geometric costs \(\le10U^{-11.30}\), T2 at \(U^{-5.7}\), preliminary old and final DS at \(U^{-7.65}\) and \(U^{-5.55}\), respectively. Include the fixed-ball and optional-slot comparisons in their same roles.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The original hull and spoil constraints of H24 still hold, using \((q_0+2U^{.2}q_0^2)/N<U^{-8}\), more than needed in Paired-small-heights (PSH). Both the minor changes in (A) and the adaptive thresholds fit: \(\lceil Y/\zeta\rceil\omega_g<10^{-220}\zeta\), \(12 B_0XY^2<10^{-10}X\zeta p_-^2N\), \(N/(4Y^4)>N^{.9}\), \(20XY^2\zeta<.001\). Here \(10^{-956.96}\le\zeta\le10^{-952.48}\). Thus \FitDisplay{2\cdot10^8 X^6\zeta<3\cdot10^{-693},\qquad
   2\cdot10^{14}X^2Y^3\zeta<10^{-538},\qquad
   8YX^3\eta<2\cdot10^{-725}.} The P upper term is still below \(a/1000\), where \(a=3\cdot10^{-688}\).
\item
  The positive link expression in H26 §2 stays below \(\eta/100\) after replacing its grouped, pin and T2 terms as above. Use both exceptional arrays as there. In the later-secondary centered exponent take the actual auxiliary bound \(Y\) and jump with the actual \(K\), not \(\bar K\). Both this and the grouped exponent exceed \(N^{.01}\), as \FitDisplay{14+2(.47)+12(.188)+4.30+6/224,\quad 20.04+5/224<.99(23).} The separate meeting contribution \(10^3YX^6K/T<U^{-10.03}\) fits the final scale. The old signed losses satisfy \(3(T/N)V(V+R_h)/N<U^{-6.70}\), \(3T|F|/N<U^{-6.40}\); the additional terms \(40(V+V_0),400B_0\) are covered as before. The resulting supplementary cost is at most \FitDisplay{10^8X^6(U^{-7.65}+10U^{-6.24}+2U^{-6.70}+U^{-6.40})
   +10^7UX^3(U^{-7.65}+10U^{-6.24})+10^3U^{-7}<U^{-4.60}.} In H26's two final budgets replace \(L\) by \FitDisplay{U^{5.5}\omega_g+U^{-3.72}+U^{-5.55}+U^{-5.7}
  +8\bar K X^6 U^{-10.1}+U^{-4.60}+U^{-7}<2U^{-3.72}.} The same stops at \(\omega_b=U^{-3.40}\), \(h_*=3.16\) give the same \(U^{-2.72}\) and \(U^{-3.10}\) conclusions.
\item
  For Receiver-27 use \(400XY(V+W+1)<N\); \(10^3\nu N^2/(KXY^2)>N^{.6}\), \(U^{-3.08}N/(2(K+2))>N^{.6}\) still hold. The marked last-step fractional sum is now below \(10^4(16\bar KX^2 U^{-10.1}+10XU^{-5.7}+U^{-5})<10^{-1040}\), also negligible in the same two-sign inequality. Keep \(\nu=U^{-3.11},\ d=3.08,\ \Pi\le U^{4.8}\), the two weighted repair computations and the two true paired forecasts (including all \(J_1\) tests). We retain the same actual \(2.5\cdot10^{-690}\) raw-use bound.
\item
  The parity/witness comparison has \(P_0E/N\le U^{18.82}N^{-.9975}<U^{-4.12}\), \((.5-.0008)23>7+.22+1+3/224\), and the three H24 §3 comparisons with \(c=10^{-1350}\) remain true. Use \(10^6N^{.6}<10^{-2000}N\) and the smaller separate deviation \(10^{-2000}N\) if needed: it is still below \(a\Gamma b_{\rm loc}N/(10^{12}9^4)\) with \(b_{\rm loc}=10^{-835}\), and the squared exponent divided by \(100N\) exceeds \(10^{1100}\). Keep the actual proposal cap, signed trimming and separated \(N^{.7}\) edits. The hypotheses on exposure and on ordinary matching, including the larger lists, are not inferred from these sizes. The local C, S, and P floors are unchanged. \(\square\)
\end{enumerate}
\subsection{Height 24: Ordinary Low Lists at X=7}\label{src:Height-24-low-x7}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-24-low-x7.md}\par\smallskip\noindent\emph{Height 24: ordinary low lists at x=7}\par\smallskip
Use the actual ordinary law and tests of \hyperref[src:Height-25-low-x7]{Height-25-low-x7} (H25), now with \FitDisplay{U=10^{224},\quad U^{24}\le N\le10^{8100},\quad v=\log N\le N^{.0008},
 \quad T=U^{-7}N/v,\quad X\le U^{.188},\quad Y=10^{120}.} Set \(w=4.45,\ K=\lceil100U^w\rceil<U^{4.459}\), \(B=2K+2<U^{4.461}\). The log bound holds at \(N=10^{5376}\). Keep Short-bridges, the genuine all-orders point upper bound, true incident-order and ordinary support restrictions, and the necessary entered degree, weighted support and separation tests. This is a low-list, unit and signed calibration; a separate high proof provides all tests from length 100 and every crossing into them. It asserts no physical, marked, geometric or terminal estimate.

\subsubsection*{1. Weights and initial pairs}

Retain the \(x=7\) schedule of \hyperref[src:Height-26-credits]{Height-26-credits} §1, changing \textbf{only} the light pair ceiling and \(B\): \FitDisplay{\begin{gathered}
 b_H=U^{-6.35}/v,\quad b_L=U^{-17.15}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda=U^{-8.4},\quad\beta_j=U^{-3.15}S_j^{-.82},\quad
 J=\lceil3.12\log U/\lambda\rceil,\quad
 S_J^{-1}<U^{3.121},\quad \nu=U^{-3.11}.
\end{gathered}} The initial localized heavy and negligible-weight deletion proofs use \(8X^3<U^{.65}\), \(2U/T\ll U^{-4.8}\), \(KX^3/T\ll1\). The minimum-local-heavy-relative divisor for any light extension is \(b_L/(b_H U^{-4.8})=U^{-6}\), so the same \(B\) choices fit.

Use the true \(2YX^{3t}/N^t\) point upper bound, with \(Y\) charged only when the secondary position is prescribed. In the light pair calculation of \hyperref[src:Height-26-low-x8]{Height-26-low-x8} §1 the leading wedge has numerator \(128KYX^9<U^{6.697}\). The other \(1/N\) costs together are \(<U^{6.14}\); the \(1/N^2\) costs remain \(<U^{24}\). Hence \FitDisplay{U^{6.70}/N+U^{24}/N^2 < b_L/8.} For example \(U^{6.70}/N\le U^{-17.30}\), while the \textbf{finite} \(v\le8100\log10\) in this comparison costs \(<U^{.020}\). Keep the same restricted designated-pair ceiling \(U^{4.70}/N\).

\subsubsection*{2. Initial low lists}

Use ordinary ceiling \(b_LN^{-\alpha}\) and restricted ceiling \(U^{4.70}N^{-1-\alpha}\). Through length 99 take low slope \(.321\), \(\alpha=.205\) in the same two sparse triangles, \(.528\) in the rare ordinary four-list and \(.88,1.90\) in the two restricted exceptions.

The ordinary and restricted generic ratios are at most \FitDisplay{U^{17.70+5.030t}vN^{-d+\alpha},\qquad
 U^{5.030t-8.10}N^{-(t-1-\alpha)}.} Indeed \(32Y<U^{.55}\), \(16KX^3<U^{5.030}\), including the same status subsets, and \(32Y/(U^{4.70}K)<U^{-8.10}\) when the designation fixes one position. Use \(5.05t\) only where indicated and write \(i\) for the old atom-count scale \(N^i\), \(d=t-i\).

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) the sparse numerator is at most \(2^8U^{18.84}v\) against \(N^{.795}\), via \(4YX^6\) on the fixed-guest ordered-edge scale, or the smaller one prescribed-position case. The other triple gets \(T/N\) and denominator \(N^{.679}\). At \(l=4\) use the same primary incident sum with no secondary tag, or \(2KY<T\) for a secondary. Its numerator is \(2^{10}U^{11.28}\) against \(N^{.472}\), and \(24(.472)>11.28+\log_U(4\cdot2^{10})\).
\item
  At \(d=2,l\le3\) the generic bound suffices. At \(l=4,i=0\) use \(t=2\). For \(i=1,t=3\) with a slot the guest is fixed. An attachment fixes one position once the atom is known, leaving at most a constant times \(\sum_A |A|^2\le NK\) choices. Without an attachment there is at least one internal edge (three slots alone are not enough). Its two ordered positions have at most \(2|A|\) choices and the third at most \(|A|\), again giving at most \(2NK\) choices. If there is no slot then two of the four physical tokens must be attachments. Use the actual \(O(N)\) two-anchor atom bound (there is at most one connecting component for that pair per guest), and fix the distinct positions of both attachments. Thus \(O(NK)\) choices suffice here too. Saving even one factor \(K\) suffices: \(24(1.358-.0008)>17.70+3(5.030)-4.45\). At lengths five and six the previous \(4NK\), two-label fixed attachment and \(6KT\) counts give \FitDisplay{24(1.037-.0008)>32.85-8.90,\qquad
    24(.716)>32.85-8.90-7+\log_U24.}
\item
  For \(3\le d\le6,\ i\le1,\ l=2d+2\) save the same two position factors and additionally \(N/T\) at \(i=1\). At \(d=3\) compare \(24(1.074-.0008)>32.85-8.90\); subsequent slack increases. At \(d=3,l=7,i=1\) the compulsory slot gives the named-guest \(K\) saving: \(24(1.395-.0008)>17.70+4(5.030)-4.45\); at \(i=0\) compare to \(32.85\), and at \(l\le6\) the generic bound suffices. At \(d=4,l=9,i=1\) a slot is again compulsory (five ordinary labels offer at most six physical tokens), and \(24(1.753-.0008)>42.95-4.45\). The \(i=0\) numerator is smaller. The remaining \(d=4\) lists of length at most eight and the remaining \(d=5,6\) lists of length at most \(2d+1\) fit generically. From \(d=7\) use \(24(.358d-.0008)>17.70+5.05(d+1)\). At \(i=2,d\ge2\), use \(d-\alpha\ge.679d+.321\).
\item
  Restricted low orders off maximum length use \(24(.12)>2.00,\ 24(.395)>7.05,\ 24(.753)>12.10\) for \(t=2,3,4\). At maximal lengths \(t=3,4\) save two fixed positions and compare \(24(.10)>7.05-8.90,\ 24(.432)>12.10-8.90\). From \(t=5\), \(24(.358t-1)>5.05t-8.10\).
\end{itemize}

These are upper bounds on the \textbf{initial} genuine law. They allow all the old orientation/status constants, including the quarter margin, and are computed before nonnegative deletions.

\subsubsection*{3. Entered estimates}

The four-list has gap \(.528-.205=.323>.321\) from a sparse triangle, and gap \(.528-.321=.207>.20\) from a usual triangle with its at most four completions. Its outgoing gap \(.435>.321\) needs no sparse exception. The two restricted incoming gaps are \(.238,.295\); the ordinary outgoing gaps are \(.404,.347\). Use the old two-part trajectory estimate with low slope \(.321\) and common sparse gap \(.20\). We have \(B^2b_L/S_J<U^{-5.107}/v\) and the unchanged drift bound \(8J\lambda(2b_H+B^2b_L)/S_J<1/8\). The centered exponent at tolerance \(1/4\) is bounded below by \FitDisplay{\min\{N^{.321}U^{-7.630},\ U^{5.0}v,\
 N^{.20}U^{-3.200}\},} using the sparse term only where appropriate. In particular \(24(.321-.0008)-7.630=.0548\) and \(24(.20-.0008)-3.200=1.5808\). This gives the required entered low-list unions conditional on the high estimates. For the separate position-fixed high proof, \(K\le N^{.1898}\) still holds.

The exact unit variance \(257b_H/S_k\) and signed estimates of Height-26-credits §1 apply with the reduced \(B\): \(B^2b_L/b_H<U^{-1.878}\), \(\lambda N/B>N^{.46}\), \(2304\lambda B<1\), and the exponent at signed tolerance \(U^{-3.36}N\) is \(>N/U^{16.82}>N^{.29}\). The survival and signed drift budgets of that section are unchanged or smaller. Consequently the same signed and missed tolerance \(\nu=U^{-3.11}\) applies once the actual high, degree and support tests are supplied. For physical receivers and marked or other terminal claims use their separate ledgers; the generic backup is not a substitute. \(\square\)
\subsection{Scalar Transfer at Height 24}\label{src:Height-24}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-24.md}\par\smallskip\noindent\emph{Scalar transfer at height 24}\par\smallskip
Use the \(x=7\) row of \hyperref[src:Height-26]{Height-26} (H26), including both full and link compensator arguments and the genuine weighted receiver tests. This supplement changes only the following inputs and inequalities. We require the exposure of \hyperref[src:Early-directs]{Early-directs}, the independent matching guarantees with the same \(\nu,\Pi\) ceilings as H26 and the same terminal hypotheses, including the unrestricted \(J_1\) forecasts of Thicker-path-stock-F. It is not a separate proof of them.

Take \(U=10^{224},\ U^{24}\le N\le10^{8100},\
v=\log N\le N^{.0008},\ T=U^{-7}N/v\). Allow \(4.45\le j\le4.735\), with \(\eta=U^{-j}\), \(K=\lceil100/\eta\rceil\), \(e=\eta/1000,\ \zeta=10^4\eta\) as before. Use Early-directs' actual \(V,R_h\le U^{12.12}N^{.0017},\ W/N,C_*/N<U^{-6.43},\
B_0/N,K/T<U^{-12.20}\). Keep the old preliminary and final, pin and basic budgets of H26. Use \(10U^{-11.80}\) for unweighted sparse counts, \(\omega_g=\tau_{\rm main}=U^{-10.40}\), and \(U^{-5.8}\) for (T2), with the same numerical \(\bar K\) only for messages.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The hull and stock inequalities remain: \(e^2T>8K\), \(N>100(q_0+1)K^2\), \(B_0<N/(10K)\), \((q_0+2U^{.2}q_0^2)/N<U^{-9}\), \(B_0+4N/K+4q_0<\theta N/10^6\) and \(200U^{.2}q_0/\kappa^3<\min(\theta N/10^6,\lambda_-N/2)\). The upper end of the \(\zeta\) interval is \(10^{-992.8}\); hence the two structural bounds of H26 become \FitDisplay{2\cdot10^8 X^6\zeta<1.2\cdot10^{-733},\qquad
   2\cdot10^{14}X^2Y^3\zeta<10^{-534}.} Use the same actual \(Y=10^{120}\), not \(X^4\), for S and for \(8YX^3\eta\). The latter is \(<10^{-750}\); the combined spent-raw allowance \(2.5\cdot10^{-690}\) is unchanged. The adaptive loss \(\lceil Y/\zeta\rceil\omega_g<10^{-96}\zeta\) is sufficient as in H26, while \(12B_0XY^2<10^{-10}X\zeta p_-^2N\), \(N/(4Y^4)>N^{.9}\) and \(20XY^2\zeta<.001\) still hold.
\item
  Use H26 §2 with the new grouped and (T2) tolerances. In particular the small link precursor expression including the outer \(4\cdot10^{12}\) remains below \(\eta/100\); both separate exceptional arrays are included. Use grouped and later-secondary exponents \(>N^{.02}\), since \(20.8+5/224,\ 14+2+12(.188)+5+6/224<.98(24)\). At a meeting use the true \(10^3YX^6K/T<U^{-10.54}\). By the actual old occupancies, \FitDisplay{3(T/N)V(V+R_h)/N<U^{-6.65},\qquad 3T|F|/N<U^{-6.40}.} The supplementary old term is below \FitDisplay{10^8X^6(U^{-7.65}+10U^{-6.43}+2U^{-6.65}+U^{-6.40})
   +10^7UX^3(U^{-7.65}+10U^{-6.43})+10^3U^{-7}<U^{-4.82}.} Thus replace \(L\) in H26 by \FitDisplay{U^{5.5}\omega_g+U^{-4.05}+U^{-5.55}+U^{-5.8}
      +8\bar K X^6 U^{-10.40}+U^{-4.82}+U^{-7}<2U^{-4.05}.} With the same two stops and \(\omega_b=U^{-3.40}, h_*=3.16\), the slot/S and pressure/degree errors remain \(<U^{-2.72}\) and \(<U^{-3.10}\), respectively.
\item
  The missed and marked arguments of H26 §3 still apply: \(400XY(V+W+1)<N\), \(N/(3TX)>10^5v\), \(10^3\nu N^2/(KXY^2)>N^{.6}\), \(U^{-3.08}N/(2(K+2))>N^{.6}\); the actual compensators and the two-sign errors are unchanged. In particular the last-step term \(10^4(16\bar KX^2 U^{-10.40}+10XU^{-5.8}+U^{-5})<10^{-1100}\). For (DE) we now have \FitDisplay{P_0 E/N\le U^{19.34}N^{-.9975}<U^{-4.59},\qquad
   (.5-.0008)24>7+.22+1+3/224 .} At \(c=10^{-1350}\) the other comparisons \(P_1<cN/v,\ 8U^{10.22}N^{-.9992}<U^{-2}/10^4,\
  10^4(R_q+2)/\delta_-<N^{.6}\) still hold, as does \(10^6N^{.6}<10^{-2070}N\) with the squared deviation divided by \(100N\) now above \(10^{1200}\). Keep the actual pair cap and the separated deterministic edits. Both \(N>10^{2400}\) and \(N-1>10^{4900}\) persist. \(\square\)
\end{enumerate}
\subsection{Height 25: Ordinary Low Lists at X=7}\label{src:Height-25-low-x7}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-25-low-x7.md}\par\smallskip\noindent\emph{Height 25: ordinary low lists at x=7}\par\smallskip
This is a calibration of the actual ordinary matching law of \hyperref[src:Height-26-credits]{Height-26-credits} and the light-pair argument of \hyperref[src:Height-26-low-x8]{Height-26-low-x8}, now for \(x=7,\ U=10^{224},\ U^{25}\le N\le10^{8100},\
v=\log N\le N^{.00074},\ T=U^{-7}N/v,\ X\le U^{.188}\). The logarithm bound holds at \(10^{5600}\). Use \(K=\lceil100U^w\rceil\), \(4.70\le w\le4.735\), \(B=2K+2<U^{4.746}\), and true auxiliary reciprocal \(Y=10^{120}<U^{.536}\). Retain the Short-bridges law, genuine public and stopped eligibility, attachment-weighted support, all-orders upper and legal backup inputs, not any new structural assertion. This note covers unit and signed matching and low codegrees through size 99; a separate position-fixed high proof handles the boundary and larger orders. It does not prove a terminal or complete bulk estimate at the new height.

\subsubsection*{1. Rates and low-list ceilings}

Retain the \(x=7\) rates of Height-26-credits: \FitDisplay{\begin{gathered}
 b_H=U^{-6.35}/v,\qquad b_L=U^{-17.50}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda=U^{-8.4},\quad \beta_0=U^{-3.15},\quad
 J=\lceil3.12\log U/\lambda\rceil,\quad
 S_J^{-1}<U^{3.121},\quad \nu=U^{-3.11}.
 \end{gathered}} The initial localized heavy proof still uses \(8X^3<U^{.65}\) and \(2U/T\ll U^{-4.8}\). Include the same negligible ordinary subweight deletion without renormalization. The actual \(2Y X^{3t}/N^t\) upper bound, with the single \(Y\) only when the specified position pays the secondary tag, gives the light pair bound \(U^7/N+U^{24}/N^2<b_L/8\). The wedge and other small counts are exactly those in Height-26-low-x8; here the light reference is larger, and \(U^7/N\le U^{-18}\). The divisor for a heavy extension is still at most \(U^{-6.35}\).

Use ordinary ceiling \(b_L N^{-\alpha}\) and restricted ceiling \(U^{4.70}N^{-1-\alpha}\). Through size 99 take low slope \(.319\), sparse \(\alpha=.212\) in the same two ordinary triangles, \(\alpha=.532\) in the rare ordinary four-list, and \(\alpha=.88,1.90\) in the same restricted five- and eight-lists. The smaller triangle exponent is important: the gap into the four-list is \(.320>.319\) even from the two-slot internal-edge triangle; we do not assume bounded completion when its anchor is still unseen.

\subsubsection*{2. Initial low lists}

The ordinary generic ratio is at most \FitDisplay{U^{18.05+5.314t}v N^{-d+\alpha}.} Indeed \(32Y<U^{.55}\), \(16KX^3<U^{5.314}\) and \(b_L^{-1}=U^{17.50}v\), with the same status subsets. Use \(18.10+5.35t\) only with slack. The usual restricted numerator \(U^{5.325t-8.35}\) remains an upper bound.

\begin{itemize}
\tightlist
\item
  At \(d=1\) the sparse triple numerator is at most \(2^8U^{19.18}v\) against \(N^{.788}\), using \(4YX^6\) on the \(1/N\) fixed-guest edge scale or the smaller one-position cost. The nonsparse triples use the one forced attachment and the extra \(T/N\) against \(N^{.681}\). The rare four-list uses either the same \(T\) primary incident-order sum with no secondary tag, or \(2KY<T\) at that secondary. Its numerator \(2^{10}U^{11.63}\) against \(N^{.468}\) gives ratio \(<1/4\), as \(25(.468)=11.70\).
\item
  At \(d=2,i\le1,l\le4\) use the fine comparison \(25(1.362-.00074)>18.05+3(5.314)\). At sizes five and six keep the same \(4NK\), two-label forced-position, and \(6KT\) counts, using \(25(1.043-.00074)>34.15-9.4\) and \(25(.724)>34.15-9.4-7+\log_U24\).
\item
  For \(3\le d\le6,\ i\le1\) at full size \(2d+2\) use the same two forced-position savings and the additional incident-order factor \(N/T\) at \(i=1\); \(25(1.086-.00074)>34.15-9.4\) at \(d=3\), with increasing slack thereafter. For \(d=3,l=7,i=1\) use the named-guest saving: \(25(1.405-.00074)>39.5-4.70\); at \(i=0\) compare to \(34.15\). At \(l\le6\) use \(25(1.724-.00074)>39.5\). For \(d=4,l=9,i=1\) a slot is mandatory (without it \(t=5\) ordinary labels have at most \(t+1=6\) physical tokens). Thus the same \(K\) saving gives \(25(1.767-.00074)>44.85-4.70\); the \(i=0\) numerator is at most \(39.50\). At \(d=4,l\le8\) and \(d=5,6,l\le2d+1\) the ordinary generic comparison suffices. From \(d=7\) use \(25(.362d-.00074)>18.10+5.35(d+1)\). For \(i=2,d\ge2\) use \(d-\alpha\ge.681d+.319\).
\item
  Restricted low orders \(t=2,3,4\) off their maximal length use \(25(.12)>2.35,\ 25(.405)>7.70,\
  25(.767)>13.05\). At maximum \(t=3,4\) the two forced attachments give \(25(.10)>7.70-9.4\) and \(25(.448)>13.05-9.4\). For \(t\ge5\) use \(25(.362t-1)>5.35t-8.35\).
\end{itemize}

These are the original position-count and visibility estimates; the numerical changes certify ratios below a quarter on the true pre-deletion law.

\subsubsection*{3. Entered low steps}

Use the standard two-part normalized variance with the low slope \(.319\) and common sparse gap \(.21\). The triangle itself has gap \(.212>.21\); the other incoming gap into the four-list is \(.532-.319=.213\) with the same at most four choices. Its outgoing gap \(3(.319)-.532\) exceeds \(.319\). The restricted incoming gaps are at least \(.24\), and their outgoing gaps exceed \(.319\); for the eight-list use \(7(.319)-1.90=.333\). The heavy local divisor absorbs the \(B\) choices of atom at the heavy pair. The whole-run drift is still \(\le8J\lambda(2b_H+B^2b_L)/S_J<1/8\), and \(B^2b_L/S_J<U^{-4.887}/v\). The Bernstein exponent at \(1/4\) in the low range is bounded below by \FitDisplay{\min\{N^{.319}U^{-7.915},\ U^{4.80}v,\
                                N^{.21}U^{-3.200}\}} with the last term only where needed. In particular \(25(.319-.00074)-7.915=.0415\), paying the polynomial low-list union. Kept weighted families involving length at least 100 are not covered by this estimate.

The exact unit variance \(257 b_H/S_k\) and localized jump proof are independent of this \(N\) reduction. For Thin-signed-exposure, now \(\lambda N/B>N^{.45}\) still pays the auxiliary union. At tolerance \(U^{-3.36}N\) the stated exponent \(>N/U^{16.82}\) exceeds \(N^{.32}\). All signed drift, end conversion and actual missed-weight comparisons therefore hold at \(\nu=U^{-3.11}\) once the separate entered high-list tests also hold. The generic legal backup consequence \((\nu+2U^{-2.892})N\) uses the original true weighted missed inputs and still satisfies its numerical tests, including \(T/Y_*>N^{.62}\) for \(Y_*\le U\). Weighted-receiver or terminal-specific improvements are independent. The proposal constant is \(<U^{4.72}\) if the corresponding designated pair ceiling is supplied, with the actual paired cap, not an \(N^{.3}\) surrogate. \(\square\)
\subsection{Conditional Ordinary Matching at Height 26}\label{src:Height-26-credits}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-26-credits.md}\par\smallskip\noindent\emph{Conditional ordinary matching at height 26}\par\smallskip
This retunes \hyperref[src:Lower-order-lists]{Lower-order-lists}, \hyperref[src:Low-height-credits]{Low-height-credits} and \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} for one smaller \(x\). The results here are ordinary matching, signed and general backup estimates on the \textbf{actual} input law. They do not establish exposure, the exceptional-stock calibration, rare marked and physical terminal precision, or the paired and S endgame inputs at this order.

Use \(U=10^{224}\), \(U^{26}\le N\le10^{8100}\), \(v=\log N\le N^{.00074}\), \(T=U^{-7}N/v\), \(X\le U^{.188}\), and \(K=\lceil100U^w\rceil\) with \(4.70\le w\le4.735\). Thus \(B=2K+2<U^{4.746}\). The log bound holds already at \(10^{5824}\). Keep the actual Short-bridges structure, local message and global continuation upper estimates, localized heavy types and all-order opportunities, including the actual earlier link and degree stops, not a linked-pair-multiplicity cutoff. Require the actual signed tests and the legal parent-first backup hypotheses of Predictable-repair.

\subsubsection*{1. Unit and signed schedules}

Take \(b_H=U^{-6.35}/v,\ b_L=U^{-17.50}/v\). Retain the heavy ceiling \FitDisplay{b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8})} with the actual attachment sums and all-guest deterministic weighted support restriction. As in Low-height-credits the true starting heavy mass is below a quarter, using \(8X^3<U^{.65}\), \(2U/T\ll U^{-4.8}\). The actual light bound \(U^8/N+U^{24}/N^2<b_L/8\) holds at this order with the finite \(v\) upper bound. The divisor for extensions is \(b_L/(b_H U^{-4.8})=U^{-6.35}\). The tail for the weighted-label cutoff uses \(KX^3/T\ll1\); discard \(<N^{-400}\) per atom without renormalizing. Then the localized unit jump is \(\le1020v b_H/S_k\), as before.

Use \FitDisplay{\lambda=U^{-8.4},\quad\beta_j=U^{-3.15}S_j^{-.82},
 \quad s_j=1-\lambda(1+\beta_j),\quad
 S_0=1,\quad S_{j+1}=s_j S_j,\quad
 J=\lceil3.12\log U/\lambda\rceil .} We have \(U^{3.12}\le S_J^{-1}<U^{3.121}\), \(\beta_j\le U^{-.59}\), \(J\lambda<U^{.02}\) and \(s_j^{-B}<2\). For the first-crossing recursion use \(-3.15+.82(3.121)=-.59078\) before a potential crossing, so \(-\log s_j\le\lambda(1+2U^{-.59})\). The actual extension proof below does not need the previously stronger absolute bound on \(\beta_j\).

Use the degree and credit tests through the whole first failed round. Since \(B^2b_L/b_H<U^{-1.658}\), the same actual drift and variance through prefix \(k\) are at most \(17 b_H/S_k\) and \(257 b_H/S_k\). For tolerance \(t_k=\beta_k/64\) the variance ratio is at least \FitDisplay{(v/(4096\cdot257))U^{.05}S_k^{-.64},} and the jump ratio is at least \((v/64)U^{6.35-.04-3.15-.18(3.121)}
>(v/64)U^{2.59}\). Together they pay \(1000v\) after the Bernstein constants; the drift is \(<t_k\).

For the separate signed and support tests take \(\nu=U^{-3.11}\) and centered tolerance \(t=U^{-3.36}N\). Thin-signed-exposure's two-stage stopped argument applies, since \(2304\lambda B<1\) and \(\lambda N/B>N^{.49}\). Its jump and variance are \(<U^{10.03}\) and \(<U^{10.06}N\). The exponent at \(t\) exceeds \(N/U^{16.82}>N^{.35}\). The independently discounted active-support comparison still gives \(H_k\le4S_k N+t\le5S_k N\). The CC signed drift bound is \(<\nu N/10\): \(\beta_0/\nu=U^{-.04}\), \(B\lambda/\nu<U^{-.544}\), and \(b_H/(S_J\nu)<U^{-.119}/v\). The final active-conversion cost is at most \(10U^{-3.12}N<\nu N/10\), so these and the centered error fit total error \(\nu N\).

\subsubsection*{2. Initial and propagated higher lists}

Use the ordinary ceiling \(b_L N^{-\alpha}\) and the restricted endpoint ceiling \(U^{4.70}N^{-1-\alpha}\). Take low slope \(.315\) through length 33, retaining the two exceptional triangles at \(.22\), the slot--internal-edge-- attachment four-list at \(.55\), and the same restricted five/eight-list exceptions \(.88,1.88\). Above length 33 use the same induced index \(m(L)\) with \FitDisplay{\alpha=.315\cdot31+.490+.303(l-34)+.187(m(L)-16).} No new type of upper marginal or probability conditioned on a successful embedding is required.

The ordinary and restricted generic initial ratios are at most \FitDisplay{U^{18.60+5.325t}v N^{-d+\alpha},\qquad
 U^{5.325t-8.35} N^{-(t-1-\alpha)}} in the notation of Thinner-rank. This uses the same status subsets and \(16KX^3<U^{5.325}\). Check the actual shorter exceptions as follows, using \(5.35t\) only at low orders.

\begin{itemize}
\tightlist
\item
  The sparse triples at \(d=1\) have ratio at most \(2^8 U^{19.70}vN^{-.78}\), and the other triples at most \(2^8 U^{19.70}(T/N)vN^{-.685}\), by the same forced position, internal-edge and incident-order counts. The rare four-list keeps \(T\) choices with no secondary tag when its attachment is primary. For secondary \(2KU<T\) pays its extra tag. The ratio is therefore at most \(2^{10}U^{11.63}N^{-.45}<1/4\): the unrounded exponent is \(17.50-7+1.128=11.628\).
\item
  For \(d=2,i\le1\) through length four, at five, and at six compare \FitDisplay{26(1.37-.00074)>34.65,\qquad
   26(1.055-.00074)>34.65-9.4,\qquad
   26(.74)>34.65-9.4-7+\log_U24.} The real \(4NK\), forced-position, and \(6KT\) counts are those of Thinner-rank; on two labels at five one fixed attachment gives \(18.60+2(5.35)-4.70<34.65-9.4\).
\item
  For \(3\le d\le5,\ i\le1\) at full length, the two forced position savings and the extra \(N/T\) at \(i=1\) use \(26(1.11-.00074)>34.65-9.4\) at \(d=3\); later slack increases. At \(d=3,l=7\) use \(26(1.425-.00074)>40-4.70\) in the named guest and \(>34.65\) otherwise, and at \(l\le6\) use \(26(1.74-.00074)>40\). For \(d=4,5,l\le2d+1\) use \(26(.37d+.315-.00074)>18.60+5.35(d+1)\); from \(d=6\) use the same comparison without \(+.315\). The \(i=2\) cases have \(d-\alpha\ge.685d+.315\) at low order.
\item
  Restricted \(t=2,3,4\) use \(26(.12)>2.35,\ 26(.425)>7.70,\
    26(.795)>13.05\) off their largest lengths. At the largest lengths \(t=3,4\) the two forced attachments give \(26(.12)>7.70-9.4\) and \(26(.48)>13.05-9.4\). From \(t=5\) use \(26(.37t-1)>5.35t-8.35\).
\item
  At high order \(m(L)\le d+6\) gives \(\alpha\le.793d-1.311\). Hence \(26(.207d+1.311-.00074)>18.60+5.325(d+2)\). For restricted lists \(m(L)\le t+4\) gives \(t-1-\alpha\ge.207t+.685\), with the same adequate slope \(26(.207)=5.382>5.325\).
\end{itemize}

For the propagation, keep the same sparse visibility and completion counts, and the common sparse gap \(.21\). The smaller four-list gap from the exceptional triangle is \(.55-.22=.33>.315\); the other incoming gap is \(.235\), with at most four completions, and the outgoing ordinary gap is \(3(.315)-.55>.315\). The restricted exceptional incoming gaps are \(.25,.305\), and the outgoing eight-list gap is \(7(.315)-1.88=.325\). A high induced enlargement by \(k\) tokens gains at least \(.490+.303(k-1)\), sufficient since \FitDisplay{26(.303)-4.746-3.121=.011>\log_U40 .} In particular the large enlargement sum and the boundary from length 33 are paid. The localized heavy ratio \(U^{-6.35}\) absorbs the \(B\) atom choices in the exceptional triangle step, with the same sum at most one because each true assignment has a single atom token.

As in Lower-order-lists, the simultaneous-hit drift is \(\le8J\lambda(2b_H+B^2b_L)/S_J<1/8\). The light variance uses \(B^2b_L/S_J<U^{-4.887}/v\). With the actual low slope \(.315\), high gap \(.490\) and sparse gap \(.21\), its Bernstein exponents at \(1/4\) are bounded below by \FitDisplay{\min\{N^aU^{-7.915},\ U^{4.80}v,\ N^{.21}U^{-3.200}\},} omitting the sparse term outside the sparse steps. The low, high and sparse powers above \(v\) are at least \(.25576,4.80576,2.24076\), respectively. The whole union over low and high subsets (including \((10B+40)v\) where required) still fits. These are the needed first-entered-round estimates for §1, with the original matching law, not independently resampled lists.

\subsubsection*{3. Conditional backup consequence}

With the genuine weighted missed and legal opportunity hypotheses, Predictable-repair gives the generalized actual incidence cap \((\nu+2U^{-2.892})N\), since \FitDisplay{2X(10^4+10^5)\nu<U^{-2.892}/10 .} This is the ordinary general repair compensation, not a bound for rare marked columns or scarce physical resources. Prior-use and chord size inequalities have room, with \(K/T<U^{-14}\), \(96U^2K/T<1\), \(4KU^2<10^4N\), \(T/Y_*>N^{.62}\) for \(Y_*\le U\), and the same verified private reserved law. The restricted \(U^{4.70}/N\) bound gives \(\Pi<U^{4.72}\) by the original proposal survival calculation. Use its actual paired cap formula, not \(N^{.3}\). Any lower joined order still requires the thin raw incidence and terminal comparisons. \(\square\)
\subsection{Height 26: Small Ordinary Lists at X=8}\label{src:Height-26-low-x8}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-26-low-x8.md}\par\smallskip\noindent\emph{Height 26: small ordinary lists at x=8}\par\smallskip
This supplements \hyperref[src:Low-height-credits]{Low-height-credits} and \hyperref[src:Lower-order-lists]{Lower-order-lists} at \(x=8\), \(U=10^{224},\ U^{26}\le N\le10^{8100}\), \(v=\log N\le N^{.00074}\), and \(T=U^{-8}N/v\). Use the same genuine Short-bridges, atom and repair laws, with \(X\le U^{.188}\), true auxiliary ceiling \(Y=10^{120}<U^{.536}\), \(4.70\le w\le4.735\), \(K=\lceil100U^w\rceil\), \(B=2K+2<U^{4.746}\). We verify the ordinary low-list range through length 99. Any induced enlargement involving length 100 or above requires the separate high-list proof. No raw polynomial accuracy or terminal release follows from this note.

\subsubsection*{1. Entered pairs}

Use \(b_H=U^{-7.35}/v\), \(b_L=U^{-18.55}/v\) (gap \(b_L/b_H=U^{-11.20}\)), and the heavy local multiplier \(\min(1,m_i(z)/T+U^{-4.8})\). The heavy starting and weighted cutoff proofs are unchanged using \(2U/T\ll U^{-4.8}\) and \(KX^3/T\ll1\). The divisor for a higher extension from a local pair is at most \(U^{-6.40}\).

In the ordinary continuation proof at most one specified position can pay the secondary tag. Thus for \(t\) specified labels one may use \(2Y X^{3t}/N^t\) in place of \(2U X^{3t}/N^t\), and no \(Y\) when that tag is not specified. The actual ordinary light pair bound is now \FitDisplay{U^7/N+U^{24}/N^2<b_L/8 .} Here the leading two-internal-edge wedge on three new labels has at most \(4K N^2\) choices as in Two-triangles, so its contribution on the \(1/N\) scale, even including status choices, is at most \(128K Y X^9<U^{6.982}\). The one-label atom/slot and the two-label fixed-guest or fixed-attachment terms on that scale are bounded by \(32KY X^3\) and \(32KY X^6\), respectively, below \(U^{6.42}\) together. Two physical edges on one new label would need both attachments, which Short-bridges forbids. The same-guest slot and attachment on one label is a heavy type, not a light case. On the \(1/N^2\) scale the remaining fixed-atom, three-label and four-label terms use at most \(K^2Y X^6,\ K^3Y X^9,\ K^4Y X^{12}\), up to the same status constants, all summing below \(U^{24}\).

Use Low-height-credits' actual \(x=8\) rates: \(\beta_0=U^{-3.65}\), \(\lambda=U^{-8.9}\), \(J=\lceil3.62\log U/\lambda\rceil\), \(S_J^{-1}<U^{3.621}\), and \(\nu=U^{-3.61}\). The lowered \(b_L\) improves the unit constants, and the read proofs remain valid: \(\lambda N/B>N^{.47}\) pays the auxiliary truncation union, and the signed exponent at \(U^{-3.86}N\) remains \(>N/U^{17.82}>N^{.31}\). This assumes the whole entered hierarchy; the estimates below are its low-list portion.

\subsubsection*{2. Low-list initial masses}

Use the same family and normalization at length \(l\), with ordinary ceiling \(b_L N^{-\alpha}\), restricted ceiling \(U^{4.70}N^{-1-\alpha}\), low slope \(.325\), exceptional triangles \(.22\), rare four-list \(.549\), and restricted five/eight-list exponents \(.88,1.93\). The actual \(Y\) also gives the generic ordinary ratio \FitDisplay{U^{19.10+5.314t}v N^{-d+\alpha}.} Indeed \(b_L^{-1}\) costs \(U^{18.55}v\); \(32Y<U^{.55}\) and \(16KX^3<U^{5.314}\). The restricted numerator \(U^{5.325t-8.35}\) from Lower-order-lists is unchanged. Only use the rounder \(U^{19.15+5.35t}\) when there is slack.

\begin{itemize}
\tightlist
\item
  At \(d=1\) use the same two exceptional triple counts. The maximum ordinary sparse triple numerator before \(vN^{-.78}\) is \(2^8U^{20.23}\), from the fixed-guest internal-edge factor \(4YX^6\), or the smaller forced one-position term. The comparison \(26(.78-.00074)>20.23+\log_U(4\cdot2^8)\) holds. The other triple count has the extra \(T/N\) and denominator \(N^{.675}\). The rare four-list uses the same \(T\) primary incident-order sum with no secondary tag, or \(2KY<T\) for a secondary: its ratio is at most \(2^{10}U^{11.68}N^{-.451}<1/4\).
\item
  For \(d=2,i\le1,l\le4\) use the fine numerator: \(26(1.35-.00074)>19.10+3(5.314)\). At sizes five and six use the same \(4NK\), fixed attachment on two labels, and \(6KT\) counts, with \(26(1.025-.00074)>35.20-9.4\) and \(26(.700)>35.20-9.4-8+\log_U24\).
\item
  For \(3\le d\le6,\ i\le1\) at full length \(2d+2\) keep the two forced-position savings and, for \(i=1\), the additional incident-order factor \(N/T\). This counting argument depends on the forced tokens, not on \(d\le5\); at \(d=3\) use \(26(1.05-.00074)>35.20-9.4\), and later slack increases. At \(d=3,l=7,i=1\) use the fine numerator and the named-guest \(K\) saving: \(26(1.375-.00074)>19.10+4(5.314)-4.70\). At \(i=0\) compare to \(35.20\), and at \(l\le6\) use \(26(1.70-.00074)>40.55\). At \(d=4,l=9,i=1\) a slot must occur: without it the number of physical tokens on \(t=5\) ordinary labels is at most \(t+1=6\). So summing the atom orders in its named guest again saves \(K\). Use \(26(1.725-.00074)>19.15+5(5.35)-4.70\); the \(i=0\) numerator is smaller. At \(d=4,l\le8\) and \(d=5,6,l\le2d+1\) the ordinary generic comparison suffices. From \(d=7\) use \(26(.35d-.00074)>19.15+5.35(d+1)\). For \(i=2\) use \(d-\alpha\ge .675d+.325\).
\item
  In the restricted family the low \(t=2,3,4\) comparisons off largest lengths use \(26(.12)>2.35,\ 26(.375)>7.70,\
    26(.725)>13.05\). At largest lengths \(t=3,4\) force both attachments: use \(26(.07)>7.70-9.4\) and \(26(.40)>13.05-9.4\). From \(t=5\), \(26(.35t-1)>5.35t-8.35\).
\end{itemize}

All ratios are \(<1/4\), including the fixed bounded status choices. These counts precede the actual negligible weight deletion and do not condition on it probabilistically.

\subsubsection*{3. Low-list propagation}

Use the same true visibility, forced-extension and simultaneous-hit counts. The four-list's exceptional gap from its triangle is \(.549-.22=.329>.325\); the other incoming gap is \(.224>.21\) with at most four options, and its outgoing ordinary gap exceeds \(.325\). The restricted gaps remain at least \(.21\); the localized heavy divisor \(U^{-6.40}\) absorbs every \(B\)-sized extension at the pair step. The usual absolute drift before a first crossing remains below \(1/8\).

For the ordinary low and sparse pieces of the same two-part jump/variance calculation, use \FitDisplay{B^2b_L/S_J<U^{-5.437}/v .} At tolerance \(1/4\) the Bernstein exponent exceeds \FitDisplay{\min\{N^{.325}U^{-8.415},\
                   U^{5.30}v,\ N^{.21}U^{-3.700}\},} omitting the sparse piece where inapplicable. The tight ordinary ratio over \(v\) gives power at least \(26(.325-.00074)-8.415=.01576\), so exceeds \(1000v\). The sparse ratio has much larger margin. Thus the unchanged full low-list and prefix unions apply up to length 99, with all cross-boundary enlargements and high-list contributions supplied by the separate high-list estimate. This is not an argument that the former induced hierarchy above this boundary automatically improves. \(\square\)
\subsection{The Two Lower Scalar Rows and Actual Charged Leaves}\label{src:Height-26}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-26.md}\par\smallskip\noindent\emph{The two lower scalar rows and actual charged leaves}\par\smallskip
This is an input substitution and transfer in \hyperref[src:Height-28]{Height-28}, \hyperref[src:Height-27]{Height-27} (H27), \hyperref[src:Receiver-27]{Receiver-27} and the paired stock. It is conditional on the actual exposure and public comparisons in §1, ordinary matching tests in §3 and the respective local terminal lemmas. In particular it does not infer a sharper list hierarchy or new Stage F from arithmetic.

\subsubsection*{1. Scope}

Use \(U=10^{224},\ x=7,8,\ U^{x+18}\le N\le10^{8100},\
v=\log N\le N^{.00080},\ T=U^{-x}N/v\). Use H27's \(4.70\le j\le4.735,\ \eta=U^{-j},\ e=\eta/1000,\
 \zeta=10^4\eta,\ K=\lceil100/\eta\rceil,\ \bar K=\lceil100U^5\rceil\), \(X=8.5\cdot10^{41},\ Y=10^{120}\). Keep the actual normalized tags, immutable reserve, paired addresses and masks, Short-bridges and both separation laws. Use pin inflation \(1+U^{-5}\) in both branches with its actual winning and conditioning estimates. This is the upper endpoint already checked by Paired-bulk §2. In P we still have \(\delta_+=10^{-40},\ \lambda_+=8\cdot10^{-43},\
 \sigma_{0,+}=8\cdot10^{-48},\ p_-=1.12\cdot10^{-84}\), with the same half lower bounds and actual \(\delta\ge.99\delta_+\). Set \(a=a_A\) and take the following rows, with \(\nu\) the signed and missed tolerance and \(U^{-d}N\) the \textbf{actual} repair stopping threshold: \FitDisplay{\begin{array}{c|ccccc}
 x & \sigma_{1,+} &\Gamma & a & \nu &d\\ \hline
 8 &10^{-181}&10^{-435}&10^{-783}& U^{-3.61}&3.55\\
 7 &2\cdot10^{-135}&10^{-343}&3\cdot10^{-688}&U^{-3.11}&3.08
\end{array}} The second row requires the separate thicker-\(J_1\) path proof, including its unrestricted two-label counts. The original pool, raw protection and marginal checks apply to both: \(\sigma_1\) is still \(<\sigma_0/100\), the \(J_2\) contribution still gives \(p\ge7\lambda_-^2\), and the bounds \(p\le33\lambda_+^2\) and \(e_P\le6\lambda_+^2\) in (P1) are unaffected. The larger \(a\) leaves the slot protection below \(.433\kappa\); the change from the earlier surplus is less than \(10^{-680}\). We have \(1/a<U^4\) and \(3/Y<(p-2a)/2\).

Use the public and actual geometry inputs of H27 with these sufficient replacements: * \(V,R_h\le U^{x+5.25}N^{.0017}\), \(B_0/N,K/T<U^{-13.20}\), \(R_q\le8V\), \(W/N<U^{-7.4}\) for the extra relation, \(C_*/N<U^{-7.4}\), and \(|F|\le U^{.60}\). Use the union of the extra and basic neighborhoods for Optional-slot and Receiver-27; its fraction is below \(U^{-7.39}\), so \(400XY(V+W+1)<N\) as required there. * Unweighted sparse costs \(\le10U^{-12}\), grouped and fixed-ball tolerance \(\omega_g=U^{-10.5}\), main-message tolerance \(\le U^{-10.8}\), T2 \(\le U^{-6}\), preliminary old \(\le U^{-7.65}\) and final (DS) \(\le U^{-5.55}\), with the separate old degree and slot erasure tests. Require the same normalized pin bounds with \(\rho_0\le U^{-5.40},\ \rho_D\le U^{-5.01}\) and total restored pin budget \(\le U^{-4.05}\) inside the scalar bracket. Include the (W) tests and additional before-placement optional slot instances of Receiver-27, as in Optional-slot §1.

For example the original-hub thresholds here still give \(e^2T\ge8K,\ B_0<N/(10K),\ N>100(q_0+1)K^2\), \(q_0=3N/T,\ B_0=7N/(eT)\), and the two Direct-stock spoil bounds of Paired-small-heights (PSH), including the comparison to \(\lambda_-N/2\). Also \((q_0+2U^{.2}q_0^2)/N<U^{-9}\). We use only actual link charges, not a saturation test.

\subsubsection*{2. Capped arrays and restored scalar errors}

The positive link proof in Height-28 §1 uses \FitDisplay{4\cdot10^{12}(U^{5.5}\omega_g+\rho_0+2X\rho_D+
                  U^{-5.55}+U^{-6}+U^{-7})<\eta/100.} Apply the same proof also to the two exceptional primary attachment arrays, meetings and children of two-direct meetings, separately. Their first-edge masses are bounded by \(6eN\) per guest by the actual meeting and off-hull counts, and the hit at one anchor costs at most \(T\). Thus the proof with \(W_i=1\) gives the same \(100\eta N\) upper bounds through the first crossing. These are additional \textbf{tests}, not new charges to the same ledger. No small bound on total incidence mass regrouped at an arbitrary predecessor is used.

Keep the separate basic \(400N\) stop with \(\omega_b=U^{-(x-.20)/2}\). For the restored fixed physical upper of H27 §2 use tolerance \(U^{-h_*}\) with \(h_*=3.60\) at \(x=8\) and \(h_*=3.16\) at \(x=7\). The argument for the \(10N\) predictable stop there is unchanged: the full positive precursor sum, including the physical divisor, is controlled by the ideal partial sum before substituting the hits. The two exponent cushions are \FitDisplay{x+2\log_U\omega_b=.20,\qquad
 x-2h_*-3(.188)\ge .116.} Both pay the \(10^5\) variance cushion and \(1000v\) in the resulting exponents. The grouped and late-secondary exponents exceed \(N^{.06}\), since \(21+5/224,\ 14+2+12(.188)+5+6/224<.94(25)\). We have \(10^3UX^6K/T<U^{-11}\) and \FitDisplay{3(T/N)V(V+R_h)/N\le 6U^{x+10.5}N^{-.9966}/v<U^{-7.40},
 \qquad 3T|F|/N<U^{-6.39}.} The two separate temporal charges in Old-primary still use \(40(V+V_0)\), \(400B_0\). With the displayed changes the old supplementary bracket is bounded by \FitDisplay{10^8X^6(U^{-7.65}+10U^{-7.4}+2U^{-7.40}+U^{-6.39})
 +10^7UX^3(U^{-7.65}+10U^{-7.4})+10^3U^{-7}<U^{-5.15}.} The changed grouped tolerance in the adaptive-set proof is ample: \(\lceil Y/\zeta\rceil\omega_g<10^{-118}\zeta\) since \(\zeta\ge10^{-1056.64}\). Only the comparison to \(\zeta\) is used in Matched-spokes (4) and its weighted version, not the smaller ratio printed at the older scales. The comparisons \(12B_0XY^2<10^{-10}X\zeta p_-^2N\), \(N/(4Y^4)>N^{.9}\), \(20XY^2\zeta<.001\) and the separate adaptive entropy bounds persist.

Write \FitDisplay{L=U^{5.5}\omega_g+U^{-4.05}+U^{-5.55}+U^{-6}
     +8\bar K X^6 U^{-10.8}+U^{-5.15}+U^{-7}.} Then the individual slot and S budget \(4\cdot10^{12}(U^{.61}\omega_b+L)<U^{-2.72}\) fits both the \(\kappa/40\) and the \(\epsilon_S/1000\) allowances. For the aggregate incidence in (G) use the grouped (C) calculation of H27 §3; for the primary contribution use unmodified \(m_a\). The P upper and signed degree budget is \FitDisplay{4\cdot10^{12}(U^{-h_*}+\omega_b+L)
 <
 \begin{cases}U^{-3.53}&x=8,\\ U^{-3.10}&x=7,\end{cases}
 \qquad < a/1000.} The structural costs \(2\cdot10^8 X^6\zeta<1.2\cdot10^{-789}\) and \(2\cdot10^{14}X^2Y^3\zeta<10^{-590}\) keep exactly the PSH distinction between the P envelope and the actual law.

\subsubsection*{3. Actual repairs, marked tests and terminal comparisons}

Require the genuine matching tests, proposal and support conclusions of H27 with the corresponding \(\nu\), including all translated atom-token tests in Receiver-27. Use \(\Pi\le U^{4.8}\). The extra Rare-marked-slots comparison is required only in the \(x=8\) row. The weights added in Receiver-27 are unchanged: use preliminary upper tags fixed before their draws in its §1, then predeclare the actual missed-test coefficients. Its estimates on far and near first positions, the later secondary, the mass bound and all exposure unions hold at \(x\ge7,\ N\ge U^{25}\). In particular \(N/(3TX)>10^5v\) and the optional external tag on the precursor errors still costs less than one in scaled units. For the actual weighted cap, \FitDisplay{2(10^4+10^5)\nu<U^{-d}/10} even when \(d=3.08\): \(2.2\cdot10^5U^{-.03}<.042\). We have \(XY^2[\nu+2(\nu+2U^{-d})]<1/4\), \(10^3\nu N^2/(KXY^2)>N^{.6}\) and \(U^{-d}N/(2(K+2))>N^{.6}\). Thus the actual incident loss is at most \((\nu+2U^{-d})N\), not the general larger reserve bound. The spent-raw budget in P is \FitDisplay{10U^{-11}+2\zeta+8YX^3\eta+2\nu+2U^{-d}
   <\begin{cases}10^{-794}&x=8,\\ 2.5\cdot10^{-690}&x=7,\end{cases}
 \qquad <a/100.} Hence as before \(\Delta(H_A\triangle Q)<4aN\) and \(4a<\Gamma p_-^4/10^8\); at \(x=7\) the latter compares \(1.2\cdot10^{-687}\) with \(1.5735\ldots\cdot10^{-687}\). The same PSH bound on \(12a/\delta_-\) and the comparisons to \(\Gamma\delta_-^2,\delta_-^2p_-,\Gamma p_-\lambda_-\) still hold with the same divisors.

The designated last-transition error, including bounded raw coefficients and prespecified masks as in H27, is bounded by \FitDisplay{10^4(16\bar K X^2U^{-10.8}+10XU^{-6}+U^{-5})<10^{-1100}.} Here the \(U^{-5}\) is merely a public \textbf{slot}-test allowance, not the restored pin pressure: the raw one-slot marked term uses the same exposed single-address test with bounded mask coefficient, and the uniform last transition; its grouped and fixed-ball errors are smaller. Use the genuinely paired forecast and the exact zero for a contradictory index. The \(x=8\) initial and accepted comparisons are those of H27, with the Rare-marked-slots tail weakened to \(N/U^{23.55}>N^{.09}\) rather than \(N^{.12}\) if needed. In Receiver-27 §3 the marked repair compensators remain \(8\cdot10^{-82}\nu N\) and \(16p\nu N\), so its \(10^{-888}N\) tail threshold still applies there. At \(x=7\) the same compensators are below \(2\cdot10^{-778}N\); the chord with jump \(K\) gives a simultaneous \(10^{-776}N\) threshold. No rare signed improvement is needed at \(x=7\): each original nonnegative accepted slot test has tolerance \(\nu N\). Even counting two signs, the total, with preliminary deletion and rounding, divided by \(N\) is bounded by \FitDisplay{2\nu+10^{-776}+10^{-1100}+N^{-300}
    <5\cdot10^{-697}<
 \Gamma\sigma_{1,-}^2\delta_-^2/100=2.5\cdot10^{-696}.} This includes the unrestricted two-label marked tests on \(J_1\), for which raw bits are not paired.

Finally the parity caps from the original proposal/actual comparison remain \(P_0,P_1<U^{x+.22}v,\ H\le U^{-6}N\), since the old rejection bound is at most \(2U^{-7.65}\); \(E\le V,\ R_q\le8V\) as before. Thus \FitDisplay{P_0E/N\le U^{2x+5.47}N^{-.9975}<U^{-4.46},
 \qquad (.5-.0008)(x+18)>x+.22+1+3/224.} Use \(c=10^{-1350}\); \(P_1<cN/v\), \(8U^{x+3.22}N^{-.9992}<U^{-2}/10^4\) and \(10^4(R_q+2)/\delta_-<N^{.6}\). The deterministic quota errors \(10^6N^{.6}<10^{-2070}N\) and the squared smaller deviation divided by \(100N\) exceeds \(10^{1450}\). Keep the true proposal cap \(R\) and the separated deterministic edits of PSH. The \(2400\) S and \(4900\) P floors are both satisfied. Claims about the later path stages, including the larger \(J_1\) calibration, require their separate proofs. \(\square\)
\subsection{Separate Physical Pressure from the Ordinary Slot Tolerance}\label{src:Height-27}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-27.md}\par\smallskip\noindent\emph{Separate physical pressure from the ordinary slot tolerance}\par\smallskip
Use \hyperref[src:Height-28]{Height-28} (H28) and its original source hypotheses with \hyperref[src:Direct-support]{Direct-support} and \hyperref[src:Optional-slot]{Optional-slot} at \(U=10^{224},\ U^{27}\le N\le10^{8100},\
 v=\log N\le N^{.00070},\ x=8,\ T=U^{-8}N/v\). Keep \(4.70\le j\le4.735,\ \eta=U^{-j},\
 K=\lceil100/\eta\rceil,\ \bar K=\lceil100U^5\rceil,\ e=\eta/1000,\
 \zeta=10^4\eta,\ X=8.5\cdot10^{41},\ Y=10^{120}\). In particular the actual H28 offers and hierarchy in both branches are unchanged. Take \(a_A=10^{-783}\). Use \hyperref[src:Receiver-27]{Receiver-27} for the actual charged and marked repairs. Require the separate ordinary matching inputs of H28 except that \(\nu=U^{-3.61}\), with the extra \hyperref[src:Rare-marked-slots]{Rare-marked-slots} comparison.

\subsubsection*{1. Basic, grouped and link tests}

Set \(\omega_b=U^{-3.90},\ \omega_g=U^{-11.5}\). Keep the H28 §1 link-cap proof verbatim, including the absolute compensator check before the contemplated crossing, not a centered-error substitution into a small link total. Its chord still has \(\eta N/T\ge U^{3.265}v\). The general basic exponent still exceeds \(10^{-5}U^{.20}v\). At height 27 use grouped and late-secondary exponents \(>N^{.13}\); \(23+5/224\) and \(14+2+12(.188)+5+6/224\) are both below \(.87(27)\), and \(10^3UX^6K/T<U^{-11}\). We have \(V=U^{13.25}N^{.0015},\ R_h\le V,\ V/N<U^{-13.70}\). Direct-support gives \(3T|F|/N<U^{-7.40}\) and reversal \(3(T/N)V(V+R_h)/N<U^{-8.40}\). The old supplementary estimate of Scalar-29 §2 with these substitutions still gives \(<U^{-5.80}\), retaining the preliminary and \((C_*/N)\) terms at \(U^{-7.65},U^{-7.46}\) respectively. Both old-occupation compensators and their actual earlier-hit restrictions are unchanged.

Consequently the general scalar of H28 §1 is \(<U^{-3.20}\), including \(4\cdot10^{12}U^{.61}\omega_b\). This is sufficient for all S uses, and for the unaggregated (C) comparisons in the P branch: only the ordinary slot upper capacity is needed there apart from the separately tested designated endpoints. The ordinary slot's ideal normalized pressure is at most \(F_i(y)/(F_i(y)+\kappa/20)\), with \(\kappa=10^{-39}/4\), and hence has slack at least \(\kappa/40\). The error is \textbf{not} used at this size for the physical pressure, for the aggregate degree, or for the marked tests.

\subsubsection*{2. Full restored compensator at a physical pair}

The only basic hit still requiring a stronger P estimate is the positive primary attachment at a specified permitted normal pair \(y,z\) in Exposure-and-errors (EE) §6. Use the same separation, special and exceptional splits, fixed orientations and stopped upper extensions as in Weighted-spokes (WS) §4 and Paired-bulk §3. Write \(m_a\) for the number of first children of primary \(a\). In this part of the leading formula put \FitDisplay{b_a=N\sum_{w\ {\rm retained\ first\ at}\ a}\pi_w(z\mid y),
 \qquad
       g_a=b_a\,G_i(z) E(y,z),\qquad 0\le g_a\le X^3 m_a .} Here \(\pi_w\) is the ideal conditional law. The sum concerns ordinary first children with \textbf{no} fixed secondary factor. If a permitted term requires an earlier restriction, it is retained or upper-bounded by its nonnegative precursor exactly as in the original upper calculation. In particular keep the extra pin-role guards in Role-local §1 for the mixed comparisons. For an old primary take preliminary upper tags; later erasures can only decrease this test. Use the same ideal insertion for the exceptional restricted laws; a fallback kernel at a forbidden primary contributes at most \(X\) per child on the scale of \(b_a\). Such guest classes can also be bounded separately as below. All the quantities multiplying the current hit are fixed before it is drawn. Center the \textbf{full} positive payments \(g_a 1_{\{r_a=y\}}\), not the normalized \(m_a\) followed by three suprema.

Here is the required absolute compensator check. In each of the old, injection and new classes sum the conditional terms up to and including the contemplated trial, in units of \(N\).

\begin{itemize}
\tightlist
\item
  For old nonhubs use the probability upper \(O_{0,i}(y)/N\) times the old normalizer upper bound, extending to the full predetermined list. Remove the single preliminary slot by the public grouped average in Old-primary §3, with \(b_a/X\) for the bounded coefficient. Do not ask for an average of an adaptively selected sublist or a posterior erasure.
\item
  At a hub inject the actual pins as one block. A single label \(y\) can receive at most one hit in that block. The conditional sum at \(y\) uses the actual injection mean together with \(G_i(z)\) \textbf{inside} (B). At pairs not permitted in the stronger pin relation the pin payment is zero. At permitted pairs the same fixed-host mixed comparison as in EE (E') and Role-local gives its positive ideal upper.
\item
  For a new anchor use Compensated-basic (CB) §1 on Separate-shadow (3) with coefficient \(b_a/X\) and the optional \(G_i(z)\). This is the conditional right side \textbf{before} replacing the hit by its realization. Keep the earlier predecessor restrictions, extend only positive predetermined child lists at reached predecessors, and remove reach indicators after the upper replacements, exactly as in H28. The grouped comparisons and the old-direct smoothing are already available; none uses the present fixed-\(y\) centered estimate.
\end{itemize}

In each case restore the common physical tag once. The resulting positive ideal partial sum is bounded by two: it is a nonnegative subsum of the two-orientation ordinary contribution after the fixed normal density divisor, by (P1) and WS §4. This is a bound on the \textbf{ideal} sum, not a use of the pressure estimate being proved. Indeed each actual ordered first-child term on integrating \(b_a\) against its first marginal is precisely its ordinary edge law. Discarded structural terms, restrictions and formal full-domain replacements use the same separate payments as in that argument. For example at \(y\) the wholly exceptional guest classes in the old conditional comparison are bounded even crudely by \(40X^3 V/N\); a bounded fallback requires no elementary equality on forbidden labels. At a new predecessor the upper denominator excess is multiplicative on the ideal contribution, not on a raw product of suprema. On each of these conditional upper tests all the separate precursor, grouped, normalizer and structural errors are below one in these units; even H28's ordinary coarse control suffices for this latter assertion since only the \textbf{pre-hit} terms enter it.

Thus add a predictable stop at \(10N\) conditional payment per class, per ordered pair. The preceding three calculations exclude this stop on the grouped good events, including the contemplated step. They concern the same stopped run as CB with the additional predictable stops; none conditions a concentration bound on that event. The stopped positive jump is at most \(10X^3 T\), and the conditional variance sum at most \(10^3 X^3 TN\) by multiplying the absolute compensator by the jump bound. The centered deviation \(U^{-3.60}N\) has exponent at least \FitDisplay{U^{-7.20}N/(10^5 X^3 T)>1000v} since \(8-7.20-3(.188)=.236\). This estimate is \textbf{after} restoration. Inserting it into the ordinary upper calculation uses exactly the same ideal contributions and multiplicative excess estimates as before. No reverse comparison for this marked-by-\(G_i(z)\) attachment test is required.

\subsubsection*{3. Incidence, upper and marked scales}

For (G), the primary count in (E') has \(b_a=m_a\) with no slot, transition or physical reciprocal to restore, so the two-sided \(\omega_b\) test suffices. In (C) with \(b_v=d_v\) only the \textbf{sum over all guests} at a fixed label is needed. Center it directly at the grouped scale, as in CB §2 for oriented internal edges: perform the later-secondary replacement first, retain the fixed normal slot in the predictable coefficient, divide the basic weights by \(N\), and use the bounded scaled jumps and squared-range proof with grouped tolerance. This uses a subcase of the two-position coefficient bound, with only one label and a possible first physical factor. Keep the one-sided omissions for individual slot upper bounds distinct from the charged column omissions and signed old restrictions of (G). The two-position internal-edge estimate already uses only the grouped scale. In particular no summation of the coarser individual slot errors is made.

All remaining precursor, structural and actual tag costs are as in H28. The tighter P scalar for physical upper and degree is at most \FitDisplay{4\cdot10^{12}\big(U^{-3.60}+\omega_b+U^{5.5}\omega_g+
 U^{-4.74}+U^{-5.97}+U^{-6.8}
 +8\bar KX^6 U^{-11.4}+U^{-5.80}+U^{-7}\big)<U^{-3.53}
 <a_A/1000 .} For the designated endpoint tests retain only the fractional part of H28 §2. Its error, including pretests and bounded omissions but not matching or repairs, is \FitDisplay{10^4(16\bar K X^2U^{-11.4}+10XU^{-6}+U^{-5})
           <10^{-1100}.} The initial mass of each nonnegative test is below \(10^{-82}N\): its ideal row is \(\le2\lambda_+ p N\) and its ideal column is \(\le2\lambda_+^2N\), where \(\lambda_+=8\cdot10^{-43}\) and \(p\le33\lambda_+^2\). The paired zero and collapsed-bit rules are unchanged. A preliminary deletion \(<N^{-400}\) per atom contributes less than \(2KN^{-398}\) in unscaled units. The actual slot tests therefore qualify for Rare-marked-slots, since each uses at most \(N\) distinct slot tokens with payment in \([0,1]\). Together with Receiver-27 §3 the resulting error is \FitDisplay{10^{-1100}+10^{-891}+10^{-888}+N^{-300}
       <10^{-887}<\Gamma\sigma_{1,-}^2\delta_-^2/100.}

\subsubsection*{4. Remaining sizes}

Use the PSH/H28 actual supplies and structural comparison without change, including \(Y_{\rm env}=X^4\) only in the upper condensation. The new raw-spend bound is \FitDisplay{10U^{-11}+2\zeta+8YX^3\eta+2\nu+2U^{-3.55}
   <10^{-794}<a_A/100.} Thus \(\Delta(H_A\triangle Q)<4a_A N\), with the same physical, paired-index and quota comparisons. In (DE), \(P_0,P_1<U^{8.22}v,\ E\le V,\ H\le U^{-6}N,\ R_q\le8V\). Here \(P_0 E/N\le U^{21.47}N^{-.9978}<U^{-5.46}\), \((.5-.00070)27>8.22+1+3/224,\ P_1<cN/v\), \(8U^{11.22}N^{-.99930}<U^{-2}/10^4\), and \(10^4(R_q+2)/\delta_-<N^{.6}\). Again \(10^6N^{.6}<10^{-2070}N\), and the squared smaller deviation divided by \(100N\) exceeds \(10^{1900}\). Use the actual \(R\), prelisted sign comparisons and separate deterministic \(N^{.7}\) errors as in H28. The paired path floor \(N-1>10^{4900}\) remains satisfied; for S use the separate \hyperref[src:S-whole-run]{S-whole-run} bound with unchanged raw requirements, not the older \(10^{6240}\). This proves only the scalar and endgame transfer on the stated inputs. \(\square\)
\subsection{Stopped Charges and Marked Receivers at Height 28}\label{src:Height-28}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-28.md}\par\smallskip\noindent\emph{Stopped charges and marked receivers at height 28}\par\smallskip
Use \hyperref[src:Paired-small-heights]{Paired-small-heights} (PSH), \hyperref[src:Scalar-29]{Scalar-29}, \hyperref[src:Direct-support]{Direct-support} and their underlying first-crossing, pressure and paired laws. Set \(U=10^{224},\ x=9,\ N\ge U^{28},\
 v=\log N\le N^{.00070},\ T=U^{-9}N/v\), \(4.70\le j\le4.735,\ \eta=U^{-j},\ e=\eta/1000,\
 K=\lceil100/\eta\rceil,\ \zeta=10^4\eta\). Retain \(\bar K=\lceil100U^5\rceil\) only in numerical message heights. In \textbf{both} laws the three physical auxiliary colors each have actual probability \(1/Y=10^{-120}\), drawn from the mutable supply; keep PSH's \(X=8.5\cdot10^{41},\
 a=10^{-783}\), pin inflations as in PSH with their actual winning estimates, and all PSH paired stock. Use the real stopped, prefix, public and geometric tests of Direct-support, and require a separate matching with tolerance \(\nu=U^{-4}\) for the PSH tests (including signed endpoint, weighted missed, and missed guest-position tests), its prescribed distinct-atom comparisons with \(\Pi\le U^{4.8}\), and the predictable repair inputs of \hyperref[src:Predictable-repair]{Predictable-repair} (PR). The charge threshold in PR §3 is \(U^{-3.75}N\), so allow \(2U^{-3.75}N\) actual new-position charge. No use of (R).

\subsubsection*{1. Link charges do not require a tiny centered basic hit}

Use \(\omega_b=U^{-4.40},\ \omega_g=U^{-11.5}\). In particular \(\omega_b\) is \textbf{larger} than \(\eta\); change the link argument of Scalar-29 §1 as follows. For each of the link-degree-plus- occurrence classes at a fixed host, test the nonnegative actual charge, with at most \(5\eta N\) per guest and \(10T\) per single hit. These are the original link classes, not all the ordinary mass at a meeting. The latter is treated separately by \hyperref[src:Late-secondary]{Late-secondary} (LS). In particular the charge is bounded by the number of original incidences and one occurrence, also for free pins; a single injection block can contribute just one hit. An old class has conditional sum \(\le40\eta N\) by the \(4/N\) bound.

For a new class use the \textbf{conditional} calculation of \hyperref[src:Compensated-basic]{Compensated-basic} (CB) §1 on the right of Separate-shadow (2), including meetings as in Scalar-29 §1, with \(W_i=1\). Specifically the scaled total of (3) is evaluated on the deterministic child lists at each reached predecessor, retaining earlier-neighbor compatibility and the possible extra old factor. Remove the indicator of reaching a predecessor only after his nonnegative upper replacement. Thus no term requires a realized fixed-host hit estimate at a new draw. The earlier old terms have the independent preliminary smoothing and (DS) costs, while for a free pin the only extra comparison is its one direct tag with exterior multiplier at most \(2X\) (a free pin is not on a two-old interval). For the injection class itself use the unmodified (B) comparison. In these upper comparisons the denominator excess \(20XY^2\zeta\) multiplies the ideal mass and the additive errors are below \(\eta/100\), since \FitDisplay{4\cdot10^{12}\big(U^{5.5}\omega_g+U^{-6.05}
  +2XU^{-5.505}+U^{-5.97}+U^{-6.8}+U^{-7}\big)<\eta/100.} Here the single direct comparison is \textbf{not} the full restored pin pressure, and the link comparison uses neither a designated endpoint omission nor an additional normal slot. Thus for \(T_b\le10\eta\) the conditional bound \(3T_bN+\eta N/100\) fits \(40\eta N\) for each class.

Use a predictable stop before that last bound would be violated, retaining all original first crossings as in CB. The grouped calculation includes the contemplated hit, so rules out the predictable stop on its own good event. Prior to it the chord at scale \(10T\) bounds a \(100\eta N\) charge crossing by \FitDisplay{\exp\!\left[-(100-40(\mathrm e-1))\eta N/(10T)\right]<N^{-1000}} per test. This estimate is for the stopped process, not a conditional law given good future tests. The same original sum below \(\zeta N\) follows. In the general basic classes keep CB's absolute \(400N\) proxy (the crude meeting cost \(72e\,3XU^2<1\) here suffices); no realized link estimate at tolerance \(\omega_b\) was used in proving the charge cap.

For general tests the basic Bernstein exponent is at least \(10^{-5}U^{.20}v\). Grouped tests and LS have exponents \(>N^{.16}\), since \(23+5/224\) and \(14+2+12(.188)+5+6/224\) are below \(.84(28)\); \(10^3UX^6 K/T<U^{-11}\). With \(V=U^{14.25}N^{.0015},R_h\le V\), the old reversal \(3(T/N)V(V+R_h)/N\le6U^{19.5}N^{-.997}/v<U^{-8.40}\). Use \(3T|F|/N<U^{-8}\) and the same two old-occupation compensators \(40(V+V_0),400B_0\) as in Scalar-29. Its old supplementary expression, replacing \(U^{-9}\) there by \(U^{-8}\), is still below \(U^{-5.80}\). With (DS) at \(U^{-5.97}\) this gives total restored scalar \FitDisplay{4\cdot10^{12}\big(U^{.61}\omega_b+U^{5.5}\omega_g+U^{-4.74}
 +U^{-5.97}+U^{-6.8}+8\bar K X^6 U^{-11.4}
 +U^{-5.80}+U^{-7}\big)<U^{-3.65}.} It fits \(a/1000\), but is not the accuracy used for (P3).

\subsubsection*{2. Marked positions, including missed atoms}

Use Matched-spokes §4 and the actual crop in Path-tilt §1. A designated endpoint is a leaf at the sampling stage, neither first nor special, with an ordinary nondesignated parent. Its last transition is exactly \(1/N\); the ideal one-site answer on a legal label \(y\) is \(G_i(y)/N\). In the prescribed one-site calculation the transition multiplier at that site is one. The incoming physical tag is averaged at the variable parent, just as in the main message calculation. There is no fixed primary or secondary factor to restore, even at an exceptional primary. The error per position and label is therefore bounded by \(8\bar K X^2U^{-11.4}/N\). The row omissions at prescribed names and the summed column omissions at actual primary, secondary and earlier-neighbor images use Direct-support's unweighted sparse and grouped fixed-ball tests, as in Matched-spokes; charge also the preliminary \(C_*/N\le U^{-7.46}\). The remaining raw one-slot and bounded-coefficient pretests of Paired-bulk §§3--4 retain their own accuracy (we may use \(U^{-5}\) here). Equal paired bits are reduced to one bit, and a contradictory endpoint/required vacancy is exactly zero. None of these comparisons uses an ungrouped hit at a prescribed primary. Apply the separate signed matching tests at error \(\nu N\).

A row has at most \(\nu N\) marked positions in missed atoms by the guest-position bound. For columns add the following test during PR §3, still stopping at its original crossings. There are at most \(\lambda_+N\) marked guests, so at most \(\lambda_+\nu N^2\) such positions to place. For fixed \(y\), a marked child of \(w\) can hit \(y\) with step probability at most \(2X I_w(y)Z(r_w,y)/N\), since the only incoming edge is from \(w\). Indeed \(I_w(y)=1\) is necessary by the \textbf{backup} separation law. Before placing \(w\), the conditional expectation of \(I_w(y)Z(r_w,y)\) on an entered step is at most four by the additional-tag estimate of PR §3, with zero for unentered steps. Hence already before starting an atom each of its marked positions has conditional hit probability at most \(8X/N\), by iterated conditioning, not by conditioning on completion. The charge at \(y\) from the atom is at most one by injectivity. Its total conditional-sum bound over atoms is \(8X\lambda_+\nu N=5.44\nu N\). The unit chord gives failure at most \(\exp(-90\nu N)\) for exceeding \(100\nu N\), enough to sum over \(y\). All actual signed raw tests are dominated by these absolute repair counts. Including rounding, the resulting marked error in units of \(N\) is at most \FitDisplay{10^4(16\bar K X^2 U^{-11.4}+10 XU^{-6}+U^{-5}+\nu)
 <10^{-890}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .}

\subsubsection*{3. Finite-height ledger}

The counting and spoil inequalities of PSH §2 still hold by Direct-support §1; \(B_0/N,K/T<U^{-13.9}\). Keep \(Y_{\rm env}=X^4\) only for the condensed structural upper comparison. Thus \(2\cdot10^8X^6\zeta<1.2\cdot10^{-789}\). The P small-set and secondary-color comparisons are unchanged. For S now \(X^5<Y^2\) and \(2\cdot10^{14}X^2Y^3\zeta<10^{-590}\); all three offers together are smaller than the mutable supply. For PR, \(T/Y_*>N^{.57}\) even at \(Y_*=U\), and \FitDisplay{XU^2[\nu+2(\nu+2U^{-3.75})]<1/4,\qquad
 2X(10^4+10^5)\nu<U^{-3.75}/10 .} Both PR exponents in PSH are \(>N^{.60}\). The actual spent-raw budget uses \FitDisplay{10U^{-11}+2\zeta+8YX^3\eta+2\nu+2U^{-3.75}
       <10^{-805}<a/100.} Hence the signed degree and spent-raw argument still gives \(\Delta(H_A\triangle Q)<4aN\), with no separate lower conditional pair forecast. All PSH marked, raw, coupled-mask and S allowances follow with §2 above instead of the generic backup term on the marked arrays.

For (DE), \(P_0,P_1<U^{9.22}v\), \(H\le U^{-6}N,\ E\le V,\
 R_q\le8V\). Now \(P_0E/N\le U^{23.47}N^{-.9978}<U^{-4.46}\), \((.5-.00070)28>9.22+1+3/224\), \(8U^{12.22}N^{-.99930}<U^{-2}/10^4\) and \(10^4(R_q+2)/\delta_-<N^{.6}\). Use \(c=10^{-1350}\), \(P_1<cN/v\). The PSH deterministic quota errors \(10^6 N^{.6}<10^{-2070}N\); the squared smaller deviation divided by \(100N\) exceeds \(10^{2129}\). Use the same actual \(R\) and separate deterministic \(N^{.7}\) comparisons there. Finally \(N\ge10^{6272}>10^{6240}\), \(N-1>10^{4900}\). This is the conditional bulk and entrance comparison, not a substitute for the geometry, matching or paired terminal proof. \(\square\)
\subsection{One Lower Hub Height, with the Same Saturation-free Geometry}\label{src:Height-seven}
\noindent\emph{Archival source: }\nolinkurl{proof/Height-seven.md}\par\smallskip\noindent\emph{One lower hub height, with the same saturation-free geometry}\par\smallskip
This changes the exposure in \hyperref[src:Three-scales]{Three-scales} to \FitDisplay{U=10^{224},\qquad x=7,\quad N\ge U^{25},\quad v=\log N\le N^{.0008},
 \quad T=U^{-7}N/v .} The log bound holds at \(10^{5600}\) and improves. Retain its \(4.70\le\alpha\le4.735\), \(K,\bar K,\eta,X,Y=10^{120}\) and actual role, activation, surplus and P/S hypotheses. Allow changes of stock with these same hypotheses; in particular \(X\le U^{.188},\ a_A^{-1}<U^4,\ |F|\le U^{.60}\), the paired convention remains, and changes to the marked stock must still supply the legal raw probes and the absolute coefficient and cardinality bounds in the application. No matching, scalar-stop, receipt or terminal threshold follows merely from this lemma.

\subsubsection*{1. Degree and sparse scales}

In Three-scales §1 use \FitDisplay{B_0,D\le U^{11.754}v,\qquad
 (V_b,V,R_h)=(U^{7.25},U^{12.17},U^{12.14})N^{.0017}.} The same \(q_0,B_0,D\) definitions use the new \(T,x\). The two old caps dominate their branch and full \(U^{.2}q_0v,U^{.2}B_0v\) tests. We still have \(K/T,B_0/N<U^{-13.20},\ e^2T>8K,\ N>100(q_0+1)K^2\), \(D(q_0+2)<N,\ B_0<N/(10K)\), and \FitDisplay{q_0+2U^{.2}q_0^2<U^{-9}N,\quad
 5V+q_0V_b<U^{-9.60}N,\quad V/N\le U^{-12.7875}.} Use the same pilot with \(1000U^{20}N^{-8}<U^{-179}\), \(L+3\le U^{.03}N^{.0001}\), \(603(\ell+1)\le U^{.24}N^{.00008}\) and \(100(L+1)q(\ell+1)\le U^{.64}N^{.00093}\), as \(1.15(.0008)<.00093\).

Replace the initial host threshold by \(U^{-12}\) and use \FitDisplay{\epsilon_0=U^{-11.866} N^{-.0002},\qquad A=U^{12.109}N^{.00030};
 \qquad 4U^{12}+A+2<R_h<V/10 .} Keep \(\epsilon_p,\epsilon_1,A_p,W\) as in Three-scales with the new \(D\). Since \(7.742+11.754+.00110(25)-25=-5.4765\) and the corresponding expression for \(W\) is \(-7.4745\), the conclusions \(A_pD/N<U^{-5.476},\ W/N<U^{-7.474},\ C_*/N<U^{-7.42}\) hold unchanged.

\subsubsection*{2. Public tests and positions}

With the same lists take per-exposure tolerances \(N^{-.0002}\) times \FitDisplay{U^{-11.15},\quad U^{-9.95},\quad U^{-11.20},\quad
 U^{-4.30},\quad U^{-10.60}} in the same order as Three-scales §2. Here the support count in \hyperref[src:Direct-support]{Direct-support} §2 \textbf{is used}. With a full two- or three-direct range at raw exposure the exponent exceeds \(N^{.999}/U^{24.90}>N^{.002}\), since \(2(10.60+1.80)=24.80\). In later exposures their squared ranges sum to at most \(U^{2.23}/N\), using only the already observed direct subcolors. The other remaining lists have range at most \(U^{1.30}\). Thus the largest squared powers including reads are bounded by \FitDisplay{\max\{2(11.15+.564),2(9.95+1.94),2(11.20+.54),
                   2(4.30+4),2(10.60+1.30)\}+.64=24.44 .} The other exponents exceed \(N^{.998}/U^{24.60}>N^{.01}\), with the paired doubling.

For a remaining list with multiple nonraw addresses, \(R\le U^{1.30}\). Then \FitDisplay{10^5R U^{-12}<U^{-10.67},\qquad
 800(L+1)R\epsilon_0<U^{-10.522}.} With one nonraw address the prediction is exact. The actual two-sided omissions \(10^5(100X^5+2X^3Y^2)V/N\) are below \(U^{-11.12}\). These and the summed deviations give \(\omega_g=U^{-10.5}\), restoring the nonnegative three-direct upper exactly as before. The pure direct comparison has \(100UV/N<U^{-11.77}\) omission and keeps \(U^{-11.10}\). Uniform backup has \(100U^4(K+20)V/N<U^{-4}\), so the tests, including the extra physical neighbor, have accuracy \(.01\).

For the main ranges \(R\le U^{.564}, U^{1.94}\) use the same two displayed bias and drift formulas with the corresponding \(R\) and omission \(100R(K+20V)/N\), respectively \(<U^{-12.20}\) and \(<U^{-10.83}\). This gives local errors \(\le U^{-11.08},U^{-9.80}\). The special pin entrance keeps its once-only \(U^{-6.50}\) exception. Thus \FitDisplay{K U^{-11.08}+3U^{-9.80}+U^{-6.50}<\bar K U^{-10.9},
 \qquad \tau_{\rm main}=U^{-10.9}.} The ordinary single and adjacent scopes, all-orders upper bound and separate backup support remain unchanged.

\subsubsection*{3. Pin and final scales}

The two pin exponents in Three-scales §3 exceed \(N^{.008},N^{.01}\), respectively: \FitDisplay{(.999-.0017-.008)25>12.55+12.17,\qquad
 (.998-.0008-.01)25>12.60+11.754 .} All its pin deviation and drift arithmetic is unchanged. In particular retain its \(d_*,U^{-10}\) in Weighted-erasure, since \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.02}\). The initial ideal allowance is now \(10^7U^{4.2}V/N<U^{-8.55}\). This still gives \((\rho_0,\rho_D,\rho_E)=(U^{-5.42},U^{-5.02},U^{-4.80})\), \(2X\rho_D+\rho_0<10^{-20}\eta\), and restored term \(<U^{-4.08}\). All optional-slot pretests, in particular the mixed comparison outside both relations, use the same ranges; the stated pin accuracies are not being used as post-matching assertions about an arbitrary missed set.

The unweighted sparse fraction is \(<10U^{-12.75}\). The fixed-ball expression \(400XY^2[10^6(R_h+1)v+100(V+1)]/N\) is below \(U^{-11.45}\). In (T2) use centered \(U^{-8}N\), exponent \(>N^{.04}\) by \(16+2+6(.188)+4.735+6/224<.96(25)\), with the same final-only \(U^{-6.6}\) budget. Grouped and late-secondary exponents exceed \(N^{.06}\), as \(21+5/224,\ 14+2+12(.188)+5+6/224<.94(25)\). Old smoothing at \(U^{-10.62}\) has exponent \(>N/U^{24.62}>N^{.01}\). Retain preliminary \(U^{-7.65}\) and final \(U^{-5.97}\) in (DS), including the same weighted two-image estimate. The other signed payments use \FitDisplay{3(T/N)V(V+R_h)/N<U^{-7.54},
 \qquad 3T|F|/N<U^{-6.40}.} These are separate errors; no centered basic or final degree tolerance is asserted here. \(\square\)
\subsection{Separate Host Balls and Weight the Old Proposals}\label{src:Host-balls}
\noindent\emph{Archival source: }\nolinkurl{proof/Host-balls.md}\par\smallskip\noindent\emph{Separate host balls and weight the old proposals}\par\smallskip
This replaces the size estimates of \hyperref[src:Short-message]{Short-message} (SM) and \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE), keeping their construction, list domains, abbreviations and two tiers. We prove \textbf{geometry and public comparisons only}, for \FitDisplay{\begin{gathered}
 U\ge10^{390},\quad N\ge U^{105},\quad X,h\le U^{.2},
 \quad h=200/\kappa\ge100\log U,\\
 \xi=U^{-40},\qquad T=\xi N/\log N,\qquad
 \omega=U^{-16},\qquad\tau_{\rm msg}=U^{-22}.
 \end{gathered}} The same comparisons work if the required scalar precision is relaxed from \(U^{-16}\) to \(U^{-14}\). Use the same \(K,\eta,e\), the P-only pin inflation \(1+U^{-7}\) when applicable, and the branch and mask assumptions of WE. In particular \(p_-\delta_->U^{-1}\) in P. As in SM, only \(j\le2\) main-law approximations and the continuation-one estimates for upper bounds and the sequential backup are used. At the backup step, \(1-\tau_{\rm msg}-1/4>1/2\) still suffices. The ensuing propagation of errors, ordinary matching and terminal results must be checked separately.

\subsubsection*{1. An old degree is smaller than the number of marks}

Use \(\log N\le N^{.00013}\), verified at \(10^{40950}\) with slack increasing thereafter. Set \FitDisplay{\begin{array}{ll}
 B_0=7N/(eT)\le U^{45.01}N^{.00013},&
 D=\lceil4Ke^{-2}\log N/\xi\rceil\le U^{60.1}N^{.00013},\\
 V_0=U^{45.225}N^{.0004},& V=U^{45.85}N^{.0004},\\
 A=U^{27.3}N^{.0004},& W=U^{19.1}D N^{.001}.
 \end{array}} Crucially \(B_0D/N\) need not be small. The hull here was formed from at most \(q_0=3N/T\) initial marks, before any degree-two positions are added or promoted. Every vertex of that hull has at most \(q_0\) neighbors in it: each incident direction contains a different initial mark. All old skeleton edges lie in it. In particular only \(q_0\) incident neighbors of a hub can be lost to the old skeleton. Since \FitDisplay{q_0+2<2N/D\le e^2T/(2K),\qquad e^2T>4K^2,\qquad B_0<N/(10K),} ME's proof gives \(w_j\ge e^2T/K-q_0-2\ge2N/D\) for every hub \(j\), including the promoted ones. This also applies to the additional low test in Side-exits.

Use both WE §1 caps. The occupied labels and pair conflicts in the sorted placement now cost at most \(B_0+2q_0U^{.2}B_0<\omega N\), not a multiple of \(B_0^2\). Therefore the same prefix and low-outlier proof applies. Keep the public \(F\times F\) rule. The number of exceptional guests is below \(V/100\); their union of hub labels need not be used as a forbidden physical neighborhood. When the nonhub assignments are made, retain WE §3's cap \(U^{.2}B_0\log N\). Counting even the crossing step, the total old occupancy plus old degree at each host is below \(V_0/10\), for both hub and nonhub contributions together. We use \(V\) when a count may also include exceptional guests. At a placement with \(j'\) earlier neighbors the exclusions are at most \FitDisplay{3V+j'V_0\le3V+q_0V_0<U^{-19.6}N .} The original point bound \(4/N\), cap stop and total changed-proposal bound \(H=800V^2\) including the parity allowance are valid by WE. The last bound is only for the parity calculation, \textbf{not} for smoothing a product at actual labels.

\subsubsection*{2. Centered products with the actual modifiers}

Use WP initial adjacency and \((P^2)_{ab}\ge U^{-40}\), then WE's two realized tests with \FitDisplay{\varepsilon_0=U^{-26.3}N^{-.0002},\qquad
              \varepsilon_1=U^{-18} D^{-1}N^{-.0002}.} The same bounds on \(q,L,\ell\) give \(L+3\le U^{.03}N^{.0001}\) and \(100(L+1)q(\ell+1)\le U^{.9}N^{.00017}\), since \((\log N)^{1.15}\le N^{.0001495}\). Thus the added degrees are \(<A/10,W/10\), respectively. The full smaller relation has degree below \(V/10\). On \textbf{host-host pairs} its degree is at most \FitDisplay{R_h=U^{40.1}N^{.0004},} because the initial adjacency is bipartite between guests and hosts. This includes equality. The larger relation acts only on the colors specified in TP.

We give the range details. As in PT take all fixed-address factors outside the public replacement, and group absolute majorants as well as signed terms. No normalized tag is included twice. The following absolute group bounds are \textbf{before} division by \(N\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The main messages cost at most \(X^5U\le U^2\), backup messages \(U^4\), direct means \(2U\), as in SM. The remaining nonpin groups cost at most \(U^8\). To see the latter refinement, in the anchor-variable averages the at most two earlier direct factors and at most one further physical factor cost \(U^3\), with a shadow tag at most \(X\). The pivot density is at most two, and the conditional single or joint modifier at most \(X^2\). The other, guest-variable groups have at most two slot factors at cost \(X^2\) and can retain even the \(100U^6\) coefficient bound of WE. Raw multipliers cost one. For the terminal nonpin stars the masks and physical terminal indicators cost one, with any ordinary slot bounded by \(X\). Absolute values of the prescribed extra marks are at most one.
\item
  For pin groups use \(U^{1.1}D\) pointwise, \(U^{1.1}\) at raw means. Here is the sharper accounting. In a one-hub average at \(t\), cancel the factor \(O_j(t)\) against the denominator of the normalized pin indicator: the actual factor with the normalization \(1/N\) put back is just \(I_j(t)/[(1+\eta')w_j]\) (use \(\eta\) in S). The modifier is either an incident direct tag of cost \(U\), or a one- or two-position conditional density bounded by \(X^2\) with at most one incident normal tag of cost \(X\). It is \textbf{not} the product of the direct tag and the two-position modifier: the direct average is for the predecessor, not an ordinary position. At a fixed incoming target \(y\), after this same cancellation use (WE)'s \(g'_y(i)\): at most \(100s_j\) basic mass at the pins of \(j\), times \(X\) for the primary coefficient, and at most one further slot tag of cost \(X\). For the unary majorants the latter two are not required. Other factors already fixed are not in this variable sum. This accounts for the extra-slot version in RN as well. At a given slot the sum of entry predictions is at most one, so the same range applies during the merged layers; at raw means use the protected-density bound \(5w_j/N\) and \(\sum_{j\in i}s_j\le N\). Terminal pin groups may use the original bound \(U^2\) at every layer by TP §3's multiplicity cancellation; they use \(Q_0\), not \(Q_1\).
\end{enumerate}

The initial raw discrepancy for nonpins is at most \(10^5U^{8-40}\) by WP, and raw pin products factor as before. For realized drifts multiply the ranges in 1 by \(800(L+1)\varepsilon_0\), and the nonterminal range in 2 by \(800(L+1)\varepsilon_1\). The resulting errors are respectively \(<U^{-22.25}\) for messages and direct means, \(<U^{-18.2}\) for remaining nonpins, and \(<U^{-16.8}\) for pins (terminal pins also meet this last bound).

Use per-exposure tolerances \(U^{-22.4}N^{-.0002}\) for the messages and direct means and \(U^{-16.5}N^{-.0002}\) otherwise. Use the read counts \(12V\) at raw means, 4 at pilot and \(3U^{.9}N^{.00017}\) thereafter. The read-Hoeffding exponents for nonpins and raw pin means exceed \(N^{.999}/(U^{54}V)>N^{.04}\); the largest squared cost in units of \(U\) is \(44.8+8=52.8\). For pin groups after the raw step keep the stopped first-moment argument of TP §3. Take the auxiliary sum with the other factors removed and deterministic nonnegative majorants, keeping the ideal conditional coefficients. Its raw total is at most \(U^{.6}\): one-hub modifiers at most \(X^2\), guest modifiers at most \(100X\) times the unmodified \(s_j\) weights, and the bounded terminal lists of underlying mask coefficients. The same argument covers the unary list with no modifiers. Stop at \(2U^{.6}\). The sum of conditional expected absolute values with the remaining factor restored is at most \(2U^{1.6}\), since that factor costs at most \(U\) (terminal masks are unnormalized). Thus \(U^4 D/N\) bounds the variance sum, also for terminal products and the auxiliary lists. The read-Bernstein exponent exceeds \(N^{.998}/(U^{39}D)>N^{.04}\). Pilot clipping and the stopped comparison are otherwise unchanged. No auxiliary threshold is hit on simultaneous success. These estimates give pre-omission precision \(U^{-22.2}\) for the messages and direct means and \(U^{-16.4}\) for the remaining groups.

\subsubsection*{3. Sparse changes and old proposal smoothing}

Use the full weighted erasure argument of WE §§3--4. With \(d_*=U^{-32}N^{-.001}\) its pilot comparator \(20qU^{.2}B_0/N<d_*/10\) and \(d_*N/D>N^{.1}\), so the same moments still suffice. The sharper multiplier in §2 gives for the late changes \FitDisplay{10^5 U^{1.1}(U^{-30}+AD/N)<U^{-16.4}.} Here \(27.3+60.1+1.1+.00053\cdot105=88.55565\), before the constant. Public losses are still assessed at the \textbf{ideal} coefficients, at most \(10^5U^{12}(30U^{.2}V)/N<U^{-46}\). Terminal pin groups may count lost terms directly as in WE. Other nonpin changes cost at most \(10^5U^8(V+W)/N<U^{-17.6}\). For main messages use \(100U^2[W+(K+20)V]/N<U^{-23.6}\); for backups use \(100U^4(K+20)V/N<U^{-44}\), since there are no extra \(Q_1\)-bans. The same direct means cost at most \(100UV/N\). These give the required message and pin comparisons before substituting actual injection denominators.

The global change count \(H\) is too crude to insert into (DS). Instead, fix each of the deterministic structural lists there. Write \(a_v\) for the sum of its unsigned \textbf{basic} masses over terms involving old occurrence \(v\) in a direct factor; if a mass uses the supplementary multiplier \(b_a/m_a\le X\), charge that factor separately. There are at most two such occurrences per term, and the basic totals are at most \(10N\) per guest. Hence \(a_v\le10N,\ \sum_v a_v\le40N^2\), using absolute majorants independent of the proposals. The same bounds hold using the underlying structural groups before deleting any indicators of eligibility.

\begin{itemize}
\tightlist
\item
  The proposal for \(v\) must change with conditional probability at most \(2(3V+q_0V_0)/N<2U^{-19.6}\) up to the cap. The total \(a_v\) of changed proposals is at most \(U^{-19.5}N^2\) with simultaneous high probability: the compensator is bounded by \(80U^{-19.6}N^2\), and the exponential moment at \(1/(10N)\) suffices.
\item
  At any host \(t\) the total \(a_v\) on actual old nonhub assignments there is at most \(1000 N\log N\) with simultaneous high probability. Use compensator \(160N\) from the \(4/N\) point bound and the same moment (increasing 1000 to \(10^5\) for the full polynomial union). Thus the actual direct tags at a fixed \(y\) changed by \(Q_0\) or by occupied pairs affect at most \(10^6VN\log N\) basic weight, \textbf{even if} those partners are selected after the placements. Use the latter, larger cap throughout. No estimate conditional on the final forbidden count is used.
\end{itemize}

Restoring the old direct factors and the independent proposals now costs at most \FitDisplay{10^4 X^3 U^2\left(U^{-19.5}+10^6 V\log N/N+W/N\right)
                   < U^{-16.8}} in (DS). This pays the two slots, the possible additional multiplier, both direct factors, the marginal bound, and the suppressed whole slot groups. Continue with the independent proposals and direct means as in WE, with tolerance \(U^{-22}\) in the independent guest averages: a whole guest has range at most \(100X^3U^2/N\), so the exponent is above \(N/U^{50}\). Substitution of the two direct means costs at most \(1000X^3 U^2 U^{-22}\) and the final slot-only test uses §2. These bounds fit the scalar tolerance and do not affect the earlier rejection law.

In the prespecified small-ball and dropped-group charges of SS §3, the former \(100(V+1)^2\) counts can be replaced by \FitDisplay{100(V+1)(R_h+1)+8N/T .} Indeed a neighborhood \textbf{of hosts} at a fixed host has at most \(R_h\) names, each with old multiplicity below \(V\); forbidden guests alone cost at most \(V\) guest groups, not \(V\) occurrences per guest. The later fixed-set bounds on new or pin placements need only the size of this same host set. Saturated partners keep their own bound as before. In particular \(400XU^2\) times the display divided by \(N\) is below \(U^{-16.7}\), since \(45.85+40.1+2.2+.0008\cdot105=88.234\). The adaptive entropy estimate is separate. The ordinary per-step geometric loss from the old placements, occupied labels and the near-ball and saturated constraints is below \(U^{-15}\) in fraction, as required in Matched-spokes. This does not include the distinct \(\zeta\)-terms there.

\subsubsection*{4. Do not discard every pair sharing a guest}

For the raw upper graph in RN §1 it no longer suffices to charge all pairs sharing a guest or all of \(Z\times Z\). Use the following smaller deterministic discard. As in WE §1, away from \(F\times F\) the formal full-domain pin intensities in both directions of a pair are nonnegative. Let \(l_{yz}\) be the sum of \textbf{unmodified base} intensities missing due to initially forbidden entries in either direction, before raw protections, at a pair with no public physical ban. Do not include inflation or the restricted-law normalization in \(l\). We have \FitDisplay{\sum_z l_{yz}\le100UV .} Indeed, in the outgoing direction at most \(10V\) targets are forbidden for each hub at \(y\) by its own guest's public slot and exceptional restrictions; the sum of \(w_j/N\) over these hubs is at most one. In the incoming direction there are at most \(10V\) forbidden guests at \(y\), and for each the sum of \(w_j/N\) over its hubs is at most one. The common multiplier \(U\) bounds the absolute formal densities even on forbidden entries, by JP §1 and the stock margins. All originally played hub edges and forbidden physical pairs are charged separately as public bans. This argument does not assume a guest with several hubs has small total pin weight.

Discard only the public physical bans and \(l_{yz}>a_A/2\) for this upper comparison. Besides the previous per-name bans this costs at most \(200UV/a_A\) partners at each host. At every remaining pair, the restriction error is at most \(100U^4 V/N\) as in WE, and \(1/N+100U^4 V/N<a_A/2\) when \(1/a_A\le U^{20}\). Nonnegative inflation helps, so \(v_f\le r(y,z)+a_A\). Thus RN §1's independent uniform coupling works unchanged. This discards pairs \textbf{only from the comparison}, without altering a pin or resource color. The total sparse count per host including the new exceptions, actual erasures and suppressed colors is at most \FitDisplay{C_*=10^3UV/a_A+10W<U^{-25}N .} In S no such extra comparison is needed, and use \(10V+10W\) instead. There is no \(V^2\) term in either bound.

The supplementary two-sided pressure comparisons of TP §5 (including the extra single-slot test) use \(10^5U^{12}C_*/N<U^{-12}\) for the integrated losses in (R): each omitted physical pair is discarded once per row, every exceptional or suppressed slot has the previous row and column counts, and (T2) and the weighted extra-slot correction keep their previous row and column proofs. The (T2) term alone is at most \(100U^6W/N<\omega/100\). These comparisons assert no uniform lower bound on a suppressed term. In particular the change here is to the deterministic \textbf{pair count}, not to a signed averaging step on a future-selected family.

In P take \(P_0,P_1\le4V,\ E_{\rm erase}\le V,\ H=800V^2,\ R_{\rm mask}\le4V\) as in WE. Here the total change count really is sufficient: \FitDisplay{2H+4V^2<p_-\delta_-N/1000,\quad p_-\delta_-N/(10^5V)>N^{.5},
  \quad4V+8V/\delta_-<N^{.7}.} Also \(4V<a_A N/100,\ 400V<cN/\log N\) if \(1/a_A,1/c\le U^{20}\); the Hall comparison in TP §6 follows from \(p_-\delta_->U^{-1}\). All these comparisons have increasing slack above the stated floor. This completes only the geometry, public projections and sparse costs. \(\square\)
\subsection{Restore Normalized Pin Averages at Their Ideal Mass}\label{src:Ideal-pin}
\noindent\emph{Archival source: }\nolinkurl{proof/Ideal-pin.md}\par\smallskip\noindent\emph{Restore normalized pin averages at their ideal mass}\par\smallskip
This is an exposure refinement of \hyperref[src:Host-balls]{Host-balls} (HB) for the \textbf{same} bulk positions, pilot predictions, weighted erasures and scalar comparisons. Its smaller separate precision applies to the \textbf{public pin averages}, not the actual injection martingale. Take \FitDisplay{\begin{gathered}
 U\ge10^{335},\quad X,h\le U^{.2},\quad h\ge100\log U,\qquad
 N\ge U^{87},\quad \xi=U^{-31},\quad T=\xi N/\log N,\\
 \omega=U^{-13},\qquad \rho_{\rm pin}=U^{-10},\qquad
 \tau_{\rm main}=U^{-21}.
 \end{gathered}} Retain all other kernel, mask, structural and terminal hypotheses of HB, except that the pair saturation comparison may now use \(8NK^2/T\) in place of \(8N/T\) (e.g.~for cap \(T/K^2\)). Use the same one- and two-position main formulas; higher orders use only the upper estimate of TM §3. For sequential backup the continuation-one sum need only be within \(1/100\) of one. The other scalar, ordinary matching, stock and terminal calculations are separate requirements.

\subsubsection*{1. Heights and degrees}

We have \(\log N\le N^{.0002}\) at the stated floor and above. Take \FitDisplay{\begin{array}{ll}
 B_0\le U^{36.013}N^{.0002},& D\le U^{51.1}N^{.0002},\\
 V_0=U^{36.25}N^{.0005},& V=U^{36.95}N^{.0005},\\
 A=U^{24.5}N^{.0005},& W=U^{12.5}D N^{.001}.
 \end{array}} Here \(B_0,D,q_0,K,e\) have HB's definitions. Then \(D(q_0+2)\le4U^{82.1}N^{.0004}<N\); \(B_0<N/(10K),\ e^2T>4K^2,\ 40K^2T<\eta N/10\). It is again the old degree \(q_0\), not \(B_0\), that pays the loss at a hub. Retain the \(U^{.2}\) caps: \(U^{.2}B_0\log N\) is below \(V_0/100\), and the exceptional guests number at most \(2U^{.2}B_0\cdot100/\kappa^3<V/100\). The sorting conflicts cost less than \(\omega N\); \(3V+q_0 V_0<U^{-19.6}N\). Thus all the original prefix comparisons and the quantitative change count on delayed old proposals, including the weighted calculation of HB §3, apply.

Use WP initial \((P^2)_{ab}\ge U^{-33}\) with the same adjacency rule, and realized overlap thresholds \FitDisplay{\varepsilon_0=U^{-23.4}N^{-.0002},
       \qquad\varepsilon_1=U^{-11.35}D^{-1}N^{-.0002}.} From \(100(L+1)q(\ell+1)\le U^{.9}N^{.00023}\) as in WE, \(L+3\le U^{.03}N^{.0001}\), the full additions are below \(A/10,W/10\). The total smaller degree is below \(V/10\); the smaller host-host degree is at most \(R_h=U^{33.1}N^{.0005}\). No length-two neighborhood in a graph of degree \(D\) is being counted here.

\subsubsection*{2. Exposure}

Use the actual ranges of HB §2. In units before \(1/N\), use \(U^2\) for the main messages and the one-direct means, \(U^4\) for sequential backup, \(U^8\) for other nonpins, and \(U^{1.1}D\) (raw: \(U^{1.1}\)) for pins, retaining also TP §3's terminal pin range \(U^2\). Choose the following tolerances per exposure, all with the further factor \(N^{-.0002}\): \FitDisplay{U^{-21.3}\ \text{(main messages and direct means)},\quad
 U^{-13.5}\ \text{(backup and remaining nonpins)},\quad
 U^{-10.3}\ \text{(pins)} .} The raw-product bias is bounded by \(10^5U^{8-33}\) and the normalized pin factorization is unchanged. For overlap drift use \(800(L+1)\) times range times \(\varepsilon_0\), except for nonterminal pins which use \(\varepsilon_1\). This gives errors below \(U^{-21.35}\), \(U^{-15.3}\), \(U^{-10.2}\), respectively. The read-Hoeffding exponent for nonpins and raw means is at least \(N^{.999}/(U^{47.5}V)>N^{.02}\), since the largest squared exponent is \(2(21.3+2)=46.6\). The stopped pin variance sum of HB is still \(U^4D/N\), giving read-Bernstein exponent above \(N^{.998}/(U^{27}D)>N^{.09}\). The auxiliary and preliminary clipping arguments are unchanged, including the order of conditioning. All pre-omission errors are below \(U^{-21.2},U^{-13.4},U^{-10.15}\), respectively.

For the weighted erasures of WE §3, retain \(d_*=U^{-32}N^{-.001}\): \(20q U^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\). The new late erasure allowance is \FitDisplay{10^5U^{1.1}(U^{-30}+AD/N)<U^{-10.2}} since \(24.5+51.1+.0007\cdot87+1.1+5/335<76.8\). Public pin costs are below \(U^{-35}\) by the same weighted ideal counts as WE. The other nonpin omissions cost at most \(10^5 U^8(V+W)/N<U^{-15.2}\). As in SM charge \FitDisplay{100U^2[W+(K+20)V]/N<U^{-21.2}} at an ordinary message; backup uses only \(100U^4(K+20)V/N<U^{-35}\), and the direct means only \(100UV/N\). In particular \(W/N\le U^{-23.2956}\). Thus all main-message tests meet \(\tau_{\rm main}\). In backup the error after geometry is below \(U^{-13}\), before the separate occupancy and saturation costs in the sequential algorithm.

Use HB §3's (DS) calculation: weighted proposal changes and label hits have the same compensators with \(V_0,V\) above, and the displayed change costs less than \(U^{-16.8}\) here too. In the independent guest averaging use tolerance \(U^{-17}\); the exponent exceeds \(N/U^{40}\). The direct means and the eventual slot-only tests have the precision just proved. For earlier-neighbor and prespecified-ball charges we have \FitDisplay{400XU^2\,[100(V+1)(R_h+1)+8NK^2/T]/N<U^{-14.5}} by \(36.95+33.1+.001\cdot87+2.2+5/335<72.5\) and \(8NK^2/T\le U^{51.1}N^{.0002}\). Saturated-partner exclusions and the other geometric fractions are below \(U^{-15}\) before the multipliers. The larger partner allowance merely replaces a small-set size in the separate adaptive estimates: it is also \(<10\zeta N/Y^2\) for \(Y\le U\). This does not use a statement about the absolute number of links at a given pair beyond the chosen saturation rule.

\subsubsection*{3. Actual absolute pin mass}

The preceding pin estimates, including the absolute lists and unary normalizers, have error below \(\rho_{\rm pin}\) with the \textbf{deterministic} divisor \((1+\eta')w_j\) (or \((1+\eta)w_j\) in S). The following improvement to item 4 of \hyperref[src:Restored-factors]{Restored-factors} explains why this precision can be used. A factor at an already specified address outside the variable sum stays outside it.

\begin{itemize}
\tightlist
\item
  In a one-hub average at a variable host \(t\), the signed modifier after the pin factor is bounded by the nonnegative direct tag \(D(t,y)\), or by \(X^2\) times the possible normal tag \(E(t,y)\), or by the corresponding bound without the extra tag (see HB §2). Use the \textbf{averaged} absolute majorant. With the deterministic divisor, the sums of the pin indicators alone, or with a fixed extra direct or normal tag, are each at most two: the ideal sum is at most one from the normalized hub density, and the public error is \(<\rho_{\rm pin}\). This assertion with an extra tag is used only for admissibly separated fixed names, exactly when TP §5 calls for that product. In particular the worst direct cost \(U\) is not needed on the normalizing correction.
\item
  In the guest-variable unary estimate (B) at a fixed \(y\), with or without \(G_i(z)\), the absolute ideal sum is at most \(100X\) by the \(10N\) basic mass per guest, \(2N\) guests, the bound two on \(O_j\), and the optional coefficient \(b_a/m_a\le X\). Again use the full absolute test with \(G_i(z)\) if present, not its range bound. Terminal raw factors cost at most one. For the larger-relation suppressions the upper estimates may restore the factor and the integrated losses are separate, as in TP §5; deletion never increases a positive majorant.
\end{itemize}

It follows that the denominator substitution and public replacement combined cost at most \(10^3 X^2 \rho_{\rm pin}\) per such scalar sum: use the relative adjustment \(\le2\rho_{\rm pin}\) times the actual absolute majorant. This remains valid when the summands concentrate on very few hubs. Including the \(2X^5U^2\) outside factors of the restored ledger gives at most \(2\cdot10^3 X^7 U^2\rho_{\rm pin}\), or \(10^{12}U^{3.4}\rho_{\rm pin}<U^{-6.5}\) even with the same replication allowance. This only sharpens the public pin term; other stopped and message restoration costs must be checked independently. The unary (B) preconditions for the independent injections, prespecified-ball tests and cap-hit proof still hold because their positive upper majorants use the same bounded expectations. The actual injection martingales retain \(\omega\), not \(\rho_{\rm pin}\).

\subsubsection*{4. RN and terminal masks}

Use HB §4, retaining its deterministic intensity discard and \emph{not} discarding all pairs sharing a guest. The count satisfies \(C_* \le10^3UV/a_A+10W<U^{-23}N\) if \(1/a_A\le U^{20}\); in S use the same bound without the \(1/a_A\) term. The two integrated pressure deficits have additional normalized cost at most \(10^5 U^{12}C_*/N<U^{-10}\), while \(100U^6W/N<\omega/100\) still covers the (T2) term. The actual count bounds now give \(V^2/N\le U^{-13.013}\). Hence the four delayed-mask parameters and all their checks in HB §4 hold: \(2H+4V^2<p_-\delta_-N/1000,\ p_-\delta_-N/(10^5 V)>N^{.5},\ 4V+8V/\delta_-<N^{.7}\), and \(4V<a_A N/100,\ 400V<cN/\log N\) at the same \(p_-\delta_->U^{-1},\ 1/c<U^{20}\). The parent Hall comparison follows directly as before. This completes the public geometry and stated pin normalization only. \(\square\)
\subsection{A Projection Charged to a Uniform Output Index}\label{src:Indexed-drift}
\noindent\emph{Archival source: }\nolinkurl{proof/Indexed-drift.md}\par\smallskip\noindent\emph{A projection charged to a uniform output index}\par\smallskip
This is an exposure lemma, not a matching or terminal lemma. Keep the hypotheses and actual colors of \hyperref[src:Pin-entrances]{Pin-entrances} (PE) with \FitDisplay{U\ge10^{218},\quad 100\log U<h\le X\le U^{.188},\quad
 x=13,\quad N\ge U^{34},\quad v=\log N\le N^{.00058}.} The last bound holds at \(10^{7412}\) and improves. Retain Short-bridges and the two ordinary consequences in its §3. Use \hyperref[src:Two-triangles]{Two-triangles}'s option \textbf{without} the linked-pair saturation test; no actual link, degree, or hit charge is dropped. Require the separate calibration, scalar and terminal estimates at the relaxed scales below.

\subsubsection*{1. Averaging rather than taking a union}

In \hyperref[src:Realized-layers]{Realized-layers} §3 keep the full read bound for concentration, but refine the \emph{drift} test used to add pairs of names. At merge layer \(j\) put \(m_j=q/2^j\). Given the input, each output prediction at a resource address is an average of \(m_j\) functions, one on each indexed output matching. Indeed (L1) averages the indicators with the prescribed multipliers. For a color prediction use its affine formula at the occupancy prediction in each matching. This is in the same range, since \(d_e a^{L-j}\in[0,1]\) and a resource is used at most once per matching. A constant or a missing matching contributes its corresponding unchanged prediction. Include the final thinning and coloring as a stage of size one.

For addresses \(s,t\), at this layer count the indices in which their input positions are at distance at most \(4\ell+12\) in the same paired union. Divide the count by \(m_j^2\); at the final thinning use the prior equal-or-adjacent criterion. Sum these numbers over stages to define \(c(s,t)\). This counts overlap with \textbf{independent uniform index choices} for the two displayed factors, not a new sampling rule for the assignments. For each \(s\) \FitDisplay{\sum_t c(s,t)\le 201(\ell+1)} since a fixed paired union has at most \(100(\ell+1)\) relevant addresses and \(\sum_j1/m_j<2\). At any stage expand each product of predictions as an average over independently indexed factors. The summands with no overlap have conditional expectation the corresponding product of the conditional means for those indices. On all other summands pay twice the original range, bounded after taking the index average by the sum of the pair costs times twice that range. This also works for sums of distinct entry indicators at the same slot against different coefficients: take the same output index on the \textbf{one} slot factor, and use its original grouped bound, since even in that one matching at most one entry can occur. There is no assertion that the individual index means are the same. Their uniform average is exactly the old predictor.

Thus add \(a,b\) at threshold \(\epsilon\) when \(\sum_y c(\{a,y\},\{b,y\})\ge\epsilon N\). This gives the old drift bound (even its factor \(L+1\) is now spare). As before this is a pathwise estimate on lists retaining the named separation; the concentration event was for \textbf{all} lists. No pilot test, concentration read count, extra raw factor, or conditional activation is changed.

Use PE's same \((\epsilon_p,\epsilon_0,\epsilon_1)\) and take \FitDisplay{(A_p,A,W)=(U^{8.902},U^{13.813},U^{7.18}D)N^{.00030}.} Indeed \(603(\ell+1)\le603000h(\log U)^2 v^{.10}<U^{.240}N^{.000058}\) by the quadratic pilot's length estimate, so three times the row bound divided by the threshold fits. The full read bound \(100(L+1)q(\ell+1)\le U^{.64}N^{.00067}\) and \(L+3\le U^{.03}N^{.0001}\) remain valid. Keep \(B_0,D,V_b,V\) of PE and set \(R_h=U^{15.45}N^{.0012}\). This covers equality, the original host-host cut at \(U^{-15.4}\) (degree at most \(4U^{15.4}\) by the two-step row bound), and \(A\); original incidence adjacency is between a guest and a host. The relations and guards are otherwise exactly those of PE. Hence \FitDisplay{A_pD/N<U^{-7.049},\qquad W/N<U^{-8.77},
 \qquad V^2/N\le U^{2.582}.}

\subsubsection*{2. Absolute sums with one direct factor}

Take per-stage deviations \(U^{-7.12},U^{-6.60}\) in the two classes of \hyperref[src:Pin-deviations]{Pin-deviations} (PD), each times \(N^{-.0002}\). For raw means use ranges \(U^{.1},U^{1.1}\), as in \hyperref[src:Host-balls]{Host-balls} (HB) and Token-roles. For later exposures the unmodified variance bound is \(U^{.72}D/N\). Use \(U^{1.43}D/N\) for the second class, as follows.

\begin{itemize}
\tightlist
\item
  The direct factor at a variable pin target is already known at the raw exposure. There is no other variable multiplier in that average. Retain this factor in the absolute auxiliary prediction, with threshold 20 for a one-hub average. The raw expectation is at most 5 by the prescribed marginal and disjointness, including absolute coefficients of modulus at most one. Through the raw success event the sum is below 10. The auxiliary prediction then has no merge drift, so up to first crossing the expected absolute sum is at most 20. Its individual range \(U^{1.1}D/N\) suffices. Structural weights and frozen factors in the subsequent grouped application stay outside the single-hub list.
\item
  In a remaining mixed list the point cap is \(100X^3D/N\), using the PD ordinary modifiers and cancellation. In HB's stripped auxiliary bound \(2U^{.6}\) the single remaining tag is normal and costs at most \(X\), not \(U\). The variance is at most \(2U^{.6}X\cdot100X^3 D/N<U^{1.43}D/N\). Unnormalized terminal indicators already belong to the first class. The auxiliary lists satisfy the same estimates, with the original first-crossing convention.
\end{itemize}

The read-Hoeffding and read-Bernstein exponents exceed \(N^{.999}/(U^{15.5}V)\) and \(N^{.998}/(U^{15.70}D)\), respectively, both greater than \(N^{.003}\). Use \(2(6.60+1.1)=15.40\), \(14.24+.72+.64=15.60\) for the unmodified bound, and \(13.20+1.43+.64=15.27\). These dominate \(10^6v\), including all stopped tests; the deviations sum to at most \(U^{-7.08},U^{-6.56}\).

Take \(d_*=U^{-14}N^{-.001}\), thresholds \(U^{-12}\) in \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE); then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), with the second chord exponent above \(N^{.0009}\). Initial ideal omissions cost \(10^7U^{4.2}V/N<U^{-11}\); old played or occupied resource losses still cost at most \(10^5 U\cdot U^{-12}\). The new \(Q_p\) erasures cost at most \(10^5 A_pD/N<U^{-7.026}\) on unmodified counts and at most \(U^{.574}\) times this on the ordinary mixed counts.

For the direct product \textbf{an individual one-hub lower estimate after these erasures is not used}. In the upper comparison extend nonnegative terms before erasure, charging the actual denominator substitution separately. For the lower comparison use the all-guest \(N^{-2}\)-scaled sum of \hyperref[src:First-position]{First-position} §2. At any fixed pin target \(t\), at most \(2A_p\) winners are erased by the added relation, since each such winner consumes a distinct slot or physical pair there. Each erasure costs at most \(100s_j/w_j\le100D\) before \(N^{-2}\), the direct factor \(D(t,y)\), and exterior factors. By the pure-direct raw mean test \(\sum_t D(t,y)\le2N\) for every \(y\) (include the unweighted raw sum, with range \(U\), before all later zeroings). The resulting normalized cost is therefore at most \(400 A_pD/N\), not \(U\) times that amount. This argument applies to the deterministic majorants for each class and its restrictions, before or through the stop, by positivity. For a single guest's normal primary test the additional tag is not a direct one. The separate restoration for geometric deletion of the \textbf{direct factor itself} is still by the actual-injection ball estimate in First-position.

Together with \(800(L+1)U^{.5732}D\epsilon_1<U^{-6.320}\) and the denominator cost \(10^3X^2\rho_0\), this proves the required comparisons at \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-7.01},U^{-6.53},U^{-6.30}),} where the direct lower comparison has the aggregated meaning just proved. Here \(2\rho_0<U^{-7}\). The exterior scalar stays below \(U^{-5.73}\) as in PE; no change to the injection rule or an earlier publicly tested coefficient is made.

\subsubsection*{3. Old images and position errors}

The PE cap, height and separation inequalities persist except as follows. Use \(q_0+2U^{.2}q_0^2<U^{-7.74}N\) in sorting and \(5V+q_0V_b<U^{-7.68}N\) for old exclusions. Use \(U^{-7.65}\) for the preliminary old allowance, with a separate old-primary proof required. To pay the final changed-proposal cost in (DS), split by the number of fixed old direct factors. At one such factor use the usual compensator \(80U^{-7.68}N^2\) and threshold \(U^{-7.66}N^2\), paying only one \(U\). With two such factors the two old sites are both original boundaries of a surviving two-old component: they are \textbf{interior} low vertices of a hull segment in Paired-exits, not the branching ends of that segment. A connecting path that survives cropping retains those same boundaries; promotion inserts new, not old, sites. Thus both have original hull degree two, are placed after the branch stage and have at most \(5V\) exclusions. For these structural arrays alone use the same chord with compensator \(400VN\) and threshold \(U^{-11}N^2\); the maximal structural increment is \(20N\). For independent smoothing one may use \(U^{-13}\), with exponent \(>N/U^{31}\). Consequently the final term is at most \FitDisplay{10^4 X^3[U\cdot U^{-7.66}
 +U^2(U^{-11}+10^6Vv/N+W/N+U^{-13}+2U^{-14.1})]<U^{-6}.} For this display the \(W\) term pays only preliminary slot omission, not a conditioning on either proposal sample.

The special entrance drift and terminal first-position checks are unchanged since \(\epsilon_p\) is unchanged, and \(100U^{.94}W/N<U^{-7.81}\). The regular and exceptional omission bounds \(100R[(K+1)R_h+20V]/N\) are below \(U^{-12.90},U^{-11.52}\) respectively. Nonpin omissions \(10^5U^{3.61}V/N<U^{-12}\), \(100UV/N<U^{-14.69}\) and \(100U^4(K+20)V/N<U^{-6}\) preserve the grouped, pure direct and uniform backup tests, with the original drifts, nonpin exponent \(N^{.998}/U^{33}\), and once-only entrance. All claims use the same exposure.

\subsubsection*{4. Final sums}

PE's intensity comparison gives \(C_*=10^3 XV/a_A+10W<U^{-8.72}N\). Separate the \textbf{comparison-only} discarded partners at \(l_{yz}>a_A/2\) in HB §4. They cost at most their number because the telescoped unfilled fraction is in \([0,1]\) (Relative-neighborhoods §2, last sentence), not an additional restored tag product; no actual edge or slot is removed for this reason. For the \(W\) sum use the proved multiplier \(2UX^6\), not the coarser \(U^3\) in PE. Thus the two-direction integrated loss is at most \FitDisplay{10^7(10^3 U^6V+10^3XV/a_A+20UX^6 W)/N < U^{-6.29}.} Here the \(V\) allowance includes all other base losses, and in S omit the intensity comparison. Keep \(4U^{-6.25}\) in (R), or a larger allowance if separately justified. Allow \(10XU^{-8.72}\) on the preliminary marked term. The signed (T2) cost \(10^4(2X^3) W/N\) with its centered error fits \(U^{-8}\); allow this once and the final \(U^{-6}\) of §3 inside the scalar bracket. The centered exponent exceeds \(N^{.06}\), since \(23.4+2+6(.188)+5+6/218<.94\cdot34\).

Finally \(K/T,B_0/N<U^{-15.95}\); the ordinary per-step fractions remain below \(10U^{-15}\), and the fixed-set compensator below \(U^{-13.4}\) after dropping the unneeded link saturation. Keep \(3T|F|<U^{-12}N,\ 3(T/N)V(V+R_h)/N<U^{-10.40}\). The grouped and late-secondary exponents exceed \(N^{.31}\) by \(23+5/218,\ 14+2+12(.188)+5+6/218<.69\cdot34\). Final Hall comparisons are as in PE. This requires the parity-specific and old-primary transfers at the stated height and is not a proof of either terminal order. \(\square\)
\subsection{Track Induced Lists at High Ordinary Orders}\label{src:Induced-lists}
\noindent\emph{Archival source: }\nolinkurl{proof/Induced-lists.md}\par\smallskip\noindent\emph{Track induced lists at high ordinary orders}\par\smallskip
Keep all genuine input obligations of \hyperref[src:Shorter-epoch]{Shorter-epoch} (SE), \hyperref[src:Closed-triples]{Closed-triples} (CT), and \hyperref[src:Continuous-credits]{Continuous-credits} (CC). We provide the ordinary matching at \FitDisplay{U\ge10^{224},\quad X\le U^{.188},\quad N\ge U^{36},\quad
 v=\log N\le N^{.00054},\quad K=\lceil100U^5\rceil,\quad
 B=2K+2<U^{5.011},\quad T=U^{-13}N/v.} Here \(v\)'s bound holds already at \(10^{8064}\). The linked-pair cap is \(\lfloor T/(U^{.95}K^2)\rfloor\). The new high-order observables force internal edges on already named labels to be recorded together. This removes the need for an entire high-order concentration gain per token on lists with many tokens referring to the same small set of labels. No assignment is discarded and no extra resource or independence is postulated.

\subsubsection*{1. Levels and the deterministic survival law}

Use CC with \(\lambda=U^{-11.25}\), \(\beta_j=U^{-6.03}S_j^{-.82},\ S_0=1,\ S_{j+1}=S_j
(1-\lambda(1+\beta_j))\), but \textbf{\(J=\lceil5.97\log U/\lambda\rceil\)}. As in SE, by the deterministic first-crossing calculation \FitDisplay{U^{5.97}\le S_J^{-1}<U^{5.971},\qquad
     J\lambda<U^{.02},\quad \beta_j\le U^{-1}.} Use CC's unchanged weight inflation by actual assignment size, entered-round convention and normalized upper tests \(S_j^{l-1}W_L(j)\) for a token set \(L\) of size \(l\ge2\). Here \(W_L\) always sums current weights of active assignments containing \(L\), with the static restrictions below. Keep the all-pair ceiling \(b_H=U^{-12.35}/v\), the light-pair and ordinary higher ceilings \(b_L N^{-\alpha}\) with \(b_L=U^{-22.35}/v\), and the restricted endpoint ceilings \(U^5 N^{-1-\alpha}\).

At \(2\le l\le33\) take \(\alpha=.309(l-2)\), with these exceptions: * Use CT's \textbf{open} ordinary triple mass and use \(\alpha=.334\) on rigid ordinary quadruples, as in SE. * For an ordinary sextuple on two new labels use \(\alpha=1.12\). It must have the atom token, two slots, their internal edge and both attachments. Its guest and assigned anchors are fixed by the atom; this classification cannot change with the assignment. * In the restricted designated-endpoint family, on two new labels use \(\alpha=.80,.98\) at lengths five and six only.

For \(l\ge34\) let \(H(L)\) be the host labels in its slots or physical endpoints, \textbf{not} extra labels implicit in an atom token. A guest is known if a slot or atom is present; the atom is known only if the atom token is present. Put \FitDisplay{m(L)=|H(L)|+{\bf1}_{\text{guest known}}+
                     {\bf1}_{\text{atom known}},\qquad
 \alpha=.309\cdot31+.47+.319(l-34)+.151(m(L)-16).} For every such \(L\) track only the following \textbf{induced} mass: a contributing assignment must include in \(L\) all its physical tokens with both names in \(H(L)\) and, if the guest is known, all its slots with labels in \(H(L)\). That is a condition on the fixed pair \((L,f)\), not on which other tokens have survived. No atom token is added automatically. Apply the rule to both ordinary and restricted observables. Restricted lists continue to contain the atom token and the designated slot. Both the open and induced tests use the same full assignment weights and the same exact survival normalization, just on a subset fixed before matching. The pair sums, endpoint proposals and signed observables are unrestricted by the induced rule.

\subsubsection*{2. Starting masses}

Use the same unrestricted upper probabilities \(2UX^{3t}N^{-t}\) on \(t\) prescribed new positions and labels; the continuation-one estimate of \hyperref[src:Rigid-four]{Rigid-four} suffices. The pair estimates of SE still hold, including \(2\cdot10^{-4}U^{-22.386}/v\) on the one-label light attachment term. Also \(20X^3T/N<b_H/8\) and \(U^{13}/N+U^{24}/N^2<b_L/8\). For the higher ordinary counts use the notation of \hyperref[src:Rigid-six]{Rigid-six} (R6) and CT, \(t\) new names and \(N^i\) as atom-count scale, \(d=t-i\ge1,\ i\le2,\ l\le2d+2\), with \(l\le d+1\) when \(i=2\). The generic numerator in the initial ratio to the ordinary ceiling is \(U^{23.45+5.7t}v\), against \(N^{d-\alpha}\), by the same position and label splits. Indeed \(16KX^3<U^{5.59}\) absorbs the per-position factors, leaving room for the fixed constants. For restricted lists \(t\ge2\) the generic ratio is \(U^{5.7t-8.9}N^{-(t-1-\alpha)}\). We detail the tight reductions at the new floor.

\begin{itemize}
\tightlist
\item
  For \(d=1,l=3\) use the two forced counts of CT, \(2^8U^{24.55}vN^{-.691}\). At \(l=4\) the rigid case has only \textbf{one} position, forced by its attachment, so \(2UX^3/N\) gives ratio at most \(2^9U^{23.914}v N^{-.666}\). Here \(36(.666-.00054)=23.95656\) covers even \(4\cdot2^9\). The nonrigid case has the incident-order bound \(2^9U^{24.55}(T/N)v N^{-.382}\) from CT. These are below a quarter.
\item
  At \(d=2,i\le1,l\le4\), \(2-\alpha\ge1.382\) suffices for \(U^{40.55}v\). At \(l=5,i=1\) there is no atom token and at least one slot (on three new labels at most two internal and two attachment edges are possible). Thus the guest is fixed, and \(\sum_{A\text{ in guest}}|A|^3\le NK^2\) saves \(U^5\) over \(NK^3\). For \(i=0\) just use \(t=2\). Both fit \(36(1.073-.00054)>35.55\). At \(l=6,i=1\) an attachment is forced as well. For a fixed incident anchor its attached position is fixed in each atom and \(\sum|A|^2\le KT\), since different atoms through the anchor occupy distinct first-neighbor branches with truncated total at most \(T\). Thus in place of \(NK^3\) take at most \(6KT\); even \(6U^{40.55-10-13}N^{-.764}\) fits. At \(i=0,t=2,l=6\) use one forced attached position and the exceptional ceiling, giving at most \(6U^{30.55}v N^{-.88}\).
\item
  At \(d=3,i\le1,l\le7\) compare \(36(3-1.545-.00054)>46.25\). At \(l=8,i=1\) a slot and attachment are necessary: there is no atom token, at most four slots and at most three internal edges. Save two powers of \(K\) from \(NK^4\) by the fixed attachment and \(\sum |A|^3\le NK^2\) in the fixed guest. At \(i=0\) the count \(t=3\) suffices directly; \(36(3-1.854-.00054)>40.55\) covers both, including the constant choice of the attachment.
\item
  For \(d\ge4,i\le1,l\le33\), use \(d-\alpha\ge.382d\). At \(i=2,d\ge2,l\le33\) use \(d-\alpha\ge.691d+.309\). At high levels \(d\ge16\), \(m(L)\le t+4\le d+6\) (at most two old labels). Thus \(\alpha\le.789d-1.669\) and \(36(.211d+1.669-.00054)>23.45+5.7(d+2)\).
\item
  For restricted low levels at \(t=2,l\le5\) even \(36(.073)>2.5\) suffices; at \(l=6\) both positions are forced, so \(2^{12}\cdot2UX^6 U^{-5}N^{-.02}\) fits. At \(t=3,l\le7\) use \(36(.455)>8.2\); at \(l=8\) both attachments occur, so one more position besides the nonattached designation is fixed (R6 §2), and \(36(.146)>8.2-5\). At \(t\ge4,l\le33\) use \(36(.382t-1)>5.7t-8.9\). At \(l\ge34\) use \(m(L)\le t+4,\ l\le2t+2\), giving \(t-1-\alpha\ge .211t+.97\).
\end{itemize}

All these bounds give less than one quarter, before further restriction to open or induced subsets.

\subsubsection*{3. Induced extensions}

Use the auxiliary update ignoring loss of the named tokens, as in R6. For each outside token \(y\) let its coefficient be the mass through it in the tracked observable, times the current normalization and divided by the observable's ceiling. At a good entrance their sum is at most \(B\). A surviving assignment counted through \(y\) gives a unique induced enlargement \(L'\) of \(L\cup\{y\}\) in it whenever \(l\ge33\): add its indicated slots and physical tokens using exactly the names and guest flag then present. These additions change neither those names nor those flags. At \(l\ge34\), \(m(L')\ge m(L)+1\). Indeed otherwise an extra slot or physical token was already required in \(L\), and the atom token cannot be added twice. From \(l=33\), \(m(L')\ge16\) since \(l'\ge34\) requires at least sixteen new labels. Thus for \(k=l'-l\) \FitDisplay{\alpha_{L'}-\alpha_L\ge.47+.319(k-1).} For fixed \(L,y\) there are at most \((20B)^{k-1}\) choices for this enlargement. Above the boundary an additional physical edge must meet one of at most two newly named hosts, and slots use the same known guest. The labels and guest for these tokens are already specified, with at most \(2B\) labels. At the boundary the at most 68 labels allow all pairs and slots within the same bound. No choice of unspecified guest or atom token is paid by a fictitious multiplicity. Consequently the maximum coefficient is at most \FitDisplay{\sum_{k\ge1}(20B)^{k-1}S_j^{-k}N^{-.47-.319(k-1)}
                  \le 2S_j^{-1}N^{-.47},} because \(20B S_J^{-1}N^{-.319}<1/2\). This includes the case when \(y\) makes the guest known and several old slot names have to be recorded at once. No claim is made that the uninduced high masses individually satisfy the smaller ceilings.

At \(l\le32\) use the ordinary maximum \(S_j^{-1}N^{-.309}\) except for the following separate coefficients.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At a pair use CT's decomposition into open triples and closed completions. The latter have total at most two, maximum \(4S_j^{-2}N^{-.334}\). For the jump, an atom token plus a slot or physical token fixes both anchors and the shared new label, hence at most two remaining tokens. Two physical tokens in such a quartet fix their common new label; any mark has at most one slot at it and one atom token. A slot and physical token admitting such a completion are globally heavy, so are absent from the light test and gain \(b_L/b_H=U^{-10}\) in the full test, absorbing even \(B\) possible contributions.
\item
  Through an ordinary five-list the exceptional two-label sextuples have at most six possible extending tokens. If the atom is missing, the slots give the guest, and two anchors identified by the outside endpoints fix the link. If a slot is missing, the atom fixes the guest and anchors, and the two new names are visible. If an edge is missing, all its endpoints lie among the two prescribed slots and the two assigned anchors. The incoming gap is \(1.12-.927=.193\). The restricted exceptional gaps are \(.80-.618=.182\) and \(.98-.80=.18\); CT's four choices apply. For any one such step the maximum is therefore \(S_j^{-1}N^{-.18}\) and total at most six. Extensions out to ordinary levels have the usual gap.
\end{enumerate}

\subsubsection*{4. Concentration and conclusion}

Use the global heavy classification of \hyperref[src:Global-links]{Global-links} with (M) of \hyperref[src:Marked-pairs]{Marked-pairs}. Open and induced subset drift uses the same full pair caps: the simultaneous-hit correction is bounded on each contributing assignment, with at most two heavy pairs there. Thus the cumulative drift is \(<1/8\) as in R6. Set \(a=.309\) through \(l=32\), \(a=.47\) thereafter. By §3, splitting the square by two, the jump is at most \FitDisplay{4B S_J^{-1}N^{-a}+32S_J^{-2}N^{-.334}
                        +12S_J^{-1}N^{-.18}.} Sum (M) with the current light bound \(b_L/S_j\). Since \(\sum_{j<J}\lambda S_j^{-q}\le S_J^{-q}/q\) for \(q=1,2\) by reciprocal telescoping, the variance is at most \FitDisplay{192B S_J^{-1}N^{-a}+8B^2 b_L S_J^{-1}
 +384 S_J^{-2}N^{-.334}
 +576 S_J^{-1}N^{-.18}+288 b_L S_J^{-1}.} The last three terms in this bound and last two in the jump may be omitted at nonexceptional steps. At \(1/4\) the Bernstein exponent exceeds \FitDisplay{\min\{N^a U^{-11.03},\ U^6v,\ N^{.334}U^{-11.98},
                                  N^{.18}U^{-6.05}\},} omitting the last two outside the exceptional steps. Indeed \(5.011+5.971=10.982,\ 2(5.971)=11.942\), and the respective remaining powers \(.048,.038\) absorb even \(10^7\). After division by \(v\), the powers of \(U\) for the two slopes exceed \(.074,5.87\); the two exceptional powers exceed \(.024,.41\). Thus \(1000v\) pays the polynomial union through size 32, and \((10B+40)v\) the remaining orders. The estimates hold through and including the entire first entered failure without conditioning on credit success.

For CC keep the unit estimates with \(B^2b_L\le U^{.022}b_H\) and \(2B<U^{5.02}\), so the two unit powers remain at least \(.25,.1966\). For active support and signed changes use \hyperref[src:Support-weighted-exposure]{Support-weighted-exposure} instead of the \(N/U^{37.8}\) bound. The exponent \(N/U^{32.8}>N^{.08}\) suffices; the prefix drift and residual comparisons have \(B\lambda<U^{-6.23}\) and \(10U^{-5.97}<\nu/50\) at \(\nu=U^{-5.95}\). Use the pre-match and conditional repair inputs of SE, not merely the ambient order. The size parts hold since \FitDisplay{8\zeta U^{.95}K^2/T<U^{-16.98},\quad K/T<U^{-17},\quad
 T/Y_*>N^{.61}\quad(Y_*\le U)} using the same actual earlier-link stop, \(8\cdot101^2<U^{.022}\) and \(.38946\cdot36>14\). Also \(96U^2K/T<1,\ 4KU^2<10^4N\). Keep the same \(.01\) conditional reserve tests, \(\Pi\le J\lambda U^5+2U^4<U^{5.1}\), \(N^{.3}\ge U^{10.8}>4\mathrm e\Pi^2\), and \(2X(10^4+10^5)\nu<U^{-5.7}/10\). Therefore the same signed, vacancy, missed, chronological proposal and actual repair conclusions hold with cap exponents \(5.3,5.7\) in S and P, respectively. There is no change to the use or ownership of any assignment token. \(\square\)
\subsection{Independent Inhomogeneous Raw Edges at the Paired Path Entrance}\label{src:Inhomogeneous-paired-entry}
\noindent\emph{Archival source: }\nolinkurl{proof/Inhomogeneous-paired-entry.md}\par\smallskip\noindent\emph{Independent inhomogeneous raw edges at the paired path entrance}\par\smallskip
This is a \textbf{conditional A-state transfer}, not a pressure, color allocation, or ordinary-matching proof. Keep the actual thicker paired stock, true prescribed paths, real parity witnesses, label/index domains, reference halves, and exact trim quotas of \hyperref[src:Marked-A3-entry]{Marked-A3-entry} and \hyperref[src:Paired-path-entrance]{Paired-path-entrance}. Keep the genuine separate A2, A4 and A5 estimates and all finite A/B/C, (DE) and witness hypotheses of the chosen local A--F route. Only the uniform raw-edge probability and numerical slack restrictions in the relative A1/B.v and marked A3 transfer are changed.

Write \(p\) for the exact nominal density from the request budget: \(p_-=1.12\cdot10^{-84}\le p\le2.112\cdot10^{-83}\), \(\delta_-=.5\cdot10^{-40}\), \(\lambda_-=4\cdot10^{-43}\), \(\Gamma=10^{-343}\), and \(q_A=p+(1+\delta)/n\). Allow \(a=a_A\le10^{-441}\) and the following either uniform or inhomogeneous protected graphs.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The original \(Q\) and upper coupled \(Q^+\) are nested. In each graph separately the edge bits at distinct unordered addresses are independent with deterministic probabilities in \([p-2a,p+4a]\). This allows a deterministic host-pair profile. The original raw guest masks have their intended \(u_i+a\) probabilities and actual paired or unpaired independent coordinates, disjoint from the physical raw bits used in the product. Keep the intended same-address rules and any additional raw/pilot pretests used to obtain the forecasts below. Independent per-address probabilities for \(Q^+\) may come from fresh supplemental uniforms with deterministic per-address upper rates; the actual occupation coupling and frozen slot convention remain required.
\item
  On every retained fixed picture the true one-hole estimate, with its actual qualified masked support \(m'\), is at most \(10^{-432}m'+10^{-683}N\). The two-hole estimate is at most \(10^{-683}N\), and the non-normal exceptional contribution is covered by a graph of degree at most \(10^{-683}N\). Require these actual matching/pressure/omission bounds: they are not inferred from the probability bands.
\item
  For each physical coordinate of a list of order \(k\ge1\) the actual \(Q\setminus H_A\) loss qualified by its other \(k-1\) raw physical incidences and its exact effective raw mask factors is at most \(\Gamma p^k u(T)N/1000\). This is the real-count input, with the actual retained distinct indices, not a product of nominal probabilities.
\end{enumerate}

Here \(H_A\) is the actual pre-parity residual on the original host, and \(u(T)\) is the product of effective intended vacancy fractions. The two reference halves still use distinct candidate physical addresses after omitting the original fixed indices. Candidate protection at both halves of a \(J_0\) index uses \textbf{one} bit, not two.

\subsubsection*{1. The true retained relative physical comparison}

Use the usual positive forecast \(F=Mq_A^k u(T)\), \(M\ge N/3\), at total order at most four. In either raw graph, each nonzero expectation can be bounded by multiplying its pointwise smaller and larger probabilities, then summing over the same candidates. The relative error due to the density and surplus shifts is at most \FitDisplay{100\left(a/\delta_-+(4a+2a+3/N)/p_-\right)
                                         <\Gamma/10^5 .} At the relevant orders \(3/N\ll10^{-441}\); the conservative right side before comparison is below \(6\cdot10^{-355}\). A proof of the independent raw deviation at \(\Gamma p_-^k u(T)N/10^5\) is the same Chernoff or bounded differences proof, with nonidentical means but the same fixed-coordinate independence and ranges. If a later product includes a pilot-dependent coefficient, keep the actual public, independent supplementary-uniform, or centered marked proof for that coefficient; raw product concentration alone does not imply it.

For the upper, keep the original decomposition into one unfilled normal edge, at least two unfilled normal edges, or a separately omitted exceptional edge. The true qualified support of the first kind is at most \(2(2p)^{k-1}u(T)N\), as before: the raw upper count still has the same bound because the maximal factor \(p+4a\) and \(u_i+a\) differ by far less than its existing upper margins. Thus our leading relative total is at most \(192\cdot10^{-432}/p_-<.001715\Gamma\). The other terms sum to at most \FitDisplay{(2k+\tbinom{k}{2})10^{-683}N \le 14\cdot10^{-683}N
                <.0027\,\Gamma F ,} since \(F\ge p_-^4N/3\). Below, use the genuine qualified loss from item 3, costing \((3k/1000)\Gamma F\le.012\Gamma F\) because \(q_A\ge p\).

Keep the same separate independent and conditional finite deviations, clipping, and deterministic adjustment budgets of the chosen valid local A/B/C route. In the lower trim, qualify on the actual realized graph and original raw masks \textbf{before} the uniform row orders. The proportional deletion allowance \(20a/\delta_-\) is \(<4.1\cdot10^{-400}\); the additive deviation and the singleton/partial-index costs stay on their original finite scales. The genuine parity-witness pruning stays well within its separate allowance since \(a\ll\delta_-^2p_-/10^5\). In every step where the original relative proof used the \(10^{-5}\Gamma\) leading upper and smaller additive-hole budget, the displayed larger charges together still leave the same \(\Gamma/10\) entrance comparison (their sum, even including the independent raw pressure and the full \(.012\Gamma\) lower allowance, is less than \(.017\Gamma\)). B then uses the same exact densities, real caps and actual parity leaves.

\subsubsection*{2. A3 still needs independently proved marked estimates}

For \(i\in J_0,J_2\) and an eligible tested \(x\), let \(A_i\) be the genuine endpoint set after repairs. Its size is between \(2\lambda_-N\) and \(4\cdot10^{-42}N\). Suppose the \textbf{two} marked raw row comparisons, on \(Q,Q^+\) themselves for this same \(A_i\), are accurate within \(10^{-474}N\) relative to \(p|A_i|\). Equivalently prove them against their own inhomogeneous reference and charge its bounded raw density difference separately: the per-address distance to \(q_A\) or \(p\) costs at most \((4a+3/N)\,4\cdot10^{-42}N<
2\cdot10^{-482}N\). This should use actual chronological or classified estimates, not independence of \(A_i\). In particular the large slack \(a\) is \textbf{not} the accuracy for these marked rows.

Also require the actual weighted lower loss \FitDisplay{|N_{Q\setminus H_A}(x)\cap A_i|\le10^{-473}N} and actual weighted upper loss \FitDisplay{|N_{H_A\setminus Q^+}(x)\cap A_i|\le10^{-474}N .} The latter budget is compatible with a classified proof of \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits} using normal uniform deficit \(Q_{\rm def}\le10^{-433}\), since \(Q_{\rm def}|A_i|\le4\cdot10^{-475}N\), but its own integrated omissions, accepted and repaired endpoint terms must also fit the stated count. The former is the direct \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} style comparison, not an unfiltered bound on repairs.

The two deterministic inclusions against \(Q,Q^+\) now put \(|N_{H_A}(x)\cap A_i|\) within \(2\cdot10^{-473}N\) of \(q_A|A_i|\), much less than the needed \(\Gamma p_-\lambda_-N/100=4.48\cdot10^{-472}N\). Apply the original trim and parity changes to this same row. All A4 marked column forecasts, exact own-index zeros, unrestricted future-mate tests on \(J_1\), conditioned mask trim and paired sign comparisons remain separate. None is inferred from an artificially uniform raw law. \(\square\)
\subsection{Interior Occupancy Is Nearly Constant}\label{src:Interior-occupancy}
\noindent\emph{Archival source: }\nolinkurl{proof/Interior-occupancy.md}\par\smallskip\noindent\emph{Interior occupancy is nearly constant}\par\smallskip
This replaces the public and geometric estimates of \hyperref[src:Frozen-child]{Frozen-child} (FC) at \FitDisplay{U=10^{224},\quad U^{16}\le N\le10^{8100},\quad x=5.90,\quad
 v=\log N\le N^{.0011},\quad T=U^{-x}N/v,\quad
 w=3.20,\quad K=\lceil100U^w\rceil<U^{3.209}.} Indeed \(\log_{10}(3584\log10)<3.92\). Keep the true \(X=8.5\cdot10^{41},Y=10^{85}\), FC's laws, paired masks, optional slot, stopping and support conditions, but with surplus \(U^{-3.145}\), \(a_A^{-1}<U^{2.58}\) in P and the changed veto below. As in FC require the actual price, inflation, degree, summed scalar, matching and path hypotheses separately.

\subsubsection*{1. Two kinds of overlap}

Use the indexed expansion of \hyperref[src:Indexed-drift]{Indexed-drift} §1 (ID). At a merge a resource is \textbf{interior in an index} if it has degree two in the corresponding paired input union, including multiplicities. An ordinary prediction in one output index is the affine formula on occupancy, evaluated at zero if not occupied and at \(d_e a^{L-j}\) if the selected entry there is \(e\). Here \(a=1-\rho/(4L),\ \rho=1/h\) are the merge parameters, not the physical price. Conditional on the input, each of the two incident copies has probability \(a/2\) of occupying an interior resource and these events are disjoint. Furthermore \FitDisplay{1-\rho\le d_e a^{L-j}\le1} on any such output, since in (L1) of \hyperref[src:Realized-layers]{Realized-layers} one has \(\bar R_e\le w_e/(1-\rho)\). Thus in units of the prediction's range the mean absolute difference from the constant value at occupancy one is at most \(2\rho\). This applies to ordinary, shadow, terminal and backup \textbf{color} predictions, not to a specified pin entry.

Retain the score \(c\) of ID and form two smaller scores using the identical overlaps and \(m_j^{-2}\) weights. For a pair of color addresses divide the contribution of an overlapping index by \(h\) if \textbf{either} address is interior. For a pin at the first address against a color at the second, divide it by \(h\) if the \textbf{second} is interior. Call these scores \(c_o(s,t)\) and \(c_\to(s,t)\). At the final thinning and coloring there is no discount.

The same conditional drift proof holds. For fixed indices, if there is an overlapping pair with cost one, bound the difference by twice the product range. Otherwise replace every interior color involved in an overlap by the constant above, at cost at most \(2\rho\) per replacement times the product range, both for the joint expectation and the product of expectations. The remaining random factors have disjoint reads. At most two replacements per overlapping pair suffice. Averaging over the independently expanded indices proves the bound with factor eight per pair. In particular the envelope 800 times the range (and the \textbf{sum} of indexed overlap costs, not a maximum per layer) suffices for each use of the refined scores here: a first-position product has at most three ordinary colors, the S witness at most three, and a mixed pin comparison one pin and one other tag. Grouped sums at one slot still use one output index. Multiplying an occupancy predictor by a fixed raw indicator does not affect this argument.

For a fixed first address the sum over second addresses of either new score is at most \FitDisplay{2\{2+100(\ell+1)/h\}+2 .} There are at most two path endpoints in a connected paired union, no endpoints in a cycle, and the interior cases have the stated weight. Use \(\sum 1/m_j<2\), then include the final matching. By the SP finite bound \((\ell+1)/h<522721\) three times this expression is below \(U^{.040}\). In the \textbf{reverse} direction for \(c_\to\) retain \(U^{.227}\) from ID and \hyperref[src:Coin-reads]{Coin-reads} (CR), including the factor three. All concentration estimates still use the full read count; there is no claim of independence at an interior vertex.

Take the original two-step threshold \(U^{-9.25}\) and the ID cutoffs \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=
     (U^{-3.60},\,U^{-8.20},\,U^{-3.11}/D)N^{-.0002}.} Use \(c_o\) for the additional \(Q_p\) cutoff, \(c\) for the \(Q_0\) cutoff and \(c_\to\) for the extra first-role veto \(Q_1\). Each tests the sum over the common variable as in ID. The latter is \textbf{directed}: when a first position below a free pin \(p\) in guest \(i\) is assigned \(y\), veto it if \(i\to y\) or \(p\to y\) in this relation. These are exactly the two orientations required in \hyperref[src:Role-local]{Role-local} §1: in the variable-pin test the slot \((i,p)\) is read against \((p,y)\), and in the variable-guest test \((i,p)\) against \((i,y)\). Every contribution needing such a test satisfies its guard, or is omitted in the upper estimate and charged in the signed one. Keep the base veto everywhere. Include \(Q_0\) in \(Q_1\) and the original preliminary exclusions as before; \(Q_p\subseteq Q_0\). All other uses needing a symmetric larger guard, such as in the optional backup averages, may use the union with its reverse. No temporary role acquires its own separate token.

\subsubsection*{2. Counts}

Use \FitDisplay{\begin{gathered}
 q_0=3U^{5.90}v,\quad B_0,D\le U^{9.119}v,\qquad
 (V_b,V,R_h)=(U^{6.15},U^{9.36},U^{9.335})N^{.0022},\\
 (A_p,A)=(U^{3.64},U^{8.427})N^{.00030},\qquad
 (W_f,W)=(U^{3.15},U^{3.337})D N^{.00030}.
\end{gathered}} Here \(A_p,A\) cover the additional cuts, \(W_f\) the total forward degree and \(W\) even the symmetric union of the two directions. The earlier count gives \(4U^{9.25}+A+2<R_h<V/10\); the original hub and branch-first bounds fit as in FC. The voluntary parity cap of the scalar proof is compatible: excluding at \(U^2\) parity leaves costs at most \(2N/U^2\) additional labels and is inactive in the maximizing prefix. We have \FitDisplay{\begin{gathered}
 e^2T>8K,\quad N>100(q_0+1)K^2,\quad
 D(q_0+2)<N,\quad B_0<N/(10K),\quad K/T<U^{-6.87},\quad B_0/N<U^{-6.86},\\
 q_0+2U^{.2}q_0^2+2N/U^2<3U^{-2}N,\quad
 5V+q_0V_b<U^{-3.89}N,\quad V/N\le U^{-6.6048},\\
 A_pD/N<U^{-3.218},\quad W_f/N<U^{-3.708},\quad W/N<U^{-3.521},\quad
 C_*/N=(10^3XV/a_A+10W)/N<U^{-3.50}
\end{gathered}} with the usual S convention. For example the three overlap powers are \(3.64,3.15,3.337\) plus \(9.119+.0014(16)-16\). The extra cap is a \textbf{sorting} restriction, not a new mass loss in the later averages; the allowed fraction for that placement is the old \(\delta^2/100\) or stronger price from the scalar proof.

\subsubsection*{3. Pin and nonpin estimates}

Use the same three pin classes as FC, with its clause on the second transition. On the link-only lists the division of their deterministic masses by \(\eta\) is for the \textbf{preliminary unmodified upper averages}, before nonnegative omissions. The actual subsequent stopped tests use the original masses. All auxiliary absolute majorants remain prelisted. Keep the link-only and optional-slot tests, the actual signed first-hit and incoming groups, and the extra frozen-slot tests in both branches.

In CR units \(D/N\) the mixed variance may use \(U^{.80}\): the point bound is \(U^{.384}\) and the sum of conditional expected absolute terms is at most \(U^{.03}X^2\). Indeed use the same stripped unmodified list per structural majorant (the stop \(U^{.03}\) of Early-directs as tightened in the subsequent estimates), putting back at most two factors \(X\). An unrestricted one-hub term has just the two conditional densities or the one density and normal tag, and an incoming one has just the density and extra slot. The unmodified stop follows also directly from the \(10^4\) initial bound and simultaneous deviations \(<1\): one pin predictor alone has no merge drift. The pilot estimate uses the same point bound and initial absolute means. Keep CR's one-direct stop 20 and unmodified bound separately.

Use per-exposure errors \(U^{-3.21},U^{-3.06},U^{-2.745}\) times \(N^{-.0002}\). The raw powers are bounded by \(2(3.06+.49)=7.10\), and \FitDisplay{\max\{6.42+.06,\ 6.12+.39,\ 5.49+.80\}+.227=6.737.} With the earlier constants the exponents exceed \(N^{.999}/(U^{7.20}V_b)>N^{.15}\) and \(N^{.999}/(U^{6.782}D)>N^{.003}\). The latter allows \(10^{10}\) and at the floor has power at least \(15.984-6.782-9.1366=.0654\) of \(U\). All exponents here exceed \(10^6v\). The clipping cost \(1000U^{20}N^{-8}<U^{-107}\) suffices. The deviations sum to less than \(U^{-3.198},U^{-3.048},U^{-2.733}\).

Use \hyperref[src:Weighted-erasure]{Weighted-erasure} with \(d_*=U^{-6.05}N^{-.001}\), final thresholds \(U^{-5.51}\). Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and both chord exponents exceed \(10^6v\). The initial omission \(10^7 U^{3.2}V/N<U^{-3.37}\) and old loss \(10^5 U U^{-5.51}\) fit. Use \(10^5 A_p D/N<U^{-3.195}\) before the possible mixed multiplier \(U^{.384}\), and the distinct aggregate bound \(400 A_pD/N\) on a direct comparison. The mixed drift, summed over layers, is at most \(800U^{.384}D\epsilon_1<U^{-2.713}\). With the normalizer corrections \(40\rho_0,\ 10^3 X^2\rho_0\), the three tolerances are \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-3.175},U^{-3.035},U^{-2.70}).} Thus \(2\rho_0<U^{-3.145}\). This is before the exterior restoration of the scalar lemma, not a bound on each forbidden product.

For nonpins take the five tolerances of CR in order with powers \FitDisplay{6.62,\quad 5.16,\quad 6.25,\quad 4.30,\quad 5.42} and multiplier \(N^{-.0002}\). Keep FC's raw, auxiliary and later ranges, in particular \(XY^3<U^2\) for uniform backup. The later squared-range power is bounded by \FitDisplay{\max\{2(6.62+.564),2(5.16+1.94),2(6.25+.54),2(4.30+2),2(5.42)+2\}+.227<14.60.} The raw and later exponents exceed \(N^{.998}/U^{14.75}>N^{.07}\). At \(R\le U^{1.22}\), the three errors \(10^5 R U^{-9.25},800(L+1)R\epsilon_0,10^5RV/N\) fit the grouped accuracy \(\omega_g=U^{-5.33}\), since the largest is below \(U^{-5.36}\). The separate three-direct test remains upper only. For the pure direct sum retain \(U^{-6.10}\) by \(100YV/N<U^{-6.21}\); for the uniform backup use \(100U^2(K+20)V/N<U^{-1}\).

Apply FC's message proof with the prescribed transition scaling \(NS/10\) in P (so the factor is in \([0,1]\) on the permitted support), as well as the earlier \(N/X\) and uniform marked \(N\) scalings. Prelist all actual roles. For unreachable parent labels choose the bounded extensions of the original kernels with the same scaling, for instance the uniform row. These extra tests have the same envelopes, and the number of choices stays within the same polynomial bounds. For a regular step the two-stage bias, drift and deviations are each below \(U^{-6.60}\), using \(U^{.564}\); its sparse error is at most \(100U^{.564}(K+20V)/N\). At the exceptional range \(U^{1.94}\) use the same formulas, obtaining total error \(<U^{-4.61}\). Hence the summed allowance outside the one entrance is \FitDisplay{K[3U^{-6.60}+100U^{.564}(K+20V)/N]+3U^{-4.61}<U^{-2.785}=\Delta_0.} In particular the dominant omission has power less than \(-2.816\). At the first variable position the \textbf{extra} loss is at most \FitDisplay{800 U^{.752}\epsilon_p+100U^{.752}W_f/N
                         <U^{-2.82}=\Delta_p .} Indeed the fixed names needing the extra veto are the guest and the earlier pin image, and the forbidden candidates are their \textbf{forward} neighbors only. The drift is the occupancy-only one; any other tested pairs there already have the ordinary separation. The unmodified S indicator request and helper drifts are below \(U^{-3.58}\). Keep FC's multiplicative rule on prescriptions including the first position, and its additive rule otherwise. Both signs and the true all-orders and marked prefix estimates are retained.

\subsubsection*{4. Old and grouped losses}

Use Early-directs §5 independent smoothing at \(U^{-5.90}\), exponent \(>N/U^{14.10}>N^{.10}\). Use preliminary \(U^{-3.84}\); through the stop the single-change threshold \(U^{-3.86}\) follows from the old rejection fraction \(2U^{-3.89}\) by the same exponential chord. With two fixed old predecessors use \(U^{-6.10}\) by the nonbranch argument and \(400V/N<U^{-6.59}\). Thus the full final term is bounded by \FitDisplay{10^4X^3\{Y U^{-3.86}
      +Y^2[3U^{-6.10}+10^6 Vv/N+V/N+U^{-5.90}]\}<U^{-2.855}.} For unweighted link and small-meeting precursors only, replace \(Y U^{-3.86}\) by \(10\eta Y U^{-3.86}\), giving a bound \(U^{-3.36}\) on this term. Indeed the true deterministic basic masses of that array in each guest total at most \(10\eta N\); apply the same rejection-weight chord to the deterministic majorants divided by the known mass scale, then restore the scale. This involves no change to any stopped placement. The two-fixed-old smoothing in the display already suffices unaltered.

Separately \(3(T/N)V(V+R_h)/N<U^{-3.10}\), \(3T|F_{\rm exc}|/N<U^{-5.30}\), and the unweighted sparse bound is \(10U^{-6.60}\). The fixed-ball cost \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-5.53}\); the actual meeting term \(10^3YX^6K/T<U^{-5.35}\) is separate. Use centered \(U^{-4.62}N\) on the later secondary and one-position loss tests, since \(9.24+2(.38)+12(.188)+3.209+6/224,\ 10.66+5/224<.99(16)\). The signed (T2) charge including \(10^4(2X^3)W/N\) is then \(<U^{-2.91}\).

\subsubsection*{5. A second, weaker comparison for lost roles in P}

The next tests are \textbf{upper} majorants for charging losses. They do not give a signed replacement at a prohibited term, change the actual veto, or presume that a learned set of indices is a prelisted subset. Work with the base masks (before the extra veto) and nonexceptional guests, as in the integrated proof of FC §5. Put in a symmetric auxiliary relation \(Q'\) all base-close pairs and the ID pairs for the full score \(c\) at threshold \(U^{-1.30}N^{-.0002}/D\). Its degree is below \FitDisplay{W'=U^{1.60} D N^{.00030}<U^{-5.25}N .} All uses of \(Q'\) are in estimates only.

\textbf{Extra lists.} As in FC, let \(d_a\) count internal edges out of first positions below pin \(a\); thus \(d_a\le10T\), with \(\sum_{a\text{ in }i}d_a\le l_i\) and the ordinary \(100s_j\) majorants per hub. For the primary attachment itself use the analogous count \(m_a\) of first positions. The actual unweighted sum of either over pins placed at \(p\) is at most \(100N\). Write \(F_a(y\mid p)\) for the first transition density, and \(E,G_i\) for the normalized physical and slot tags. Use the roles' own kernels in these sums, splitting into summands at a pin if necessary.

Outside \(Q'\) on \(p,y\), prelist the incoming comparison with weights \(d_a F_a(y\mid p)G_i(y)\). Also prelist this comparison with \(G_i(z)\) appended, using it only when all three pairs are outside \(Q'\), in particular distinct and nonmate. This is one pin at \((i,p)\) against one or two slots in the \textbf{same variable guest}. It suffices to have an additive error \(U^{-.4}N\) before multiplying by \(E(p,y)\), in conditional means of injections. At fixed guest and \(y\) outside \(Q'\) include the weaker one-hub test with just \(F_a(y\mid p)E(p,y)\) at the variable \(p\).

Here are details justifying the extra exposure. All lists, with fixed names and role coefficients, are made before the trials; the guard is used only to bound the realized drift. Use the same original admissible entries, omitting target labels that are already hub images of the tested guest. At the raw step, slot addresses of that guest at different such labels have disjoint physical partners: a common partner of two is the physical pair between them, requiring both labels to be hub images. Their own raw slot bits are independent since the fixed labels are nonmates. This proves joint factorization also for the third slot. The one-hub pair is the old comparison. The one-end pilot proof works for up to 20 tags, with only one normalized pin; the pilot cost and the paired read-count doubling are unchanged up to a factor three. At a merge the one pin is still one grouped factor, so the range after cancellation is at most \(100X^3 D/N<U^{.574}D/N\). Use the same stripped stop \(U^{.03}\), giving conditional variance sum \(\le U^{1.18} D/N\), and raw range \(500 X^3/N<U^{.59}/N\). At per-exposure precision \(U^{-1}N^{-.0002}\), the raw and later powers, including earlier constants, are at most \(3.4\) in the units \(V_b\), and \(3.6\) in the units \(D\), respectively. The two overlaps involving a pin have total drift below \(800U^{.574-1.30}\). For the two color factors, use the same threshold of \(Q'\); if \(y,z\) are closer, omit that whole pair \(y,z\) from the lower proof below, at a total charge of at most \(W'\) per fixed endpoint. Thus only use the extra two-slot conclusion outside \(Q'\) on all three pairs. This additional loss is charged at cost one per omitted physical partner, before attempting any individual coefficient comparison. The same initial omissions as §3 fit even with an additional \(X^2\); subsequent erasures may be omitted for upper bounds, and restoring denominators costs at most \(10^4 X^3\rho_0\). This proves the stated upper tolerances. No assumption on raw bits conditional on a realized cut or pin placement was used.

For either factor \(H_i=1\) or \(G_i(z)\), these estimates give simultaneously \FitDisplay{E(p,y)\sum_{a:p_a=p}d_a F_a(y\mid p)G_{i(a)}(y)H_{i(a)}\le500N.\quad\text{(3)}} Indeed in the ideal sum the density \(O_h(p)\) at the free pin satisfies \(O_h(p) F_a(y\mid p) E(p,y)\le20/S\) for any allowed positive term. This is \hyperref[src:Height-19]{Height-19} (1) for the corresponding free-pin law: the nonnegative oriented joint is at most \(4J^*\) by symmetrization, and the normal denominator is at least half the residual intensity. Thus by WS's structural bound \(\sum_i l_i\le S nN\) the main term is at most \(80N\), discarding restrictions in this ideal estimate (the displayed slot factors have also been averaged). The extra additive error multiplied by \(X\) is below \(N\). As in FC (1), conditional on the pre-injection information the hub permutations are independent, one hit per hub, each of size at most \(10TX^4\). The positive exponential chord at its reciprocal gives (3) with exponent \(>10^6v\).

Similarly, outside \(Q'\) on \(i,y\), the one-hub upper test yields \FitDisplay{\sum_{a\text{ in }i} m_a F_a(y\mid p_a)E(p_a,y)\le100 N .\quad\text{(4)}} The ideal mean per unit is at most two by the original first-label marginal, with the weak error below one. For concentration expose each permutation in descending deterministic mass order including zero dummies; coupling by a transposition gives jump at most \(2m_a X^2\), squared sum at most \(400TX^4N\). This pays the same union. These statements apply to nonnegative majorants on the entire simultaneous injection event, not at conditionally selected prefixes.

\textbf{Actual losses.} Follow FC §5, keeping the same base omissions and counting a missing physical pair, including pairs inside \(Q'\) when needed, by one in the integrated deficit.

\begin{itemize}
\tightlist
\item
  For a primary attachment \(p,y\), veto \(p\to y\) costs at most one per missing physical pair. For the extra slot veto \(i\to y\) retain the actual terms in the incoming estimate. At fixed \(p\) each guest has at most \(W_f\) forbidden \(y\); the unary \(100N\) bound gives \(100 X^3 W_f\) before the common final division by \(N\). At fixed \(y\) use (4) for at most \(W\) guests and restore \(G_i(y)\le X\); the \(Q'\)-close guests cost at most \(10 X^3 W'\) by the individual structural bound.
\item
  For an internal edge out of the first ordinary label \(y\) to \(z\), a veto \(i\to y\) is charged on the \textbf{ideal} pin-averaged expression as in FC. At fixed \(y\) use FC (2), the first marginal bound two and \(G_i(y)\le X\); at fixed \(z\) the averaged first density times the next transition and \(E(y,z)\) is at most \(20/S\) by the same symmetrization (or directly for a uniform marked last step). Now \(G_i(y)\le X\) and \(\sum_i l_iG_i(z)\le4SN^2\); there are at most \(W_f\) missing \(y\) in each guest. These charges cost at most \(100XW\) apiece. No mixed estimate was invoked at a vetoed slot.
\item
  With the slot guard satisfied, a primary veto \(p\to y\) is charged on \textbf{actual} suppressed terms. At fixed \(y\) sum over \(z\) first by FC (2) and use (3) with \(H_i=1\) on the remaining weights for each of at most \(W\) possible \(p\). The \(Q'\)-close cases use \(100N\) unweighted and \(2X^3\). At fixed \(z\), outside \(Q'\) on the three pairs, use (3) with \(H_i=G_i(z)\); the next transition is at most \(X\) and \(\sum_y E(y,z)\le2N\), so this costs at most \(1000XW\). For fixed \(z\), close \(p,y\) or close \(p,z\) give at most \(2W'N\) choices of \(p,y\). Use the unweighted \(100N\) for each \(p\) and the crude \(2X^6\) here. Close \(y,z\) were already discarded. None of the two adjacent roles is special by Short-bridges.
\end{itemize}

Thus an integrated geometric allowance in both directions, including the comparison-only intensity discard, is \FitDisplay{\frac{10^7}N\big(10^3 U^3 V+10^3 XV/a_A+20X^3 W_f
                       +20XW+20X^6 W'\big)<U^{-3.10}.} The tight power is at most \(-3.708+3\log_U X+\log_U(2\cdot10^8)<-3.109\). These are losses of positive majorants, with message errors and the scalar and entry comparisons separate. No bound on every realized individual suppressed contribution, or matching conclusion, is asserted. \(\square\)
\subsection{Signed and Actual Repair Tests on the Small Group}\label{src:J1-small-support}
\noindent\emph{Archival source: }\nolinkurl{proof/J1-small-support.md}\par\smallskip\noindent\emph{Signed and actual repair tests on the small \(J_1\) group}\par\smallskip
Use the path stock of \hyperref[src:Thicker-path-stock-entry]{Thicker-path-stock-entry} and the conditional ordinary matching law, unit caps, static signed observables and missed-atom comparisons of \hyperref[src:Matching-six]{Matching-six}. This note supplies only the \textbf{signed matching and actual repair} changes to the second P3 test on the unpaired \(J_1\) rows. The fractional endpoint prediction and raw color/mask comparisons are separate inputs. No \(J_0\) paired law or \(\mathrm{DE}\) condition is changed.

Let \(U=10^{224}\), \(N\ge U^{20}\), and use the same \(\lambda,\beta_j,J,S_j,B,\nu=U^{-2.61}\) as Matching-six. No new matching operation is needed. Prelist every retained \(J_1\) column test before the matching as usual: one prescribed host \(y\), and either no other tested host or one distinct \(z\) required raw free in the guest. Include all distinct \(y,z\), even eventual mates. Each raw coefficient is in \([0,1]\) and each summand tests the single ordinary slot \((i,y)\) for a designated endpoint. Thus even when no raw restriction is imposed its support size is at most \FitDisplay{m_0=2\cdot10^{-135}N .} This is not a two-slot matching observable: the other site's raw bit, when requested, is already fixed. It is sampled in the unpaired \(J_1\) row, independently of the raw bit on \(y\).

\subsubsection*{1. Signed matching on the true support}

Use \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} §§1--2, with the same two exposures, entered-round truncation and original degree/codegree stops. Even keeping its \textbf{larger} ordinary-support bounds, jumps and whole-run variance are below \(U^{10.03}\) and \(U^{10.06}N\). At tolerance \(t=10^{-750}N\) the exponent exceeds \(N/10^{3756}\). This also holds for every discounted active-support comparison: for an endpoint \(k\), use the same multipliers \(S_k/S_{j+1}\) on centered differences at steps \(j<k\) as in \hyperref[src:Continuous-credits]{Continuous-credits} §3. The auxiliary probability \(J\exp(-100\lambda N/B)\) and these tails pay the unchanged polynomial and prefix unions. Using the bound on \(m_0\) rather than assuming sparsity of any conditioned matching, the entered support bound is \FitDisplay{H_j\le m_0S_j+t\le 2m_0S_j,} since \(S_J>U^{-2.621}\). The second inequality uses only an upper bound \(m_0\) on the initial mass; it also holds if the raw test has no support.

The test expansion has \textbf{no} higher-hit term. Each summand depends on one slot's signed assignment type, and any raw coefficient is frozen. The singleton drift per round is at most \((3\lambda\beta_j+8B\lambda^2)H_j\), by the same Continuous-credits calculation. Hence the cumulative drift, centered error and final conversion together are at most \FitDisplay{2m_0\bigl(3U^{-2.65}/.18+8B\lambda\bigr)
               +t+4m_0S_J < 10^{-716}N .} Here \(S_J\le U^{-2.62}\). This bound is for the signed difference from the actual initial fractional observable. It does not control its deterministic bias against the raw target by itself.

\subsubsection*{2. Real repair hits}

With the actual normalized backup slot \(W_i(y)\le X\) of \hyperref[src:Receiver-27]{Receiver-27}, let \(m_A\) count the designated positions of atom \(A\) in a \(J_1\) guest, zero elsewhere. The column coefficients \(m_A W_i(y)/(10^{-226}N)\) are fixed before ordinary matching. No new optional joint slot bound is needed for this estimate: there are at most \(2\sigma_{1,+}^2N^2\) designated positions in total, so \FitDisplay{\sum_A m_AW_i(y)
                 \le2\sigma_{1,+}^2 X N^2<10^{-226}N^2 .} Each coefficient is at most one, since \(KX/(10^{-226}N)<1\). Apply the same deterministic translated subset tests and the usual \(\nu N\) missed conclusion. The actual missed atoms then have at most \(10^{-226}\nu N^2\) in the displayed weighted sum. Use the \textbf{existing} atom-start conditional point bound \(8W_i(y)/N\) from Receiver-27 for a designated position: the parent integration and all physical/slot/guest prohibitions in that argument still need to hold at the chosen height. The conditional compensator of real repair hits at \(y\) is at most \(8\cdot10^{-226}\nu N\). The positive chord with jump \(K\) bounds its actual count by \(10^{-805}N\) (the exponent exceeds \(10^{-805}N/(2K)\)). An extra required raw vacancy in a row can only decrease this nonnegative count. Keep the compensated and entered convention and do not condition the current trial on its future success.

Thus the signed and repair terms, allowing both signed signs and the unchanged negligible deletion, are below \(10^{-715}N\). Adding any separately proved fractional/geometry error \(\le10^{-658}N\) yields the needed \(5\cdot10^{-656}N\) allowance of \hyperref[src:Relative-paired-entry]{Relative-paired-entry}. This imposes no comparable small-support test on the \(J_0,J_2\) rows, which have their own larger forecasts.
\subsection{Exceptional Finishing at the Larger Core Scale}\label{src:Large-exceptional-finish}
\noindent\emph{Archival source: }\nolinkurl{proof/Large-exceptional-finish.md}\par\smallskip\noindent\emph{Exceptional finishing at the larger core scale}\par\smallskip
\textbf{Downstream of the two-tier entry.} Use \hyperref[src:Short-stock-87]{Short-stock-87} (SC87), \hyperref[src:Short-C-stock]{Short-C-stock} and their dependencies. Leave the \textbf{regular} block parameters \((\eta,\delta,\beta,\gamma)=(10^{-4},2.5\cdot10^{-7},10^{-18},10^{-41})\) unchanged. Assume \hyperref[src:Two-tier]{Two-tier} has moved all bins too large for those regular blocks into the exceptional, paired or giant-partner schedules, gives \(f\le2\cdot10^{-9}n\), and bounds the nonleaves of each active guest by \(T_{\rm L}=\lceil4\gamma_{\rm L}n\rceil\) with \FitDisplay{\gamma_{\rm L}=10^{-29},\qquad
 \gamma'_{\rm L}=T_{\rm L}/n\le5\gamma_{\rm L},\qquad
 \epsilon=\gamma_{\rm L}/128,\qquad n\ge10^{1800}.} Bin limits, donor block scales, main Hall schedules and the actual regular-block interface are the same. Assume the separate low-forest and slot argument at these scales with \(D_0=64,\ D_1=64/\gamma_{\rm L}\), global damage degree \(B_*=10^{-20}n\) and \textbf{per-pair} damage degree \(B^\dagger\le10^{-11}b\). This note supplies the larger-core exceptional, mixed-cell, guard and crossing steps. The high cut, regular leaf-reserve counts and aggregate stock are not inferred from per-guest core size alone.

\subsubsection*{1. Literal large- and small-remainder tests}

For \hyperref[src:Mixed]{Mixed} (M) §§2--4 take \FitDisplay{J=4\cdot10^6,\qquad \xi=1/J=2.5\cdot10^{-7},
       \qquad K_0=10^{23},\qquad H=300.} Keep the peeling and auxiliary selection; in particular if \(p>0\) and a guest has no single choice then \(p>K_0\), so \(J+p/20<p/8\). Whenever \(d\ge p/20\) groups require a spread factor, \(d>K_0/20\). In a small assisted remainder \(q>K_0\) follows instead from the average old pile size \((n/2-T_{\rm L})/T_{\rm L}>K_0\); no assumption that this remainder grows with \(n\) is needed. With \(p\le1.01\epsilon n\) we have \(q\le9p/8\), and \(3\cdot10^6q<(J+102)p\) pays the guard-prefix alternative. The original leaf stock in M §2 is retained: \(K_0T_{\rm L}\le5\cdot10^{-6}n\). The loss from low-weight sites is this product, and sites with \(d_v>100\gamma'_{\rm L}w_v\) lose at most \(2n/100\) in weight, before the independent-set and heavy/light choice; thus the original \(.1n\) stock of the required parity and type still fits for every guest of size at least \(n/2\). Prefixes cost at most \(9m+(J+102)p\) before the selected \(309m\), all negligible against \(.1n\) since \(m\le f\) and \(Jp<3.2\cdot10^{-25}n\).

For the joint selected and auxiliary weight cap use stop \(400m\) and count an overshoot of at most \(9m\) as in SC87. Then \FitDisplay{\begin{aligned}
 100\gamma'_{\rm L}\,[409+8(J+200)]&<2\cdot10^{-19},\\
 200\gamma'_{\rm L}(10^{10}+1)&<2\cdot10^{-16}.
 \end{aligned}} Consequently the four M/ET consequences can use \(2J\cdot10^{-19}m,\ 4\cdot10^{-13}m^2,\
 2\cdot10^{-19}(H+9)m^2\), and \((2\cdot10^{-19}m+1)(H+9)/.333\), respectively. The last is the earlier-\(y\) light pair compensator. Where the spread case is used the degree prefactor is \(20000\gamma'_{\rm L}p\), so its fixed-label weight bound \(20000\gamma'_{\rm L}p(101p+1200p)\) is \(<3\cdot10^{-20}dp\) using \(p\le20d\). Relative to \(d\), its donor cap at \(10^{-10}d\) loses \(<1.1\cdot10^{-13}d\) choices, and each update adds at most \(101p/K_0<2.1\cdot10^{-20}d\). Thus the same \(2\cdot10^{-10}d\) parent-edge losses and \(10^{-8}d\) combined exclusions hold. The larger \(\xi\)-overshoot remains harmless: the fixed-label mean inequality gives \(a_x\ge a-(\xi+10^{-8})p\), and summing at a last insertion gives \(a_x\le a+\xi p+10^{-6}p/10\). In particular the auxiliary degrees still lie in \(100p\pm.001p\). The sample chord at \(1/\xi\) still gives both small- and large-set unions in M §3.2. As \(J\xi=1\) exactly, the cyclic quota and all \(p\)-factor payments are unchanged.

The guard count remains valid in \hyperref[src:Aggregate-core]{Aggregate-core} §§2--3: \(3\cdot10^6q/K_0\le3\cdot10^{-17}q\) in injectivity and one donor update, while the guard-incidence test at \(10^{-6}q\) excludes fewer than \(1.5\cdot10^{-14}d\) donor choices. The extra earlier guard-neighbor cap uses the second displayed inequality. The usual removal of previous centers, preserved two-guard common neighborhoods, and exact spanning star forests therefore work with the same eligibility and capacity bounds. Donor charges in \(W_0\) use \(15T_{\rm L}\) instead of \(15T\) and at most \(2J10^{-19}f\) for older auxiliary edges, still below \(2\cdot10^{-17}n\) together with \(b\) and the quantified small terms of SC87. The active giant-partner \(W_D\) counts use \(T_{\rm L}\) in exactly the same separate charge, giving \(401|D|+15T_{\rm L}+b<2\cdot10^{-17}n\). The original far and near disjoint palettes and \(s\) bounds thus remain.

\subsubsection*{2. Count cyclic co-occurrences by their intervals}

Apply the three-cell construction only after the same peeling rules. If \(p=0\), there are no auxiliary placements and apply the very same mixed selected-site argument with empty auxiliary set to pay \(K_Z\); the pure VL side retains its original subsequent rejoin. In the nontrivial case \(m\ge1/(150\gamma_{\rm L})>6\cdot10^{26}\). Take light weights \(\le m^{.885}\) and heavy above that threshold for the whole chosen class in each guest.

In the heavy allocation a cyclic guest uses \(J\) consecutive cyclic labels for its initial auxiliaries. Each cyclic label belongs to at most \(J\) such sets and meets at most \(2J\) other labels in \textbf{cyclic--cyclic} pairs. These conclusions hold before, during and after every prefix; if cyclic auxiliaries are skipped they are vacuous. The number of all other occurrences in a guest or at a label is at most \(c_m=2201m^{.115}\): prior weighted spread plus selected load at a label is at most \(200p+409m\le2009m\), guest load at most \((100+\xi)p+309m<1110m\); the single/outside cases add at most two. Guards and centers in \(Q\) are at different labels and not used in these \(Z\)-pair tests. Set \(G_m=J+c_m\). In the co-occurrence graph on the \(m\) labels, cyclic--cyclic pairs give degree \(\le2J\), cyclic with another type give at most \(2Jc_m\) (count once from the cyclic incidence and once from the noncyclic incidence at this label), and all other pairs at most \(c_m^2\). Thus even before fixing any trial the final-prefix bounds imply \FitDisplay{\mathcal B=G_m(1+2J+2Jc_m+c_m^2)<4\cdot10^{-7}m .} For example at \(m=6\cdot10^{26}\) the ratio is below \(3.12\cdot10^{-7}\); it decreases since the numerator is a polynomial in \(m^{.115}\) of degree at most three. Initially repeated auxiliary pairs are counted as used pairs without requiring uniqueness among them.

At an insertion the already occupied labels of its guest and their used co-occurrence neighbors exclude at most \(\mathcal B\) labels. For any fixed target label \(x\), weight excluded in its cell by injectivity and co-occurrence is at most \(309m\,\mathcal B\), since at most \(G_m\) guests use any of \(x\) or its co-occurrence neighbors. This is the final-prefix deterministic bound, so it also pays their omitted weight throughout the placement. Adding the \(4\cdot10^{-13}m^2\) donor-child exclusion leaves below \(.00016m^2\) whole-cell lost weight; dividing by the cell size costs \(<.001m\). Together with the \(.0001m\) parent-edge count it leaves \(.333m\) admissible choices in each insertion. This explicitly uses the interval structure, not the much larger generic cubic bound in \(J+c_m\).

Let \(\mu_H,\mu_L\) be the two total selected weights divided by \(m\). As in SC87/M, before the stop the heavy greedy placement has load at most \(\mu_H+22m\) and final light expectations lie between \(\mu_L-.01m\) and \(\mu_L+12m\), with the upper bound also through a crossing. The heavy lower estimate is \(\mu_H-10m\) with the just-proved .001 loss; the previous majorants \((H+9)m\) and \((H+9)m/K_0\) still give light pair conditional mean \(<.01m\) (including the earlier-\(y\) term displayed in §1). A late heavy insertion avoids all pairs already present, including auxiliary-only, so the heavy pair contribution is still at most \(9m\).

Use deviation \(20m\) for light loads and \(3m\) for their pair tests, now with increment bound \(m^{.885}\). At conditional mean at most \(350m\), the centered exponential chord at parameter \(.05\) in units of this bound gives either tail exponent at least \FitDisplay{\min\{1-350(\exp(.05)-1-.05),\ 
       1-350(\exp(-.05)-1+.05)\}m^{.115}
             >.55m^{.115}.} The pair upper exponent at parameter one exceeds \((3-.01(\mathrm e-1))m^{.115}\). The union \(8m^2\exp(-.55m^{.115})<.01\) already at \(6\cdot10^{26}\) and improves thereafter. This bound includes the stopped crossing, and on success total selected load is at most \((309+22+12+20)m=363m<400m\), so no stop occurs. In particular \(L_x\ge269m\) and \(Q_{xy}\le20m\); the eligible weight per tail is at least \(248m>230m\) possible from any guest over the two incoming cells. The same Hall argument completes \(K_Z\).

\subsubsection*{3. Exact crossing and the two damage scales}

No preassigned location of a block guest or auxiliary target is changed. In the early palette \(I=Q\cup C\) the two demand bounds stay \FitDisplay{(10^{10}+1)q+409m+(J+200)p<10^{-6}n,\qquad
 3\cdot10^6q+(H+18)m+(J+102)p<10^{-6}n .} A bare prior \(D_1p\le.505n\) may not be paid against the far full palette; as in SC restrict it to \(I\), color those demands first from their lists \(>.49n\), and charge only these actually used heads at the same guest in its later palette. Far \(s+10^{-6}n<.23\eta n\), and near the same exact earlier-head accounting and separated donor lists apply. All of these edges are in \(S\) or cross \(S,R\). Old comparisons on \(T_{\rm L}\) here are with \(h,m,p,n\) as indicated, not with the much smaller regular-block tolerance.

Use the exact row total from SC87 §3. The change to the global damage cap \(B_*=10^{-20}n\) is still negligible in the row correction, which charges at most \(B_*\) per block in share units. In the first-pair coloring the prescribed count errors and the missing lists are instead bounded by \(B^\dagger\le10^{-11}b\). It is below \((6\cdot10^{-5})(\eta/6)b=10^{-9}b\) far and \(.02(.30)b\) near. The damaged first shares, the undamaged near-full chunks, independent orientations and exact modular share correction therefore have the same proofs as SC87. In particular no per-pair coloring is inferred from the larger global degree budget. This completes the stated downstream interface. \(\square\)
\subsection{The Prescribed Paths with Stock at the Larger P Stocks}\label{src:Large-stock-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Large-stock-path.md}\par\smallskip\noindent\emph{The prescribed paths with stock at the larger P stocks}\par\smallskip
This is a conditional extension of the \textbf{P terminal calibration}, not a source of stock or a new common exposure theorem. Its point is to compare the actual D/E and G requirements at the larger stocks without retaining powers derived for an earlier matching. Use \hyperref[src:Direct-path-size]{Direct-path-size} (DP), \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} (FR), \hyperref[src:Whole-paths]{Whole-paths} (WP), \hyperref[src:Live-free]{Live-free} and \hyperref[src:Local-greedy-G]{Local-greedy-G} (LG). Keep the original order-four lists, exact prescribed endpoints and inverse labels, the protected parity leaves, injections, quotas and the full/active \(N,m=N-1\) convention.

Assume the \(P\) branch input of \hyperref[src:Balanced-stock]{Balanced-stock} with \(\theta=10^{-t}\), \(60\le t\le96\) integral, rounded using \(N\) and half-endpoints as usual. Write \(v=t+17\), \textbf{not} \(\log_{10}U\). Use its table, except that A uses \(a_A=10^{-18t-360}\) as in \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods}. Any entry using this \(a_A\) needs an actual proof of the modified A estimates, notably its \textbf{verified} vacancy and absolute marked-test errors and \hyperref[src:Parity-scale]{Parity-scale}; these are independent input conditions here. Retain all the separate conditions of DP §1, including (DE), protected safe trimming, positive stock, and conditional simultaneous proposal cap \(\Pi\le U^6\) with \(U\le10^{10v}\). We show that all remaining \textbf{finite P stages and auxiliary size} fit \FitDisplay{\boxed{\ m\ge10^{600v},\qquad N\ge10^{740t+5110}\ }.\quad\text{(E)}} At \(t=65\) these are \(m\ge10^{49\,200}\) and \(N\ge10^{53\,210}\). In particular they do not bind a verified common exposure at \(N\ge (10^{400})^{155}\).

\subsubsection*{1. Ratios and finite A–C}

The reciprocal decimal exponents of the upper endpoints and branch precisions are \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D&h_E&a_A\\\hline
 &t+4&2t+11&2t+16&5t+84&10t+180&10t+206&10t+246&
     10t+232&10t+200&18t+360 .
\end{array}} The actual \(\lambda,\sigma_0\) meet \(5\cdot10^{-6}\lambda\le\sigma_0\le10^{-4}\lambda\) with the rounded \(1/N\) errors as before. Also \(\lambda_+\le\delta_-^2/100\), \(\delta_+\le\kappa_P/1000\), and \(\sigma_{1,+}<\min\{\sigma_{0,-}/10,\lambda_-^2,\delta_-/2\}\). With \(p_-=7\lambda_-^2\), \(d=\lambda_-\sigma_{0,-}=10^{-4t-27}/4\), and \(\gamma_F=10^{-40}d\), we have \(d\le\delta_-^2/100\), \(\sigma_{1,+}\le10^{-50}d\delta_-\), and \(\gamma_E\le10^{-6}\sigma_{1,-}^2\). In fact the last two ratios are \(0.008\) and \(4\cdot10^{-6}\), respectively, and \(\sigma_{1,+}^2\le10^{-60}\gamma_F d\delta_-^2\). These are exactly the live-set input inequalities; the order needed there is below \(10^{38t+502}\). The numerical ratios (RP) have not changed. Both \(h\)'s are well below \(10^{-35}\).

With \(D_{\rm path}=8\), put \(b_*=p_-^{16}\delta_-^{16}\sigma_{1,-}^2\). The minimum defining the path \(c=\xi_{\rm path}\) is \(\Gamma b_*/(9\cdot10^8)\): indeed the logarithm of its reciprocal is smaller than \(100t+857\) and larger than \(100t+830\), the latter greater than the reciprocal exponent \(18t+362\) of \(a_A/100\). This yields \(1/c<U^{20}\) also on the prospective smaller bulk choice \(U=10^{5t+75}\), but does not waive the actual parent and erased-incidence bounds. The bounds (P0) of DP, in units \(v\ge77\), hold with the present stock: \FitDisplay{p_-\ge10^{-4v},\quad\delta_-\ge10^{-v},\quad\lambda_-\ge10^{-2v},
 \quad\sigma_{1,-}\ge10^{-9v},\quad
 a_A\ge10^{-34v},\quad\Gamma\ge10^{-18v},\quad b_*\ge10^{-98v},
 \quad c^{-1}<10^{116v},\quad\Pi\le10^{60v}.} For the original unmodified A comparisons, \(a_A\le\min(\kappa_P/100,\theta/10^4,\lambda_-^2)\), \(\Gamma\le\min(\sigma_{1,-},\beta/10^4)\) for \(\beta=p_-\delta_-/100\), and \(a_A<\min(\delta_-^2p_-/10^5,\Gamma p_-\lambda_-/10^5,\Gamma\delta_-^2/[10^5(D_{\rm path}+1)])\). Thus the Parity-scale input and the original restricted test 3 spending fit. Do not reimpose the old fourth or fifth entries in (TA); in particular \(4a_A N\) is \textbf{not} a legitimate density-uniform test 1 error at this calibration.

The tests and observations of DP §2 apply with the same absolute deviations \(d_A^*,d_C^*\). At \(m\ge10^{600v}\) the independent error exponent is at least \(N/10^{303v}\), the transposition exponent at least \(N^{.4}/10^{235v}\ge10^{5v}\), and both beat the corresponding polynomial union. Monotonicity of their ratio to \(\log N\) starts below this order. The row/column errors \(100(D_{\rm path}+1)^2(N^{.7}+1)\) are below \(a_A\Gamma b_*N/1000\): after division by \(N\), their exponent pays \(180v\) versus \(150v\) and fixed constants. The separate \(O(\sqrt N)\) edits have still more slack. The paired multiplicity \(r_0=\lceil N^{.3}\rceil\) meets \(r_0\ge4\mathrm e\Pi^2\) as \(180v>120v\). Every original rounding, C feasibility and C Hall comparison in DP §2 uses a smaller reciprocal power. In the B exclusion \(4+8cN+2/c<.9p^2\delta^2N\), use \(c=\Gamma b_*/(9\cdot10^8)\ll p_-^2\delta_-^2\) directly and \(N\ge10^{600v}\) for the finite terms. The other B estimates are the exact original parity capacities with (DE), not estimates on a newly independent model. No residue of \(B_*^{20}\) is needed.

\subsubsection*{2. D/E at their actual reciprocals}

The retained order-four support count of DP §3 remains valid: use \(\zeta_D=10^{-55v}\) in D and the same \(\zeta_E=\min(\tau_E^{80},\sigma_{1,-}\tau_E/100)\) in E. The P0 inequalities used term by term are just those in §1, including \(v\ge77\) to absorb constants. The direct (W-D) size costs less than \(220v\) in the decimal exponent; the C edits and falling factors are paid before each relative test. For (23) the error \(100\lambda_-^{-2}N^{-.4}<c\) follows from \(240v>120v+2\). In (RP) one has \(\tau_D=\lambda_-^2/2\), \(\tau_E=d/10\), both at least \(10^{-4v}\), and \(h_D,h_E,\gamma_D\ge10^{-18v}\). Take \(k_D=5,\ k_E=8\). All elementary used size comparisons of (RP) in DP §3 hold with \(600v\): the largest quadratic comparison is \(km^{-.4}\le e^2\), where \(e=\gamma_D^2\tau_E^4\) and \(e^2\ge10^{-104v}\); the rounding concentration uses \(e^4 m\ge10^{392v}\). Also \(N^{.4}\ge2/\sigma_{1,-}\), \(k/(\tau^3m)\le h\), and the stated exponential projection hold. We do not use (RP-size) as an extra proxy.

Use FR's reserve and WP's stopped whole-run test, without altering either fractional law. For both calls, the following are \textbf{upper bounds on decimal logarithms} of the indicated quantity: \FitDisplay{\begin{array}{c|r@{\quad}c|r}
 1/\tau&4t+29 &Q&40t+320\\
 L&12t+124 &1/\mu_{\mathrm{path}}&34t+560\\
 1/e_0&10t+292 &1/\zeta'&330t+2615\\
 1/\lambda_{\mathrm{path}}&34t+665 &J&34t+670\\
 F_{\mathrm{WP}}&447t+8000 &4QF_{\mathrm{WP}}&487t+8321 .
\end{array}} Indeed \(Q=(100k/\tau)^{10}\), \(L=4(10^{-12}\tau)^{-3}\), \(\mu_{\mathrm{path}}=10^{-80}h/L^2\), and \(\zeta'=10^{-60}h\zeta/100\). The bound on \(1/\zeta'\) uses \(\log_{10}(1/\zeta)\le320t+2320\) in both calls, including \(55v\le320t+2320\). From \(L_0=2\cdot260^{15}<10^{37}\) we have \(A/\log 10\le34t+608,\ A+1<10^5\). Now \(\lambda_{\mathrm{path}}=\mu_{\mathrm{path}}/[10^{100}(A+1)]\) and \(J=\lceil A/\lambda_{\mathrm{path}}\rceil\). To bound \(F_{\mathrm{WP}}\), use \(-\log s_{\mathrm{PN}}\le1.01\lambda_{\mathrm{path}}\), \(J\lambda_{\mathrm{path}}\le A+1\), and \(1.01\cdot13(34t+609)<447t+8000\).

Consequently the deterministic entered pair bound is \(\bar b\le10^{487t+8321}/m\). It meets \(\bar b<\lambda_{\mathrm{path}}\) and the much stronger \(4CB^2(A+1)\bar b<\lambda_{\mathrm{path}}/64\) at \(m\ge10^{600v}\). For active credit, WP's unchanged maximal variance sum \(10^{15}\bar b\), jump \(10^4\bar b\), and tolerance \(\lambda_{\mathrm{path}}/32\) give Bernstein exponent at least \(m/10^{555t+9700}\). Its support exponent is at least \(m/10^{398t+3920}\) using the \(10^{185}\) bound in WP §4 and the actual lower \(\zeta' m\). The reserve and repair exponents in FR are larger: for example \(e_0^2\zeta' m/8\ge m/10^{350t+3200}\), while \(h^2m/(8kQ)\) and the min three-neighbor reserve size have lower reciprocal costs. Also \(2k\le e_0\zeta m/2\). As \(600v-(555t+9700)=45t+500\), these bounds cover every WP/FR union and the same repair caps, including the first entered failure rather than conditioning on extinction of the unmatched mass. This is the original exact match/repair, with no hypothesis on the sign or scale of a test beyond the old positive supports.

\subsubsection*{3. F and G}

For the \(L_F=4\) comparisons use \(B=(2d)^8\delta_-^8\lambda_-^4\ge10^{-48v}\), \(\gamma_F\ge10^{-5v}\), and \(\sigma_{1,-}\ge10^{-9v}\). Then (F1) fits \(10^{110v}\), and the actual live-set size from §1 fits this same order. The old demand parities, physical degrees, no paired-index crossing edges, and Quasi tests carry across exactly. In LG the terminal scale is \(s=\sqrt d=10^{-2t-13.5}/2\le10^{-100}\); hence \(2s^{-370}+2<10^{740t+5110}\). The other two (LG) inputs \(1000L_F/(\gamma_F\delta_-)\) and \(2/\lambda_-\) are smaller than that expression. LG's actual local reserve, labels and exact absorption thus apply. This proves (E).

\subsubsection*{4. Optional older bulk, if no sharper exposure is available}

The J17 bulk (without a new matching) can be used on \(60\le t\le96\) with \(U=10^{6t+100}\ge10^{460}\) and \(N\ge U^{210}\). The only nontrivial lowered logarithmic checks need explicit updates. In \hyperref[src:Smaller-floor]{Smaller-floor} §1 use \(U^{.01}\ge10^{4.6}\) and \(22\log U+1<U^{.01}\); their ratio improves from its value at \(10^{460}\), and all the fixed constants in the matching check still fit their reserved powers. Do \textbf{not} use its §2 older exposure of order \(U^{260}\); use \hyperref[src:Tiered-projection]{Tiered-projection}.

In Tiered §§2--3, write \(v_0=\log N\). At \(N\ge U^{210}\), use \(v_0\le N^{.00006}\) (not the old \(.00005\)); the ratio is checked at \(N=10^{96600}\) and increases. For \(H_0=\log h+\log v_0\), one has \(H_0\le2(\log U)v_0^{.05}\) since \(\log h\le(\log U)/6\) and \(\log v_0\le(20/\mathrm e)v_0^{.05}\). Thus the realized pilot-degree bound is \FitDisplay{100(L+1)q(\ell+1)\le 2\cdot10^6h^4v_0H_0^3
                    \le U^{.8}N^{.00008},} using \(h\le U^{1/6}\), \(16\cdot10^6(\log U)^3<U^{2/15}\) and \(v_0^{1.15}\le N^{.000069}\). Replace the read/realized-degree power \(.00006\) by \(.00008\) only; the ordinary and pin tolerance powers stay unchanged. The added \(Q_0,Q_1\) degrees \(3U^{65.8}N^{.00028}\) and \(3U^{36.3}DN^{.00028}\) still leave the same \(V/10,W/10\), respectively. Both Bernstein/Hoeffding lower exponents as displayed there already allow loss \(.001\) or \(.002\) in the exponent of \(N\), and so are unchanged. The margins with \(U^r\) in all tiered degree, delay, T1 and ratio tests absorb the same fixed constants already at \(U=10^{460}\). In particular \((4W+10V^2)/N<U^{-50}\), \(p_-\delta_->U^{-1}\), and (DE) holds just as in J17. No smaller-order exposure that actually changes the color or distance laws is implied by this paragraph.

The branch arithmetic in \hyperref[src:Mutable-S]{Mutable-S} and in the side-exit and relative-neighborhood comparisons from J17 extends with this \textbf{older} \(U=10^{6t+100}\) exactly: \(X=10^{t+5}\le U^{1/6}\), \(h\le X\), \(10^{4t+23}<Y<10^{4t+24}<U/2\), the S charge is \(10^{-10t-172}<\epsilon_S/1000\), and the P display exponents remain \(-19t-419,-22t-441,-27t-470\). Its marked budget has reciprocal exponent \(22t+425.205\); the relative tolerance in its mixed common-neighbor check is ample since \(b_0/p_-\) costs reciprocal exponent \(12t+278.243\) whereas \(\Gamma^{-1}\) has exponent \(10t+246\), and \(U^{-8}\ll\Gamma p_-^4/10^5\). One must establish those branch conditions afresh for \(U=10^{5t+75}\), or for a new matching tolerance, before using a lower common cutoff. \(\square\)
\subsection{The Ordinary Clock with a Larger Physical Allowance}\label{src:Larger-allowance}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-allowance.md}\par\smallskip\noindent\emph{The ordinary clock with a larger physical allowance}\par\smallskip
This is a conditional height-fifteen substitution in \hyperref[src:Moving-ceiling]{Moving-ceiling} (MC). Retain its entire selection and exposure hypotheses, including the eligible secondary-incidence sum (S), continuation-one, statuses, real unit credits and pretests. Keep \FitDisplay{U=10^{224},\quad U^{15}\le N\le10^{8100},\quad
 v=\log N<U^{.020},\qquad T=U^{-x}N/v,\qquad
 5.52\le x\le5.95,\qquad 3.07\le w\le3.13 .} Thus \(K=\lceil100U^w\rceil\le K_+=\lceil100U^{3.13}\rceil
<U^{3.139}\), \(B=2K+2<U^{3.141}\), and we use MC's \(X\le U^{.188},\ Y\le10^{85}\) with true auxiliary reciprocal \(Y\). The pressure, actual repair, raw support, and terminal obligations are not conclusions of this note.

\subsubsection*{1. Clock and true starting bounds}

Keep \(\lambda=U^{-7.9}\) and the same exact survival rule. Use \FitDisplay{J=\lceil2.44\log U/\lambda\rceil,\quad
 \beta_j=U^{-2.44}S_j^{-.82},\quad
 \nu=U^{-2.425},\quad b_H=U^{-4.93}/v,\quad
 b_L=U^{-11.25}/v,\quad b_{\rm des}=U^{2.20}/N .} The first-crossing argument gives \(U^{2.44}\le S_J^{-1}<U^{2.441}\), \(\beta_j<U^{-.43}\) and \(s_j^{-B}<2\). In the actual heavy pair multiplier take the floor \(U^{-3.16}\). We have \(8X^3<U^{.59}\), \(2U/T\ll U^{-3.16}\), \(KX^3/T\ll1\), \(B U^{-3.16}<1\) and \(b_L/(b_H U^{-3.16})=U^{-3.16}\). Thus the old localization and negligible weighted deletion work. The pre-deletion latest-name estimate is \FitDisplay{512[(K+Y)X^3+(1+10^4\eta K)YX^6]/N
       <U^{3.72}/N<b_L/8,} and \(2YX^3/N<b_{\rm des}/4\).

Use exactly MC's low and high ceilings, including the ordinary-status partition and all naked pairs. At low lengths the two generic starting ratios become \FitDisplay{U^{11.64+3.71t}v N^{-d+\alpha},
 \qquad U^{3.71t-4.94} N^{-(t-1-\alpha)} .} Indeed \(16K_+X^3<U^{3.71}\) and \(32Y/(K_+U^{2.20})<U^{-4.94}\). The following are checks against the \textbf{same} actual incidence counts of MC §2; a saved position costs one fewer \(K_+\) choice.

\begin{itemize}
\tightlist
\item
  For \(d=1\), the two-slot internal triple needs \(15(.829)>11.25+1.128+.020+\log_U(4\cdot404)\), which holds; the identified atom-slot-attachment case has \(2YX^3\) instead of \(404X^6\). Other triples and the four-list use \(15(.658)>11.25+.380+1.128-5.52+\log_U(4\cdot2^{10})\).
\item
  For \(d=2,i=1\), use \(15(1.610)>22.77+.020\) on the triple, \(15(1.268)>22.77-6.26+.020\) at lengths four and five by the \(O(NK_+)\) count, and \(15(1.097)>22.77-6.26-5.52\) by \(6K_+T\) at six. At \(i=0\) use \(15(1.268)>19.06-3.13+.020\) at five, and \(15(1.439)>19.06+.020\) below five. At \(i=2\) use the ordered-edge saving \(15(1.610)>26.48-3.13+.020\).
\item
  At \(d=3,i=0\), \(15(1.536)>22.77+.020\); at \(i=1\) use \(15(1.536)>26.48-6.26+.020\) above length six and \(15(1.878)>26.48+.020\) otherwise. At \(d=4,i\le1\), use \(15(2.146)>30.19+.020\) through length nine and \(15(1.975)>\max(30.19-6.26,26.48)+.020\) at ten, where \(i=1\) forces a slot and ordered edge. For \(d\ge5,i\le1\) the generic check starts with \(15(2.414)>33.90+.020\) and \(15(.439)>3.71\). At \(i=2,d\ge3\), \(15(.610d+.390)>11.64+3.71(d+2)+.020\). For restricted lists, \(15(.268)>2.48\) at \(t=2\), and \(15(.439t-.781)>3.71t-4.94\) from \(t=3\).
\end{itemize}

All leave the initial factor four. The integer and status counts and unavailable cases, including the two-label sextuple, are unchanged.

\subsubsection*{2. Conditional upper hierarchy}

For the low steps, the same coefficient parts have the MC gains \(.390,.171\), with heavy divisor \(U^{-3.16}\). The cumulative variance at \(1/4\)-scale is bounded by \FitDisplay{10^7[U^{-.268}+2 U^{-.124}+ U^{-2.527}/v] ,} by \(15(.390)=5.85,\ 15(.171)=2.565\), and \(11.25-2(3.141)-2.441=2.527\). The small drift, one-sided \(4\lambda\) positive increment, and all low unions therefore hold exactly as in MC.

For the high tests \(K\le N^{.210}\) and \(N^{-.17}S_J^{-1}\le U^{-.109}\). The starting checks use \(15(.11)>.564\) and \(15(.11t-1.89)>1+.564t\) from \(t=49\). Retain MC's \(.17l+(.55-.02j/J)(t+u)\). The actual position-induced extension gains at least \(.17+.53-.210=.490\); at the low exit \(2+.171(97)-17-49(.53-.210-.219)<-3\). Thus MC's \(2S_j^{-1}N^{-.48}\) coefficient remains valid. The true contraction still gives \(\gamma=1-.05\lambda t\) by \(v\ge15\log U,\ J\lambda<3\log U\). The discounted high variance is at most \FitDisplay{(20/t)(96B S_J^{-1}N^{-.48}+4B^2 b_L/S_J)
                      < U^{-1.59}/t.} So the stopped, one-sided proof still pays each union indexed by \(t\), including the real atom and position choices.

\subsubsection*{3. Unit, signed and hole tests}

Here \(B^2b_L/b_H<U^{-.038}\). The same 258, 17 and \(U^{.04}\) factors of MC suffice for variance, drift and jumps in units of \(b_H/S_k\). At \(\beta_k/64\) the variance ratio is at least \(vU^{.05}S_k^{-.64}/(4096\cdot258)\), the jump ratio at least \((v/64)U^{4.93-.04-2.44-.18(2.441)}\). Even the former divided by four pays \(1000v\). Use the same entered prefixes and stopped interpolation.

For the thin signed exposure we have \(2304\lambda B<1\), \(\lambda N/B>N^{.26}\), \(600J\lambda B^2N<U^{6.31}N\), jumps \(<U^{6.30}\). At \(U^{-2.68}N\) the centered exponent is \(>N/U^{11.72}>N^{.21}\). The old active-support control applies at this same tolerance. The drift and end estimates are \FitDisplay{15U^{-2.44}/.18+40B\lambda+11 b_H/S_J+
       176J\lambda^2<\nu/10,\qquad 10 U^{-2.44}<\nu/10.} Thus the actual signed, marked-support and missed tests give the same conclusions at the new \(\nu\), and the true spread is \(\Pi<U^{2.22}\) under MC's same proposal and actual repair opportunity assumptions.

For the hole tests take \(Q=U^{-2.15}\), actual per-list exceptional deficits and deterministic omissions at most \(2U^{-3.085}N\) each, and the same prelisted paired and unfiltered masks. Use \(2U^{-2.44}/.18\ll Q\) and the centered tolerance \(U^{-3.30}N/2\); the exponent exceeds \(N/U^{13.0}>N^{.13}\). This retains the genuine MC upper coefficients \(U^{-2.14}\) on the list length and \(U^{-3.065}N\) on both the additive term and the two-hole count. In the corresponding weighted receiver application a proposed expenditure exponent \(d=2.395\) has \(2.2\cdot10^5\nu<.042U^{-d}\). Neither this final comparison nor the signed bounds imply the actual pressure, witness or endgame inputs. \(\square\)
\subsection{A Third Conditional Path Stock}\label{src:Larger-P-stock-36}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-P-stock-36.md}\par\smallskip\noindent\emph{A third conditional P stock at \(\theta=10^{-39}\)}\par\smallskip
Keep the exact hypotheses and conclusion of the local A--G proof \hyperref[src:Larger-P-stock-37]{Larger-P-stock-37}. This note changes the P path parameters, not the core threshold or classification. Use \(\theta=10^{-39},\ U\ge10^{224},\ X_P=8.5\cdot10^{41}\), \(m=N-1,\ N=2n+1,\ D_{\rm path}=8\). Require the actual enlarged slot and pair protective laws, the geometric, signed, sparse, raw and marked entrance tests (including the actual (DE) counts), ordinary matching and conditional incidence bounds, and \(N^{.3}>4\mathrm e\Pi^2\). These require separate verification at the new height and \(\kappa\); this note is not that verification. The conditional local order is \(m\ge10^{8100}\).

\subsubsection*{1. Stock and entrance arithmetic}

Use half lower endpoints in the first four columns: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
-\log_{10}&40&83&88&262&531&557&597&583&551&852 .
\end{array}} Then \(b_0=10^{-770}\), \(p_-=1.75\cdot10^{-166}\), \(p_-\delta_-=8.75\cdot10^{-207}>U^{-1}\), \(d=10^{-171}/4\), \(s_G=\sqrt d=10^{-85.5}/2\), and \(\gamma_F=10^{-40}s_G^2\). As before the actual F law uses the original \(d\). The two Live-free upper restrictions have reciprocal logs \(261.90309\ldots<262\) and \(523.80618\ldots<524\), respectively. Also \(10^{-531}<10^{-6}\sigma_{1,-}^2\). The \(\delta_-/\lambda_+\) and \(\sigma_0/\lambda\) ratios continue to hold. Use the retained \hyperref[src:Retained-parity-clipping]{parity clipping} with \(c=\xi_{\rm path}=10^{-2000}\), \(b_{\rm ret}=10^{-1170}\), and the independently verified (DE). Its finite comparison and exact (23) hold at the claimed local order; in particular \(p^2\delta^2>10^{-413}\).

Put \(Y=100/p_-\), so \(X_P^4<Y<10^{168}\), \(X_P^2Y^2<U^2\) and \(1/a_A<U^4\). At \(U=10^{224}\) the two doubled structural costs with this actual \(Y\) and \(\zeta_{\rm bulk}=10^4 U^{-5}\) are below \(6.0\cdot10^{-771}\) and \(8.3\cdot10^{-856}\). The first is less than \(.6b_0\); the true \(X_P(a_A+2/N)\), measured, scalar and incidence costs are much smaller than the leftover \(.4b_0\). The other structural cost and the same separate charges fit \(a_A/1000=10^{-855}\). The independently measured scalar \(U^{-5.65}\), sparse \(10U^{-15}\), matching \(\nu\le U^{-5.95}\), actual P repair \((\nu+2U^{-5.7})N\), and preliminary marked term \(10X_P U^{-12.30}\) give marked error \(<10^{-1263}\), below \(\Gamma\sigma_{1,-}^2\delta_-^2/100\). The mixed raw budget is \(<10^{-985}<\Gamma p_-^2\delta_-/10^8\). The actual four-raw spending \(<10^{-1276}\) is below \(\Gamma p_-^4/10^8=9.37890625\cdot10^{-1269}\). The separate \(120U^{-7}+16(\nu+4U^{-6.25})\) comparison to \(\Gamma p_-^4/10^5\) remains true. These bounds do not turn preliminary normal suppressions into raw expenditures. The direct entry inequalities continue to hold, including \(a_A<\Gamma p_-\lambda_-/10^5=
8.75\cdot10^{-852}\) and \((2X_Pa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\).

\subsubsection*{2. Actual finite A–G checks}

Take \(b_{\rm loc}=10^{-992}\) in the finite A/C comparisons of Tighter-P-floor: the largest reciprocal log of the retained C indexed support is \(<988.322\), from the same four physical and eight mask factors and the exterior \(1/3\). The C transposition exponent is \(>N^{.4}/10^{3212}\). The actual Hall, parity and deterministic finite edits fit. Keep \(\zeta_D=\zeta_E=10^{-1810}\); (W-D) is below \(10^{7263}\). The exact aggregate (23), all direct projection checks and (F1) with Live-free have smaller floors. Keep \(e_{\rm side}=10^{-1600}\) for the E side-only substitution, with \(.4\log_{10}m\ge3240>3200+\log_{10}8\); ratios to the same positive forecasts improve.

The reciprocal logs of \(\tau_D,\tau_E\) are \(166.90309\ldots,172.60206\ldots\), and those of \(\mu_{\rm path}\) are \(1737.62266\ldots,1739.81648\ldots\). In particular \(A_{\rm WP}+1<4116,\ \lambda_{\rm path}>
10^{-1844},\ Q<10^{1760}\), and the exact-rate inflation bound is \(s_{\rm PN}^{-J}<10^{1788}\). Use the \(.228\) real-rank slope and the two-site refinement of Larger-P-stock and Tighter-P-floor. At \(d_{\rm lab}=1\) the numerator is \(<10^{700}\) against \(m^{.092}\ge10^{745.2}\); at larger deficits use the same \(.204d_{\rm lab}\) slack. The pair ceiling, legal reserves and real-token ownership are unchanged. The normalized live exponent exceeds \(m^{.228}/10^{1799}\). The active pair cap \(10^{1788}m^{-.68}\), unit tolerance \(\lambda_{\rm path}/32\) and same variance \(10^{15}\bar b\) give unit exponent \(>m^{.68}/10^{5496}\), at least \(10^{12}\) at the lower order. The two support exponents exceed \(m/10^{6100}\), using reciprocal logs \(1740,643,2455\) for \(\mu,e_0,\zeta'\). All the unchanged fixed reserve, split and conditional repair checks have smaller floors, with the same tested supports and small-set errors.

For G retain the orientations and cubic ledger of Tighter-P-floor with \(s=s_G\); \(2s^{-92.10}+2<10^{7903}\). The score-deviation, absorber deletion and geometric sample comparisons all improve relative to the required orders with the larger \(s\) here: \(2\cdot10^{23}s^{.30}<1\) and \(s^{2.5}/\alpha<10^{-34}s^2\). In the actual rank-three matching use the same divisor \(10^{90}(A+1)\). We still have \(\lambda_{\rm G}\ge s^{6.1}\), \(\lambda_{\rm G}/32\ge s^{6.12}\), \(J\le s^{-6.2}\), \(z^{-2J}\le s^{-10.6}\), and all unit-credit comparisons. For the potential and support tests use variance \(s^{-.25}q\), jump \(s^{-.064}\), and \(\mu q/(100L_0)\ge s^{5.070}q\), since \(.070\log_{10}(1/s)>\log_{10}(819200)\). Both exponents \(n_{\rm level}s^{27}\) and \(n_{\rm level}s^{19.42}\) pay the same unions. The relative vacancy comparisons use \(\mu/\rho^2<2\cdot10^{-50}\); all Local-greedy-G losses remain below their stated thresholds, as in Larger-P-stock-37, and the exact fibre and cubic payments are unchanged. This proves only the claimed local order. \(\square\)
\subsection{A Second P-only Stock Increase with the Same Core Threshold}\label{src:Larger-P-stock-37}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-P-stock-37.md}\par\smallskip\noindent\emph{A second P-only stock increase with the same core threshold}\par\smallskip
Use the actual common inputs of \hyperref[src:Larger-P-stock]{Larger-P-stock} and \hyperref[src:Tighter-P-floor]{Tighter-P-floor}, at the new positive P quotas below. The core threshold and required nonpin fraction are still \(\theta=10^{-39}\), not \(10^{-37}\). In particular separately verify the enlarged raw P protection \(\delta_P\le\kappa_P/10\), including its physical/slot inflations, all signed, spent, trim, and independently protected raw and marked tests, the prescribed endpoint and parity leaves, the actual ordinary matching and its conditional repair, \(N^{.3}>4\mathrm e\Pi^2\), and the (DE) assumptions. Nothing here supplies the requisite common exposure, S substitution, or matching heights. Use \(m=N-1,\ N=2n+1\), \(D_{\rm path}=8,\ U\ge10^{230}, X_P=8.5\cdot10^{42}\). The conditional local size proved here is \(m\ge10^{8250}\).

\subsubsection*{1. New P row and numeric entrance checks}

Use half endpoints for the first four columns: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
-\log_{10}&41&85&90&267&541&567&607&593&561&875 .
\end{array}} Then \(b_0=10^{-789}\), \(p_-=1.75\cdot10^{-170}\), \(p_-\delta_-=8.75\cdot10^{-212}>U^{-1}\), and \(d=\lambda_-\sigma_{0,-}=10^{-175}/4\). Take \(s_G=\sqrt d=10^{-87.5}/2\) and \(\gamma_F=10^{-40}s_G^2\), with \textbf{no} change of \(d\) in F. The first Live-free restriction has right reciprocal log \(266.90309\ldots<267\); the squared condition has \(533.80618\ldots<534\). Also \(10^{-541}<10^{-6}\sigma_{1,-}^2\). The ordinary (RP) fraction ratios remain identical, including \(\lambda\le\delta_-^2/100\) and the two endpoints of the allowed \(\sigma_0/\lambda\) ratio.

Use \hyperref[src:Retained-parity-clipping]{Retained-parity-clipping} with \(c=\xi_{\rm path}=10^{-2000}\). The \(b_{\rm ret}=10^{-1170}\) bound in that note still holds for this larger stock. The upper restriction there on \(c\) has reciprocal log \(<1786\); its greedy comparison and all finite inequalities hold already at \(m=10^{8250}\), since \(p^2\delta^2>10^{-423}\) and \(2/c=2\cdot10^{2000}\). The separate geometric counts must use this \(c\), and \(1/c<U^{19}\). We do not use the old crude product definition of \(c\) for a stronger full B.v test family.

Let \(Y=100/p_-\). Then \(X_P^4<Y<10^{172}\), \(X_P^2Y^2<U^2\), and \(1/a_A<U^4\). At \(U=10^{230}\) the doubled structural lower and upper costs with \(Y\) itself are below \(6.0\cdot10^{-793}\) and \(8.3\cdot10^{-881}\), respectively. Even using \(10^{172}\) in the upper bounds, each easily fits its respective \(b_0\) and \(a_A/1000\) budget, with the independent measured, scalar, matching and incidence charges. In particular, under the true scalar \(U^{-5.65}\), real sparse loss \(10U^{-15}\), \(\nu\le U^{-5.95}\), and genuine \((\nu+2U^{-5.7})N\) repair bound, the marked cost \(100(U^{-5.65}+10X_P U^{-12.30}+2\nu+2U^{-5.7})\) is \(<10^{-1297}<\Gamma\sigma_{1,-}^2\delta_-^2/100\). The mixed raw term \(10^5X_P^3\zeta_{\rm bulk}<10^{-1012}<
\Gamma p_-^2\delta_-/10^8\). The genuine four-raw spending is \(<10^{-1310}<\Gamma p_-^4/10^8=
9.37890625\cdot10^{-1295}\). The separate \(120U^{-7}+16(\nu+4U^{-6.25})\) comparison to \(\Gamma p_-^4/10^5\) holds. No generic scalar or normal suppression cost is added to the raw comparisons. The direct \(a_A\) inequalities hold, including \(a_A<\Gamma p_-\lambda_-/10^5=8.75\cdot10^{-868}\), \(12a_A/\delta_-<\Gamma/10^5\), and \((2X_Pa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\).

\subsubsection*{2. A–F}

Use \(b_{\rm loc}=10^{-1016}\) only for the finite A/C errors of Tighter-P-floor §1: its smallest retained C indexed forecast now has cost at most \(4\log_{10}(1/p_-)+8\log_{10}(2/\delta_-)+\log_{10}3
<1012.322\). The other retained reference products are larger. The C transposition exponent is \(>N^{.4}/10^{3280}\). All deterministic \(O(N^{.7}+\sqrt N+1)\) changes, rounding and the actual Hall comparisons fit. Keep the larger \(10^{-1810}\) positive D/E floor; (W-D) has order below \(10^{7293}\). The exact aggregate (23), separate direct E projection and the Live-free, (F1) and rounding checks have smaller floors. Retain \(e_{\rm side}=10^{-1600}\) in precisely the E side-bit and flip tests of Larger-P-stock §2. Here \(\log_{10}(1/\tau_E)=176.60206\ldots\), so its \(e_{\rm side}/\tau_E^3\) and \(e_{\rm side}/\lambda_-\) ratios remain negligible against \(\gamma_D\); \(.4\log_{10}m\ge3300>3200+\log_{10}8\).

Keep the \(.228\) real-rank slope and the two-position forcing refinement of Tighter-P-floor §2. The two reciprocal logs of \(\tau_D,\tau_E\) are \(170.90309\ldots,176.60206\ldots\); those of \(\mu_{\rm path}\) are \(1771.62266\ldots,1773.81648\ldots\). Thus \(A_{\rm WP}+1<4194,\ \lambda_{\rm path}>10^{-1878}\), \(Q<10^{1800}\), and the sharper actual-rate argument gives \(s_{\rm PN}^{-J}<10^{1822}\). The \(d_{\rm lab}=1\) numerator is \(<10^{715}\) because two fixed interior sites force at most two edges, against spare \(m^{.092}\ge10^{759}\). For larger deficits the \(.204d_{\rm lab}\) power is more than sufficient for the \(10^{1100d_{\rm lab}}\) cost. The pair ceiling has spare power .32. Using the same normalization and stopped treatment, the live exponent exceeds \(m^{.228}/10^{1833}\) and the unit exponent exceeds \(m^{.68}/10^{5600}\). The latter uses \(\bar b=10^{1822}m^{-.68}\), tolerance \(\lambda_{\rm path}/32\) and the same variance \(10^{15}\bar b\). At the lower endpoint it is \(>10^{10}\), enough for its polynomial union, and its ratio to \(\log m\) increases. The two local potential and support exponents exceed \(m/10^{6200}\) from reciprocal logs at most \(1774,653,2465\) for \(\mu,e_0,\zeta'\), respectively. The reserve/split concentration and legal path repairs still have smaller floors. No variance proof uses a condition on future path success.

\subsubsection*{3. G}

Use the s-scale changes of Tighter-P-floor §3 and the same rank-three law of Larger-P-stock §3 with \(s=s_G=10^{-87.5}/2,\ M=\lceil s^{-27.1}\rceil\). The host requirement \(2s^{-92.10}+2<10^{8087}\) and both smaller global G terms fit. The new orientation deviation and cap remain \(s^{40},s^{25}\). The cubic absorber inequality \(2\cdot10^{23}s^{.30}<1\), first-level deletion comparison \(s^{2.5}/\alpha<10^{-34}s^2\), tested complement fresh choices, relative projection and fibre tests all still hold at this \(s\). No role-edge is used twice.

With the same \(\lambda_{\rm G}\) divisor \(10^{90}(A+1)\), \(A+1<1046<5.2\log(1/s)\), the inequalities \(\lambda_{\rm G}\ge s^{6.1},\ \lambda_{\rm G}/32\ge s^{6.12}\), \(J\le s^{-6.2},\ z^{-2J}\le s^{-10.6}\) hold. The unit variance, jump and exponent \(n_{\rm level}s^{27}\) are unchanged. For the local potential and active support use \(s^{-.25}q\) variance and \(s^{-.062}\) jump (\(245760<s^{-.062}\)), and \(\mu q/(100L_0)\ge s^{5.069}q\), since \(.069\log_{10}(1/s)>\log_{10}(819200)\). The exponents \(n_{\rm level}s^{27},n_{\rm level}s^{19.42}\) still pay the same unions. For the vacancy and loss estimates use \(\mu/\rho^2<2\cdot10^{-52}\), which satisfies the identical relative and conditional inequalities checked in Larger-P-stock. The exact edge, path and independent guest-slot budgets are unchanged. This proves the claimed local order only. \(\square\)
\subsection{A Larger Path Reserve at the Same Global Stock}\label{src:Larger-P-stock}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-P-stock.md}\par\smallskip\noindent\emph{A larger path reserve at the same global stock}\par\smallskip
This is a conditional P-only local order. Keep the \(\theta=10^{-39}\) stock and S law of \hyperref[src:Smaller-stock-paths]{Smaller-stock-paths}, and use its exact P premises, with the larger actual P quotas below. In particular the common construction must supply the new protected masks, true P--A and marked tests, the same space and incidence conditions (DE), the prescribed parity leaves, and \(N^{.3}>4\mathrm e\Pi^2\) with the actual proposal constant. The local argument does not prove any such input. The change \(\delta_{P,+}=10^{-42}\) is still less than \(\kappa_P/50\) with the other protected quantities included: \(\delta_{P,+}+10\lambda_+ +2a_A+2/N<\kappa_P/50\), where \(\kappa_P=\theta/10\). This identifies the explicit mask charge, not a replacement for the bulk exposure proof.

Write \(N=2n+1,\ m=N-1\), \(U\ge10^{235}\), \(X_P=8.5\cdot10^{43}\) and \(X_S=10^{44}\). The P size obtained below is \FitDisplay{m\ge10^{9130}.\quad\text{(PL)}} Keep \(D_{\rm path}=8\). For example \(N\ge U^{39}\) would meet the separate proposal test if \(\Pi\le U^{5.1}\); this holds under the actual survival and backup laws detailed in Smaller-stock-paths §3.

\subsubsection*{1. P stock, transfer and F calibration}

Use half endpoints in the first four columns: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
-\log_{10}&42&87&92&272&551&577&617&603&571&894 .
\end{array}} Then \(b_0=10^{-807},\ p_-=1.75\cdot10^{-174}\), \(p_-\delta_-=8.75\cdot10^{-217}>U^{-1}\), and \(d=\lambda_-\sigma_{0,-}=10^{-179}/4\). The original \(\lambda_-,\sigma_{0,-}\) already give \(s_G=\sqrt d=10^{-89.5}/2\), with no G-only rescaling. Use \(\gamma_F=10^{-40}s_G^2\). The first Live-free restriction holds with the original \(d\). For the second squared restriction the reciprocal log of the right side is \(543.80618\ldots<544\); and \(10^{-551}<10^{-6}\sigma_{1,-}^2\). The other (RP) and Live-free ratios are unchanged, including \(\lambda\le\delta_-^2/100\) and \(5\cdot10^{-6}\lambda\le\sigma_0\le10^{-4}\lambda\). The clipping constant from Smaller-stock-paths satisfies \(\log_{10}(1/c)=4627.484\ldots<20\log_{10}U\).

For positivity and entry eligibility use \(Y=100/p_-\in(5.71,5.72)\cdot10^{175}\) and, when an upper cap rather than the exact reciprocal is needed, \(Y_*=10^{176}\). Then \(X_P^4<Y\), \(X_P^2Y_*^2<U^2\), and \(1/a_A<U^4\). The separate true normalized scalar \(U^{-5.65}\), true sparse loss \(10U^{-15}\), \(\nu\le U^{-5.95}\), and both real incidence bounds of Smaller-stock-paths can be used as there. Even with \(X\) rounded up to \(10^{44}\) and \(Y_*\) in the two structural costs, they are at most \(2\cdot10^{-809},2\cdot10^{-899}\) at \(U=10^{235}\). They fit \(b_0,a_A/1000\) with the separate measured, scalar, matching and incidence terms. The marked cost is \(<10^{-1325}<\Gamma\sigma_{1,-}^2\delta_-^2/100\); mixed raw \(\le10^{-1034}<\Gamma p_-^2\delta_-/10^8\). Four-raw actual spending is \(<10^{-1339}<\Gamma p_-^4/10^8=
9.37890625\cdot10^{-1321}\). It still excludes the generic scalar error. The separate \(120U^{-7}+16(\nu+4U^{-8})\) comparison to \(\Gamma p_-^4/10^5\) holds. Also \(b_0/p_-<10^{-633}\), \((2X_Pa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\), \(12a_A/\delta_-<\Gamma/10^5\), and every direct bound on \(a_A\) persists, including \(a_A<\Gamma p_-\lambda_-/10^5=
8.75\cdot10^{-884}\). No entry accuracy or integrated charge is inferred merely from the numerical tolerances.

\subsubsection*{2. A–F at the smaller order}

Transfer the exact A/C finite arguments of Smaller-stock-paths with the same \(b_{\rm loc}=10^{-1170}\), since their positive stock inputs have only increased. The C transposition exponent is at least \(N^{.4}/10^{3610}\). The same deterministic edits, separate Hall and rounding checks hold at (PL). The (W-D) order is below \(10^{7323}\), using \(\zeta_D=\zeta_E=10^{-1810}\) and the same (increased) retained support products. Keep exact aggregate (23), the direct E projection and integer tests, and no larger proxy for D or E. In particular \(100\lambda_-^{-2}/N<c\), \(N^{.4}\ge2/\sigma_{1,-}\), \(\exp(30L_E/(\delta_-N))-1\le\gamma_D\), and the two \(k/(\tau^3m)\le h\) comparisons hold. (F1), including the actual \(L_F=4\) and Live-free order, fits \(10^{6160}\).

Use the side-only substitution of Smaller-stock-paths §3 in Relative-pressure §4 with \(e_{\rm side}=10^{-1600}\). It meets \FitDisplay{e_{\rm side}<10^{-4}\gamma_D\min(\tau_E^3,\lambda_-^2),
 \qquad k m^{-.4}\le e_{\rm side}^2,
 \qquad 100m^3\exp(-e_{\rm side}^4m/10^4)<1 .} Indeed \(\log_{10}(1/\tau_E)=180.60206\ldots\) and \(.4\log_{10}m\ge3652>3200+\log_{10}8\). The same individual errors divided by their anchor, pressure and row forecasts are at most \(12e_{\rm side}/\tau_E^2\), \(2e_{\rm side}/\tau_E^3\), and \(26e_{\rm side}/\lambda_-\); these are negligible against \(\gamma_D\). The excluded flips and already saturated rows cost fewer than \(q/50\), \(q\ge.99\lambda^2N^2\). The exact side counts, parity and pressure tolerance are unchanged, including \(30m^{-.4}<\gamma_D\tau_E\) for the separate \(r_1\) comparison.

For the two real-rank calls, the reciprocal decimal logarithms of \(\tau_D=\lambda_-^2/2,\ \tau_E=d/10\) are \(174.90309\ldots,180.60206\ldots\), respectively, and those of \(\mu_{\rm path}\) are \(1805.62266\ldots,1807.81648\ldots\). Consequently \(A_{\rm WP}+1<4272,\ \lambda_{\rm path}>10^{-1912}\), \(s_{\rm PN}^{-J}<10^{1875}\), and \(Q<10^{1840}\). Set \(b_l=m^{-.68-.210(l-2)}\) in the normalized hierarchy.

Here is the only sharper initial forcing estimate. In the completion-count quotient of Fast-terminal-stock §2, prescribing \(j\) interior labels loses at most a factor \(\tau^{-j}\) for their slot-count denominators and \(\tau^{-q}\) for the \(q\) edges of the path with both endpoints specified (including its two old anchors). The same small relative multipliers give total weight at most \(4\tau^{-(j+q)}m^{-j}\) after the split, and zero if the labels are incompatible. For \(d_{\rm lab}=1\), the same split gives \(j\le2,\ l\le3\). With one interior label at most one edge is prescribed. With two interior labels, there are at most \textbf{two} prescribed edges: if the two positions are adjacent, they cannot both touch the old endpoints, since the path has at least three interior positions; if nonadjacent, only their separate endpoint edges are possible. Thus this cost is at most \(4\tau^{-4}m^{-j}\) in either case. With the label split and position factors the numerator is below \(10^{730}\), versus spare \(.11\log_{10}m\ge1004.3\). For \(d_{\rm lab}\ge2\) the original coarser \(4\tau^{-3j}\) is sufficient: using \(j\le2d_{\rm lab},\ l\le2d_{\rm lab}+2\), its cost is below \(10^{1100d_{\rm lab}}\) while the spare power is \(.58d_{\rm lab}-.68\ge.24d_{\rm lab}\). The factor four for the initial caps is covered, and \(4Q/m\) fits the pair spare power .32.

The path matching law, actual survival marginal and entered future-free stopping argument are those of Real-rank-path. The normalized jump is at most \(2B10^{1875}m^{-.210}\); variance at most \(8B(J\lambda_{\rm path})\) times this; the exponent at \(1/4\) exceeds \(m^{.210}/10^{1885}\). The actual pair cap \(10^{1875}m^{-.68}\), the unit tolerance \(\lambda_{\rm path}/32\), and (WP)'s argument give exponent \(>m^{.68}/10^{5800}\). The two potential/support exponents exceed \(m/10^{6300}\), since the reciprocal logs of \(\mu,e_0,\zeta'\) are at most \(1808,663,2475\). The split, reserve and repair exponents are larger, with the same supports, \(\mu=10^{-80}h/L^2\), and positive comparison before discarding any small subset. These pay the same polynomial unions at (PL) and above and leave all vacancy, quota, parity and ownership conclusions unchanged.

\subsubsection*{3. G at \(s=s_G\)}

Use the cubic absorber, \(M=\lceil s^{-27.1}\rceil\), nested deviation \(u^{3/5}\) and other exact parts of Real-rank-path §3, with \(b=m/2\ge s^{-101.60}\). Here \(2s^{-101.60}+2<10^{9125}\); the other global G terms are smaller. The absorber inequality becomes \(10^{19}s^{-81.3}<s^{20}n_1\) since \(2\cdot10^{23}s^{.30}<1\); the first-level tracked loss, substrate, deleted-edge projection, score-repair cap \(s^{35}b\), and fibre comparison are otherwise identical. The sampling bound remains \(4s^{2.84}<10^{-34}s^2\).

For the whole-run rank-three call use \(\lambda_{\rm G}=\mu/[10^{90}(A+1)]\) instead of the more conservative divisor \(10^{100}(A+1)\), with the same \(A,\mu=s^5,z=1-\lambda_{\rm G}(1+\lambda_{\rm G})\) and \(J=\lceil A/\lambda_{\rm G}\rceil\) as before. This is still much smaller than the rate needed by the WP potential drift: its \(\lambda_{\rm G}\)-terms cost at most \(6\cdot10^9 q(A+1)\lambda_{\rm G}\), and the remaining term \(2\cdot10^9 q(A+1)\bar b\), \(\bar b\le s^{12.5}\), is also negligible relative to \(\mu q\). In particular \(A+1<1070<5.2\log(1/s)\), \(J\le s^{-6.2}\), \(z^{-2J}\le s^{-10.6}\), and \(\lambda_{\rm G}\ge s^{6.1},\ \lambda_{\rm G}/32\ge s^{6.12}\). The actual unit drift, variance, jump and exponent \(n_{\rm level}s^{27}\) remain valid, using \(\bar b=s^{-14.6}/n_{\rm level}\le s^{12.5}\). The auxiliary potential and still-active support variance and jump are at most \(s^{-.25}q\) and \(s^{-.061}\). Since \(.067\log_{10}(1/s)>\log_{10}(819200)\), \(\mu q/(100L_0)\ge s^{5.067}q\). Bernstein therefore gives \(s^{10.42}q\ge n_{\rm level}s^{19.42}\) with the unchanged term support. These exponents dominate their unions at \(M\): even \(s^{-.1}>9\cdot10^8\).

In Local-greedy-G use \(\mu/\rho^2=10^{36}s<2\cdot10^{-54}\) in place of the older \(10^{-64}\), exactly as in Smaller-stock-paths §4. The relative vacancy error, first-loss bound, second conditional inner-list loss, p-density projection and veto/fibre comparisons there still hold. In particular \(64\mu p^2 n_{\rm level}<10^{-3}p^2\rho^2u_{\rm inner}\) and \(64\mu/(\alpha\rho)<10^{-14}\). Use its same true unused guest slots and the same exact triangle and cubic-absorber payments. This proves only the stated conditional local order. \(\square\)
\subsection{Wider Sampled Tiles at the Stock}\label{src:Larger-regular-43}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-regular-43.md}\par\smallskip\noindent\emph{Wider sampled tiles at the \(10^{-43}\) stock}\par\smallskip
This gives the \textbf{regular-block input only}. Start from \hyperref[src:Larger-regular-45]{Larger-regular-45} (LR45) and \hyperref[src:Four-owner-tiles]{Four-owner-tiles} (FOT), without an intermediate stock. For \(n\ge10^{1800}\) use \FitDisplay{\eta=2.5\cdot10^{-4},\quad\gamma=8\cdot10^{-35},\quad
 \beta=10^{-15},\quad b=2\lfloor\beta n/2\rfloor,\quad
 T=\lceil4\gamma n\rceil,\quad\delta=2.5\cdot10^{-6},} \FitDisplay{\rho=3\cdot10^{-15},\quad\theta_h=10^{-17},\quad z_m=\rho^8,\quad
 \alpha=2\cdot10^{-4},\quad C_g=6.5\cdot10^{10},\quad A_0=1.3\cdot10^{-8}n,
 \quad e=3.6\cdot10^{-11},\quad \lambda=4.7\cdot10^{-13},\quad K=340 .} Use size width \(10^{-6}n\) and change the sample trigger to \(.915\sigma q\) primary choices, with fallback otherwise. All other masks, caps and triggers remain as in LR45. With these parameters its regular-block lemma holds with fewer than \(6.21\cdot10^{-8}n\) exceptions, both individual degree errors bounded by \(\delta t\) and a remaining \(\lfloor.65t\rfloor\)-factor, where \(t\) is the actual mean in each block.

\subsubsection*{1. Counts and safe prefixes}

There are still 31 flags per interval. Short last groups plus pruning cost at most \FitDisplay{(2\cdot10^6+1)31b+10^{388}<6.21\cdot10^{-8}n.} The width is \(<\eta n/8\), and every guest-to-mean ratio lies in \(1\pm2\cdot10^{-6}\). The same \(\theta_h\) gives the same rank and bucket bounds. Use the new \(\rho\) both for the primary threshold and in the diagonal spare. We have \(4\theta_h n+b\le1.04\cdot10^{-15}n<\rho n/2\) and \(4\theta_h n+T+4t/C_g<.01 A_0\). Thus the diagonal quota proof and the adjustment range \([-3\mu_j,.8\mu_j]\) retain their margins. Also \(4/C_g<21000\rho\), so the previous \(10^6\rho t\) bound pays all bad roles and aggregate rounding errors.

All charged losses for owners, preassigned sites, samples and bad weight in FOT §1 still give ordinary mean \(>.918t\): the sharp large-weight bound is \(.05bt+2\rho t\), the owner allowance is \(.0303bt\), and all other terms total \(<.001bt\) with the new \(\alpha\). Each guest still has \(<.115t\) weight per diffuse pool and \(<1.0001\alpha t/9\) sample there; the concentrated sampled case also has ample available weight. The four permutation bounds are unchanged. In the two-mask arguments the condition \(z_m^2 b\ge10^{-256}n^{.9}\) and the union-mask intersection bound still hold with the same \(k_*\), since \(e\) is unchanged and \(b\) is larger. The two-label mean still uses at most \(1.001t\), by the mean estimate just given.

Through any putative first failure the primary saturated proportion for sample is at most \(3.02/80+2\alpha/.01=.07775\), while for bad it is at most \(7.03/30\). A triggered fallback thus has at least \(.084\sigma q\) or \(.259\sigma q\) primary hits respectively in the corresponding final saturated set. By the simultaneous cut inequality there are at most \(z_m q/(.005\sigma)<10^{-110}q\) such guests, per pool and role. The resulting fallback exclusions are below \(10^{-100}q\), still leaving \(.99\sigma' q\) choices. Sample and bad crossing charges are unchanged. Including both routes, deterministic and random subtypes, preassignments and a possible isolated occupant, the prefix charge is at most \FitDisplay{17\cdot8.1+2(2^{37}-1)(5e+2\rho)+93+43+10+1<335<K .} Since \(T/b<3.21\cdot10^{-19}\), the receiving-pool base exclusions are both below \(\lambda\) by LR45, and \(11KT<10^{-10}b\).

\subsubsection*{2. Expansion, balance and payment}

For sample expansion both routes have at least \(.99\cdot.001q\) choices, so keep the small-set coefficient \(24000h/b\). At \(10^{-6}b<h\le b/2\) use \FitDisplay{\frac{1.001\alpha t}{.915\sigma b}(\sigma h^2+z_m b^2)
        <.548\alpha th} for primary and \(2\alpha t\cdot10^{-110}b<.001\alpha th\) for fallback, by the preceding counts. The coefficient .55 works in the exponential chord: \(.55(\exp(.2)-1)-.16<-.038\), and \(.038\alpha/(2\rho)>100\), so the same union gives sample expansion \(.2\alpha th\).

The subsequent deterministic and random denominators are unaffected by the \textbf{sample-only} trigger. In the terminal witness argument \(r_0=5\cdot10^{-17}\) still has \(2z_m/(\sigma r_0)<e\) and the same monotonicity error \((1.01+.327+1)et+2\rho t+2\rho t/q<2.4et\). The upper excess \((3e/(.99\sigma)+2\rho)t\) is still \(<38et\) diffuse and \(<4et\) concentrated. In the random denominator the extra \(z_m,\rho^4\) terms in \hyperref[src:Fallback-masks]{Fallback-masks} §3 are below \(10^{-50}\); the predictable error is again \(<.6et\), and the two-label coefficient remains \(<.089\). All subtypes therefore retain the LR45 error bounds.

The host error including the width in units of \(t\) is at most \FitDisplay{\max(124\cdot37,40\cdot74)e+50/C_g+2\cdot10^{-6}
       +2.6\cdot10^{-8}+10^6\rho+100\rho
       <2.20\cdot10^{-6}<.9\delta .} The guest width fits and \(2T+2b<.1\delta t\). For the deterministic tip bound \(k\tau<.001\) still holds up to \(\tau\le2\rho\), since \(k=\lceil10\log(1/\tau)\rceil\). Ordinary weight at each diffuse host exceeds \(.90t\) by \(.918-.011-40\cdot37e>.90\); both diffuse Hall payments and the concentrated diagonal payment are therefore unchanged. The nonsampled reserve has its verified diagonal spare. For the sampled reserve at \(z=12\delta\), one has \(.35z\ge4\delta\) and \FitDisplay{.65z=1.95\cdot10^{-5}<2(.2\alpha)/3-2\delta .} This proves exactly the asserted regular interface. \(\square\)
\subsection{Regular Tiles for the Enlarged Exceptional Stock}\label{src:Larger-regular-45}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-regular-45.md}\par\smallskip\noindent\emph{Regular tiles for the enlarged exceptional stock}\par\smallskip
Use \hyperref[src:Larger-regular]{Larger-regular} (LR), \hyperref[src:Four-owner-tiles]{Four-owner-tiles} (FOT) and their dependencies. The conclusion in this note concerns \textbf{only the regular tiles}. In particular \(t\) here is a block's actual mean number of edges, not the stock exponent. Take \FitDisplay{n\ge10^{1800},\quad \eta=10^{-4},\quad
 \gamma=1.15\cdot10^{-36},\quad T=\lceil4\gamma n\rceil,\quad
 \beta=1.4\cdot10^{-17},\quad b=2\lfloor\beta n/2\rfloor,\quad
 \delta=5\cdot10^{-7}.} For at most \(3n\) candidates in the size interval \([n/2,2n]\), with at most \(T\) nonleaves apiece, the regular construction has fewer than \(8.7\cdot10^{-9}n\) exceptions. It gives full own-label blocks of \(b\) guests of size range at most \(10^{-7}n\), every internal edge paid, both degree families of the remaining demand within \(\delta t\) of \(t\), and a regular factor of degree \(\lfloor.65t\rfloor\).

Make the following simultaneous substitutions: \FitDisplay{\begin{gathered}
 \rho=2\cdot10^{-16},\qquad \theta_h=10^{-17},\qquad C_g=6.5\cdot10^{10},
 \qquad A_0=1.3\cdot10^{-8}n,\\
 e=3.6\cdot10^{-11},\quad\lambda=4.7\cdot10^{-13},\quad K=340,
 \quad\alpha=4\cdot10^{-5},\quad z_m=\rho^8 .
\end{gathered}} Keep the four owners, nine pools, both mask densities, routes, triggers and route-specific caps of FOT.

\subsubsection*{1. Groups and prefixes}

In \hyperref[src:Dyadic-C]{Dyadic-C} §1 the heavy cutoff has not changed, and \(\theta_h\le\rho/10\); use the new \(\rho\) both for the primary threshold and its quota spare. There are at most 31 flags per size interval: diffuse, concentrated sampled, concentrated tiny remainder, and at most 28 dyadic remainder intervals since \(2^{28}A_0>2n\). Thus the short groups cost at most \((2\cdot10^7+1)31b\), leaving room for the same \(<10^{388}\) rare-bucket pruning. The rank and bucket bounds are unchanged, and \FitDisplay{4\theta_h n+b<\rho n/2,\qquad
 4\theta_h n+T+4t/C_g<.01A_0.} This retains the diagonal spare \(b\) and the adjusted target interval \([-3\mu_j,.8\mu_j]\). In diffuse blocks \(4/C_g<3.08\cdot10^5\rho\) so the aggregate \(10^6\rho t\) discrepancy still pays the bad weight, owners, core and rounding. In FOT §1 the ordinary mean is still \(>.918t\), an individual guest's total in a pool is \(<.115t\) and its sample there is \(<1.0001\alpha t/9\). The same permutation tests give the sample cap \(2\alpha qt\) and all four bounds (1) of \hyperref[src:Fallback-masks]{Fallback-masks}, where \(q\) is the pool size. The two-mask moment estimates are unchanged; in particular \FitDisplay{z_m^2 b\ge10^{-256}n^{.9},\quad
 .08b(e^2/(1000\log n))^{26}>n^{.36},\quad
 .08e/2>z_m .} These are the FOT bounds using the new terminal scale and \(k_*=\lceil10\log(1000\log n/e^2)\rceil\).

The primary saturated-set fraction for sample is now at most \(3.02/80+2\alpha/.01=.04575\), while that for bad is at most \(7.03/30\). Under the same base induction, a guest using fallback sees these sets in at least \(.049\sigma q\), respectively \(.259\sigma q\), places through the putative first failure. Use the all-cuts bound with gap \(.003\sigma q\) in both cases. Since \(z_m/(.003\sigma)<10^{-120}\), the same fallback eligibility and charges follow. The random stop and deterministic minimum bounds in FOT §2 run now through dyadic index \(36\), since \(2^{36}>C_g\). Through a first crossing, including both route ledgers, the prefix cost in LR is bounded by \FitDisplay{17\cdot8.1+2(2^{37}-1)(5e+2\rho)+93+43+10+1<335<K .} Since the fixed-host owner charge still tests only the receiving pool, LR §1 applies. With \(T/b<3.29\cdot10^{-19}\), both \FitDisplay{10(T/b)(1+K+600+201K),\qquad 10(T/b)(2K+2+70K+K^2)} are below \(4.61\cdot10^{-13}<\lambda\); also \(11KT<10^{-10}b\). This closes the prefix induction simultaneously.

\subsubsection*{2. Balancing, payment and reserve}

For deterministic subtypes retain \(r_0=5\cdot10^{-17}\) and the LR lower test at \(\mu_j-3et\). Here \FitDisplay{r_0<\sigma e/15,\qquad 2z_m/(\sigma r_0)<e,\qquad
 \lambda<\sigma e/6,\qquad 2\lambda/\sigma<.327e.} Hence the weighted witness proof still gives the contradiction: its monotonicity error is at most \((1.01+.327+1)et+2\rho t+2\rho t/q<2.4et\). The final insertion upper excess \((3e/(.99\sigma)+2\rho)t\) remains below \(38et\) diffuse and \(4et\) concentrated. For the random regime \(1.02\cdot3.2\lambda/(\sigma-2\lambda)<.54e\), retaining the \(.6et\) error after the \(z_m,\rho^4\) terms, hence the same \(2et\) conclusion after the chord bound. The two-label coefficient remains below .089, and the altered \(e\) also alters the tiny regime cutoff \(e^2/(1000\log n)\).

The LR omitted-adjustment costs are unchanged. With at most 37 subtypes per family the total host error in units of \(t\) is at most \FitDisplay{\max(124\cdot37,40\cdot74)e+50/C_g+2\cdot10^{-7}
      +2.6\cdot10^{-8}+10^6\rho+100\rho
          <3.93\cdot10^{-7}<.9\delta .} This uses \(A_0/t\le2.6\cdot10^{-8}\) even at the smallest size. The guest width fits as well and \(2T+2b<.1\delta t\). The deterministic ordinary tip argument uses \(k=\lceil10\log(1/\tau)\rceil\le k_*\) and \(k\tau<.001\) for \(\tau\le2\rho\); the actual ordinary mass exceeds \(.90t\) by \(.918-.011-40\cdot37e>.90\). Both owner and ordinary Hall payments of FOT, and the concentrated diagonal payment, therefore apply.

For sample expansion the per-pool bounds and eligibility above give the same small-set coefficient \(24000h/b\), and the large-set coefficient \(.54\); the exponential bound retains \(.08\alpha/(2\rho)>10\). Thus the sampled reserve uses the same \(.2\alpha th\) expansion. With \(z=12\delta=6\cdot10^{-6}\), \(.35z\ge4\delta\) and \FitDisplay{.65z=3.9\cdot10^{-6}<2(.2\alpha)/3-2\delta.} The nonsampled construction has its quota spare as above. This proves the stated block output. \(\square\)
\subsection{Charge Owner Conflicts Only in the Receiving Pool}\label{src:Larger-regular}
\noindent\emph{Archival source: }\nolinkurl{proof/Larger-regular.md}\par\smallskip\noindent\emph{Charge owner conflicts only in the receiving pool}\par\smallskip
Use \hyperref[src:Four-owner-tiles]{Four-owner-tiles} (FOT) and its dependencies. This gives the \emph{same regular-block output}, including the width \(10^{-7}n\), exception count \(<1.41\cdot10^{-9}n\), two degree tolerances \(\delta t\) and \(\lfloor.65t\rfloor\)-factor, at a larger core threshold. For clarity \(t\) in this note is the actual block mean, not a stock exponent. Keep \FitDisplay{n\ge10^{1800},\quad\eta=10^{-4},\quad\delta=2.5\cdot10^{-7},
 \quad\beta=10^{-18},\quad b=2\lfloor\beta n/2\rfloor,\quad
 \rho=10^{-16},\quad\theta_h=10^{-17},\quad
 \alpha=3\cdot10^{-5},\quad z_m=\rho^8 .} Keep the masks of FOT. Change the following constants: \FitDisplay{\boxed{\gamma=9\cdot10^{-39}},\quad T=\lceil4\gamma n\rceil,\quad
 C_g=5\cdot10^{11},\quad A_0=2\cdot10^{-9}n,\quad
 e=4\cdot10^{-12},\quad\lambda=5\cdot10^{-14},\quad K=330 .}

\subsubsection*{1. Prefix charges}

There are still fewer than 70 flags per size interval in the classification of \hyperref[src:Dyadic-C]{Dyadic-C} §1, since \(2^{31}A_0>2n\). The bucket counts, pruning, rank permutation and secondary quotas are unchanged, with \(4\theta_h n+b<\rho n/2\) and \(4\theta_h n+T+4t/C_g<.01A_0\). Hence the adjusted targets still obey \(-3\mu_j\le c_{ij}\le.8\mu_j\). In diffuse blocks, \(4/C_g=8\cdot10^4\rho\), so the aggregate \(10^6\rho t\) error still pays the bad-site bound, owners, rounding and core cost of FOT §1. Its individual-pool bound, ordinary lower bound \(>.918t\), sample, ownership and four permutation estimates remain valid. The mask and intersection proofs only become easier (larger \(e\), fewer subtypes); sample and bad charges are still the FOT bounds since the bad weight cap is measured in units \(t/C_g\). Keep the primary and fallback routes separate, with precisely the sample and bad triggers of FOT §2.

The dyadic indices now range from zero through 39, since \(2^{39}>C_g\). Its prefix proof through any putative first stop, including one random crossing, charges at most \FitDisplay{17\cdot8.1+2(2^{40}-1)(5e+2\rho)+93+43+10+1
        <329<K} in the corresponding units for core degree, later neighboring weight, and occupancy.

For the second base exclusion bound, fix a host \(x\) and use \textbf{only the good weight assigned to the pool of \(x\)}. At most \(KT\) guests have occupied \(x\) by any prefix. Each may conflict with at most 600 other owners. A conflicting guest's weight that could be lost at this host, over the whole prefix, is at most \(.115t\), not its total \(1.01t\): sites outside this pool are never counted in this test. This is a deterministic bound per guest after the pool permutation, also true on any subset of its placements. Thus the owner term is at most \(69KTt\). In a concentrated block this term vanishes. All remaining tests of \hyperref[src:Variable-linear]{Variable-linear} §2.1 use the same estimates as in FOT. In the same order as FOT the two base exclusion fractions are at most \FitDisplay{10(T/b)(1+K+600+201K),\qquad
 10(T/b)(2K+2+70K+K^2).} Since \(T/b\le3.61\cdot10^{-20}\), both are below \(4.8\cdot10^{-14}<\lambda\), and \(11KT<10^{-10}b\). This closes the eligibility induction: the prior charges give the base exclusions, then the previous mask and fallback argument gives the choices, and the same charge bound holds at the new prefix. There is no averaging over the adaptively occupied set.

\subsubsection*{2. Tightened load comparison}

For a deterministic subtype use \hyperref[src:Weighted-reach]{Weighted-reach} §2 with \(r_0=5\cdot10^{-17}\), as \(r_0<\sigma e/15,\ \lambda<\sigma e/6,\
2z_m/(\sigma r_0)<e\) for both \(\sigma=.08,1\). Use a lower violation at \(\mu_j-3et\). As before the adjustment is zero when \(\mu_j<40et\), so a violation implies \(\mu_j\ge2et\). The terminal witnesses give \(|Y|\ge\sigma eq/15\); the earlier weight of nonexceptional guests missing every such witness is at most \(2\lambda qt/\sigma
\le .3125eqt\) by summing the fixed-host exclusion bounds over \(Y\). The monotonicity error is \FitDisplay{(1.01+.3125+1)et+2\rho t+2\rho t/q<2.4et .} As the maximum nonzero adjustment is at most \(\mu_j-8et\), the same contradiction proves the lower bound. At a last insertion at \(i\), at least \(.99\sigma q\) labels end no lower in adjusted load than \(i\) minus \(2\rho t\); these subsequent good insertions do not have the sample or bad caps. The adjusted mean is \(\mu_j\). Hence the upper excess is at most \((3e/(.99\sigma)+2\rho)t\), below \(38et\) diffuse and \(4et\) concentrated. With no insertion the same upper bounds hold by the adjustment bound.

For a random subtype the denominator calculation of \hyperref[src:Fallback-masks]{Fallback-masks} §3 gives error below \(.6et\): \(1.02\cdot3.2\lambda/(\sigma-2\lambda)<.511e\), and the terms in \(z_m,\rho^4\) fit the difference. With the \(et\) chord deviation this still gives \(2et\), ruling out the same first stop. The two-label coefficient remains below .089. These are the same concentration arguments with the threshold \(e^2/(1000\log n)\) changed together with the tolerance.

An omitted deterministic adjustment costs at most \(120et\) in a concentrated block, but in a diffuse pool at most \((.011/.918)40et<.5et\) since only the ordinary family has an adjustment. Consequently the host error, in units of \(t\), is bounded by \FitDisplay{\max(124\cdot40,40\cdot80)e+
 50/C_g+2\cdot10^{-7}+4\cdot10^{-9}+10^6\rho+100\rho
 <2.241\cdot10^{-7}<.9\delta .} Here \(4\cdot10^{-9}\) covers \(A_0/t\) in the tiny class. The guest width also fits, and \(2T+2b<.1\delta t\). The deterministic tip count of FOT still uses \(k=\lceil10\log(1/\tau)\rceil\le k_*\) and \(k\tau<.001\) since \(\tau\le2\rho\); the random alternative retains its two-mask estimate. The actual ordinary weight is \(>.90t\) since its mean exceeds \(.918t\), adjustment is at most \(.011t\) and its subtype errors are below \(40\cdot40et\). Thus the owner and ordinary Hall payments and the concentrated diagonal payments still work. Both factor constructions of FOT are unchanged: the sample expansion uses the unchanged trigger and per-pool sample bounds with \(z=12\delta\), and the nonsampled quota comparison used the same primary spare. This proves the claimed interface. \(\square\)
\subsection{Average the Late Attachment Instead of Cutting High Spines}\label{src:Late-secondary}
\noindent\emph{Archival source: }\nolinkurl{proof/Late-secondary.md}\par\smallskip\noindent\emph{Average the late attachment instead of cutting high spines}\par\smallskip
\textbf{Structural substitution for the ordinary atoms.} Keep the laws, masks, stocks and stopping conventions of \hyperref[src:Direct-side-roots]{Direct-side-roots} (DSR), \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS), \hyperref[src:Short-spokes]{Short-spokes}, \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE), and their S/P interfaces. Put \FitDisplay{\eta=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
           \boxed{K=\lceil100/\eta\rceil}.} In particular this is \textbf{not} \(100/\eta^2\). Use the new \(K\) throughout, starting with the effective masses before cropping, and omit the later high-degree spine promotions of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}. No bound \(O(\eta N)\) on the \emph{incidence weight} of all special positions is asserted. In a caterpillar this weight may be much larger than the number of bridges. The change below supplies its actual contribution on both sides of the pressure comparisons.

Here are sufficient local hypotheses, so the substitution can also be used with an independently checked geometry or matcher. Use \(U\ge10^{275},\,N\ge U^{63},\,X\le U^{.2}\), the existing masks and auxiliary tag bound \(Y_*\le U\) on direct and secondary tags (\(Y_*=Y\) in P). Retain the DSR hull, pin and old-anchor estimates, \(q_0=3N/T,\ B_0\le7N/(eT)\), \(K/T\le U^{-20}\), \(B_0<N/(10K)\), \(e^2T>4K^2\), and the same admissibility and sparse bounds, in particular the original SS (\hyperref[src:Separate-shadow]{Separate-shadow}) upper and signed primary averaging, fixed-neighborhood charges and MS (\hyperref[src:Matched-spokes]{Matched-spokes}) small-set budgets. This means the \emph{inputs} to those comparisons, not their conclusions about special positions. Use the same one-/two-position conditional approximations, total restored scalar errors \(\le U^{-5.9}\), and the independently required matching estimates at the new rank. The one additional public test needed below has the form of a one-direct mean. No new terminal order or global bound is inferred here.

\subsubsection*{1. Cutting and charge counts}

Use the original degree for retained hubs as in DSR, the effective mass \(B(v)=\sum_{z\sim v}\min(K,|C(v,z)|)\) for original marks and directional exits, and the DSR new side roots. In particular \(K e^2<1\). Cut the side roots as in DSR for the pruning count only. Use the size marks, designated meetings and branching closure exactly there. Apart from side roots there are at most \(2N/K\) new marks, since there are at most \((n+1)/(K+1)\) size marks, at most \(2q_0\) extra meetings, and closure at most doubles this total. The \(7eN\) side roots are additional; there are no further marks. Thus \FitDisplay{a_i\le 2N/K+7eN < .03\eta N,\qquad
  \#\{\text{links}\}\le2a_i,\qquad
  \#\{\text{special positions}\}\le2a_i.} No size-cut component meets more than two anchors after branching closure, and no bridge between old anchors survives without its meeting. Restore all direct side links. All nonhub primary and secondary basic masses are still at most \(3T\) by \hyperref[src:Mass-exits]{Mass-exits} §2, since an incident atom costs at most its size times three. Grouped masses, including at the later anchor and its predecessors, still have their original per-guest bound \(10N\) per array (EE §1). The exceptional-primary \textbf{atom} mass remains \(\le6\eta N\) in a guest using the boundary and meeting charges; at a demoted old site all remaining edges are direct links, not atoms. All old pre-crop majorants, including the earlier-direct meeting-child bound of \hyperref[src:Side-exits]{Side-exits}, are used with the new \(K\). These comparisons do not require a bound on the degrees at special positions.

The terminal exclusions still fit the former new-anchor budget even if one additionally excludes every special position as a candidate S parent. Prune rooted away from the leaves; a leaf forced to be a side root has an excluded old parent. The P central-path rule is unchanged. After deleting only the prescribed interiors or selected leaves no piece gains an attachment, and any designated path endpoint still has only an ordinary neighbor. Count only surviving links, restoring the usual primary/secondary order, and keep the designated meeting on any surviving path between two old anchors.

The ordinary atom law, including the secondary edge, is unchanged. Likewise the slot and edge matching, separate repair and uniform conditional upper bounds still use the \textbf{actual} tags, with at most one secondary per assignment. Only for estimating sums of the leading terms in the marginal formulas do we make the following replacement.

\subsubsection*{2. The late test}

The secondary anchor \(q\) of a bridge is its later, new endpoint. If \(q\) is a meeting, put that bridge in a separate negligible class: at most \(2q_0\) meetings, at most two incoming links each. Even all positions in these atoms have total mass \(\sum(1+d_v)\le12Kq_0\) in a guest. Thus in a one-position sum per guest or a two-position sum over all guests, their contributions in the natural normalizations are at most \(10^3Y_* X^6 K/T\) including both orders, also covering their ideal terms. This is \(<U^{-17}\). Here \(d_v\) counts ordinary incidences. Primary \textbf{attachments} at a fixed host are handled separately as in §4.

For every other bridge, the only earlier link at \(q\) is \textbf{this bridge}. In particular its earlier direct-neighbor list is empty. Denote the earlier (primary) anchor by \(p\), the special position by \(v\), and the proposed image of \(v\) by \(y\). The earlier image \(p\) is known when \(q\) is sampled. Write \(G_i(y),U_i(u)\) for normal and shadow slot tags and \(C(u,y)\) for the normalized secondary tag. Only \(G_i(y)>0\) requires consideration. Then \(i,y\) are an admissible fixed pair. Include the public tests \FitDisplay{\frac1N\sum_u O_0(u)U_i(u),\qquad
 \frac1N\sum_u O_0(u)U_i(u)C(u,y)
                         =1\pm U^{-6.1}\quad\text{(1)}} for \textbf{each} of the two sums, with the guest's restricted \(O_0\) when applicable. Use zero at inadmissible arguments. These are the existing single means and one-direct means, merely with secondary in place of direct. The variable tag addresses are \((i,u),(y,u)\); they have exactly the same separation and public omissions as in the direct test. At a repeated or invalid variable label the corresponding term is absent as before. The normalized product is bounded by \(2XY_*\), with the same raw, pilot and conditional bounds; no product with a different direction at the same physical address is involved. Include these \(O(N^2)\) tests at their original stage, not after the choice of any anchor. DSR's public precision more than suffices.

In the actual sampling of \(q\), there is no earlier direct edge to check. The only restrictions not already paid by the shadow color, including previously occupied new names, distance from the link endpoint and saturated partners, delete at most \(6\zeta N\) terms as in SS (1). The new saturation count must fit that budget; it is \(8NK^2/T\) with the global link cap and is \(\ll\zeta N\) under the displayed hypotheses. At a stopped step retain the original first-crossing convention. By (1) and \(O_0\le2\), uniformly up to that step, \FitDisplay{\mathbb E\!\left[C(q,y)\mid\text{past}\right]
     =\frac{\sum_{\rm eligible}O_0(u)U_i(u)C(u,y)}
             {\sum_{\rm eligible}O_0(u)U_i(u)}
     =1\pm 20XY_*\zeta .\quad\text{(2)}} Indeed each of the two omissions costs at most \(12XY_*\zeta\) after division by \(N\); both are nonnegative, so on each side one charges only numerator or denominator. Earlier occupied old slots and reserved pins already have zero shadow tag. The test does \textbf{not} require that the conditional distribution of \(q\) be independent of \(p\).

\subsubsection*{3. Replacing only in predictable sums}

Work with the leading scaled marginal formulas of \hyperref[src:Tree-messages]{Tree-messages}, after paying their existing scalar errors once. Use the ordinary \emph{ideal} conditional law given \(p\), which ignores the secondary edge. In a one-position test at \(v\) the only additional specified tag depending on the later anchor is \(C(q,y)\); in an internal-edge test meeting \(v\) the same holds, with the other endpoint fixed at \(z\). Indeed at most one endpoint is special and \(v\) is the only ordinary position adjacent to \(q\). Even when \(v\) is also the first child, the factor \(E(p,y)\) concerns the earlier image only. No product involves both \(E(p,y)\) and a second primary factor. The underlying marginal, all normal tags on fixed addresses, and any allowed fixed test multipliers are known \emph{before} placing \(q\).

Precisely as in EE §§4,6 and \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} §2 (RN), first ignore restrictions involving the distance from the later image \(q\) to a tested name. This is an upper bound on absolute nonnegative terms. For lower or signed estimates pay the omitted \textbf{actual} terms separately by those same fixed-neighborhood tests at the later anchor. The total grouped mass for a single prescribed name is at most \(\omega N^2\) in a column or an oriented internal-edge test; for a row sum charge the old ball bound per incident role. Each term costs at most \(2Y_*X^6\) on its natural scale. These are the same arrays of total at most \(10N\) per guest, independent of the prohibition, not a restriction on the later choice inserted into an earlier conditional mean. With \(\omega\le U^{-11.5}\) this scalar charge is negligible even at \(Y_*=U\); the sparse and integrated losses (R) stay separate. Keep all restrictions involving only the primary and its earlier neighbors until their original step. A zero normal slot or unavailable tested edge multiplies a term by zero. This treatment includes any coincidence with a prescribed earlier label. When a fixed marginal does not specify the special position at all, it carries no \(C(q,y)\) and needs no new step.

For clarity, in an internal-edge orientation with \(v\) prescribed first, write \(F_q\) for the sum over these edges at \(q\) of the ideal joint probabilities times \(N^2\), times all fixed normal factors \textbf{except} \(C(q,y)\). Use weight one for each such edge, or an allowed coefficient of modulus at most one; take the analogous \(N\)-scaled marginal for a slot test, now with coefficient bounded by \(1+d_v\). Split the opposite orientation off. The sums may also be restricted by the predetermined structural classes of the proof. Thus \(F_q\) is predictable, and \FitDisplay{|F_q|\le X^6 b_q,\quad b_q\le 3K,\quad \sum_{q\ {\rm in}\ i} b_q\le 10N} by counting those edges or roles. There is only one incoming bridge at a nonmeeting \(q\). Its sampling time is distinct from the other trials of this array. We may replace \FitDisplay{\frac1N\sum_{q\ {\rm in}\ i} F_q C(q,y)
   \quad\text{by}\quad
 \frac1N\sum_{q\ {\rm in}\ i} F_q} at error at most \(20XY_*\zeta\) times the corresponding normalized absolute-majorant sum \textbf{without} \(C\), plus \(U^{-7}\). In fact center at the actual conditional means in (2); the jump is at most \(2Y_*X^6 b_q\). The sum of squared ranges is below \(120Y_*^2 X^{12} K N\). Azuma at \(U^{-7}N\) has exponent at least \(U^{-14}N/(1000Y_*^2 X^{12}K)\), greater than \(N^{.6}\) since \(.4\cdot63>14+2+2.4+5+6/275\). Include the first failed step, and use zero increments afterwards. This works simultaneously over all the original polynomially many arrays, labels, orientations and guests. One does not assert a single-guest probability formula at each bridge or condition on future survival. For internal pressure sum these errors over guests with the extra \(1/N\) normalization.

\subsubsection*{4. Consequences for the ledger}

Once the extra tag is removed in these sums, use the original nonspecial primary averages on \textbf{all} the corresponding roles. This is valid even for a large special degree: each primary's basic mass and both depths of grouped weights satisfy §1. In the lower calculation any exceptional primary can still be omitted at its original ideal cost. For an upper estimate on such an atom use its original \(6\eta N\) per-guest mass \textbf{after} (2), with no secondary reciprocal. Pay any later-anchor distance loss before the earlier averaging as in §3. No independence of the later assignments is used in that earlier averaging.

\begin{itemize}
\tightlist
\item
  \textbf{Normal slots and column incidence.} The nonnegative majorant after this replacement is bounded at a fixed guest and label by \(10X\): apply the former nonspecial one-site estimate with coefficients \(1+d_v\), now also on these roles. Indeed the leading ideal term is at most \(X(2/N)\sum_v(1+d_v)\le6X\) with the fixed normal slot, and the one-sided primary integration and exceptional-primary errors are smaller than \(X\). This upper estimate discards distance restrictions, uses no later factor, and so does not depend on the desired comparison. Thus (2) costs at most \(200X^2Y_*\zeta\) here and at most \(400X^2Y_*\zeta\) after normalized column summation. This includes the degree test; it cannot be inferred just from the upper slot capacities. The actual designated endpoint comparisons still use the last uniform step with no specified secondary.
\item
  \textbf{Normal internal edges.} The nonnegative majorant summed over guests with its two-position normalization is at most two per order: this is the ordinary upper calculation of WS §4 after removing the later factor, with exceptional-primary terms bounded as above. The ideal normalized sum is at most one by the common physical margin, with all the original sparse, exceptional and scalar allowances. No excess from a worst-case individual assignment is multiplied by the total number of atoms. The two orders therefore cost at most \(80XY_*\zeta\) in addition to the earlier losses.
\item
  \textbf{Edges at anchors.} Keep WS §2's bridge count for primary edges with a special first child, independently of this averaging. It uses only the \emph{number} of such links, not the degree of any child. Likewise the secondary-edge load at a fixed pair uses only the link charges and one-position bound. Their actual physical resources and all tests for the spent secondary subcolor are unchanged. Only the internal edges incident to that first child and its weighted slot incidences use (2).
\item
  \textbf{After matching.} The matching uses the original \(p_A\) including every required secondary tag and every distance restriction. Its assignments still have at most two attachments; there is no new heavy pair or assigned incidence. Caps on repair, marked witnesses, degree tests and vacancy counts use the same input estimates; the smaller \(K\) only decreases the maximum one-step charge, rank and epoch lengths where these depend on \(K\).
\end{itemize}

At the two rows of Short-spokes, the added P structural charges are below \(10^3 X^2Y\zeta\), with scalar and integrated losses separate. This leaves the stated \(a/1000,b_0\) comparisons intact (and does not affect the raw-spending coefficient). The S structural charges fit its existing \(10^{14}X^2(U/100)^3\zeta\) allowance with room to double the latter if needed. More generally use the actual cost above when changing those rows. In particular, a smaller \(K\) here does not by itself establish a different matching or geometric threshold. \(\square\)
\subsection{A Fixed-neighborhood Cap on Ordinary Assignments}\label{src:Link-neighborhood-cap}
\noindent\emph{Archival source: }\nolinkurl{proof/Link-neighborhood-cap.md}\par\smallskip\noindent\emph{A fixed-neighborhood cap on ordinary assignments}\par\smallskip
This note is local to the ordinary matching input, after the new anchors and their link sets have been frozen, before any matching mark. No raw test, anchor estimate, physical budget or backup algorithm is changed. Use \(10^{218}\le U\), \(U^{34}\le N\le10^{8100}\), \(K=\lceil100U^5\rceil\), \(\zeta=10^4U^{-5}\), \(X\le U^{.188}\). The upper bound on \(N\) is harmless in a join using the stronger of the new cutoff and J33 on disjoint order ranges. Keep the actual continuation bound of \hyperref[src:Global-links]{Global-links} §2 and \hyperref[src:Rigid-four]{Rigid-four} for \(t\) specified ordinary positions in any individual atom: \FitDisplay{p_A(\text{all prescriptions})\le
                   2U (X^3/N)^t.} The two already placed anchors, if present, are not ordinary positions.

\subsubsection*{1. Simultaneous deterministic restriction on the support}

For every host label \(z\), freeze the set \(W_z\) of other hosts linked to \(z\), including both direct and bridged links. By the actual earlier-link stop and success, \(|W_z|\le2\zeta N\); using \(3\zeta N\) if needed for the final crossing makes no change below. Write \(k=\lceil U^{.62}\rceil\). Remove from the fractional law of each atom any assignment having at least \(k\) ordinary labels in some \(W_z\). For a particular \(z\) and a particular \(k\)-set of positions, sum the prescription bound over their labels in \(W_z\); summing over the position sets and \(N\) centers gives \FitDisplay{\epsilon_A \le 2UN\left(\frac{3{\rm e}K\zeta X^3}{k}\right)^k
              \le 2UN\, U^{-.024 k} < N^{-200}.} The event is empty when \(k>|A|\). The second inequality follows from \(K\le101U^5\) and \(\log_{10}(3{\rm e}\cdot101\cdot10^4)<6.916
< .032\log_{10}U\). The final inequality uses \(\log_{10} N\le8100\) and \(.024 k\log_{10}U>\log_{10}(2U)+201\log_{10}N\). This is a deterministic upper bound on the discarded weight once the anchor experiment and its actual ordinary laws are fixed. There is no concentration test about an adaptive choice of \(W_z\), no union over possible families of \(W_z\), and no conditioning of the anchor experiment on what happens in matching. The prescription estimate is already valid for every choice of names on the original ordinary-law event.

In every surviving hyperedge \(f\), let \(H(f)\) be the host labels of its positions and its actual attachment anchors. Then \FitDisplay{|H(f)\cap W_z|\le k+1
                  \qquad\text{for every host label }z.} In particular this holds even when \(z\notin H(f)\). If the matching proof defines a pair of different physical tokens to be medium when they share one endpoint and their opposite endpoints are linked, fix an arbitrary physical token \(e=\{a,b\}\), not necessarily in \(f\). The medium physical tokens of \(f\) paired with \(e\) then number at most \(2(k+1)\): those at \(a\) use distinct other endpoints in \(W_b\), and those at \(b\) use distinct other endpoints in \(W_a\). The extra medium pairs involving the atom token, if used, are separate from this physical count. In an assignment there is only one atom token, so for extension coefficients \(z_x\) of any fixed tracked list normalized by its entrance ceiling, \(\sum_{x\text{ atom}}z_x\le1\) by swapping the sums over assignments and their atom tokens.

\subsubsection*{2. Insert at the fractional-law interface, not after matching}

One may simply discard the indicated weight without renormalizing. Every upper pressure, pair cap and restricted endpoint cap then only improves. Each atom's initial degree becomes \(1-\epsilon_A\), not exactly one. The balancing removal coin needs only the original upper degree bound; its conditional survival is still exactly the prescribed \(s_j\). The reference for an uncovered-atom test increases by at most \(4NN^{-200}\) when its absolute support weight is at most \(4N\). The \hyperref[src:Continuous-credits]{Continuous-credits} signed tolerance has spare room for this term: prefix drift \(<\nu N/10\), centered error \(<\nu N/100\), and final active conversion \(<\nu N/50\) already sum to \(<\nu N/2\), before this term. Use the corresponding slack in whichever subsequent matching ledger invokes the restriction.

More generally there are fewer than \(N^2\) atoms, each deleted proposal contains at most \(2K+2<N\) tokens, and all the actual signed counts are sums over bounded coefficients, or over short products of distinct token vacancy values. The change in reference values is bounded by the sum of absolute coefficient-weight changes (for a product in \([0,1]\), telescope one factor at a time). This costs at most \(4N^{-197}\) in any original unscaled unit-coefficient test. Even after multiplying by \(N^3\) for the fixed at-most-three-site comparisons, this is less than \(N^{-193}\), far below the original entrance tolerances. Raw protections and spent-edge tests are not predictions to which this deletion is charged. No edge or slot is used by discarding a candidate. The actual repair can still use the original backup law; it need not obey the new support cap, which is a condition only on candidates in the ordinary matching.

Alternatively, if the caller already has a strict nonatom pressure margin at least \(N^{-1}\) on the actual inputs, condition each atom law on surviving (its discarded weight is tiny). This keeps exact degree one on each atom, every remaining weight increases by a factor \(\le1+2N^{-200}\), and the per-atom \(\ell^1\) change is at most \(2N^{-200}\). Capacity and the preceding tiny-error comparisons then remain true. Use any original upper bound with this negligible factor or retain its existing strict slack; deletion without renormalization avoids even this factor.

The cap does not by itself establish any smaller-order matching. The medium and light pair ceilings, their joint drift and concentration, other extension bounds, actual pre-match tests, and final lower cutoff are separate obligations. \(\square\)
\subsection{Preserve the Live Free Sets While Correcting the Discrepancy}\label{src:Live-free}
\noindent\emph{Archival source: }\nolinkurl{proof/Live-free.md}\par\smallskip\noindent\emph{Preserve the live free sets while correcting the discrepancy}\par\smallskip
In \hyperref[src:Crossing-F]{Crossing-F} (CF), keep \(L=4\), the size condition (F1), the exact construction and all the hypotheses on stock, degree and projections except the first restriction on \(\sigma_{1,+}\) in (CF). Write \(\Delta=\delta_-, d=\lambda_-\sigma_{0,-},\sigma=\sigma_1,\mu=\gamma_E\). Use \FitDisplay{\gamma_F=10^{-40}d,\qquad d\le\Delta^2/100,\qquad
 0<\sigma_{1,+}\le 10^{-50}d\Delta,\qquad
 0<\mu\le10^{-6}\sigma_{1,-}^2,\qquad
 N\ge[10^{10}/(\mu d^2\Delta)]^2 .\quad\text{(LF)}} In particular the second squared condition in (CF) still holds. The improvement replaces a deterministic absolute loss of \(14\sigma N\) potential sites by random losses measured \textbf{relative to the actual available set}. It imposes no new terminal tests on the incoming graph.

\subsubsection*{1. Algorithm and stopping}

Keep the discrepancy correction rule, side words and path counts of CF, with \(r=100\mu d\le10^{-4}\sigma^2d\). A site is prescribed for correction on at most \(rN\) steps, and the total number of such steps is at most \(rN^2\). It is fixed at an endpoint or a correction site on at most \(4\sigma^2 N\) paths as in CF. The choice of a positive and negative pair is by a fixed rule before choosing the guest each time. Corrections use crossing paths only. In place of the saturation cap, impose the stops below. During correction choose the guest uniformly from the currently eligible guests with a crossing path remaining, and then use any such path in that guest by a fixed tie break. For all ordinary steps keep a fixed ordering. Choose a path's free positions uniformly among its legal ordered completions, conditional on that history and the fixed positions. Earlier paths always remain fixed.

For each guest \(i\in J_1\), either side and \(j=0,1,2\) distinct physical sites let \(Y\) be the \textbf{initial} set on the specified side free for this guest and adjacent in \(H_E\) to all the specified sites. The one-mask tests in CF give \FitDisplay{(\Delta N/4)(2d)^j\le |Y|\le 4\Delta N(40d)^j .} Use the following stops checked \textbf{after} every path, charging the first path that crosses a threshold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  During correction only, stop if a host has been used in a free interior position on more than \(.01\Delta^2\sigma N\) correction paths.
\item
  For any such \(i,Y\), stop if more than \(.05|Y|\) vertices of \(Y\) have been used by this guest as prescribed discrepancy sites, or more than \(.05|Y|\) as free interiors. Keep these two counts separately.
\item
  For any such \(Y\) and any host \(x\), stop if \textbf{more than} \(.02|Y|\) paths have used any edge from \(x\) into \(Y\). Each path costs at most two such edges.
\end{enumerate}

Before stopping, each discrepancy pair still has at least \(.3\Delta^2\sigma N\) eligible guests with crossings. Indeed at least \(\Delta^2\sigma N/2\) guests avoided the two sites initially. By stop 1 and the \(rN\) bound at each fixed site the loss through new guest images is at most \(2(.01\Delta^2\sigma+r)N\); and at most \(6rN/\sigma\) guests can have exhausted their original \(\sigma N/6\) or more crossing paths. The displayed lower bound follows from \(d\le\Delta^2/100\).

Stops 2 and 3 discard at most \((.1+.08)|Y|\) initial sites when counting choices at a free position with \(j\) already fixed neighbors: use the two separate position counts and at most two edge tests, noting that the earlier endpoints were already occupied in the initial mask. Exclude at most 12 further sites on the current path. Since \(|Y|\ge d^2\Delta N\), at least \((\Delta N/10)d^j\) choices remain by (LF). The original upper bound applies without deletions. Thus the whole-path completion count and CF (1) follow at every entered step with the same constants. There is no claim of independent sampling of positions within one path.

\subsubsection*{2. No stop and simultaneous transfer}

All the probability bounds below apply to entered steps including a possible first stop. Put later increments equal to zero. For indicators with a deterministic upper bound \(A\) on the sum of their conditional probabilities, the probability of exceeding \(b\) is at most \(\exp((\mathrm e-1)A-b)\), by the same exponential moment as in \hyperref[src:Stage-F]{Stage-F}. One may filter just before drawing the guest for the discrepancy test, and just before drawing the completion for the others: intervening choices have zero increments in the respective estimate.

\begin{itemize}
\tightlist
\item
  By the fixed-position gaps, a free position has at most one fixed neighbor. Its point cost is at most \(10^{40}/(\Delta d N)\) by CF (1). For a fixed host the predictable sum in stop 1 is therefore at most \(10^{41}rN/(\Delta d)\le10^{-8}\Delta^2\sigma N\), using \(\sigma\le10^{-50}d\Delta\) and \(d\le\Delta^2/100\).
\item
  At a fixed \(i,Y\), at most \(rN|Y|\) correction steps on any history prescribe a site of \(Y\), counting the sites with multiplicity. At each such step the probability of choosing this guest is at most \(1/(.3\Delta^2\sigma N)\). The predictable sum for paths of this guest hitting \(Y\) in a prescribed site is thus at most \(4r|Y|/(\Delta^2\sigma)<10^{-5}|Y|\). Each such path contributes at most two sites. For free positions the guest has at most \(\sigma N\) paths, so their predictable sum of path-hit probabilities is at most \(10^{41}\sigma |Y|/(\Delta d)\le10^{-9}|Y|\). Each hit contributes at most ten vertices. Stop 2 therefore requires path-hit counts exceeding \(.025|Y|\) or \(.005|Y|\), respectively.
\item
  The \textbf{per-edge} estimate in CF §3 applies on any entered prefix: its only inputs are CF (1), the positions, their incidences, and the initial degree bound \(40dN\). In particular its three-edge-gap case uses the deterministic \(rN\) discrepancy incidence. The sum for each \(x,Y\) in stop 3 is at most \(10^{46}\sigma^2|Y|/(d\Delta^2)\le10^{-14}\gamma_F|Y|\).
\end{itemize}

There are fewer than \(100N^5\) stop tests. The probability of any stop is at most \FitDisplay{100N^5\exp[-.001N\min\{d^2\Delta,\Delta^2\sigma\}]<1/10} by (LF), since the minimum is at least \(\mu d^2\Delta\) and \(\log N\le\sqrt N\). In the \textbf{same stopped experiment} also use the CF §3 hit estimate on all the frozen tests for \(J_0\) and the final graph. The sum of their failure bounds is below \(1/10\) by (F1) and the explicit \(125L\sqrt N\) exponent in \hyperref[src:Total-order]{Total-order} §4. Thus a single complete realization avoids every stop and meets all the transfer requirements. The final target change, exact degree equalities, quotas and side counts are those of CF. This establishes the same G input; the random choice affects no prescribed combinatorial identity. \(\square\)
\subsection{Stage G at a Smaller Size by Local Vacancy Observations}\label{src:Local-greedy-G}
\noindent\emph{Archival source: }\nolinkurl{proof/Local-greedy-G.md}\par\smallskip\noindent\emph{Stage G at a smaller size by local vacancy observations}\par\smallskip
This replaces \textbf{only} the G size comparison in \hyperref[src:Sequential-paths]{Sequential-paths} §4. Keep the full input from F, the active-label chest translation, \hyperref[src:Smooth-G]{Smooth-G} and the \hyperref[src:Relative-G]{relative induction} (RG). In particular the F tests still have total order four and obey the same fixed-label exclusions, all counts and directional balance are exact, and the guest and physical resources stay separate. Take \FitDisplay{\begin{gathered}
 s=(\lambda_-\sigma_{0,-})^{1/2}\le10^{-100},\qquad
 0<\gamma_F\le10^{-40}s^2,\qquad p=d_1\ge2s^2,\\
 \alpha=10^{-4},\qquad \rho=10^{-18}s^2,\qquad \beta=10^{-24},\qquad
 \mu=s^5,\qquad M=\lceil s^{-80}\rceil,\\
 N\ \ge\ \left\lceil\max\{2s^{-370}+2,\ 1000L_F/(\gamma_F\delta_-),\
                       2/\lambda_-\}\right\rceil .                
 \end{gathered}\quad\text{(LG)}} Here the \(\mu\) of this note is the G matching accuracy, not an E/F tolerance, and \(N\) is the original odd host order. We obtain exactly the same triangle projections, guest assignment, and payment of all prescribed paths. No size input for an earlier stage is replaced.

\subsubsection*{1. Construction and local potential scale}

Use the oriented, balanced graph, the three role classes of size \(b=(N-1)/2\), the nested sets \(V_j\), the universal absorber and the exact fractional correction of Smooth-G §§2--4 with RG §1. A nonfinal level has \(n=n_j\), outer sets \(O\) of size \(w\), and inner sets \(I\) of size \(u\), all sizes per role, with \(\alpha n/2\le u\le\alpha n\). Write \(D_*=p\rho u\). Until a level succeeds there is no probability conditioning on its success, and the masks are fixed. The fractional triangle law has weights at most \(2/(p^2n)\), load one at outer edges, and crossing vacancy \(B_e=\rho(1\pm10^{-13})\). The graph on \(I\) is untouched at the start of the level.

For completeness the smaller \(M\) is compatible with the construction. The level sampling error \(4M^{-1/3}s^{-8}\) is less than \(10^{-34}s^2\), and orientation uses the same \(s^{50},s^{35}\) tolerances at \(b\ge s^{-370}\). The last order \(v\) per role is at most \(2M/\alpha\), so the absorber has at most \(10^4v^4<3\cdot10^{22}s^{-320}<s^{35}n_1\) edges, with \(n_1\ge\alpha b/2\). All fresh choices still fit the \(p^4b/3\) supply. In the first-level test a loss of \(4s^{35}n_1\) candidates against a target at least \(p^4\alpha^2b/4\) is below the allowance in RG. The absorbing slots, menu and two-mode payment are unchanged.

Use the rank-three \hyperref[src:Quantitative-potential-nibble]{quantitative potential nibble} with \(C=8\) and error parameter \(\mu=1/X\) for \(X=s^{-5}\ge10^{500}\). For a list with \(s_0\) candidate terms put \FitDisplay{t=\max\{s^9n,\min(s_0,n)\}.} Here an empty test is exact; lists involving projections use the scale \(n\) instead. Only the tolerances for the test potentials are local. With at most \(Ct\) terms and at most \(BCt\) supported vertices, per-term drift sums to at most \(Mt\lambda(\beta+\xi+\lambda+b_\star)\) in the matching notation. The two exposures of the matching proof have total probability mass at most \(4(B+1)^2(C+1)t\) each at this fixed test: all provisional edges are disjoint and each touches its support. The Lipschitz constant is unaltered. The fluctuation, still-active support and final replacement estimates therefore use \(t\) in place of the ambient \(n\), and give error at most \(\mu t\) at each test, if \(n\ge(4a_\star H_0/s^9)^2\). All degree, active-sum, pair and union calculations remain at ambient \(n\). This is the local-scale calculation of \hyperref[src:Relative-Path-PN]{Relative-Path-PN} §1; it does not use different matchings for different tests.

Here are explicit numerical comparisons for that call. Use subscripts PN for its internal parameters. Since \(B=3,C=8\), \(L_0=8192,L_{\rm PN}=122880,M_{\rm PN}=1434890700\), and \(A\le1.02\log X\). With \(-\log s_{\rm PN}\le1.01\lambda_{\rm PN}\), the formula list gives \FitDisplay{\begin{gathered}
 \lambda_{\rm PN}\ge X^{-1.05},\quad J\le X^{1.1},\quad
 F\le X^{2.1},\quad B_0\le X^{2.2},\quad V_0\le X^{4.3},\\
 r_{\rm PN}\ge X^{-2.2},\qquad a_\star\le X^{.01},\qquad
 \nu_{\rm PN}\ge X^{-2.2},\qquad H_0\le X^5,\qquad
 \kappa_{\rm PN}\ge X^{-12}.
\end{gathered}} For example \(100M_{\rm PN}(A+1)\le X^{.05}\), \(J\le(A+1)/\lambda_{\rm PN}\), \(F\le\exp(2.02(A+1))\), and the last reciprocal term for the pair threshold is bounded by \(X^{2.1+4.4+.01+4.3+.1}\). The first possible value \(X=10^{500}\) already covers each constant and logarithm; the comparisons improve thereafter. Distinct edge tokens determine at most one triangle, so their pair mass is bounded by \(2/(p^2n)\). For \(n\ge s^{-80}\) we have \(2\log n/(p^2n)\le40s^{76}\log(1/s)\le X^{-12}\), using monotonicity of \((\log n)/n\). Also \((4a_\star H_0/s^9)^2\le16s^{-68.1}<M\). These checks cover the ambient and local size conditions.

\subsubsection*{2. Vacancy tests used in the first greedy repair}

Retain all tests of Smooth-G §5 and the simultaneous-vacancy input of RG §2, interpreting the outer--outer vacancy output by degree as below. There are two more families of tests. For an outer edge \(vw\) between two roles, let \(I_C\) be the third inner role and set \FitDisplay{S(v,w)=\{z\in I_C: vz,wz\ \text{both vacant after the matching}\}.} All adjacencies refer to the given directed edge between the indicated roles, suppressing its direction in this notation. Require: \FitDisplay{\begin{aligned}
 |S(v,w)\cap N(w')|&\le2p^3\rho^2u
       &&(w'\ne w,\ w'\text{ in the same outer role as }w,\ vw'\text{ an edge}),\\
 \left|S(v,w)\cap\bigcap_{y\in Y}N(y)\right|&\le2p^{2+k}\rho^2u
       &&(Y\subset I_B,\ |Y|=k=0,1,2,\ \text{labels of }Y\text{ differ from }v).
\end{aligned}\quad\text{(1)}} In the second line \(B\) is the role of \(w\); use also the versions interchanging \(v,w\). In the first line \(v,w,w'\) have distinct physical labels because of the two stated edges and the common role of \(w,w'\). In the second line \(Y\) lies on the other side of the same role from \(w\), and by hypothesis does not repeat the label of \(v\). Thus every count uses distinct fixed labels, at most four. The terms are products of the two distinct vacancy observations at \(vz,wz\), with all extra adjacency tests just deterministic support restrictions. At a fixed test each token belongs to just one term. There is no new chest or F test order.

For any of these tests or the earlier one- and two-vacancy tests, a support with \(j\) fixed physical adjacencies into a target class of size \(g\) is at most \(2p^j g\) by RG's counts. The corresponding nonzero reference scale \(p^j g\) is at least \(p^4\alpha^2n/8\ge s^9 n\); even a next-next subsample, when used, has size at least \(\alpha^2n/4\). Hence the error for such a test is at most \(2\mu p^jg\). The reference with vacancies is \(p^j g\) times \(\rho\) or \(\rho^2\); the relative matching error is at most \(2\mu/\rho^2\le2\cdot10^{-64}\). Combined with the \(10^{-13}\) relative error in the vacancy probabilities and the unchanged typicality, this proves (1), \(|S(v,w)|\ge p^2\rho^2u/2\), and every earlier vacancy bound with its existing constants. Empty supports have no error; the raw count for required positive lower bounds is provided by the stated typicality. Tests with zero vacancy target on edges inside \(O\) instead give a maximum unpaid outer degree \FitDisplay{\Delta\le4\mu p n,} since there are at most \(3pn\) incident outer edges at a given outer vertex. There are fewer than \(n^8\) tests, including the earlier projection tests and the new lists (1).

\subsubsection*{3. Random outer-edge repair and conditional loss bounds}

Fix the first matching outcome. Process its unpaid outer edges in a fixed order. For each \(vw\) pick uniformly among the vertices of \(S(v,w)\) whose two crossings are still unused. Stop before any step lacking at least \(p^2\rho^2u/4\) choices. All probability bounds are taken with zero increments after stopping.

For a future unpaid edge \(vw'\), a repair can consume a previously available choice of \(S(v,w')\) only if it uses one of those crossings. It must share one of its two outer endpoints and use the same third role, hence there are at most \(2\Delta\) trials which can do this before its turn. For a shared tail \(v\), a counted choice at the earlier edge \(vw\) lies in \(S(v,w)\cap N(w')\), bounded by the first line of (1). The conditional probability is at most \(8p\). Thus the total predictable count is at most \(16p\Delta\le64\mu p^2n\), below \(10^{-3}p^2\rho^2u\), since \(n/u\le2/\alpha\) and \(\mu/\rho^2\le10^{-64}\). The stopped exponential moment at 1 bounds the chance of losing at least \(p^2\rho^2u/4\) choices by \(\exp(-p^2\rho^2u/10)\).

We also need to preserve the actual requests for the \textbf{next matching at each outer vertex}. Fix \(v,I_C,Y\) as in the second line of (1), with \(k=|Y|\). A lost choice is a used crossing from \(v\) into its vacant neighbor set in \(I_C\) and into every \(N(y)\), \(y\in Y\). Only at most \(\Delta\) outer-edge repairs at \(v\) can hit it, with probability at most \(8p^k\) each by (1). This gives predictable sum at most \(32\mu p^{k+1}n<10^{-14}p^kD_*\). The chance of a loss of at least \(10^{-11}p^kD_*\) is thus at most \(\exp(-10^{-12}p^kD_*)\). The total of these failure bounds and the previous ones is below \(1/4\), since each exponent exceeds \(100\log(10n)\) for \(n\ge M\), \(p\ge2s^2\) and \(u\ge\alpha n/2\); there are fewer than \(10n^4\) monitored lists. A first stop would cause one of the first failures, so there is a choice completing every outer edge. After it, all inner-edge reserve intersection tests used only as upper bounds still hold, as vacancies only disappeared.

At a given outer vertex \(v\), the remaining incoming and outgoing crossings have equal size \(t_v\) by balance, and all adjacency counts into these lists lost at most \(10^{-11}p^kD_*\) for \(k=0,1,2\). In particular the same three estimates of Smooth-G §5 hold: \FitDisplay{t_v=(1\pm10^{-9})D_*,\qquad
 \deg_{F_v}=(1\pm10^{-8})pt_v,\qquad
 \mathrm{codeg}_{F_v}\le(1+10^{-8})p^2t_v.} Here \(F_v\) is the actual graph on the remaining two lists, still using only untouched inner edges. This is the reason to monitor losses into the prescribed common neighborhoods instead of charging \(\Delta\) to each of those small sets.

\subsubsection*{4. Exact continuation and local range}

The factor, its uniform perfect matchings, the next-inner veto and the conditional hit argument of Smooth-G §5 and RG §3 now run with their original hypotheses. In particular the same-role vacant intersection tests and the extra inner-edge two-vacancy tests of RG §2 were retained. The previous randomized outer-edge repair spent only crossing and outer edges; it did not touch any inner edge. Thus the induction uses the original budget and fixed counted sets, with the same \(192p^2\rho^2n\) and \(128\rho|Y|/\alpha\) predictable bounds. Its two sizes \(.004pt_v\) and \(10^{-27}|Y|\) exceed \(100\log(10n)\) using \(pt_v\ge p^2\rho\alpha n/4\), \(|Y|\ge p^4\alpha^2u/8\) and \(n,u\ge M\) at their applicable steps. A success can be fixed at each level, not conditioned on later success. Balance and exact edge coverage at a level are unchanged, as is the final absorber payment.

For projection tests the additive matching error is \(\mu n\) at the ambient scale. Additional triangles at a role-vertex cost at most \((3p\rho+2\mu)n\) at a level: charge a crossing vacancy at an inner vertex, and crossings and at most \(\Delta\le4\mu pn\) outer vacancies at an outer vertex. If necessary in this last bound charge \((3p\rho+5\mu)n\) instead, since \(p\le1\). Dividing the sum of these costs and the matching errors by \(Pb\), \(P=pab'\ge2s^4\) as in Smooth-G, gives at most \FitDisplay{2\bigl(3\rho/s^2+3\mu/s^4\bigr)<10^{-12}.} Here the levels containing this vertex have total size at most \(2b\). The multiplicative errors in the tracked levels, the untracked tail and the absorber exception are unchanged. Thus (5) of Smooth-G and the identical integral guest assignment still apply. No guest-free-site requirement or physical-edge obligation is relaxed.

For the actual parameters in \hyperref[src:Lower12]{Lower12}, \(10^{-1088}<s\le10^{-100}\), \(\gamma_F>10^{-2216}\) and \(\delta_->10^{-542}\). Consequently \(N\ge10^{402565}\) suffices for the individual G bound (LG). This does not reduce the larger D/E or bulk floors automatically. In particular this local improvement is not a change to the \(10^{139\,200\,000}\) common cutoff in that joined ledger. \(\square\)
\subsection{Local Separation in the Ordinary Tree Law}\label{src:Local-messages}
\noindent\emph{Archival source: }\nolinkurl{proof/Local-messages.md}\par\smallskip\noindent\emph{Local separation in the ordinary tree law}\par\smallskip
This is a conditional replacement for \hyperref[src:Paired-height]{Paired-height} (PH), not a matching or scalar-stop theorem. Take \FitDisplay{U=10^{224},\quad x\in\{10,11\},\quad r=x+19,\quad
 N\ge U^r,\qquad v=\log N\le N^{.00066},
 \qquad 100\log U<h\le X\le U^{.188}.} The log bound holds at \(10^{6496}\) and improves. Retain \hyperref[src:Indexed-drift]{Indexed-drift} (ID), \hyperref[src:Short-bridges]{Short-bridges}, the S raw law and the paired P law, with their structural, stock, margin and terminal hypotheses at the new rates. Require all three physical auxiliary tag bounds \(Y_*=U^{.76}\) (an upper bound; P offers \(10^{-120}\) or \(10^{-168}\), S offers \(2\cdot10^{54}/U\)). In range comparisons we may use \(X^4\le Y_*\) regardless of the true P reciprocal. Require normal and shadow bounds \(X\), P inflation \(1+U^{-6}\), S surplus at least \(U^{-6}\), \(a_A^{-1}<U^4\) in P. Use no linked-pair saturation; keep all actual link, charge and activation stops. As in PH no (R) lower bound on unfilled physical pairs is asserted.

\subsubsection*{1. Restrict separation to the tests that use it}

Only the support of the \textbf{ordinary main atom law} changes. An ordinary position must still use a valid slot, be distinct from \textbf{every} other position of its atom and obey every guest, anchor, tag, entrance and occupancy restriction. Within the ordinary rooted tree require distance in the host relation for all parent--child and grandparent--grandchild pairs; drop the extra far requirement for other pairs of ordinary positions. Keep the tests against both attached anchors, the guest and previously named external neighbors. In particular an occupied physical pair cannot be a mate pair in P. No distant mate pair is being charged as two independent protected slots. Keep the old support, including \textbf{every} earlier position in the separation check, for uniform backup.

Here is the complete change in \hyperref[src:Tree-messages]{Tree-messages} (TM). The approximations used in ordinary pressure are for the normalization, individual positions and \textbf{adjacent} pairs: slots, primary and secondary attachments use at most one position and interior edges use their two ends. The extra normal-slot and raw-mark probes use the same prescribed positions with previously tested coefficients, not two distant marginal prescriptions. The P endpoint proposal bound is for distinct atoms. All other prescriptions in one atom use the all-orders \textbf{upper} bound.

In TM §2 the set of prescribed positions is therefore empty, a singleton or the ends of an edge. A variable step can have at most one prescribed child. Its variable tags at the current label have the same fixed names as before: guest, parent or primary, optional secondary, optional prescribed child. The parent and the prescribed child are far by the new grandparent rule. If the parent is variable, enforce that rule already at the parent's step with the prescribed grandchild known. The other far requirements follow from the unchanged external, anchor and incoming tests, including the single weaker entrance of First-position. In particular the two names on opposite sides of a variable need \textbf{not} be distinct by an argument about random future placements: the test uses a previously checked prescription or the earlier label is filtered before that prefix is used. Fixed prescriptions violating required fixed-name restrictions have mass zero, as before.

In the prefix expansion apply inequalities against later prescribed labels at the earlier variable and against earlier variable labels at the current step. Apply all distinctness tests, whatever the distance. This enumerates exactly the same assignments as enforcing the new support at the end. The forbidden count in a regular step or an ordinary exceptional step is at most \FitDisplay{K+20V ,} not \(KR_h+20V\): at most \(K\) labels forbidden by equality, and a bounded list (two ancestors, at most two prescribed descendants, the same guest and exterior names). Keep the extra \(W\) charge at a true pin entrance. This change does not introduce a future-prefix coefficient: the unvisited, unrestricted ideal branches in the comparison are stochastic, and the functions \(f_v\in[0,1]\) are exactly those of TM, independent of the earlier path. In TM §3 for an all-orders upper bound omit all future prescriptions at an unspecified step. With no prescribed child to integrate there, the same conditional upper bound applies; a prescribed step still costs only its own transition and actual factors. Thus the all-orders upper bound, and the improvement at a primary site not incident to a secondary, are unchanged. These are bounds on a single normalized law, not on laws reweighted according to which endpoints are queried. In particular this proof makes \textbf{no} independence assertion for two nonadjacent positions of the same atom. At actual assignment every used slot and every physical edge still has exactly one token.

\subsubsection*{2. Counts and public estimates}

Take \FitDisplay{\begin{gathered}
 T=U^{-x}N/v,\quad \eta=U^{-\alpha},\quad 4.735\le\alpha\le5,\quad e=\eta/1000,\quad K=\lceil100/\eta\rceil,\quad
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{x+5.018}v,\qquad
 D=\lceil100KvU^x\rceil\le U^{x+5.019}v,\\
 (V_b,V,R_h)=(U^{x+.25},U^{x+5.25},U^{13.85})N^{.00135}.
\end{gathered}} Use the actual \(K,\eta,\zeta=10^4\eta\) in role construction and load stops. For numerical upper bounds only let \(\bar K=\lceil100U^5\rceil\). Use PH §1's mark count at \(e^2T\ge8K\); all its inequalities on \(D,q_0,B_0,K,T\) persist, including the genuine hub lower bound. The sorting fraction other than caps is below \(U^{-7.74}\); \(5V+q_0V_b<U^{-7.68}N\) since \(22.25+.00201(30)+\log_U3<22.32\) in the worse row. Also \(K/T,B_0/N<U^{-13.95}\).

Use the quadratic pilot, \(1000U^{20}N^{-8}<U^{-211}\), and the same initial \(U^{-13.75}\) two-step threshold and adjacency rule as PH. Include the paired supports of \hyperref[src:Mate-pilots]{Mate-pilots}. We have \FitDisplay{L+3\le U^{.03}N^{.0001},\qquad603(\ell+1)\le U^{.240}N^{.000066},
 \qquad 100(L+1)q(\ell+1)\le U^{.64}N^{.00076}.} Use \(1.15(.00066)<.00076\) in Quadratic-pilot §1. Take ID's added score thresholds and degree caps \FitDisplay{\begin{aligned}
 (\epsilon_p,\epsilon_0,\epsilon_1)&=(U^{-7.46},U^{-13.57},U^{-6.20}/D)N^{-.0002},\\
 (A_p,A,W)&=(U^{7.702},U^{13.813},U^{6.444}D)N^{.00030}.
 \end{aligned}} In particular \(4U^{13.75}+A+2<R_h\), and the old row, column and incidence degree bounds fit \(V\). At either height, \FitDisplay{A_pD/N<U^{-6.250},\qquad W/N<U^{-7.508},\qquad
 C_*/N=(10^3XV/a_A+10W)/N<U^{-7.46}} (omit \(1/a_A\) in S). For instance the first uses \(7.702+5.019+.00096(30)-19=-6.2502\).

For nonpins use per-exposure tolerances \(N^{-.0002}\) times \(U^{-11.75},U^{-12.65},U^{-4.5},U^{-11.60}\) for main, pure direct, uniform backup and remaining lists respectively. Keep PH's range, bias and realization calculations with the following accounting.

\begin{itemize}
\tightlist
\item
  For regular and exceptional main steps use \(U^{.564},U^{1.94}\), with \(U^{.94}\) at the first pin entrance. Backup uses \(U^4\). Pure direct means cost at most \(2Y_*\).
\item
  For an anchor-variable list with three direct tags the only use is the conditional upper numerator in Separate-shadow §2 (3): the law at the predecessor contributes its two incoming tags and \(O_0(u)U_i(u)\), and the queried child contributes the third direct tag. The child coefficient, optional fixed slot and other fixed predecessor are outside this single-label test. Range \(2XY_*^3\le U^{2.47}\) suffices. Only the shadow can be nonraw; the extra raw factors are disjoint. Calculate the \textbf{upper} bound by restoring omissions, since the test has nonnegative weights and the denominator is paid separately. This does not apply to the denominator, which uses at most \(2XY_*^2\), nor does it discard a meeting from the stopping argument. Old-primary and Quadratic-pilot §2 charge meeting-primary incidences separately from averages against a normal physical edge. Thus no signed lower comparison at three direct factors is needed.
\item
  The remaining anchor-variable terms with at most two direct tags use \(2X^3Y_*^2\); in particular the case with an extra normal physical tag at a new primary has at most one earlier direct and costs at most \(2X^4Y_*\). For the public guest-variable group use \(100X^5\), as physical terms at fixed labels are not variable-slot tags. Actual old predecessors are handled afterwards by the separate (DS) step. Hence the remaining range is at most \(U^{2.47}\), and the only two-sided sparse estimate here uses at most \(100X^5+2X^3Y_*^2\). As in PH, products involving more than one nonraw address have range at most \(U^2\) outside backup; a one-address product with the separated raw factors has exact initial factorization and no overlap drift.
\end{itemize}

Consequently \(2(11.60+2.47)+.64=28.78\) bounds the squared-range power, and the same raw and realized read proofs including the paired doubling give exponent \(>N^{.998}/U^{28.84}>N^{.003}\). The shared sparse costs \FitDisplay{10^5(100X^5+2X^3Y_*^2)V/N<U^{-11.59},\qquad
 100UV/N<U^{-12.70},\qquad
 100U^4(K+20)V/N<U^{-4.5}} fit the grouped, pure direct and backup estimates. With the nonraw bias \(10^5 U^2 U^{-13.75}\), drift \(800(L+1)U^2\epsilon_0<U^{-11.527}\), and exposure errors these give respectively \(U^{-11.5},U^{-12.50},.01\).

In the main comparison the losses \(100R(K+20V)/N\) at the two step ranges are below \(U^{-13.11},U^{-11.73}\). The same bias and drift with the particular ranges give local tolerances \(U^{-11.55},U^{-10.5}\), respectively. At the special entrance \FitDisplay{800(L+1)U^{.94}\epsilon_p+100U^{.94}W/N<U^{-6.45}.} Therefore \(K U^{-11.55}+3U^{-10.5}+U^{-6.45}<\bar K U^{-11.4}\). Take \(\tau_{\rm main}=U^{-11.4}\) and the same single restoration of \(8\bar K X^6\) (majorizing the size in this error term only) as in Secondary-messages. S request and helper triple tests at the weaker separation have raw-indicator drift \(800(L+1)\epsilon_p<U^{-7.41}\); keep their original unmodified coefficients.

\subsubsection*{3. Pin accuracy}

Use \(U^{-6.15},U^{-5.60}\), each times \(N^{-.0002}\), on ID's two types of pin sums. Its raw \(U^{.1},U^{1.1}\) ranges and \(U^{.72}D/N,U^{1.43}D/N\) conditional variance proxies, including the auxiliary stops, are unchanged. The raw exponent exceeds \(N^{.999}/(U^{13.48}V)>N^{.005}\), since \(2(5.60+1.1)=13.4\); the later exponent exceeds \(N^{.998}/(U^{13.75}D)>N^{.004}\), since \(12.3+.72+.64=13.66,\ 11.2+1.43+.64=13.27\). The raw bounds again include the paired doubling. Total deviations are below \(U^{-6.11},U^{-5.56}\) respectively.

Take \(d_*=U^{-12}N^{-.001}\) and threshold \(U^{-10}\) in Weighted-erasure. As \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.02}\), the same two chord estimates hold with exponent at least \(N^{.0009}\). Initial ideal costs \(10^7U^{4.2}V/N<U^{-9.4}\) and actual old costs \(10^5 U\cdot U^{-10}\) are harmless. The added entrance charge is below \(U^{-6.227}\) before the mixed multiplier \(U^{.574}\), with actual direct erasures charged after grouping as in ID, not by a maximum reciprocal. The mixed drift \(800(L+1)U^{.5732}D\epsilon_1<U^{-5.586}\). Thus including \(10^3X^2\rho_0\) for denominator substitution take \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-6.05},U^{-5.505},U^{-5.38}).} In particular \(2\rho_0<U^{-6}\) and \(2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-4.74}\). Use the actual paired coefficients, not a product of two slots of a paired protected index.

\subsubsection*{4. Geometric ends}

Use the one-sided omission in Role-local and its fixed-predicate correction for (T2) with centered error \(U^{-10}N\) at the final normalized scale. Its exponent exceeds \(N^{.02}\) by \(20+2+6(.188)+5+6/224<.98\cdot29\); \(10^4(2X^3)W/N\) including the centered allowance fits \(U^{-6.8}\). Use only the aggregate incidence and signed one-site terms of Paired-bulk. Unweighted step and geometric losses are still \(<10U^{-13}\). In the centered fixed-ball calculation the two possible direct physical factors have their actual ceiling \(Y_*\); thus \FitDisplay{400 X Y_*^2 [10^6(R_h+1)v+100(V+1)]/N < U^{-11.90}.} No saturated partners occur. For independent old smoothing take \(U^{-12.10}\) using range \(100X^3Y_*^2/N\), exponent \(>N/U^{28.6}>N^{.01}\). Use ID §3's split of one and two direct predecessors and the pure direct precision above. As in PH the optional slot in (DS) is for a new anchor, not an ordinary first position at a pin; hence \FitDisplay{10^4X^3[U\cdot U^{-7.66}+U^2(U^{-11}+10^6Vv/N+V/N+U^{-12.10}+2U^{-12.50})]<U^{-6}.} Alternatively the single budget \(10^4X^3Y_*^2\) on the whole parenthesis including \(U^{-7.66}\) gives \(U^{-5.55}\). The preliminary old allowance can still be \(U^{-7.65}\); \(3T|F|/N<U^{-9}\) for \(|F|\le U\), and \(3(T/N)V(V+R_h)/N<U^{-8.40}\). The independent grouped and late-secondary exponents exceed \(N^{.19}\) by \(23+5/224,\ 14+2+12(.188)+5+6/224<.81\cdot29\). This proves the exposure and geometry estimates only, with scalar control, matching and the two terminal transfers separately required. \(\square\)
\subsection{Use the Low-child Kernel and the High-child Slot Separately}\label{src:Low-child}
\noindent\emph{Archival source: }\nolinkurl{proof/Low-child.md}\par\smallskip\noindent\emph{Use the low-child kernel and the high-child slot separately}\par\smallskip
This is a common refinement of \hyperref[src:Height-14]{Height-14} (H14), \hyperref[src:Height-15]{Height-15} (H15) and \hyperref[src:Local-heavy-credits]{Local-heavy-credits} §1. It supplies \textbf{structural and initial} estimates only, with the exceptional ordinary transition convention below. Use their actual preparation and positive, signed, exposure and activation hypotheses, the two actual stocks \(S\ge\theta=10^{-39},\ \kappa=\theta/4,\ X=8.5\cdot10^{41},
Y=10^{85}\), and the orders, orientations and (except for that convention) tilted laws of \hyperref[src:Paired-bulk]{Paired-bulk}. Write \(U=10^{224},\ \eta=U^{-w},\ \zeta=10^4\eta\). Here \(w\ge2.78\), and the comparisons are for the actual heights at which the exposure and matching estimates are independently available. Keep the old marked, auxiliary and terminal colors and laws.

\subsubsection*{1. A second floor and the heavy bound}

Call a host \(y\) high if \(t_y\ge\tau\) in the load notation of \hyperref[src:Joint-pins]{Joint-pins}. In addition to H15's normal slot floor, take another floor of \(.20\) at every high host before adding the normal \(\kappa/20\). This is a \textbf{maximum}, not a sum with the other floors. Indeed for a high host the unmodified pin density on allowed arguments is at most one, and the restricted one at most \(1+\kappa\). The terminal leaf marginal is at most two. If there are \(q\) terminal leaves in this guest (\(q=0\) on P), then \(2q\le n+1\) by distinct parents; there are at most \(n+1-q\) free pins. Thus the combined pin and terminal incidence is at most \FitDisplay{((1+\kappa)(n+1-q)+2q)/N<.751.} So when this latest floor binds, the H15 protection, auxiliary, terminal and inflation comparisons have more than enough room. Otherwise use H15 unchanged. Use this actual probability for the normal slot indicators and their normalization in every test. In particular the upper at a new high slot is now five, the weighted \(m_iG_i(y)\le N\) bound persists, and neither a raw slot nor a terminal reservation is enlarged. The affine prediction at a preliminary occupied-site probability satisfies the same upper bound.

Let \(p\) be a primary image and \(y\) its first ordinary position. On admissible normal resources let \(F_h(y\mid p)\) be the forward density, \(E(p,y)\) the actual normal physical reciprocal and \(G_i(y)\) the normal slot tag. Then on either branch \FitDisplay{F_h(y\mid p) E(p,y)G_i(y)\le X^2.\quad\text{(1)}} Here \(h\) may also be a nonhub source, and the child is not a designated endpoint. At a high child this follows from \(10/S,3/S,5\). At \(t_*\le1\) use \(O_h\ge.499\) and \(O_h F_h E\le20/S\) by \hyperref[src:Height-19]{Height-19} (H19) (1) and its S counterpart. For the remaining case \(t_*>1,\ t_y<\tau\) use the \textbf{forward} transition. Before tilt and restriction, \FitDisplay{J_h(p,y)-O_h(p)=
       ((1-S/2)/d_h-1/2)(t_y-\tau)\le S/4} since \(0<d_h\le2\). Both the joint and marginal changes are at most \(\kappa/50\) in this regime, and the permitted marginal is at least \(1.30\kappa\). Thus \(F_h(y\mid p)\le3\), giving (1) from \(E\le3/S\) and \(G_i\le X\). In the forbidden exceptional skeleton fallback use the bounded ordinary marginal of \hyperref[src:Exposure-and-errors]{Exposure-and-errors} §1, which can be chosen bounded by two. These estimates make no claim on a reversed conditional from an exceptional hub's restricted square.

\textbf{Exceptional guest convention.} Keep exactly the old hub, pin, old nonhub, anchor and forward first-position laws. In a guest having a hub at a low exceptional host, use at each \emph{subsequent internal} ordinary step the old ideal marginal of that child, independent of the parent label; thus its parent-child joint is now the product of the two old marginals. Keep the same ordinary domain, using its original bounded marginal also below an exceptional skeleton fallback. Apply this convention before exposing the pilot and prelisting the transition tests. The ideal one-site marginals and slot forecasts are unchanged by induction. These guests have neither S reserved leaves nor P designated endpoints. No actual outgoing pin mass has been discarded and no winner eligibility, protection or actual-resource rule is changed. The internal pair identity and its reverse, where the old full-domain identity was used, can now differ on this guest class: there are at most \((4/\kappa)|F_{\rm exc}|\le V\) such guests by the frozen prefix rule. Their entire difference per oriented ideal pair, even with the physical price, is at most \(20U^3 V/N\), retaining even the formal old estimates. This replaces the exceptional ideal charge by that same sparse allowance, not by a claim of exact edge symmetry in these guests. For positive upper tests one may use the actual marginal laws on this class and the same ideal charge; for lower pressure discard the class at that charge as in H19. Individual slot and message tests still use the actual conditional law, which now has no larger ceiling on internal factors. Neither a signed test nor a terminal hypothesis on a specified exceptional guest is inferred from a count over guests.

By the same continuation-one estimate as in Local-heavy-credits, a primary attachment thus costs at most \(2X^2/N\). There is no fixed secondary tag there by \hyperref[src:Short-bridges]{Short-bridges}; the secondary attachment itself still uses \(2YX^3/N\). Consequently the localized initial heavy-pair numerator for \((i,y),yp\) can be taken as \FitDisplay{2X^2(m_i(p)+2YX).} Here \(m_i(p)\) counts anchor attachments and is unrelated to the whole-guest slot-floor weight \(m_i\). The further all-position estimates below are necessary before using the improvement in a general light list.

For the positive compensator of \hyperref[src:Height-27]{Height-27} §2, the same calculation applies to each nonzero first-child term before the actual primary hit, including on the preliminary upper tags. Thus one may use jump \(10X^2 T\) and variance \(10^3 X^2 TN\) in the restored test of either sign, and also in the P upper test without the common \(E\): where that token is being tested, \(E\ge1\). Keep the old predictable stops and the nonnegative extensions, not an inference from the realized degree. Exceptional, forbidden and lost terms retain their separate bills.

\subsubsection*{2. A propagated bound for the internal signed loss}

Only nonexceptional sources are needed here, as in H19's new-primary lower argument. Throughout their permitted domain \(L'_h(y)\ge.24\). The underloaded case follows from Paired-bulk §1. Otherwise \(d_h\ge b>1/2\), where the maximizing prior load is \(b\). All hosts have load at least \(t_*-b\), by the first fresh insertions. If \(t_y\le\tau\), then \(0\le\tau-t_y\le b\), and \FitDisplay{L_h(y)=1-(1-S/2)(\tau-t_y)/d_h+(\tau-t_y)/2
             \ge1-(\tau-t_y)/b+(\tau-t_y)/2\ge b/2.} If \(t_y>\tau\) use \(1-(t_y-\tau)/2\ge.49\) by the maximizing-prefix bound \(t_*-\tau\le1+\kappa/100\). The tilt perturbation is harmless. In particular no exceptional \emph{target} need be discarded in this estimate.

\textbf{All-order point price.} It follows that for every ordinary step, conditional on the preceding ideal labels, \FitDisplay{F(y\mid p)E(p,y)G_i(y)\le X^2} on permitted terms, using the analogous root density and no edge factor at an unattached root. For forward steps use (1), since every O-to-L transition has that same form. In a reverse step of a nonexceptional guest the lower bound just proved gives \(FE\le20/(.24S)\) by the reversed joint. For a designated tip or the exceptional internal law the conditional density is at most two. The actual special position has at most the further factor \(Y\). Thus one may in particular use \(200X^2\) instead of the three-factor \(X^3\) in each single-step range and its all-order point upper. In the latter apply the same actual prefix continuation-one bounds as in Local-heavy-credits: sum out the unrestricted steps in rooted order with the same uniform conditional upper at each prescribed value, retaining the continuation multipliers as before. There is at most one secondary tag per atom. This gives the pre-deletion point bound \(2Y(200X^2/N)^j\) for any \(j\) prescriptions, with the old removal of \(Y\) for the one prescribed primary attachment. This does not improve an error after restoring unrelated exterior factors.

For an oriented internal edge \(y,z\) with \(y\) the earlier vertex in its atom, write \(P_j(y\mid p)\) for the ideal density at depth \(j\ge1\) below the new primary \(p\), and \(F(z\mid y)\) for the next transition. Then at positive physical tags \FitDisplay{O_0(p) P_j(y\mid p)\, E(p,y)^{[j=1]}
                     F(z\mid y) E(y,z)\le 2000/S^2.\quad\text{(2)}} For \(j=1\) apply H19 (1) and use \(L'_0(y)F(z\mid y)E(y,z)\le20/S\) in the opposite orientation. This also bounds a uniform last step directly. For \(j>1\) the first joint density satisfies \FitDisplay{O_0(p)P_1(u\mid p)=J'_0(p,u)\le(20/S)L'_0(u)} by the lower marginal just proved and \(J'_0\le3/S\). Propagate this domination by the nonnegative alternating transition kernels, without amplifying its constant: each maps the preceding marginal to the next one. At the parent of the tested edge the density is therefore at most \(20/S\) times its correct \(O\) or \(L'\) marginal. Use H19 (1) on the last transition with this marginal. A uniform designated tip has no children, so never interrupts the propagation. This proves (2). The displayed propagation is on the ideal law after the local and late-secondary comparisons, not on a chain conditioned on slot availability.

In H15 §2 retain both frozen slots and the actual \(6\zeta N\) omitted primary summands of cost \(XY\). The slot sum with the internal position counts is at most \(2SN^2\). Thus (2) gives at most \(48000XY\zeta/S\) over both orientations. The two first-child charges and preceding-anchor replacements remain those of H15. In particular \FitDisplay{4.2\cdot10^8XY\zeta/S+4\cdot10^5X^2Y\zeta <10^{-443}.} Together with the multiplicative and sparse structural losses of H15, this gives the total signed structural allowance \(2\cdot10^{-443}\); all the actual scalar and geometric costs are separate.

For clarity, use the \textbf{component} estimates in \hyperref[src:Height-16]{Height-16} §2 rather than its loose consolidating constant on the P upper. Before multiplying by its common tested physical factor, each orientation pays \(36X^3\eta\) on exceptional internal positions, \(200X^3\zeta\) on special first positions and \(400X^2\eta\) on the other exceptional primary terms. Use \(20XY\zeta\) as the denominator correction and the factor ten on positive totals below two as in \hyperref[src:Weighted-spokes]{Weighted-spokes} §4. Even charging that factor separately on primary and internal terms in both directions, and doubling all those bills, gives \FitDisplay{10^6(X^3+XY)\zeta<10^{-485}.} This remains an unmultiplied bound at positive tokens. The separate slot/aggregate and S structural bounds \(10^8X^2Y\zeta<10^{-441}\), \(10^{11}X^3Y\zeta<10^{-396}\) still fit their original applications. No change to a terminal, exposure or matching accuracy is inferred from these inequalities. \(\square\)
\subsection{Local Matching at Heights 28 and 27}\label{src:Low-height-credits}
\noindent\emph{Archival source: }\nolinkurl{proof/Low-height-credits.md}\par\smallskip\noindent\emph{Local matching at heights 28 and 27}\par\smallskip
This is a conditional use of \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} §§1--2, its localized heavy-pair argument and the same exact started-round observable comparisons of \hyperref[src:Continuous-credits]{Continuous-credits}. It keeps the actual assignments and all backup support inputs. It proves neither the corresponding higher-list hierarchy nor the bulk, marked-reserve or terminal comparisons at these sizes.

Take \(x\in\{8,9\}\), \(U\ge10^{218}\), \(U^{x+19}\le N\le10^{8100}\), \(v=\log N\le N^{.00072}\), \(T=U^{-x}N/v\), \(X\le U^{.188}\), \(4.70\le k_*\le4.735\), and \(K=\lceil100U^{k_*}\rceil\), \(B=2K+2<U^{4.746}\). The displayed log bound holds at both lower endpoints. Use the same Global-links and Short-bridges structure, particularly the actual one-primary bound without an extra secondary tag at that fixed first position. Require the actual all-orders continuation bound and the separate initial pressure, higher-codegree, legal opportunity and backup estimates.

\subsubsection*{1. The local credits}

Retain the same \(m_i(z)\) (attachment counts), cut \(a_i(z)=m_i(z)/T\), pre-match deletion of weight \(<N^{-400}\) per atom without renormalization, and ceilings \FitDisplay{b_H=U^{.65-x}/v,\quad b_L=b_H U^{-10.65},\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}).} The starting heavy mass \(2X^3(m_i(z)+2U)/N\) stays below a quarter of its local ceiling, since \(8X^3<U^{.65}\) and \(2U/T\ll U^{-4.8}\). The light starting bound \(U^8/N+U^{24}/N^2<b_L/8\) holds already at \(N=U^{x+19}\) and the finite upper \(v\). The higher-credit initial divisor is \(b_L/(b_H U^{-4.8})=U^{-5.85}\). The weighted local selection argument is unchanged: \(KX^3/T\ll1\), and every retained atom assignment satisfies the same \(500v+2\) weighted label sum for every guest. Use the unit jump \(1020v b_H/S_k<U^{.04}b_H/S_k\). This is a deterministic input after the negligible deletion, not a condition on which entered proposal is marked.

Use the rates in the table, where \(\beta_0=U^{-b_0}\), \(\lambda=U^{-g}\), \(J=\lceil j_0\log U/\lambda\rceil\), \(\nu=U^{-u_0}\), and \(a_{\rm rep}\) is the separate backup cap exponent: \FitDisplay{\begin{array}{c|rrrrr}
 x&b_0&g&j_0&u_0&a_{\rm rep}\\ \hline
 9&4.10&9.40&4.03&4.00&3.75\\
 8&3.65&8.90&3.62&3.61&3.392
 \end{array}} Keep the exact recursion \FitDisplay{\beta_j=\beta_0 S_j^{-.82},\qquad
 S_{j+1}=S_j[1-\lambda(1+\beta_j)],\quad S_0=1 .} As before, \(U^{j_0}\le S_J^{-1}<U^{j_0+.001}\), \(J\lambda<U^{.02}\), \(s_j^{-B}<2\), and \(\beta_j\le U^{-.66}\). The latter uses \(-3.65+.82(3.621)=-.68078\) in the smaller case; the deterministic first crossing is impossible by \(-\log s_j\le\lambda(1+2U^{-.66})\) before it.

Keep the \textbf{exact} credit-variance constants rather than a spare power of \(U\): since \(B^2b_L/b_H<U^{-1.158}\), the summed variance is at most \(257 b_H/S_k\), and the drift at most \(17 b_H/S_k\), using reciprocal telescoping. With the localized jump above and \(t_k=\beta_k/64\), the variance ratio is at least \FitDisplay{\frac{t_k^2}{257 b_H/S_k}
           \ge \frac{v}{4096\cdot257}U^{.05}S_k^{-.64}.} A fourth of this is \(>1000v\) even at \(U=10^{218}\). The jump ratio is at least \((v/64)U^{x-.69-b_0-.18(j_0+.001)}\), which is \(>(v/64)U^3\) for each row, and the drift is \(<t_k\). Thus the same prefix union excludes a first unit failure. No bound on a higher list is inferred from these unit variances.

\subsubsection*{2. Signed tests and backup}

Use the same two exposures and the actual stopped marked-support sum of Thin-signed-exposure §§1--2. Here \(2304\lambda B<1\) and \(\lambda N/B>N^{.49}\), and the union of auxiliary support-cap failures is again negligible. The centered variance is at most \(U^{10.06}N\) and the maximum jump at most \(U^{10.03}\). At centered tolerance \(t=U^{-u_0-.25}N\) the signed exponent is greater than \(N/U^{18.60}\) for \(x=9\), and greater than \(N/U^{17.82}\) for \(x=8\); both exceed \(N^{.33}\). The independent discounted active-support estimates still give \(H_k\le4S_kN+t\le5S_kN\) on every reached prefix. They are not assumptions on the signed trials.

The unchanged cumulative signed drift divided by \(N\) is \FitDisplay{\frac{15\beta_0}{.18}+40B\lambda+
             11 b_H/S_J+176J\lambda^2<\nu/10.} For \(x=8\), even the first term has relative factor \((15/.18)U^{-.04}\ll.1\), and \(b_H/(S_J\nu)<U^{-.119}/v\). The centered error is \(<\nu N/100\). The final active conversion satisfies \(10U^{-j_0}<\nu/10\) on both rows (in the smaller case its ratio to \(\nu\) is at most \(10U^{-.01}<.067\)). These fit the full \(\nu\) reserve without requiring the previous optional \(\nu/50\) slack.

For \hyperref[src:Predictable-repair]{Predictable-repair} keep the true missed tests and legal opportunities with full separation. Its compensator comparison \FitDisplay{2X(10^4+10^5)\nu<U^{-a_{\rm rep}}/10} holds: \(u_0-a_{\rm rep}\ge.218\) and \(.188+\log_U(2.2\cdot10^6)<.2171\). The prior-use collision and both chord comparisons hold at the given \(N,T,Y_*\le U\). For example \(T/Y_*>N^{.62}\), \(U^{u_0} K U^2\ll N\), and \(U^{a_{\rm rep}}(K+2)\ll N\) with powers to pay all the polynomial unions. Hence the actual backup incidence is at most \((\nu+2U^{-a_{\rm rep}})N\) per host. The bound \(\Pi<U^{4.72}\) follows if the designated \(U^{4.70}/N\) codegree is supplied on the same stopped run. Use the actual squared proposal cap of the paired construction; there is no \(N^{.3}\) bound at these heights.

These are \textbf{general} signed and backup costs. A proposed marked-only transfer, sharper raw deletion estimate, or lower S terminal threshold is a separate theorem and must not be inferred from these rates. \(\square\)
\subsection{Old Primaries at the Paired Heights}\label{src:Low-old-roles}
\noindent\emph{Archival source: }\nolinkurl{proof/Low-old-roles.md}\par\smallskip\noindent\emph{Old primaries at the paired heights}\par\smallskip
This is the old-role and scalar comparison for \hyperref[src:Paired-bulk]{Paired-bulk}, not a proof of the independent geometry and matching inputs. Take \(U=10^{224}\), \(v=\log N\), the symbols and bounds there, and either row below. The first row also gives the ordinary old-role estimate without coupling. \FitDisplay{\begin{array}{c|cccccccc}
 x&N\ge & v\le& h_{\rm old}&h_{\rm rev}&h_{\rm mark}&
          \omega_b&\omega_g&h_{\rm sparse}\\\hline
 13&U^{34}&N^{.00058}&U^{-7.65}&U^{-10.40}&U^{-8.72}
       &U^{-6.40}&U^{-11.5}&10U^{-15}\\
 12&U^{32}&N^{.00060}&U^{-7.50}&U^{-9}&U^{-7.20}
       &U^{-5.90}&U^{-11.5}&10U^{-13}
\end{array}} Require from the separate exposure lemma the following actual estimates: old proposal exclusions and preliminary single-tag mean errors at most \(h_{\rm old}\) in normalized units; old basic reverse loss at most \(h_{\rm rev}\); preliminary role-specific normal suppressions at most \(h_{\rm mark}\) per relevant name as a fraction, with the signed single-site and aggregate incidence charges paid separately; and the corresponding sparse bounds. The preliminary mean requirement here is on the public mean \textbf{before} role-specific geometric omissions. For the first row \hyperref[src:Indexed-drift]{Indexed-drift} gives these powers. In both cases assume actual \(V\le U^{x+5.25}N^{.0013}, R_h\le V\), as caps, and the old conditional sampling and multiplicity rules of \hyperref[src:Original-hubs]{Original-hubs}. Retain the (DS) comparison for the old predecessors of \textbf{new} anchors as a separate output.

\subsubsection*{1. Old charges}

Follow \hyperref[src:Old-primary]{Old-primary} §§2--3 (OP) with \hyperref[src:Compensated-basic]{Compensated-basic} (CB). Center each basic, ungrouped host hit after division by its coefficient ceiling. The old conditional bound \(4/N\) gives the absolute hit compensator \(80N\); the predictable earlier-occupation and later-hit terms use \(40(V+V_0)\) and \(400B_0\) with actual old incidence cap \(V_0\le V\). The same argument applies when the named slot lies in a protected block, since neither nonhub proposal nor eligibility tests that color. Old eligibility and opposite-boundary exclusions count at most one extra mate per specified name. The reversal at fixed host still uses basic mass \(3T\) per obstruction and \textbf{not} all \(N\) positions of its guest. Indeed \FitDisplay{3(T/N)V(V+R_h)/N\le 6U^{x+10.50}N^{-.9974}/v<h_{\rm rev}} at both rows. The forbidden-domain fallback \(3T|F|/N\) is below \(U^{-10}\) by \(|F|\le U\). The other occurrence and degree counts use \(V/N<U^{-14.70}\) on the second row and \(V/N<U^{-15.70}\) on the first. In particular the exceptional-source multiplier \(100U^4V/N\) remains well below \(h_{\rm old}\).

Use the same conditional mean of \(f(u)\widehat E(u,y)^j\), \(j\le1\), averaged at \(O_0(u)/N\), with the full-to-eligible normalization correction at \(h_{\rm old}\). The later secondary remains removed in this \textbf{summed} comparison by \hyperref[src:Late-secondary]{Late-secondary}. A single position or basic fixed-host comparison, including its centered corrections, costs at most \(2X^3\omega_b\), by CB §2. For an internal two-position comparison keep the full coefficient and center over all guests, at grouped accuracy; do not apply \(\omega_b\) at the two-position or predecessor scale. Even where only upper pressure is needed these same majorants justify the summed late-secondary replacement.

The first-crossing compensator proof and the power for ungrouped estimates in CB apply at \(x=12\) as well: \(x-2\log_U(1/\omega_b)=.20\) on both rows, so the power is at least \(U^{.2}v/10^5\). This uses the same \(400N\) absolute-sum stop, with the new part bounded through the original grouped and pin controls before the centered fixed-host replacement. Neither that reasoning nor its moment bounds use \(x\ge13\) elsewhere. At the smaller order the grouped power \(N/(10^5 U^{23})\) exceeds \(N^{.27}\), and the late-secondary power exceeds \(N^{.26}\) since \(14+2+12(.188)+5+6/224<.74\cdot32\). The allocation- and backup-specific absolute tests are retained inputs.

In the remaining OP envelope, role-specific omissions bounded by \(h_{\rm mark}\) occur in the single-site restored costs, not the unweighted two-position basic error: the probe at an old primary uses only its one ordinary edge factor, not the extra \(Q_1\) restriction at a pin. Above, preliminary erasures may be dropped on the upper side, and incidence-column losses retain their actual summed charge. With the PE convention that only the extra first-pin role requires \(Q_1\), the following even pays the larger \(h_{\rm mark}\) on \textbf{both} parts: \FitDisplay{10^8X^6(h_{\rm old}+10h_{\rm mark}+2h_{\rm rev}+U^{-10})
 +10^7UX^3(h_{\rm old}+10h_{\rm mark})+10^3U^{-7}
 <\begin{cases}U^{-6.02}&x=13,\\ U^{-5.55}&x=12.\end{cases}} These are the additional restored OP and late-secondary costs; they do not include (DS).

\subsubsection*{2. Scalar and parity comparisons}

In the first row use Indexed-drift with the PE pin classes: the restored combined pin term is at most \(U^{-5.73}\) before replication. The once-only entrance and centered single-site omissions, final (DS) and signed (T2) costs are paid as in Indexed-drift. In the second row require separately the pin term at most \(U^{-5.32}\), (DS) and signed (T2) each at most \(U^{-5.50}\), and the same grouped inputs. With ordinary accumulated message charge at most \(U^{-5.50}\), the second row gives \FitDisplay{4\cdot 10^{12}
 \big(U^{.61}\omega_b+U^{5.5}\omega_g+U^{-5.32}
                 +3U^{-5.50}+U^{-5.55}\big)<U^{-5.20}.} The first row keeps the stronger \(U^{-5.65}\): use exponents \(5.73,6,6.02\) in place of \(5.32,5.50,5.55\) here, with the full ordinary charge covered by \(8KX^6U^{-12.65}<U^{-6}\). The comparisons use \(2X^3\le U^{.61}\), not the false assertion that an arbitrary restored coefficient can pay the basic accuracy.

For parity apply Paired-bulk §5 directly, retaining the real old provisional exposures and \(2U^{-7.5}\) bound for changing a draw. In particular there is no requirement of \(V^2/N=o(1)\). The first row also permits the unpaired stock of Spokes-36 conditionally: \(P_0E/N<U^{-2.46}\) by the above \(v,V\) powers, \(c=10^{-2000}>U^{-9}\), \(p_-\delta_->U^{-1}\), and the same (DE) powers and Hall comparisons follow. For that stock only retain the separate (R) proof from Indexed-drift and its \(10XU^{-8.72}\) preliminary marked term; for Paired-bulk neither the vacancy product estimate nor (R) is called. No local path order is deduced here. \(\square\)
\subsection{Thinner Lists Below Height Twenty-nine}\label{src:Lower-order-lists}
\noindent\emph{Archival source: }\nolinkurl{proof/Lower-order-lists.md}\par\smallskip\noindent\emph{Thinner lists below height twenty-nine}\par\smallskip
Use \hyperref[src:Thinner-rank]{Thinner-rank} (TR), with its actual Short-bridges and ordinary/backup law hypotheses. This lemma supplies only the pair-to-higher hierarchy with its simultaneous first-failure estimates. In particular it does not infer credit, scalar, terminal or marked-test accuracy from an order bound. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad x\in\{8,9\},\quad r=x+19,\quad
 U^r\le N\le10^{8100},\qquad v=\log N\le N^{.00070},\\
 X\le U^{.188},\qquad
 T=U^{-x}N/v,\quad 4.70\le w\le4.735,\quad
 K=\lceil100 U^w\rceil,\quad B=2K+2<U^{4.746}.
 \end{gathered}} The log inequality holds already at \(10^{6048}\). Take the same ordinary weight rule with deterministic \(S_0=1,\ S_{j+1}=S_j(1-\lambda(1+\beta_j))\), \(0\le\beta_j\le U^{-.6},\ \lambda\le U^{-8.9},\
J\lambda<U^{.02}\), and require \(S_J^{-1}\le U^s\) at the corresponding row below: \FitDisplay{\begin{array}{c|c|c|c|c}
 x&r&s&a_H&c\\ \hline
 9&28&4.031&.486&.314\\
 8&27&3.621&.490&.311
\end{array}} Use the same global heavy pairs and localized ceiling \(b_H\min(1,m_i(z)/T+U^{-4.8})\) with \(b_H=U^{.65-x}/v\), but now \textbf{take} \(b_L=U^{-10.65} b_H=U^{-x-10}/v\). The extra power on light pairs pays the high-order variance. As in TR, \(8X^3<U^{.65}\), \(2U/T\ll U^{-4.8}\), and \(U^8/N+U^{24}/N^2<b_L/8\). Hence the initial pair inequalities remain strict, and negligible pre-deletion of ordinary weight without renormalization is harmless.

\subsubsection*{1. Orders and checks of starting masses}

Use TR's same ordinary and restricted ceilings and its exceptional \(\alpha\)'s, except that the rare four-list has \(\alpha=.58\); use low slope \(.322\) through size 33. For the same induced lists use \FitDisplay{\alpha=.322\cdot31+a_H+c(l-34)+(a_H-c)(m(L)-16).} Use the same \(t,i,d=t-i\) counting rules. The generic ratios are now bounded by \FitDisplay{U^{20.10+5.325t}v N^{-d+\alpha},\qquad
 U^{5.325t-8.35}N^{-(t-1-\alpha)}} respectively. This follows by \(x+10\le19\) and \(16KX^3<U^{5.325}\), including the same status subsets. The following comparisons use the coarser \(5.35t\) only at low orders; they again give less than one quarter.

\begin{itemize}
\tightlist
\item
  At \(d=1\) use TR's same counts. For the special triples use the actual numerator \(2^8U^{x+12.20}v\) (the fixed-guest edge costs at most \(4UX^6/N\), and the forced one-position term costs less). Thus compare \((x+19)(.78-.00070)>x+12.20+\log_U(4\cdot2^8)\) separately at \(x=8,9\), and for the others \(27(.678)>21.2-8+\log_U(4\cdot2^8)\). At length four its primary estimate without the secondary tag, and its \(2KU<T\) incoming estimate, use the new gap \(1-.58=.42\). The ratio is \(2^{10}U^{11.2}N^{-.42}<1/4\).
\item
  At \(d=2,i\le1\) compare \FitDisplay{27(1.356-.00070)>36.15,\quad
  27(1.034-.00070)>36.15-9.4,\quad
  27(.712)>36.15-9.4-8+\log_U24 .} As in TR the length-five estimate uses a fixed guest and a \(4NK\) count on three labels, or one forced position on two. The length-six estimate uses \(6KT\) by the genuine anchor incident-order bound.
\item
  For \(d=3,4,5\) and \(i\le1\) at full length \(2d+2\) the two saved position factors and, for \(i=1\), the additional \(N/T\) save give the worst comparison \(27(1.068-.00070)>36.15-9.4\). At \(d=3,l=7\) compare \(27(1.390-.00070)>41.50-4.70\), using the one named-guest saving at \(i=1\); at \(l\le6\) use \(27(1.712-.00070)>41.50\). For \(d=4,5,l\le2d+1\) and \(d\ge6,l\le2d+2\) use, respectively, \FitDisplay{27(.356d+.322-.00070)>20.10+5.35(d+1),\qquad
      27(.356d-.00070)>20.10+5.35(d+1).} When \(i=2,d\ge2\) use \(d-\alpha\ge .678d+.322\).
\item
  For restricted lists use \(27(.12)>2.35\) at \(t=2\), \(27(.39)>7.70\) at \(t=3,l\le7\) and \(27(.746)>13.05\) at \(t=4,l\le9\). With both attachments forced compare \(27(.07)>7.70-9.4\) and \(27(.424)>13.05-9.4\) at \(t=3,4\). From \(t=5\), \(27(.356t-1)>5.35t-8.35\).
\item
  At high orders \(m(L)\le d+6\) gives \(\alpha\le .800d-1.300\) on the first row and \(\alpha\le .801d-1.270\) on the second. Thus \(27(.199d+1.270-.00070)>20.10+5.325(d+2)\); the slope comparison is \(5.373>5.325\). The restricted \(m(L)\le t+4\) gives \(t-1-\alpha\ge.199t+.628\), also sufficient.
\end{itemize}

\subsubsection*{2. Entered trajectories}

For both rows the exceptional triangle to four-list gap is \(.58-.22>.322\), the other gaps into it are \(.58-.322=.258\) with at most four options, and every outgoing ordinary step gains at least \(.322\). The incoming restricted exceptional gaps are \(.236,.320\). Keep the common sparse gap \(.21\) and the same 16-option bound as in TR. The localized multiplier on extensions from a heavy pair is at most \(U^{-5.85}\), absorbing \(B\). A high induced enlargement of \(k\) tokens gains at least \(a_H+c(k-1)\); \(20BS_J^{-1}N^{-c}<1/2\), since \(28(.314)-4.746-4.031=.015\) and \(27(.311)-4.746-3.621=.030\). This includes the boundary of length 33.

Keep TR's two-part jump and variance bounds and the exact reciprocal telescoping for each prefix. The cumulative drift \(8J\lambda(2b_H+B^2b_L)/S_J<1/8\), and \(B^2 b_L/S_J\le U^{-4.887}/v\) in the worse row. Therefore at tolerance \(1/4\) the Bernstein exponent exceeds \FitDisplay{\min\{ N^a U^{-s-4.794},\ U^{4.80}v,\
                                      N^{.21} U^{-s-.079}\},} where \(a=.322\) through length 32 and \(a=a_H\) above; the sparse term is omitted outside sparse levels. The three powers above \(v\) for low, high and sparse steps are at least \(.171,4.763,1.750\), respectively, since \FitDisplay{28(.322-.00070)-8.825=.1714,\qquad
 28(.486-.00070)-8.825=4.7634,\qquad
 28(.21-.00070)-4.110=1.7504} and the other row increases each. These suffice for the low \(1000v\) and high \((10B+40)v\) unions. As before the estimates apply only to entered histories with the required current ceilings, including the first entered failure; no martingale uses the future success of a credit or of another family of lists. \(\square\)
\subsection{A Marginal-weighted Overlap Score}\label{src:Marginal-overlap}
\noindent\emph{Archival source: }\nolinkurl{proof/Marginal-overlap.md}\par\smallskip\noindent\emph{A marginal-weighted overlap score}\par\smallskip
This gives the public, geometric and signed-loss inputs of \hyperref[src:Balanced-offers]{Balanced-offers} (BO) at \FitDisplay{U=10^{224},\quad U^{14}\le N\le10^{8100},\quad
 v=\log N\le N^{.0013},\quad x=5.07,\quad
 T=U^{-x}N/v,\quad w=2.92,\quad K<U^{2.929}.} Indeed \(\log_{10}(3136\log10)<3.87\). Use BO's normal slot floor, the actual \(X=8.5\cdot10^{41}\), \(Y=10^{85}\), \(S\ge10^{-39}\), \(a_A^{-1}\le U^{2.5}\) in P, and both branches' full lists and exclusions including mates. The pressure, centered scalar, physical fit, masked companion, matching and terminal inputs must be supplied separately.

\subsubsection*{1. Freeze only the overfull exceptions}

Sort as in BO, but end the first phase after all hubs with \(w_j/n\ge\kappa/2\) have been placed. If its maximum exceeds one, choose a maximizing insertion and let \(b\) be its load just before insertion, \(F_{\rm exc}\) the hosts with load below \(b\) at the \textbf{end} of this first phase. Bar them from all further \textbf{hub} insertions. Otherwise do not bar any further hosts.

Indeed, all original caps including parity are inactive at the critical insertion except the geometric ones. As before the number of hosts with load then below \(b\) is at most \(100/\kappa^3\). If the maximum exceeds one, at least two insertions were made there, so all hosts were already used by the fresh-host rule. The extra bar costs at most \(100/\kappa^3\) labels and leaves the loose averaging bound below \(\tau+\kappa/4\) for the eligible minimum: use the old \(16U^{-.2}\) plus \((q_0+2U^{.2}q_0^2+2N/U^2+
100/\kappa^3)/N\) in the excluded fraction. No later insertion can therefore reach one, since \(1-\tau=S\ge4\kappa\). The same last assertion applies when no bar was used. The maximizing insertion in the overloaded case is thus unchanged and its final low outliers are exactly this frozen set. Every such host carries at most \(4/\kappa\) hub occurrences. In the notation of \hyperref[src:Height-22]{Height-22} §4 the union \(Z\) of hub labels of exceptional guests satisfies \FitDisplay{|Z|\le (4/\kappa)|F_{\rm exc}|q_0 .} The bar is not a new restriction on the other placements. The load formulas, including the exceptional-source convention, are unchanged.

Use the nonbranch chord and branch-first rule of BO with \FitDisplay{\begin{gathered}
 q_0=3U^{5.07}v,\quad B_0,D\le U^{8.009}v,\qquad
 V_b=U^{5.32}N^{.0026},\quad V=U^{8.03}v,\quad R_h=U^{7.82}v.
 \end{gathered}} They still cover the relevant repetitions, occupied labels and played degrees. In particular \FitDisplay{\begin{gathered}
 e^2T>8K,\quad N>100(q_0+1)K^2,\quad D(q_0+2)<N,\quad
 B_0<N/(10K),\quad K/T,\ B_0/N<U^{-5.970},\\
 5V+q_0V_b<U^{-3.55}N,\quad V/N\le U^{-5.9518},\qquad
 q_0+2U^{.2}q_0^2+2N/U^2+100/\kappa^3<3U^{-2}N .
 \end{gathered}}

\subsubsection*{2. A price on variable pin labels}

Use the scores \(c,c_o,c_\to\) of \hyperref[src:Interior-occupancy]{Interior-occupancy} (IO). We change only the \textbf{directed} addition to \(Q_1\), not the occupation process. For each variable name \(u\) use weight \(g_1(u)=1\) if it is a guest or if \(t_*\le1\). For a host \(p\) when \(t_*>1\), put \FitDisplay{w_*=t_*-b,\quad a_0=1-S/2,\quad
        g_1(p)=\frac{1}{1-a_0(t_p-\tau)_+/w_*}.} This is not the function \(g\) used for the integrated sum in BO §4. We have \FitDisplay{\sum_{p\ {\rm host}}g_1(p)\le 10N,\qquad
        O_h(p)^{-1}\le 4g_1(p)} on all permitted pin positions. In fact \(w_*\ge S-h_*\), \(b\le\tau+h_*\) with \(h_*=\theta^2/100\), by the same maximizing-prefix bound (here \(h_*\) denotes only this geometric error). Every host has load at least \(w_*\), so the formula for \(O_h\) before exceptional restriction proves the reciprocal bound immediately; the restriction and normalization cost at most \(\kappa/100\) on permitted values. To see the lower denominator, let \(r=(\tau-b)_+/w_*\). Since \(t_*-\tau=w_*+b-\tau\), it is at least \(S/4+r/2\), using \(h_*/w_*<S/4\). At \(t_p\le\tau+w_*/2\) the weight is at most two. All but \(|F_{\rm exc}|\) loads are at least \(b\). The fraction with \(t_p>\tau+w_*/2\) is therefore at most \(2(r+2h_*/w_*+2|F_{\rm exc}|/(Nw_*))\): apply the mean bound to \((t_p-b)_+\), using the possible shift \(b-\tau\) and the low outliers. Dividing this fraction by \(S/4+r/2\) costs at most eight. At \(t_*\le1\) the reciprocal is at most three.

Use the thresholds \FitDisplay{\epsilon_{\rm initial}=U^{-7.70},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)
       =(U^{-3.235},U^{-7.38},U^{-2.505}/D)N^{-.0002}.} For the directed test from \(s\) to \(t\) sum \FitDisplay{\sum_u g_1(u)c_\to(\{s,u\},\{t,u\})} and compare with \(N\epsilon_1\), using only valid addresses. The original unweighted test is included since \(g_1\ge1\). Each direction of the degree estimate is increased by at most a factor twelve by summing over the common variable first, using IO's fixed-address row bound or its reverse. Thus use \FitDisplay{(A_p,A)=(U^{3.275},U^{7.607})N^{.00030},\qquad
 (W_f,W)=(U^{2.555},U^{2.745})D N^{.00030}.} Indeed \(12U^{.040}<U^{.050}\), \(12U^{.227}<U^{.240}\) with room for the smaller forward bound, base relation and mates. As before \(4U^{7.70}+A+2<R_h<V/10\). Consequently \FitDisplay{A_p D/N<U^{-2.693},\quad W_f/N<U^{-3.413},\quad
 W/N<U^{-3.223},\quad C_*/N=(10^3XV/a_A+10W)/N<U^{-3.20}} with the usual S convention. These use \(8.009+.0016(14)-14
=-5.9686\) before the three additions. In particular \(100(V+W+C_*+V_bq_0+|Z|+1)<U^{-3.085}N/16\).

\textbf{Why the weighted test suffices.} We keep the original pointwise ranges for concentration. For the overlap drift only, the mixed pin lists cost at most \FitDisplay{10^3 X g_1(u)D/N} per variable in the range calculation, including structural weights, in place of the full mixed cap \(U^{.384}D/N\).

\begin{itemize}
\tightlist
\item
  When the hub is fixed and \(p=u\) varies, a second color factor is present only for a first position \(y\), as in \hyperref[src:Frozen-child]{Frozen-child} §2 (FC). Its variable product outside the pin is \(F_h(y\mid p)E(p,y)\), where \(F_h\) denotes the actual transition density. The second transition at a prescribed adjacent pair stays outside. With no second color factor there is no drift. In the overloaded case the allowed oriented density is at most three by the explicit formulas of Effective-S-terminal (1) and the permitted tilt and restriction. Thus the varying product is at most \(36g_1(p)/S\), using \(E\le3/S\). In the underloaded case use \(O_h F_h E\le20/S\) by Height-19 (1) on P and its H16 counterpart on S. These are bounds on the product with the \textbf{maximum possible tag}, valid also on prediction indices, not conditional on a realized color being positive.
\item
  At a fixed primary host with variable guest \(i=u\), a mixed list containing both a first-child transition and a second slot is the incoming primary-edge test. Its mass before the density is bounded by the number of first children assigned there, at most \(m_i\), or ten times that in the uncut majorants. Indeed these are distinct positions outside the free pins and terminal leaves; sum their indicators at their earlier contact, as in (E') of Exposure-and-errors §5. The transition costs \(X\), and the normal slot predictor costs at most \(N/m_i\) for \(m_i>0\), by the floor of BO §1. This remains true on a single prediction index: the affine value on an occupancy in \([0,1]\) is between the two possible conditional prices. When \(m_i=0\) the mass is zero. Thus even charging \(D/N\) for the inverse winning count on the one grouped slot, the bound follows with the usual \(N^{-2}\) scaling. For the other incoming mixed lists, including the optional backup slot, there is just one modifier of size at most \(X\) against the original \(100s_j\) or \(10N\) bound. The backup test on the first position uses the uniform law, not the ordinary first transition.
\end{itemize}

The direct-tag calculation remains a different, raw list. Therefore by IO §1 and the sum over the actual indexed costs the mixed drift is at most \(8\cdot10^5 X D\epsilon_1<U^{-2.29}\). This argument does not reweight the matching or resample any color. In particular all tests remain prelisted without testing a random set through a conditional law.

\subsubsection*{3. Pin, grouping and local estimates}

The BO small-pool threshold is now \(NU^{-7}\), with smaller- and larger-pool surpluses \(U^{-2.46}, U^{-3.11}\), respectively. Keep the separate fit and slack hypotheses on both branches. Use its four pin precisions (general unmodified, direct, mixed, large individual count) with per-exposure powers \FitDisplay{2.76,\quad2.50,\quad2.29,\quad3.16,} times \(N^{-.0002}\). As before use raw power \(6.54\) in units of \(V_b\), and for the later exposures use \FitDisplay{\max\{5.52+.06,5+.39,4.58+.80\}+.227+.046=5.853} in units of \(D\), including all constants; on individual large counts use \(6.653\) in units of \(U^7\). The exponents exceed \(N^{.006}\), since \(.999(14)-5.853-8.0272=.1058\). Use Weighted-erasure with \(d_*=U^{-5.18}N^{-.001}\) and threshold \(U^{-4.70}\); \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), so both chord exponents exceed \(10^6v\). Initial ideal erasures and actual old losses are below \(U^{-2.72},U^{-3.67}\) by BO, with the separate \(20V/N\) initial charge on large single counts.

The count errors are at most \(U^{-2.68}\) on all hubs and \(U^{-3.13}\) on large ones by the \(2A_pD/N\) and \(2A_p U^7/N\) charges respectively. Thus \FitDisplay{(\rho_{0,s},\rho_{0,l},\rho_D,\rho_E)=
       (U^{-2.50},U^{-3.13},U^{-2.455},U^{-2.25})} work in BO's respective meanings. Indeed the direct loss is the same aggregate \(400A_pD/N\); even \(400X^2A_pD/N\) is less than \(U^{-2.30}\), and \(10^3X^2 U^{-2.68}<U^{-2.29}\) pays the mixed normalization. Use the stronger drift estimate above and \(L+3\le300\). The small-pool incident count bound \(U^{-1}N\) holds again since both \(V_b U^{-7}\) and \(8q_0 U^{-7}\) have ample room. As in BO this gives \(20U^{-3.11}N\) actual unused incidences.

For nonpins take BO's five per-exposure powers to be \FitDisplay{5.81,\quad4.40,\quad5.45,\quad4,\quad4.64.} The maximum later cost including \(U^{.227}\) reads is less than \(U^{13.01}\) in the squared estimate by \FitDisplay{\max\{2(5.81+.564),2(4.40+1.94),2(5.45+.54),
      2(4+2),2(4.64)+2\}+.227<13.01 .} Raw remaining lists use \(2(4.64+1.22)\) as before. Thus \(N^{.998}/U^{13.16}>N^{.05}\) suffices even including the earlier constants. The usual bias \(10^5R U^{-7.70}\), drift \(800(L+1)R\epsilon_0\), and deletion \(10^5R V/N\) at \(R\le U^{1.22}\) are each below \(U^{-4.70}\); retain the positive-only three-direct test. Use \(\omega_g=U^{-4.58}\); pure direct keeps \(U^{-5.38}\) by \(100YV/N<U^{-5.56}\) and uniform backup fits \(.01\) by \(100 U^2(K+20)V/N<U^{-1}\).

For regular main steps the local omission uses the true range \(30X/S^2<U^{.545}\): at most a transition \(10/S\), a slot \(X\), and a normal physical tag \(3/S\). A step with a prescribed child or a secondary is exceptional. An unattached density is at most two. Keep all prescription scales and the prefix and both-sign scopes of BO. Thus \FitDisplay{\begin{aligned}
 K[3U^{-5.78}+100U^{.545}(K+20V)/N]+3U^{-3.96}
        &<U^{-2.45}=\Delta_0,\\
 800U^{.752}\epsilon_p+100U^{.752}W_f/N
        &<U^{-2.45}=\Delta_p .
\end{aligned}} Indeed the regular omission has power at most \(-2.463\). Its nonsparse errors use the old \(U^{.564}\); at the exceptional range \(U^{1.94}\) even the sparse loss \(100U^{1.94}(K+20V)/N\) is below \(U^{-3.99}\). The unmodified S request and witness drifts are \(<U^{-3.22}\).

\subsubsection*{4. Geometric ends}

Use BO's independent old smoothing with \(U^{-5.38}\) and exponent \(>N/U^{13.1}>N^{.06}\). Take preliminary \(U^{-3.50}\) and single-change threshold \(U^{-3.51}\) by the exclusion \(2U^{-3.55}\); for the two nonbranch boundaries take \(U^{-5.38}\) by \(400V/N<U^{-5.93}\). The final old cost \FitDisplay{10^4 X^3\{Y U^{-3.51}
       +Y^2[3U^{-5.38}+10^6Vv/N+V/N+U^{-5.38}]\}
           <U^{-2.48}} is below \(U^{-3.18}\) with the old \(\eta\)-scaling of the first term on the unweighted link precursor. The reversal, exceptional and unweighted bounds are \(3(T/N)V(V+R_h)/N<U^{-2.98},\ 3T|F_{\rm exc}|/N<U^{-4.47}\) and \(10U^{-5.95}\). The old fixed-ball expression is below \(U^{-4.98}\); \(10^3YX^6K/T<U^{-4.46}\) is separate. Take the later center \(U^{-3.95}N\) since \(7.90+2(.38)+12(.188)+2.929+6/224,\ 9.16+5/224<.995(14)\). Thus (T2), including \(10^4(2X^3)W/N\), costs \(<U^{-2.50}\).

Keep the auxiliary \(Q'\) of BO §4 at its \textbf{unweighted} threshold and include mates; \(W'/N<U^{-4.36}\). All its weak comparisons hold directly: even \(N^{.998}/(U^{4.1}D), N^{.998}/(U^{4.1}V_b)>N^{.1}\); the normalized drift and bounds (5)--(7) are unchanged. The independent injection tails use \(T U^2 X\) or \(TX^6\) as jumps, and \(NU^{-2}/(400T X^4)\) for (6); all still pay the union. In the base integrated charge use \(U^2\) in place of \(U^3\), since the actual maximum there is bounded by \(2YX^6+X^3<U^2\) by Separate-denominators §4 (the common tested physical factor is charged just once). The resulting allowance is \FitDisplay{10^{10}(U^2 V+XV/a_A+W+XW_f+X^6W')/N<U^{-3.10}.} The orientation argument of BO uses only the two degree bounds on the added relation, not its definition. Thus in particular the three-label proof does not need a weighted version of \(Q'\).

Finally include the prelisted raw companions (up to three raw requirements and the actual distinct auxiliary contacts, discarding repeated companion coordinates as in Earlier-anchor) and the extra \(Q^+\) endpoint row in Earlier-anchor §2. Keep the original physical uniforms independent of exposures up to the final vacancy masks and slot colors. Freeze the baseline slot factors before using the supplementary physical uniforms. The extra row then uses its conditional independent bit sum against just those slots, not a product with the same physical vacancy outcome. The same simultaneous public and occupancy bounds apply to the original and augmented rows. The actual chronological receiver and endpoint conclusions are left to their respective proofs. \(\square\)
\subsection{A3 by the Real Designated Row, Not by Unfiltered Graph Distance}\label{src:Marked-A3-entry}
\noindent\emph{Archival source: }\nolinkurl{proof/Marked-A3-entry.md}\par\smallskip\noindent\emph{A3 by the real designated row, not by unfiltered graph distance}\par\smallskip
This is a \textbf{conditional} terminal transfer on the unchanged rounded thicker paired stock. Keep \hyperref[src:Wider-masked-entry]{Wider-masked-entry} (WME) option 2, the genuine signed and prelisted ordinary inputs, exact path and parity stock, and the full/active conventions. This note replaces the unfiltered symmetric-difference test in A3, not A2, A4 or A5, and allows the larger trim specified below. It neither supplies the raw spending, marked averages, geometry, nor a common packing cutoff.

\subsubsection*{1. Physical and mask comparisons}

Use \(U=10^{224}\), \(m=N-1\ge10^{3080}\), \FitDisplay{p_-=1.12\cdot10^{-84}\le p\le2.112\cdot10^{-83},\quad
  \delta_-=.5\cdot10^{-40},\quad \lambda_-=4\cdot10^{-43},
  \quad\Gamma=10^{-343},\quad a_A=10^{-481}.} The original raw graph \(Q\) has probability \(p-2a_A\); use a coupled upper raw graph \(Q^+\) of probability at most \(p+2\cdot10^{-439}\), including the actual unconditional raw/pilot product law in each graph. The original \(2Xa_A\) inflation fits that bound with \(X=8.5\cdot10^{41}\). The required independent concentration is on raw addresses, not on the final graph or selected anchor sets. For A1/B.v and each C reference half keep all the real WME free-row, address, mate, singleton and index rules and let \(u(T)\) denote the product over its \textbf{effective} free-row factors. Positive forecast \(F=Mq_A^k u(T)\) uses \(q_A=p+(1+\delta)/n\) and \(M\ge N/3\). Its relative raw-law change is at most \FitDisplay{100\left(a_A/\delta_-+
             (2\cdot10^{-439}+3/N+2a_A)/p_-\right)<\Gamma/10^5.} The same conclusion holds for the lower raw graph.

Use the genuine one-hole estimates on the \textbf{actual} raw masked support \(m'\le2(2p)^{k-1}u(T)N\), now \(U^{-1.945}m'+U^{-3.065}N\), the two-hole bound \(U^{-3.065}N\), and an exceptional graph of degree at most \(2U^{-3.085}N\). These are hypotheses; the hole theorem needs its own frozen lists, pressure and stopping conditions. The leading term relative to \(F\) is at most \(192U^{-1.945}/p_-<10^{-349.44}<\Gamma/10^5\). The remaining terms are bounded by \FitDisplay{N[(k+\tbinom{k}{2})U^{-3.065}+2kU^{-3.085}]<E_4/20,\qquad
  E_4=\Gamma p_-^4N/10^5>10^{-683.81}N.} No independence of these normal holes is involved.

On the lower side keep WME option 2: per chosen factor the real loss in \(Q\setminus H_A\), qualified by all other original raw physical requirements and all specified original raw mask factors, is at most \(\Gamma p_-^k u(T)N/10^3\). This costs at most \(.012\Gamma F\) over all factors. Require independent raw deviations at the original \(E_k\) scales. Qualify on the realized graph and original masks \emph{before} the uniform trim orders. The loss in a fixed qualified set \(I\) is at most \(20a_A|I|/\delta_-+d_{\rm trim}+2\) per row, including the one full-index bit and possible singleton/partial-index exceptions. No row order is conditioned on success elsewhere. Summing these charges gives the same \(\Gamma/10\) comparison as WME. The parity and C changes to the true graph and masks have their original separate costs.

\subsubsection*{2. A3 on each actual row}

Write \(A_i\) for the \textbf{actual} endpoints of the pending paths in row \(i\), after the bulk repairs and before any parity leaves are spent. Rows are injective, and for each retained \(i\in J_0,J_2\) their exact stock gives \(|A_i|\le4\cdot10^{-42}N\) and \(|A_i|\ge2\lambda_-N\). Keep all old separation and discarded-name conditions at a tested available host \(x\). In particular every eventually free tested site was originally allowed by the raw protection; the marked two-site law is only used on these sites. Require the following three independently justified conclusions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The raw marked row tests are valid on \textbf{both actual graphs} \(Q,Q^+\) for the same realized \(A_i\). The two predictions are \(p_Q|A_i|\) and \(p_{Q^+}|A_i|\), respectively. Allow error \(10^{-481}N\) for each (and charge any omitted names separately within that scale). These are marked mixed estimates, not an independence claim on \(A_i\).
\item
  The actual unfiltered one-sided raw loss has \(\Delta(Q\setminus H_A)\le10^{-485}N\).
\item
  The true weighted upper residue has \FitDisplay{|N_{H_A\setminus Q^+}(x)\cap A_i|\le10^{-478}N.} \hyperref[src:Endpoint-holes]{Endpoint-holes} §3 gives this conditional on its chronological matching, classified degree and missed-endpoint inputs. To implement its marked product, use the \emph{frozen initial} fractional unfilled and designated credits while their respective tokens remain active, and the actual binary values after retirement. The designated unit credit tests only proposals assigning the named site to a designated position. Prelist it in the same matching (restricting a unit's coefficients to these proposals preserves its degree-credit estimates). If necessary clip the initial reference to \([0,1]\): an upper drift inequality at the clipped endpoint is automatic on that side. The product of two \textbf{changes} is then bounded by joint retirement. Its conditional bound is \(\ell b_H/S_j+16\ell^2\) for the ordinary mark rate \(\ell\); use the actual two-bit exposure, not a product of final vacancy estimates. Adding a repair's endpoint costs one; spending an unfilled normal edge cannot enlarge the upper count.
\end{enumerate}

Indeed, deterministically, \FitDisplay{\begin{aligned}
 |N_Q(x)\cap A_i|-\Delta(Q\setminus H_A)
 &\le |N_{H_A}(x)\cap A_i|\\
 &\le |N_{Q^+}(x)\cap A_i|+
                      |N_{H_A\setminus Q^+}(x)\cap A_i|.
 \end{aligned}} Replacing the two raw densities by \(q_A\) costs less than \(10^{-480}N\), since their respective differences are at most \(2a_A+3/N\) and \(2\cdot10^{-439}+3/N\) in the relevant directions, and the row has its actual endpoint bound. Hence A3's total new error is less than \(2\cdot10^{-478}N\), far below \(\Gamma p_-\lambda_- N/100=4.48\cdot10^{-472}N\). The true bounded parity/C changes preserve the forecast as in the original chain. The column tests A4 remain genuinely separate, with the earlier smaller positive bank \(5\cdot10^{-656}N\) for \(J_1\) and \(\Gamma\sigma_{0,-}\lambda_-\delta_-^2N/100\) for \(J_0,J_2\); retain unrestricted \(J_1\) at eventual mates and the exact \(J_0\) own-index zeros. A3 is not used to finance them.

\subsubsection*{3. Finite A–F check}

Use \hyperref[src:Path-3080-AF]{Path-3080-AF}, substituting §§1--2 above for its relative entrance. \hyperref[src:Parity-scale]{Parity-scale} uses the actual immutable witness and \(a_A<2.8\cdot10^{-170}\), not the old absolute A1 smallness. Every other (DE) condition and the real clipping \(c=\xi_{\rm path}=10^{-1350}\) remain required. Keep the separate independent and conditional trim deviations \(10^{-1155}N\), and keep the C and D/E estimates of that note exactly as written.

Only for the independent A comparisons, one can even use the true floor \(b_A=10^{-500}\) and the original \(N^{.7}\) cap on deterministic mask edits in place of the stronger \(N^{.62}\) cap: the retained A2 requests have at most eight \textbf{free} and eight \textbf{forbidden} labels, not sixteen free labels. Their least positive reference is at least \((\sigma_{1,-}/2)(\delta_-/2)^8(.9)^8N>10^{-461}N\). A1 has positive scale at least \(p_-^4 N/3\), the two marked scales are larger than \(10^{-500}N\), and A5 is the discrete proposal cap, not a forecast. Exact inconsistent paired forecasts are still exceptions, not positive predictions. Thus \(8100(N^{.7}+1)\ll\Gamma b_A N/100\) since \(.3(3080)=924>843+\log_{10}(810000)\). Do not substitute this A-only floor for C's narrower \(10^{-665}\) or D/E's own indexed forecasts; their separate hypotheses stay as before. The order and real edge/slot budget are unchanged. G can use \hyperref[src:Network-absorber-G]{Network-absorber-G} on the same F stock.

\subsubsection*{4. The height-fifteen alternative}

At height fifteen the older unweighted A3 proof still suffices. Use \(a_A=10^{-529}\), \(Q_{\rm def}=U^{-2.125}\), and one-hole coefficient \(U^{-2.120}\), leaving the pair/additive and original exceptional terms unchanged. With \(Q^+\setminus Q\) of degree at most \(2\cdot10^{-476}N\) and actual unfiltered one-sided loss at most \(10^{-535}N\), the unfiltered one-hole test gives \FitDisplay{\Delta(H_A\triangle Q)/N
 \le U^{-2.120}+U^{-3.065}+2U^{-3.085}
                   +2\cdot10^{-476}+10^{-535}
 <U^{-2.119}<10^{-474}.} The leading masked inequality and actual conditional trim of WME remain valid with that coefficient. This is a numerical overlay, not a replacement of the witnessed masked losses or J50's verified whole-chain selection. \(\square\)
\subsection{Charge by the Pairs Inside a Marked Assignment}\label{src:Marked-pairs}
\noindent\emph{Archival source: }\nolinkurl{proof/Marked-pairs.md}\par\smallskip\noindent\emph{Charge by the pairs inside a marked assignment}\par\smallskip
An ordinary-matching refinement of \hyperref[src:Normalized-stops]{Normalized-stops} (NS) §3 and \hyperref[src:Sequential-backup]{Sequential-backup} (SB), not a new exposure theorem. Use the same fractional assignments, degree bounds, initial tests, separate conditional proposal lists and pre-repair vacancy tests, with \FitDisplay{U\ge10^{390},\quad X\le U^{.2},\quad K=\lceil100U^{10}\rceil,
 \quad B=2K+2\le U^{10.01},\quad
 N\ge U^{105},\quad \xi\le U^{-40},\quad T=\xi N/\log N .} Require the one-position upper bound \(2UX^3/N\) at an ordinary designated position, the \hyperref[src:Tree-messages]{Tree-messages} (TM) all-order upper bound, and the sequential continuation-one tests to precision at least \(1/100\) for backup. Use the same tag bounds: normal and transition factors \(\le X\), auxiliary tags \(\le U\). These hypotheses must be established separately. In the terminal applications replace ordinary \(\nu\) by \(U^{-8.65}\) and the post-insertion cap \(2U^{-6}\) by \(2U^{-5.3}\). This proof does not apply to the later terminal matchings.

\subsubsection*{1. Pairs of a marked assignment}

We refine (PM1) of \hyperref[src:Pair-moments]{Pair-moments} (PM). At an entered round a mark bit \(f\) has probability \(p_f=\lambda w_f\) on its current assignment. Extra-removal coins are included as singleton bits. Use the \textbf{incidence} definition of heavy in \hyperref[src:Pair-types]{Pair-types} (PT), not a global classification of pairs. For any nonnegative \(z_x\) fixed on entry, \(Z=\sum z_x\), \FitDisplay{\sum_f p_f\left(2\sum_{x\in f}z_x\right)^2
 \ \le\ 48\lambda Z\max_x z_x+4\lambda \bar b_{\rm L} Z^2.\quad\text{(M)}} Indeed the diagonal costs at most \(16\lambda\sum z_x^2\). For each \(f\) its heavy pairs have degree at most two on its tokens, so the sum of \(z_xz_y\) on the \textbf{ordered} heavy pairs is at most \(2\sum_{x\in f}z_x^2\) by averaging squares. The total cost here is at most \(32\lambda\sum z_x^2\), since a token has incident bit probability sum \(\le4\lambda\). The ordered light contributions cost at most \(4\lambda\bar b_{\rm L}Z^2\) by the \textbf{light} pair bound. This is why no all-pair bound is needed for the second term, even on very high-order lists. This improvement is used only on the variance, not in bounding the drift of the normalized codegrees.

\subsubsection*{2. Hierarchy and credits}

Keep the first-failure convention, two exposures and unit observables of \hyperref[src:Degree-credit]{Degree-credit} (DC), PM and \hyperref[src:Split-rates]{Split-rates} (SR). Use the following \textbf{ordinary} rates and bounds: \FitDisplay{\nu=U^{-8.65},\quad\lambda=U^{-19},\quad\beta=U^{-8.8},
 \quad s=1-\lambda(1+\beta),\quad J=\lceil8.9\log U/\lambda\rceil .} Thus \(J\lambda<U^{.02},\ s^{-B}\le2,\ s^J\le U^{-8.9}\), \(s^{-J}\le U^{8.95}\) using \(-\log s\le (1-s)/s\). Set \FitDisplay{\begin{aligned}
 \alpha_l&=.19\min(l-2,4)+.30\max(l-6,0),\\
 b_l&=\begin{cases}
 U^{-38.3}/\log N & \text{all pairs},\\
 U^{-48} N^{-\alpha_l}/\log N& \text{light pairs and ordinary }l\ge3,\\
 U^5 N^{-1-\alpha_l}& \text{restricted lists, }l\ge2 .
 \end{cases}
\end{aligned}} These bound \(s^{(l-1)j}W_L(j)\). On entry, actual pairs and light pair portions are bounded by \(\bar b=U^{-29.3}/\log N,\ \bar b_{\rm L}=U^{-39}/\log N\). All initial values are below a quarter of the corresponding bounds. For normalized pairs use NS §3: \((U^{54}+8UX^3T)/N\), with light part at most \(U^{54}/N\); here \(8UX^3\xi\le8U^{-38.4}\). For higher orders keep PT §2's label counts, local notation \(d=t-r\), and \(\log N\le N^{.001}\).

\begin{itemize}
\tightlist
\item
  For ordinary lists, \(l\le2d+2,\ t\le 2d\). At \(d=1\), orders 3 and 4 have respective ratios at most \(U^{78}(\log N)N^{-.81}\) and \(2^8U^{56}(\log N)N^{-.62}\) by PM's fixed-attachment argument. At \(d=2\), \(d-\alpha_l\ge1.24\), so compare \(U^{108}\log N\) with \(N^{1.24}\). At \(d\ge3\), \(d-\alpha_l\ge.4d+.44\), so use \(U^{48+30d}(\log N)N^{-.4d-.44}<1/4\). All these include the choices of prescribed labels.
\item
  The restricted family fixes the atom and endpoint position. At \(l=2\) use the stated point estimate. For \(l\ge3\), \(t\ge2\). At \(t=2\), \(l\le6\), so SB's restricted ratio is at most \(2^{12}K U^8N^{-.24}<1/4\). At \(t\ge3\), \(t-1-\alpha_l\ge.4t-.56\ge .21t\), so \(U^{15t}N^{-.21t}<1/4\).
\end{itemize}

For an extended list use the next-bound ratio \(N^{-a}\) with \(a=.19\) up to \(l=5\) and \(a=.30\) for \(l\ge6\). Use PM §2's auxiliary quantities and concatenated increments, including the first failed round. The largest normalized jump is at most \(2BU^{8.95}N^{-a}\). By (M), the cumulative variance proxy is at most \FitDisplay{(J\lambda)\left[48BU^{8.95}N^{-a}+4B^2\bar b_{\rm L}\right].} Indeed \(Z\le B\) and each normalized extended coefficient is at most \(s^{-j}N^{-a}\). The drift bound \(2B^2(J\lambda)\bar b<1/8\) is still valid. At \(1/4\) the Bernstein exponent exceeds \FitDisplay{\min\{N^a U^{-19.1},\,U^{18.8}\log N\}.} This pays \(1000\log N\) at the low orders and \((10B+40)\log N\) at the higher ones: \(105\cdot.189-19.1>.7\) and \(105\cdot.299-19.1>12\). For unit credits the original heavy/light variance estimate of PM, \FitDisplay{(J\lambda)(256\bar b+64 B^2\bar b_{\rm L})
                      < U^{-18.8}/\log N,} already suffices. With jump at most \(2B\bar b\), drift at most \(4B^2(J\lambda)\bar b<\beta/16\) and centered tolerance \(\beta/16\) the exponent exceeds \(1000\log N\). Thus the degree, observable, codegree and proposal tests all stay valid with the same failure probabilities after their polynomial or higher-order unions.

\subsubsection*{3. The location of the large coefficients}

For the one-token potentials and products of at most four vacancies, the total absolute drift bound \FitDisplay{JN[4(3\lambda\beta+8B\lambda^2)+11(\lambda\bar b+16\lambda^2)]
                                                          <\nu N/10} still holds by SR and SB §4. The total exposed bit-probability sum in either stage of one round is at most \(16\lambda BN\). A sharper change bound than SB is useful here.

The only tests with coefficients larger than one are the missed position-weight tests on \textbf{atom tokens} of \hyperref[src:Weighted-mass]{Weighted-mass} §1. Each candidate contains exactly one such token. Changing one mark alters touched status only on its own at most \(B\) tokens and can affect acceptance elsewhere only at incident assignments that are isolated when that mark is off. Those assignments are disjoint, hence at most \(B\) in number. Thus for an atom-weighted test at most \(B+1\) atom tokens can change, at cost \(2K\) each. For all remaining tests every coefficient has modulus at most one. Each token occurs at most once in its test, including in the disjoint blocks of the four-vacancy tests, and \(2(B^2+2B)\) suffices. Singleton removal coins cost less. The same bounds hold for the active absolute support. These are pointwise changes before taking conditional expectations, hence apply in either exposure and to their Doob differences.

Consequently a jump bound \(U^{20.1}\) and variance proxy \(U^{31.3}N\) suffice. With tolerance \(U^{-28}N\) per exposure, the exponent exceeds \(U^{-88}N\ge N^{.15}\), enough for the full polynomial union. The sum of centered tolerances is at most \(2JU^{-28}N\le2U^{-8.98}N\), and the final active absolute coefficient mass is at most \(4s^JN+JU^{-28}N\le5U^{-8.9}N\). Converting remaining values to uncovered and paying the drift leaves error below \(\nu N\), including the actual missed-position and attached-atom tests.

\subsubsection*{4. Repair}

Use SB's sequential backup with saturation threshold \(U^{-5.3}N\) and resulting new-position charge at most \(2U^{-5.3}N\). Each insertion costs at most \(XU^3/N\le U^{3.2}/N\) per label before normalization: one ideal marginal or transition at cost \(X\) and at most three tags (one backup slot and at most two physical tags). All costs, including the geometry and all earlier labels of the atom, have already been paid in the continuation-one estimate. The additional collision and cap weight is bounded by \FitDisplay{U^{3.2}[8\nu U^{5.3}+\nu+2(\nu+2U^{-5.3})]<1/4 .} This is the same actual-degree payment as SB §1, valid at every successful prefix. The resulting point bound remains below \(2U^4/N\). Thus \hyperref[src:Proposal-survival]{Proposal-survival} yields \(\Pi=U^6\) without conditioning on final success. Post-repair per-host incidences are bounded by \((\nu+2U^{-5.3})N\); the guest and column bounds are \(\nu N\) and \(2U^{-5.3}N\). In particular all these corrections still fit \(10U^{-5}N\). Finer physical and raw requirements are to be imposed separately. \(\square\)
\subsection{From Masked Fractional Endpoint Loads to Exact Assignment}\label{src:Masked-endpoints}
\noindent\emph{Archival source: }\nolinkurl{proof/Masked-endpoints.md}\par\smallskip\noindent\emph{From masked fractional endpoint loads to exact assignment}\par\smallskip
\textbf{Scope.} This conditional completion lemma addresses the \emph{last layer} of a packing after all unplaced vertices are leaves. It does not put the preceding high-hub exposure automatically in its hypotheses. In particular, an unlabelled orientation cut alone is not the masked fractional solution required here.

\subsubsection*{1. Conditions and conclusion}

Fix \(C\ge1\), \(0<\delta<1\). There is a sufficiently small \(c=c(C,\delta)>0\) with the following property for all sufficiently large \(N\).

Let \(R\) be a simple graph on \(N\) hosts, and let \(i\) range over at most \(2N\) guests. At host \(y\) there are \(w_{yi}\) remaining leaf requests of guest \(i\); write \(D_y=\sum_i w_{yi}\). A request of \(i\) may use only a tip outside the occupied set \(C_i\) of that guest. Assume \FitDisplay{0\le w_{yi}\le cN/\log N,\quad
 \sum_y w_{yi}\le N,\quad
 \sum_y D_y=e(R).} Here weights are integers. Suppose we have a fractional solution \(p_{yix}\), giving the probabilities for \emph{each unit request} of type \((y,i)\), as follows. Set \(p_{yix}=0\) unless \(w_{yi}>0,\ yx\in R,\ x\notin C_i\), and put \(r_{yx}=\sum_i w_{yi}p_{yix}\). Require \FitDisplay{\begin{aligned}
 \sum_x p_{yix}&=1 &&(w_{yi}>0),\\
 r_{yx}+r_{xy}&=1 &&(yx\in R),\\
 \sum_y w_{yi}p_{yix}&\le 1-\delta &&(i,x),\\
 p_{yix}&\le C r_{yx}/N &&(y,i,x).
 \end{aligned}\quad\text{(1)}} Finally require the following exchange margin for every \(w_{yi}>0\) and every \(r_{yx}>0\): \FitDisplay{\sum_{j:x\notin C_j} w_{yj}\!
       \sum_{z:z\notin C_i} p_{yjz}\ \ge\ \delta N.\quad\text{(2)}} This includes cases \(x\in C_i\). It asks for a linear supply of potential partners \(j\) for whom \(x\) is legal and whose putative tip \(z\) would be legal for \(i\).

\textbf{Conclusion.} One can assign each remaining request \((y,i)\) to an edge \(yx\) with \(x\notin C_i\), using all edges of \(R\) once and never repeating a tip within any guest. In particular the prescribed anchors of these requests need not be the same.

We prove an elementary rounding tool in §2, then combine it with reserved empty guest-tip slots. The repair must keep \emph{weighted} obstruction small: a small number of occupied slots at a tip could otherwise exclude every useful guest at some anchor.

\subsubsection*{2. A weighted matching tool at logarithmic codegrees}

\textbf{Lemma.} Fix \(\alpha>0\), and fix a polynomial bound on the numbers of vertices, edges and tests in \(N\). There are \(\eta,\kappa>0\) and \(L<\infty\), depending only on these choices, such that the following holds for all large \(N\). In a 3-uniform hypergraph let \(a_e\ge0\) have all vertex sums \(\le 1+\eta\) and all pair sums \(\le\kappa/\log N\). For each of the given subsets \(T\) of edges let \(A_T=\sum_{e\in T}a_e\). There is a single matching \(M\) with \FitDisplay{|M\cap T|\ \ge\ (1-\alpha)A_T-L\log N\qquad\text{for every test}.\quad\text{(3)}}

\textbf{Proof.} We detail the concentration since an \(o(N)\) maximum multiplicity need not give a fixed power-saving codegree. Assume \(0<\alpha<1/10\) by decreasing it if necessary. Pick constants \(0<\lambda,\beta\ll\alpha\), set \(s=1-\lambda(1+\beta)\), and take a fixed number \(J\) of rounds such that \FitDisplay{\frac{(1-12\lambda)(1-s^J)}{1+\beta}>1-\alpha/3 .} We keep active vertices and their induced edges, initially all. In round \(l=0,\ldots,J-1\), active weights are \(a^{(l)}_e=s^{-2l}a_e\). We will keep vertex sums at most \(1+\beta\) by choosing a suitable outcome each round. Pair sums are bounded by \(b=s^{-2J}\kappa/\log N\).

Mark active edges independently with probabilities \(\lambda a^{(l)}_e\), and keep for the matching the marked edges meeting no other marked edge. Remove all vertices on marked edges, even the colliding ones. Also remove vertices using independent additional coins so that each active vertex survives with probability exactly \(s\): this is possible by the union bound on its incident marks. For any two or three specified distinct vertices their joint survival probability is \(s^k(1+O(b))\), \(k\) their count. Indeed, compared to multiplying individual survival probabilities, a shared incident edge no longer contributes repeated factors \(1-\lambda a^{(l)}_e\). The total multiplicity correction to their logarithms is \(O(b)\) by the pair-sum bound. Additional coins are independent and cause no such correction.

Here and below all estimates are conditional on the preceding rounds. We use the following elementary concentration inequality. If a function of independent Bernoulli variables of probabilities \(p_j\) changes by at most \(d_j\) when variable \(j\) changes, then with \(V=\sum_jp_jd_j^2,\ B=\max_jd_j\) its deviation probability at \(u>0\) is at most \FitDisplay{2\exp\{-u^2/(2(V+Bu/3))\}.} The exposure martingale has jumps bounded by \(B\) and conditional variance at step \(j\) at most \(p_jd_j^2\), giving this inequality by the exponential moment proof of Bernstein's martingale inequality. Explicitly, for a centered jump \(X\) and \(0<h<3/B\), the power series yields \(\mathbb E(e^{hX}\mid\text{past})\le\exp(h^2\mathbb E(X^2\mid\text{past})/[2(1-hB/3)])\); multiply and use \(h=u/(V+Bu/3)\), with both signs.

At a fixed vertex \(v\), test the sum of active incident weights whose \textbf{other two} vertices survive, without requiring survival of \(v\). Its mean is \(s^2(1+O(b))\) times the present sum. For a vertex \(u\ne v\) put \(f_u\) equal to its pair sum with \(v\), and \(f_v=0\). The effect of changing a coin attached to a vertex or edge is bounded by the sum of the \(f_u\) on that object. Thus \(B\le3b\) and \(V=O(\sum f_u^2)=O(b)\): each vertex is touched by coins of total probability \(O(1)\), and \(\sum f_u\le 2(1+\beta)\). Any fixed positive tolerance fails with probability at most \(2\exp(-\Omega(1/b))\). Choose \(\eta<\beta/4\) and per-round tolerance sufficiently small in terms of \(\beta,J,s\) so that even after rescaling by \(s^{-2}\) and summing errors over all rounds the vertex bound holds. For \(\kappa\) sufficiently small a polynomial union bound succeeds.

For a test \(T\), put \(A_l=\sum_{e\in T,\text{active}}a^{(l)}_e\) and \(B_T=A_T+K_0\log N\) for a sufficiently large fixed \(K_0\). Always \(A_l\le s^{-2J}A_T\). The mean next active test weight is \(s(1+O(b))A_l\). For concentration use \(f_u\) now the incident active test weight. Here \(\sum f_u=3A_l,\ \max f_u\le1+\beta\), so \(B=O(1)\) and \(V=O(A_l)\), allowing the fixed scaling. For any fixed \(\nu>0\) we thus have \FitDisplay{A_{l+1}\ge sA_l-\nu B_T} except with probability \(\exp(-\Omega_\nu(B_T))\), since \(b=o(1)\).

Count also the test edges actually kept in this round. First expose only marks of test edges. The number of them isolated among test marks has expectation at least \(\lambda(1-6\lambda)A_l\) by a union bound over the three ends. Changing one mark affects at most four such edges, because the isolated edges are a matching. Here \(V=O(A_l)\). Conditional on the resulting isolated matching \(M_0\), expose the other edge marks. At least a \(1-6\lambda\) fraction of \(M_0\) survives in expectation, and one outside mark affects at most three of its edges. For this exposure \(V=O(|M_0|)\) by summing mark probabilities over incident vertices of \(M_0\). The first concentration bound also gives \(|M_0|=O(B_T)\) with the required probability. Thus, by applying the deviation bounds at sufficiently small multiples of \(\nu B_T\), at least \FitDisplay{\lambda(1-12\lambda)A_l-\nu B_T} test edges are kept, with failure probability \(\exp(-\Omega_\nu(B_T))\). Vertex deletion coins do not discard already kept edges.

Take \(\nu\) so small that all \(J\) rounds' accumulated absolute error, including that propagated via the recurrence for \(A_l\), is at most \(\alpha B_T/3\). Then choose \(K_0\) sufficiently large and \(\kappa\) sufficiently small for the simultaneous estimates at each step. Summing the matching bound over the rounds, whose matchings are vertex-disjoint, gives (3) with a fixed \(L\) (for example \(K_0\)). This proves the lemma.

\subsubsection*{3. Rounding directions and reserving slots}

In the remainder, constants are chosen as follows. First fix \(C,\delta\), then a reservation probability \(0<\gamma<\delta/10\) and a witness constant \(a=\gamma^2\delta/100\). Take \(0<\varepsilon\ll a^2\), for example \(\varepsilon<a^2/10^5\). Use §2 with \(\alpha<\varepsilon/100\) and a polynomial bound \(N^{10}\). Take a tolerance \(0<\xi\ll\min(\varepsilon,\eta,\delta)\), then choose the \(c\) of §1 sufficiently small for all further inequalities, in particular \(Lc<\varepsilon/100\) and \(2Cc<\kappa\). All choices precede \(N\).

Orient each edge according to a dependent rounding of \(r_{yx}\), preserving the integral outdegrees \(D_y\). To see how, take the subgraph of strictly fractional edges. A nonisolated vertex has degree at least two there by integrality. On a cycle, vary probabilities by the same increment in the cyclic direction and its negative in the reverse direction, moving randomly to the two endpoints of the feasible interval with probabilities preserving expectations. This makes at least one more edge integral. After finitely many steps every orientation is fixed.

At any one vertex the final outgoing indicators satisfy the usual Chernoff bounds for weighted sums, as do the incoming indicators. Indeed the expectation of every product of selected incident indicators is at most the product of their original means: at a cycle step at most two included terms change, in opposite directions, giving concavity. The same holds for complemented indicators. For weights in \([0,B]\), expand \(\prod (1+(\exp(h w_j)-1)I_j)\) for \(h>0\) to obtain the independent upper-tail exponential bound. For \(h<0\) factor out \(\prod\exp(h w_j)\) and apply the same expansion to the complements. In particular a weighted sum of mean \(\mu\) has deviation probability at threshold \(u\) at most \(2\exp(-u^2/(2B(\mu+u)))\), by the standard chord bound and the exponential moment method.

For the resulting out-neighborhood \(O_y\) replace \(p_{yix}\) by \FitDisplay{P_{yix}=\mathbf1_{\{x\in O_y\}}p_{yix}/r_{yx}} with zero at \(r_{yx}=0\). Thus each outgoing edge has total \(P\)-weight 1 over all requests at \(y\), and each atomic probability is at most \(C/N\). With positive probability all request sums are \(1\pm\xi\), all guest-tip slot sums are at most \(1-\delta/2\), and all exchange sums (2) computed with \(P\) are at least \(\delta N/2\). Indeed each is an incident-edge test at a single vertex. The maximum summand is respectively \(C/N,\ Cc/\log N,\ 1\); the last bound follows from the unit outgoing-edge total. The means are the values in (1)--(2), and the stated concentration beats the polynomial union bound.

For each \textbf{allowed} guest-tip slot \((i,z)\), independently reserve it with probability \(\gamma\). Temporarily forbid reserved slots. Make three vertex classes: individual requests, outgoing physical edges \(y\to z\), and nonreserved allowed guest-tip slots \((j,z)\). The assignment of an individual request of type \((y,j)\) to \(y\to z\) and slot \((j,z)\) is a 3-edge of weight \FitDisplay{A_e=P_{yjz}/(1-\gamma),} when \(P_{yjz}>0\) and the slot has survived. With positive probability the following properties hold simultaneously.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  All request and physical-edge vertex sums are \(1\pm 3\xi\). The slot sums are automatically at most \((1-\delta/2)/(1-\gamma)<1\).
\item
  For each triple \((y,i,x)\) of (2) with \(x\in O_y\), the weight of \textbf{witness assignments} \((y,j)\to z\), with \(j\ne i,\ z\ne x\) and both \((i,z),(j,x)\) reserved, is at least \(10aN\).
\end{enumerate}

For the first claim the independent sums have maximum summand at most \(2C/N\) for a request and \(2Cc/\log N\) for a physical edge after grouping by guest, so Chernoff suffices. For the second, first remove \(j=i\) and \(z=x\) from the exchange sum; the loss is at most \((1+\xi)cN/\log N+1\). The three slot bits in a witness test are now distinct. Its expectation is at least \(\gamma^2\delta N/3\). For concentration, changing one \((i,z)\) bit costs at most 2, by the physical-edge total; changing one \((j,x)\) bit costs at most \(3w_{yj}\); changing one assignment-slot bit costs at most \(2w_{yj} P_{yjz}\). The sum of squared effects is \(O(N+cN^2/\log N)\), since \(\sum_jw_{yj}\le N\) and \(\max_jw_{yj}\le cN/\log N\). Bounded differences now work simultaneously for all triples by making \(c\) sufficiently small.

Fix these outcomes. All pair sums of the 3-uniform system are at most \(2C\max(1,\max w_{yi})/N\le\kappa/\log N\) for large \(N\). Therefore §2 applies.

\subsubsection*{4. Tests controlling the leftovers}

Apply (3) to the following polynomially many tests.

\begin{itemize}
\tightlist
\item
  All the assignment edges incident with the requests of a guest \(i\).
\item
  All those incident with outgoing physical edges at a host \(y\), or with incoming physical edges at a tip \(x\), tested separately.
\item
  Each witness test of §3.
\item
  For every pair \(y,x\), set \FitDisplay{q_{yu}=\sum_j w_{yj}w_{uj}.} At every distinct positive threshold \(t\) among these values, test all assignments to physical edges \(u\to x\) with \(q_{yu}\ge t\).
\end{itemize}

A test supported on \(b\) request vertices, or on \(b\) physical-edge vertices, and containing all assignments at them, has initial weight at least \((1-3\xi)b\). Thus the number of its unmatched vertices is at most \((\varepsilon/10)b+L\log N\). The number of matched witnesses for every triple is at least \(aN\) for large \(N\). The matching never uses a reserved slot.

In particular every guest has at most \(\varepsilon N\) unmatched requests; every host has at most \(\varepsilon N\) unmatched outgoing edges and at most \(\varepsilon N\) unmatched incoming edges. Write \(B_x\) for the tails of those unmatched edges entering \(x\). Crucially, we also have \FitDisplay{\sum_{u\in B_x}q_{yu}\le\varepsilon N^2\qquad(y,x).\quad\text{(4)}} Indeed integrate the last family of threshold tests over \(t>0\), using the step function with those finitely many thresholds. The right side obtained is at most \FitDisplay{(\varepsilon/10)\sum_u q_{yu}+L\log N\max_u q_{yu}
 \le(\varepsilon/10+Lc)N^2,} since \(\sum_u w_{uj}\le N\), \(\sum_j w_{yj}\le N\) and \(\max_{u,j}w_{uj}\le cN/\log N\).

\subsubsection*{5. Exact repair by a single switch at each missing edge}

At a tail \(u\), the number of unused outgoing edges equals the number of unmatched requests there, because its outdegree \(D_u\) is exact. Pair them arbitrarily, fixing an order for all resulting tasks \((u,i,x)\): an unused edge \(u\to x\) and an unmatched request of type \((u,i)\). For each task use a still untouched matched witness \((u,j)\to z\) for which the two reserved slots \((i,z),(j,x)\) remain empty. Replace that assignment by \FitDisplay{(u,i)\to z,\qquad (u,j)\to x .} This fills the requested physical edge, retains the other, and uses only legal guest-tip pairs. The old matched slot is abandoned. No newly made assignment is used again as a witness.

It remains to prove that enough such switches exist simultaneously. During the process let \(F(i,x)\) indicate that the reserved slot at \((i,x)\) has already been used by a switch, and define \FitDisplay{R_i=\sum_z F(i,z),\qquad H_{yx}=\sum_j w_{yj} F(j,x).} Temporarily stop if any \(R_i\) or \(H_{yx}\) exceeds \(aN/5\). Before a stop, each task has at least \(aN/2\) usable witnesses. Indeed at most \(\varepsilon N\) have been touched at that tail, at most \(R_i\) more are lost via their distinct original physical targets \(z\), and at most \(H_{ux}\) via the occupied slots at \(x\), because there are at most \(w_{uj}\) witnesses of any one guest \(j\) at \(u\).

Choose a usable witness uniformly each time; give all increments after stopping value zero. For \(R_i\) at most \(\varepsilon N\) uses are forced by its own tasks. For a task at \(u\), the probability that \(i\) is the chosen partner is at most \(2w_{ui}/(aN)\). Each \(u\) has at most \(\varepsilon N\) tasks. Summing conditional expectations, the total for \(R_i\) is at most \FitDisplay{\varepsilon N+(2\varepsilon/a)\sum_u w_{ui}
 \le(\varepsilon+2\varepsilon/a)N .}

For \(H_{yx}\) count the effects of the two new slots separately. An own-request guest \(i\) uses a replacement tip \(z=x\) with probability at most \(2/(aN)\), since the original witnesses have distinct targets at that tail. Each such guest has at most \(\varepsilon N\) tasks, so these effects have total conditional expectation at most \(2\varepsilon N/a\). Partner contributions arise only at tasks whose original missing target is \(x\); there is one such task for each \(u\in B_x\). At that task its conditional expected weight is at most \FitDisplay{\sum_j\frac{2w_{uj}w_{yj}}{aN}=\frac{2q_{yu}}{aN}.} Consequently the total for \(H_{yx}\) is at most \(4\varepsilon N/a\) by (4).

The increments for either count are nonnegative and at most \(B=\max(1,cN/\log N)\), since a witness has \(i\ne j\) and \(z\ne x\) relative to the task. The conditional moment bound \FitDisplay{\mathbb E[\exp(Z/B)\mid\text{past}]
 \le\exp((e-1)\mathbb E[Z\mid\text{past}]/B)} follows by convexity. Multiplication over the stopped sequence and the preceding deterministic bounds on the sums of conditional means show that any one final count exceeds \(aN/5\) with probability at most \(\exp(-aN/(10B))\). For sufficiently small \(c\) this beats the union over all \(R_i,H_{yx}\). As the stopped counts are monotone, with positive probability no stop occurs. The switches therefore complete every request at every anchor with each guest-tip slot used at most once. \(\square\)

\textbf{Remaining interface.} For a packing application, one needs a fractional assignment genuinely satisfying (1) and the exchange test (2) after the earlier embeddings. In particular each active anchor must have a linear number of tasks, and only a bounded share of a given physical-edge probability can belong to any one unit. The deterministic switch does not require every guest to have the same anchor or mask, but it does not repair a global deficit of admissible mass, a failed slot-capacity cut, or an unfinished component with two or more still-unplaced vertices.
\subsection{Mask the One-hole Lists Before the Ordinary Matching}\label{src:Masked-relative-paired-entry}
\noindent\emph{Archival source: }\nolinkurl{proof/Masked-relative-paired-entry.md}\par\smallskip\noindent\emph{Mask the one-hole lists before the ordinary matching}\par\smallskip
Use the relative paired entrance of \hyperref[src:Relative-paired-entry]{Relative-paired-entry} (RPE) and the same thicker paired stock and tests. This is a replacement for its upper normal-hole comparison and the absolute degree comparison in A3, not a proof of the actual relative pressure, supply, removal or marked estimates. Use \(U=10^{224}\), \(N\ge U^{16}\), \(\Gamma=10^{-343}\), the same \(p_-=1.12\cdot10^{-84}\le p\le
2.112\cdot10^{-83}\), \(\delta_-=.5\cdot10^{-40}\), and \(\lambda_-=4\cdot10^{-43}\). Here either \(a_A=3\cdot10^{-576}\) or \(a_A=10^{-556}\) is permitted. In both cases \(\beta^4\delta_-/10^9=4.917248\cdot10^{-555}>a_A\) with \(\beta=p_-\delta_-/100\). The exact partial packing and paths, parity input, delayed restrictions, projection conventions and every other terminal requirement stay in force.

\subsubsection*{1. The actual mixed test and its prelisted lists}

Fix an unpaired A1/B.v test or one of the two fixed reference orientations of a paired C test. If \(k\) distinct physical requirements and \(s\le4-k\) free-row factors are specified, write \(u(T)=\prod_i u_i\) over its distinct rows. In a \(J_0\) row, a requirement that both sides of an index be raw free uses one indicator and one probability factor, not two. Use all the old fixed-name and index exclusions, same-key zero conventions and mixed \(J\cup K\) lists. In particular different unpaired candidates on opposite reference halves can be treated in those two halves. None of these are tests at a fictitious singleton mate. Let \(M=N\) or \(n\) be the baseline order of the test.

Let \(Q\) be the original independent raw path graph, of density \(p-2a_A\), and \(Q^+\supseteq Q\) the chosen coupled upper raw graph of density at most \(p+10^{-500}\), with the same raw physical and slot independence needed in RPE. Prelist, before the ordinary proposal bits, the following for each chosen physical factor \(j\) of the test:

\begin{itemize}
\tightlist
\item
  the \textbf{one-hole list} of its real physical tokens whose candidate satisfies every other physical requirement in \(Q^+\) and \textbf{all the original raw free-row requirements};
\item
  for each pair of chosen factors, the \textbf{two-hole list} of their real tokens at each possible candidate; here omit the other physical and all the raw mask filters.
\end{itemize}

Every token occurs at most once in each list coordinate, because the candidate (or the prescribed side at its index) determines a unique unordered pair with the fixed name. The two coordinates at a candidate are distinct. These lists may already depend on the raw masks and raw graphs. The matched holes need not be independent of either. Additional unfiltered one-hole lists at each fixed host are used for A3.

For the masked one-hole list require the genuine support bound \FitDisplay{m'\le2(2p)^{k-1}u(T)N.\quad\text{(1)}} It is the direct independent \textbf{raw} support test: the expectation is \(M(p_+')^{k-1}\prod_i(u_i+a_A)\) by the same paired/raw-address accounting as RPE §1. Halve unpaired candidates by their fixed reference halves when necessary for independence, with the singleton separate. The slack in (1) beats the independent raw fluctuations; the smallest positive prediction has at most three raw factors and already has order \(\gg N/10^{260}\). This also applies to \(k=1\), where there are no other physical factors. The ordinary chronological forecasts and vacancy estimates are taken only \emph{after} this prelisting.

\subsubsection*{2. Actual holes and real raw removal}

Use the variant of \hyperref[src:Pair-vacancies]{Pair-vacancies} with uniform degree deficit \(Q_{\rm def}=U^{-2.15}\) and the genuine exceptional/polynomial conventions of \hyperref[src:Moving-ceiling]{Moving-ceiling} §5. Thus the one-hole list payment is \FitDisplay{U^{-2.14}m'+U^{-3.065}N,} and the two-hole payment is \(U^{-3.065}N\), under the separate deficit/omission bound \(2U^{-3.085}N\) on each relevant list. In particular this is an actual matching conclusion with both chronological tests, not an assertion about a product of final vacancies. Require that outside an exceptional graph of maximum degree \(U^{-3.085}N\), every edge of \(H_A\setminus Q^+\) is an unfilled real ordinary token. Here \(H_A\) is the actual partial packing's residual before paying the real parity leaves.

For a lower comparison require separately the actual raw edge losses: for \(k=2,3,4\), the number lost on one specified physical factor while all other required physical factors were in the original \(Q\) is at most \FitDisplay{E_k=\Gamma p_-^k\delta_-^{4-k}N/10^5.} It suffices to have \(10^{-610},10^{-655},10^{-688}\) times \(N\) in these three cases, respectively; the raw masks need not be included when proving these bounds. For \(k=1\) require the real \textbf{one-sided} loss \(\Delta(Q\setminus H_A)\le2.5\cdot10^{-578}N<E_1\). This bound on spending is separate from a symmetric difference bound. Finally, include the unfiltered degree bound \(\Delta(Q^+\setminus Q)\le2\cdot10^{-500}N\), from the same upper raw coupling. Together with the \textbf{unfiltered} one-hole tests of length at most \(N\) these imply \FitDisplay{\Delta(H_A\triangle Q)
 \le (U^{-2.14}+U^{-3.065}+U^{-3.085}
                       +2\cdot10^{-500}+2.5\cdot10^{-578})N
 < U^{-2.13}N .\quad\text{(2)}} They do not imply the much smaller old \(\Delta<4a_AN\), and that old comparison is not used.

\subsubsection*{3. Upper and lower forecasts on the actual graph}

Write \(q_A=p+(1+\delta)/n\), as in RPE, and \(F=M q_A^k u(T)\) for the actual reference prediction. Keep RPE's raw comparison on \(Q,Q^+\) with absolute errors \(E_k\). To upper-bound the graph count, use its raw \(Q^+\) count, the exceptional graph, its one-hole lists with all raw masks, and its two-hole lists. Actual trimmed masks are subsets of their raw masks, so no independence is asserted after trimming. The total leading one-hole excess is \FitDisplay{2k(2p)^{k-1}U^{-2.14}u(T)N.} Dividing by \(F\) gives at most \(192U^{-2.14}/p_-<\Gamma/10^5\), using \(M\ge N/3\) and \(q_A\ge p\). In particular the number of masks may be less than \(4-k\): the leading term is compared to the \textbf{actual} forecast rather than to the least possible forecast bank. The remaining excess is bounded by \FitDisplay{N[(k+\tbinom{k}{2})U^{-3.065}+kU^{-3.085}]
                            < E_4/20 \ \le\ E_k/20.} Indeed the prevailing first term is at most \(10^{-685.56}N\) whereas \(E_4>10^{-683.81}N\). For the lower bound start from \(Q\) and remove only candidates actually lost with all other required physical factors in \(Q\) as in §2. The older uniform within-qualified-support deletion argument now applies to the actual mask trim, with exactly the same row laws, row surplus and deterministic exclusions. Keep RPE's conditional \(d_A^*\) there; larger \(a_A\) only makes its variance exponent easier. In this comparison the \(O(a_A)\) fractional normalization error, concentrated trim loss and any constant named exclusions are charged to their original forecasts, not to an assumption of unconditional independence of the final masks.

The unconditioned raw prediction shifts by relative at most \(100(a_A/\delta_-+(10^{-500}+3/N+2a_A)/p_-)
<\Gamma/10^5\), even at \(a_A=10^{-556}\). Since \(F\ge E_k 10^5/(3\Gamma)\), there is ample room for the preceding raw error, at most \(kE_k\) raw losses, deterministic exclusions and lower trim in the original \(\Gamma/10\) forecast allowance. The \(k=0\) tests are unchanged. Pay B's same real parity edges and preserve B.v on its smaller retained relative test list, with the original \(4cN\) per host, \(8DcN+8D\) and density correction.

\subsubsection*{4. The two kinds of marked test}

In A3 for \(J_0,J_2\), the raw count at \(v\) into the actual anchor set changes by at most \(\Delta(H_A\triangle Q)\) from (2), because that set is injective within the guest. The required raw row P3 error is still \(\Gamma p_-\lambda_-N/100\). The new graph cost \(U^{-2.13}N=10^{-477.12}N\) is below this threshold (\(\Gamma p_-\lambda_-/100>10^{-472}\)), with ample room after summing the two errors and the old geometry, density and parity edits. In particular the proof does not infer the A3 bound merely from the filtered \(k=1\) tests.

The A4 comparisons are \textbf{column} anchor/free-slot counts, not physical neighbourhoods. Keep RPE §3's separate raw \(J_0,J_2\) and \(J_1\) tolerances, the latter with at most one further free slot, and all genuine separately signed and actual repair estimates. In particular retain unmarked \(J_1\) two-free A2 on all distinct labels and marked one-free A4 even on labels that will be mates. The paired within-index zeros in \(J_0\) are still exact. The same independent uniform conditional thinning controls their losses: \(a_A/\delta_-\) is tiny against every relative tolerance even under the larger allowed surplus, and the signed estimate on \(J_1\) must be supplied by the actual construction. No spare A3 graph margin is lent to a small \(J_1\) marked support.

This yields just the original relative A/B/C entrance and its actual marked inputs under the stated new lists and degree hypotheses. It pays no terminal path, modifies no quota, and assumes all the remaining geometry and completion conditions. \(\square\)
\subsection{Charge Actual Atom Mass at Paired Exits}\label{src:Mass-exits}
\noindent\emph{Archival source: }\nolinkurl{proof/Mass-exits.md}\par\smallskip\noindent\emph{Charge actual atom mass at paired exits}\par\smallskip
This supplements \hyperref[src:Paired-exits]{Paired-exits}, \hyperref[src:Effective-mass]{Effective-mass} and \hyperref[src:Short-projection]{Short-projection} in the common bulk step. No matching or terminal lemma is replaced. Use \(U\ge10^{1100}\), \FitDisplay{\eta=U^{-5},\quad K=\lceil100/\eta^2\rceil,\quad \omega=U^{-26},
 \quad 73\le x\le83,\quad \xi=U^{-x},\quad T=\xi N/\log N,\quad
 N\ge U^{2x+114}.} Keep \(\zeta=10^4\eta,\ p_-\delta_-\ge U^{-30}\) in P and all of the kernel, merge and terminal accuracy hypotheses of the preceding exposure proof. One can also use \(h,X\le U^{1/8}\) instead of \(U^{.1}\) when \(h\ge100\log U,\ 100(L+1)q(\ell+1)\le U,\ 100/\kappa^3\le U\) and the branch comparisons are checked separately, as in \hyperref[src:Balanced-stock]{Balanced-stock}. A matching at the same \(\xi\) must still be supplied. The conclusion here is \(N\ge U^{260}\) at \(x=73\) for \textbf{exposure only}.

\subsubsection*{1. Effective mass at every threshold}

Before any cropping in either experiment, attach to the vertex \(v\) of a batched guest the fixed mass \FitDisplay{B(v)=\sum_{z\sim v}\min\{K,|C(v,z)|\},} where \(C(v,z)\) is the component towards \(z\) after deleting \(v\). Thus \(\deg(v)\le B(v)\le K\deg(v)\). Write \(e=\eta/1000\). For every \(a\ge e^2T\), the induced list \(H(a)=\{v:B(v)>a\}\) has \(\sum_{H(a)}B(v)\le2N\). In fact \(|H(a)|\le KN/a\) by the degree sum. In the subtree spanning \(H(a)\), suppress the degree-two unmarked positions; at most \(4|H(a)|\) directions of marked vertices lie along the subtree, costing at most \(4K|H(a)|\). All the off-subtree components at marked vertices are disjoint and together cost at most \(N\). The same bound holds for a singleton or an empty set. Here \(e^2T>4K^2\), so the inside cost is at most \(N\).

In Paired-exits use \textbf{\(B\) in all three thresholds}: initial hubs \(B(v)>T\); low positions \(B(v)\le eT\); and further hubs \(B(v)>e^2T\) in the swallowed positions other than the two boundaries. Keep the parity parents, branching closure, direction of each omitted interval and extra new meeting at the first omitted vertex. At most \(q_0=3N/T\) initial marks and \(2q_0\) segments occur, since \(T\le N/2\) and there are at most two parity parents (in fact \(T\ll N\)). In a swallowed sequence before a first low pair, there are at most twice as many positions as non-lows plus one. The interiors on the different sides and segments do not overlap after keeping each position just once. Hence the total old skeleton is at most \FitDisplay{|\mathcal B|\le 4N/(eT)+15q_0\le 6N/(eT).} If two ends swallow the entire interval, count only the two disjoint portions up to their boundary lows; when there is no low pair, apply the same count once to the full interval. Multiplicity and eligibility use \FitDisplay{D=\left\lceil\frac{4K e^{-2}\log N}{\xi}\right\rceil,\qquad
 U^{x+20}\le D\le U^{x+20.1}N^{.0001}.} The charge of non-boundary nonhub positions of \(\mathcal B\) is at most \(e^2T|\mathcal B|\le6eN\); at most \(4q_0\) boundary positions of mass at most \(eT\) cost at most \(12eN\). The at most \(2q_0\) designated meetings each have \(B\le eT\), hence sum at most \(6eN\). Both class totals are below \(\eta N\). No interior degree-two vertex on a bare 17-path is made a hub, since its \(B(v)\le2K<e^2T\).

Every hub has degree above \(e^2T/K\). Its hull neighbors all lie in \(\mathcal B\); the outside neighbors of different hubs head disjoint pendant branches as before. The free-pin count is at least \FitDisplay{w_h\ge e^2T/K-|\mathcal B|-2\ge2N/D .} Indeed \(|\mathcal B|\le eD,\ 60KD+2<2N/D\le e^2T/(2K)\) at the displayed order. The same inequalities give \(|\mathcal B|\le N/(10K)\), so the number of size/crossing marks, high-degree spine promotions and special-position estimates of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} are unchanged. They use the ordinary degree for the \textbf{later spine promotions}, not \(B\). The total old, exceptional and parity losses in the S and P supply arguments continue to hold. For the exceptional union of hub labels in \hyperref[src:Clipped-pilot]{Clipped-pilot} §4 use \(|\mathcal B|\le eD\) and \(100e/\kappa^3\le1\). In particular no deterministic co-occurrence or placement capacity has increased when using the smaller \(D\).

\subsubsection*{2. Basic mass and entered-round averaging}

An atom incident at an anchor \(v\) through \(z\) is contained in \(C(v,z)\) and has at most \(K\) new positions. Its ordinary role mass \(\sum(1+d)\), counting ordinary incidences \(d\), is at most three times its order, including its at most two external attachment incidences. Distinct atoms at \(v\) use distinct first neighbors. Accordingly the \textbf{actual} incident ordinary role mass at a nonhub is at most \(3B(v)\le3T\). This applies independently to primary and secondary roles, and to a free-pin anchor, which is not a hub. The primary edge count, original degree and link-degree-plus-occurrence charges are also bounded by \(2T\). Charge exceptional old and meeting locations by \(B(v)\) itself instead of \(K\deg(v)\), exactly as in Effective-mass. Their realized per-host estimates use the same predetermined weights and unchanged per-guest total.

Thus in the two single-guest and fixed-host cases of the averaging lemma of Atom-random-cutoff replace \(10KT\) by \(10T\) on each \textbf{basic} mass. Its degree and mask coefficients, per-guest and all-guest totals, conditional compensators, and rearrangement of the weighted pin permutation do not change. In tests grouping at linked predecessors to depth one or two we do \textbf{not} assert a \(T\) bound on the regrouped mass. Those still use the scaled all-guest estimate or the adaptive-set exponential moment with masses bounded by \(10N\) and summed structural weights, as in \hyperref[src:Separate-shadow]{Separate-shadow}. For the scaled test the maximum scaled mass is 10 and the total squared-jump proxy is \(O(U^{16}N)\), which is also bounded by its new allowance \(10^4U^{16}TN\) since \(T>1\). Use the same deterministic weights, stopping rules and first-hit increment. No placement is analyzed conditional on later survival.

The resulting basic jump is at most \(20U^6T\), variance at most \(10^4U^{16}TN\), and pin permutation squared-jump bound at most \(10^4 U^{12}TN\). The old sufficient comparison \(\xi\le \omega^2/(200KU^{20})\) and the corresponding stopped-test exponent can therefore be replaced by \FitDisplay{\xi\le\omega^2/(200U^{20}),\qquad
 \frac{\omega^2N}{10^5U^{16}T}>U^4\log N .} They follow at \(x\ge73\) since \(U\ge10^{1100}\). The independent \(\xi\le1/[200(K+1)^4U^{12}]\) also holds. No ordinary matching restriction on \(\xi\) is removed by this computation.

\subsubsection*{3. Exposure comparisons with the new cap}

Use \hyperref[src:Weighted-projection]{Weighted-projection} with all Short-projection substitutions, except use the \(D\) above and the following separation of list accuracies. The same coarse choices \(W=U^{37}D N^{.0001}\), \(\varepsilon_*=U^{-35.5}/D\), \(H=100DW\) are allowed. Indeed \FitDisplay{U^{73.4}D^2N^{.0001}/N<N^{-.0008},\qquad
            U^{147}D/N<N^{-.02}.} The first numerator uses exponent \(2x+113.6\) in \(U\) and .0003 in \(N\), and the second uses \(x+167.1\) and .0001. Also \(3U/\varepsilon_*+D+U^{120}<W/10\), since \(D\ge U^{93}\). The same sparsity comparison pays the weighted sorting caps, plus \(16DW\) changes in compensator, \(H\) total changes and the separate \(4W\) omission budgets.

The old single nonpin tolerance was only needed at two kinds of lists. Condition on each exposure's input, using the read ceilings \(12D\) and \(3U\) of Short-projection. Use the following per-layer tolerances; constant factors in a range or in a variance bound are included in \(U^{147}\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Nonpin list
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Maximum absolute group value
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Per-layer tolerance
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hyperref[src:Tree-messages]{Tree-messages} (8) & \(U^7/N\) & \(U^{-61.5}\) \\
Single variable direct-tag means for \hyperref[src:Delayed-skeleton]{Delayed-skeleton} §4 & \(U^{21}/N\) & \(U^{-51.5}\) \\
Other nonpin lists & \(U^{26}/N\) & \(U^{-26.5}\) \\
\end{longtable}

The first uses its \textbf{one} coefficient \(P_v(y\mid r)f_v(y)\le U/N\) and at most six normalized factors; the second uses just one factor and the upper coefficient sum \(U^{20}/N\); the third uses the existing group bound. Actual ranges are at most twice these absolute bounds. The exponents of \(U\) in the denominators of the read-Hoeffding exponents before constants are respectively at most \(137,145,105\) (including the tolerances squared but not \(D\)). Thus they all exceed \(N^{.02}\) by the second comparison above. The bias from raw covariance, comparison to the clipped pilot, and total grouped realized overlap drift of Short-projection are unchanged or still below \(U^{-75}\) for every nonpin list; in particular \(800(L+1)U^{26}\varepsilon_*<U^{-90}\). Fix the same simultaneous event before retaining the good lists. Since \(L+3\le U^{.11}\), the accuracies after summation are respectively \(U^{-61},U^{-51},U^{-26.3}\). All ordinary nonpin comparisons in Short-projection use just \(\omega\) after omissions; the first and second rows above supply the smaller errors needed by the messages and one-label smoothing.

For pin lists keep the existing concentration, first moments, winning-entry count and actual group bound \(U^{8.01}D/N\) of Short-projection. Its exponent \(N/(U^{70.1}D^2)>N^{.008}\) follows from the first comparison. The pin drift and pre-omission error are unchanged. No new pin factors occur in the three-row table.

Every sparse check involving \(D^2 N^{.0001}/N\) in Short-projection remains true since both its \(D^2\) numerator exponent and its order exponent decrease by 20 from the same check at fixed \(x\). This includes the old-label smoothing, relative pin-normalizer repair, total shifted-leaf comparison, and bounds for (8) and the fixed-set cap. The checks involving \(D/N\) have still more spare absolute room: \(D/N\le U^{-x-93.8}\) at equality, decreasing for larger \(N\); in particular \FitDisplay{(4W+D^2)/N<U^{-69},\quad 4W/N<U^{-129},\quad
 4W+8W/\delta_-<N^{.7},\quad p_-\delta_-N/(10^5D)>N^{.5}.} The bound \(2000U^{80}D/N<(p_-\delta_-/100)^2\), the multiplicity \(400D<cN/\log N\), and the raw \(a_A/100\) sparsity allowance likewise follow from these power comparisons and the original \(U^{-20}\) bounds on inverses. The other deterministic minima, including the logarithm checks, increase in slack beyond the chosen order. This proves the same bulk exposure at that order; the separate matching, raw-spending and terminal assumptions are still needed. \(\square\)
\subsection{Relative Path Accuracy from Matched Spokes}\label{src:Matched-spokes}
\noindent\emph{Archival source: }\nolinkurl{proof/Matched-spokes.md}\par\smallskip\noindent\emph{Relative path accuracy from matched spokes}\par\smallskip
Use \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN), \hyperref[src:Side-exits]{Side-exits} (SE), \hyperref[src:Mutable-Q]{Mutable-Q} (MQ), \hyperref[src:Separate-shadow]{Separate-shadow} (SS) and their notation. The point is that a large direct-tag bound need not be paid on the whole mass of already spent labels. At a fixed neighboring address only a small fraction of those labels are eligible. All tests below are internal to the same construction. This does not improve a geometric, matching, or final path lemma by assumption.

\subsubsection*{1. Scope}

Use the \hyperref[src:Balanced-stock]{Balanced-stock} path scales, on any independently supported range of integers \(65\le t\le537\), and put \FitDisplay{\begin{gathered}
 u\ge5t+75,\quad U=10^u,\quad X=10^{t+5},\quad Y=100/p_-,\quad
 10^{4t+23}<Y<10^{4t+24},\\
 \eta=b=U^{-5},\quad\zeta=10^4\eta,\quad e=\eta/1000,\qquad
 a=a_A=10^{-16t-294},\quad b_0=10^{-14t-285}.
 \end{gathered}} Here and below the floor \(u\ge5t+75\) can be used just for these estimates. Impose separately the reciprocal and geometry requirements of the calling proof, including \(a\le200/U\); \(X,h\le U^{.20}\); \(N\ge U^{125}\); the SS tag, stopped, fixed-ball and charge estimates on SE's hull; and the RN tests with matching accuracy \(\nu\le U^{-11}\), including products and actual backup cap \(2U^{-6}\). Require total scalar/tag errors on the normalized scales below at most \(U^{-5.9}\), e.g.~via \(10^{12}(U^{14}\omega+U^{28}\tau)\) with \(\omega\le U^{-20},\tau\le U^{-35}\). Any suppressed positions charged by RN (R) are kept separate. We use the same tests with a bounded replication by structural class and fixed labels as in SE and RN. Nonnegative grouped majorants use the uncut hull if the roles are not fixed until after the old placements. We use the following numerical consequences of the usual sparse hypotheses: the sparse per-host costs in RN §1 are \(\le 10 U^{-15}N\); each host has at most \(U^{-15}N\) old nonhub skeleton occurrences; \(B_0/N\), \(1/T\), and the uniform per-step fraction of geometric and saturated-partner exclusions are each \(\le U^{-15}\), with \(B_0=7N/(eT)\). In particular the whole family has \(\le 2B_0 N\) two-direct meetings. In applications the geometric estimates on individual terms still apply before summing, as in RN.

In \textbf{P only}, change pin inflation to \(1+\eta'\), \(\eta'=U^{-7}\). This substitution includes the entry weights, ideal denominator, winning-entry test, and preliminary vacancy; no structural mass or hull threshold uses \(\eta'\). Pin admissibility only improves. The same relative rounding/winner tests of error \(\le\omega\) (including geometric omissions) give \(W_h=(1+\eta'\pm\eta'/2)w_h\); the injection law and normalized factors are unchanged with the new denominator. The comparison \(v_f\le r+a\) in RN §1 still follows from nonnegative inflation, and its upper coupling is unchanged apart from replacing the surplus by \(20\eta' N\). This uses the same independent injection thinning after conditioning on all winners; the new failure allowance \(N\exp(-100\eta'^2 N)\) suffices. The resulting upper exception cost is \(30\eta' N\) per host. We retain the same raw protections. Write \(D_x,C_x,Q_x\) for \textbf{sets} of raw direct, secondary and protected neighbors of a host \(x\), not normalized tags. The first two are subcolors of \(Q\) of probability \(1/Y\) each, while \(Q\) itself has probability \(p-2a\). These sets include dummy draws at excluded pairs. All three colors may be drawn jointly in advance; distinct unordered pairs are independent. We use no independence of different colors at one address.

\subsubsection*{2. Three simultaneous mask estimates}

For distinct centers, the intersection of any one to three such neighborhoods is at most twice the product of the respective probability bounds \(1/Y,1/Y,p\) times \(N\), when at most one is a \(Q\)-neighborhood. This is an independent sum over variable sites, with the centers omitted. Chernoff and a union over \(<100 N^3\) tests suffice (exponent at least \(N/(4Y^3)\)). In addition, for \textbf{every} \(S\) of size at most \(10\zeta N\), fewer than \(\lceil Y/\zeta\rceil\) centers \(r\) have \FitDisplay{|D_r\cap S|>100\zeta N/Y.\quad\text{(1)}} Indeed for a fixed set of that many centers \(L\) and a fixed \(S\), violation requires \(50\zeta N|L|/Y\) distinct unordered successes; the mean is at most \(10\zeta N|L|/Y\). The binomial bound \((\mathrm e/5)^{50N}\) beats \(4^N\). These statements survive arbitrary adaptive choices of the sets after the draws.

Let \(A_x\subset D_x\) be the neighbors actually taken at \(x\) by direct links, and let \(F_y=Q_y\) or \(D_y\), with \(r_F=p\) or \(1/Y\), respectively. Simultaneously for \(x\ne y\), \FitDisplay{|A_x\cap F_y|\le 1000 X\zeta r_F N.\quad\text{(2)}} Condition for the new placements on the already realized raw arrays satisfying the intersection tests, and use the usual stops, including the link charge stop. At a sampling step with \(j\) earlier direct neighbors the point probability is \(\le3XY^j/N\) by SS (1). Count in order: * If \(x\) is earlier, at most \(2\zeta N\) candidate links use it as predecessor, and conditional probability of the later name falling in \(F_y\) is at most \(6X r_F\) by the intersection test. This uses the one or two required direct masks and the extra distinct center \(y\). When the other predecessor is \(y\), one of \(x,y\) is an old nonhub skeleton image. At most \(2U^{-15}N\) such meetings occur: at most one per guest since two fixed distinct images have unique preimages there and two vertices of a tree have at most one common neighbor. * If \(x\) is later with one earlier direct neighbor, that earlier name must be in \(D_x\cap F_y\). There are at most \(2Nr_F/Y\) possible names, each with at most \(2\zeta N\) incident links through the stop. Multiply by \(3XY/N\), the conditional probability of \(x\). For two earlier direct neighbors charge all \(2B_0 N\) meetings with probability at most \(3XY^2/N\), allowing two incident edges per success.

The predictable sums here are bounded along the stopped run; in particular \(12 B_0 X Y^2\ll X\zeta N/Y\). The indicator chord bound at parameter one (\(\exp((\mathrm e-1)\sum p_j)\) compensator) applied separately gives (2), with failure less than \(10\exp(-10 X\zeta N/Y)\) per list. No claim about the independence of assignments given final loads is used. The same argument in guest \(i\) gives \FitDisplay{\#\{\text{new names sampled in }D_y\text{ before first use of } y
       \text{ in } i\}\le 1000 X\zeta N/Y.\quad\text{(3)}} Stop before any trial having \(y\) as a predecessor, and after the first use of \(y\); each of at most \(\eta N\) trials has probability \(\le6X/Y\) by the distinct-center test, also when \(j=0\). If \(y\) is already used no test is needed. All these failure bounds allow the polynomial unions of the original proof.

For the grouped predecessor masses in SS §3 the following improves the adaptive estimate, with the same per-guest bound \(10N\) per array. For every set \(S\) of size at most \(10\zeta N\), its captured mass is at most \FitDisplay{10^7 X\zeta N^2\quad\text{(4)}} when new names tested have at most one earlier direct neighbor. If \(|S|\le10\zeta N/Y^2\), allow two. The latter case follows immediately with point bound \(3XY^2/N\). For the former, the old skeleton and free pins retain the original SS estimates using \(4/N\) or (B) and independent hub injections. At a new name with no direct predecessor use \(3X/N\). With one predecessor outside the exceptional set in (1), the conditional probability is at most \(300 X\zeta\). For each fixed \(S\), include only these predictable good trials in the chord test. The exceptional centers cost at most \(\lceil Y/\zeta\rceil\omega N^2<\zeta N^2\) by the SS prespecified singleton estimates grouped one level further back: we apply this refinement only to a first predecessor, so depth two suffices. Those singleton bounds hold simultaneously; the exceptional set itself need not have been predictable at earlier stages. The predictable totals in the good tests are below \(10^4 X\zeta N^2\); at jump scale \(10N\) the chord bound gives failure \(<\exp(-10^4 X\zeta N)\) per set and class, beating the entropy \(10\zeta N\log(\mathrm e/(10\zeta))\) at the displayed scales. As usual this comparison uses \(\log(1/\zeta)<X\) (also implied by \(a\le200/U\)). These estimates are uniform on the success event, not additional conditioning for the preceding martingale steps.

\subsubsection*{3. Pressure comparisons}

Retain SS (1) and (2), with \(Y\) in place of the direct cost \(U\); all terms below are structural, with the scalar and common suppression allowances of §1 kept separately.

\textbf{Fixed-host lower.} Use SE's omission of direct children of two-direct meetings. For each remaining ordinary primary with an earlier direct predecessor \(p'\), that predecessor has at most one earlier direct neighbor. Thus the loss in SS (2a) is at most \(10^{10}X^2Y\zeta\): use (4) for the earlier predecessor in the final direct neighborhood, and its small-set version for the at most \(4N/T\) saturated partners, including bridge predecessors with two earlier direct neighbors. This accounts for the same adaptive sets as SE. All distance losses are still the prespecified ones. Earlier new occupancy at \(y\) affects at most \(2\zeta N\) guests. The factor outside these grouped counts costs at most \(2XY\).

In replacing \(D(p',y)\), a new predecessor \(p'\) with no earlier direct neighbor has omitted numerator at most \(12XY\zeta\) on the normalized scale. If there is one earlier direct image \(r\), the numerator uses the two factors \(D(r,u)D(u,y)\) with variable \(u\). As before omit groups where \(r\) is near \(y\) by the depth-two prespecified test. If \(y\) is already taken by a new name in that guest at this time, exclude this group predictably: its ideal loss before the extra slot and physical multipliers is at most \(4X\zeta\), by total \(m_a\le n\) in each of at most \(2\zeta N\) guests. Occupied pin or skeleton names have zero shadow tag. For all remaining groups, previously spent direct edges at \(r\) remove at most \(1000 X\zeta N/Y\) candidate names in \(D_y\) by (2), and guest occupancy among previous new names removes at most the same by (3). Geometric and saturated-partner costs are each below \(\zeta N/Y\); pin and skeleton occupancy at \(u\) has zero shadow tag. The normalized loss in this numerator is at most \FitDisplay{(2XY^2)(2002X\zeta/Y)<5000 X^2Y\zeta.} The upper bound \(1+\omega\) for the denominator is enough on this side. This evaluates the predecessor \textbf{before} its realized choice. The estimates for the other direction and for free pins and old skeleton predecessors are those of SS: the upper direction may drop all nonnegative omissions. Thus SS (3a) costs at most \(10^{12}X^3Y\zeta\), including the meeting-child ideal omission, normalized basic mass at most 2 and outer factor \(2X\). This argument is a bound on predictable sums on simultaneous success, not conditioning trials on (2)--(4).

Use RN §2's extra slot and restored physical edge for both orders, paying at most \(X^3\) further. The normal internal-edge lower estimate of SS §4.2 and RN §2 still costs \(10^7YX^7\zeta\). Including both orders and ideal omissions gives the structural allowance \FitDisplay{10^{13}X^7Y\zeta<10^{-14t-299}.\quad\text{(5)}} Adding the scalar errors and \(X(a+2/N)\) is below \(b_0\). Thus the lower pressure conclusion of RN holds, with the same separately justified integrated suppression loss (R), not a pointwise lower assertion on suppressed terms.

\textbf{Upper and degree.} A better one-sided calculation than (5) is needed. For a primary edge, apply SS (2) on the regular classes excluding the meeting children of SE. Neither the primary nor its earlier direct predecessor now has more than one earlier direct factor. Thus the two upper normalizer corrections in (2) both use \(e_1=20XY\zeta\), not \(e_2\); this costs at most \(10^5X^4Y\zeta\) after the extra \(X^3\). The omitted meeting children have total \(m_a\)-mass at most \(6eN\) per guest, so their \textbf{actual} mass per host is below \(100\eta N\) using the original (2), without the extra factor. Pay at most \(2YX^3/N\) per such incidence, as also for exceptional primaries and special first children by SS §4.3.

For an internal edge not at an exceptional primary and not touching a special position, discard the adaptive exclusions in the nonnegative upper numerator. The full averaged upper comparison with all fixed slots and edge tags restored is then multiplied by at most \(1+2e_1\) by SS (1); this is after allowing the scalar errors, which may be doubled. Indeed the conditional multiplication is by this \textbf{uniform} upper factor on a nonnegative sum. Extend the numerator on the upper side as in the derivation of SS (2), evaluate the unrestricted average, then use the two-slot test. The factor is charged against the \textbf{sum of the ideal pressures}, not against the worst input summand. The sum on admissible arguments for any subset of oriented internal edges is at most \(2\), since the full nonnegative ordinary load from (P1), after restoring the tested physical probability, is at most one apart from ideal structural corrections and sparse exceptional restrictions. The latter use the restricted ideal laws of EE §1; any signed formal exceptional terms removed on passing to the restricted square cost only their sparse allowance.

For exceptional-primary edges with no special position, the scaled two-position bound is \(2X^6\), since there is no secondary tag. For internal edges touching a special position, retain \(2YX^6\), but if this position is assigned to \(y\) its secondary anchor must be in \(C_y\). Each host has at most \(100\zeta N\) mass of such incidents assigned at that secondary anchor, by SS (2) on the masses of §1 of \hyperref[src:Exposure-and-errors]{Exposure-and-errors}, or the old and free-pin bounds: sum \(1+d_v\) over special positions there, at most \(4\eta N\) in a guest and with ordinary anchor majorants. These are basic masses, not predecessor-regrouped weights. Thus the cost for this order of the endpoints is at most \FitDisplay{(2N/Y)(100\zeta N)(2YX^6/N^2)=400X^6\zeta.} The corresponding \textbf{ideal} exceptional terms cost at most \(100X^3\eta\) using the two-position ideal densities and the ordinary physical reciprocal. Secondary edge pressure itself remains as in SS §4.3.

The one-site estimate is unchanged at \(10^6YX^4\zeta\). Use it with the improved fixed-host calculation in (G). For all upper pressure and degree comparisons together, the structural allowance \FitDisplay{10^{14}X^4Y\zeta<10^{-17t-313}<a/10^4\quad\text{(6)}} suffices by \(Y\ge X^4\). Thus, including the scalar, matching and backup comparisons, the ordinary load and (G) requirements hold at accuracy \(a/1000\), and MQ's \(4aN\) physical comparison applies.

\subsubsection*{4. Endpoint and raw tests}

For (P2), no designated endpoint is first or special: its only neighbor after cropping is another ordinary position. Its last transition is exactly uniform and the guest is not exceptional. \textbf{Even at an exceptional primary}, at a permitted address the one-position formula therefore gives \(G_i(y)/N\) with only the ordinary scalar error on this scale; its only fixed tag is the slot. There is no integration of \(D\) or \(C\) for this assertion. When the slot vanishes both sides are zero. Restrictions involving the actual primary, secondary or earlier direct neighbors are the same prespecified-ball costs as in EE §4, now also grouping at the primary itself: at most \(\omega N^2\) roles in a column per such array, and at most the old per-position geometric count in a row. The bound uses all marked roles as the nonnegative majorant. Consequently (P3) can use just the scalar and geometric errors followed by the raw bounded-coefficient tests of \hyperref[src:Path-tilt]{Path-tilt} §4. Including the \(10b\) rounding allowance and backup, its error is below \FitDisplay{100U^{-5}<10^{-22t-430}
                 <\Gamma\sigma_{1,-}^2\delta_-^2/100 .} This replaces the earlier marked test which charged all exceptional-primary roles at their worst possible one-site bound.

For the raw lower side of RN, let \(L_x=N_{Q\setminus H_A}(x)\). Add one physical-token test for every ordered pair \(x\ne y\), counting the secondary edges \(xu\) taken by matching with \(u\in Q_y\). All coefficients and token labels are fixed at that time. At any \(xu\), the two possible choices of which end is the secondary anchor supply at most \(4\zeta N\) relevant links, of point cost at most \(2YX^3/N\). Since \(|C_x\cap Q_y|\le2pN/Y\), the predicted incidence is at most \(16pX^3\zeta N\). The matching error is at most \(\nu N\) by the same one-token test, without requiring actual independence of the two orientations. Use (2) for the direct incidences, and allow all sparse and backup losses. Thus RN §4 and this refinement give \FitDisplay{\begin{aligned}
 |L_x|/N &\le 10^5 X^3\zeta+10U^{-15}+2\nu+2U^{-6},\\
 |L_x\cap Q_y|/N &\le10^5 p X^3\zeta+10U^{-15}+2\nu+2U^{-6}.
 \end{aligned}\quad\text{(7)}} Both single and extra test lists have at most \(2N^2\) members in total.

In RN §5, if \(s_0\ge2\), any failure of a physical lower factor from an originally successful site has another \textbf{raw} spoke present. Hence use the second line of (7) at most four times. The reference is at least \(p p_-^3\) since \(u_i\ge\delta_-\ge p_-\). For \(s_0=1\) the reference is at least \(p_-\delta_-^3\); use the first line. For \(s_0=0\) no physical loss is paid. These comparisons follow from \FitDisplay{10^5 X^3\zeta\le10^{-22t-351}<\Gamma p_-^3/10^8,\qquad
 10U^{-15}+2\nu+2U^{-6}<\Gamma p_-^4/10^8 .} For the upper side, RN §3's vacancy-product test with its own matching justification and RN (R) give the same conclusion because \FitDisplay{120\eta'+16(\nu+4U^{-8})<\Gamma p_-^4/10^5,\qquad
 \frac{2Xa+b_0+3/n}{p_-}+\frac a{\delta_-}<\Gamma/10^6.} All comparisons here use \(p_-=1.75\,10^{-4t-22}\), \(\Gamma=10^{-10t-246}\), \(\delta_-=10^{-t-4}/2\). In particular \(a<\Gamma p_-\lambda_-/10^5\) and \(12a/\delta_-<\Gamma/10^5\) for the remaining initial tests. Keep the delayed-mask, independent-array deviations, parity and direct path size requirements separately. The same checked reciprocal comparison \(1/c<10^{100t+857}<U^{20}\) applies at these scales whenever the direct path ledger supports the chosen \(t\).

\subsubsection*{5. Leaf application}

For \hyperref[src:Mutable-S]{Mutable-S} no change to the ordinary estimates or inflation is needed. Under the same independent geometry and matching assumptions, \(X^5\le U^2\), \(800/\delta=.8X\) with \(\delta=10^{-t-2}\), and the old structural estimate now reads \FitDisplay{10^{14}X^2U^3\zeta\le10^{-8t-122}
            <\epsilon/1000,\qquad \epsilon=10^{-8t-42}.} It still dominates SS's \(10^7 X^7U\zeta\), and the scalar error and actual auxiliary consumption \(2\zeta+8UX^3\eta+2\nu+2U^{-6}\) are each less than \(\epsilon/1000\). Use the calling projection's actual per-host aggregate omission bound \(<\epsilon/1000\), not the former \(D^2/N\) surrogate. Every protection, common-neighbor, request and terminal accounting argument of Mutable-S then applies unchanged. The independent floor for the S terminal lemma is still required. \(\square\)
\subsection{Four Weighted Extension Steps at Height Eighteen}\label{src:Matching-eighteen}
\noindent\emph{Archival source: }\nolinkurl{proof/Matching-eighteen.md}\par\smallskip\noindent\emph{Four weighted extension steps at height eighteen}\par\smallskip
This recalibrates the ordinary comparison of \hyperref[src:Matching-nineteen]{Matching-nineteen} (MN). Keep its actual hypotheses, including the uniform prefix test, real link charges, two short promotions, weighted deletion without renormalization, earlier stops and true credit inputs. It supplies the conditional matching statements, not any geometry, physical signs, repair comparison or terminal feasibility. Take \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{18}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad X\le U^{.188},\quad Y\le10^{105},\\
 T=U^{-x}N/v,\quad 5.95\le x\le6,\qquad
 3.30\le w\le3.55,\quad K=\lceil100U^w\rceil,\quad
 B=2K+2<U^{3.561}.
 \end{gathered}} The logarithmic condition holds at \(N=10^{4032}\). Use \(K_+=\lceil100U^{3.55}\rceil<U^{3.559}\) in the numerical choice counts (including all \(K_+^{t-1}\) restricted counts). The actual order is still \(K\), with \(\zeta=10^4 U^{-w}\).

\subsubsection*{1. Pair charges and rates}

Use the full MN schedule and \(b_H=U^{-5.35}/v\), changing only \FitDisplay{b_L=U^{-13.42}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4}),\qquad
 b_{\rm des}=U^{4.20}/N .} The initial heavy comparison holds because \(8X^3<U^{.60}\), \(2U/T\ll U^{-4}\), \(KX^3/T\ll1\). In the weighted cutoff argument the sum from the floor is at most \(B U^{-4}<1\), and the relative divisor \(b_L/(b_H U^{-4})=U^{-4.07}\) still absorbs \(B\). Thus keep exactly the per-guest weighted support, deletion allowance and \(1020v b_H/S_k\) jump. Use the latest-name proof of MN §1 before deletion: \(\zeta K<2\cdot10^6\), and \(U^{4.16}/N<b_L/8\) by \(v<U^{.020}\). The designated pair fixes one position, so even \(2YX^3/N\) is less than \(b_{\rm des}/4\). With the new ceiling the unchanged chronological proposal cancellation gives \FitDisplay{\Pi\le J\lambda U^{4.20}+2U^4<U^{4.22}.} There is no independent placement in this calculation.

\subsubsection*{2. Full low lists and the four exceptional extensions}

Keep all MN low tests up to length 1999. Above pairs use \(b_L N^{-\alpha}\) and \(b_{\rm des}N^{-\alpha}\). Take \(\alpha=.35(l-2)\), except as follows: \FitDisplay{\begin{array}{c|cc}
  \text{ordinary type}& l &\alpha\\ \hline
  \text{two sparse triangles}&3&.16\\
  \text{rare four-list}&4&.52\\
  d=2&5,\ 6&.89,\ 1.22\\
  d=3&7,\ 8&1.64,\ 1.97
 \end{array}} The restricted exceptions have length five on two ordinary names and eight on three, with exponents \(.88,1.91\). Here \(t,i,d=t-i\) have the meaning in MN. The additional \(d=3\) cases must have a slot: if \(i=1,t=4\) at most five physical tokens are possible; if \(i=0,t=3\) at most four and one atom token are possible. As before \(i=2\) gives \(l\le d+1\). Consequently these exceptions too are static, the guest being known.

For the initial ratios use \FitDisplay{U^{13.90+4.13t}vN^{-d+\alpha},\qquad
 U^{4.13t-7.28}N^{-(t-1-\alpha)}.} Indeed \(16K_+ X^3<U^{4.13}\), \(32Y/(K_+U^{4.20})<U^{-7.28}\). These include the label-status count. A saving of \(K_+^a\) below means the actual count has at most \(t-a\) powers of \(K_+\), not that the true smaller \(K\) is lower-bounded by \(U^{3.55}\). The following strict margins include the factor four.

\begin{itemize}
\tightlist
\item
  At \(d=1\) use the same forced position, ordered edge, primary incident and incoming secondary counts as MN: \(18(.84-.001)>15.02+\log_U(4\cdot2^8)\), the other triple gains \(T/N\) against \(N^{.65}\), and \(18(.48)>13.42-5.95+1.128+\log_U(4\cdot2^{10})\) at length four.
\item
  For \(d=2,i\le1\) a triple fits generically. At length four use the \(O(NK_+)\) count at \(i=1\) or the two-label count at \(i=0\); \(18(1.3-.001)>\max(26.29-3.55,22.16)\). At length five use the \(4NK_+\) or one forced position: \(18(1.11-.001)>\max(26.29-7.10,22.16-3.55)\). At length six the actual \(6K_+T\) gives \(18(.78)>13.42+3.559+.469+1.692-5.95+\log_U(48\cdot16^4)\).
\item
  At \(3\le d\le14,i\le1,l=2d+2\) save two powers of \(K_+\) and \(N/T\) if \(i=1\), by the same fixed incident sum. If \(i=0\), save \textbf{three} powers: both attachments occur on a connected tree of prescribed internal edges; their fixed positions have distance at least two. The unique path between them fixes at least one more ordinary position, even if other prescribed branches remain. The two possible anchor orders cost at most two. At \(d=3\) use \(18(1.03-.001)>\max(30.42-7.10-5.95,26.29-10.65)\). At \(d=4\) use \(18(1.20-.001)>\max(34.55-7.10-5.95,30.42-10.65)\); slack increases for larger \(d\).
\item
  At \(d=3,l=7\), the ordered internal edge in a known guest gives \(2NK_+^2\), or at \(i=0\) one attachment is forced; \(18(1.36-.001)>\max(30.42-7.10,26.29-3.55)\). At \(d=3,l=6\) a slot is compulsory at \(i=1\); \(18(1.60-.001)>\max(30.42-3.55,26.29)\). Shorter lists fit generically.
\item
  At \(4\le d\le6,l=2d+1\), \(i=1\) forces a slot and an internal edge (at most \(t\) slots and one attachment); selecting the ordered edge and then the remaining positions costs at most \(2NK_+^{t-2}\). At \(i=0\) one attachment is forced. Thus already \(18(1.55-.001)>\max(34.55-7.10,30.42-3.55)\). At \(d=4,l=8\) a slot at \(i=1\) gives the one-power saving, \(18(1.90-.001)>34.55-3.55\). All shorter cases, or \(d\ge5,\ l\le2d\), fit generically at \(i\le1\). For \(d\ge7,l=2d+1\) retain one saving at \(i=1\); \(18(.30d+.35-.001)>13.90+4.13(d+1)-3.55\). For \(d\ge15\) use \(18(.30d-.001)>13.90+4.13(d+1)\) on all lengths. For \(i=2,d\ge3\) use \(18(.65d+.35-.001)>13.90+4.13(d+2)\); at \(i=2,d=2,l=3\) the ordered internal edge count over all atoms saves at least one \(K_+\), since \(\sum_A2|A|^3\le2N^2K_+^2\).
\item
  Restricted \(t=2\) uses \(18(.12)>.98\). For \(t=3\) at length seven an attachment is forced (the atom, slots and internal tree give at most six); it is not at the designation. Use \(18(.25)>5.11-3.55\), and at shorter lengths \(18(.60)>5.11\). For \(t\ge4\) below maximum \(18(.30t-.65)>4.13t-7.28\). At maximum for \(t=3\) use \(18(.09)>5.11-7.10\) with two forced attachments besides the designation, and for \(t\ge4\) use \(18(.30t-1)>4.13t-7.28-7.10\).
\end{itemize}

Now consider extension gains. The rare four-list gains \(.36\) from a sparse triangle, or \(.17\) with bounded choices otherwise; the restricted exceptional gains are \(.18,.16\) with exits \(.52,.54\). For each of the four ordinary extensions into lengths five through eight the \textbf{only} subregular possibilities have the same \(d\) at both ends: \FitDisplay{.89-.70=.19,\qquad 1.22-.89=.33,\qquad
 1.64-1.40=.24,\qquad 1.97-1.64=.33 .} Indeed the other possible incoming gaps at lengths five and seven are \(.37,.42\); maximum length \(2d+2\) excludes any smaller-\(d\) source in the other two. The next ordinary gap at length nine is \(.48\). Since \(d\) cannot decrease, the small gains introduce no ordinary name. At most four slots, six internal edges, two attachments and one atom token can contribute in any one assignment, so the same \(Z\le16\) applies.

Use MN §3 without changing any bit parameters elsewhere (including the extra coin probabilities). For the four exceptional steps now \(z_*\le2S_j^{-1}N^{-.16}\). Still \(1950z_*<U^{-.05}/2\), and \FitDisplay{.35(1950-2)-[2.621(1950-1)+.057(1950)]/18>350.} Thus the total weight in probability of bad bits at an entered test is below \(\lambda N^{-350}\). At most \(N^{24}\) affected short tests suffice and the discrepancy and extra drift are paid unconditionally. In the two-part jump and variance bounds replace \(.332,.18\) by \(.35,.16\). Since \(B^2 b_L/S_J<U^{-3.677}/v\), the exponent exceeds \FitDisplay{\min\{N^{.35}U^{-6.230},\, U^{3.61}v,\,
                  N^{.16}U^{-2.700},\,U^{.040}\}.} The first and third retain powers \(.052,.162\) above \(v\); the actual finite \(v\) still pays all low tests and prefixes.

\subsubsection*{3. Real high orders and credits}

Above length 1999 use MN's position-induced observables with \FitDisplay{\alpha=.15l+.65(t+u),\qquad K\le N^{.198}.} Then \(t-\alpha\ge .05t-.95\), \(t\ge999\), \(18(.05)>.564\), so both initial comparisons hold even with the old restricted numerator \(2U^{1+.564t}\) after paying one power of \(N\) in the denominator. Use \(.15(18)>2.641\) and \(.15+.65-.198=.602\). At the boundary \(2+.35(1997)-300-999(.65-.198)<-50\). Thus take gain \(.60\): \(N^{.60}U^{-6.230}\) and \(U^{3.61}v\) still cover \((10B+40)v\) for all prescribed high tests and all prefixes.

The unit bounds \(257b_H/S_k,\ 17b_H/S_k\) persist since \(B^2 b_L/b_H<U^{-.948}\) and the jump argument uses the actual new localized multiplier already checked. The signed truncation has \(\lambda N/B>N^{.36}\), \(2304\lambda B<1\); use \(N/U^{15.82}>N^{.12}\) at \(U^{-2.86}N\). The ordinary and weighted support claims at \(\nu=U^{-2.61}\) follow from the same credit and drift comparisons. For \hyperref[src:Pair-vacancies]{Pair-vacancies} use \(N/U^{16.75}>N^{.06}\) and the same truncation. The original \(Q\) and the alternative of MN both apply, each subject to its own separately proved degree input and terminal tolerances. \(\square\)
\subsection{A Weighted High Moment for Two Short Extensions}\label{src:Matching-nineteen}
\noindent\emph{Archival source: }\nolinkurl{proof/Matching-nineteen.md}\par\smallskip\noindent\emph{A weighted high moment for two short extensions}\par\smallskip
This gives the \textbf{conditional ordinary matching} at height 19, not the geometric pretests, pressures, supply, raw repair estimates or either terminal result. Keep the actual hypotheses of \hyperref[src:Matching-six]{Matching-six}, \hyperref[src:Matching-twenty]{Matching-twenty} and \hyperref[src:Short-bridges]{Short-bridges}, including all actual degree stops, separated opportunities, weighted support deletion, and the true normal, rare and backup tests. Take \FitDisplay{U=10^{224},\quad U^{19}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-6}N/v,\quad
 X\le U^{.188},\quad Y\le10^{105},\quad
 w=3.55,\quad K=\lceil100U^w\rceil<U^{3.559},\quad B=2K+2<U^{3.561}.} Here \(Y\) is the true auxiliary reciprocal and \(\log_{10}(4256\log10)<4.00\). As usual an atom is rooted in the parent-first order, starting at the primary incident position when present; the secondary is an extra edge, not a second parent. Require the unprescribed continuation-one tests uniformly on legal prefixes, with the sum of their per-position errors below \(.01\) in an atom.

\subsubsection*{1. Expose the latest name}

Use the same schedule as Matching-six: \FitDisplay{b_H=U^{-5.35}/v,\quad b_L=U^{-13.90}/v,\quad
 \lambda=U^{-7.9},\quad \beta_j=U^{-2.65}S_j^{-.82},\qquad
 J=\lceil2.62\log U/\lambda\rceil,\quad \nu=U^{-2.61}.} Thus \(S_J^{-1}<U^{2.621}\), \(\beta_j<U^{-.50}\), \(J\lambda<U^{.02}\), \(s_j^{-B}<2\). Keep the localized heavy multiplier \(\min(1,m_i(z)/T+U^{-4.8})\), since \(2U/T\ll U^{-4.8}\), \(KX^3/T\ll1\) and \(8X^3<U^{.65}\). The light extension out of any localized heavy pair has the extra factor at most \(U^{-3.75}\), absorbing \(B\). Retain the actual prescribed weighted deletion without renormalizing and the designated pair ceiling \(U^{4.70}/N\).

Here is an improved \textbf{initial light pair} bound. Use the original assignment law before the negligible deletion. For every legal prefix, summing its unprescribed suffix gives a multiplier between \(.98\) and \(1.02\): iterate the uniform continuation-one estimates, also on the shorter suffix following each next choice. Thus for a specified name the true probability at the next position conditional on the prefix is at most \(2X^3/N\), with the extra \(Y\) only at the one possible secondary position. The bound holds also without conditioning by averaging. We retain the all-orders bound \(2YX^{3t}/N^t\), omitting \(Y\) when no secondary is prescribed, as in \hyperref[src:Two-triangles]{Two-triangles} (TT). This argument does not condition the law on surviving a later support truncation.

In a realization of two distinct tokens, consider the last parent-first position whose ordinary name occurs in their tokens. Atom indices are known at the start; attachment tokens name one ordinary label and an already assigned anchor. If that last ordinary label occurs in just one token, the other token is already manifested at that prefix. For any choice of the last label and preceding token, sum over the possible next positions. The preceding event at each such step is contained in the event of eventual presence of that token. Thus the contribution is at most \(2(K+Y)X^3/N\) times its initial degree, at most two. This sums the conditional estimate against actual prefix weights, not a conditional law given the full pair.

If the last label occurs in both tokens there are few other cases. Two distinct slots cannot share it. A slot plus its attachment is heavy by \hyperref[src:Global-links]{Global-links}. Two attachments cannot meet there, and two internal edges cannot both have their other ends earlier in this rooted order. A slot and an internal edge specify a guest, with at most \(2N\) choices of ordered edge and point cost at most \(2YX^6/N^2\). For an internal edge and an attachment the attachment must be secondary, since the primary position is first. At its specified anchor host at most \(2\zeta N\) links occur, \(\zeta=10^4 U^{-w}\), and the attachment fixes its ordinary position in each atom. There are at most \(K\) choices of its ordinary neighbour, at the same point cost. These estimates give, including all order and label choices, \FitDisplay{\frac{512[(K+Y)X^3+(1+\zeta K)YX^6]}{N}
        < U^{4.16}/N < b_L/8 .} Indeed \(\zeta K<2\cdot10^6\) and \(v\le8100\log10<U^{.020}\). The genuine primary estimate and the true link degree, not any linked-pair multiplicity assumption, have been used.

\subsubsection*{2. Low ceilings}

Use all ordinary and restricted lists up to length \textbf{1999}, with the same normalization \(S_j^{l-1}\), and the usual ceilings \(b_L N^{-\alpha}\) above ordinary pairs and \(U^{4.70}N^{-1-\alpha}\) on restricted lists. For ordinary lists use the assignment types of \hyperref[src:Pair-types]{Pair-types} §2: \(t\) ordinary names, \(N^i\) atom-count scale and \(d=t-i\). Thus \(d\ge1\), \(l\le2d+2\), and \(l\le d+1\) if \(i=2\). Take \FitDisplay{\alpha=.332(l-2)} with the following exceptions:

\begin{itemize}
\tightlist
\item
  the two sparse ordinary triangles of TT, exponent \(.18\), and the rare ordinary four-list of \hyperref[src:Sparse-four]{Sparse-four}, exponent \(.52\);
\item
  \textbf{ordinary} \(d=2\) lists of lengths five and six, exponents \(.94,1.24\), respectively;
\item
  restricted length five on two labels, and restricted length eight on three labels, exponents \(.88,1.90\), respectively.
\end{itemize}

These are static types. In particular in the new cases at least one slot is present: at \(i=1,t=3\) even all physical tokens give at most four, and at \(i=0,t=2\) even adding the atom to the physical tokens gives at most four. The slot gives the guest, hence its complete assigned anchor set determines which names are exterior; the prescribed atom or the two attachments with known guest determine the \(i=0\) case. Thus no partial test on a token set with other possible statuses is used to bound its full mass.

\subsubsection*{Initial ratios}

As in TT, the generic ratios are bounded by \FitDisplay{U^{14.38+4.13t}v N^{-d+\alpha},
       \qquad U^{4.13t-7.78}N^{-(t-1-\alpha)} .} Indeed \(32Y<U^{.48}\), \(16KX^3<U^{4.13}\), \(32Y/(KU^{4.70})<U^{-7.78}\); this includes the label-status splits. Check the following, all with room for the factor four and the stated constant choices.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At \(d=1,l=3\) the sparse numerator is at most \(2^8 U^{15.50}v\) by one forced position or the fixed guest's \(2N\) ordered edges. Use \(19(.82-.001)>15.50+\log_U(4\cdot 2^8)\). The other triple has the \(T/N\) gain against \(N^{.668}\). At length four the primary incident sum \(T\) with no secondary charge, or \(2KY<T\) for the secondary, gives at most \(2^{10}U^{9.03}\) against \(N^{.48}\).
\item
  At \(d=2,i\le1\) the triple fits generically. At length four use the \(O(NK)\) count of \hyperref[src:Height-24-low-x7]{Height-24-low-x7} §2 at \(i=1\) (one attachment or internal edge, or two fixed sites in the no-slot case); at \(i=0\) use \(t=2\). Thus \(19(1.336-.001)>\max(26.77-3.55,22.64)\). At length five the \(4NK\) or fixed-attachment counts of TT give \(19(1.06-.001)>\max(26.77-7.10,22.64-3.55)\). At length six use the actual \(6KT\), since two labels cannot support a sextuple: \(19(.76)>13.90+3.559+.469+1.692-6+\log_U(48\cdot16^4)\).
\item
  For \(3\le d\le8,\ i\le1,\ l=2d+2\), retain the two forced-position savings and the additional \(T/N\) at \(i=1\), as in Matching-twenty. At \(d=3,i=0\) save \textbf{three} position choices: both attachments are present, and every ordinary position of the three-label internal tree lies on their unique path, since the two attached positions have distance at least two. Thus \(19(1.008-.001)>\max(26.77-10.65,30.90-7.10-6)\). At \(d=4\), \(19(1.344-.001)>
  \max(30.90-7.10,35.03-7.10-6)\); slack increases thereafter. For \(d=3,l=7\) at \(i=1\) a slot and an internal edge are necessary; there are at most \(2NK^2\) choices by summing ordered edges and two more positions. At \(i=0\) an attachment is necessary. Hence \(19(1.34-.001)>\max(30.90-7.10,26.77-3.55)\). At \(l\le6\), \(19(1.672-.001)>30.90\). At \(d=4,5,\ l=2d+1\) a slot is compulsory at \(i=1\) and saves one \(K\) via \(\sum_A |A|^t\le NK^{t-1}\) in the specified guest; use \(19(.336d+.332-.001)>14.38+4.13(d+1)-3.55\). Shorter lists here fit generically. At \(d\ge6\) the same inequality holds without \(-3.55\) and from \(d=9\) without \(+.332\) either. For \(i=2,d\ge2\) compare \(19(.668d+.332-.001)>14.38+4.13(d+2)\).
\item
  For restricted \(t=2\) use \(19(.12)>.48\); for \(t=3,4\) off maximum use \(19(.34)>4.61,\ 19(.676)>8.74\). At maximum two attachments fix two additional positions to the nonattached designation; use \(19(.10)>4.61-7.10,\ 19(.344)>8.74-7.10\). From \(t=5\), \(19(.336t-1)>4.13t-7.78\).
\end{enumerate}

\subsubsection*{Coefficient split}

For an entered update ignore removals of its own listed tokens as usual. The outside-token coefficients are the current mass through that token times \(S_j^{l-1}\) divided by the current ceiling. Their sum is at most \(B\). The ordinary regular gain is \(.332\). At the sparse triangle and rare four-list steps use the TT and Sparse-four arguments: the four-list gains \(.34\) out of a sparse triangle and \(.188\) with bounded choices otherwise. The heavy divisor covers even the \(B\) possible token hits in the atom-unknown triangle case. Restricted exceptional gains are \(.216,.240\) with bounded choices, and exits \(.448,.424\). The new five-list gains \(.42\) out of the rare four-list, and has the smaller gain \(.276\) from a regular four-list. The six-list gains \(.30\) from the new five-list, and its exit gap is \(1.66-1.24=.42\).

For clarity, adding a token within an assignment cannot decrease \(d\): the prescribed ordinary name count only increases, the candidate atom scale \(i\) only decreases by the defining cases of Pair-types. If adding a token introduces any ordinary name it strictly increases \(d\). So a length-five extension to \(d=2\) from a regular four-list introduces \textbf{no} new ordinary name: a \(d=1\) four-list would have been special. Likewise every length-six extension to \(d=2\) is from one of the new five-lists and introduces no ordinary name. In either small-gap case each contributing assignment offers at most three slots, three internal edges, two attachments and one atom token on the visible ordinary names. Consequently the new exceptional coefficients \(z_y\) have \FitDisplay{Z=\sum_y z_y\le16,\qquad
       z_*=\max_y z_y\le 2S_j^{-1}N^{-.18}.} This is a bound \textbf{per contributing assignment} in the sum, not a bound on the number of distinct possible completions over all assignments. The latter could be large; the next argument handles the single-bit jump.

\subsubsection*{3. Do not condition on a small jump}

For one such update at length four or five, calculate \(z_y\) at the entrance and call a proposal bit \(g\) bad for this update if \(\sum_{y\in g} z_y>W_*=U^{-.05}\). No singleton extra coin is bad. Use \(h=1950\); \(hz_*\le W_*/2\). For a bad mark the sum of the products of \(z_y\) over \textbf{ordered} distinct \(h\)-tuples in the mark is at least \((W_*/2)^h\), by successively excluding earlier choices. Interchanging the sums and using the full ordinary list ceiling at order \(h\) on this same entrance gives \FitDisplay{\sum_{g\ {\rm bad}}p_g
 \le \lambda b_L S_j^{1-h} N^{-.332(h-2)}
                          (32/W_*)^h
 <\lambda N^{-350}.} Indeed \(.332(h-2)-[2.621(h-1)+.057h]/19>350\). We neither select a different assignment law nor condition any later probability on avoiding these marks.

Specifically, for this test alone use an auxiliary update which sets its bad bits to zero in the ignored-token calculation. Conditional on the entrance, its expectation differs from the full ignored-token expectation by at most \(2\lambda N^{-350}\), since the updated normalized mass is in \([0,2]\) by the entered bound and \(s_j^{-B}<2\). The auxiliary and true ignored-token computations agree unless a bad bit is actually set. Union-bound such a discrepancy over the \(<N^{20}\) short tests and all entered rounds (total at most \(N^{20}J\lambda N^{-350}\)). Use the auxiliary centered increments only in the proof for their particular tests, including the first crossing. All other observables keep their original laws. The cumulative extra drift is negligible; the old drift is \(8J\lambda(2b_H+B^2 b_L)/S_J\ll1/8\).

For these auxiliary increments the exceptional jump is at most \(2W_*\). Use \hyperref[src:Marked-pairs]{Marked-pairs} (M) on the nonbad bits; its bound only decreases on omitting terms. For example, using TT's two-part square split and reciprocal telescoping, jumps and summed variances are bounded above by \FitDisplay{\begin{aligned}
 &4B S_J^{-1}N^{-.332}+2W_* ,\\
 &192B S_J^{-1}N^{-.332}+8B^2b_L/S_J
       +3072 S_J^{-1}N^{-.18}+2048b_L/S_J.
 \end{aligned}} The same bounds work at the older exceptional steps by their bounded choices. The absence of an actual bad mark is used only \textbf{after} concentration, to identify the true outcome. At tolerance \(1/4\) the exponent exceeds \FitDisplay{\min\{N^{.332}U^{-6.230},\, U^{4.08}v,\,
                    N^{.18}U^{-2.700},\, U^{.040}\}.} Indeed \(2.621+3.561+.048=6.230\) and \(B^2 b_L/S_J<U^{-4.157}/v\). Each expression exceeds \(10^4 v\), by \(19(.332-.001)-6.230=.059\), \(19(.18-.001)-2.700=.701\) and \(v<U^{.020}\) (the last jump term allows \(U^{.05}/64\)). Thus the low union, including the restricted designation, all tests through order 1999 and prefixes, costs less than \(\exp(5000v)\).

\subsubsection*{4. Position boundary, signed and vacancy tests}

Keep the \hyperref[src:Position-induced]{Position-induced} data and \hyperref[src:Smaller-position]{Smaller-position} calculation \textbf{above} length 1999, fixing the atom, the ordinary positions and induced token set with true atom-token flag \(u\). Put \(\alpha=.14l+.645(t+u)\), noting \(K\le N^{.188},\ .14(19)>2.641\). The initial ratios from Smaller-position are below one quarter by \(t\ge999\) and \(19(.075)>.564\). For the outside-token coefficient the gain after the position count is at least \(.14+.645-.188=.597\). At length 1999 the boundary sum is at most \FitDisplay{4S_j^{-1} N^{2+.332\cdot1997-280-999(.645-.188)}
        \le 2S_j^{-1}N^{-.58}.} As before no unlisted atom index supplies a survival factor. The two high exponents \(N^{.58}U^{-6.230}\) and \(U^{4.08}v\) both exceed \((10B+40)v\). No exceptional bit deletion is used in this part.

The unit estimate retains variance and drift at most \(257b_H/S_k,\ 17b_H/S_k\) since \(B^2b_L/b_H<U^{-1.42}\). The signed proof retains its truncation and tolerance: \(2304\lambda B<1,\ \lambda N/B>N^{.39}\); the exponent at \(U^{-2.86}N\) exceeds \(N/U^{15.82}>N^{.16}\). The active bound, initial degree credit, proposal cap \(\Pi<U^{4.72}\), and signed and missed claims at \(\nu\) follow exactly as in Matching-six.

In \hyperref[src:Pair-vacancies]{Pair-vacancies} now use \(N/U^{16.75}>N^{.11}\). With the required actual one-sided degree inputs the rest of its proof applies unchanged. Optionally if \(Q=U^{-2.32}\) replaces \(U^{-2.375}\) there, take \(r_0<U^{-2.315}\) by the same recursion and use coefficient \(U^{-2.31}\) instead of \(U^{-2.36}\) on the list size. The additive and two-hole tolerances remain \(U^{-3.17}N\). This option still requires its own numerical terminal check. No raw lower test, stock or receiver condition follows from this lemma alone. \(\square\)
\subsection{Use the Secondary Incidence Sum at Height Seventeen}\label{src:Matching-seventeen}
\noindent\emph{Archival source: }\nolinkurl{proof/Matching-seventeen.md}\par\smallskip\noindent\emph{Use the secondary incidence sum at height seventeen}\par\smallskip
This is a conditional ordinary matching calibration based on \hyperref[src:Matching-eighteen]{Matching-eighteen} (M18) and \hyperref[src:Matching-nineteen]{Matching-nineteen} (MN). Retain their actual preconditions, including the two short-bridge promotions, the true compulsory role tests, prefix estimates and initial upper and lower credits, the deletion and the support assumptions for repair. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{17}\le N\le10^{8100},\quad
 v=\log N\le N^{.0011},\quad 5.95\le x\le6,\quad T=U^{-x}N/v,\\
 X\le U^{.188},\quad Y\le10^{85},\quad w=3.40,\quad
 K=\lceil100U^w\rceil<U^{3.409},\quad B=2K+2<U^{3.411}.
 \end{gathered}} Here \(\log_{10}(3808\log10)<3.95\), and \(Y\) is the true secondary and auxiliary reciprocal. The nominal and physical feasibility of these settings, signed pressures and terminal requirements remain separate.

\subsubsection*{1. Pair ceilings and the triangle cost}

Use the same schedule as M18 with \(\lambda=U^{-7.9},\ J=\lceil2.62\log U/\lambda\rceil\), \(\nu=U^{-2.61}\), \(b_H=U^{-5.35}/v\). Change \FitDisplay{b_L=U^{-12.92}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-3.60}),
 \qquad b_{\rm des}=U^{3.70}/N .} The heavy costs and weighted deletion still work: \(8X^3<U^{.60},\ 2U/T\ll U^{-3.60},\
 KX^3/T\ll1,\ BU^{-3.60}<1\). The heavy extension ratio \(U^{-3.97}\) absorbs \(B\). In MN §1 the light estimate is now \(U^{4.01}/N<b_L/8\): use \(KX^3<U^{3.973}\), \(\zeta K<2\cdot10^6\) and the true \(Y\), \(v<U^{.020}\). The fixed designated position needs only \(2YX^3/N\). For proposal survival use the actual step probability \(2XU^2/N\) in \hyperref[src:Predictable-repair]{Predictable-repair}, not its coarser \(2U^4/N\). Thus \FitDisplay{\Pi\le J\lambda U^{3.70}+2XU^2<U^{3.72}.}

Require one earlier estimate for every guest \(i\) and label \(y\) with allowed normal slot \(G_i(y)>0\): \FitDisplay{\sum_v d_v C(q_v,y)\le100 N .\quad\text{(S)}} Here the sum is over ordinary positions with secondary anchor \(q_v\), \(d_v\) counts their ordinary neighbours within the atom, and \(C\) is the actual normalized secondary tag. This is the one-bridge estimate of \hyperref[src:Late-secondary]{Late-secondary}, not an average over the matching: use weight \(d_v\le K\), total at most \(2N\) per guest, through the same stops. For nonmeeting \(q_v\) there is only the bridge in its earlier list, so under the genuine earlier public and shadow denominators the conditional mean of \(C(q_v,y)\) is at most two. The squared ranges sum to at most \(2KY^2 N\), hence the exponent at tolerance \(N\) exceeds \(N/U^{4.19}\). Meeting links contribute at most \(4q_0 KY=o(N)\) directly with \(q_0=3U^xv\). This comparison needs the earlier uniform one-bridge law at the actual \(G_i(y)>0\) and the same ordering; it is a simultaneous earlier event, not an assertion at an arbitrary unexposed or forbidden slot. If the slot vanishes the relevant ordinary pair of positions cannot be assigned.

In the sparse triple consisting of two slots and their internal physical edge, sum over the ordered edges of the specified guest. For each pair of positions use \(2X^6/N^2\) multiplied only by an actual extra secondary tag at a prescribed position, if present. This is MN's point argument, retaining that tag instead of replacing it by its maximum. There is at most one such position. Thus the total before deletion is at most \FitDisplay{\frac{2X^6}{N^2}(2N+100N+100N).} The other sparse triple fixes one position and needs only \(2YX^3/N\). This is the only change to the proof of those initial costs.

\subsubsection*{2. Low list choices}

Track all MN lists through length 1999 with slope \(.36(l-2)\) and the following exceptions: \FitDisplay{\begin{array}{c|cc}
 \text{ordinary type}&l&\alpha\\\hline
 \text{sparse triangles, rare four}&3,\ 4&.16,\ .52\\
 d=2&5,\ 6&.89,\ 1.20\\
 d=3&7,\ 8&1.61,\ 1.94\\
 d=4&9,\ 10&2.41,\ 2.75\\
 d=5&11,\ 12&3.17,\ 3.52
 \end{array}} The two restricted exceptions are \(.88\) at length five, \(1.96\) at length eight with the same name counts. The ordinary types are static by the slot criterion of M18: at length \(2d+1\) or \(2d+2\) and \(2\le d\le5\) there are too few tokens without a slot (including the previously checked \(d=2\) case). Thus the guest and status of all its exterior names are known.

With the same counts including status choices the generic initial ratios are \FitDisplay{U^{13.32+3.98t}vN^{-d+\alpha},\qquad
 U^{3.98t-6.72}N^{-(t-1-\alpha)},} using \(32Y/(KU^{3.70})<U^{-6.72}\). Here are the starting checks; fixed factors and orientations below are within the factor-four margins.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) the preceding special triangle calculation gives numerator at most \(10^5U^{14.05}v\) against \(N^{.84}\). The other triple has the \(T/N\) saving, \(2^8U^{14.43}v(T/N)\) against \(N^{.64}\). At \(l=4\) the primary bound without a secondary or the two incoming links with \(2KY<T\) give \(17(.48)>12.92-5.95+1.128+\log_U(4\cdot2^{10})\).
\item
  At \(d=2,i\le1\) a triple still fits generically. At length four use the true \(2NK\) or \(O(NK)\) counts in all three cases of Height-24-low-x7 §2, saving \textbf{two} powers versus \(NK^3\); at \(i=0\) use \(t=2\). Thus \(17(1.28-.0011)>\max(25.26-6.80,21.28)\). At length five use \(17(1.11-.0011)>
  \max(25.26-6.80,21.28-3.40)\) by the ordered-edge or fixed-attachment choice. The six-list uses the exact \(6KT\) and \(17(.80)>12.92+3.409+.380+1.692-5.95+
  \log_U(48\cdot16^4)\).
\item
  At \(i\le1,d\ge3,l=2d+2\) use the same full counts as M18: the \(i=1\) case saves two powers of \(K\) and \(N/T\), the \(i=0\) case fixes at least three positions on the unique path. It is enough to compare \(17(d-\alpha-.0011)\) with \(13.32+3.98(d+1)-6.80-5.95\) and \(13.32+3.98d-10.20\). At \(d=3,4,5\) the respective left sides exceed \(18.00,21.23,25.14\), versus maxima of \(16.49,20.47,24.45\). From \(d=6\) use \(17(.28d-.0011)\), initially \(28.5413>28.43\), with increasing slack.
\item
  At \(l=2d+1\) the named-guest ordered edge count at \(i=1\) saves two powers of \(K\), and at \(i=0\) a compulsory attachment saves one. Compare the same left sides with \(13.32+3.98(d+1)-6.80\) and \(13.32+3.98d-3.40\); the first is larger. At \(d=3,4,5\) use \(23.61>22.44,\ 27.01>26.42,\ 31.09>30.40\); from \(d=6\) use \(17(.28d+.36-.0011)\), initially \(34.6613>34.38\). The ordered-edge count is legitimate for all these \(i=1\) cases since the positions require a slot and there are at most \(t\) slots and one attachment.
\item
  For \(l=2d\) the \(i=1\) slot is compulsory at \(d\ge3\) and saves one power; \(17(.28d+.72-.0011)>
  13.32+3.98(d+1)-3.40\), starting at \(d=3\). The \(i=0\) numerator uses only \(t=d\). At shorter lengths use \(17(.28d+1.08-.0011)>
  13.32+3.98(d+1)\). For \(i=2,d\ge3\) use \(17(.64d+.36-.0011)>
  13.32+3.98(d+2)\); at \(d=2,i=2,l=3\) summing the ordered-edge choices over all atoms saves at least one power as in M18.
\item
  For the restricted \(t=2\) use \(17(.12)>1.24\). At \(t=3,l=7\) an attachment is compulsory and independent of the designation: \(17(.20)>5.22-3.4\); shorter lengths use \(17(.56)>5.22\). At \(t\ge4,l=2t+1\) save one position in the same way, using \(17(.28t-.64)>3.98t-6.72-3.40\). At shorter lengths use \(17(.28t-.28)>3.98t-6.72\). At full length the two attachments prescribe two positions; these suffice at \(t=3\), since \(17(.04)>5.22-6.80\), and from \(t=5\), since \(17(.28t-1)>3.98t-6.72-6.80\). At \(t=4\) also fix a third position on their path as in M18. The nonattached designation is a \textbf{leaf} by \hyperref[src:Path-tilt]{Path-tilt} §1, not an interior position on that path. Thus \(17(.12)>9.20-10.20\).
\end{itemize}

\subsubsection*{3. Entered changes}

The rare four-list gains \(.36\) out of the sparse triangle and \(.16\) otherwise with bounded choices. The two restricted gains are \(.16,.16\) with exits \(.56,.56\). At each ordinary exception from length five up to twelve, adding a new ordinary name would increase \(d\). At the odd lengths the gain out of the smaller-\(d\) maximum is respectively \(.37,.41,.47,.42\); at the even lengths there is no smaller-\(d\) source. All remaining incoming gains for these exceptions are at least \(.17\), with no new ordinary name. All exits to regular lists meet the ordinary slope, including \(3.96-3.52=.44\). For an exceptional coefficient with no new name, the sum \(Z\) still costs at most 16 per contributing unit: at most six slots, five internal edges, two attachments and one atom token. This uses the actual forest rather than the number of possible pairs on the labels.

Use MN §3 at these eight extensions. Now \(1950z_*\le3900U^{2.621}N^{-.16}<U^{-.05}/2\), and \FitDisplay{.36(1950-2)-[2.621(1950-1)+.057(1950)]/17>350 .} At most \(N^{32}\) affected tests suffice, including all short prefixes of lists, so the actual discrepancy probability is negligible by the same entered union. The two-part jump and variance formulas use \(.36,.16\) and \(B^2 b_L/S_J<U^{-3.477}/v\). In the exceptional variance term one can pay \(U^{2.665}\) rather than \(U^{2.700}\): \(2.621+\log_U(10^7)<2.665\), where \(10^7\) covers \(3072\), Bernstein at \(1/4\), and the four-way split. Thus the exponent is above \FitDisplay{\min\{N^{.36}U^{-6.080},\, U^{3.42}v,\,
                     N^{.16}U^{-2.665},\,U^{.040}\}.} The two \(N\)-powers above \(v\) have additional powers \(.0213,.0363\) of \(U\); the actual finite \(v\) still pays the other terms. In particular each exceeds \(10^4v\).

Above length 1999 take \(\alpha=.156l+.65(t+u)\) in MN's fixed-position proof. Now \(K\le N^{.201}\), \(17(.156)>2.641\), \(t-\alpha\ge .038t-.962\) and \(17(.038)>.564\), so both initial costs fit at \(t\ge999\). Use \(.156+.65-.201=.605\) and \(2+.36(1997)-312-999(.65-.201)<-39\). The high exponents \(N^{.60}U^{-6.080}\) and \(U^{3.42}v\) exceed \((10B+40)v\).

Finally \(B^2 b_L/b_H<U^{-.748}\), keeping the unit bounds at \(257b_H/S_k,\ 17b_H/S_k\). Use \(\lambda N/B>N^{.33}\), \(2304\lambda B<1\) in the signed truncation. At \(U^{-2.86}N\) use \(N/U^{15.82}>N^{.06}\); in Pair-vacancies use \(N/U^{16.75}>N^{.014}\). This proves the same signed, weighted-support, missed, proposal and vacancy implications under the separate degree and payment assumptions. \(\square\)
\subsection{Ordinary Matching for the Two-hole Comparison}\label{src:Matching-six}
\noindent\emph{Archival source: }\nolinkurl{proof/Matching-six.md}\par\smallskip\noindent\emph{Ordinary matching for the two-hole comparison}\par\smallskip
Use the genuine assignment and weighted-support hypotheses of \hyperref[src:Height-24-low-x7]{Height-24-low-x7} (HL), including the actual Short-bridges canopy, separated opportunities, earlier link and degree caps and uniform continuation tests. Here these are inputs, as are the initial pressures, the paid structural and geometric charges and the receiver opportunities. This lemma makes \textbf{no} inference of an unfilled-graph lower bound, a terminal stock or a sharper repair law. It supplies the conditional matching and the entered estimates needed by \hyperref[src:Pair-vacancies]{Pair-vacancies}.

Suppose \FitDisplay{\begin{gathered}
 U=10^{224},\qquad U^{22}\le N\le10^{8100},\quad
 v=\log N\le N^{.0009},\quad x=6,\quad T=U^{-6}N/v,\\
 4.00\le w\le4.12,\quad K=\lceil100U^w\rceil<U^{4.129},
 \quad B=2K+2<U^{4.131},\qquad
 X\le U^{.188},\quad Y\le10^{105}.
 \end{gathered}} Indeed \(\log_{10}(4928\log10)<4.06\). Use \(Y\) for the true reciprocal on the three auxiliary physical colors; a larger envelope used to absorb other structural terms need not obey this inequality.

\subsubsection*{1. Actual rates and pairs}

Keep the ordinary and restricted tests with their actual token and support definitions, localized heavy test and negligible subweight deletion without renormalizing. Use \FitDisplay{\begin{gathered}
 b_H=U^{-5.35}/v,\qquad b_L=U^{-15.56}/v,\qquad
 b^{\rm H}_{(i,y),yz}=b_H\min(1,m_i(z)/T+U^{-4.8}),\\
 \lambda=U^{-7.9},\qquad S_0=1,\qquad
 \beta_j=U^{-2.65} S_j^{-.82},\qquad
 S_{j+1}=S_j(1-\lambda(1+\beta_j)),\\
 J=\lceil2.62\log U/\lambda\rceil,\qquad
 \nu=U^{-2.61}.
 \end{gathered}} Then \(U^{2.62}\le S_J^{-1}<U^{2.621},\ \beta_j<U^{-.50},\
J\lambda<U^{.02},\ s_j^{-B}<2\) by the deterministic argument of Pair-vacancies with \(s_j=S_{j+1}/S_j\).

The initial heavy estimate is strict by the same \(2X^3(m_i(z)+2U)/N\) bound, since \(8X^3<U^{.65}\) and \(2U/T\ll U^{-4.8}\). Also \(KX^3/T\ll1\), and the \(500v+2\) weighted support cutoff, \(N^{-400}\) deletion allowance and \(1020v b_H/S_k\) unit jump from Low-height-credits apply; the support sum only improves because \(B U^{-4.8}<1\). An extension through a localized heavy pair has the beneficial factor \(U^{-5.41}\), absorbing the \(B\) possible atom tokens. Keep the designated endpoint pair ceiling \(U^{4.70}/N\).

For ordinary light pairs use \FitDisplay{U^{6.31}/N+U^{24}/N^2<b_L/8 .} Indeed with the same all-orders upper \(2YX^{3t}/N^t\) and at most one extra tag the three-label wedge contributes at most \(128KY X^9/N<U^{6.30}/N\): \(4.129+105/224+1.692+\log_U128<6.30\). The other leading terms are below \(U^{5.75}/N\) together, using \(32KY(X^3+X^6)\), and the remaining old \(1/N^2\) numerators at most \(U^{24}\). This gives the pair comparison even allowing \(v\le8100\log10<U^{.020}\). The bounds precede any nonnegative deletion.

\subsubsection*{2. Low lists}

Use the usual \(S_j^{l-1}\) weighting on the size-\(l\) lists. Keep all low lists through length 99 with ordinary ceiling \(b_L N^{-\alpha}\), restricted ceiling \(U^{4.70}N^{-1-\alpha}\), and \FitDisplay{\alpha=.312(l-2)} except for the two sparse triangle types at \(.18\), the rare four-list at \(.50\), and the two restricted exceptions at \(.88,1.84\). All these families are the static ones of HL and its predecessors.

With \(t\) new labels, \(i\) the atom-count exponent and \(d=t-i\) on the ordinary side, the generic ratios are at most \FitDisplay{U^{16.05+4.70t}v N^{-d+\alpha},
      \qquad U^{4.70t-8.20}N^{-(t-1-\alpha)}} respectively. Indeed \(32Y<U^{.48}\), \(16KX^3<U^{4.70}\), and \(32Y/(KU^{4.70})<U^{-8.20}\). These bounds include the possible label status sets as in Two-triangles. We give the low-order checks, with all ratios below a quarter.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\), one forced position or the \(2N\) ordered edges in the named guest gives the sparse numerator \(2^8 U^{17.17} v\) against \(N^{.82}\). The other cases gain \(T/N\) against \(N^{.688}\). At \(l=4\) the primary estimate without a secondary factor and the \(2KY<T\) incoming estimate give \(2^{10}U^{10.69}N^{-.50}\), using \(15.56-6+6(.188)=10.688\).
\item
  For \(d=2,\ i\le1\) through size four the generic comparison suffices now: \(22(1.376-.0009)>16.05+3(4.70)=30.15\). For five and six use the true \(4NK\), one fixed site or \(6KT\) counts as in HL: \FitDisplay{22(1.064-.0009)>30.15-8,\qquad
   22(.752)>30.15-8-6+\log_U24 .} On two labels the first right side also exceeds \(16.05+2(4.70)-4\).
\item
  At \(3\le d\le5,\ i\le1,\ l=2d+2\), two position savings and, at \(i=1\), the incident \(T/N\) give the worst comparison \(22(1.128-.0009)>30.15-8\). At \(d=3,l=7\) the named guest saves a factor \(K\) at \(i=1\), giving \(22(1.44-.0009)>34.85-4\); the \(i=0\) numerator uses at most \(30.15\). At smaller lengths compare \(22(1.752-.0009)>34.85\). For \(d=4,5,\ l\le2d+1\) use \(22(.376d+.312-.0009)>16.05+4.70(d+1)\); from \(d=6\) omit \(+.312\) to cover all lengths. For \(i=2,\ d\ge2\), \(d-\alpha\ge.688d+.312\) gives the result against \(16.05+4.70(d+2)\).
\item
  For restricted \(t=2\) use \(22(.12)>1.20\); for \(t=3\) off maximum \(22(.44)>5.90\), and on maximum save the two prescribed attachment positions, \(22(.16)>5.90-8\). For \(t\ge4\) use \(22(.376t-1)>4.70t-8.20\).
\end{itemize}

\subsubsection*{3. Propagation and the high boundary}

The ordinary rare four-list gap from a sparse triangle is \(.32>.312\), and from a usual triangle \(.188\) with at most four completions as in Sparse-four. Its ordinary outgoing gap is \(.436\). The restricted incoming gaps are \(.256,.28\), also with the same fixed completion bounds, and the outgoing gaps are \(.368,.344\). Use \(.18\) in the sparse part of the same two-piece estimate; the heavy divisor above pays the one exceptional atom-token count. There is no unbounded-choice step with just a sparse gain.

The drift \(8J\lambda(2b_H+B^2b_L)/S_J<1/8\) and \(B^2 b_L/S_J<U^{-4.677}/v\). Thus by the same normalized two-part jumps, (M) variance and reciprocal telescoping, the Bernstein exponent at tolerance \(1/4\) exceeds \FitDisplay{\min\{ N^{.312}U^{-6.800},\, U^{4.60}v,\,
                        N^{.18}U^{-2.700}\}.} Indeed \(2.621+4.131+.048=6.800\). Use \(22(.312-.0009)-6.800=.0442\) and \(22(.18-.0009)-2.700=1.2402\), paying the polynomial union. For the boundary and all higher lengths invoke \hyperref[src:Smaller-position]{Smaller-position}: the entrance ceiling at 99 uses \(.312\cdot97\), \(K\le N^{.203},\ 2.641<.14(22)\), and \(22(.58-.001)-6.800=5.938\). Thus the high union also holds on the original stopped run.

\subsubsection*{4. Degree, signed and proposal conclusions}

Use the actual unit proof with variance and drift at most \(257 b_H/S_k,\ 17 b_H/S_k\), since \(B^2 b_L/b_H<U^{-1.948}\). At \(\beta_k/64\) the variance and jump ratios are at least \FitDisplay{\frac{v}{4096\cdot257}U^{.05} S_k^{-.64},
 \qquad
 \frac{v}{64}U^{5.35-.04-2.65-.18(2.621)}.} The same started-round estimates give degree change at most \(\beta_j/8\) at good entrances. Thus after including the initial deleted subweight in the deficit, the credit changes required by Pair-vacancies hold including the lower credit where separately supplied at entry. For physical pairs use the actual light bound \(b_L/S_j\), not the heavy one.

Thin-signed-exposure gives the same signed jumps and variances: \(2304\lambda B<1,\ \lambda N/B>N^{.45}\). At tolerance \(U^{-2.86}N\) the exponent exceeds \(N/U^{15.82}>N^{.28}\). The discounted active comparison still gives \(H_k\le5S_k N\). The signed drift is below \(\nu N/10\), from \(\beta_0/\nu=U^{-.04}\), \(B\lambda/\nu<U^{-1.159}\), \(b_H/(S_J\nu)<U^{-.119}/v\) and the same \(176J\lambda^2\) allowance. Also \(10U^{-2.62}<\nu/10\). The true signed and missed tolerance \(\nu\) therefore holds, including the fixed translated subsets needed by any verified weighted receiver. Retain the actual paired cap with \(\Pi<U^{4.72}\) from the designated ceiling and proposal survival. No \(N^{.3}\) comparison or replacement of the real reserve opportunity law is being used. \(\square\)
\subsection{Two-hole Ordinary Matching with Shorter Atoms}\label{src:Matching-twenty-one}
\noindent\emph{Archival source: }\nolinkurl{proof/Matching-twenty-one.md}\par\smallskip\noindent\emph{Two-hole ordinary matching with shorter atoms}\par\smallskip
Use the actual conditional setup, ordered stops and tests of \hyperref[src:Matching-six]{Matching-six}, replacing its height and ordinary rank only as follows: \FitDisplay{U=10^{224},\quad U^{21}\le N\le10^{8100},\quad
 v=\log N\le N^{.0009},\quad T=U^{-6}N/v,
 \quad X\le U^{.188},\quad Y\le10^{105},\quad w=4.00 .} Here \(\log_{10}(4704\log 10)<4.04\). As there the genuine Y bound is on the extra physical tag of the assignment law, and the actual earlier exposures, Short-bridges, upper and lower pressures including their exceptional costs, repair opportunities and all terminal comparisons are separate hypotheses. In particular a numerical lower degree bound is not inferred from an upper credit.

\subsubsection*{1. Pairs and ordinary rates}

Use \(K=\lceil100U^4\rceil<U^{4.009}\) and \(B=2K+2<U^{4.011}\). Keep the actual clocks and localized heavy ceiling of Matching-six §1, changing \(b_L=U^{-14.74}/v\). The divisor through a localized heavy pair is now \(U^{-4.59}\), still absorbing the \(B\) choices. The wedge numerator \(128KYX^9<U^{6.18}\); the other leading terms sum to less than \(U^{5.63}\) by the same \(32KY(X^3+X^6)\) estimate. Thus the ordinary light pair bound \FitDisplay{U^{6.19}/N+U^{24}/N^2<b_L/8} holds even with \(v\le8100\log10<U^{.020}\). Use the same designated pair ceiling \(U^{4.70}/N\), weighted support cutoff and negligible initial deletion; the heavy and support checks \(2U/T\ll U^{-4.8}\), \(KX^3/T\ll1\) are unchanged.

Use all low lists through length 99 with common slope \(.321\), the two sparse triangles at \(.175\), the rare four-list at \(.51\), restricted five/eight-lists at \(.88,1.84\). Use the static support subsets as before, without conditioning the starting masses on later success.

\subsubsection*{2. Starting counts}

In the notation of Matching-six §2 the generic ratios are \FitDisplay{U^{15.22+4.58t}vN^{-d+\alpha},
      \qquad U^{4.58t-8.20}N^{-(t-1-\alpha)} .} Indeed \(32Y<U^{.48}\), \(16KX^3<U^{4.58}\) and \(32Y/(K U^{4.70})<U^{-8.20}\). The following comparisons include the initial quarter margin and the same status and orientation counts.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) use the sparse numerator \(2^8U^{16.35}v\) against \(N^{.825}\), from the forced position or fixed guest internal edge. Other triples gain \(T/N\) against \(N^{.679}\). At length four the no-secondary primary incident count or \(2KY<T\) incoming estimate gives \(2^{10}U^{9.87}\) against \(N^{.49}\).
\item
  For \(d=2,\ i\le1,\ l\le3\) the generic comparison holds; at four use \hyperref[src:Height-24-low-x7]{Height-24-low-x7} §2's \(O(NK)\) count when \(i=1\). Namely a slot fixes the guest and one uses the forced attachment or an ordered internal edge. With no slot the two attachments fix the two distinct positions in the unique possible connecting atom per guest. Even one saved \(K\) suffices: \(21(1.358-.0009)>28.96-4\), and \(i=0\) costs at most \(24.38\). At lengths five and six use the same \(4NK\), fixed two-label attachment and \(6KT\): \FitDisplay{21(1.037-.0009)>28.96-8,\qquad
     21(.716)>28.96-8-6+\log_U24 .}
\item
  For \(3\le d\le6,\ i\le1\) at full length \(2d+2\) use the two fixed positions and the further \(T/N\) at \(i=1\); \(21(1.074-.0009)>28.96-8\) and later slack increases. At \(d=3,l=7,i=1,t=4\) the mandatory slot and internal edge give \(2\sum_A|A|^3\le2NK^2\) in the fixed guest, as in \hyperref[src:Height-23-low-x7]{Height-23-low-x7}. Thus \(21(1.395-.0009)>33.54-8\); at \(i=0\) compare to \(28.96\). At lengths through six compare \(21(1.716-.0009)>33.54\). At \(d=4,l=9,i=1\) the compulsory slot saves a \(K\), since one sums the fifth powers of atom orders in one guest. Thus \(21(1.753-.0009)>38.12-4\); the \(i=0\) numerator is smaller. For \(d=4,l\le8\) and \(d=5,6,l\le2d+1\) the generic bounds suffice. From \(d=7\) use \(21(.358d-.0009)>15.22+4.58(d+1)\). For \(i=2,\ d\ge2\) use \(d-\alpha\ge.679d+.321\).
\item
  The restricted \(t=2,3,4\) comparisons through nonmaximal length, and \(t=2\) at maximum, use \(21(.12)>.96,\ 21(.395)>5.54,\ 21(.753)>10.12\). For the maximum lengths at \(t=3,4\) save both forced positions, using \(21(.16)>5.54-8,\ 21(.432)>10.12-8\). From \(t=5\), \(21(.358t-1)>4.58t-8.20\).
\end{itemize}

\subsubsection*{3. Entered process}

The rare four-list gains \(.335>.321\) from a sparse triangle, \(.189>.175\) with at most four options from a usual triangle, and exits with gap \(.453\). The two restricted exceptions have incoming gaps \(.238,.235\) and outgoing gaps \(.404,.407\). Thus use the same two-part trajectory estimate with sparse gain \(.175\). Here \(B^2b_L/S_J<U^{-4.097}/v\); in particular \(8J\lambda(2b_H+B^2b_L)/S_J<1/8\). The low-list Bernstein exponent at tolerance \(1/4\) exceeds \FitDisplay{\min\{N^{.321}U^{-6.680},\ U^{4.03}v,\
                         N^{.175}U^{-2.700}\}} with the last term only where needed. Indeed \(2.621+4.011+.048=6.680\) and the two \(N\)-powers after division by \(v\) gain at least \(21(.321-.0009)-6.680=.0421\) and \(21(.175-.0009)-2.700=.9561\) in powers of \(U\).

Use the actual variance in \hyperref[src:Smaller-position]{Smaller-position} at the changed \(B^2 b_L/S_J\) ceiling, so its second Bernstein term likewise becomes \(U^{4.03}v\). This exceeds \((10B+40)v\). All other high conditions hold directly: \(K\le N^{.203}\), \(2.641<.14(21)\), and \(21(.58-.001)-6.680=5.479\). In particular the same length-99 crossing and all position-fixed extensions hold.

Finally \(B^2b_L/b_H<U^{-1.368}\); the variance and drift constants \(257,17\) of Matching-six §4 still apply to the same clock. The signed auxiliary truncation has \(\lambda N/B>N^{.43}\), with centered exponent at \(U^{-2.86}N\) now \(>N/U^{15.82}>N^{.24}\). Hence all the degree, signed, active, weighted missed and true proposal bounds hold, including the actual light rate \(b_L/S_j\) needed for Pair-vacancies. No actual vacancy, mixed entrance or chronological repair statement is assumed as a consequence of the ordinary signed estimate. \(\square\)
\subsection{Height 20: Ordinary and Two-hole Matching Inputs at X=6}\label{src:Matching-twenty}
\noindent\emph{Archival source: }\nolinkurl{proof/Matching-twenty.md}\par\smallskip\noindent\emph{Height 20: ordinary and two-hole matching inputs at x=6}\par\smallskip
Use the actual conditional setup of \hyperref[src:Matching-six]{Matching-six} and \hyperref[src:Matching-twenty-one]{Matching-twenty-one}, including Short-bridges, the genuine all-orders law, pre-deletion with no renormalization, prescribed tests and the earlier link and degree stops. Use \FitDisplay{U=10^{224},\quad U^{20}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-6}N/v,\quad X\le U^{.188}.} Here \(\log_{10}(4480\log 10)<4.02<4.48\). The two rows below are independent options. A smaller \(Y\) in row B must be the \textbf{true} auxiliary reciprocal; neither ordinary matching nor this calculation verifies that physical offer on any branch. In particular do not extrapolate the S color law from it. Geometry, deterministic prices, measured raw and signed degree inputs, repair and terminal proofs remain separate.

\subsubsection*{1. Clocks, cutoffs and pair starts}

Keep Matching-six's full schedule \FitDisplay{b_H=U^{-5.35}/v,\quad \lambda=U^{-7.9},\quad
 \beta_j=U^{-2.65}S_j^{-.82},\quad
 J=\lceil2.62\log U/\lambda\rceil,\quad S_J^{-1}<U^{2.621},
 \quad\nu=U^{-2.61}} with the exact local heavy multiplier \(\min(1,m_i(z)/T+U^{-4.8})\). Write \(K=\lceil100U^w\rceil\), \(B=2K+2\). Use: \FitDisplay{\begin{array}{c|c|c|c|c|c|c}
  &w&Y\text{ at most}&K\text{ below}&B\text{ below}& b_L v&
                    \text{leading light sum below}\\ \hline
 A&3.77&10^{105}&U^{3.779}&U^{3.781}&U^{-14.02}&U^{5.952}/N\\
 B&3.78&10^{100}&U^{3.789}&U^{3.791}&U^{-14.03}&U^{5.941}/N
 \end{array}} Both keep the starting heavy and support-cutoff margins \(8X^3<U^{.65}\), \(2U/T\ll U^{-4.8}\), \(KX^3/T\ll1\).

In the ordinary point law use \(2YX^{3t}/N^t\), omitting \(Y\) when no prescribed position pays the extra secondary tag. With the exact leading \(128KYX^9/N\) and the smaller \(32KY(X^3+X^6)/N\) terms of Height-26-low-x8 §1, both displayed leading light bounds follow. For example the leading exponent before adding the smaller terms is less than \(5.950\) in A and \(5.937\) in B. The remaining light terms are at most \(U^{24}/N^2\). Taking \(v\le8100\log10<U^{.020}\) gives a total below \(b_L/8\) in each row. The heavy extension ratios \(b_L/(b_HU^{-4.8})\) are \(U^{-3.87}\) and \(U^{-3.88}\), respectively, absorbing all \(B\) choices. Keep the designated pair ceiling \(U^{4.70}/N\).

\subsubsection*{2. Initial low hierarchy}

Use ordinary ceiling \(b_LN^{-\alpha}\), restricted ceiling \(U^{4.70}N^{-1-\alpha}\), and through length 99 take slope \(.325\), except \(.195\) for the two sparse triangles, \(.525\) for the rare four-list, and \(.88,1.90\) in the restricted five/eight-lists. Write \(t\) for the prescribed new labels, \(N^i\) for the atom-count scale, and \(d=t-i\).

The common ordinary and restricted generic ratios are at most \FitDisplay{U^{14.50+4.360t}v N^{-d+\alpha},\qquad
 U^{4.360t-7.98}N^{-(t-1-\alpha)}.} Indeed \(32Y/(b_L v)<U^{14.50}\), \(16KX^3<U^{4.360}\) and \(32Y/(KU^{4.70})<U^{-7.98}\) separately in the two rows. These include the same status counts as before.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) the sparse numerator \(2^8U^{15.63}v\) faces \(N^{.805}\), from the named guest's ordered internal edges or the smaller forced-position case. The other triple retains \(T/N\) and denominator \(N^{.675}\). At \(l=4\) the true primary incident-order count with no secondary tag, or \(2KY<T\) for the secondary, gives \(2^{10}U^{9.16}\) against \(N^{.475}\).
\item
  At \(d=2,l\le3\) the generic bound suffices. At \(l=4,i=1\) use the \(O(NK)\) count of \hyperref[src:Height-24-low-x7]{Height-24-low-x7} §2 in its three cases; at \(i=0\) use \(t=2\). At \(l=5\) the earlier anchored or ordered-wedge counts give \(20(1.025-.001)>27.58-7.54\). At \(l=6\) keep the \textbf{exact} \(6KT\) incident-order bound, not a power substitution for the saved two \(K\)'s. Together with \(2YX^9/N^3\) and at most \(16^4\) status choices, the resulting ratio is \FitDisplay{(12\cdot16^4) K Y X^9 (b_L v)^{-1}
                             U^{-6}N^{-.700}.} The numerator exponent on \(U\) is below \(13.987\) in either row: respectively \(3.779+.46875+1.692+14.02-6+\log_U(12\cdot16^4)\) or \(3.789+100/224+1.692+14.03-6+\log_U(12\cdot16^4)\). This is below a quarter even at \(N=U^{20}\).
\item
  At full lengths \(l=2d+2\), for \(3\le d\le7,\ i\le1\), retain the two forced-position savings and the additional \(T/N\) when \(i=1\). The same actual counting argument of Height-24-low-x7 has no dependence on \(d\le6\). At \(d=3\) compare \(20(1.050-.001)>27.58-7.54\), with increasing slack for larger \(d\). At \(d=3,l=7,i=1,t=4\) retain the mandatory slot and internal edge, hence at most \(2NK^2\) choices in the guest as in Height-23-low-x7. At \(i=0,t=3\), the atom list already costs \(O(1)\) per status, and one attachment must occur: three slots, two internal edges and the atom token are only six tokens. An attachment fixes a position inside its candidate atom, saving \(K\) again. The comparisons are \(20(1.375-.001)>31.94-7.54\) and \(20(1.375-.001)>27.58-3.77\), respectively. Shorter \(d=3\) lists fit generically. At \(d=4,l=9,i=1\), the compulsory named-guest slot saves \(K\); \(20(1.725-.001)>36.30-3.77\). At \(i=0\) use \(31.94\). The remaining \(d=4,l\le8\) and \(d=5,6,7,l\le2d+1\) fit generically. For \(d\ge8\) use \(20(.350d-.001)>14.50+4.360(d+1)\). At \(i=2,d\ge2\) use \(d-\alpha\ge.675d+.325\).
\item
  For restricted \(t=2,3,4\) off their largest lengths use \(20(.12)>.74,\ 20(.375)>5.10,\ 20(.725)>9.46\). Include the \(t=2\) maximum in its first comparison. For \(t=3,4\) at maximum length, the two fixed attachments are distinct from the designation; use \(20(.10)>5.10-7.54,\ 20(.40)>9.46-7.54\). From \(t=5\) use \(20(.350t-1)>4.360t-7.98\).
\end{itemize}

All these strict starting margins pay the factor four and fixed orientation/status allowances, before any deletions.

\subsubsection*{3. Propagation, high lists and signed tests}

The rare four-list gains \(.330>.325\) from a sparse triangle and \(.200>.195\) from a usual one with its at most four options. Its outgoing ordinary gap is \(.450\). The restricted incoming gaps are \(.230,.275\), with outgoing ordinary gaps \(.420,.375\). Thus use sparse gap \(.195\) and the usual two-part calculation. In both rows \FitDisplay{B^2 b_L/S_J<U^{-3.827}/v,\qquad
       8J\lambda(2b_H+B^2 b_L)/S_J<1/8.} The low-list Bernstein exponent at \(1/4\) exceeds \FitDisplay{\min\{N^{.325}U^{-6.460},\ U^{3.80}v,\
                         N^{.195}U^{-2.700}\}.} The respective \(N\)-powers divided by \(v\) retain margins \(20(.325-.001)-6.460=.020\) and \(20(.195-.001)-2.700=1.18\).

For the high tests use the same calculations as \hyperref[src:Smaller-position]{Smaller-position} at the actual light variance. Its second Bernstein term can be weakened to \(U^{3.80}v\) since the term \(8B^2b_L/S_J\) is at most \(8U^{-3.827}/v\). It still exceeds the needed \((10B+40)v\) union. The first term keeps exponent at least \(20(.58-.001)-6.460=5.12\) above \(v\); the other conditions are \(K\le N^{.203}\), \(2.641\le.14(20)\) and \(\alpha\le .335\cdot97\) at length 99. Therefore use exactly its original boundary and closures, with no factor of survival for an unlisted atom index.

Finally \(B^2 b_L/b_H<U^{-1.098}\) keeps the previous exact unit variance and drift \(257 b_H/S_k,\ 17 b_H/S_k\). The Thin-signed-exposure truncation has \(\lambda N/B>N^{.41}\), \(2304\lambda B<1\); the signed exponent at tolerance \(U^{-2.86}N\) exceeds \(N/U^{15.82}>N^{.20}\). The active-support and signed-drift estimates and the proposal cap are otherwise unchanged from Matching-six. Thus both rows give the actual light-pair rate and, given the independently supplied lower pressure at entry, the credit interface for \hyperref[src:Pair-vacancies]{Pair-vacancies}. Neither an actual raw-spending bound nor a common cutoff is asserted by these matching inputs alone. \(\square\)
\subsection{Paired Public Protections on One Class of Path Rows}\label{src:Mate-pilots}
\noindent\emph{Archival source: }\nolinkurl{proof/Mate-pilots.md}\par\smallskip\noindent\emph{Paired public protections on one class of path rows}\par\smallskip
This is a \textbf{P-only pilot and exposure} lemma. Assume all the exposure, color feasibility and incidence hypotheses of the chosen height, including its actual hub laws, pressure estimates and resource use. We establish the changes to public tests for the following coupling; we do not infer the new mask forecasts of later path stages from the former independent law.

Predetermine a partial matching of host names before the protections are exposed; write \(\bar u\) for a mate when it exists. In a prescribed class \(J_0\) of selected path guests, use a single raw protected-slot Bernoulli of the stipulated marginal at \(u,\bar u\) in each row \(i\in J_0\). Require the two stipulated marginals to agree. The same assertion permits identifying their coarse Bernoulli and retaining independent subcolors conditionally on it. Use independent variables on different blocks, including all other rows' individual coordinates and all physical coordinates. Do \textbf{not} identify final slot colors, assignment slots, pin winners, or later trimming coins. A paired pair of slots still consists of two distinct resources. Require the one-slot conditional color and entry intensities of the actual law, as in Weighted-projection; the one-entry predictor must read only the slot and the physical protection at that entry. In particular this applies to masks chosen from fixed occupancies and margins, not to a post hoc conditioning of the drawing on a successful parity or assignment.

\subsubsection*{1. Separate the relevant names}

Add all host mates as \emph{named} forbidden pairs to each of \(Q_p,Q_0,Q_1\) from the start. This addition is \textbf{not} an edge in the hub-incidence graph or a change to the actual merge algorithm. In every public \textbf{ordinary} list demand the same fixed-name separations as previously, now including this addition. Disallow the mate pair as the physical address of a pin at the outset, and suppress ordinary physical tags on such pairs. They are a public physical ban, not an erasure of the underlying raw physical graph. The existing geometric vetoes on normal assignments, independent repair supports and anchor histories then apply literally. Add one partner to the sparse charged sets, including initial pin omissions, physical comparison-only discards, A/repair means, omitted labels at the first free-pin position and at earlier placements, and opposite-boundary exclusions. The powers \(V,V_b,R_h\) used in the geometry have this slack: initial host-host degree is increased by at most one, the incidence and multiplicity caps are unchanged, and any step with \(j\) earlier labels adds at most \(j\) labels. Hub placements precede this change and there is no demand that the set of all old images of one guest be pairwise nonmates. Directly paid skeleton edges may still be mate pairs. If the matching of names is fixed after hub placement, condition on these placements and the fixed matching before the first raw trial.

This rule is a local one: it does not demand that the entire set of final ordinary images in a guest be pairwise nonmates. For example, in a guest-variable comparison the normal physical test at \(y,z\) can require the two slot factors at \(y,z\) only off mates; fixed single-slot tests are unchanged. In a traversal the relevant fixed names are the usual earlier and prescribed labels on one atom; separated fixed names or the original point upper bound and zero on an illegal assignment suffice as before.

\subsubsection*{2. Raw means}

Use the public list inventory of Public-tests, with the slot bit as just defined. The one-resource mean keeps its value. For a fixed slot the physical sources are distinct; only its own slot mark has been duplicated. For a fixed nonmate physical pair its two potential slot targets are distinct and not a coupled block; per-resource predictors remain affine in the incident-entry sum. Individual entry means use one slot and one physical variable, still independent. For a list summand the nonraw addresses are still stars with a common variable name.

\begin{itemize}
\tightlist
\item
  With variable host \(u\), a slot resource at \(u\) can see its own protected bit and incident physical protections. A physical factor at \(xu\) can see its own physical bits and slot protections at \(u\) or \(x\). In a product using \(xu,zu\), a \textbf{new} coincidence between two formerly distinct slot bits would require that some two labels in \(\{u,x,z\}\) be mates. The fixed labels are not mates; \(u=\bar x,\bar z\) are omitted by the physical bans. Likewise in a slot-physical comparison any new coincidence requires \(u=\bar x\), already omitted. On a mixed list involving a pin, read it at its slot as before. If a raw physical multiplier is tested as well, the old nonadjacency argument uses independent physical variables and is unchanged.
\item
  With variable guest \(i\), the slots queried at fixed distinct host labels of an ordinary product are at nonmates, including the incoming extra-slot test and the final guest averages after (DS). The physical partners of their predictors have not been coupled. The \(P^2\) overlap estimate therefore applies with exactly its prior single-summand oscillations. The common-variable raw pilot bias, including a normalized pin, is the old one.
\item
  For the special P tests, a normal slot at \((i,y)\) times the raw physical bit at \(vy\) still uses disjoint bits when \(v\) is not a hub of \(i\). For the column with normal endpoint at \(v\) and requested raw protected-slot bits at labels \(B\), collapse repeated blocks before multiplication. If the row is in \(J_0\) and \(B\) meets the block of \(v\), the product with the normal slot is exactly \textbf{zero}, since that raw bit protects the slot from normal use. This is a zero test, not a predictive average with one factor removed. Otherwise use the ordinary prediction times the genuine disjoint raw factors, one per distinct block. Thus the column's raw factor on the nonzero rows has expected value \(p_i^{b_i}\) for row-constant protection probability \(p_i\) and number \(b_i\) of distinct requested blocks. For independent non-\(J_0\) rows use singleton blocks in both rules. This is a statement about the raw and fractional normal terms only; any proposed post-bulk mask test, changed endpoint, or actual parity survivor must still be checked in the path transfer. If a preliminary ordinary support term at a mate pair is discarded rather than tested, its lost share has the preceding one-partner bound.
\end{itemize}

These are claims about means in each \textbf{individual summand}. They do not require independence at different values of a variable name. For the full-sum bounded-differences calculation, first use the oscillations at separate raw addresses in Direct-side-roots §2. In a coupled block telescope through the two addresses, bounding the new oscillation by the sum of their bounds, hence at most doubling the sum of squared bounds. The estimates are pointwise even on intermediate configurations: use the original affine one-resource predictor on the two raw coordinates separately. Alternatively couple the two Bernoulli draws and bound each term directly by the sum of its single-coordinate moduli. In a read-count calculation the read bound for the raw layer at most doubles. Requiring both members of a raw block in a pure Bernoulli test uses its once-collapsed value; for instance a sum over the variable site of paired products at fixed guests is a sum of independent contributions over disjoint matching blocks, each of size at most two. Charge the factor two also in that raw-only variance proxy. The raw exponential comparisons of Indexed-drift have room for this constant at their stated orders.

\subsubsection*{3. Subsequent stages}

After the raw arrays are fixed, pilot trials are still independent, with their original conditional means and clipped or erased comparison. Their resource incidences have not been identified. Hence the one-ended predictor argument, conditional merge estimates, centered and stopped inequalities, and the entire weighted-overlap test of Indexed-drift use exactly their original conditional bounds. Prelisted entrance and old-attachment tests are evaluated at all initially separated names, not on a conditional distribution given a later successful choice of mate-free images. Delayed-skeleton proposals are independent of the paired bits; all acceptance and change estimates retain the single added exclusion per relevant fixed host as above. The same separate parity and mask accounting is required. This transfers the pilot and public comparisons only; it does not authorize treating the two actual final resources as identical, or a new raw mask as independent on both halves. \(\square\)
\subsection{Basic Hit Tests: Charge the Second Direct Factor Only at Meetings}\label{src:Meeting-basic-stops}
\noindent\emph{Archival source: }\nolinkurl{proof/Meeting-basic-stops.md}\par\smallskip\noindent\emph{Basic hit tests: charge the second direct factor only at meetings}\par\smallskip
This supplements \hyperref[src:Two-tolerance-stops]{Two-tolerance-stops} (TS), not the geometry, public means, or ordinary matching. Use its actual weight, entry, conditional law and first-crossing hypotheses, with the \hyperref[src:Original-hubs]{Original-hubs} structural cuts and \hyperref[src:Mass-exits]{Mass-exits} (ME) §2 basic arrays. Let \FitDisplay{U\ge10^{257},\quad X\le U^{.2},\quad
 18\le x\le20,\quad T=U^{-x}N/\log N,\quad
 e=U^{-5}/1000.} Assume the other size requirements for TS separately; the following improvement concerns only its \textbf{basic} fixed-host and single-guest martingales and the associated error restoration.

At a new anchor with at most one earlier direct tag, the same conditional sampling proof that gives \(3XU^2/N\) in TS gives \(3XU/N\): before normalization one factor \(U\) is absent, and the same lower bound for the entered normalizer holds. By the structural meeting convention of ME and \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE) §3, every new anchor with \textbf{two} earlier direct factors is a designated meeting. There are at most \(2q_0\) meetings in a guest, each with \(B(v)\le eT\), where \(q_0=3N/T\). For any ungrouped basic role array before its bounded modifiers, its primary and secondary masses at a meeting are each at most \(3B(v)\), and its individual degree and link/occupancy charges are also at most \(3B(v)\). This follows from the actual distinct first neighbors counted in ME §2; for a unit occupancy charge use \(B(v)\ge1\) when an incident link or role is present. Each particular meeting vertex is sampled only once in its guest, even if it pays two earlier links. Thus the total mass of its basic role or count arrays over all meetings is at most \(36eN\) per guest (allowing the sum of the primary and secondary conventions). This is \textbf{not} a bound for a whole guest's bulk mass regrouped at a predecessor.

Fix a host and divide the evaluated coefficient by its actual deterministic ceiling as in TS. For each applicable array the sum of conditional expected absolute contributions from nonmeeting new anchors is at most \(60XUN\), by mass at most \(20N^2\). For the meetings the contribution is at most \FitDisplay{(72eN^2)(3XU^2/N)\le N,} allowing \(2N\) guests. Unit old and injection tests retain the TS point or absolute (B) majorants. These estimates apply through the crossing step, setting only later increments to zero. They also cover restrictions predictable before the trial, not a posterior filter on accepted placements. Thus the same squared-increment and permutation bounds give jump at most \(40T\) and cumulative variance at most \(10^4U^{1.2}TN\) (allowing the original constant), replacing \(U^{2.2}\). The OP second-hit test based on already realized old weights is unchanged. For unrestricted single-guest basic evaluations the squared-mass calculation alone is already within this new variance bound. At the basic tolerance \(\omega_{\rm b}N\) the failure exponent is at least \FitDisplay{\omega_{\rm b}^2N/(10^5 U^{1.2}T).} At \(x\ge19\) keep \(\omega_{\rm b}=U^{-8.7}\), giving exponent at least \(U^{.4}\log N/10^5\). At \(18\le x<19\) use \(\omega_{\rm b}=U^{-8.3}\) instead, giving exponent at least \(U^{.2}\log N/10^5\). Both pay all the original polynomial tests. Grouped all-guest, prespecified singleton and prespecified ball estimates retain exactly their previous tolerance and separate rationale.

For the second row also use the actual ceiling \(U^{2.23}\), not \(U^{2.5}\), on the \textbf{combined} evaluated and restored cost of a basic test. The fixed-primary-hit case of TS §1 uses at most \(X^4\), or \(2UX^3\) in the single-position upper comparison. The full one-/two-site test uses at most \(2UX^6\): at most two scaled ideal transition densities, two slots, the common and the primary physical factors, and one fixed secondary tag. The extra normal slot in the primary-edge one-site comparison fits the smaller one-site count; it is not a raw mask of modulus one. No later sampled variable appears as an extra direct ceiling on those terms. These are the actual counts of TS, and each fits \(U^{2.23}\) even with its stated constant. At \(\omega_{\rm b}=U^{-8.3}\) this gives \(U^{-6.07}\). For the separate OP terms of TS §3, the two costs involving \(\omega_{\rm b}\) are at most \(10^7X^6U^{-8.3}<U^{-7}\) and \(10^6UX^3U^{-8.3}<U^{-6.67}\); use the latter actual bound, not the older \(U^{-7}\) proxy for both. The LS centered test continues to require its independent exponent check, and its meeting loss \(K/T\le U^{-20}\) is unchanged. If, for example, the caller has the message and pin ledger of \hyperref[src:Secondary-messages]{Secondary-messages}, the resulting scalar total is bounded by \FitDisplay{4\cdot10^{12}
 \left(U^{-6.07}+U^{-6}+U^{-6.1}
       +8KX^6U^{-12.65}+U^{-6.67}+U^{-7}\right)<U^{-5.9}.} The added \(U^{-6.67}\) term safely accounts for the OP change without using a nonexistent improved mean. The remaining geometric, structural, matching and terminal inputs must still be supplied at the chosen \(x\) and order. \(\square\)
\subsection{Divide Each Stopped Modifier by a Common Smaller Ceiling}\label{src:Moderate-stops}
\noindent\emph{Archival source: }\nolinkurl{proof/Moderate-stops.md}\par\smallskip\noindent\emph{Divide each stopped modifier by a common smaller ceiling}\par\smallskip
Use \hyperref[src:Restored-factors]{Restored-factors} (RF) with the exposure conclusions of \hyperref[src:Ideal-pin]{Ideal-pin} (IP) at \FitDisplay{U\ge10^{335},\quad N\ge U^{87},\quad X,h\le U^{.2},\quad
 \xi=U^{-31},\quad T=\xi N/\log N,\quad
 \omega=U^{-13},\quad\rho=U^{-10},\quad\tau=U^{-21}.} The backup comparison is to \(1/100\) as in IP; \(\tau\) is needed only in the main-law approximation with at most two prescribed names. Keep RF's structural and scaling conventions, including \(\eta=U^{-5}, e=\eta/1000,\zeta=10^4\eta\). Impose the stricter link cap of \hyperref[src:Global-links]{Global-links} §1 as part of the algorithm. No matching or geometric hypothesis is inferred here.

\subsubsection*{1. The smaller ceiling}

For the stopped comparisons of \hyperref[src:Normalized-stops]{Normalized-stops} §1 use the divisor \(U^3\), not \(U^6\). Only a bound for the \textbf{modifier on an individual mass in the martingale} is needed to perform this division. Do not put a pin probability reciprocal, a fixed exterior factor or a conditional sampling probability into that modifier. The coin law or permutation supplies the probability. We spell out the cases, using the notation of \hyperref[src:Separate-shadow]{Separate-shadow} (SS).

\begin{itemize}
\tightlist
\item
  For a fixed host the test at the current anchor evaluates a basic mass on a hit. The link and load stops, slot weights and structural upper bounds have no larger modifier than the optional extra slot and \(b_a/m_a\), costing \(X^2\). The actual occupied-name and eligibility tests cost at most one. The same description applies to a hit under a fixed hub's independent injection.
\item
  On grouping SS (3) at a predecessor, the variable direct tag costs \(U\), and at most one other direct tag is retained. At most a shadow and an extra normal slot are present; \(O_0\le2\). Thus the full modifier is at most \(2X^2U^2\) before the supplemental factors of the signed comparison. Divide out \(b_a/m_a\), the additional normal tag and any additional slot factor at their deterministic ceilings as in RF §2.2. Equivalently use the same grouped test with each of those supplemental coefficients divided by \(X\); their restoration is external at cost \(X^3\). This does not require the values of the coefficients to be the same in different summands. At a predecessor one does not include \textbf{also} the tags of its own conditional law in the evaluated summand: they occur inside the subsequent conditional expectation. Scaled regrouped masses can be as large as \(10N\) before the original \(1/N\) scaling. The same accounting holds for the absolute majorants.
\item
  For a one-site or internal-edge test on ordinary roles, one or two ideal transition densities, at most two normal slots, the primary and the internal normal tag cost at most \(X^6\). Here the joint ideal density at two fixed sites may also be bounded by \(X^2\) by conditioning in parent-first order. If a secondary is included, even \(UX^6\) suffices. This is a placement or injection \textbf{evaluation} of the ideal term after marginal approximation, not the range of a full unnormalized atom. The terminal multipliers are of modulus at most one. Each omitted class is either charged separately, or uses the same nonnegative majorant. A prespecified-ball mass test has modifier at most one before any allowance for a direct or slot factor.
\end{itemize}

Thus the required bounds fit \(U^3\), including fixed constants. Use the same divisor throughout each such test, even on smaller terms. Unmodified basic-mass and prespecified singleton tests, including those used in the entropy argument, retain their unscaled \(\omega\) tolerance. Once the modifiers have modulus at most one the same conditional absolute expectation bound \(100U^4 N\), jump \(20T\), variance bound \(10^4U^4 TN\) and permutation calculation apply. The new exponent \FitDisplay{\omega^2N/(10^5 U^4 T)=10^{-5}U\log N} still pays all polynomial unions. Keep the first crossing increment. No averaging is conditioned on the final omission counts or on the survival of a test.

\subsubsection*{2. Restoration}

Now use the actual exterior costs in RF §2. An ordinary stopped error is at most \(U^3\omega\) after undoing the new division; the outside cost is at most \(2X^5U^2\le2U^3\), including the three supplemental factors above. The nonpin public errors use the actual coefficients in IP §2 and are already bounded with their internal factors. Pin averaging uses IP §3's separate absolute-mean estimate: including those exterior factors its cost is at most \(2\cdot10^3 X^7U^2\rho\). This adjustment is for the deterministic-to-actual denominator, not the permutation martingale. For messages use RF's \(8KU^3 X^7\tau\) on the prescribed marginal, without a second multiplication of the same tags. With the RF replication budget the total scalar allowance is \FitDisplay{10^{12}\bigl(U^6\omega+U^{3.4}\rho+U^{15}\tau\bigr)
                       < U^{-5.9}.\quad\text{(SX)}} In particular these comparisons suffice before the load stop; the \(O(\zeta)\)-scale omissions keep their explicit treatment. No claim that \(\omega\) alone is the physical-graph error is made.

For \hyperref[src:Matched-spokes]{Matched-spokes} and \hyperref[src:Further-spokes]{Further-spokes}, the older restriction \(\omega\le U^{-16}\) may be dropped at these rates. In addition to (SX), the only singleton exception cost uses \(\lceil Y/\zeta\rceil\omega<\zeta\) for \(Y\le U\). The pre-adaptive denominator error \(\omega\) is below \(\zeta\); the signed near-neighbor error \(3X^4U\omega\) and the internal incidence error \(2UX^6\omega\) fit (SX). The marked-site omissions use \(\omega\) on the prescribed column list and at most \(U^{-15}\) in fraction on each row. Their direct contribution fits the same \(10b\) marked allowance for \(b=U^{-5}\). Replacing \(8N/T\) everywhere in these small-set arguments by \(8NK^2/T\) is valid by IP §2 and Global-links §1. These are the quantitative substitutions in those scalar steps; the remaining raw, integrated, matching and terminal inequalities are checked at the actual branch inputs. \(\square\)
\subsection{Reuse the Raw Graph As the Source of Auxiliary Colours}\label{src:Mutable-Q}
\noindent\emph{Archival source: }\nolinkurl{proof/Mutable-Q.md}\par\smallskip\noindent\emph{Reuse the raw graph as the source of auxiliary colours}\par\smallskip
This supplement changes the P branch of \hyperref[src:Separate-shadow]{Separate-shadow} (SS). We separate \textbf{how many pairs are offered} to direct, secondary and backup assignments from \textbf{how many are actually spent} there. The auxiliary colours now all lie in the mutable half of the raw graph \(Q\). In particular it is no longer asserted that all of \(Q\) outside the skeleton remains unspent. The statements used at the entrance to C are unchanged.

\subsubsection*{1. Scales}

Write \(a_A\) for the smaller physical and mask tolerance denoted by \(a\) in \hyperref[src:Restricted-AB]{Restricted-AB} and \hyperref[src:Tuned-AB]{Tuned-AB}. It is used throughout A--B, including (TA-size), except that the ordinary matching constants and proposal bound use the bulk \(U\) below. Let \FitDisplay{\begin{gathered}
 \kappa=\theta/10,\quad p_-=7\lambda_-^2,\quad
 X=\max(10^{1000},200/\kappa),\quad Y=\max(X,100/p_-),\\
 U\ge X^{10},\qquad Y\le U/2,\qquad
 \eta=b=U^{-5},\quad\zeta=10^4\eta,\qquad\omega=U^{-35},\\
 a_A\le\min(200/U,p_-/10),\quad
 10^{14}X^7Y^3\zeta\le a_A/1000,\qquad
 10^{11}X^4Y\zeta\le\Gamma\sigma_{1,-}^2\delta_-^2/100.          
\end{gathered}\quad\text{(Q+)}} Keep the other stock, rounding, margin and tilt conditions of \hyperref[src:Lower3]{Lower3} §1 and SS. In particular \(U\ge10^{10000}\). All normal site, shadow, transition and normal physical factors cost at most \(X\). For the transition claim use (1) of \hyperref[src:Effective-S-terminal]{Effective-S-terminal} \textbf{before} tilting: both quotients are at most \(8/S\), and the denominators are at least \(S/3\). The tilt changes each joint density and each marginal by at most \(\kappa/100\), with another at most \(\omega\) on permitted entries after exceptional restriction. The altered quotients are thus at most \(10/S\le X\). This is why \(X\) need not involve \(1/\kappa^2\). Slot and normal edge reciprocals use the margins in SS §1. Use \(\rho=1/X\) in the pin experiment as there. Keep (Q), the structural parameters and matching choices of SS, with \hyperref[src:Effective-mass]{Effective-mass} and \hyperref[src:Single-observable]{Single-observable} or any stronger independently justified versions.

\subsubsection*{2. Sampling the colours}

The raw physical bits are independent of the raw slots, and all these bits are independent over their respective indices, with probabilities \(p-2a_A\) for pairs and \(u_i+a_A\) for the relevant slots. As before apply the deterministic exclusions, treating the raw sampling on the entire universe before exclusions. At each physical pair, mark half the raw successes independently as immutable. Subdivide the other successes at random into direct, secondary, backup or unallocated. Make the three named alternatives each have \textbf{unconditional} probability \(p_-/100\), which is possible since \(3p_-/100\le (p-2a_A)/2\). Use independent splitting coins at different pairs. Only allowed pairs can actually be used by any such assignment. Pin selection depends on the \textbf{raw} protections, not these finer choices.

Take normal physical intensity \(r-p+a_A\) outside \(Q\). In the notation of \hyperref[src:Path-tilt]{Path-tilt} §3 the total vacancy intensity on the unprotected resource is \(v_f-(p-2a_A)\), and the normal conditional colouring probability on that resource when vacant is the stated normal intensity divided by this quantity. It fits because \(v_f\ge r-2\eta-\omega\) on admissible pairs by the pre-inflation pin bound, and \(2\eta+\omega<a_A\). All selected pin resources remain unavailable as before. The normal physical usage gap is at least \(a_A\) before exposure errors. Slot colours are as in SS, with shadow probability \(\kappa/100\) and backup slot probability \(2/U\); their slack still fits. No extra slot is spent for the subdivision.

Each additional normalized physical tag has mean one on an admissible pair and costs at most \(Y\). In \hyperref[src:Short-locality]{Short-locality} §2 one may fix the full raw bits \textbf{and their subdivisions} in the first two exposures. For the three subcolours, the tag is a fixed function of its own pair in these exposures, with no merge or trial dependence. It has precisely its prescribed average when the protections are averaged. For the other tags all the conditional means are unchanged functions of the unsplit bits and incident choices. Distinct separated addresses still use disjoint inputs at the last exposure. The same bounded-differences estimates hold under the global \(U\) cap. In the extra row test (P3) of Path-tilt the raw multiplier \(Q(v,y)\) is used only against the normal slot at \((i,y)\) \textbf{after} the ordinary marginal comparison; \(v\) is far from \(i\), so the multiplier is still disjoint from the slot's intensity bits. In the column test the extra multipliers are distinct raw slot bits as before. No independence of a subcolour and its own raw bit is being used.

\subsubsection*{3. Precision ledger}

In SS §§1--4 replace the cost \(U\) of each direct or secondary tag in the main terms by \(Y\); keep \(U\) in the global concentration, geometric-error, fixed marginal remainder, codegree, ordinary matching and backup estimates. To specify this substitution:

\begin{itemize}
\tightlist
\item
  The denominators (1) have errors at most \(20XY^j\zeta\), \(j\le2\). For (2) use this revised \(e_2\); the grouped scalar errors \(10^5U^{12}\omega\) are unchanged. The same stopping argument goes through, since \(Y\le U\).
\item
  The adaptive set majorant at \(10\zeta N\) uses \(3XY^2/N\) for a point probability, giving \(10^6XY^2\zeta\) in normalized mass. Its tail still beats the entropy: one may instead use \(10^6XY^2\zeta\) with the \textbf{additional numerical condition} \(\log(1/\zeta)\le XY^2\), which we impose throughout. The small-ball estimate is unchanged. The fixed-host losses (2a), (3a) are at most \(10^9X^2Y^3\zeta,\ 10^{11}X^2Y^3\zeta\) respectively: one extra direct factor after that set majorant, or three at the predecessor step.
\item
  Single- and double-site main-term costs are \(2YX^3\) and \(2YX^6\) since they use at most one secondary colour. Thus the (4), internal-pressure and primary-pressure bounds become \(10^6YX^4\zeta,\ 10^7YX^7\zeta,\ 10^6X^3Y^2\zeta\). The dropped structural terms still cost at most \(100X^2(\eta+R/N)\), using the per-site density bounds. All remaining errors of those steps, including geometrical and averaged intensity remainders, keep the allowance \(10^6U^{19}\omega\).
\end{itemize}

Consequently \(10^{14}X^7Y^3\zeta\) covers the full normalized degree and pressure costs, including the post-rounding \(10b\) allowance where needed. This is less than the normal edge gap; the normal slot gap is larger. In particular \(H_A\) has maximum degree at most \((p+a_A/100)N\) by (G) and post-pin accounting, ignoring any additional spent direct, secondary or backup edges in this upper bound. The raw (P3) errors divided by \(N\) are at most \FitDisplay{10^{10}X^4Y\zeta+10b+10^6U^{19}\omega
                   < 10^{11}X^4Y\zeta .} This suffices for the row and the \(J_1\) column tests by (Q+) and the comparison with \(M_0\) in Restricted-AB §1; no \(2a_A/U^2\) bound is needed. All raw sampling and trimmed-mask estimates in A--B use \(a_A\) as their tolerance everywhere else.

\subsubsection*{4. Actual loss in the raw graph}

Besides the old deterministic exclusions, each host loses at most \(2\zeta N\) direct and secondary incidences \textbf{at anchors}, by the link charges. For the other endpoints of secondary edges add the following single-token test at each host: sum over guest slots there the indicator that the assigned position is special, i.e.~the position inside an atom at a secondary edge, with value zero if uncovered. A guest slot has at most one such position assigned; there are at most \(2N\) summands, and these tests fit the same polynomial allowance. At most \(4\eta N^2\) links occur in all guests. Their special positions each have fractional point probability at most \(2YX^3/N\) by §3, so the new count is bounded by \((8YX^3\eta+\nu)N\) after the ordinary matching. All backup incidences, whether at anchors or at newly placed vertices, cost at most \((\nu+2(K+1)\sqrt\nu)N\) by the two caps of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} in its matching and backup argument. In particular this includes edges internal to a backup atom. The matching precision there is \(\sqrt\nu=b/(K^2 U^{12})\) or smaller.

No normal or pin assignment spends a raw pair. Thus at each host \FitDisplay{\deg_{Q\setminus H_A}
       \le R+ (2\zeta+8YX^3\eta+2\nu+2(K+1)\sqrt\nu)N
       <a_A N/100.} Here \(R\) bounds the deterministic exceptions and (Q) suffices for \(R/N\). The immutable half survives apart from the skeleton, preserving the real parity witnesses. Using the raw degree lower bound \((p-2a_A-a_A/10)N\), the degree of \(H_A\triangle Q\) at each host is at most \((2+.1+.01+.02)a_A N<4a_A N\). This is exactly what the A--B test replacement needs. Edge and parity totals are unaltered because the actual guest edge counts paid at every stage are unchanged. \(\square\)
\subsection{Mutable Protection for Distinct-parent Leaves}\label{src:Mutable-S}
\noindent\emph{Archival source: }\nolinkurl{proof/Mutable-S.md}\par\smallskip\noindent\emph{Mutable protection for distinct-parent leaves}\par\smallskip
This changes only the S application of \hyperref[src:Separate-shadow]{Separate-shadow} (SS) §6. In \hyperref[src:Balanced-stock]{Balanced-stock} §1 remove the requirement \(200/U\le\epsilon\); the \textbf{offered} probabilities of auxiliary physical colours need not be paid as actual errors. Use \hyperref[src:Smaller-floor]{Smaller-floor} with \FitDisplay{96\le t\le537,\quad \theta=10^{-t},\qquad
 u=6t+100,\quad U=10^u,\quad X=10^{t+5},\quad N\ge U^{260}.} Keep \(\delta=\theta/100,\ \kappa=\delta/4,\ \chi=\delta/1000,\ \epsilon=10^{-26}\delta^8\). The matching and exposure floor holds: \(U\ge10^{676}\), \(h=200/\kappa=.8X\ge100\log U,\ X\le U^{1/6}\). Here \(1/\epsilon\le U^2\), and \(260u>144t+624\). The actual SS bound from Smaller-floor is \FitDisplay{10^{14}X^2U^3\zeta=10^{-10t-172}<\epsilon/1000.} Thus it suffices even for the terminal tests. This assertion uses the bulk pressure and averaging estimates, not the previous comparison with \(200/U\).

\subsubsection*{1. Offer the auxiliary edges within protection}

Use the original independent protections of probability \(\chi\) at pairs and slots, including the dummy bits for pin sampling. Do not change the pin masks, the slot ledger of SS §6 or the law of the initial terminal colour \(\widetilde R^0\): its intensity on admissible physical pairs is \(\Lambda^0=(\lambda-2\epsilon)J^*\). Every protected admissible pair belongs to \(\widetilde R^0\). At other vacant admissible pairs use the original conditional probabilities \FitDisplay{\frac{\Lambda^0-\chi}{v_e-\chi},\qquad
  \frac{(S-\lambda+\epsilon)J^*}{v_e-\chi}} for this colour and the normal colour. Only these two colours are offered there. They fit: \(S\ge8\delta\) by SS §6, \(\Lambda^0\ge.49(\delta-2\epsilon)>\chi\), and their unconditioned total including protection is \(r-\epsilon J^*\le v_e\) by the pin bound \(v_e\ge r-2\eta-\omega,\ J^*\ge.49\). The normal-edge pressure margin is unchanged.

Independently at each protected pair choose at most one finer mark: direct, secondary or backup, with \textbf{unconditional} probability \(2/U\) each, and otherwise no mark. This is possible since \(6/U<\chi\). Use the marks only at admissible pairs. A marked pair is offered only in its named auxiliary role before the terminal step, and can be used there at most once. The normalized tags still cost at most \(U\); the shadow slot costs at most \(X\). This is the sampling argument of \hyperref[src:Mutable-Q]{Mutable-Q} §2 with the same unchanged SS auxiliary probabilities. The finer marks are fixed with the protections, ignored by the pin sampling, and in the raw averaging have the prescribed means at their own addresses. Each pair and its subdivision are one independent input across pairs. The terminal tests on \(\widetilde R^0\) use its \textbf{unsplit} law: in (I) the extra pair is averaged against the slot or pin indicator at a separated address after the marked-position comparison, and (3) of \hyperref[src:Effective-S-terminal]{Effective-S-terminal} uses three separated addresses. The special protection factors in (J) are slot bits as before. No product is evaluated by independence of a physical mark and its own terminal indicator. In particular all the raw (I) and (3) errors are below \(\epsilon N/100\), using the displayed bulk comparison, including \(10b\) for rounding, and the sparse omissions \((4W+D^2)/N<U^{-36}\) from the exposure bounds.

\subsubsection*{2. Keep only the actual surviving terminal edges}

Set \(R^0=\widetilde R^0\cap R\) \textbf{after} all nonterminal placements. At each host \FitDisplay{\deg_{\widetilde R^0\setminus R}\le
 (2\zeta+8UX^3\eta+2\nu+2U^{-6})N<\epsilon N/1000.} Indeed the skeleton is already excluded; no pin or normal edge spends this colour. As in Mutable-Q §4, direct and secondary charges at anchors are at most \(2\zeta N\). Test the special positions at the other endpoints of secondary edges, with one indicated assignment per guest slot at that host, zero if uncovered. At most \(4\eta N^2\) positions have point probability bounded by \(2UX^3/N\) in the ordinary law, and \hyperref[src:Pair-moments]{Pair-moments} gives simultaneous error \(\nu N\), \(\nu=U^{-21}\), in these additional one-token tests. The actual-mass backup of \hyperref[src:Weighted-mass]{Weighted-mass} §3 costs at most \((\nu+2U^{-6})N\). These are actual incidence counts, not probabilities of colours made available.

Consequently the estimates of Effective-S-terminal §2 hold with this \(R^0\) and the \textbf{unchanged} benchmark \(\Lambda^0\). Indeed, replacing the raw indicator in (I) and (3) costs at most the displayed degree loss: a bounded coefficient per pair, and in the last line of (I) at most one marked position of that guest at the variable host. The slot tests are unchanged. For physical common neighbours use all original protected pairs, discarding inadmissible labels and actual losses at both hosts. Independent protection gives at least \((\chi^2-\epsilon)N\) before these deletions by the same concentration estimate, leaving \(\chi^2N/2\). The original terminal degree estimate for each host loses less than \(\epsilon N/1000\), retaining error \(\le\epsilon N\). Hence (H) still gives \(\Delta(R\setminus R^0)\le20\epsilon N\), by subtracting the ordinary count and this surviving terminal count from the post-pin bound. All other paid edges can be ignored in this upper bound. Exact edge and request counts are unchanged. In particular the lower witness estimate in §3 uses (3) for the \textbf{surviving} subset \(R^0\subseteq R\); the transport and orientation in Balanced-stock now apply without any additional factor. \(\square\)
\subsection{Near safe pairs with larger donor pools}\label{src:Near-safe-pairs}
\noindent\emph{Archival source: }\nolinkurl{proof/Near-safe-pairs.md}\par\smallskip
Use \hyperref[src:Wider-downstream]{Wider-downstream} (WD2), \hyperref[src:Split-far-donors]{Split-far-donors} (SF), \hyperref[src:Wide-donor]{Wide-donor} (WD), and \hyperref[src:Early-tail-palettes]{Early-tail-palettes} (ET), with the following exact downstream replacements. Assume their full same-block interface at \FitDisplay{\eta=10^{-4},\quad\delta=10^{-8},\quad\beta=10^{-23},\quad
  \gamma=10^{-51},\qquad n\ge10^{1800},} size width at most \(10^{-11}n\), exception cap \(f\le2\cdot10^{-10}n\). In particular exact internal coverage, individual demand degrees \(t_i\pm\delta t_i\), and untouched integer reserve \(\lfloor.65t_i\rfloor\) must be supplied in every such block. Take \(b=2\lfloor\beta n/2\rfloor,T=\lceil4\gamma n\rceil,
\gamma'=T/n,\epsilon=\gamma/128\), \(J=10^9,\xi=10^{-9},H=10^4\). Set \(K_0=10^{45}\) rather than \(10^{50}\). The resulting C stock is \FitDisplay{\Gamma_{\rm C}=10^{-102}/512,\qquad
                       \theta=10^{-107}<\Gamma_{\rm C}/162 .} This is a C improvement for the whole unchanged family if its regular interface is supplied. No new S/P size claim is included.

\subsubsection*{1. Actual donor pools and larger giant threshold}

Far take whole donor blocks up to the first total \(h\ge10^{-8}n\), with overshoot less than \(b\). Near take \(h\ge.0044n\) with the same rounding. The far supply after discarding exceptional/giant bins still exceeds \(h+b\) since it was at least \(\eta n/10\) before discarding. The size-class width remains below \(\eta n/8\). Near the supply is larger than \(n\). Keep \(Y_1,Y_2,W_D,W_0\) pairwise disjoint. Use SF's far heavy-only subset of \(W_0\) (or \(W\) in pure VL) with size \(h/5+O(b)\), preserving all the same placement rules: \(4F+b<h/5\) for the distinct heavy roles and the actual combined excluded count for small-role placements remains \(<.179h\). Here \(f/h\le .02\) so the same arithmetic applies, and the additional fine donor charges below are much smaller than \(h\). All these axes concern original special donors only, not \(W_D\).

Near WD2's bound from actual bins again gives \FitDisplay{|U_0|<4.01\eta n,\quad F<8.01\eta n,\quad
       \text{total original special mass}<6.01\eta n^2 .} Thus the original donor tests at \(\chi=.25\) forbid fewer than \((1.602+24.04)\eta n+.462m<.002565n\) labels. The original other donor costs \(15T+b+J10^{-37}f+2500\gamma'f\) and \(401|D|+15T+b\) each are below \(2\cdot10^{-23}n\); the extra \(.2m+.001q\) cost is below \(5\cdot10^{-11}n\). Therefore the total fits \(|W_0|\ge.625h\ge.00275n\). The actual exceptional sets, with \(p\le1.01\epsilon n\), \(|D|\le2\epsilon n\), give \FitDisplay{s<1.021\cdot10^{-8}n\quad\text{far},\qquad
           s<.00481n\quad\text{near}.} Heavy far donor load is \((1-\eta/2)n\) at most, small far and all near is at most \(.75n\), and the independent \(W_D\) bound stays \(.51n\). In particular the far original aggregate donor degree is still bounded by \((2-.23\eta)n\).

In C use the \textbf{giant threshold} \(\sigma=.02\) instead of \(10^{-4}\). A giant now has pivot degree \(>(1-\sigma)n\). The proof with this threshold is the same exact counting of its direct pivot leaves: at most \(n-d_x\) pivot neighbors are nonleaves, so there are \(>(1-2\sigma)n=.96n\) direct pivot leaves, withheld as before. At most \(2\sigma n=.04n\) vertices other than the pivot remain in the nonleaf-and-off-pivot placement. The combined same-bin exclusions for those low forest positions cost at most \(8\sigma n=.16n\), and each charged low-parent edge still has more than \(1.05n-B_*\) safe neighbors. Ordinary private labels and the small saturated charge set remain separately excluded. No high/high or pivot incidence is reused (distinct high sites and disjoint same-bin low images). Direct pivot leaves readily cover the \(S\) heads required by the same indegree orientation. At a \(D\) bin the remaining palette deletes at most \(8\sigma n\) already used pivot heads and any individual giant forbids at most \(2\sigma n\) own off-pivot images in addition. Thus each individual list still has more than \(n\) heads, and distinct giants' extra excluded sets are disjoint. The mixed Hall argument at that bin remains exact. At a \(Y\) label any high vertex has degree at most \((1-\sigma)n\), even if it is a nonpivot vertex of a giant (\(\sigma n+1\le(1-\sigma)n\)). Its available head palette has size \(>(1+\sigma/2)n\), since \(s<\sigma n/2\). The unchanged demand bound there is \((1+\delta)(1+\eta/4)n\), strictly smaller. The high-site donor pools and their leaf palettes do not reuse \(W_0\) or \(W_D\).

\subsubsection*{2. Exact exceptional, ordinary and early-tail budgets}

Use \(B_*=10^{-14}\beta n,\ a=10^{-16}\beta\), \(D_0=64,D_1=64/\gamma\). We still have \(D_1<an<B_*/2,\ D_0p<B_*,\ p<\gamma n/100\) and \(2\epsilon n/a<1.563\cdot10^{-14}n<h/20\). Forest exclusion ratio \(4\epsilon n/B_*<4\cdot10^{-16}\), and the other ordinary forest tests of WD2 retain their thresholds using \(\alpha_{\rm C}=1/(1000D_0)\) and the bound on \(p\). At a low parent enough inputs remain for its old \(.03n\) forest margin: safe choices exceed \(1.05n\), and the other private, degree and compatibility losses apart from own guest images are all within the unchanged \(.001n+o(n)\) allowance.

The smaller \(K_0\) is needed to preserve the actual leaf stock: \(K_0T<10^{-5}n\). The auxiliary rules of Compact-C are unaffected by this change: if not the own-label single alternative, \(p>K_0\), so \(J+p/20<p/8\); for a nontrivial spread \(d\ge p/20>K_0/20\); and the assisted small remainder obtains \(q>K_0\) from the same average pile weight. All requirements with division by \(K_0\) have ample slack: \(((H+18)+8(J+102))/K_0<10^{-10}\) for M's large remainder injection, \(101/K_0\ll10^{-10}/20\) for spread and \(3\cdot10^6/K_0\ll10^{-6}\) for guards. Thus no use of the previous \(10^{50}\) as a hidden threshold is required. The cyclic count \(J\xi=1\) and relative spread bounds at \(\xi=10^{-9}\) are unchanged.

As in WD2 check actual stock quantities rather than the legacy \(10^6J\epsilon<\rho^3\) and \(10^6D_0\epsilon<10^{-29}\beta\). Here \(Jp<8\cdot10^{-45}n\), and \((H+18)m+(J+102)p+3\cdot10^6q<3\cdot10^{-6}n\). The three-cell role eligibility, selected/auxiliary and moving-guard degree bounds retain the needed caps with \FitDisplay{100\gamma'(10209+8(J+200))<10^{-37},\qquad
                 200\gamma'(10^{10}+1)<2\cdot10^{-38}.} The four costs in ET §2.1 now use core cap \(10^{-37}m\) and fit all the same termination margins: \(J10^{-37}m\) donor choices, \(2\cdot10^{-31}m^2\) blocked child weight, \(10^{-37}(H+9)m^2\) injection weight, and \((10^{-37}m+1)(H+9)/.333\) earlier-\(y\) mean in the light pair test. When those three cells are used, \(m\ge1/(150\gamma)>6\cdot10^{48}\). In the complete selected/auxiliary class take light weights up to \(m^{.82}\) and heavy above that. With the same additive accounting for cyclic positions, \(L_m=2J+12000m^{.18}\), so \FitDisplay{20018 L_m^3/m
 \le80072[(2J)^3/m+12000^3m^{-.46}]<6\cdot10^{-6},
                     \qquad 4m^2 e^{-10^{-6}m^{.18}}<.01 .} The lost-weight term is less than \(2\cdot10^{-5}m\) after the lower-load conversion and the insertion choice loss is less than \(6\cdot10^{-10}m\). This fits \(.001m\) and the \(.333m\) availability slack respectively. The stopped light tests and parent-edge caps therefore close at the same guarantees. Small assisted remainders continue to use \(q>K_0\), not this three-cell lower bound.

Use ET's initial crossing color at \(I=Q\cup C\). Both pending degrees there are now below \(3\cdot10^{-6}n\); its lists still exceed \(.49n\) even with \(D_1p\le.505n\) (because \(s<.00481n\)). This is enough both for deferred insertions and the early color. Removing its heads only at the same guests leaves each other far list above \((2-.23\eta)n\), since \(s+3\cdot10^{-6}n<.23\eta n\). Near \(|R|-n>.99n,\ |R|-.1n-.75n>n,\ |R|-.75n>(1+\delta)n\); the earlier-head count by remaining degree includes the early color. Every edge newly used here crosses \(R,S\), hence the sole damage inside \(R\) remains the prescribed ordinary/giant forest edges on safe pairs, with missing degree at most \(B_*\).

\subsubsection*{3. The safe-pair shift in the near case}

Keep M §5.2's standard far directions and safe pairs. Near start with the same \(x_{ij}=b/2+(t_i-t_j)/\ell\) on the complete block graph minus the unchanged cycle \(G\). The far/near bin definitions and the early payments have not changed \(t_i\). In a near block \((1-\eta)n\le t_i\le n\); hence \(|x_{ij}/b-.5|<.000051\). Independently for each pair designate it safe with probability \(.56\), and take a fair first/second direction independently. If safe, subtract \(.19b\) from the first share and add it to the second. If unsafe, leave the shares equal to \(x\). The two complementary shares still sum to \(b\) on every pair, and the perturbation at a vertex has conditional mean zero for each pair (even given its safety designation). The expected contribution to a block's second-share sum is at most \FitDisplay{\tfrac12 x_{ij}+\tfrac12(.56)(.19)b
                    \le .607x_{ij}} per incident pair. Thus we can fix all the directions and safe pairs with at least \(.53\ell\) safe neighbors per block, row perturbation at most \(10^{-4}\eta n\), and second share sum at most \(.607\sum_{j:ij\in G}x_{ij}+.01n\). Indeed for the row perturbation the bounded range is \(.38b\); using \(n^2/(\ell b^2)\ge\ell/9\) gives Hoeffding exponent at least \(2\cdot10^{-8}\eta^2\ell/(9\cdot .38^2)\), above \(10^{-11}\eta^2\ell\). The safe and second-load tests have greater exponents. Hence the joint union \(6\ell e^{-10^{-11}\eta^2\ell}<.01\) holds already at \(\ell\ge10^{23}\) and increases in slack. Safe partners give \(.53(2n+1-s)>1.05n\) actual sites, which supplies the earlier embedding assumptions of §1--2. The safe directions are fixed \textbf{before} any forest edges in \(R\).

\subsubsection*{4. Integer shares and smaller actual degree excess}

Use M §§5.2, 6--7 and WD2's exact cycle modulus and flow, with the following numerical comparison values, in units of \(n\): \FitDisplay{\begin{array}{c|cc}
 &\text{far}&\text{near}\\ \hline
 u=\max_i(\delta t_i+s+2b)&3.022\cdot10^{-8}&.004811\\
 |\sum_{j:ij\in G}x_{ij}-t_i| &1.6\cdot10^{-8}&.002506\\
 |(T'_i-C_i)/b|&.001\eta&.00732 .
\end{array}} The second bounds \(|(\ell-1)b/2-\bar t|+2b\), using \(|\bar t-n|\le1+2ns/|R|\) far and \(\le\eta n\) near. The third adds \(u\), the row difference, \(10^{-4}\eta n\), rounding and \(B_*\). Use the original far capacity \(\lfloor.005\eta b\rfloor\) and near capacity \(\lfloor.008b\rfloor\) per direction per pair. The same smaller-side cut lower count \(j(\ell/2-2)\) yields a near capacity greater than \(.00797n\) per unit side size, more than \(.00732n\). Far capacity and bounds stay unchanged. Near every adjusted share is in \([.301b,.699b]\), and on a safe pair the first share is below \(.325b\); this uses actual shift \(.19b\), correction cap \(.008b\), row extrema and rounding. The actual first \(k\) after missing edges is within \([.30b,.70b]\) near. Far the original \(k\) intervals and safe first cutoff \(.49b\) remain in force.

Near the second share sum after rounding and correction satisfies \FitDisplay{D_i\le .607t_i+.607(.002506n)+.01n+.016n+\ell/2+2
       <.607t_i+.02753n<.635t_i .} Thus \(P_i=T'_i/b-D_i>.36n\), using \(T'_i/b\ge t_i-u\). The untouched regular reserve has degree \(\ge.64t_i\) since previous target heads cost at most \(s+2b\). Far the original second-load and \(P_i\ge.19n\) bounds hold by the same row comparisons. Most importantly, after crossing and the cycle \textbf{maximum degree cannot increase}: every remaining guest and tail degree is at most \((1+\delta)t_i\) before splitting off the \(D_i\) regular copies, whereas the average is at least \((1-\delta)t_i-s-2b\). Subtracting \(D_i\) at every vertex and from the mean proves \FitDisplay{\Delta(\text{first graph})-P_i\le 2\delta t_i+s+2b.} This pays \(s\) only once; using \(2u\) as a substitute in near would lose the later coloring margin. Hence equitable matchings have relative deficit at most \(d_f=5\cdot10^{-7}\) far or \(d_n=.014\) near, including one edge of rounding each (\(1/b,\ell/(2n)<10^{-100}\)).

Far use WD2's \(6\cdot10^{-5}\) damaged-list tolerance with \(d_f<\eta/50\). Near use \(\chi_0=.02\) in M §6, \textbf{only} for safe pairs with \(k\le.325b\). Its Galvin start still holds since \((1+2\chi_0)k<b\). In the no-augmenting-path argument the computed lower bound is now \([1-.325(2+3\chi_0)(1+\chi_0)]k>.31k\). The upper bound remains \((2.5\chi_0/(.5-.325))k<.286k\), a contradiction. The other hypotheses hold: \(2+k/(1-.014)<b\) for \(k\le.70b\), and \(2+k/(1-.014)\le1.02k\) since \(k\ge.30b\) and \(2/b\) is negligible. Also \(B_*/b\le2\cdot10^{-14}\) fits \(\chi_0 k/b\) far and near. Consequently the exact prescribed-size proper recolorings, color ownership and count of leftover heads after the first payments all hold.

For the pure VL return no safe-shift is needed, since there is no damage. The actual near span of \(w_i\) gives \(|x_{ij}/b-.5|<.005\) (use span \(\le\eta n+2un\) and \(\ell b=2n+1-s\)); the far bound stays in the original interval. Thus its unshifted \(.49b,.51b\) near shares, fair directions, \(P_i,D_i\ge.22n\) and regular reserve are still valid. The same degree drop proves the old first-matching inequalities. All final totals, parities, unused-target sets, and actual tree embeddings are still those of the exact original construction. \(\square\)
\subsection{Direct Links Using Ordinary Edges}\label{src:Normal-directs}
\noindent\emph{Archival source: }\nolinkurl{proof/Normal-directs.md}\par\smallskip\noindent\emph{Use the offered normal physical edges also on direct links}\par\smallskip
These are \textbf{conditional public, geometric and message inputs} at \FitDisplay{U=10^{224},\quad U^{11.60}\le N\le10^{8100},\quad
 v=\log N\le\min(N^{.0015},U^{.020}),\qquad
 x=4.40,\quad w=2.43,\quad K<U^{2.439}.} Use \hyperref[src:Conditional-steps]{Conditional-steps} (CS), its hypotheses on frozen prefixes, supports, old and prospective roles and actual laws, and the \hyperref[src:Balanced-interior]{Balanced-interior} (BI) P construction at this rank. Keep \(T=U^{-x}N/v,\ e=U^{-w}/1000,\ \eta=U^{-w}\), \(\zeta=10^4\eta,\ X=8.5\cdot10^{41},\ Y=10^{85}\). The P relative rebate may be \(a=10^{-437}\), with actual \(a_{yz}\ge10^{-477}\); use the true physical and slot forecasts and both coupled raw tests with their respective rate bands. Require the actual physical fit and slot and tilt conditions. This lemma does not establish the adaptive pressure comparison, its losses from spent addresses, the matching or the terminal laws.

On S keep the raw direct price. On P use the same \textbf{normal physical offer} for the direct factor as for ordinary edges. In particular its normalized tag is \(E\), of price at most \(3/S<X\). The rule uses this preliminary factor only at available physical sites, never at a dummy or prohibited site; if a preliminary token is erased or spent it cannot be used again. A direct placement actually pays the physical edge and bars all subsequent use, including by main atoms. The secondary factor \(C\) and backup physical factor keep their disjoint raw subcolors of price \(Y\). No raw direct bit is needed on P. No direct use of \(E\) on P spends a protected raw physical edge.

\subsubsection*{1. Three true surpluses}

Take \FitDisplay{\begin{gathered}
 q_0=3U^{4.40}v,\quad B_0\le D=U^{6.849}v,\quad
 D'=U^{-1.674}D,\quad V_b=U^{4.65}N^{.0032},\\
 V=U^{6.87}v,\qquad R_h=U^{6.02}v .
\end{gathered}} All sort, branch and nonbranch cap proofs of CS use the same bounds with the actual exponents. For example \FitDisplay{\begin{aligned}
 \min(T,eT)&>8K,\quad N>100(q_0+1)K^2,\quad D(q_0+2)<N,\\
 T/K-q_0-2&>2N/D,\quad B_0<N/(10K),\quad
 B_0/N<U^{-4.73},\quad K/T<U^{-4.74},\\
 V/N&<U^{-4.7125},\quad 5V+q_0V_b<U^{-2.49}N,\\
 q_0&+2U^{.2}q_0^2+2N/U^2+100/\kappa^3<3U^{-2}N .
 \end{aligned}} Here \(V_b\) covers the earlier degree cap, including hubs, whereas the number of \textbf{hub occurrences} at a label is at most \(2U^{.2}q_0\). The two thresholds for effective mass are \(T,eT\) as in \hyperref[src:Weighted-old-balls]{Weighted-old-balls} (WOB). In the experiment realizing the protected intensities use \hyperref[src:Provisional-floor]{Provisional-floor} (PF) with \(M_j=\max(1,N/(w_jD'))\le U^{1.674}\). The temporary incident increase \(20V_b/D'<U^{-.40}<\kappa^2/100\) even at the upper endpoint leaves the required capacity and clipping slack. Keep its \textbf{full} overlap score and its final independent thinning to the true intensity before coloring. In every earlier layer the point price of a normalized pin uses \(D'\), not \(D\).

Use the following cutoffs for the \emph{true} number \(w_j\) of free pins, with \(0<w_j\): \FitDisplay{\begin{array}{c|c|c}
 \text{class}&\text{range}&\text{true relative surplus}\\ \hline
 s&w_j\le NU^{-5.525}&U^{-2.24}\\
 m& NU^{-5.525}<w_j\le NU^{-4.93}&U^{-2.82}\\
 l& NU^{-4.93}<w_j&U^{-3.11}.
\end{array}} These are actual pre-draw choices; they are not determined by the later winning numbers. For the small pool and the union of the small and middle pools prelist the same unmodified incoming mass as in CS, masking by the deterministic pool. With \(d=5.525,4.93\) the respective initial and center fractions are at most \(8q_0U^{-d}\) and \(4U^{.2}q_0 U^{-d}\). Including the count tolerances proved below, both fractions are at most \(U^{-.89},U^{-.30}\) respectively. Indeed the second of the two bounds has exponent at most \(4.60+.020+\log_U12-d\). Thus the real unused-winner bound is still \(20U^{-3.11}N\) by the same independent injection chord: charge the relative surplus and count error times the actual applicable mass, and sum \(U^{-2.24-.89}+U^{-2.82-.30}+U^{-3.11}\). The largest true relative inflation \(U^{-2.24}\) also satisfies \(2U^{-2.24}<10^{-477}/4\).

Use \FitDisplay{\begin{gathered}
 \epsilon_{\rm initial}=U^{-5.95},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)=
 (U^{-3.285},U^{-5.65},U^{-2.52}/D')N^{-.0002},\\
 (A_p,A)=(U^{3.515},U^{5.88})N^{.0003},\quad
 W_f=W=U^{2.755}D'N^{.0003}.
 \end{gathered}} The full indexed degree factor \(U^{.227}\) and the initial weighted two-step degree give these caps, including mates as before. In particular \(4U^{5.95}+A+2<R_h<V/10\), \(A_pD'/N\le U^{-2.8891}\), \(W/N\le U^{-3.6491}\). Indeed \(5.175+.0018(11.6)-11.6=-6.40412\). Keep \(L+3\le300,\ q<U^{.396}\), and the conditional overload bound \(N^{-8}\). One may condition on up to four prescribed successful copies here: replace \(2/h\) by \(4/h\) in the exponent preceding \(-9q/h^2\) in \hyperref[src:Quadratic-pilot]{Quadratic-pilot}. As in PF the one-end predictions compare only to the earlier means. The same \(1000U^{20}N^{-8}\) absolute bill is negligible.

\subsubsection*{2. Direct and mixed pin readings}

Keep the ordinary incoming price both inside and outside the tested list as in CS §2, using the \textbf{deterministic} reciprocal inside the priced test and the physical eligibility indicator outside. For every one-hub adjacent prescription factor out the second conditional density \(F(z\mid y)\), even if \(y\) itself is not the first position. It is deterministic at the two prescribed labels. Thus on P the remaining one-hub mixed numerator has true positive mean at most \(10^4\), with its original normalizations. In detail:

\begin{itemize}
\tightlist
\item
  At a prescribed first site the variable factor is the first conditional density times the normal edge. The normalized edge has unit upper mean against the pin predictor on its properly separated support, before any further nonnegative erasures. Integrating the intended density against the pin gives a child density at most two. Otherwise the variable conditional marginal averages to the corresponding bounded marginal. Distinguish here a genuine single-guest average from a sum of suprema over all guests. Exceptional prescribed sources use their actual restricted marginal, or the independently permitted fallback on the allowed arguments.
\item
  In a priced incoming list for a first-child hit, the initial mean uses \(O_g(y)F_g(z\mid y)\bar E(y,z)
  \le20/S\), first weights at most \(10m_i\) in each guest, a slot of unit upper mean and \(\sum_i m_i\le SnN+2N\). This costs less than 200. The exceptional-guest remainder of CS is negligible. Omitting the deterministic price on the same eligible lists does not increase the positive majorant.
\item
  For other incoming or slot-only auxiliary lists without this saving use the old \(10^5 X\) positive upper of CS; give them the auxiliary tolerance below. No priced P first-child or internal physical comparison requires this larger majorant.
\end{itemize}

On P the one-direct pin numerator now has a nonraw factor \(E(p,y)\). Require \(i,y\) to obey the \(Q_1\) guard at this probe, in particular when placing a new anchor at \(y\) immediately after a free pin of guest \(i\). Use the guard only for such first roles; it is not a general ban on normal resources. Initial nonadjacency is retained. For a one-hub positive prelist the absolute first mean of this direct factor against the pin is at most two, as in a mixed comparison. The point range is at most \(X D'/N\) up to thinning and \(X D/N\) afterwards for its normalized indicator. On S keep the raw one-direct factor with the original direct variance bound. Also include in the prelisted unmodified one-hub estimates the test of \(1/O_g(p)\) on its permitted support, one at any required bounded fallback, and zero off the support. It is at most \(X\), of first mean at most two. Use its positive numerator upper with the direct-class tolerances; it gives in particular a mean below ten on the actual available permutation list.

For clarity, these are the per-layer tolerances in powers of \(U^{-1}\), each with the factor \(N^{-.0002}\): \FitDisplay{\begin{array}{c|cc}
 &\text{through the merges}&\text{last thinning and colors}\\\hline
 \text{general unmodified}&2.39&2.29\\
 \text{direct}&2.34&2.15\ (S),\ 2.20\ (P)\\
 \text{mixed}&2.20&2.08\ (\text{priced P}),\ 2.00\ (\text{auxiliary})\\
 \text{individual middle count}&2.845&2.845\\
 \text{individual large count}&3.135&3.135
\end{array}} The actual raw exponent \(N^{.999}/(U^{6.54}V_b)\) exceeds \(N^{.003}\). The general three pre-thinning powers including reads are at most \(\max(4.78+.06,4.68+.40,4.40+.85)+.227+.046<5.53\) before \(D'\). Here use CS's stripped, one-direct and mixed auxiliary stops, through the first failure; the new direct P comparison fits even twice the point multiplier in its power. At final thinning there is no joint drift on the separated names, even on the P direct comparison: at a pin and the incoming physical test the only way to share a selected edge is at a fixed hub of the guest. Use CS's constant read and squared-error bounds. The powers before true \(D\) are at most \FitDisplay{\max\{4.58+.12,\ 4.30+\log_U(50Y),\
       4.40+.20+.06,\ 4.16+.402+.03+.04,\
       4+.622+.03\}=4.70 .} The fourth power uses point bound \(U^{.402}D/N\) and total conditional absolute sum at most \(U^{.03}\) by the positive means just proved. The factor \(U^{.04}\) pays for the constant read, jump and both signs. There is one such final exposure. Indeed \(4.70+6.849+.0019(11.6)<.998(11.6)\). For individual middle and large counts the earlier or true point bound can always be taken at the individual inverse size. Their powers are at most \FitDisplay{5.69+.06+.227+.046+5.525=11.548,\qquad
 6.27+.06+.227+.046+4.93=11.533 .} These exponents still exceed \(N^{.001}\) after the displayed small powers of \(N\).

The measurable erasure bill is \(8A_pD'/N\) by PF, using the chord exponent at least \(A_p U^{-1.674}\) on the weighted indicators. On a large count also use \(2A_p U^{4.93}/N<U^{-3.15}\); the weighted bound itself suffices on a middle count. For the P direct comparison charge \(10^4 X A_pD'/N\) on this preliminary erasure; keep the aggregated-only direct claim for S. The mixed cost \(10^6 X^2 A_pD'/N\) and all the other permitted losses in CS §2 fit unchanged, with \(d_*=U^{-3.50}N^{-.001}\): \FitDisplay{20q U^{.2+1.674}q_0/N+40B_0/N<d_*/10,\qquad
                 d_*N/D>N^{.04}.} Thus count errors are at most \(U^{-2.28},U^{-2.83},U^{-3.12}\) on the three classes. They justify the earlier surplus calculation. Use \FitDisplay{\rho_0=U^{-2.27},\quad
  \rho_D=U^{-2.14}\ (S),\ U^{-2.19}\ (P),\quad
  \rho_E=U^{-2.055}\ (\text{priced P}),\
         U^{-1.99}\ (\text{auxiliary}) .} For instance the P direct drift is \(\le 800X D'\epsilon_1\); the mixed drift \(800U^{.402}D'\epsilon_1<U^{-2.10}\). The denominator charges \(40U^{-2.28}\) and \(4\cdot10^5 X U^{-2.28}<U^{-2.067}\) suffice. In summing the at most 300 earlier tolerances do not multiply the last tolerance by that count.

\subsubsection*{3. Normal direct tests and masks}

Use the lists of CS §3. On P replace direct factors by normal physical factors, with the same separation for \textbf{all} fixed physical centers of a main direct comparison and the same initial hub and nonmate exclusions. Do not use any upper based on raw disjoint direct subcolors on this branch. The two exceptional comparisons are detailed below. At a variable slot the normalized shadow is \(U_i\), the normal \(G_i\), the backup \(W_i\); at an incident physical address write \(E_r(t)=E(r,t)\) and \(C_r(t)=C(r,t)\). All are preliminary at these tests. Repeated raw bits are treated exactly as before.

In WOB §3 use the five tolerances with powers \(4.86,3.55,4.72,3.40,4.20\), times \(N^{-.0002}\). In particular the later power before fixed constants is at most \FitDisplay{\max\{2(4.86+.564),2(3.55+1.94),2(4.72+.54),
            2(3.40+2),2(4.20+1.22)\}+.227<11.21 .} Use the corresponding raw ranges without the read power; \(N^{.998}/U^{11.40}>N^{.01}\) suffices. The S three-direct test retains its special comparison; the P three-direct numerator at a meeting has only the varying shadow and three distinct normal physical tags, range at most \(2X^4<U^{.754}\). Products with an ordinary physical probe on a nonmeeting primary retain at most one earlier direct; no additional direct factor is introduced by a role's separately evaluated exterior. On P the products are now ordinary nonraw stars. At their separated fixed names use the true weighted raw bias of \hyperref[src:Direct-side-roots]{Direct-side-roots} §2, the one-end pilot comparison with distinct specified addresses, the full score and the constant final read. No dependence on an unavailable offered edge is assumed away. For \(R\le U^{1.22}\) the initial bias \(10^5R U^{-5.95}\) and drift \(800(L+1)R\epsilon_0\) are each below \(U^{-4.40}\). For regular \(R\le U^{.564}\) each is below \(U^{-5.05}\).

The WOB old estimates use their actual total bounds. In the pure-direct comparison on P the preliminary normal row or column has total \(\le2N\), by the same one-factor comparison with its expectation at most one on the legal domain. Restore it only for an upper. In the other products the positive envelopes after taking out the densities use the ordinary normalized tags on distinct addresses, so the same \(10,100X^2,10^3X^3\) majorants apply. In particular \FitDisplay{\begin{gathered}
 V/[(q_0+2)U^{1.22}]>10^6v,\quad
 10^6X^3 V/N<U^{-4.12},\\
 10^5U^{1.22}(R_h+V_b+1)/N<U^{-4.31},\\
 100Y(R_h+V_b+1)/N+10^5V/N<U^{-4.68}.
 \end{gathered}} This gives \(\omega_g=U^{-4.11}\) and pure-direct allowance \(U^{-4.55}\) apart from the exceptions specified below. For the uniform backup retain its former full separation, history and corrected incoming masks. The price \(100U^2(K+20)V/N<U^{-.26}\) suffices for the \(.01\) allowance; keep paid contacts separately.

\textbf{A free pin as an earlier direct end.} A P anchor immediately after a free pin at \(p\) has this one earlier link, not two. Its pair \(i,p\) need be only \(Q_p\)-far. The corresponding prelists have the unchanged unmodified ideal terms and the one extra possible drift at this pair. In the unprescribed averaging of \(O_0(t)U_i(t)E_p(t)\) it costs at most \(1600X^2\epsilon_p\). For the further predecessor test against \(E_y(t)\) allow \(1600X^3\epsilon_p\); the tested \(y\) satisfies the other full guards. The latter tolerance is \(<U^{-2.70}\). This is \textbf{additional} to the ordinary error, not an assertion of \(\omega_g\) at a weak pair. For a primary comparison of its moving image \(t\) against an ordinary edge, scale the deterministic coefficient after the separate late-secondary comparison by its true upper. For a first position this uses \(O_0(t)F(y\mid t)\bar E(t,y)\le20/S\); the edge's indicator is still tested. For the two-position orientation allow \(2000/S^2\) by BI's propagation with the tested edge included. Such scalings are fixed at the original names and on legal domains; the allowed fallback roles keep their separate exceptional charges. Only \(U_i(t),E_p(t)\) remain as varying price ceilings after this scaling; no indicator was divided out at a forbidden site. Hence even the two-position additional bill before frozen slots is at most \(10^7X^2\epsilon_p/S^2<U^{-2.52}\). The frozen slots are summed with their actual weighted bounds, not multiplied by a further \(X^2\). These estimates include the positive prelists with \(O_0(t)\) canceled by the permitted reciprocal of §2. The free-pin assignment itself was already made; no conditional law given its later successful continuation is being used.

In the other direction the fixed probe \(E_y(p)\) tested \textbf{in} the injection at \(p\) requires \(i,y\) outside \(Q_1\), as specified in §2. In the legal candidate row for the subsequent direct endpoint this excludes at most \(W\) extra sites, of price at most \(2X^2\) each. At fixed host \(y\), it suppresses those first roles in at most \(W\) guests, so use the counted weights, not a pin test evaluated on a missing guard. For instance the ideal first-child pressure costs at most \(200 X W/(SN)\) in one order, from \(m_iG_i(z)\le N\), one shadow and the true first joint; for a dropped moving-primary part of the two-site comparison, \(2X^2W/N\) times \(2000/S^2\) times the weighted two-slot bound \(2S\) suffices. An unweighted link-only upper may simply omit these nonnegative roles. No such \(Q_1\) restriction is needed on S.

\textbf{Additional simultaneous probes.} Prelist the \hyperref[src:Direct-addresses]{Direct-addresses} (DA) upper tests at the actual used role weights of §2 of that proof. More specifically on P include \FitDisplay{\begin{gathered}
 \sum_t B_i(t)U_j(t)E_r(t)E_y(t)\le10N,\qquad
 \sum_t B_i(t)U_j(t)E_r(t)C_q(t)\le10N,\\
 \sum_t U_i(t)E_r(t)E_y(t)E_z(t)\le10N,\qquad
                   B_i=G_i\ \text{or}\ U_i ,
\end{gathered}} and all subproducts. Require distinct physical centers, all initially nonhubs of the participating guests, and distinct guest names in a two-slot product. The pair of the two guest names obeys the supplementary guard below. For the other pairs of nonraw fixed names use the original \(Q_0\) guards or the following weaker, \textbf{comparison-only} guards. On initial nonadjacent names use both the initial squared incidence-weight cut and the full overlap cut at \(U^{-1.00}\) (the latter with \(N^{-.0002}\)), of extra degree at most \(U^{1.24}N^{.0003}\). In particular \(Q_p\) separation suffices for \(i,r\); distinct physical centers may use these weaker pair cuts. If a third center of an actual trial meets a weaker-cut partner of two fixed centers inside one guest, the number of such incidences is at most \(6T(1+U^{1.24}N^{.0003})\) by its true earlier-link degrees and injectivity, or one uses a different explicitly paid exception. At very large \(N\) this particular weak degree can also be taken as \(U^{1.24}v\): the actual indexed threshold factor \(N^{.0002}\) can be omitted for these \textbf{constant-error} supplementary tests, since the finite indexed degree is \(\le U^{.227}\) throughout. Use this latter version for the incidence charge, which then satisfies \(6T(1+U^{1.24}v)XY^2<X^2\eta N\). This excludes no new actual assignment. The raw center \(q\) in a \(C_q\) test requires no mutual distance from \(r\): the addresses are distinct and the entire raw vector at \(q\) is disjoint from the slots' possible hub partners and from \(E_r\)'s own physical bits. The candidate labels equal to fixed physical centers have zero contribution or can be omitted. Products with a repeated physical address are not being assigned the displayed mean.

For a two-slot comparison, including (A) of \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower}, the deterministic bad guest family may omit just the guest itself, the fixed rows and guests carrying a hub at a tested center, and those with initial squared incidence-weight at least \(U^{-1.64}\) against it. The last number is at most \(4U^{1.64}\) by the row and column sums in Direct-side-roots §2. \textbf{One need not discard every cohub.} The same raw covariance calculation gives at most \(10^5X^2Y^3 U^{-1.64}<1/100\) for this possible overlap, including the mate convention; raw physical auxiliary probes are still required to be disjoint from all slot hub inputs. Retain the actual supplementary postpilot score guard at \(U^{-1.64}N^{-.0002}\) of degree \(\le U^{1.88}N^{.0003}\). For a still present pair of nonraw factors the cumulative drift is bounded by the full score, at most \(800 X^2Y^3 U^{-1.64}\) in (A), and on the additional weak probes by at most \(10^4\max(X^4,X^3Y)U^{-1.00}<1/100\) for their other pairs. The initial weak errors satisfy the same limit even with \(10^5\) in place of \(10^4\). The one-end and later conditional comparisons need only constant precision: the weaker exponent \(N^{.998}/(U^{3.2}\max(V_b,D))\) suffices. Thus one has the upper ten on the stated products and the same (A) upper. All these uses of initial coincidences concern the true raw means, \textbf{not} independence of the indicator colors.

The combined fixed and supplementary bad groups at the bounded number of centers have size below \(U^{-2.75}N\); use deterministic restricted upper lists at error \(U^{-2.20}N\) before restoration, as in CS §3, including the scaled link and meeting weights. For the added postpilot guard pay \(20D U^{1.88}N^{.0003}<U^{-2.75}N\) by the true \(2D/N\) conditional point bound, with its corresponding \(5\eta\)-scaled version. No such chosen subset is introduced into earlier predictions.

Include also the \(G_i\) and \(U_i\) options at a fixed further separated label on the earlier-end link probes, just as for the shadow in CS §3. Use them on the prospective secondary links as well; the established public upper is unscaled on the \(5\eta\)-divided list and the actual jump is at most \(10TX\) in a hit, not an \(\eta\)-divided jump. The direct one-hub prelist is still below ten. Include in particular \FitDisplay{\sum_t G_i(t) C_x(t)\le2N} at each initially nonhub center \(x\) of guest \(i\), on the complete distinct-address domain and both reference sides with the usual own-index and mate conventions. It is one preliminary normalized slot and one raw physical probe whose address is not a hub input of this slot; the initial unit bound and zero merge drift suffice. Retain CS's repeated-mask, supplementary raw and backup tests and their ranges, now at the true physical rates. These are prelists, not claims conditional on survival or on later selected endpoint sets.

\subsubsection*{4. Ordinary steps and late costs}

Use CS §4 with the same stochastic step rule and actual earlier history. First record the public and geometric comparison \textbf{before} the additional adaptive erasure of played direct addresses. Thus it leaves their loss in the real denominators and numerators to the separate chronological estimate; it does not assign a played physical edge to any other role. The earlier occupied slots and used skeleton edges already in CS remain charged. Test the scaled continuations and their normalized oscillations with the actual deterministic kernels, including unit normalization at the uniform last step. The regular allowance is \FitDisplay{3U^{-4.82}+100U^{.385}(K+20(R_h+V_b+1))/N
            +10^5V/N<U^{-4.66}.} On exceptional steps use \(U^{-2.72}\); indeed \(100U^{1.94}(K+20V)/N<U^{-2.73}\) and the corresponding stochastic and drift charges are smaller. On the true first free-pin entrance add \FitDisplay{800U^{.752}\epsilon_p+100U^{.752}W/N
                                  <U^{-2.51}.} The S raw-indicator versions keep error below \(U^{-3.24}\). For a prescribed initial root use the relative version. For a variable parent the scaled function to the prescribed child is the actual bounded one. The sum of regular oscillations is still at most \(10^{90}\); the geometric and tested terms on the CS scale allow \FitDisplay{\Delta_0=U^{-2.63},\qquad \Delta_p=U^{-2.48},} since \(10^{93}U^{-4.66}+100U^{-2.72}
+100KX^2Y/N<U^{-2.63}\) and \(100U^{-2.51}<U^{-2.48}\). These bounds continue to charge the same tested parts of the normalized telescoping after extra deletions, provided the actual denominators are \(\ge1/2\) and the one connecting-factor row still has mass \(\le2\). Indeed at each prefix subtract the constant of the ideal continuation before the normalized comparison, charge the numerator and denominator differences from the tests as before, and retain the actual erased sum of the centered continuation separately. In a step with a prescribed child the same division applies directly to its tested numerator and retained denominator. Thus the only additional error is the actual erased part, including the virtual earlier-end check at a prescription. These side conditions, and the extra error itself, are required in the shared-edge case. There is no new terminal assignment assumption.

Take old preliminary and grouped tolerances \(U^{-2.45}\) at rejection probability \(\le2U^{-2.49}\). The per-guest changed basic charge \(U^{-4.00}N\) follows by WOB with compensator \(200V\) and jump \(3T\). The true reversal and separate exceptional charge satisfy \FitDisplay{[3(T/N)V_b+10^5v](V+R_h)/N<U^{-4.42},
                  \qquad 3T|F_{\rm exc}|/N<U^{-3.84}.} For pure-direct and two nonbranch old terms take \(U^{-4.55}\), since \(400V/N<U^{-4.70}\) and Early-directs §5 gives independent smoothing exponent \(>N/U^{11.30}\). In that variance argument a P direct column now has the same preliminary \(2N\) bound, and old labels are still independent proposals at this comparison. Allow the full price \(Y\) on either branch. Thus \FitDisplay{10^4X^3Y^2[4U^{-4.55}+10^6Vv/N+V/N]<U^{-3.20}.} The additional link-only term \(10^5 X^3\eta Y U^{-2.45}\) still fits that bound in total. For one old direct use CS's actual weighted frozen slot calculation at \(U^{-2.45}\), with \(\sum_i m_iU_i(y)G_i(z)\le2SN^2\), and the same positive restoration in §5 there, not a charge on every role at the uniform product maximum. This costs \(10^4X U^{-2.45}+U^{-3.20}<U^{-2.24}\) on P and \(10^4 Y U^{-2.45}+U^{-3.20}<U^{-2.05}\) on S in the first-child comparison. Retain the true external prices and reduced coefficients for other comparisons. The already multiplied fixed-ball term \FitDisplay{400X D_{\max}^2[10^6(R_h+1)v+100(V+1)]/N} is below \(U^{-4.12}\) on P at \(D_{\max}=X\) and \(U^{-3.72}\) on S at \(D_{\max}=Y\). Use late centering \(U^{-2.97}N\) since \(5.94+.76+2.256+2.439+6/224<.995(11.6)\) and the grouped exponent also fits. Then \(10^3YX^6 K/T<U^{-3.21}\) and \(10^4(2X^3) W/N+U^{-2.97}<U^{-2.96}\) for the ordinary one-position (T2) bill. Keep unweighted sparse \(10U^{-4}\) apart from the separate link, old and directed-role bills.

Finally use the same comparison-only exclusions as CS §5 with \(a_{\min}=10^{-477}\) on P. We have \FitDisplay{\begin{gathered}
 20U^2V/N+1/N<a_{\min}/4,\quad
 C_*=\frac{10^3 X(V_b+q_0)}{a_{\min}}+10W+100V<U^{-3.60}N,\\
                 W'=U^{1.60}D'N^{.0003}<U^{-4.80}N .
 \end{gathered}} Drop the comparison-only term on S. In the weak tests the same threshold \(U^{-1.30}N^{-.0002}/D'\) and the constant post-thinning read work, with the true \(D\) only on that last exposure. The actual one-direction bound remains \FitDisplay{\frac{10^{10}}{N}\left[
 (2YX^6+X^3)V+X(V_b+q_0)/a_{\min}
                       +W+XW_f+X^6W'\right]< U^{-3.10}.} The first term has exponent below \(-3.16\); \(100(V+C_*+W+|Z|+1)<U^{-3.085}N/16\). These are the \textbf{geometric} losses of the earlier construction, not a bound on extra paid direct edges. An actually paid normal address is already covered, not a new unused Normal token. Its effect on forecasts for assignments using other tokens and on earlier availability still requires the stated chronological pressure proof. \(\square\)
\subsection{Normalize the Stopped Coefficients and Charge Only an Attached Position}\label{src:Normalized-stops}
\noindent\emph{Archival source: }\nolinkurl{proof/Normalized-stops.md}\par\smallskip\noindent\emph{Normalize the stopped coefficients and charge only an attached position}\par\smallskip
This note replaces only \hyperref[src:Short-exit-estimates]{Short-exit-estimates} (SEst) and the \textbf{ordinary} matching hypotheses of \hyperref[src:Sequential-backup]{Sequential-backup} (SB). Use their conventions, in particular \(K=\lceil100U^{10}\rceil,\ \eta=U^{-5},\
e=\eta/1000,\ \nu=U^{-11},\ B=2K+2\le U^{10.01}\). S and P retain all their actual capacity and spending tests; in particular all one-position \emph{ordinary} probabilities used below have only normal slot, normal edge and possible secondary tags. Backup remains separate. We take \FitDisplay{U\ge10^{390},\quad X,h\le U^{1/5},\quad N\ge U^{130},\quad
 \xi=U^{-46},\quad T=\xi N/\log N,\quad
 \omega=U^{-20},\quad \tau_{\rm TM}=U^{-30}.} This is \textbf{conditional} on exposure at those scales; assume the same single-label, product, omission, geometry, pin, signed and adaptive interfaces as in SEst, with (8) of \hyperref[src:Tree-messages]{Tree-messages} (TM) at the indicated precision for \(j\le2\), and for continuation one with no prescriptions. It is not a change to any path or S terminal matching.

\subsubsection*{1. Normalize before running the stopped tests}

We have \(\log N\le N^{.0001}\) even at \(10^{50700}\) (the two sides there are less than 116742 and greater than 117480, respectively; use monotonicity of the ratio). The tests with the \textbf{actual} old skeleton size have \FitDisplay{B_0=7N/(eT)\le U^{51.01}N^{.0001},\qquad
 D=\lceil4K e^{-2}\log N/\xi\rceil\le U^{66.1}N^{.0001}.} Indeed \(U^{117.11}N^{.0002}<U^{-12}N\), so \(B_0+2<2N/D\le e^2T/(2K)\), \(B_0<N/(10K)\), \(B_0<eD\). Also \(e^2T>4K^2\), and even \(40K^2T<\eta N/10\). Thus the effective-mass, low-exit and parity checks of SEst still hold. We do \textbf{not} use \(\xi\le1/[200(K+1)^4U^{12}]\). That comparison bounded the old pair estimate containing \(100(K+1)^4 U^{12}(1+T)\), replaced in §3 below; the short-separator numerical consequence \(40K^2T<\eta N/10\), if needed, was checked directly. No factor from the old dyadic list is reintroduced.

In the stopped tests in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (Anchor concentration and error ledger) and SEst §1 take out the full \(U^6\) coefficient bound \emph{before} applying concentration. More explicitly, keep the predetermined basic masses and divide each bounded modifier of an individual evaluation by \(U^6\). A constant divisor is used throughout a test, including terms with smaller modifiers. Apply the same procedure to absolute coefficients. This only changes the tolerated deviation of the unscaled comparison; it changes neither the conditional expectations nor which trials at a crossing step are included. The new \textbf{normalized} tolerance is \(\omega N\). The following estimates are then valid.

\begin{itemize}
\tightlist
\item
  For a fixed tested host, the sum of conditional absolute expectations is at most \(100 U^4N\): use the \(2U^4/N\) point bound for new anchors, \(4/N\) for old ones and the unary (B) test with the deterministic basic mass majorant for injections. In the last calculation each independent hub permutation contributes at most one hit; one does not expose its last target conditionally on fixing the other targets. The individual basic mass here is at most \(10T\). Hence the centered jump is at most \(20T\) and variance sum at most \(10^4U^4TN\).
\item
  In unrestricted single-guest tests use the same increment bound and total basic mass \(\le10N\). In unrestricted all-guest tests scaled by \(1/N\), regrouped masses before that scaling can be as large as \(10N\), but the scaled individual maximum is 10 and the total at most \(20N\). For the corresponding pin permutations expose in decreasing basic mass as before. A transposition costs at most four times the current (scaled, when applicable) mass, so the sum of squared bounds is at most \(10^4TN\).
\item
  The unweighted charge tests, including the ones controlling the first stop, use modifiers of size at most one before this division; they may keep their former \(\omega N\) deviation unscaled. No reduction in precision is made for the separate entropy estimate, the fixed-neighborhood control or the pin-denominator estimates.
\end{itemize}

The normalized exponent \FitDisplay{\omega^2N/(10^5 U^4T)=10^{-5}U^2\log N} therefore suffices in every such stopped or permutation test. Returning to the original units adds at most \(U^6\omega\) at each normalized replacement. This is within the \(4U^6\omega\) allowance used before the external factors in SEst §2. In particular \hyperref[src:Separate-shadow]{Separate-shadow} (2) permits \(10^5 U^{12}\omega\): in the initial stopped comparison one restores at most \(U^6\), and in the predecessor comparison the complete grouped modifier including the possible other fixed direct, the shadow factor and one extra slot is already within \(U^6\). No repeated application to a previously bounded \textbf{error} is made. As in SEst, up to \(U^6\) of external coefficients and the extra \(X^3\le U^{.6}\) on the signed lower comparison fit the stated \(U^{14}\omega\) ledger. This accounting is independent of the exposure estimates that supply the tested means.

\subsubsection*{2. Prescribed positions}

For a signed approximation only one- and two-position marginals are needed: these are the single-site and primary-edge calculations (C), (E), (I), (J), (P2)--(P3) and directed internal-edge calculations, respectively. Three or more positions enter the higher incidence estimates solely via an upper bound. As in TM §3, that bound uses only continuation one with no future prescriptions, for \textbf{all} orders. The sequential backup uses that same continuation-one test. No three-position approximation is needed there.

For \(j=2\) there are at most two fixed slots, one fixed internal edge and two fixed attachments. For \(j=1\) at most three fixed resources occur. With the restored \(U^j\) the scaled error in TM §2 is thus at most \(8K U^7\tau_{\rm TM}\) in either case. Including up to \(U^6\) in exterior coefficients gives \(808U^{23}\tau_{\rm TM}\). In place of SEst (1) we have the same total allowance by \FitDisplay{E_*'=10^{12}\big(U^{14}\omega+U^{23}\tau_{\rm TM}\big)<U^{-5.9}.} The explicit structural and any integrated geometric losses are still paid separately.

\subsubsection*{3. Only the heavy pairs change}

At one \textbf{specified position} in an ordinary assignment the point bound is \(2UX^3/N\), as in Separate-shadow §4: the initial marginal or transition, normal slot and at most one incoming fixed physical tag each cost at most \(X\), and the possible secondary tag costs at most \(U\). This also follows from the one-position approximation in §2; the additive error is smaller than its spare factor. In \hyperref[src:Degree-credit]{Degree-credit} (DC1), a single new label shared by a slot and an attachment, or by two attachments, in an unspecified atom has at most \(T\) choices of incident atom per orientation. In each of them the position of that label is fixed, not a choice among \(K\) places. Thus, in place of (DC1), use \FitDisplay{(U^{54}+8UX^3T)/N .} The \(U^{54}/N\) still covers the entire light part by the all-order bound, exactly as in (DC1). No change is made to the color law for the backup or to its sequential exposure.

Take SB's rates, same restricted and light bounds and same higher hierarchy, but replace the \textbf{all-pair} normalized and entered-round bounds by \FitDisplay{b_2=U^{-44.2}/\log N,\qquad \bar b=U^{-32.1}/\log N .} Initially the all-pair cap is less than \(b_2/4\), by \(8UX^3\xi\le8U^{-44.4}\); \(s^{-J}\le U^{12.05}\) gives the stated entered bound. Every bound ratio from one order to the next is unchanged or smaller. Here are all effects of the larger entered pair bound:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  With \(J\lambda<U^{.02}\) the degree/credit drift is at most \(4B^2(J\lambda)\bar b<\beta/16\), where \(\beta=U^{-11.5}\). Indeed \(20.02+.02-32.1=-12.06\). The codegree drift is also below \(1/8\). In the codegree variance replace only \(4B^2(J\lambda)\bar b\), obtaining Bernstein exponent at least \(\min(N^aU^{-22.2},U^{11.8}\log N)\) for SB's \(a=.20,.27\). This still exceeds the \(1000\log N\) and \((10B+40)\log N\) requirements in the two ranges of orders.
\item
  The unit variance \((J\lambda)(256\bar b+64 B^2\bar b_{\rm L})\) is still below \(U^{-24.9}/\log N\) using \(\bar b_{\rm L}=U^{-45}/\log N\). Even with jump \(2B\bar b\), Bernstein at \(\beta/16\) still has exponent above \(1000\log N\).
\item
  In the four-vacancy drift the only change is the term \(11(J\lambda)\bar b\), still below \(U^{-31}\). The complete SB §4 sum remains below \(\nu/10\) after division by \(N\). Both exposure tolerances, the actual missed masses, the backup law and the simultaneous proposal bound remain unchanged.
\end{enumerate}

All uses of \(N\ge U^{125}\) in SB hold here. This proves the ordinary matching and the scalar substitutions; a corresponding exposure proof at \(N\ge U^{130}\) is still necessary. \(\square\)
\subsection{Old Primaries Without Auxiliary Hubs}\label{src:Old-primary}
\noindent\emph{Archival source: }\nolinkurl{proof/Old-primary.md}\par\smallskip\noindent\emph{Old primaries without auxiliary hubs}\par\smallskip
This is a replacement for the \textbf{ordinary-atom pressure} part of the exposed-skeleton argument. It does not assert the public mask, pin, geometry or matching hypotheses. It uses \hyperref[src:Side-exits]{Side-exits} (SE), \hyperref[src:Late-secondary]{Late-secondary} (LS), \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE), \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN), \hyperref[src:Separate-shadow]{Separate-shadow} (SS) and \hyperref[src:Reduced-spokes]{Reduced-spokes} (RS). In particular, a statement about old \textbf{primaries} does not replace the separate final smoothing of old \textbf{predecessors of new primaries}.

\subsubsection*{1. Inputs and cuts}

Use the two rows of RS, or the same local estimates at \(U\ge10^{275},N\ge U^{64}\), with \FitDisplay{X,h\le U^{.2},\quad Y_*\le U,\quad
 \eta=U^{-5},\ e=\eta/1000,\ \zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil,\quad T=U^{-26}N/\log N,\quad
 \omega=U^{-11.5}.} Use the preliminary and actual mask order of \hyperref[src:Delayed-skeleton]{Delayed-skeleton}: after fixing all deterministic arrays and placing the hubs, form the preliminary tags; then choose the old nonhub images; erase, without replenishment; only then inject the pins and place new anchors. Retain the actual sparse and test bounds of RS, including the SS stopped and grouped estimates and the smoothing of its final predecessor product. In (A) it suffices to separate the labels needed together: in particular at a meeting with two earlier direct neighbors these must be far from each other and from the guest. The opposite earlier boundary must accordingly be avoided if it will be in such a test; separation from \textbf{all} other old nonhubs of the guest is not required here. In the new-anchor comparisons charge proximity to the actual incident earlier labels and to the requisite opposite boundary, not the entire list of old names.

For clarity the following are sufficient specific geometry inputs for this replacement:

\begin{itemize}
\tightlist
\item
  The old nonhub choice is a fresh \(O_0(u)/N\) proposal on the full domain, conditioned on eligibility by redrawing, with \(0\le O_0\le2\) and at most \(U^{-11}N\) exclusions on each stopped step. Thus its probability at an eligible name is the full probability times a factor in \([1,1+3U^{-11}]\), and at most \(4/N\). No slot-color or protection restriction enters this sampling. A mark is forbidden at an occupied guest label or a label too close to the guest, for a paid edge to an earlier adjacent old label, or for a required separation from an opposite boundary as above. Caps on the stopped process are checked including first crossing, not by a further quota prohibition.
\item
  Write \(V_0\) for bounds on old occurrence, total incident old-skeleton edges, and number of incident suppressed skeleton segments at a host, counting also the applicable hub incidences. In reversing an old-edge prohibition it suffices to bound both played degree and number of prospective old-edge incidences. Let \(R_h\) bound each relevant host ball and let \(V\) bound the number of exceptional guests, guest-to-host forbidden counts in either direction, and old slot and physical erasures in each row or column. Factors of ten in these bounds are immaterial. Require \FitDisplay{(V+V_0+R_h)/N\le 10U^{-15},\qquad
  V_0(V_0+R_h)/N\le U^9.} In particular \(V_0^2/N\) need \textbf{not} be an error of order \(U^{-6}\). The old erasures on normal slots are occupied old guest slots or the deterministic public prohibitions; erased physical factors have the stated incidence bound. The exceptional host set \(F\) has size at most \(U\), and allowed restricted marginals differ from the full ones by at most \(100U^4 V/N\) as in EE §1 (enlarge \(V\) to include \(|F|\)). For example \(V_0=U^{31.25}N^{.0006}\), \(R_h=U^{20.9}N^{.0006}\) fit these comparisons.
\item
  Use the preliminary centered means with error at most \(U^{-11.5}\) after scaling bounded coefficients to modulus one. The extra means needed here have only one preliminary normal physical tag \(\widehat E(u,y)\) in the variable \(u\), with the deterministic old-law and one- or two-position coefficient, or one preliminary normal slot \(\widehat G_i(z)\) in the variable guest \(i\) with the deterministic grouped coefficients. These are single-address versions of the usual public tests, with the same deterministic omissions. Include them before the old draws for each prescribed orientation, position or grouped array. There are polynomially many, not a union over adaptive weights.
\end{itemize}

\textbf{Cut change.} Keep only the original \(B(v)>T\) hubs, \(B(v)=\sum_{w\sim v}\min(K,|C(v,w)|)\). Keep the parity marks, hull, paired boundary scan and meetings of SE, with low defined by both \(B,A\le eT\); do \textbf{not} turn any further swallowed position into a hub or demote its off-hull neighbors to direct side roots. This does not release old edges, change the boundary test or make a new terminal position eligible inside the skeleton. As in SE and \hyperref[src:Mass-exits]{Mass-exits}, \FitDisplay{q_0=3N/T,\quad B_0=7N/(eT),\quad
 \#\{\text{old positions}\}\le B_0,\quad
 \#\{\text{meetings}\}\le2q_0 .} Original hubs have all hull neighbors swallowed and use the usual free pins; their ordinary incidences do not pass through the old nonhub rule. For all remaining old positions \(B\le T\). Use LS's unpromoted size cut and branching closure. Deleting the side-root operation only decreases the bound on the number of new anchors: \(a_i\le2N/K<.03\eta N\), at most \(2a_i\) links and as many special positions. The size count uses the entire remaining forest, including the off-hull subtrees not demoted. At any primary or secondary the basic mass (sum of \(1+d_v\) over its incident atoms) is at most \(3B\le3T\); the primary edge count \(m_a\le T\). Each basic or depth-at-most-two grouped array used separately has total at most \(10N\) per guest as in EE §1. These arrays, including the cropped edge orientations, are fixed before the old draws. Only \textbf{basic} masses have a \(3T\) bound.

The exceptional-primary \textbf{structural} class now consists of meetings, not all old nonhubs. Its total \(B\) is at most \(6eN\), so its atom mass is \(\le18eN\); SE's earlier-direct meeting-child bound remains \(6eN\). At old nonhubs charge \textbf{links}, not the entire old \(B\)-mass: their conditional expected total at a fixed host is at most \(4(2N)(2\max_i a_i)/N<.48\eta N\), with jumps at most \(T\). The same test below at tolerance \(\omega N\) puts these within the former cap. With the original pin-link, new-anchor and meeting tests this preserves the SS stop. No small total for the old primary atom incidences is used.

\subsubsection*{2. Conditional averaging in a guest}

Use throughout the following stopped estimates. For a fixed-host hit, divide the modifier by its stated ceiling before applying the martingale bound. At most \(20N^2\) total basic weight and probability at most \(4/N\) give conditional variance sum \(\le240TN\) and jumps \(\le6T\); for a whole single guest the sum of squared ranges is \(\le120TN\). Thus at tolerance \(\omega N\) the failure exponent exceeds \(\omega^2 N/(10^5 T)=U^3\log N/10^5\). Include the first crossing and set subsequent increments to zero. In particular every fixed label receives at most \(100N\) actual basic weight per array, and at most \(40V+\omega N\) from the exceptional guests. The same argument at a prespecified ball or on grouped arrays uses the original all-guest scaling or SS chord tests, not a \(T\) bound on grouped masses. All statements are simultaneous on the original probability space.

For (C) and oriented internal edges perform the LS replacement first in the \textbf{sum}. Its bound before removing the primary is a predictable majorant with the secondary tag removed. Every old nonhub primary was placed before this secondary. A nonmeeting secondary has just its incoming bridge, and a meeting secondary contributes at most LS's \(12Kq_0\) mass; the LS test and timing therefore still apply. Keep the primary, later-distance and erasure losses separate as in RN. In particular the LS majorant is justified below by the resulting nonspecial calculation, not by assuming the two-sided conclusion for special positions.

At an old nonhub the leading scaled expression left to average in its image \(u\) is \FitDisplay{f(u)\widehat E(u,y)^j,\qquad j=0,1,\qquad |f|\le X^2,} possibly with \(z\) in place of \(y\). Here \(f\) is the ideal conditional marginal scaled by \(N\) or \(N^2\); a first child supplies the only possible primary tag. The ordinary slot tags and, for an internal edge, the tag on \(yz\), are held outside. There is no shadow tag and no earlier direct factor in this old primary's sampling: prior skeleton edges have already been paid. No distance to an unrelated old neighbor is imposed on the ordinary atom. The public one-tag test and the conditional proposal formula make the conditional average differ from \(N^{-1}\sum_u O_0(u)f(u)\) by at most \(20X^3U^{-11}\) apart from the exceptional-law convention below. Indeed missing labels cost at most \(2X^3U^{-11}\), the normalizer at most \(3X^3U^{-11}\), and the preliminary test uses the stated normalized deterministic coefficient. Center with the one-guest estimate above at scale \(X^3\). Integrating the ideal conditional marginal against its designated first law gives its ideal marginal, including a uniform last step when prescribed. The pointwise upper bounds use nonnegative terms, so all further suppressions can be dropped on that side.

For exceptional guests use the prescribed restricted law on its allowed domain. For the ideal average extend the test by zero on forbidden arguments; the full-to-restricted correction costs at most \(100U^4V/N\) times the modulus. At an actually forbidden primary use the bounded fallback of EE §1. Its mass in one guest is at most \(3T|F|<U^{-24}N\) by injectivity. At a fixed primary label, even a forbidden one, the entire exceptional class costs at most \(40V+\omega N\) basic hits, as above. Thus one does not assume the full label law agrees with the restricted law on forbidden arguments.

For a lower or signed comparison charge the difference between preliminary and final \(\widehat E(u,y)\) separately. For a fixed guest, summing over \(y\) costs at most \(10V\) lost addresses per actual image. For a fixed \(y\) in a column sum or in the internal-edge test over all guests, at most \(10V\) images are lost, each with actual basic weight \(\le100N\). The normalized cost is at most \(10^3X^6 V/N\) in either summed comparison. Proximity of \(u\) to a prescribed name is charged in exactly the same way with \(R_h\). Ordinary slot erasures in the remaining guest averages are paid by their own sparse counts. These are row and column estimates where (C) uses them; they do not assert a two-sided individual slot estimate at an erased address. For internal edges the signed calculation applies to each permitted pair in both orientations. Other predecessor and secondary prohibitions retain the actual fixed-neighborhood losses of LS and RN. In particular there is no illicit conditioning of a public test on the final erasures.

\subsubsection*{3. The fixed old endpoint, including the extra slot}

At \(y\) use \(b_a=m_a\), or \(b_a\le X m_a\) for the sum of the first-child conditional probabilities at \(z\) scaled by \(N\) as in EE §6. Write \(W_i=1\) or \(\widehat G_i(z)\). Deterministically split off the special first children for the upper calculation and all bridges for the lower as in WS and RN; their primary-edge costs use the \textbf{link count}, not the special degree. For the degree test use all \(m_a\). Apply the fixed-host estimate with ceiling \(X^2\) to the old part of \FitDisplay{\frac1N\sum_{a:r_a=y}b_a W_i .} Its conditional sum has the form \(N^{-2}\sum_a b_aW_i O_0(y)\mathbf 1_{\rm eligible}(y)/Z_a\), where \(Z_a\) is the eligible probability of a full proposal. Replacing \(1/Z_a\) by one costs at most \(120X^2U^{-11}\). For the upper bound add all omitted terms. To justify the lower bound, sum \textbf{basic} masses of exclusions of the specified \(y\) before multiplying by \(2X^2/N^2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Occupancy at a hub or earlier old site, or a guest too close to \(y\), costs at most \(10(V+V_0)N\) up to the fixed incidence constants. The exceptional-guest convention may also be paid at this scale on the ideal side.
\item
  The played edges at \(y\) have at most \(V_0\) opposite names. Each such name carries at most \(V_0\) prospective skeleton-edge incidences, including incidences of hubs and counting earlier occurrences with their \textbf{full} forward degree. Thus there are at most \(V_0^2\) failed attempts of this kind, each of mass at most \(3T\). For a required opposite-boundary separation there are at most \(R_h\) possible earlier names and \(V_0\) incident segments per name, again of mass at most \(3T\). These bounds may use final supersets of the actual exclusions. In the normalized sum the combined loss before modifiers is at most \FitDisplay{3(T/N)\,V_0(V_0+R_h)/N\le 3U^{-17},} not a whole guest per failure.
\end{enumerate}

The remaining expression is the deterministic grouped coefficient times \(W_i\); use its single-slot public mean over \(i\) to obtain \(N^{-2}\sum_a b_a O_{0,i}(y)\) to the stated scalar accuracy. The no-slot variant requires no public mean. The physical tag at \(yz\) is still outside and is restored only for retained normal pairs.

For precision one can pay occupied-slot erasures of \(W_i\) even at fixed \(y,z\), \(y\ne z\). If \(z\) was already occupied when \(a\) was reached, use the fixed-\(y\) hit test restricted predictably to such steps. Its compensator is bounded by \(40(V+V_0)\) in basic weight by the same whole-guest count as in item 1. If \(z\) is occupied later, at each later old draw charge the \textbf{already realized} basic weight at \(y\) of this guest upon a hit at \(z\). Its jump is at most \(3T\) by guest injectivity. Through the basic-weight stop at \(100N\), each such weight is available for at most \(B_0\) further draws, giving compensator at most \(400 B_0\). Both tests therefore cost at most another \(\omega N\) deviation each. Deterministic public bans at \(z\) are paid by the first count. Alternatively, in the integrated form (R), summing erasures over \(z\) at fixed \(y\) uses at most \(10V\) erasures per guest times \(100N\) actual basic hits, and summing over \(y\) at fixed \(z\) costs \(10V\) guests times \(10N\) each. Neither estimate compares an accepted proposal to a putatively independent deleted color.

\subsubsection*{4. Restoration}

The ideal contributions so obtained are added to the same ordinary marginal sums as the free-pin and new-anchor contributions. In particular an old attachment is counted once as a primary incidence, not again as a skeleton payment. The nonspecial majorants of LS §4 now follow with these old terms included: the slot majorant is bounded by \(6X\) plus its former errors and the estimates above, and the internal majorant in each order by the corresponding share of the common physical margin plus the former errors and these estimates. This proves the required \(10X\) and two bounds, respectively, before multiplying the LS relative errors. Meeting, link, secondary and actual rank costs are unchanged or smaller. The assignment still uses the actual secondary tags and paid-edge exclusions, not their averaged values.

For the new scalar costs, allowing both orientations, structural classes and the exterior \(X^3\) or the exceptional signed \(2Y_*X^3\) factors, it suffices to add \FitDisplay{10^7 X^6(U^{-11}+\omega+U^{-15}+U^{-24})
  +10^6 U X^3(\omega+10U^{-15})+10^3 U^{-7}} including the LS centered sums. This is below \(U^{-6.5}\) at the stated scales. The structural LS, sparse and integrated charges remain the ones of RS. Thus the stopped restoration ledger at \(\rho_{\rm pin}=U^{-10},\tau_{\rm main}=U^{-16}\) can use \FitDisplay{2\cdot10^{12}\bigl(U^{5.5}\omega+U^{3.4}\rho_{\rm pin}
                                      +U^{10}\tau_{\rm main}\bigr)<U^{-5.9}} if the remaining geometry and public tests have the corresponding first \(10^{12}\) bound. Here the message cost uses the actual \(8KU^3X^7\tau_{\rm main}\le808U^{9.4}\tau_{\rm main}\), not the former \(U^{15}\) proxy. The sparse universe, final predecessor smoothing, matching and terminal inequalities must still be supplied at the chosen order. \(\square\)
\subsection{An Optional Backup Slot Before the Ordinary Matching}\label{src:Optional-slot}
\noindent\emph{Archival source: }\nolinkurl{proof/Optional-slot.md}\par\smallskip\noindent\emph{An optional backup slot before the ordinary matching}\par\smallskip
Use \hyperref[src:Direct-support]{Direct-support}, \hyperref[src:Local-messages]{Local-messages}, \hyperref[src:Short-bridges]{Short-bridges} and the genuine public and stopped inputs of \hyperref[src:Backup-mass]{Backup-mass} (BM) and Compensated-basic at the stated \(U=10^{224},\ x=8,9,\ N\ge U^{x+19}\). This is a \textbf{pre-match} lemma, not a bound assuming that a random missed subfamily retains its ideal distribution. No new restriction on the matching or backup placement law is made.

Write \(W_i(y)\) for the normalized \textbf{backup slot} visibility of guest \(i\) at \(y\), at most \(X\). For upper tests use its pre-assignment version, allowing all visibility before further deletions; any actually usable slot has this tag. It is zero on prohibited or unavailable addresses. We use \(Z(r,y)\le Y=10^{120}\) for the normalized backup \textbf{physical} subcolor, with the same upper convention as BM. Let \(\mathcal J\) be a predetermined set of at most \(\lambda_+N\) marked guests, with \(\lambda_+=8\cdot10^{-43}\); \(Q\) is the untrimmed raw physical reserve in P. The extra comparisons are \FitDisplay{\sum_i W_i(y)\le3N,\qquad
 \sum_{i\in\mathcal J} W_i(y)\le2\lambda_+N,\qquad
 \sum_y W_i(y)Q(v,y)\le2pN ,\quad\text{(1)}} the last for legal (P3) row probes \(i,v\). For \(L_{A,y}\) as in Predictable-repair §1, over the actual atoms, we have simultaneously before the ordinary matching \FitDisplay{\sum_A W_{i(A)}(y)L_{A,y}\le 10^4N^2,\qquad
       W_{i(A)}(y)L_{A,y}\le4K U^2 .\quad\text{(2)}} The local scalar and initial load comparisons used below are assumed with the added tests specified here, justified at their original scales. The use of (2) for any later centered or repair calculation is separate.

\subsubsection*{1. Additional public tests}

Before exposure add each instance of the following bounded arrays, with every possible prescribed label, without selecting any array after observing the trials. The backup \textbf{slot} tag occupies the same address as a normal slot and has the same affine-prediction and range bounds in Public-tests, but is used \textbf{instead of} it; there is no multiplication of competing colors at a single resource.

\begin{itemize}
\tightlist
\item
  Add the one-slot sums in (1) and each corresponding predetermined subset. The last sum has the already prelisted (P3) form: the only varying nonraw address is \((i,y)\), and \(Q(v,y)\) is disjoint from its intensity since \(v\) is not a hub of \(i\). Apply the paired rule, including the one-partner omission if needed. The nonnegative upper test has mean at most the corresponding count, and at most \(pN\) in the last case. Direct-support's errors are smaller than both \(\lambda_+N/100\) and \(pN/100\). There are at most \(2N\) guests. These estimates prove (1).
\item
  For Separate-shadow §2 (2) and the accompanying (DS), include \(W_i(y)\) as the optional fixed slot with a tested anchor at \(r\), requiring \(r,y\) far. For the new-predecessor average this tag is outside the one-variable test. At the guest-variable average the two slot addresses are distinct and their fixed host names are nonmates; the paired raw rule applies. In particular the upper numerator at a meeting with three direct tags is not increased in the raw support calculation. Old factors use the same independent smoothing. In an upper comparison one can restore removed slot colors at the tested addresses; never restore an incompatible mark as an independent sample.
\item
  For a primary that is a free pin, include the absolute fixed-host (B) test with additional \(W_i(y)\) at fixed \(r,y\) \textbf{outside both \(Q_0\) and \(Q_1\)}. This is the grouped incoming comparison with one pin at \((i,r)\) and one slot at \((i,y)\). As for the normal optional slot, distinct nonmate names are required; use \(\epsilon_1\), not \(\epsilon_0\), for its mixed drift. With the BM deterministic basic array the total at a guest before division by \(N^2\) is at most \(10N\), a single address has one winner, and the optional tag costs at most \(X\). Thus the same mixed-pin majorants (including the stripped test), actual normalization and absolute erasure upper apply. An actual erasure can only reduce this nonnegative numerator. No mixed estimate on a \(Q_1\)-close pair is asserted for the backup slot.
\end{itemize}

The same bounds hold on the first-crossing histories: e.g.~after conditioning on public colors the extra tag is a fixed multiplier bounded by \(X\) in place of the allowed extra normal slot in the original grouped tests. There are a bounded number of role, slot and mass choices and at most two label choices with \(N\) possibilities each, within the same polynomial unions. The grouped and late-secondary caps are not weakened. If a basic centered term is multiplied by \(X\) here, only an additive error below one on the scale \(N\) is needed, not the smaller endgame pressure error.

\subsubsection*{2. First positions}

Set \(b_a=\sum_{v\text{ first at }a}(1+d_v)\) as in BM. It is at most \(3T\), with total \(\le10N\) per guest. For a fixed pair \(r,y\) outside both relations we claim the bound \FitDisplay{\sum_{a:r_a=r} b_a W_{i(a)}(y)\le400N .\quad\text{(3)}} For old nonhubs the total predetermined mass weighted by the tags is at most \(40N^2\) by (1). The conditional hit probability is at most \(4/N\) on each entered step; for \(W_i(y)\) use the upper pre-placement tag here. Thus the compensator is at most \(160N\). A hit costs at most \(3TX\); at moment \(0.1/(3TX)\) the exponential chord bounds the failure of \(200N\) by \(\exp\{[160(\mathrm e^{.1}-1)-20]N/(3TX)\}\). For new anchors the conditional upper in Separate-shadow (2) and CB uses the ideal total \(\le20N^2\) and its genuine upper precursor errors, giving \(<61N\), including the contemplated hit. Equivalently keep the centered test after the conditional estimate, for a \(62N\) bound. This is the (2) application with one optional slot, not the unweighted link test applied at an arbitrary new coefficient. The conditional calculation first upper-extends the nonnegative child lists of a reached predecessor exactly as there and uses §1's slot forms in the last averages. One can also use the conditional point law and the chord with the predictable \(61N\) stop and threshold \(63N\), using moment \(.01/(3TX)\).

For free-pin primaries, §1's absolute (B) bound gives at most \(100N\) conditional contribution: the main term has ideal density \(\le2\) on the total \(\le20N^2\), with the same small additive/normalization costs as BM. Each independent injection block has at most one actual hit, with weight \(\le3TX\). Use the centered test or the chord at moment \(.01/(3TX)\) and threshold \(102N\). All displayed chord exponents dominate \(1000\log N\), since \(N/(3TX)\ge U^{x-.188}v/3\). There is no conditioning on a bound for future blocks; apply the predictable stops and then use the independent upper comparisons of §1. This proves (3).

Sum (3) with \(Z(r,y)\) over the eligible \(r\); the column sum of the physical tag is at most \(2N\) by BM. For the other \(r\), the \textbf{unweighted} BM bound of \(400N\) per host suffices: this costs at most \FitDisplay{400 X Y (V+W+1)N<N^2} by Direct-support, where \(W\) without subscripts is the degree allowance for the extra relation. Thus the first-position contribution to (2) is at most \(801N^2\).

\subsubsection*{3. Remaining positions}

There is no position with both attachments by Short-bridges. The terms with no attachment total at most \(40N^2\) by (1), using the per-guest \(10N\) bound. Meeting-secondary terms cost at most \(96X Y (K/T)N^2<N^2\) by the same bridge count as BM. For a nonmeeting secondary the coefficient \FitDisplay{f_q=(1+d_v)\mathbf1_{i,y\text{ far}}W_i(y)} at its unique special position is known before placing \(q\); using the pre-placement slot here gives a majorant. By (1), \(\sum f_q\le40N^2\). BM §2's unaltered one-variable conditional mean of \(Z(r_q,y)\) is at most two. No factor at the same physical address is being multiplied into that conditional mean. Each increment \(f_q Z(r_q,y)\) is at most \(4KXY\); the same stopped chord at moment \(1/(4KXY)\) gives sum \(<200N^2\), except with probability at most \(\exp\{[80(\mathrm e-1)-200]N^2/(4KXY)\}\). This proves the first bound of (2). The second follows deterministically from \(\sum_{v\in A}(1+d_v)\le4K\), one attachment per position, and \(XY<U^2\). \(\square\)
\subsection{Only the Original Hubs Need a Pin Law}\label{src:Original-hubs}
\noindent\emph{Archival source: }\nolinkurl{proof/Original-hubs.md}\par\smallskip\noindent\emph{Only the original hubs need a pin law}\par\smallskip
This supplies the \textbf{geometry} for \hyperref[src:Late-secondary]{Late-secondary} (LS) with the additional old-primary comparison. Use \hyperref[src:Mass-exits]{Mass-exits} (ME), \hyperref[src:Side-exits]{Side-exits}, \hyperref[src:Host-balls]{Host-balls} (HB) and \hyperref[src:Ideal-pin]{Ideal-pin} (IP) with their roles and hypotheses except as changed below. In particular use \hyperref[src:Direct-side-roots]{Direct-side-roots} (DSR) §2's oscillation estimate, \textbf{not} the side-root conversions in its §1. No change to any issued earlier bound is needed. Work with \FitDisplay{\begin{gathered}
 U\ge10^{275},\quad X,h\le U^{.2},\quad N\ge U^{64},
 \quad K=\lceil100U^5\rceil,\quad \xi=U^{-26},\quad
 T=\xi N/\log N,\\
 \eta=U^{-5},\quad e=\eta/1000,\quad
 \omega=U^{-11.5},\quad\rho_{\rm pin}=U^{-10},\quad
 \tau_{\rm main}=U^{-16}.
 \end{gathered}} Retain the hypotheses on the kernel, supply, protective colors, backup and inflation in the relevant application. Require \(1/a_A\le U^8,\ 1/c<U^{23},\ p_-\delta_->U^{-1.2}\) in P. This does not establish the pressure or stopped scalar ledger, ordinary matching or endgame.

\subsubsection*{1. One threshold and two occupancy caps}

Before any crop, mark the same \textbf{initial} vertices as ME: \(B(v)>T\), and the additional parity parents. Use the original hull, its branching marks and the paired exit rule of Side-exits with both \(B(v)\le eT,\ A(v)\le eT\). But designate \textbf{only} the vertices \(B(v)>T\) as hubs. Thus all their original hull neighbors are old, all nonhub positions have \(B(v)\le T\), and the boundary and meeting charges remain valid. Use the LS cuts with no later spine promotion and \textbf{no} direct-side conversion. Ordinary nonhub skeleton primaries must now be averaged, not charged to a negligible class. Their total \textbf{link} degree is still at most twice the new-anchor count; this and old occurrences, not their full degree, are the old per-host link charges. Every atom at such a location still contributes to its ordinary role and pressure tests. The ME §2 basic bound \(3T\) remains valid for every nonhub. No selected S parent, special position or P path is recounted as a pin.

Put \(v=\log N\), so \(v\le N^{.00027}\) at \(10^{17600}\) and above. Write \FitDisplay{q_0=3N/T,\quad B_0=7N/(eT)\le U^{31.014}v,\qquad
  D=\lceil100K v/\xi\rceil\le U^{31.015}v .} There are at most \(q_0\) initial marks, at most \(B_0\) old positions and at most \(q_0\) original hull directions from any one vertex, since the hull has at most \(q_0\) leaves. We have \(B_0\le D,\ B_0<N/(10K),\ e^2T>4K^2,\ 40K^2T<\eta N/10\). For the \textbf{number of hubs}, use \(q_0<eD\); do not use \(B_0\le eD\). At any hub the available pin count is at least \(T/K-q_0-2\ge2N/D\), since \(B(v)\le K\deg(v)\). This also checks the degree threshold after withholding parity leaves.

Call an old site a branch if its original \textbf{hull degree} is at least three. The sum of \(1+\) hull degree over branches is at most \(4q_0\), by the usual leaf identity for a tree. Over hubs and branches together it is at most \(7q_0\) (nonbranch hubs each add at most three). Keep the two sorted insertion caps of \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE) §1, using \(q_0\) instead of \(B_0\) in the first. Indeed a forest on the hubs need not include the other old positions, but the full original hull degrees above have total at most \(7q_0\) per guest. The \(U^{.2}q_0\) cap eliminates at most \(14U^{-.2}N\) hosts in the full insertion; the second cap eliminates at most \(2U^{-.2}N\). Other forbidden labels cost at most \(q_0+2U^{.2}q_0^2<\omega N/10\). The extra mass loss fits the same \(\kappa/4\) margin since \(200/\kappa\le X\). Both caps are inactive throughout the heavy maximizing prefix as in WE: there are at most \(4/\kappa\) occurrences at each host, each costing at most \(2q_0\) in the first cap and \(N\) in the second. Thus the original exceptional-host and prefix estimates apply. The number of exceptional guests is at most \(2U^{.2}q_0\cdot100/\kappa^3\).

Use \FitDisplay{V_b=U^{26.25}N^{.0006},\qquad V=U^{31.25}N^{.0006}.} For the delayed old nonhub placements, order all branches first and then all remaining sites, retaining the same independent proposals and conditional redraws, distinctness and opposite-boundary rule. Use the original nonhub placement stop at \(U^{.2}B_0 v\) cumulative weight \(1+\) old degree at a host. In addition stop at \(U^{.2}q_0 v\) cumulative such weight in the branch stage. Include each crossing. These give combined host multiplicity and played degree below \(V/10\) throughout, and below \(V_b/10\) during the branch stage, including earlier hubs. The numbers of exceptional guests and provisional and actual label repetitions also fit \(V/10\). These are the same stopped chord estimates as \hyperref[src:Tiered-projection]{Tiered-projection} (TP) §4: in the added test divide by \(2q_0\), obtaining jumps at most one and compensator at most 16 from total structural weight \(8q_0 N\) and point bound \(4/N\). The resulting failure probability at a host is at most \(\exp(16(\mathrm e-1)-U^{.2}v/2)\).

In fact, through the stopping step, during the branch stage the excluded labels number at most \(3V+q_0 V_b\) by actual earlier incidences. Otherwise there are at most two earlier old neighbors, so \(5V\) suffices. Thus the point bound and rejection law apply since \FitDisplay{5V+q_0 V_b<U^{-11.68}N .} Here \(26+26.25+.00087\cdot64+\log_U3<64-11.68\), and the comparison improves at all larger orders. These bounds prove the cap estimates without conditioning on future success.

\subsubsection*{2. Public and late errors}

Keep IP §2's ranges, with DSR §2's raw oscillation proof for nonpins. Include every old-primary one-variable test with the full conditional first marginal \(O_0\) at a variable label, bounded one- or two-position coefficients and the possible first-child physical tag (also the absolute tests). These have no shadow factor. Include LS (1) also. The latter has range \(2XU\), the former at most \(2X^3\), within \(U^2\); take fixed factors outside as usual. These lists are fixed before the experiments, including arbitrary individual tested labels; initial zeros of a bounded exceptional-domain extension are handled on its own support. All release assumptions on admissible raw marks, empty addresses and candidate laws are retained.

Use initial adjacency and \(P^2\) threshold \(U^{-20.7}\), with realized thresholds \FitDisplay{\varepsilon_0=U^{-19.7}N^{-.0002},\qquad
 \varepsilon_1=U^{-11.35}D^{-1}N^{-.0002}.} As in DSR, \(L+3\le U^{.03}N^{.0001}\) and \(100(L+1)q(\ell+1)\le U^{.9}N^{.00032}\), since \(16\cdot10^6(\log U)^3<U^{.1}\), \(1.15\cdot.00027<.00032\). Hence for the respective realized additions and total smaller host-host degree we can use \FitDisplay{A=U^{20.8}N^{.0006},\quad W=U^{12.5}D N^{.001},\quad
      R_h=U^{20.9}N^{.0006}.} Indeed the additions cost at most \(3U^{.9}N^{.00032}/\varepsilon_j\); the initial adjacency is bipartite, and per original name the sum of \(P^2\) entries is at most four. The smaller-relation total degree also fits \(V/10\): the unweighted adjacency uses \(q_0\) and \(2U^{.2}q_0\), not \(D\). The larger-relation masks affect the same normal tags as in TP, not the old occupancy, protected masks or pin availability.

Take per-exposure tolerances, each multiplied further by \(N^{-.0002}\), \FitDisplay{U^{-16.3}\text{ for main messages, old-primary tests and direct means},\quad
 U^{-11.8}\text{ for all other nonpins},\quad U^{-10.3}\text{ for pins}.} The initial bias for nonpins is at most \(10^5 R U^{-20.7}\) using actual range \(R=U^2,U^4,U^8\) for main/old/direct, backup and other tests respectively. The overlap drift costs at most \(800(L+1)\varepsilon_0 R\) for those lists and terminal pins (\(R=U^2\) there), or \(800(L+1)\varepsilon_1 U^{1.1}D\) for other pins. These three relevant bounds (main, remaining nonpins, pins) are respectively less than \(U^{-17.6},U^{-11.65},U^{-10.20}\). Use the raw oscillation calculation and the later read-Hoeffding bounds of DSR. The exponents for all nonpins are above \(N^{.999}/U^{41}>N^{.02}\), as the largest squared exponent is \(2(11.8+8)=39.6\), and for raw pins above \(N^{.999}/(U^{25}V)>N^{.02}\). The same \(U^4D/N\) variance sum for the stopped pin comparison and auxiliary lists gives \(N^{.998}/(U^{27}D)>N^{.08}\). These bounds include the crossing step.

The actual fractions satisfy \FitDisplay{W/N\le U^{-20.403},\quad AD/N\le U^{-12.12},\quad V^2/N\le U^{-1.423}.} For example \(31.015+12.5+.00127\cdot64-64=-20.40372\). Use WE §§3--4's moment comparisons with \(d_*=U^{-27}N^{-.001}\) and \(U^{-25}\) in place of \(U^{-30}\) for each final weight threshold. Indeed \(20qU^{.2}B_0/N<d_*/10\) and \(d_*N/D>N^{.08}\); the second series of exponents still exceeds \(N^{.0009}\). As in IP, late erasures cost \FitDisplay{10^5U^{1.1}(U^{-25}+AD/N)<U^{-10.2}.} Initial public pin losses by the same weighted argument are bounded by \(10^7U^{12.2}V/N<U^{-20}\). Thus IP §3 applies at \(\rho_{\rm pin}\), including the pre-injection normalizers and additional slot tests. The remaining numerical charges are \FitDisplay{\begin{aligned}
 100U^2[W+(K+20)V]/N &< U^{-18.3},\\
 100U^4(K+20)V/N &< U^{-23},\\
 10^5U^8(V+W)/N &< U^{-12.3}.
 \end{aligned}} Here \(W\) covers the finitely many tested spokes only, not each of the \(K\) early variable labels. The first line includes the pre-old tests with masks, the second is for backup and the last for the other nonpin averages. This proves the stated public precisions, leaving the old-label conditional substitutions and later pressure sums separate.

\subsubsection*{3. Structural placement losses}

Use the weighted changed-proposal argument of \hyperref[src:Final-smoothing]{Final-smoothing} §3 with \(-11.68,-11.66\) replacing \(-12.68,-12.66\). Indeed the compensator is at most \(80U^{-11.68}N^2\), and \(U^{.02}>10^5\). In (DS) the full cost, after all other predecessor replacements, is \FitDisplay{10^4 X^3U^2\big(U^{-11.66}+10^6 V\log N/N+W/N\big)<U^{-9.03}.} This fits \(U^{2.5}\omega=U^{-9}\); do not use it as a bare \(\omega\) test. The independent smoothing at \(U^{-17}\) still has exponent above \(N/U^{40}\), and the substitutions of the two direct means cost at most \(1000X^3U^2\tau_{\rm main}<\omega/100\). This is only the (DS) comparison, not the new old-primary pressure argument.

In (A) of \hyperref[src:Atom-bulk]{Atom-bulk} weaken the distance from \textbf{all} nonhub skeleton images as follows. Keep distance from the guest, every earlier linked endpoint and its earlier direct neighbors. Additionally at a new anchor which will be the other incoming endpoint of a designated meeting require distance from that meeting's opposite old boundary. There is at most one such meeting per anchor: the surviving two-old component has just one meeting, adjacent to an old boundary; if both incoming endpoints are old the opposite-boundary rule at their own placements already applies. All these incidences are known before placement. Keep occupied labels, eligibility, all edge exclusions and link saturation unchanged. No two old anchors can become connected by an untested link, since cropping does not create paths.

Here is why the weakened rule suffices. For (A) the guest and its at most two tested earlier direct neighbors are pairwise far: at a meeting use precisely the opposite-boundary condition. In the predecessor replacement for (E) the required earlier-neighbor distance to the proposed target was retained. Each bridge has its endpoints mutually far and far from their guest. The ordinary assignments still exclude occupied labels, and require variable labels far from the tested anchors and from one another as before. No public message, predecessor average or future late-secondary computation inserts a tag at any \textbf{unrelated} old anchor. The fixed-label upper comparisons can drop restrictions; the lower comparisons for the additional opposite-boundary rule are paid by the weighted ball estimate below. The eligibility conditions on actual terminals and marked positions are not relaxed.

For clarity, all fixed host balls of radius one in the smaller relation have size at most \(R_h\) on the host side. Use the weighted test from HB §3 on every old nonhub, grouping the same structural arrays at predecessors through depth two, including the opposite-boundary trigger. Such weights are predetermined, or majorized before placements by uncut structural counts. Each tested occurrence carries at most \(10N\), and each array has total at most \(20N^2\); the conditional \(4/N\) bound and exponential moment at \(1/(10N)\) give simultaneous per-host totals at most \(10^5N\log N\). Here one also may include the whole \(10N\) for a guest \textbf{once per trigger} only if its total remains bounded: use the sum of the actual tested descendant weights for that trigger, so summing over triggers pays each occurrence at most once per split. In particular a target cannot cost \(V\) full guests for each partner in the ball. A guest near the target itself costs at most \(10N\) per guest and there are at most \(V\) such guests. For the fixed-ball and geometric estimates of \hyperref[src:Separate-shadow]{Separate-shadow} §3 use \FitDisplay{400XU^2[10^6(R_h+1)\log N+100(V+1)+8NK^2/T]/N<U^{-20}.} For pins and new anchors the fixed-set moment uses the ball size itself and the same saturation term. The actual step exclusions due to the guest, earlier linked endpoints, opposite boundary, earlier direct neighbors and saturation are at most \(10(V+1)+8NK^2/T<U^{-15}N\), apart from the separately charged adaptive occupations. Indeed \(8NK^2/T<U^{36.1}N^{.0003}\), so the small-set and marked-spoke tolerances hold. The strengthened cap is checked before the matching, not on a completed assignment.

\subsubsection*{4. Integrated and parity costs}

Use HB §4's intensity discard and (T2), with \FitDisplay{C_*\le10^3UV/a_A+10W<U^{-20.3}N .} Thus \(10^5U^{12}C_*/N<U^{-8.2}\), within the integrated (R) allowance, and \(100U^6W/N<\omega/100\). In S omit the \(1/a_A\) multiplier. Initial erasure counts use \(V\), not \(D^2\) or a common-guest prohibition. No pointwise lower estimate at a later suppressed entry follows from this calculation.

For (DE) take \(P_0,P_1\le4V,\ H=800V^2,\ E\le V,\ R_q\le4V\). The unchanged total moved-proposal calculation holds: summing the bounds \(3V+j'V\) over all placements uses the total old incidence bound, and the crossing step is included. In particular \FitDisplay{1604V^2<p_-\delta_-N/1000,\qquad
 \frac{p_-\delta_- N}{10^5V}>N^{.49},\qquad
 400V\log N<cN.} For the second use \(64(.51-.0006)>31.25+1.2+5/275\). In the provisional parity-parent concentration of \hyperref[src:Delayed-masks]{Delayed-masks} §2 and its path application use exponent \(.49\) instead of \(.5\) in this size comparison; the explicit Chernoff exponent \(p_- N/(100P_0)\) is still above \(125N^{.49}\). No threshold on the number of retained witnesses changes. Also \(4V+8V/\delta_-<N^{.7}\), \(4V<a_A N/100\), and \((16V+2)/(\delta_- N m_0^2)<\beta^2\) for \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\), giving the original parent Hall comparison. All comparisons persist at larger orders. This supplies only the stated geometry and public tests. \(\square\)
\subsection{A Closed Envelope for the Path Route Through F}\label{src:P-through-F}
\noindent\emph{Archival source: }\nolinkurl{proof/P-through-F.md}\par\smallskip\noindent\emph{A closed envelope for the path route through F}\par\smallskip
This note compresses the \textbf{size inequalities} only. It assumes the hypotheses of the path route, in particular the path supply and a valid choice of the terminal parameters. It neither proves Stage G nor adds any requirement from an external design theorem. The exact maxima in the individual notes are much smaller.

Use fixed upper and lower rounding endpoints for the four fractions in \hyperref[src:Path-AB]{Path-AB}. Assume the upper endpoints meet its conditions, the additional \(\lambda\le\delta_-^2/100\) of \hyperref[src:Stage-D]{Stage-D}, and the upper bound on \(\sigma_1\) of \hyperref[src:Stage-F]{Stage-F}, using lower endpoints on right-hand sides. Let \(0<\theta,\gamma_F\le .01\) and \FitDisplay{L=L_F=L_E\ge20,\qquad L_D=2L,\qquad L_C=12L,\qquad D=36L,} with \(L\) integral. Define \FitDisplay{R=10^4\max\{L,1/\theta,1/\gamma_F,1/\delta_-,1/\lambda_-,
                              1/\sigma_{0,-},1/\sigma_{1,-}\}.} This \(R\) is \textbf{not} the incidence-ball bound. Choose \(\gamma_E\) by equality in the minimum in Stage-F §1, \(\gamma_D\) by equality in \hyperref[src:Stage-E]{Stage-E} (E1), then \(h_D,\Gamma\) by the maxima allowed by Stage-D (D0) and Path-AB §1 (\(\Gamma=\gamma_A\)). Choose \(a\) by equality in Path-AB's minimum and \(c=\xi=a/100\). For all those choices it suffices for the path route up to the output of F that the original odd host order obey \FitDisplay{N\ \ge\ \left\lceil\exp(R^{10^6 L})\right\rceil.\quad\text{(PF)}} The exact integer counts use \(N\); for the two path matchings the required order is \(N-1\).

\subsubsection*{1. Losses in the tolerances}

Use \(R\ge10^6,\ 10^4 L\le R\). In Stage-F, \(\alpha\ge R^{-2},\ \chi\ge R^{-5},\ B\ge R^{-7L}\), so \(\gamma_E\ge R^{-9}\) and \(N_F\le R^{20L}\). For both path matchings, \(\tau\ge R^{-2}\), \(k\le4L\), \(Q\le R^{30}\). Thus by (E1) \FitDisplay{1/\gamma_D\le 10^{20} R^{9+80L+60+150}\le R^{92L},\qquad
 h_E\ge\gamma_D.} In (D0), \(b\ge R^{-160L}\), since \(k=4L\) there and the base is at least \(R^{-4}\). Consequently \FitDisplay{h_D\ge R^{-264L},\qquad \Gamma\ge R^{-430L}.} Indeed in the second term for \(h_D\) use \(2^{2k}\le R^{8L}\), \(10^6 k Q^2\le R^{62}\); in the second term for \(\Gamma\) use \(2^{20k}\le R^{5L}\), \(10^{10}(D+1)^3\le R^5\). The other terms do not weaken these bounds, including \(\epsilon/100\) from Path-AB because \(p_-\ge R^{-2}\), \(\beta\ge R^{-3}\), \(\epsilon\ge R^{-4}\).

In Path-AB, \(b_*\ge R^{-216L-2}\), \(\kappa\ge R^{-3}\), hence \(a\ge R^{-647L}\) and \(U\le R^{648L}\). All entries of \(B_*\) except \(\Pi\) are at most \(R^{649L}\). For \(\Pi\), use the matching estimates in \hyperref[src:Bulk-integration]{Bulk-integration}, giving \(\log\Pi\le4\log U+U^{132}+U^{260}+2\le U^{261}\). Thus \(\max(B_*^{20},\lceil\exp(U^{1500})\rceil)\) is covered by (PF), since \(648\cdot1500=972000\). This includes \hyperref[src:Stage-C]{Stage-C} and the nonmatching hypotheses in Stage-D. The extra condition \(N-1\ge(10^5/\gamma_D)^{20}\) in (E1) is smaller as well.

\subsubsection*{2. The two path matchings}

In \hyperref[src:Path-PN]{Path-PN} use the preceding \(k,Q,h\) bounds with \(h\ge R^{-264L}\). Then \(Z\le R^{2113L^2}\) and the tolerance \(\mu=(h/(100kZ))^4\) is at least \(R^{-8600L^2}\). For either matching use \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble}, with \(B\le17L,\ C\le85L,\ \alpha=\mu\). For clarity its \(L,J,\lambda,\nu\) are subscripted PN below. Directly from that ledger, \FitDisplay{\begin{array}{ll}
 L_0\le R^{18L},\ L_{\rm PN}\le R^{19L},\ M\le R^{20L},&
 A\le 9000L^2\log R\le R^4,\\
 1/\lambda_{\rm PN}\le R^{8610L^2},\ J_{\rm PN}\le R^{8620L^2},&
 1/r\le R^{17231L^2},\quad a_\star\le R^4,\\
 1/\nu_{\rm PN}\le R^{17300L^2},\quad V_1\le R^{40L},&
 H_0\le R^{35000L^2}.
\end{array}} For example \(3C+3\le R\) in \(M\), \(J_{\rm PN}\le2A/\lambda_{\rm PN}\) and \(1/r=16J_{\rm PN}/\lambda_{\rm PN}\). Also \(-\log s\le2\lambda_{\rm PN}\), so \FitDisplay{\log F\le 34L(A+1)\le310000L^3\log R .} Using this in \(B_0,V_0\) gives bounds \(R^{310001L^3}, R^{620001L^3}\), respectively. In the reciprocal minimum defining \(1/\kappa_{\rm PN}\), even the term \(F\cdot 2a_\star(V_0+B_0 r)/r^2\) is at most \(R^{10^6L^3}\); the other three terms also fit. Further \(m_{\rm PN}\le R^{71000 L^2}\). All three requirements (D1) thus fit \(N-1\ge R^{2100000L^3}\). This follows from (PF), using \(L\le R\) and \(\log R\le R\). No monotonicity in a \emph{rounded} fraction is needed: these bounds apply uniformly throughout the permitted intervals.
\subsection{Pair Moments Instead of the Maximum Mark Size}\label{src:Pair-moments}
\noindent\emph{Archival source: }\nolinkurl{proof/Pair-moments.md}\par\smallskip\noindent\emph{Pair moments instead of the maximum mark size}\par\smallskip
This replaces the size and incidence hypotheses of \hyperref[src:Split-rates]{Split-rates} (SR) for the \textbf{ordinary matching only}. Keep the same atom/token law, one- and two-point bounds, (DC1), attachment caps, tuple estimates, protection, tests and backup law. We require \FitDisplay{U\ge10^{1100},\qquad N\ge U^{165},\qquad
               0<\xi\le U^{-73}.\quad\text{(PM)}} Here \(T=\xi N/\log N\). Any separate hypothesis on \(\xi\) for geometry or exposure must still be checked. In particular one may retain \(\xi=U^{-83}\). All rank and proposal notation is as in SR: \FitDisplay{B=2K+2\le U^{10.01},\ \ K=\lceil100U^{10}\rceil,\quad
 \nu=U^{-21},\quad\lambda=U^{-32},\quad\beta=U^{-21.5},\quad
 s=1-\lambda(1+\beta),\quad J=\lceil22\log U/\lambda\rceil.} Thus \(s^{-B}\le2,\ s^{-J}\le U^{22.05}\) by \(-\log s\le(1-s)/s\), and \(J\lambda\le22\log U+1<U^{.01}\).

\subsubsection*{1. Normalized hierarchy}

Follow \hyperref[src:Pair-types]{Pair-types} (PT) and \hyperref[src:Degree-credit]{Degree-credit} §3 (DC), with the same stopped first-failure convention and the following bounds on \(s^{(l-1)j}W_L(j)\), \(l=|L|\): \FitDisplay{\alpha_l=.20\min(l-2,4)+.26\max(l-6,0),
 \quad
 b_l=\begin{cases}
 U^{-68}/\log N &\text{all pairs},\\
 U^{-89}N^{-\alpha_l}/\log N &\text{light pair portions and all ordinary }l\ge3,\\
 U^5 N^{-1-\alpha_l}&\text{restricted endpoint family, }l\ge2 .
 \end{cases}} The entered-round actual pair caps are \(\bar b=U^{-45}/\log N,\ \bar b_{\rm L}=U^{-66}/\log N\). The normalized initial pair values are below a quarter of their bounds by (DC1), \(4U^4\xi\le4U^{-69}\), \(U^{54}/N<U^{-89}/(8\log N)\), and the designated-position estimate.

For \(l\ge3\) use PT §2 with \(t\) prescribed new labels in the assignment (local to this count), at most \(N^r\) possible atoms, \(d=t-r\ge1\), \(t\le2d,\ l\le2d+2\) for ordinary tests.

\begin{itemize}
\tightlist
\item
  If \(d\ge2\), then \(d-\alpha_l\ge .48d\). The relative contribution including the \(2^{2l}\) label-subset bound is at most \(U^{89+30d}(\log N)N^{-.48d}<1/4\).
\item
  If \(d=1,l=3\), use \(U^{119}(\log N)N^{-.8}<1/4\). If \(d=1,l=4\), either \(t=1\) and there are an atom token, a slot and two attachments, or \(t=2\) and there are two slots, an internal edge and one attachment. Indeed the physical-only and other cases in PT cannot give four tokens here. In the former case the position is fixed by the attachment in the identified atom. In the latter the slots identify the guest; the attachment names a fixed anchor in that guest. For every atom attached there the incident position is prescribed, leaving at most its number of new positions as choices for the second label. Their sum is at most \(N\). This uses that an atom cannot attach twice at the same anchor in a tree. Thus for either case the total relative bound is at most \(2^8U^{89+8}(\log N)N^{-.6}<1/4\).
\item
  For the restricted endpoint family use PT's \(U^{15t}N^{-t}\) count with \(t\ge2,\ l\le2t+2\). For \(t=2\) we have \(t-1-\alpha_l\ge.2\), so \(4U^{30}<N^{.2}\). For \(t\ge3\), \(t-1-\alpha_l\ge.48t-1\ge .14t\), and \(4U^{15t}<N^{.14t}\).
\end{itemize}

In these estimates \(\log N\le N^{.001}\); as in PT the assignment bounds are maximized after including the common label-subset count, not summed again. The next-order bound ratio is at most \(N^{-a}\), with \(a=.20\) for \(2\le l\le5\), \(a=.26\) for \(l\ge6\). A light pair still extends to the entire ordinary triple family.

\subsubsection*{2. Expand the square}

At an entered round, index mark and extra-removal bits by their token sets \(f\), allowing multiplicity; let \(p_f\) be their conditional probabilities. Every token \(x\) has incident probability sum at most \(4\lambda\). For distinct \(x,y\), the sum for bits meeting both is at most \(\lambda\bar b\), since extra coins meet only one token. Consequently for any nonnegative weights \(z_x\) fixed on entry, \(Z=\sum_x z_x\), \FitDisplay{\sum_f p_f\left(2\sum_{x\in f}z_x\right)^2
       \le16\lambda Z\max_x z_x +4\lambda\bar b Z^2 .\quad\text{(PM1)}} This bounds the conditional variance proxy for the within-round Doob differences whenever the parenthesized expression bounds the change due to that bit. There is no independence assumption between different tokens of the same mark.

For a normalized codegree, divide by \(b_l\) and use \(z_x=s^{(l-1)j}W_{L\cup\{x\}}(j)/b_l\) outside \(L\), zero on \(L\), in the same static family. For a light pair take the light subfamily of the extended mass, bounded above by the entire triple mass. Then \(Z\le B\), \(\max z_x\le U^{22.05}N^{-a}\); the one-step factor is at most two. The jump and cumulative variance proxy are bounded respectively by \FitDisplay{2BU^{22.05}N^{-a},\qquad
 (J\lambda)(16BU^{22.05}N^{-a}+4B^2\bar b).} Drift is still at most \(2B^2(J\lambda)\bar b<1/8\). At tolerance \(1/4\) Bernstein's exponent is at least \FitDisplay{\min\{N^{a}U^{-32.2},\ U^{24}\log N\}.} For \(l\le5\) this exceeds \(1000\log N\), covering fewer than \(N^{100}\) tests with times. For higher orders it exceeds \((10B+40)\log N\): use \(N^{.259}\ge U^{42.735}\). This pays the \(N^{10B+20}\) union. Both comparisons have increasing slack at larger \(N\).

For one-token unit tests at \(v\), take \(z_x=W^{\rm H}_{v,x}\) and \(z_x=W^{\rm L}_{v,x}\) separately. Their \(Z\)'s are bounded by \(4,2B\) respectively, by PT §1. Use (PM1) for the heavy contribution. For the light contribution retain PT's bound, and use \((a+b)^2\le2(a^2+b^2)\). The cumulative variance is at most \FitDisplay{(J\lambda)(256\bar b+64B^2\bar b_{\rm L})\le U^{.1}\bar b .} The jump is at most \(2B\bar b\); the absolute drift is at most \(4B^2(J\lambda)\bar b<\beta/16\). At tolerance \(\beta/16\) the Bernstein exponent is above \(1000\log N\), covering the degree and credit union as in DC. These stopped estimates include the first failed round and ignore the removal of the specified tokens only in its auxiliary quantities, exactly as in DC; no future survival was conditioned on.

\subsubsection*{3. Weighted potentials}

Keep SR §2's unchanged drift and \hyperref[src:Weighted-mass]{Weighted-mass} (WM) §2's two exposures. There are at most \(2N\) support tokens; each term is a unit observable with outside coefficient of modulus at most \(K\) and each token occurs at most once in a given test. In the first exposure the bit-probability sum is at most \(8\lambda N\). Conditional on it the provisional isolated matching hitting this support has at most \(2N\) edges and spans at most \(2BN\) tokens. Thus in the second exposure the remaining bit-probability sum is at most \(8\lambda BN\). In either case the jump is at most \(2K(B^2+2B)\le U^{30.1}\); the variance proxy is at most \(U^{38.3}N\). The still-active absolute support sum uses only the first exposure with the same bounds. At tolerance \(U^{-55}N\) the exponent exceeds \(U^{-149}N\ge N^{.09}\), enough for every polynomial union here. Since \(J\le U^{33}\), \(2JU^{-55}N\le2U^{-22}N\), and the final active coefficient mass is at most \(2s^JN+JU^{-55}N\le3U^{-22}N\). The same \(\nu N\) error therefore holds. WM's actual-mass backup and the proposal bound \(\Pi=U^6\) are unchanged. \(\square\)
\subsection{Charging Exceptional Active Pairs Only at Their Common New Position}\label{src:Pair-types}
\noindent\emph{Archival source: }\nolinkurl{proof/Pair-types.md}\par\smallskip\noindent\emph{Charging exceptional active pairs only at their common new position}\par\smallskip
This supplement uses \hyperref[src:Weighted-mass]{Weighted-mass} (WM) with the construction and two-level stopping convention of \hyperref[src:Degree-credit]{Degree-credit} (DC). It changes only the proof of the \textbf{ordinary atom matching}, including its spread estimate for the unfinished path endpoints, not the hypergraph, physical allocation or geometric hypotheses. We can take \FitDisplay{U\ge10^{1100},\qquad N\ge U^{300},\qquad
                       0<\xi\le U^{-105}.\quad\text{(PT)}} All other matching parameters are those of WM, in particular \(K=\lceil100U^{10}\rceil,\ T=\xi N/\log N,\ B=2K+2\le U^{10.01},\ \nu=U^{-21},\ \lambda=U^{-32},\ J\lambda\le22\log U+1,\ s^{-J}\le U^{23}\). The independent geometric and nonbulk size checks still have to be imposed. The usual inequalities \(\xi\le1/(200(K+1)^4U^{12})\) and \(\xi\le\omega^2/(200KU^{20})\) hold.

\subsubsection*{1. Two parts of a pair}

A hyperedge is one assignment of an atom, with a token for the atom, guest slots and physical edges. Consider two tokens \(v,x\) of it. Call this incidence of the pair \textbf{heavy} if neither is an atom token and together they prescribe exactly \textbf{one} new label inside the atom. All other incidences of the pair are light. These are static predicates on the assignment, not a classification of the bare pair of tokens.

A heavy pair consists of a slot and an attachment at that position, or two attachments at the same position. In a \emph{fixed assignment} each token has at most two heavy partners: the other tokens there are its slot and at most two attachments. Consequently, for the current total pair masses \(W_{v,x}\), light portions \(W^{\rm L}_{v,x}\), and heavy portions \(W^{\rm H}_{v,x}\), at each live history \FitDisplay{\sum_{x\ne v} W^{\rm H}_{v,x}\le 2W_v\le4,\qquad
   \sum_{x\ne v} W^{\rm L}_{v,x}\le BW_v\le 2B,} where \(W_v\) is the current active degree. The first inequality is the saving: it is not a bound on the \emph{number} of possible heavy partners across all assignments.

\subsubsection*{2. Normalized families}

Use the normalized \(Y_L(j)=s^{(l-1)j}W_L(j)\) of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} (CH), \(l=|L|\), with bounds \FitDisplay{\begin{array}{ll}
  U^{-100}/\log N &\text{all pairs},\\
  U^{-112}N^{-(l-2)/5}/\log N &\text{light pair portions at }l=2
                       \text{ and all ordinary sets at }l\ge3,\\
  U^5 N^{-1-(l-2)/5} &\text{restricted endpoint family at all }l\ge2 .
\end{array}} The actual active pair caps are therefore \(\bar b=U^{-77}/\log N,\ \bar b_{\rm L}=U^{-89}/\log N\) before failure. All initial values are at most one quarter of the respective bounds:

\begin{itemize}
\tightlist
\item
  At \(l=2\), use (DC1). The term \(U^{54}/N\) covers every light portion, and \(4U^4T/N\le4U^{-101}/\log N\). The endpoint family uses the one-position bound of \hyperref[src:Tree-messages]{Tree-messages}.
\item
  For \(l\ge3\), in each possible subset of prescribed names realized as new positions write \(t\) for the number of these labels. The number of assignments of these labels to positions within a fixed atom costs at most \(K^t\); (TM) gives at most \(U^{4t}N^{-t}\) per such choice. The tokens specify at most \(t\) slots, \(t-1\) internal edges, two attachments and an atom. The \(2^{2l}\) label subsets and these multiplicative costs, apart from \(N^{-t}\), are bounded by \(U^{15t}\), since \(l\le2t+2\) and \(t\ge1\).
\item
  For an ordinary set of tokens, the atom count gives at most \(N^r\) possible atoms with \(r\in\{0,1,2\}\). If an atom is fixed, or a slot fixes the guest and two attachments fix both anchors, take \(r=0\). In the latter case two such links would make a cycle in that guest. If a slot fixes the guest and there is at most one attachment, take \(r=1\); then \(l\le2t\). If only physical tokens occur and at least one is an attachment, a specified anchor host allows at most \(N\) atoms, by its incident edge capacity, and \(l\le t+1\); take \(r=1\). Otherwise all tokens are internal edges, so \(l\le t-1\) and \(r=2\) suffices. Thus \(d=t-r\ge1,\ t\le2d,\ l\le2d+2\) in every case. Relative to the ordinary bound the initial weight is at most \FitDisplay{\max_{d\ge1} U^{112+30d}(\log N) N^{-3d/5}<1/4 .} Here the maximum incorporates the preceding \(2^{2l}\) count, not a separate summation over \(d\); use \(\log N\le N^{.001}\).
\item
  In the restricted family the atom and designated position are fixed. As the endpoint is on no attachment, \(t\ge2\) when \(l\ge3\). Hence \(t-1-(l-2)/5\ge .6t-1\ge .1t\), so \(N^{.1t}\) covers \(4U^{15t}\). This also works at the potentially tight rank six with only two new positions.
\end{itemize}

Use the entered-round calculation in DC §3, ignoring the removal of the specified tokens themselves. For a light pair, extending by one token can use the entire ordinary triple bound, since the light portion is nonnegative and static. Thus every next-order to current-order \emph{bound} ratio used for change estimates is at most \(N^{-1/5}\); for the restricted family the same endpoint condition is kept on extension. The total upward drift divided by the current bound is at most \(2B^2(J\lambda)\bar b<1/8\). The maximum normalized change bound is \(c=2BU^{23}N^{-1/5}\le U^{34}N^{-1/5}\); the variance proxy is at most \(8(J\lambda)Bc\le U^{45}N^{-1/5}\). At tolerance \(1/4\) the exponent exceeds \(N^{1/5}/U^{46}\ge N^{.046}\). This covers the full \(N^{10B+20}\) union with room for the extra pair tests, since \(N^{.045}\ge U^{13.5}\) and \(\log N\le N^{.001}\).

\subsubsection*{3. The one-token variance}

For the ordinary unit credit and degree tests retain every entered round including the first failed one. The absolute drift is at most \(4B^2(J\lambda)\bar b<\lambda/16\) by DC. For a mark or extra coin on token set \(f\), use the two change bounds \FitDisplay{c_f^i=2\sum_{x\in f\setminus\{v\}} W^{i}_{v,x},
                \qquad i={\rm H},{\rm L}.} Their sum bounds the absolute change as usual because the one-step inflation is at most two. Each is at most \(2B\bar b_i\), where \(\bar b_{\rm H}=\bar b\). Write \(p_f\) for the probability of that bit. Since the total probability touching any one \(x\) is at most \(4\lambda\), §1 gives \FitDisplay{\sum_f p_f c_f^{\rm H}\le32\lambda,\qquad
 \sum_f p_f c_f^{\rm L}\le16B\lambda.} Using \((a+b)^2\le2(a^2+b^2)\), the total predictive variance over all entered rounds is at most \FitDisplay{(J\lambda)(128B\bar b+64B^2\bar b_{\rm L})\le U^{11}\bar b.} The jump is at most \(2B\bar b\) by the total pair cap. At tolerance \(\lambda/16\), the Bernstein exponent exceeds \FitDisplay{\frac{U^{-64}}{1024\,U^{11}\bar b}>1000\log N.} Thus all the degree and credit requirements through a putative first failed round follow as in DC, with joint failure below \(N^{-10}\) including the codegree union. This calculation requires no independence between the heavy and light portions.

The WM potential variance calculation is unchanged except that \(U^{-200}N\ge N^{1/3}\) now suffices for its polynomial union. The WM guest-mass test, actual-degree backup, final errors and \hyperref[src:Proposal-survival]{Proposal-survival} with \(\Pi=U^6\) follow unchanged. \(\square\)
\subsection{One- and Two-hole Tests Via a Backward Payment}\label{src:Pair-vacancies}
\noindent\emph{Archival source: }\nolinkurl{proof/Pair-vacancies.md}\par\smallskip\noindent\emph{One- and two-hole tests via a backward payment}\par\smallskip
We work in the entered-round ordinary process of \hyperref[src:Continuous-credits]{Continuous-credits} and \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} (TS). A hole is an ordinary token \textbf{not covered by an accepted proposal}. It includes a token still active at the end, or one retired without being covered. A later use that fills a hole only decreases the upper counts proved here.

This lemma is conditional on a separate construction providing the following actual inputs. It does not supply geometry, initial pressures, the ordinary higher hierarchy, or terminal estimates. Use \(U=10^{224},\ N\ge U^{20},\ B\le U^{4.746}\), and \FitDisplay{\lambda=U^{-7.9},\quad J=\lceil 2.62\log U/\lambda\rceil,\quad
 S_0=1,\quad \beta_j=U^{-2.65} S_j^{-.82},\quad
 s_j=1-\lambda(1+\beta_j),\quad S_{j+1}=s_j S_j.} Thus \(U^{2.62}\le S_J^{-1}<U^{2.621}\), \(J\lambda<U^{.02}\), and \(\beta_j<U^{-.50}\). Indeed \(-2.65+.82(2.621)<-.50\) and the usual deterministic first crossing is excluded by \(-\log s_j\le\lambda(1+2U^{-.50})\).

At every good entrance assume the active degrees are at most \(1+\beta_j/8\) and each active tested token \(z\) has actual degree at least \FitDisplay{1-Q-d_z-\beta_j/8,\qquad Q=U^{-2.375}.} Here \(d_z\ge0\) are fixed exceptional losses, for example from initial fractional deficits; the uniform \(\beta_j/8\) allows the credit change. Use the actual survival coin to make each active token survive with probability \(s_j\). Require the actual codegree of each tested pair of active tokens in round \(j\) to be at most \(b_L/S_j\), where \(b_L\le U^{-6}\). In particular distinct \textbf{physical} tokens are light in the Short-bridges setup; for this conclusion a bound merely on all pairs at the heavier scale would not suffice.

Prelist at most \(N^{200}\) tests, after fixing the preliminary experiment and before any ordinary proposals:

\begin{itemize}
\tightlist
\item
  one list of \(m\le 2N\) distinct tokens, or
\item
  \(m\le N\) ordered pairs of distinct tokens, with no repeats within either coordinate.
\end{itemize}

For each test require the sum of \(d_z\) over the occurrences to be at most \(2U^{-3.40}N\). Then, simultaneously, except on events of total probability at most \(N^{-300}\) in addition to the original first failures, the respective counts at the end are bounded by \FitDisplay{\begin{array}{ll}
 \#\text{holes on the list}
   &\displaystyle\le U^{-2.36}m+U^{-3.17}N,\\
 \#\text{listed pairs with both tokens holes}
   &\displaystyle\le U^{-3.17}N .
 \end{array}\quad\text{(1)}} In particular one may use \(m\le2(2p)^{k-1}N\) on the first line without asserting independence of the two roles on the second. A further \(2U^{-3.40}N\) deterministic omitted positions per test may be counted adversely within these bounds.

\subsubsection*{1. The payment}

Set \(r_J=1\), and evaluate the deterministic recursion backwards: \FitDisplay{r_j=s_j r_{j+1}+\lambda(Q+2\beta_j+4B\lambda).} It stays in \([0,1]\), as the last summand is at most \(1-s_j\). Since \(\sum_j\lambda S_j\le1\), \(\sum_j\lambda S_j^{.18}\le1/.18\) by concavity, we have \FitDisplay{r_0\le S_J+Q+2U^{-2.65}/.18+4B\lambda < U^{-2.37}.} At the entrance of round \(j\), pay \(P_z(j)=r_j\) if the token is active, 1 if retired unmatched, and 0 if already covered. Thus \(P_z(J)\) is precisely its hole indicator. For an active token the probability of becoming covered in the next round is at least \FitDisplay{\sum_{f\ni z}\lambda w_f(j)(1-2\lambda B)
 \ \ge\ \lambda(1-Q-d_z-\beta_j/8-4\lambda B).} The acceptance events at one token are disjoint; for a given mark the other incident marks cost at most \(2\lambda B\). Subtract this lower bound from \(1-s_j\). It follows for every token that \FitDisplay{{\bf E}_j P_z(j+1)\le P_z(j)+\lambda d_z.\quad\text{(2)}}

If \(z,z'\) are both active, the change from the common reference \(r_{j+1}\) in each next payment is bounded in absolute value by its indicator of retirement (including coverage). Joint retirement is caused either by one mark touching both tokens, of probability at most \(\lambda b_L/S_j\), or by distinct independent incident bits (ordinary marks or extra coins). The total incident bit probability at each token is at most \(4\lambda\). Consequently the conditional covariance is at most \(\lambda b_L/S_j+32\lambda^2\) in absolute value. With either token inactive the covariance is zero. Because all payments and conditional means are in \([0,1]\), (2) gives \FitDisplay{\begin{aligned}
 {\bf E}_j[P_z(j+1)P_{z'}(j+1)]
 \le P_z(j)P_{z'}(j)+\lambda(d_z+d_{z'})
                      +\lambda b_L/S_j+32\lambda^2.             
 \end{aligned}\quad\text{(3)}} This permits arbitrary dependence through higher assignments and tests that touch the same host. In particular no assertion of negative correlation is needed.

\subsubsection*{2. Centering and the upper counts}

Track for each list the sum of its payments or of its products. At a good entrance, changing the outcome at a tested token changes this sum by at most its number of occurrences, at most two. Divide the test by two so the coefficient weight at a token is at most one. Indeed the product in each term is Lipschitz with constant one in each coordinate on \([0,1]\). The total coefficient weight is at most \(2N\), and the weight of a single proposal through the support is at most \(B\). Thus both TS exposures apply directly to the next payment sum: for a changed mark the affected states are its incident tokens and tokens on intersecting proposals changing acceptance, just as in TS (3). The second exposure can affect only provisionally isolated accepts through the support. The nonrandom change \(r_j\mapsto r_{j+1}\) contributes nothing to the centered differences.

Here \(2304\lambda B<1,\ \lambda N/B>N^{.36}\). Concatenate the two centered exposures, through the first entered failure, with no discount and with TS's auxiliary support truncation. The truncation costs at most \(J\exp(-100\lambda N/B)\) per test, with no conditioning on its absence. The divided test has variance at most \(600J\lambda B^2N<U^{10.06}N\), and jumps at most \(8B^2<U^{10.03}\). At tolerance \(U^{-3.30}N/2\) the Bernstein exponent exceeds \(N/U^{16.75}>N^{.16}\). This pays the stated polynomial union, including the auxiliary events. On the complement the undivided sums of centered increments are at most \(U^{-3.30}N\).

Now telescope (2) and (3), using \(\sum_j\lambda/S_j<S_J^{-1}\) by the reciprocal identity. For one-token lists the total is at most \FitDisplay{m r_0 + (2J\lambda U^{-3.40}+U^{-3.30})N .} For pairs the corresponding upper bound is \FitDisplay{N\big(r_0^2+2J\lambda U^{-3.40}+b_L/S_J+
             32J\lambda^2+U^{-3.30}\big).} Both imply (1), even adding the indicated deterministic omissions, since \(b_L/S_J\le U^{-3.379}\). The original process is unchanged throughout. \(\square\)
\subsection{Paired Raw Slots: Stock, Tilt and Bulk Transfer}\label{src:Paired-bulk}
\noindent\emph{Archival source: }\nolinkurl{proof/Paired-bulk.md}\par\smallskip\noindent\emph{Paired raw slots: stock, tilt and bulk transfer}\par\smallskip
This is a replacement of the entrance estimates of \hyperref[src:Spokes-36]{Spokes-36} for the paired construction of \hyperref[src:Paired-path-entrance]{Paired-path-entrance-final} (PPE). The bulk parameter and actual C/S/P split \textbf{do not change}. This is a conditional transfer, not a proof of its exposure, matching, or exact path inputs. In particular, exposures and their stopped and prelisted comparisons must be run for the paired raw bits below. None of the old estimates asserting independence at distinct sites of a single row is assumed across a pair.

\subsubsection*{1. P stock and the tilt}

Keep both-branch \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply} with \(\theta=10^{-39},\Gamma_C=2.10\theta,\kappa=\theta/4,\ h=8\cdot10^{41},\ X=8.5\cdot10^{41}\). In P change the upper endpoints \((\delta,\lambda,\sigma_0,\sigma_1)\) to \FitDisplay{(10^{-40},8\cdot10^{-43},8\cdot10^{-48},10^{-181}),} allow half lower endpoints in the inequalities and take actual \(\delta\ge.99\delta_+\). Thus \(\lambda\le\delta/100\), not necessarily \(\lambda\le\delta_-^2/100\). Replace the old tiny path-pool restriction as follows. In (3) of Direct-stock discard rows with fewer than \(\theta N/1000\) marks. They account for at most \(.002\theta N^2\), leaving more than \((1/150-.002)\theta N^2\); more than \(.004\theta N\) rows remain. Choose \(2\lambda N\le.0016\theta N\) of them in advance. With the same exception and per-row spoil allowances \(\le\theta N/10^6\) we have at least \(\lambda N\) surviving rows and \(\lambda N\) usable marks per row. The parity supply \(2(N-1-2\lambda N)\ge(1+\delta)N\) is unchanged. This proves the needed supply with the larger path allocation. In particular the margin \(S>\theta\) in \textbf{both} branches is independent of the number of path candidates.

Use (P1) of \hyperref[src:Path-tilt]{Path-tilt} with exactly the same deterministic role ordering and final uniform transition. To verify positivity at this scale, write \(p,e_P,m_P\) for the three fractions there. Direct counting gives \FitDisplay{p_-=7\lambda_-^2=1.12\cdot10^{-84}\le p\le33\lambda_+^2,\quad
 e_P\le6\lambda_+^2,\quad m_P\ge.99 S,\qquad |B|\le3\lambda_+^2 .} Indeed the upper count is at most \(\lambda^2N^2\) real paths of length at most eleven, and \(J_2\) contributes at least \(7(\lambda-\sigma_0-\sigma_1)\lambda N^2\) edges. Each endpoint parent is in a nonexceptional guest, so \(|P_d-1|\le1\). There are two different size bounds for the tilt. * At \(t_*\le1\), (1) of \hyperref[src:Effective-S-terminal]{Effective-S-terminal} gives \(|J^*-1|,|\Theta-1|\le1/S\). The displayed formulas of Path-tilt give \(|k|\le44\lambda_+^2/S^2,\ |D|\le50\lambda_+^2/S^2\): for the latter use \(e_L\le6\lambda_+^2\) and \(|k|\le.001\). Thus both the joint and column changes are at most \(140\lambda_+^2/S^2<.001\). This need not be below \(\kappa/100\). But \(O_g\) is \textbf{unchanged}, and before perturbation \(1/2\le L_g\le1.5,\ 1/2\le J_g\le1/S,\ O_g\ge1/2\). * At \(t_*>1\), \(J^*\in[.49,1.5]\) on the full domain, so \(|J^*-1|,|\Theta-1|\le1\). The same computation now gives \(|k|\le44\lambda_+^2/S,\ |D|\le50\lambda_+^2/S\). Both changes cost at most \(140\lambda_+^2/S<\kappa/100\). Use the ordinary restriction and renormalization at exceptional sources as before, with additional error \(\le\kappa/100\) at permitted arguments.

Consequently the permitted one-site interval \([1.30\kappa,2-1.30\kappa]\), the \(10/S\) transition bound and all the \(X\) bounds of Spokes-36 are retained. In the first case use \(J'_g\le1/S+.001\) and denominator at least .499 for the altered transition, and in the second use the same margin as before. The per-site sum is still at most \(1-.64\kappa\) before protection, and the base physical pin maximum retains its \(.49S\) margin up to the same tiny exceptional errors. In particular the two pre-protection pin maxima are below \(1-.63\kappa\).

\subsubsection*{2. Addresses and charges}

Set \(U=10^{224}\), \(a=a_A=10^{-790}\), and \textbf{choose} \(Y=10^{168}\) for the three auxiliary physical colors in P. Thus \FitDisplay{X^4<Y<U,\quad X^2Y^2<U^2,\quad
 1/Y\le p_-/100,\qquad 1/a<U^4.} Choose the singleton and the unsigned pairing of the other \(N-1\) hosts in advance, independently of all experimental bits. For \(i\in J_0\) use a single Bernoulli protection of mean \(u_i+a\) at each index and another at the singleton, as in PPE. Other rows have independent site bits as before; physical protections \(Q\), of mean \(p-2a\), are still independent over unordered pairs. Only the raw protections are coupled within a pair. Mark the same immutable half and divide the mutable part as in \hyperref[src:Mutable-Q]{Mutable-Q}, giving direct, secondary and backup each unconditional probability \(1/Y\); \(3/Y<(p-2a)/2\). The numerical inequalities for their tag tests use \(Y\), not the former equality \(Y=100/p_-\). Neither an immutable nor a dummy color authorizes a new assignment.

The largest slot protection is \(\delta_++10\lambda_++2a+2/N<.433\kappa\). The physical protection is below \(.001\kappa\), and the normal, shadow and backup slot slacks cost only \(.07\kappa\) altogether. For a \textbf{single} pin entry one physical and one slot survival indicator remain independent; even worst-case incident loads satisfy \FitDisplay{\frac{(1+U^{-5})(1-.63\kappa)}
            {(1-.433\kappa)(1-.001\kappa)}
       <1-\kappa/10 .} This checks both the conditional upper capacity and the original unconditional two-denominator prediction. The pairing does not identify two slot \textbf{tokens}. Achieve normal and auxiliary site intensities by the original conditional coloring of surviving vacancies, charging the actual calibrated survival probabilities. On physical pairs the normal intensity \(r-p+a\ge.48S\) fits since the raw and normal intensities sum to \(r-a\), and all three auxiliary physical colors come from the raw part. The matching gap on the normal physical pressure remains at least \(a\).

Require the public pilot, raw and unconditioned law comparisons \textbf{with the mate relation}. In particular omit internal or primary ordinary assignments with an edge between mate labels (the same restriction follows from a host separation including mates). Never test \(G_i(y)G_i(z)\) as two independent normalized slots when \(y,z\) are mates. Their normal-edge upper pressure in this restricted law is zero. In the incidence-column and single-site sums, the one extra mate omission per tested role is an ordinary prescribed-ball omission. Require the grouped and first-position estimates with this convention, including through a primary pin or shadow. If auxiliary two-site tests ask for a product on two different fixed labels, use it only at different slot indices or with its true bit law. The separate exposure proof must cover all these conditions, in particular the dependence of preliminary pin choices on the protections.

\subsubsection*{3. Why no normal-vacancy product estimates are needed}

Use the ordinary upper and aggregate incidence estimates of \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS) §§2--4 at these parameters. The numerical hypotheses and height checks are in §5. We spell out the scope of this use.

\begin{itemize}
\tightlist
\item
  Retain the two-slot public upper \(\sum_i l_i G_i(y)G_i(z)\le 2SN^2\) only at allowed nonmate names, and the weighted one-slot bound \(\sum_i d_iG_i(y)\le4SN^2\) at every label. The conditional ordinary upper comparisons drop nonnegative omissions, pay the normalizer against the positive main term, and treat special positions separately, as there. No lower estimate on a specified normal physical pair is used. Retain the signed lower estimates of the one-site and incidence columns for (C) and (G), including the actual primary hit and one-step losses. These bounds need the same prescribed-ball tests and the uniform transition at an endpoint. In the WS incidence-column comparison \(1/S\le X\) suffices: \(4\cdot10^4XY\zeta/S\le4\cdot10^4 X^2Y\zeta\).
\item
  The aggregate upper, slot and degree structural costs at doubled scale are at most \FitDisplay{2\cdot10^8 X^2Y\zeta < 1.45\cdot10^{-856}
                   \ll a/1000,\qquad \zeta=10^4U^{-5}.} Here \(Y\ge X^4\), as in the WS special-position bound. In particular terms of size \(400X^6\zeta\) fit, and \(4\zeta YX^3\ll1\) is the separate secondary capacity requirement. The joint identity (P1) is unchanged. The post-pin degree and incident allocations, not any pointwise lower physical pressure, give \(\Delta(H_A)\le(p+a/100)N\) as in Mutable-Q §3. The degree errors in this use include the signed comparisons, not just upper bounds on assignments. The assumed scalar, sparse and measured estimates below fit the requisite \(a/1000\).
\item
  Keep the single special-position test at each host of Mutable-Q §4. Using at most \(4\eta N^2\) links and point bound \(2YX^3/N\), the actual raw loss per host divided by \(N\) is at most \FitDisplay{10U^{-13}+2\zeta+8YX^3\eta+2\nu+2U^{-5.25}<10^{-824}<a/100.} The first term includes skeleton costs, the second is paid at the anchor ends, and the last two include all real backup incidences and the matching deviation. No protected physical edge can be spent by a normal assignment or a pin. The immutable half retains the original exclusions. Raw degrees are within \(aN/10\) of \((p-2a)N\) by direct concentration. Subtracting them and adding twice the incident raw loss gives \FitDisplay{\Delta(H_A\triangle Q)<4aN .} This is an \textbf{absolute} bound for the actual graph. In particular \(a<\Gamma p_-^4/[10^5(8+1)]\) at \(\Gamma=10^{-435}\); indeed \(\Gamma p_-^4/10^8>1.57\cdot10^{-779}\). Thus use \hyperref[src:Restricted-AB]{Restricted-AB}'s direct physical comparison with PPE. No \(Q^+\), normal-vacancy product, lower-edge tolerance \(b_0\), integrated (R), or multi-spoke raw-loss argument is needed, and each reserved path and parity edge is accounted for in the same graph as before: \(e(H_A)=pnN+(1+\delta)N\).
\end{itemize}

\subsubsection*{4. Marks, before trimming}

For (P2), each designated endpoint's last transition is exactly uniform conditional on its ordinary parent; the endpoint is neither first nor special. At a legal site its one-site formula therefore has only the fixed normalized slot \(G_i(y)\), even at an exceptional primary. Use \hyperref[src:Matched-spokes]{Matched-spokes} §4, with the requisite one-site estimates and group/ball controls also covering mates. The original (P3) first line is unchanged. It uses a physical raw bit and a normal slot, with the same separation; omitting the mate of a prescribed host from the variable sum costs at most \(X/N\) fractionally or \(1/N\) integrally. For the second line, at \(v\notin B,\ |B|\le2\), let \(d(B)\) count the distinct indices met by \(B\), counting the singleton separately. For \(J_0\) the target for \(\sum_{i\in J_0}{\bf1}_{v\in A_i}\prod_{z\in B}Z_i(z)\) is \FitDisplay{\begin{cases}
 0,&\text{if }B\text{ meets the index of }v,\\
 h_0|J_0|(u_i+a)^{d(B)},&\text{otherwise}.
 \end{cases}} The first case holds identically since the normal and backup placements both avoid raw protection; in the second the repeated Bernoulli factor is literally its first power. The required normal-tag tests have disjoint fixed raw slot addresses after this reduction. For the other groups keep the original law. The same bounded tests after freezing the raw coefficients are single-token tests at the ordinary matching. With the bounds in §5 the normalized error is at most \FitDisplay{100\big(U^{-5.20}+10XU^{-7.20}+2\nu+2U^{-5.25}\big)
     <10^{-1160}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .} This is the marked comparison, not a claim of uniformity of accepted assignments or of masks conditional on them.

Prelist the raw physical and mask tests of A and PPE including the oriented-index tests on the fixed \textbf{reference} orientation before any fresh sign coins. In a one-site sum split the variable labels into the two reference sides and the singleton; in an index sum omit the indices of the fixed physical labels. On the remaining indices the physical bits at distinct variable indices are disjoint and independent, as are all raw mask addresses across indices. Within a term count each \(J_0\) row at a single variable index only once, including the two-label requirement on that index. Thus for instance the prediction at the indices for disjoint row lists \(T_1,T_2,T_3\), with \(T_3\subset J_0\) requiring both sites, is \FitDisplay{\frac{N-1}{2}\,(p-2a)^{|S_1|+|S_2|}
               \prod_{i\in T_1\cup T_2\cup T_3}(u_i+a)} up to the omitted indices. If needed test both reference orientations; replacing the physical graph after the actual spending changes at most \(4aN\) terms per physical factor. Thus at total order four the reference of at least \((N-1)p_-^4/2\) suffices. In a variable-guest product the consistent status of a repeated \(J_0\) index is counted once, and contradictory statuses give zero. Use the separately proved quota coupling and the signed-index comparison of PPE. A change of the raw law alone would not justify adapting D using an independent-site selection rule.

\subsubsection*{5. Numerical interface}

Here is one sufficient input range for this transfer, not a derivation of the earlier geometric or matching results. Write \(v=\log N\), \FitDisplay{x\in\{12,13\},\qquad N\ge U^{x+20},\quad
 T=U^{-x}N/v,\quad K=\lceil100U^5\rceil,\quad
 \eta=U^{-5},\quad e=\eta/1000,\quad B_0=7N/(eT),\quad q_0=3N/T .} Use the actual structural comparisons of Spokes-36 and the applicable short-bridge or corresponding exposure lemma. Retain both signs in the needed one-site estimates, all grouped controls, the linked and capped through-first-crossing bounds, and the physical and slot tests requested here. Require, on the corresponding scales:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  all permitted-slot/fixed-pair and actual role upper, degree and signed incidence estimates as above, including the required ordinary supports with mates; total restored scalar at most \(U^{-5.20}\), grouped precision \(U^{-11.5}\); and \textbf{unweighted} prespecified-ball, per-step and measured sparse costs at most \(10U^{-13}\) each. Separate stopped geometric compensators with restored weights are included at their actual scale in the grouped, basic or signed comparisons; in particular a weighted fixed-ball compensator at most \(U^{-12.48}\) fits the grouped allowance rather than the unweighted bound. The preliminary normal omissions are allowed at most \(U^{-7.20}N\) per relevant name for the marked term; their effects on the signed single-site, fixed-attachment and aggregate incidence calculations must be controlled as part of the restored scalar. No such allowance is a raw deletion.
\item
  P pin inflation between \(1+U^{-7}\) and \(1+U^{-6}\), S as before, with the corresponding winning-entry, average and conditional thinning estimates; all pre-matching incidence and backup support tests; the signed, missed and marked release \(\nu\le U^{-5.50}\) and actual new-position charge at most \(2U^{-5.25}N\), so all backup incidences are at most \((\nu+2U^{-5.25})N\) at a host. Require the simultaneous distinct-atom proposal estimate for real requests used by PPE. No inequality here infers these controls from the new size alone.
\item
  Old rejection at most \(U^{-7.5}\) per step, old actual point bound \(4/N\) and latent provisional bound \(2/N\), initial cap as in Spokes-36 §3, and \(V\le U^{x+5.25}N^{.0013}\) for immutable losses and ordinary old multiplicities. Allow \(R_q\le 8V\) after dropping all touched pairs, and use the separate quota coupling of PPE. Projection of parity parents is unchanged since their masks are not paired.
\end{enumerate}

To check the direct sizes: \(v\le N^{.00060}\), \(B_0/N,K/T<U^{-14.9}\), \(T/Y_*>N^{.57}\) for \(Y_*\le U\), \(q_0+2U^{.2}q_0^2<U^{-6}N\), and \(16U^{-.2}+U^{-6}<\kappa/4\). Both Direct-stock exclusions, including \(200U^{.2}q_0/\kappa^3<\lambda_-N/2\), hold. The Spokes-36 maximizing-prefix error comparison still fits since \(U^{-6}<\delta_S^2/100\). The structural and small-set comparisons hold, in particular \FitDisplay{\begin{gathered}
  20XY^2\zeta<.001,\quad 12B_0XY^2<10^{-10}X\zeta N/Y,\quad
  \lceil Y/\zeta\rceil U^{-11.5}<10^{-175}\zeta,\\
  N/(4Y^4)>N^{.9},\quad
  96U^2K/T<1,\quad 4KU^2<10^4 N,\quad
  2X(10^4+10^5)\nu<U^{-5.25}/10 .
 \end{gathered}} The last comparison is the available backup margin at this precision. For the S branch take each of its three disjoint auxiliary physical offers inside the raw protection to be \(2\cdot10^{30}/U\) at the \(x=12\) row (the earlier \(2\cdot10^6/U\) remains an option if the separate scalar and geometry estimates allow it). Indeed \(6\cdot10^{30}/U\ll\chi=10^{-44}\); the immutable half and raw witness are unchanged. The reciprocal tag bound \(Y_{*,S}=U/10^{30}\) satisfies \(X^5< Y_{*,S}^2\); its upper costs only decrease. This does not alter the P offers. Thus S, without any pairing changes, retains its \(2\cdot10^{-364}\) structural bound and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.25}\) still fits with the charged scalar in \(\epsilon_S/1000\), at \(N>10^{6240}\).

For (DE) in \hyperref[src:Direct-path-size]{Direct-path-size}, repeat Spokes-36 §3 with at most \(2U^{-7.5}\) change probability. The same chord thresholds give \(P_0,P_1<U^{x+.22}v,\ H\le U^{-6}N,\ E\le V\), since the exponent for the weighted changes is at most \(2(\mathrm e-1)U^{-7.5}N-U^{-6}N/2\). Here \(P_0E/N\le U^{2x+5.47}N^{-.99810}<U^{-1.46}\), \(p_-\delta_-=5.6\cdot10^{-125}>U^{-1}\), and \((.5-.00060)(x+20)>x+.22+1+3/224\). Thus \(H+P_0E+P_0<p_-\delta_-N/1000\) and the two weighted powers exceed \(N^{.5}\). Further \(R_q+2R_q/\delta_-<N^{.7}\), \(P_1<cN/v\) for \(c=10^{-1350}\), and with \(m_0\ge p_-\delta_-/2\), \FitDisplay{(P_1+2)/(\delta_-Nm_0^2)<8U^{x+3.22}N^{-.9994}<U^{-2}/10^4.} The same inequalities allow doubling the row/column deletion costs for the paired trim. Use the actual finite path tests with this smaller \(a\). At \(N\ge10^{7168}\), for instance, the deviation \(a\Gamma\,10^{-835} N/(10^{12}9^4)>10^{-2077}N\) absorbs \(10^6N^{.7}\), and its squared exponent divided by \(100N\) exceeds \(10^{3010}\) at the minimum and grows linearly. Its standard polynomial union, including the added fixed-index tests, fits. The other input comparisons include \FitDisplay{a<\min\{\Gamma\delta_-^2/(9\cdot10^5),\ \delta_-^2p_-/10^5,\
                   \Gamma p_-\lambda_-/10^5,\ 200/U\},\qquad
             12a/\delta_-<\Gamma/10^5 .} Use the separate integer and exact local path ledger. The order and parameter bounds here concern only this bulk-to-entry transfer. \(\square\)
\subsection{No Dyadic Hub Selection: Paired Exits Along the Original Hull}\label{src:Paired-exits}
\noindent\emph{Archival source: }\nolinkurl{proof/Paired-exits.md}\par\smallskip\noindent\emph{No dyadic hub selection: paired exits along the original hull}\par\smallskip
This alternative to \hyperref[src:Effective-mass]{Effective-mass} uses only ordinary degrees. It keeps a meeting adjacent to a fixed old endpoint, as required for \hyperref[src:Separate-shadow]{Separate-shadow}, while removing \(2^J\) entirely. Work in the same S and P experiments, with \FitDisplay{T=\xi N/\log N,\quad
    e=\eta/(1000K),\qquad D=\lceil 4 e^{-2}\log N/\xi\rceil
       \le 10^5 K^3\log N/\xi ,} where \(K\ge100/\eta^2\), \(0<\eta\le10^{-2}\). There is no \(J\) here. Keep the definitions of \(M,R\) from \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}, using the new \(D\). This separator needs only the following size consequences; the later averaging and matching calls have their own bounds. For the \hyperref[src:Common-inversion]{Common-inversion} application, (B) gives \(N\ge R^{100}\), and \(R\ge UM\ge K(D+1)\). Hence \(D\le N/(10K)\) and \(D(60KD+2)<2N\). The definition of \(D\) gives \(e^2T\ge4N/D\), so \(60KD+2<e^2T/2\) and \(e^2T>2\). Also \(T\le N/2\) by \(\xi/\log N\le1/2\). These are the size inequalities used below. In particular we do not require the exponential-in-\(K\) term of (Q) for this separator. The two structural needs are the bound \(T\) on nonhub degrees and the small \textbf{actual} sum of \(K\)-weighted exceptional degrees, not a bound on the maximum such degree times the number of exceptional positions.

\textbf{Original hull.} Work before any deletions in a batched guest. Mark vertices of degree above \(T\), together with the at most two extra parity parents in P. Take their minimal subtree, adding all its branching points to the marks. With \(q\le N/T+2\le2N/T\) initial marks there are at most \(2q\) marks and at most \(2q\) segments between consecutive marks. Use the evident empty and one-mark conventions. All marks belong to the old skeleton \(B\).

\textbf{Two successive thresholds on each segment.} Only consider the interior vertices of a segment, linearly ordered. Call a vertex low if its original degree is at most \(eT\).

\begin{itemize}
\tightlist
\item
  If there is no pair of consecutive lows, include the whole segment in \(B\).
\item
  Otherwise take the first pair from each end. At either end include the segment up to and including the \textbf{first} low of the pair, calling that vertex a boundary. In the fixed linear order the boundaries are the leftmost first index and the rightmost last index of consecutive-low pairs. If they are adjacent, the segment is fully included. If not, the first omitted vertex at either boundary is low, even when these are the same omitted vertex.
\end{itemize}

Declare all initial degree-\(>T\) vertices hubs. Among the other vertices of \(B\), \textbf{except the boundaries}, declare those of degree \(>e^2 T\) hubs also. There is no iterative extension into side branches. All neighbors along the original hull of each final hub belong to \(B\): an omitted interval attaches only to its two nonhub boundaries. Thus the remaining neighbors outside \(B\) of every hub are genuine free pins in disjoint pendant branches, aside from withheld parity leaves. All nonhubs have degree at most \(T\), and all hubs have degree above \(e^2T>2\).

\textbf{Size and cost.} In an interior sequence without consecutive lows the number of vertices is at most twice the number of nonlows plus one. Apply this separately to the portions strictly before the two boundaries, counting the boundaries additionally, or once to the full sequence in the no-pair case. Since the degree sum is at most \(N\), \FitDisplay{|B|\le 2N/(eT)+10q\le 3N/(eT)\le D,\qquad
        |H_i|\le N/(e^2T)\le D/4.} In particular \(|B|\le N/(10K)\). The at most \(4q\) boundaries cost at most \(4qKeT\). Each other nonhub skeleton position costs at most \(Ke^2T\), so \FitDisplay{\sum_{v\in B\setminus H_i} K\deg(v)
            \le (8+3)KeN<\eta N .} The free-pin count at any hub satisfies \(w_h\ge e^2T-|B|-2\ge 2N/D\). These are the original incidence, multiplicity and geometric inputs with the new \(D\). In particular the number of excluded marks and leaf candidates in both branches does not increase beyond its stated allowance. No internal position of degree two becomes a hub.

\textbf{Meeting and integration.} As in \hyperref[src:Short-separators]{Short-separators}, after size pruning but before branching closure put an extra new mark at the first omitted vertex of every nonempty omitted interval, taking the same chosen end for its meeting. Their number is bounded by the number of segments, at most both \(2q\) and \(|B|\). Their cost as meetings is at most \(2qKeT\le4KeN<\eta N\). The old--old link prohibition, new-anchor counts, promotions, special-position bounds and cropping argument there apply unchanged. Every surviving two-old component has its chosen meeting adjacent to the old boundary, with both old attachments at nonhub vertices. All choices precede the random placements.

In \hyperref[src:Exposure-and-errors]{Exposure-and-errors} §1 and Separate-shadow §2 use the two displayed exceptional charge estimates in place of \(|B|KT_i\le\eta N\), with the \textbf{same} weights \(K\deg(v)\), jumps at most \(KT\), and per-guest totals at most \(\eta N\) per class. Empty or single-mark hulls need no meetings. Thus the subsequent host and ordinary pressure estimates are unaltered, and the cap used here satisfies (7) of \hyperref[src:Single-observable]{Single-observable} without an exponential separator cost. \(\square\)
\subsection{Height 32 for the Two Raw Laws}\label{src:Paired-height}
\noindent\emph{Archival source: }\nolinkurl{proof/Paired-height.md}\par\smallskip\noindent\emph{Height 32 for the two raw laws}\par\smallskip
Use \hyperref[src:Indexed-drift]{Indexed-drift} (ID), including the structural hypothesis \hyperref[src:Short-bridges]{Short-bridges}, for \FitDisplay{U=10^{224},\quad N\ge U^{32},\quad v=\log N\le N^{.00060},\quad
  100\log U<h\le X\le U^{.188},\quad x=12.} The logarithm bound holds at \(N=10^{7168}\). Use the S raw law and the \textbf{paired} P raw law of \hyperref[src:Mate-pilots]{Mate-pilots} and \hyperref[src:Paired-bulk]{Paired-bulk}, not the old P test for independent protected slots. Require their feasibility and margin assumptions. Use the S physical auxiliary offers \(2\cdot10^{30}/U\), P offers \(1/10^{168}\), so the three actual physical auxiliary tag bounds are at most \(Y_*\le U/10^{30}\). Take P pin inflation \(1+U^{-6.12}\), S inflation as before. No link multiplicity cap is used. Assume the matching argument permits this and keep every actual link and activation stop. Require separately the stopped scalar and old-primary transfer, the matching (including the signed tests and repairs), the parity-specific comparison and both terminal arguments. This proof has \textbf{no} integrated unfilled-pair lower bound (R) as a conclusion.

\subsubsection*{1. Earlier estimates still used}

Use \FitDisplay{\begin{gathered}
  T=U^{-12}N/v,\quad \eta=U^{-5},\quad e=\eta/1000,\quad
  K=\lceil 100 U^5\rceil,\quad q_0=3N/T,\quad B_0=7N/(eT)\le U^{17.018}v,
  \quad D=\lceil 100Kv U^{12}\rceil\le U^{17.019}v,\\
  (V_b,V,R_h)=(U^{12.25},U^{17.25},U^{13.85})N^{.0012}.
 \end{gathered}} The old power \(e^2T>4K^2\) is \textbf{not} needed or asserted. In Mass-exits take instead the sum \(M\) of \(B(v)\) over the marks \(B(v)>a\) at any threshold \(a\ge e^2T\). At most \(M/a\) sites are marked, so the same disjoint off-hull branches and contracted-hull count prove \(M\le N+4KM/a\le N+M/2\), since \(e^2T\ge8K\). Thus \(M\le2N\) and the old marks, lows, hull exits, degree-two collars and meeting charges obey exactly the same bounds. This uses Original-hubs, not all the ancillary hub rules in Mass-exits. As in Sliding-hubs we need no \(40K^2T\) bound. We have \(q_0<eD,\ B_0\le D,\ D(q_0+2)<N,\ B_0<N/(10K),\ N>100(q_0+1)K^2\); the genuine hub pin bound \(T/K-q_0-2\ge2N/D\) still applies.

Besides the cap terms, the sorting exclusion fraction is below \(U^{-7.74}\), and \(5V+q_0V_b<U^{-7.68}N\), since \(24.25+.00180\cdot32+\log_U3<24.32\). The summed geometric and changed-proposal estimates are those in ID. Use \(U^{-13.4}\) for the pure direct means below and \(U^{-13}\) for independent old smoothing. In (DS) the optional slot at the old-predecessor step is for a \textbf{new} anchor, not a pin-rooted primary; thus it uses \(V\), not the extra \(W\), as in X12-basic-scalar. Taking that change and the \(U^{-13.4}\) precision in ID §3 gives the same \(U^{-6}\) final term by splitting high and low boundary sites, with \(N/U^{31}>N^{.03}\) in that smoothing calculation. Indeed two old direct predecessors can only occur at two low boundary sites of a surviving two-old interval. Equivalently the weaker single-budget estimate (DS12) including both auxiliary caps is sufficient if used in the separate scalar total.

\subsubsection*{2. Public terms and the new separation}

Keep the quadratic pilot; \(1000U^{20}N^{-8}<U^{-235}\). Use the initial host-host two-step threshold \(U^{-13.75}\) and unchanged guest-host adjacency. The same two-step threshold may also be used on guest-guest pairs. Take ID's collision score with \FitDisplay{\begin{aligned}
 (\epsilon_p,\epsilon_0,\epsilon_1)&=(U^{-8.13},U^{-13.57},U^{-6.60}/D)N^{-.0002},\\
 (A_p,A,W)&=(U^{8.372},U^{13.813},U^{6.844}D)N^{.00030}.
 \end{aligned}} Indeed \(603(\ell+1)\le U^{.240}N^{.00006}\). The full read factor is bounded by \(U^{.64}N^{.00070}\); \(L+3\le U^{.03}N^{.0001}\). Include the mate relation and initial ban of Mate-pilots in P, before all these additions. In particular \(4U^{13.75}+A+2<R_h\); \(V\) also covers the bipartite incidence and old multiplicities. The resulting worst ratios are \FitDisplay{A_pD/N<U^{-6.580},\quad W/N<U^{-8.10},\quad
 C_*/N=(10^3XV/a_A+10W)/N<U^{-8.05}.} For the first inequality use \(8.372+17.019+.00090\cdot32=25.4198\); for the last use \(1/a_A<U^4\), omitting this reciprocal in S.

For nonpins use per-stage tolerances \(U^{-12.36},U^{-13.55},U^{-5},U^{-11.62}\), respectively, for main messages, pure direct means, uniform backup and the remaining nonpins, each times \(N^{-.0002}\). Use the regular and exceptional message ceilings \(U^{.564},U^{1.94}\), direct-mean ceiling \(2U\) and backup ceiling \(U^4\). For the remaining lists the full group ceiling of Secondary-messages may be taken as \(U^{3.17}\): the two actual bounds there are \(2X^3Y_*^3\) and \(100X^5Y_*^2\), both smaller. For oscillation of a product involving more than one nonraw address the stronger bound \(U^2\) applies by Quadratic-pilot §2 and Raw-spoke-geometry: only nonmeeting new primaries use normal physical factors; the two-direct predecessor tests with an extra direct factor have only the shadow nonraw. Guest-variable slot tests have all other fixed physical factors taken outside. This distinction applies to the \textbf{initial raw bias} too. With only one nonraw address the stipulated extra raw factors are disjoint, hence the product has exact raw factorization. The \(U^2\) bound here excludes backup, whose full \(U^4\) suffices with its own tolerance. Mate-pilots first collapses identical raw factors, including the zero endpoint conflicts, and separates the other fixed names.

Use the same oscillation and read proofs. The largest power for the squared-range calculation with the late read bound is \(2(11.62+3.17)+.64=30.22\); the pure direct and message powers are smaller. Thus \(N^{.998}/U^{31}>N^{.02}\) suffices even doubling the raw variance bounds for the paired bits. For a product with range \(R\), the raw covariance bias is at most \(10^5 R U^{-13.75}\) and the ordinary merge drift at most \(800(L+1)R\epsilon_0\) when needed. Use the full \(U^{3.17}\) on the sparse omissions, giving \(10^5U^{3.17}V/N<U^{-11.519}\); the pure direct version \(100UV/N<U^{-13.69}\). With the \(U^2\) drift \(<U^{-11.527}\), the bias and exposures this preserves \(\omega_g=U^{-11.5}\) and the stated pure direct accuracy. Uniform backup uses \(100U^4(K+20)V/N<U^{-5}\).

Regular and exceptional message omissions \(100R[(K+1)R_h+20V]/N\) are below \(U^{-12.50}\) and \(U^{-11.14}\). Use respective local errors \(U^{-12.25},U^{-10.9}\), including the above covariance and drift. At the special entrance the extra terms satisfy \FitDisplay{800(L+1)U^{.94}\epsilon_p+100U^{.94}W/N<U^{-7.11}} by Short-bridges. This gives the same telescoping argument with \FitDisplay{K U^{-12.25}+3U^{-10.9}+U^{-7.11}<K U^{-12.1}.} Thus take \(\tau_{\rm main}=U^{-12.1}\) with the usual \(8K X^6\) restored multiplier. This modifies only tolerances, not the prefix recurrence, supports, or the continuation-one upper bound used for all orders. Retain the S request and helper tests of First-position at the weaker entrance separation: their indicator drift \(800(L+1)\epsilon_p<U^{-8.08}\) is still inside the old unmodified terminal tolerances.

\subsubsection*{3. Pin sums}

Take the two per-exposure tolerances \(U^{-6.64},U^{-6.16}\), each times \(N^{-.0002}\), on the two classes of ID §2. Keep its raw bounds \(U^{.1},U^{1.1}\) and conditional variance proxies \(U^{.72}D/N,U^{1.43}D/N\), including the stopped direct absolute test and the stripped tests. Thus the raw exponent exceeds \(N^{.999}/(U^{14.60}V)\), since \(2(6.16+1.1)=14.52\); the gap covers even the paired doubling. The later exponent exceeds \(N^{.998}/(U^{14.75}D)\), using \(13.28+.72+.64=14.64,\ 12.32+1.43+.64=14.39\). Both exceed \(N^{.002}\) and dominate \(10^6v\). The total deviations are smaller than \(U^{-6.60},U^{-6.12}\). The same auxiliary first crossings remain impossible.

Use \(d_*=U^{-13}N^{-.001}\), threshold \(U^{-11}\) in WE. Here \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and the second chord exponent still exceeds \(N^{.0009}\). Initial ideal costs \(10^7U^{4.2}V/N<U^{-10}\) and actual old payments \(10^5U\cdot U^{-11}\) fit. The added \(Q_p\) cost is below \(U^{-6.557}\) before the mixed multiplier \(U^{.574}\). ID's direct comparison charges these actual erasures \emph{after} grouping, not by a worst-case direct reciprocal. The ordinary mixed drift is \FitDisplay{800(L+1)U^{.5732}D\epsilon_1<U^{-5.986}.} Consequently take \FitDisplay{\rho_0=U^{-6.51},\qquad\rho_D=U^{-6.075},\qquad\rho_E=U^{-5.94}.} These include \(10^3X^2\rho_0\) in the tagged terms; \(2\rho_0<U^{-6.12}\) suffices for the pin surplus. We have \FitDisplay{2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-5.30}} inside the common replication bracket. In the paired P row tests use the genuine fractional weights after the paired correction, not an unconditional product at distinct slots of the same protected block. S again uses both pin-parent and actual one-step tests.

\subsubsection*{4. Remaining geometric costs}

Only the signed one-site and aggregate degree comparisons of Paired-bulk are required in P. The role loss \(10^4(2X^3)W/N\) including its centered correction fits \(U^{-7.30}\), with exponent \(>N^{.01}\) by \(23.4+2+6(.188)+5+6/224<.99\cdot32\). Use the actual one-sided restricted test in Role-local; no test unguarded at a suppressed role is introduced. The preliminary marked term fits the stated \(C_*/N\) budget of that comparison. There is no need to assert an integrated bound on suppressed ordinary physical pressures.

The unweighted step and prescribed-ball fractions remain below \(10U^{-13}\), using \(K/T,B_0/N<U^{-14.9}\) and the same coordinate restrictions. After the exterior multipliers, the separate centered fixed-ball calculation uses \FitDisplay{400 X U^2[10^6(R_h+1)v+100(V+1)]/N <U^{-12.45},} enough for \(\omega_g\). No saturated partner count occurs. The old-primary powers \(3T|F|/N<U^{-11},\ 3(T/N)V(V+R_h)/N<U^{-9}\), grouped and late-secondary height tests and the parity comparisons use the companion estimates of X12-basic-scalar and Paired-bulk. Nothing here infers a centered error bound from a nonnegative overall incidence bound alone. This establishes the conditional exposure and geometry part only. \(\square\)
\subsection{Paired Raw Masks in the Long-path Rows}\label{src:Paired-path-entrance}
\noindent\emph{Archival source: }\nolinkurl{proof/Paired-path-entrance.md}\par\smallskip\noindent\emph{Paired raw masks in the long-path rows}\par\smallskip
Use the same actual graph, paths and parity leaves as \hyperref[src:Restricted-AB]{Restricted-AB}, \hyperref[src:Stage-C]{Stage-C}, \hyperref[src:Total-order]{Total-order}, and \hyperref[src:Tuned-D]{Tuned-D}. This is a conditional A--D interface. The bulk must establish the changed raw tests, ordinary proposal bound and actual spend/occupancy estimates. No new independence of accepted placements is assumed.

Write \(N=2n+1\), \(b=n\). Choose a host \(o\) and a fixed partition of the other labels into \(b\) unordered pairs before the raw draws. A label's mate is its other pair member; \(o\) is a singleton. Do not yet choose the signs of the two members. Use \(l=4,D_{\rm path}=8\). Keep the original ratios of \(\sigma_0,\sigma_1\) to \(\lambda\) and \(0<\lambda\le\delta/100\); the condition \(\lambda\le\delta_-^2/100\) is not needed below.

Only in \(J_0\), draw one independent raw slot bit per index and row, with probability \(u_i+a_A\). Both of its sites are protected by that bit. Draw an independent singleton bit with that same probability. All other slot bits and all physical bits have their original laws. Ordinary placements cannot use either site of a protected pair. Add the mate relation to the initial host relations for ordinary product tests that require distinct raw addresses. Tests deliberately involving mates use the joint law, not the product of their marginal probabilities.

\subsubsection*{1. Exact trim}

In a \(J_0\) row remove an entire pair if either site is prohibited, and omit \(o\) if prohibited. This at most doubles the old \(R_q\) row and column erasure counts. Assume the original raw-supply estimate with this enlargement: more than \(u_iN+a_A N/3\) sites survive. Write \(q_i=u_iN\), exact.

Uniformly order the raw successful indices, independently across rows after the bulk and exclusions are fixed. For the \textbf{comparison} row, include \(o\) if its raw bit is \(e=1\), take the first \(\lfloor(q_i-e)/2\rfloor\) successful pairs, and retain a fair endpoint of the next index if needed. If raw success is insufficient, use an independent uniform ordering of all indices and charge its occurrence as a raw failure. Conditional on the original singleton bit, the comparison pair choices (including the optional partial index) are uniform by exchangeability. Comparison rows are independent of raw physical draws and of one another, without conditioning on successful placements.

For the \textbf{actual} trim restrict the same ordering to allowed successes and use the retained singleton bit. Couple fair partial-index coins when the comparison and actual partial index agree. The actual row has exactly \(q_i\) protected, unused sites and at most one partial index. Removing the forbidden indices and changing the singleton bit changes \(O(R_q+1)\) sites in each row. At a given column the known prohibitions cost at most \(2R_q\) rows. Every other change occurs in the allowed ordering in an interval of length at most \(2R_q+4\) about the cutoff: the optional partial index accounts for the final two positions. At a fixed allowed index this has conditional probability at most \(10(R_q+2)/(\delta_-N)\), since at least \(\delta_-N/3\) allowed successful indices remain. This bounds additions and partial-index changes even when exclusions were chosen after the raw bits. Across rows the ordering coins are independent conditional on that pre-trim state. The actual column changes are therefore \(O((R_q+2)/\delta_-)\) plus the same independent-row deviation as in Delayed-masks.

For a fixed list of \(r\) distinct active indices the comparison row has the Bernoulli-\(u_i\) model with \textbf{one bit per index}, up to additive \(O((r+1)^2/N)\). Couple sampling without replacement to sampling with replacement (collision probability at most \(r(r-1)/(2b)\)); the partial index meets the test with probability at most \(r/b\). The singleton bit is independent in the model; its probability differs from \(u_i\) by \(a_A\), and changing its value changes the conditional pair quota by at most one. Thus demanding both sites free costs \(u_i\), not \(u_i^2\), and a model with incompatible mate statuses has target zero. No downstream relative test divides by a zero target.

For any marked-row test, first qualify all rows and their requested indices before trimming. The loss at any one qualified allowed index has conditional probability at most \(20a_A/\delta_-\), by the \(O(a_A N)\) surplus and uniform order. At most two indices are queried. Deterministic erasures are separately charged to the doubled column cap. The same conditional qualified-row thinning as in Tuned-AB therefore applies. The genuine parity rows are unpaired and their ordinary trim and immutable-edge witnesses are unchanged.

\subsubsection*{2. A and B}

\begin{itemize}
\tightlist
\item
  \textbf{Ordinary common-neighbor tests A1/B.v:} retain mixed row lists, total order at most four, on one variable host. Apply raw concentration to the two fixed reference sides separately, plus the singleton. Each half has distinct raw addresses across candidate indices. For comparison rows reveal their independent uniform pair selections; swapping two entries changes at most two terms on each half. Thus use the same constant-factor finite error as in the independent and uniform-comparison tests.
\item
  \textbf{Additional paired A1/B.v:} prelist both reference orientations of every retained five-set test of Definition 28, total order at most four. In \(T_3\subset J_0\) require both sites free. The target after B in either orientation is \FitDisplay{b\,p^{|S_1|+|S_2|}
                   \prod_{i\in T_1\cup T_2\cup T_3}u_i .} Before B use \(d_A\) in place of \(p\). The three row lists are disjoint, so a \(T_3\) row costs one factor even though it specifies two sites. Omit all indices meeting a fixed physical name. All remaining physical addresses are disjoint across candidate indices, and slot addresses are disjoint across indices in the paired model. Before trim the raw products thus have these expectations with the raw probabilities. For the comparison masks use the same uniform-order differences as above. Transfer to the actual masks via §1 and to the actual graph by the incident symmetric-difference cap \(4a_A N\). This last replacement is a legitimate \textbf{absolute} error here: it is required to be far below \(\Gamma p_-^4N\), a lower bound divided by \(b/N\) for every positive target. Each fixed physical factor changes at most \(4a_A N\) candidate indices; no unproved product of marginal graph counts is used. B's parity payments then cost at most \(4cN\) per fixed host and replacing \(d_A\) by \(p\) costs \(O(1)\).
\item
  \textbf{A2 row counts:} in \(J_0\) use one model status factor per distinct index with consistent statuses, and the singleton separately. Demand these forecasts on up to \(2l\) free labels, ordinary distinct-index statuses, and the pair of labels \(o,v\) for the odd-host Hall argument. In \(J_1,J_2\) keep the original tests.
\item
  \textbf{A3/A4 endpoints:} keep A3 on \(J_0,J_2\), before conditioning on a queried \(v\) having been retained. In A4 an endpoint at \(v\) is incompatible with protection of its mate, since neither site of a protected pair was available to ordinary assignments. Do not demand a positive count in this case. Otherwise use one availability factor per distinct tested index, with the singleton separate. In particular the test for an anchor at \(v\) and a free pair at another index has forecast \(|J_0|h_0u_0\), not \(|J_0|h_0u_0^2\). Its raw version is a separate bulk input. Trim and physical edits use the preceding explicit error bounds.
\item
  \textbf{Pair spread and within-row mates:} assume the chronological probability bound \((\Pi/N)^r\) for \(r\) prescribed labels on different atoms, in successful experiments. Set \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\). The original factorial argument gives fewer than \(R\) occurrences of any unordered endpoint pair. Also every guest has fewer than \(2KR\) requests whose ends are mates. Indeed connect the two endpoint atoms of each request in that guest. Cropping makes them different, and this multigraph has maximum degree at most \(K\), by distinct endpoint positions. Greedily edge-color with at most \(2K\) colors. For \(r\) requests in one class, there are at most \(N^r\) oriented mate-label possibilities on distinct atoms and at most \(N^r/r!\) selections. Hence the failure bound is \((\Pi^2)^r/r!\). At \(r=R\) union over the at most \(2K\) classes per row and the guests. No acceptance decision is conditioned on here.
\end{itemize}

\subsubsection*{3. C with independent signs}

Pay \(o\)'s incident edges and exactly one path per \(J_0\) row by Stage C §1. Its Hall argument uses the old A2 tests at \(o,v\) and the ordinary mixed B.v. For the initial endpoint cap require \(R+1<\lceil\sqrt N\rceil\). In each \(J_0\) row the old trim can lose ten sites rather than whole pairs; the per-site edit cap remains unchanged. Use \(\rho=\lambda-1/N\), \(F=\delta+10\rho\) and the actual free-pair set \(I_s^C\). The paired test and edits give \(|I_s^C|=(1\pm O(\Gamma))FN/2\), with the usual one-site normalization error. In particular the factor for a marked row in a C index test is \(2|I_s^C|/N\), not \(F^2\).

Now choose an independent fair sign bit at each fixed pair. A paired-index test's expectation is the average of the two pretested orientations (accounting for C §1 edits); its squared ranges sum to at most \(N\). For ordinary anchor side counts in a fixed guest, the non-mate requests have independent endpoint signs. The at most \(2KR\) mate requests cost at most \(4KR\) in the expectation. A sign flip changes at most four counted anchor incidences, also for the adjacency subcounts, since at most two paths in that guest use its paired labels. At fixed anchor \(v\), the opposite-side count in \(J_1,J_2\) has at most \(R\) mate exceptions. For its other terms, an index carries weight at most \(2R\); the total weight is at most \(N\) by row injectivity. Thus its sum of squared ranges is at most \(2RN\), not \(N(2R)^2\). If necessary condition just on \(v\)'s sign bit. These are fresh sign draws, not tests conditioned on a selected pairing or a favorable later routing.

Finish C §3 as before, paying the same-index crossing edges in the unpaired rows \(J_2\). The exact quotas and edit counts are unchanged. The second C.v target for an anchor and a different free index uses \(\sum_s 2|A_s^C|\,|I_s^C|/N^2\), which is exactly the revised A4 forecast up to the previous finite estimates. All ordinary guest-status uses in C and D are on distinct indices.

\subsubsection*{4. D selection and the unchanged suffix}

Choose \(\rho N\) indices uniformly in the actual \(I_s^C\) for each \(J_0\) row; there is room since \(|I_s^C|\ge FN/3>\rho N\). In Tuned-D's signed row expansion a selected index forces both sites old free. This costs \(F\) in the reference, and now \(x_0=2\rho/F\) is the reference selection probability. Use the identical falling-factorial bound for the actual uniform sample. Thus \(Fx_0=2\rho\), and the signed main terms, including formerly occupied tests, are exactly \FitDisplay{|J_0|(2\rho)^{|T|}(F-2\rho)^{|L_+|}
                    (1-F+2\rho)^{|L_-|}.} Here distinct ordinary statuses and marked indices are disjoint, as in Total-order. The absolute main terms still use \(F+2\rho\) and \(1+F+2\rho\) with the same ratios \(<1.1\) since \(\rho\le\delta/100\). This verifies the same signed error estimate with the new raw all-free tests rather than a falsely independent pair model.

In indexed inclusion-exclusion every moved row requires an old free index. Its tested factor \(2|I_s^C|/N\) cancels exactly against \(\rho N/|I_s^C|\). In (D-old) the first term \(|J_0|2\rho F\) concerns different indices; the revised C.v term is thinned exactly as before to \(|J_0|(2\rho)^2\). Thus the old subtraction, per-row new-anchor neighbor estimates, target pattern counts and vacancy forecasts all hold after sampling. The mathematical operation chooses actual free indices, not predicted resources. None of the later tests assumes two sites of one index independent.

For the D ordinary slot vacancy, the same \(6\rho N\) true interiors lie among the \(N(F-2\rho)+O(1)\) slots. Hence \(6\rho/(F-2\rho)<.06\), retaining the required strict .9 bound. E already uses \(\lambda\le\delta/100\) for its own slot slack. All tested physical pairs have different indices (C already paid same-index crossing edges), so the D/E demand calculations use exactly the old retained patterns. The independent restrictions on \(\lambda_-\sigma_{0,-}\) in F remain. All subsequent exact physical, slot and degree counts and all repairs at D--G are therefore unchanged, subject to their ordinary numeric hypotheses.
\subsection{The Paired Entrance at Heights 30 and 29}\label{src:Paired-small-heights}
\noindent\emph{Archival source: }\nolinkurl{proof/Paired-small-heights.md}\par\smallskip\noindent\emph{The paired entrance at heights 30 and 29}\par\smallskip
This is a parameter substitution for \hyperref[src:Paired-bulk]{Paired-bulk} (PB), not an ordinary geometry or matching theorem. Use PB §§1--4, its C and S split and \hyperref[src:Paired-fibres]{Paired-fibres} unchanged, except for the following actual scales. Retain the paired raw input of \hyperref[src:Paired-path-entrance]{Paired-path-entrance} and its law and support requirements, not an independent-site surrogate. Use \FitDisplay{U=10^{224},\quad x\in\{10,11\},\quad N\ge U^{x+19},\quad
 v=\log N\le N^{.00065},\quad T=U^{-x}N/v,} \FitDisplay{4.70\le j\le5,\quad
 \eta=U^{-j},\quad e=\eta/1000,\quad \zeta=10^4\eta,\quad
 K=\lceil100/\eta\rceil,\quad q_0=3N/T,\quad B_0=7N/(eT).} In particular \(j=4.735\) is permitted. Retain the actual \(X=8.5\cdot10^{41},\ h=8\cdot10^{41}\), the literal PB stock and kernel tilt, but set \FitDisplay{a=a_A=10^{-783},\qquad Y=10^{120}} in P. Use the physical offers \(1/Y\) there and in S use three offers \(2\cdot10^{54}/U\) inside its raw \(\chi=10^{-44}\), keeping its immutable half. These amounts are still below the respective mutable supplies, and do not alter the unsplit witness rules. The maximum P slot protection is still below \(.433\kappa\), and the combined physical and single-slot check of PB §2 still holds. Allow either pin inflation \(1+\eta'\) with \(U^{-7}\le\eta'\le U^{-5}\) subject to the caller's actual winning, injection, normal-denominator and scalar estimates.

\subsubsection*{1. Required inputs}

Require the actual stopped, eligibility, group and single-site comparisons of PB, with its mate and marked laws. Require:

\begin{itemize}
\tightlist
\item
  The total restored scalar at most \(U^{-4.20}\), the grouped tolerance \(U^{-11.5}\), the actual unweighted prespecified and sparse counts at most \(10U^{-11}\) in the PB normalizations, and preliminary omissions for the marked term at most \(U^{-6}N\) per relevant name. Other role-specific suppression losses are paid in the scalar, not assumed to be actual raw losses. The link and anchor charge bounds through first crossing, the secondary-chord tests and the caps in PB are still required.
\item
  The actual signed, marked and weighted missed comparisons at \(\nu\le U^{-q}\), \(q=(x-1)/2\); the predictable reserve law and the resulting new-position charge at most \(2U^{.25-q}N\). Preserve every distinct-atom placement bound needed for the height-4900 path proof with \(\Pi\le U^{4.8}\). In particular, \(4\mathrm e\Pi^2<N^{.3}\) is \textbf{not} required.
\item
  The old and parity placement conventions of PB, with conditional old rejection at most \(U^{-7.5}\), actual and provisional point bounds \(4/N,2/N\), and immutable and old caps \(V\le U^{x+5.25}N^{.0014}\), \(R_q\le8V\). Here \(R_q\) is the raw quota-exclusion count, unrelated to the exponent \(q\).
\end{itemize}

No lower normal-pair comparison or integrated (R) is required. The above list does not infer, for example, a test on \emph{all} positions from a two-position approximation.

\subsubsection*{2. Structural and exposure arithmetic}

Use the original-hub counting argument of \hyperref[src:Paired-height]{Paired-height} §1 with the new \(T,e,K\): \(e^2T\ge8K\), \(T\gg B_0\), \(N>100(q_0+1)K^2\), \(B_0<N/(10K)\), and \(e^2K<1\). In particular the hull mass bound \(M\le N+4KM/a'\le N+M/2\) at every threshold \(a'\ge e^2T\) is unchanged. We do not need \(e^2T>4K^2\). The counting and spoil bounds of Short-bridges use \(K\ge100/\eta\), not a particular exponent: \FitDisplay{B_0/N,\ K/T<U^{-13.9},\qquad
 B_0+4N/K+4q_0<\theta N/10^6,\qquad
 200U^{.2}q_0/\kappa^3<\min(\theta N/10^6,\lambda_-N/2).} Also \((q_0+2U^{.2}q_0^2)/N<U^{-6}\) and \(16U^{-.2}+U^{-6}<\kappa/4\), leaving the maximizing-prefix and tilt estimates of PB unchanged. Notice that neither \(1/a<U^4\) nor \(1/Y\le p_-/100\) is close to failing.

For the P estimates of Weighted-spokes (WS) §§2--4 use the actual \(Y\) for each direct/secondary reciprocal, the conditional means, the raw-neighborhood expectation and all measured expenditures. The only use of \(Y\ge X^4\) in condensing the \emph{upper structural bounds} was to include the separate \(400X^6\zeta\) term in a multiple of \(X^2Y\zeta\). Thus for that condensation alone use \(Y_{\rm env}=\max(Y,X^4)=X^4\). In detail, the upper multiplicative denominator excesses in WS §4 use \(20XY\zeta\); by the nonnegative ideal comparison one pays the excess on a total at most two, not on an unnormalized absolute product. The one-position special terms cost at most \(200X^4\zeta\), and the late-secondary averaged terms at most \(10^3X^2Y\zeta\) by Late-secondary §§3--4. The incidence-column estimate uses \(4\cdot10^4 XY\zeta/S\) and \(S^{-1}\le X\). The displayed \(400X^6\zeta\) upper budget thus fits even as a separate term. The newer late-secondary argument averages special positions before averaging their primary; it does \textbf{not} assume that their total incidence weight is small. This gives the doubled upper and degree allowance \FitDisplay{2\cdot10^8 X^2Y_{\rm env}\zeta
       \le 2\cdot10^8 X^6\,10^{-1048.8}
       < 1.2\cdot10^{-789} < a/10^5.} There is no substitution of \(Y_{\rm env}\) for a measured raw success probability. The secondary separate-color capacity \(4\zeta YX^3<1\) holds with the actual \(Y\). For the small-set tests, \FitDisplay{\begin{gathered}
 20XY^2\zeta<.001,\quad
 12B_0XY^2<10^{-10}X\zeta p_-^2 N,\qquad
 \lceil Y/\zeta\rceil U^{-11.5}<10^{-210}\zeta,\\
 N/(4Y^4)>N^{.9},\qquad 10\log(\mathrm e/(10\zeta))<36000.
 \end{gathered}} These use \(\zeta\ge10^{-1116}\) in the lower comparisons. For S use \(Y_{*,S}=U/10^{54}\). Then \(X^5<Y_{*,S}^2\) and \(2\cdot10^{14}X^2Y_{*,S}^3\zeta<10^{-440}\). This is the same WS §5 count of at most three auxiliary tags. The scalar, actual losses, and \(2\zeta+8UX^3\eta+2\nu+2U^{.25-q}\) still fit \(\epsilon_S/1000\).

The backup comparisons have \(96U^2K/T<1,\ 4KU^2<10^4N,\ T/Y_*>N^{.57}\) for \(Y_*\le U\) and \FitDisplay{XU^2[\nu+2(\nu+2U^{.25-q})]<1/4,\quad
  2X(10^4+10^5)\nu<U^{.25-q}/10.} In the predictable reserve proof the missed-test conclusion can always be applied with its tolerance \(U^{-q}\) in place of a smaller \(\nu\). The two failure exponents \(10^3 U^{-q}N^2/(KU^2)\) and \(U^{.25-q}N/(2(K+2))\) then both exceed \(N^{.60}\). This does not replace the actual parent and additional-tag tests of that proof.

\subsubsection*{3. Actual raw and parity comparisons}

Use the new raw graph density \(p-2a\) and untouched quota slack \(u_i+a\). The estimates in PB §§3--4 become \FitDisplay{\begin{aligned}
 10U^{-11}+2\zeta+8YX^3\eta+2\nu+2U^{.25-q}
     &<10^{-805}<a/100,\\
 100\big(U^{-4.20}+10XU^{-6}+2\nu+2U^{.25-q}\big)
     &<10^{-938}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .
 \end{aligned}} The first line uses the actual indicator of a secondary raw neighborhood, not the structural envelope. The weighted, signed and structural terms above fit \(a/1000\); therefore \(\Delta(H_A)\le(p+a/100)N\) and \(\Delta(H_A\triangle Q)<4aN\), just as in PB. Here \(4a<\Gamma p_-^4/10^8\), so the same absolute comparisons for both reference orientations apply. Same-index contradictory columns still give zero exactly. In applying Paired-path-4900 replace \(10^{-790}\) by \(a=10^{-783}\); the remaining \(a\)-comparisons are \FitDisplay{a<\min\{\Gamma\delta_-^2/(9\cdot10^5),\ \delta_-^2p_-/10^5,\
 \Gamma p_-\lambda_-/10^5,\ 200/U\},\quad
 12a/\delta_-<\Gamma/10^5.} These preserve the absolute raw tests and the trim and marked-error margins; using a larger trimming surplus only improves the supply exponents.

For (DE) the same provisional/actual chord argument gives \(P_0,P_1<U^{x+.22}v\), \(H\le U^{-6}N\), \(E\le V\). We have \(P_0E/N\le U^{2x+5.47}N^{-.99795}<U^{-2.46}\), \(p_-\delta_->U^{-1}\), and \((.5-.00065)(x+19)>x+.22+1+3/224\). Thus the witness deletion and both exponential tests still hold. For \(c=10^{-1350}\), \(m_0\ge p_-\delta_-/2\), \FitDisplay{P_1<cN/v,\quad
 \frac{P_1+2}{\delta_-Nm_0^2}<8U^{x+3.22}N^{-.99935}<U^{-2}/10^4,\quad
 10^4(R_q+2)/\delta_-<N^{.6}.} The last inequality covers the doubled row and column counts, before the separate uniform-order deviation. At the finite height use the Paired-path-4900 separation of deterministic \(O(N^{.7})\) errors (charged to \(\Gamma b_{\rm loc}N\)) and the raw supply (where \(N^{.7}\ll aN\)). Equivalently the smaller deterministic quota errors \(10^6N^{.6}\) already fit \(a\Gamma b_{\rm loc}N/(10^{12}9^4)>10^{-2070}N\) at \(b_{\rm loc}=10^{-835}\). The squared exponent at that smaller deviation divided by \(100N\) exceeds \(10^{2350}\) at the minimum and increases. The ordered trim, opposite-anchor signs, actual \(R\) count, D--F comparisons and corrected fourth-role proof otherwise keep the same local stock. Finally \(N\ge10^{6496}>10^{6240}\) and \(N-1>10^{4900}\). This verifies only the bulk-to-entry and terminal size substitution, conditional on the stated inputs. \(\square\)
\subsection{The Parity Argument Does Not Require}\label{src:Parity-scale}
\noindent\emph{Archival source: }\nolinkurl{proof/Parity-scale.md}\par\smallskip\noindent\emph{The parity argument does not require \(\beta^4\delta_-/10^9\)}\par\smallskip
Use the direct restricted A--B route of Path-AB, Restricted-AB and Delayed-masks, with all the actual input tests they retain and the separate geometric and endpoint conditions of \hyperref[src:Direct-path-size]{Direct-path-size}. Let \(a\) be the raw protected-slot slack, \(p_-=7\lambda_-^2\), \(\beta=p_-\delta_-/100\), \(\epsilon=\beta/100\), and let \(\Gamma\) be the tolerance of the actual retained A tests. This note changes only the numerical condition on \(a\) used \textbf{for parity}. It does not prove the required common-neighbor tests for the now enlarged \(a\).

One may replace the final \(\beta^4\delta_-/10^9\) entry in (TA) by \FitDisplay{a\le \delta_-^2p_-/10^5.\quad\text{(PS)}} Keep \(c\le \Gamma b_* /[10^8(D+1)]\) and \(\Gamma\le\beta/10^4\), the geometric bounds on provisional and realized witness multiplicity, and all finite comparisons of Direct-path-size. The application below uses a relative A test 1 with tolerance \(\Gamma\), obtainable separately. For the smaller group in A test 4 use the direct (P3) bound in the newer stock ledgers, not the earlier \(a^3\) comparison.

\begin{itemize}
\tightlist
\item
  On the provisional immutable half there are at least \(\delta pN/8\) witnesses at a fixed target after the raw guest-slot test, by the original concentration. The larger \(a\) of (PS) still leaves physical trial intensity at least \(.49p\) before the geometric small omissions, since \(p\ge p_-\) and \(a\ll p\). The geometry discards at most \(\delta_-p_-N/1000\) incidences due to parent moves, erased immutable edges, and the diagonal. The original actual trimmed placement and row comparison lose at most \(20aN/\delta_-\) more incidences at any target: conditional on the earlier omissions the changed mask-row indicators are independent across guests, and each guest produced at most two such witnesses. Condition (PS) makes this cost at most \(.0002\delta pN\). Thus at least \(\delta pN/10\) feasible witnesses remain, without any independence assertion on the final masks.
\item
  Conditional on this realized remainder, the same orientation draws pay first-step Hall. For distinct parent labels in different guests, the one-leaf and two-leaf estimates use the retained A test 1 at relative \(\Gamma\), and the correction for \(u_i=\delta+O(1/N)\) fits its finite rounding budgets. With \(\Gamma\le\beta/10^4\) their means are within \(\epsilon/4\) of the same targets. The conditional saturation and multiplicity assumptions of Direct-path-size pay the exceptional codegrees and the weighted orientation success at every target. These estimates may not be inferred from (PS) alone.
\item
  In the residual paired placement the relevant physical spend at each host is at most \(4cN\), including its actual parent multiplicity. The greedy exclusions \(4+8cN+2/c\) still fit \(.9p^2\delta^2N\) by the finite size assumptions and \(c\le\Gamma b_* /[10^8(D+1)]\), \(b_*\le p_-^2\delta_-^2\). Thus this step does not need \(a/100\) to be a useful upper estimate for \(c\). The later \(8DcN+8D\) conversion in B.v also uses only the actual fixed \(c\).
\end{itemize}

For example with the t-family of Balanced-stock, \(a=10^{-16t-348}\) or \(a=10^{-19t-365}\) satisfy (PS) and leave ample margin for the \(O(aN)\) physical replacement in the retained J0/J2 marked-row test, whose smallest target is at least \(2p_-\lambda_-N\). The initially qualified column test keeps its \(O(a/\delta_-)\) relative deletion bound, much smaller than \(\Gamma\) in these same scales. The unmatched correction counts, orientation, and every integer parity and edge identity are unchanged. Nothing here treats a large error \(a\) as providing the full test-1 forecast, and nothing changes any nonbulk P threshold away from the stated separate geometric premises. \(\square\)
\subsection{The Height 12.3 Path Finish Uses the Same Local A-G Proof}\label{src:Path-123-handoff}
\noindent\emph{Archival source: }\nolinkurl{proof/Path-123-handoff.md}\par\smallskip\noindent\emph{The height-12.3 path finish uses the same local A–G proof}\par\smallskip
This is a \textbf{conditional} transfer for the thicker paired path stock. Work with \(U=10^{224}\), \(N=2n+1\), \(m=N-1\), \(U^{12.3}\le N\le10^{8100}\). Use the actual P row of \hyperref[src:Split-rates-123]{Split-rates}, the original exact rounded path and parity stock, and the entrance of \hyperref[src:Inhomogeneous-paired-entry]{Inhomogeneous-paired-entry} with \(a_A=10^{-441}\). This supplies an A--G finish provided the actual entrance and geometric tests below have been established. The order does not supply raw-mask, geometric, terminal-stock or marked endpoint hypotheses.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Retain the actual independent raw bounds on each \(Q,Q^+\), their row and column masks, actual qualified raw lower loss, holes and exceptional omissions, both marked A3 rows and both weighted one-sided comparisons, all larger-group A4 tests and the smaller \(J_1\) unrestricted future-mate tests. In particular a large \(a_A\) is a raw surplus and scalar slack, not the error bound \(10^{-474}N\) of either marked raw row. The active candidate's larger-group A4 errors may each be \(10^{-524}N\): this is smaller than the minimum operative bank \(\Gamma\sigma_{0,-}\lambda_-\delta_-^2N/100\ge4\cdot10^{-516}N\). Keep \(10^{-665}N\) on \(J_1\), the exact zeros, and the remaining true A and B tests.
\item
  Retain all six (DE) conditions of \hyperref[src:Direct-path-size]{Direct-path-size} with the actual parity witnesses and \(c=\xi_{\rm path}=10^{-1350}\). In particular the deterministic mask allowance is \(R_q+2R_q/\delta_-\le N^{.70}\) and the immutable-edge allowance is \(H+P_0E+P_0<\delta_-p_-N/1000\). The two Chernoff exponents, final parent cap and cross-guest Hall condition stay. These bounds must refer to the objects entering A--C, not to abstract parity tokens.
\item
  In \hyperref[src:Path-2708-AF]{Path-2708-AF} apply \(b_A=10^{-462}\) only to positive retained A forecasts; the C positive forecast floor stays \(b_C=10^{-665}\) and the separate C ranges stay. For nonidentical raw edge probabilities, independent raw concentration still uses the same fixed-coordinate ranges and the exact expectation; the independent bounds for genuine smaller marked tests remain separate. In the qualified-support row trim, hold the realized graph and raw masks fixed before drawing fresh uniform row orders. Its mean loss is proportional, at most \(20a_A/\delta_-\) on the actual qualified support, plus the original singleton/partial-index charges. This fraction is below \(4.1\cdot10^{-400}\ll\Gamma\). The choice \(10^{-1030}N\) in Path-2708-AF for finite independent/conditional deviations stays: it is much smaller than \(a_A N\), smaller than the bare retained A and C tolerances with their stated constants, and larger than \(10^6N^{.6}\). The deterministic delayed loss \(8100(N^{.7}+1)\) is charged separately to \(\Gamma b_A N/100\) and to the raw-supply margin. Neither is charged to a product of \(a_A\) with a sparse forecast. For the parity witnesses \(a_A\ll\delta_-^2p_-/10^5\); integer, Hall, parent, clipping and multiplicity conditions are exactly those of the true paired procedure. Thus a uniform lower raw law and a \(4a_A N\) relative worst-case physical loss are \textbf{not} additional inputs.
\item
  \(m\ge10^{2708}\) follows at this host order, and \(K<U^{2.669}<U^{4.131}\), \(\Pi<U^{2.22}<U^{2.59}\) supply the corresponding necessary bounds of Path-2708-AF. Exact B--C maps, D/E true vacancy products, slot/physical reservations, aggregate equality (23) and the thicker F tests then stay on that proof. The same independently proved \hyperref[src:Network-absorber-G]{Network-absorber-G} finishes on its true A--F outputs, including its separate paired fibre inputs. No new G stock, parity witness, or change of \(n_0\) is asserted by this local handoff. \(\square\)
\end{enumerate}
\subsection{Stages A--F with Degree-four Vacancy Tests}\label{src:Path-3808-AF}
\noindent\emph{Archival source: }\nolinkurl{proof/Path-3808-AF.md}\par\smallskip\noindent\emph{A–F at \(m\ge10^{3808}\) with degree-four vacancy tests}\par\smallskip
Keep the thicker paired stock of \hyperref[src:Path-4032]{Path-4032} and all its actual raw, marked, protection, relative and delayed geometry inputs, including (DE), with \(U=10^{224}\) and the same actual \(\delta,\lambda,\sigma_0,\sigma_1,\Gamma,h_D,h_E\). Require a true endpoint proposal bound \(\Pi\le U^{3.72}\) and \(K\le U^{4.131}\). This note is \textbf{conditional A--F only}, for \(m=N-1\ge10^{3808}\). It establishes neither the ordinary matching and geometry nor G; at the matching thicker stock G is separate.

\subsubsection*{1. Raw and paired-reference supports}

Retain \(b_{\rm loc}=10^{-790}\) in A and \(b_C=10^{-665}\) in C, with the separate conditional within-row trim deviation \(d_A^*=a_A\Gamma b_{\rm loc}N/(10^{12}9^4)\). For independent raw A tests use \(10^{-1450}N\), which is above \(10^6N^{.6}\) and separately below the required relative and raw-supply errors, and whose squared exponent after division by \(100N\) exceeds \(10^{906}\). Even for the old smaller \(a_A=3\cdot10^{-688}\) the conditional within-row trim exponent exceeds \(10^{132}\), since \(d_A^*/N>10^{-1837}\). The larger \(O(N^{.7}+\sqrt N+1)\) deterministic charges cost an error within the applicable actual forecast, not within the product defining \(d_A^*\); in A their normalized scale starts at \(N^{-.3}\le10^{-1142.4}\), leaving ample room against \(\Gamma b_{\rm loc}=10^{-1133}\).

In C at the floor use the actual cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil<10^{1668}\). Then \(R+1<\sqrt N,\ 4KR<10^{2594}\), and \FitDisplay{d_CN>N/10^{1024},\qquad
              d_C^2N/(128R)>10^{89},
              \qquad d_C=\Gamma b_C/(10^{12}9^4).} The paired-sign variance is \(RN\), and both significant ratios improve thereafter (or keep \(R<10^{1668}\) throughout the finite ordinary window \(N\le10^{8100}\)). Keep all original quantitative A/B/C forecasts, geometric and parity bounds and exact path requests, rather than estimating them from this exponent check.

\subsubsection*{2. Slightly larger independent repair reserves}

The same positive D/E forecasts in Path-4032 §2 exceed \(10^{-904}\) (D row) or \(10^{-900}\) (the other retained floors), so take \(\zeta_D=\zeta_E=10^{-910}\). The original (W-D) expression then costs \(3800.45091\ldots\) decades and fits. Keep \(h_D=10^{-329},h_E=10^{-297}\).

Take separate reserve probabilities \(\sigma_D=1/16\) and \(\sigma_E=4\cdot10^{-7}\). D uses \(k_D=5\), so \((1-\sigma_D)^{-2k_D}<1.907<2\); E has the same factor below two. The actual target vacancies in D exceed \(.9\). In E the guest vacancies exceed \(.8\) and \FitDisplay{d'_{ab}/d_{ab}\ \ge\ .1\,\sigma_0/\lambda\
               \ge5\cdot10^{-7}.} This is the same \(\sigma_0\)-stock ratio and the actual input-pressure inequality of Relative-pressure §4, not an assumption on an output density. Thus all conditional unreserved target vacancies are at least \(10^{-7}\), far above the \(.999\cdot10^{-8}\) used in \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve}. Its per-bit input load, unreserved normalization and pair estimates still apply by the above multiplier \(<2\). The expectation of a reserved resource's vacancy proxy is still exactly its original predicted vacancy after averaging the two reserve-bit values. All its concentration statements remain on genuinely independent bits.

The actual candidate menu of \hyperref[src:Actual-reserve-menu-4256]{Actual-reserve-menu-4256} §2 has reserve expectation at least \(\delta_-p_-^2\sigma^3m/16\) and simultaneous lower count at least \(\delta_-p_-^2\sigma^3m/32\). Its finite private path exclusions leave at least \(m/L\) choices for \FitDisplay{L=\frac{80}{\delta_-p_-^2\sigma^3}.} Consequently with \(\mu=10^{-80}h/L^2\) the identical true repair proof applies: both \(L\sqrt\mu\) and \(L^2\mu\) are unchanged. With each call's reserve value the reciprocal \(\mu\) logs are less than \(836.437\) (D) and \(835.600\) (E). The split departure, repeat-term, reserve, repair and local potential tails fit without small-coefficient division: \(e_0=10^{-60}h\ge10^{-389}\), \(\zeta'=e_0\zeta/100\ge10^{-1301}\), and even the still-active exponent \(\mu^2\zeta'm/10^{185}\) exceeds \(m/10^{3160}\).

\subsubsection*{3. The actual potential drift and rate}

The retained nonnegative tests of Fixed-path-reserve are products of \textbf{at most four vacancy indicators at distinct tokens}, after removing repeated-token terms and freezing coefficients; the missed-path tests are singleton vacancies. Thus one need not use the old high-degree universal test drift constant. For completeness, in an entered round of rate \(\ell\), write \(b_*\) for the active pair ceiling, and let \(f\) at a token be its initial vacancy mean while active, and its true vacancy indicator after removal, as in \hyperref[src:Whole-paths]{Whole-paths}. If the token is active, its initial usage is \(1-f\). Its total conditional removal probability is \(\ell(1+\ell)\), and the sum of its accept probabilities differs from \(\ell(1-f)\) by at most \(29\ell^2\): the active usage differs by at most \(\ell/8\) from the initial usage, and each marked incident candidate conflicts with other marks with probability at most \(14\ell(1+\ell/8)\). Consequently \(|\mathbb E(\Delta f)|\le30\ell^2\). An already removed token has zero change.

For two distinct active tokens their simultaneous removal probability is at most \(\ell b_*+9\ell^2\). Indeed pre-sample their independent extra coins with the conditional rates used only if the tokens are untouched. Each rate is at most \(2\ell\); the total incident mark probability is at most \(\ell(1+\ell/8)\). The sum of the absolute trigger probabilities at each token is at most \(3.001\ell\); in fact the usual normalization improves this to at most \(3\ell\), since the coin rate is at most \(\ell(1+\ell)/(1-\ell(1+\ell))<1.01\ell\) in this range. The shared triggering bit of two tokens can only be an ordinary mark, costing at most \(\ell b_*\). All pairs of distinct trigger bits are independent at entry, giving the displayed upper bound. No joint survival is assumed.

Expand the change of one test term. There are at most four linear terms, and at most eleven terms with at least two changes; each latter absolute expectation is bounded by the two-removal probability for a chosen pair, since values and changes have modulus at most one. Hence at scale \(t\) with at most \(260t\) terms the one-round drift is at most \(6\cdot10^4 t\ell(\ell+b_*)\). This proves the exact same test conclusion of Whole-paths with rate divisor \(10^{28}(A+1)\) in place of \(10^{53}(A+1)\): with \(b_*\le\ell\), cumulative drift is below \(\mu t/10\). The degree, variance, active-support and two exposure bounds are the old ones; only the test drift estimate is sharpened. In particular the actual matching is stopped by the same predictable conditions, not conditioned on eventual success.

Use the real-rank powers \(b_l=m^{-.696-.2365(l-2)}\). The actual one-label-deficit ratio of Path-4032 §2 still charges at most two input physical reciprocals and two separate slot reciprocals. Its multiplier bound remains valid even for the larger D reserve by \((1-\sigma_D)^{-2k_D}<2\) and its normalization factor, without inserting a padded token. Its numerical numerator \(16(3/\delta_-)^2(2/p_-)^2\,2^6\,14^2\) has decimal log \(255.36249\ldots<256\), against the available \(.0675\log_{10}m\ge257.04\). At larger deficits the spare power is \(.527d_{\rm lab}-.696\ge .179d_{\rm lab}\), beating \(10^{550d_{\rm lab}}\); the initial pair estimate is unchanged.

Put \(\ell=\mu/[10^{28}(A+1)]\), with \(A=1+\log(10^{10}(2\cdot260^{15}+1)/\mu)\). Then \(A+1<2036\), \(1/(\ell/32)<10^{869.26}\), and the active inflation \(s_{\rm PN}^{-J}<10^{883.84}\). For the latter use the sharp \(-\log s_{\rm PN}\le\ell(1+2\ell)\) and \(J\ell\le A+\ell\), giving \(s_{\rm PN}^{-J}\le e^{A+1}\). The actual entered pair cap is \(b_*=10^{883.84}m^{-.696}\ll\ell\). For the unit credit use conditional variance \(32\cdot260^2\cdot14^2(A+1)b_*\) and jump \(2\cdot260\cdot14 b_*\). For the live hierarchy, the variance is at most \(16\cdot14^2(A+1)10^{883.84}m^{-.2365}\) and the jump at most \(28\cdot10^{883.84}m^{-.2365}\). Thus the Bernstein exponents exceed \FitDisplay{m^{.696}/10^{2636},
                   \qquad m^{.2365}/10^{892.8},} at the respective old tolerances \(\ell/32,1/4\). Their logs exceed 14 and 7.79 at the floor and beat the same polynomial and prefix unions. The unit and live drifts, local vacancy proofs and exact repairs preserve their original outputs.

\subsubsection*{4. E side rounding and F}

Use \(e_{\rm side}=10^{-750}\) only in the independent E side experiment of Relative-pressure §4. Since \(.4\log_{10}m\ge1523.2>1500+\log_{10}8\), the squared tolerance and \(e_{\rm side}^4m\) pay the old comparisons. The actual relative conversions and the flip cap remain valid: \(d_D A/4\ge\tau_E^2m/12\) and \(\lambda(\delta+6\lambda)f\ge .9\tau_E^3m\) as in RP, so replacing \(e\) by \(e_{\rm side}\) in those comparisons still costs less than \(\gamma_D/1000\) relatively. The flip tolerance \(25e_{\rm side}m\) fits each ensuing relative or aggregate calculation and the deleted/changed guest quota bound \(q/50\); e.g.~even \(1000e_{\rm side}/
\lambda_-^2\) is far below \(\gamma_D\). The separate \(100\lambda_-^{-2}N^{-.4}<10^{-1350}\), \(30m^{-.4}<\gamma_D\tau_E\) and \(k/(\tau^3m)\le h\) continue to hold (here \(\tau\ge1.6\cdot10^{-91}\) for the two calls). Keep the exact aggregate (23), all real quotas and both side counts; no rounding condition is traded against an actual request or edge.

Thicker F, including both distinct filtrations and all real \(J_1\) anchor/free tests on future mates, has its same constants. Its bounds and the stricter squared live estimate are already below \(10^{2692}\) by Thicker-path-4500, independently of these D/E changes. Thus A--F fit the stated local host order under their actual inputs. \(\square\)
\subsection{A Conditional Local Path Floor}\label{src:Path-4032}
\noindent\emph{Archival source: }\nolinkurl{proof/Path-4032.md}\par\smallskip\noindent\emph{A conditional local path floor at \(10^{4032}\)}\par\smallskip
Use the thicker paired stock of \hyperref[src:Actual-reserve-menu-4256]{Actual-reserve-menu-4256}, with every genuine ordinary, parity, raw, marked, exposure, geometry (DE) and actual request hypothesis retained. Here require \(U=10^{224}\), the true proposal constant \(\Pi\le U^{4.22}\), and \(K\le U^{4.131}\). The only conclusion is that the exact path completion works once \(m=N-1\ge10^{4032}\). This does not supply the assumed ordinary matching or a new common cutoff.

\subsubsection*{1. A and C with the real proposal bound}

Keep the distinct actual floors \(b_{\rm loc}=10^{-790}\) in A and \(b_C=10^{-665}\) in C. On each permitted A comparison the independent deviations can be taken to be \(10^{-1570}N\). This is smaller than \(\Gamma b_{\rm loc}N/(10^{12}9^4)\), and separately much smaller than \(a_AN\) for the raw supply. It exceeds \(10^6N^{.6}\), and its square divided by \(100N\) is greater than \(10^{890}\) at the floor. The independent raw A estimates need the relative forecast accuracy and the raw-mask surplus \textbf{separately}; see the separate uses in \hyperref[src:Paired-path-4900]{Paired-path-4900} §1 and \hyperref[src:Direct-path-size]{Direct-path-size} §2. For the conditional uniform within-row thinning in \hyperref[src:Relative-paired-entry]{Relative-paired-entry} §2, retain its smaller independent-order deviation \FitDisplay{d_A^*=\frac{a_A\Gamma b_{\rm loc}N}{10^{12}9^4}.} Even the smaller inherited absolute-entrance value \(a_A=3\cdot10^{-688}\) gives \(d_A^*/N>10^{-1837}\), hence the conditional squared tail exponent \((d_A^*)^2/(100N)>10^{356}\). This test is conditional on the already qualified set, not the success of future trims. It does not tighten the deterministic edit budgets. As before the larger deterministic comparisons including \(O(N^{.7}+\sqrt N+1)\) are charged against the appropriate relative floor, not to an independent residual deviation. For example \(N^{-.3}\le10^{-1209.6}\), below \(\Gamma b_{\rm loc}\) with over 76 decades spare.

At the minimum use \(R<10^{1892}\) in the true endpoint factorial cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\). Then \(R+1<\sqrt N\), \(4KR<10^{2818}\), and, for \(d_C=\Gamma b_C/(10^{12}9^4)>10^{-1024}\), \FitDisplay{d_C N>10^{3008},\qquad
               d_C^2N/(128R)>10^{89}.} These use the actual paired sign variance \(RN\), not \(R^2N\). Their polynomial/prefix margins and the ratio to \(\sqrt N\) improve above the floor as before. The real parity leaf Hall test, prior matched raw supports and all C greedy allocations have their original hypotheses.

\subsubsection*{2. D and E: use true separate free and physical factors}

Keep the actual reserve menu of Actual-reserve-menu-4256. In \hyperref[src:Paired-path-4900]{Paired-path-4900} §2 the thickened row now permits the support floor \(\zeta_D=\zeta_E=10^{-980}\). Indeed the old indexed support bounds, fewer than 840 and 900 decades respectively, remain true. In the positive D row terms use the same worst expression of eight free, four terminal, two anchor fractions and one guest group, and at most eight occupied fractions. The reciprocal cost is at most \FitDisplay{8\log_{10}(2/\delta_-)+4\log_{10}(2/\lambda_-)
  +2\log_{10}(8/\sigma_{1,-})+\log_{10}(2/\sigma_{1,-})
  +8\log_{10}(1/.9) <904 .} The corresponding single stars, other guest/marked supports and E terms have the same or larger positive bounds. Zero terms remain zero. Thus the \((\mathrm{W\!-\!D})\) scale \([10^{10}9^4/(\Gamma\zeta_D)]^3<10^{4011}\) fits. This is the only use of the larger forecast floor; no fractional pressure or relative vacancy guarantee changes.

For the deficit-one initial rank calculation, the actual two-prescribed-position bound has \textbf{separate} slot and physical factors. In either path law let \(w_{sa}\) denote the permitted free class size of a position and \(d_{ab}\) an \textbf{input} edge density. The original sequential count of completions evaluates the full law to \((1\pm o(1))\prod_v w_{s a(v)}\prod_e d_{a(e)b(e)}\); when the extra positions are fixed, the same count retains the factors for every still-variable position and every edge not fixed at both ends. At each step there are at most two fixed neighbour conditions, exactly those in the hypothesis (D2) proof, so this comparison follows by multiplying the one-site and two-neighbour estimates in its chosen order. After cancellation, the extra specified sites contribute their reciprocals of \(w_{sa}\), and only the wholly fixed edges their reciprocals of \(d_{ab}\). The unreserved law has case weights changed by at most \((1-\sigma)^{-14}/(1-h)<2\), with its genuine path normalizations unchanged. Thus one can use a factor four in the individual probability bound before counting orientations, status choices and the initial factor-four margin. This is the same counting as the refined (D2), but without bounding both denominators by the smaller physical convenience parameter \(\tau\).

Specifically \(w_{sa}\ge\delta_-m/3\) and \(d_{ab}\ge p_-/2\) by the actual menu proof. At deficit one with \(j=2\) there are at most two fixed physical edges and \(l\le3\). Even taking all the same bounded statuses, the numerator is at most \FitDisplay{16 (3/\delta_-)^2(2/p_-)^2\,2^6\,14^2
                         < 10^{260} .} The one-interior case pays at most one of each factor, hence no larger bound. No conditional independence between realized path vertices is used in this ratio.

Use real-rank ceilings \(b_l=m^{-.696-.235(l-2)}\). The deficit-one spare power is \(m^{.069}\ge10^{278.208}>10^{260}\). For deficit \(d_{\rm lab}\ge2\) the spare power satisfies \(.530d_{\rm lab}-.696\ge .182d_{\rm lab}\), still more than the original \(10^{550d_{\rm lab}}\) bound. The initial pair estimate \(4Q/m\) fits \(m^{.304}\) with \(Q<10^{938}\). Keep the same actual rate and \(\mu\) from the reserve menu. Its reciprocal \(\ell/32\) log is \(<931.24\), active pair inflation log is \(<920.90\), and \(A+1<2121\). The true unit variance \(\le32\cdot260^2\cdot14^2
(A+1)\bar b\) and jump \(2\cdot260\cdot14\bar b\) give unit exponent \(>m^{.696}/10^{2797}\) by the same Bernstein calculation. Its log at the floor exceeds 9.27. The live one-order exponent is \(>m^{.235}/10^{934}\), log at least 13.52. The pair drift is negligible against \(\ell/64\); the unchanged positive supports and two-stage conditional centered tests and repairs are still covered by \(m/10^{3850}\). This pays the same polynomial and entered-prefix unions without using a future success event.

E's independent side-bit tolerance \(10^{-800}\) still has \(.4\log_{10}m\ge1612.8>1600+\log_{10}8\). Its finite exact flip, aggregate (23) and (RP) checks hold, including \(100\lambda_-^{-2}N^{-.4}<10^{-1350}\). Thicker F, its genuine \(J_1\) tests on future mates and its two distinct filtrations are unchanged.

\subsubsection*{3. G: land at the actual bottom size}

Retain the paired G stock \(s^2=1.6\cdot10^{-90}\), \(\rho=10^{-18}s^2,\ \alpha=10^{-4}\), and \(M=\lceil s^{-27}\rceil\) of \hyperref[src:Paired-path-4900]{Paired-path-4900}. We use its same \(\gamma_F\), orientation, matching rates, relative inheritance, projection and paired fibres. Change only how the \emph{integer sizes} of the nested sets are chosen and the accounting for the initial absorber.

Write \(b=m/2\) and \(c=\log(b/M)\). At the floor \(c>6400\). The interval \FitDisplay{[\,c/\log(1/(.6\alpha)),\ c/\log(1/(.9\alpha))\,]} has length greater than one. Choose an integer \(L\) in it and let \(r=\exp(-c/L)\). For \(0\le j<L\) take \(n_j=\lfloor b r^j\rfloor\), and take \(n_L=M\) exactly. Then \(.6\alpha\le r\le.9\alpha\) and after rounding every successive ratio lies in \([\alpha/2,\alpha]\). Use the same nested uniformly sampled sets of each size in each of the three roles. The first sets may still be sampled physically disjoint, with the complement of their union a uniform subset of its now prescribed size.

Here the level proof of \hyperref[src:Smooth-G]{Smooth-G} and \hyperref[src:Relative-G]{Relative-G} uses only this ratio interval, not equality \(n_{j+1}=\lfloor\alpha n_j\rfloor\). In the hypergeometric calculation the expectation uses the actual prescribed size. The \(\alpha\) upper ratio gives the old backward geometric sum of errors. The lower ratio gives \(n/u\le2/\alpha\), the same support floors for the next-next samples, and the same list-count embedding into the preceding level's union. The veto in the inner-vertex matchings uses the upper ratio for the next-next class and the lower ratio for crossing degrees. The projection sums use the exact \(w=n-u\) and geometric level sums, and the same tracking stop at \(s^5b\). Thus the concentration and every later step of the nesting proof still use exactly their old inequalities. In particular the \(u^{3/5}\) deviation gives relative error \(4M^{-2/5}s^{-8}\le4s^{2.8}<10^{-34}s^2\), including the tested complements and retained guest masks.

Place the identical \hyperref[src:Cubic-absorber]{Cubic-absorber} in the tested complement of the first union, with \(v=M\) final vertices per role. Count at most \(6v^2\) hub paths of length at most four, and \(3v^2+3v^3\) ring cycles with at most 36 auxiliary edges each. Thus both the number of edges and labels needed, and hence \(\Delta(A)\), are bounded by \FitDisplay{108v^3+132v^2<110v^3<111s^{-81}.} No ring input edge is counted as a new independently reserved edge. The fresh-choice lower \(p^4b/3\) is much larger than this label use. The absorber is balanced and has \textbf{no} edge internal to the first inner set, as in the unchanged two-mode construction.

At the initial level the only role-test loss is from removing this fixed \(A\). Each order-four count changes by at most \(4\Delta(A)\) against a reference size at least \(p^4\alpha^2 b/4\). Consequently its extra relative error is at most \FitDisplay{\frac{111s^{-89}}{\alpha^2 b}<1.9\cdot10^{-26}.} Indeed \(\log_{10}(1/s)=44.89794\ldots\) and \(b\ge10^{4032}/2\). This meets \textbf{the actual first-level tolerance} \(\beta=10^{-24}\) of Relative-G §1 when added to the original sampling/orientation error. We do not need the older sufficient budget \(s^{11}n_1\). The strictly finer \(\epsilon_0=10^{-33}s^2\) is still available where it was required: on sets internal to the first untouched inner set. Thus no loss proportional to the weaker first-level bound is carried into later levels. Even the old auxiliary degree budget \(10p\rho b/\alpha\) contains \(111s^{-81}\), and the projection tail \(2s^5 b+\Delta(A)<10^{-8}Pb\) holds with \(P\ge2s^4\). These cover the other uses of the fixed absorber allowance.

Finally the score orientation at deviation \(s^{40}b\), intermediate cap \(s^{25}b\), has its original unused two-path margin and exponent \(2s^{80}b\), which at the new floor is above \(10^{439}\). All levelwise G matching and greedy/next-inner exponents depend on \(M\), unchanged. The true fourth-role cut and reuse estimates of \hyperref[src:Paired-fibres]{Paired-fibres} use the actual \(\pi d_6\) and \(d_6/d_4,d_6/d_5\) bounds; the finite term \(48/(\pi^4s^4m_{\rm ch})\) and the fibre tails have ample room at the new host order. Thus every physical triangle and its real fourth role are assigned as before, and the exact remaining paths are all paid. \(\square\)
\subsection{Two Deviation Scales for the Same Pin Exposure}\label{src:Pin-deviations}
\noindent\emph{Archival source: }\nolinkurl{proof/Pin-deviations.md}\par\smallskip\noindent\emph{Two deviation scales for the same pin exposure}\par\smallskip
Continue \hyperref[src:Token-roles]{Token-roles} (TR) at \FitDisplay{U\ge10^{218},\quad 100\log U<h\le X\le U^{.188},
 \quad x=13,\ z=.95,\ N\ge U^{36},\quad v=\log N .} Retain its other hypotheses including the separate parity-specific estimate; all final pressure, assignment, matching and terminal bounds are separate. In particular require \(1/a_A\le U^4,\ 1/c\le U^9,\ p_-\delta_->U^{-1},\ Y\le U\) in P. We use the \hyperref[src:Role-local]{Role-local} (RLc) rule \textbf{without} changing any color, entrance test, eligibility, pointwise role support or token. The same experiment can be measured at different accuracies. In one- and two-site estimates we will use that the extra \(K\) exclusions in \hyperref[src:Tree-messages]{Tree-messages} are with respect to \textbf{host labels}, not guest names.

\subsubsection*{1. Small sets and relations}

One has \(v\le N^{.00055}\) already at \(10^{7848}\). Take the definitions of TR §1 with .0012 in place of .0011 in \(V_b,V,R_h\), so \FitDisplay{q_0=3U^{13}v,\quad B_0\le U^{18.018}v,\quad D\le U^{18.019}v,
 \qquad (V_b,V,R_h)=(U^{13.25},U^{18.25},U^{16.3})N^{.0012}.} Indeed \(7000<U^{.018}\) and \(10100<U^{.019}\). The \(v^2\) costs fit, with \(B_0\le D,\ q_0<eD,\ D(q_0+2)<N,\ B_0<N/(10K),\ e^2T>4K^2\). In the maximizing-prefix argument use \(q_0+2U^{.2}q_0^2<U^{-9.74}N\) rather than \(U^{-10.74}N\). This still fits the two sorted comparisons there. At a nonhub placement \FitDisplay{5V+q_0V_b<U^{-9.68}N,} since \(26.25+.00175\cdot36+\log_U3<26.316\). Thus TR's changed-proposal estimates use compensator \(80U^{-9.68}N^2\) and threshold \(U^{-9.66}N^2\). Here \(U^{.02}>10^4\), and the independent smoothing exponent \(N/U^{35}>N^{.02}\) still suffices. The same final product cost is \FitDisplay{10^4X^3U^2
 (U^{-9.66}+10^6Vv/N+W/N+U^{-15}+2U^{-14.1})<U^{-7}.} Only this final scalar term in TR §1 is relaxed; the actual proposal omissions fit the earlier \(U^{-8.25}\) estimate.

Use the \hyperref[src:Quadratic-pilot]{Quadratic-pilot} comparison, with \(1000U^{20}N^{-8}<U^{-267}\). The read and degree factor \(100(L+1)q(\ell+1)\) is at most \(U^{.64}N^{.00064}\), since \(16\cdot10^6(\log U)^3<U^{.071}\) and \(1.15(.00055)<.00064\); \(L+3\le U^{.03}N^{.0001}\). Keep the same adjacency and initial \(P^2\) cut, and set \FitDisplay{\begin{aligned}
 (\epsilon_p,\epsilon_0,\epsilon_1)&=(U^{-9.66},U^{-13.57},U^{-6.936}/D)N^{-.0002},\\
 A_p&=U^{10.31}N^{.00085},\quad A=U^{14.23}N^{.00085},
               \quad W=U^{7.59}D N^{.001}.
 \end{aligned}} Each cap exceeds three times the read factor divided by the corresponding threshold. As in TR the added relations are nested; \(A\) fits \(R_h\), which includes the initial host-host degree and equality. We have \FitDisplay{A_pD/N<U^{-7.620},\qquad
  W/N<U^{-10.334},\qquad V^2/N\le U^{.587}.} For instance the first two powers are bounded by \(10.31+18.019+.0014\cdot36-36=-7.6206\) and \(7.59+18.019+.00155\cdot36-36=-10.3352\). No smallness of \(V^2/N\) is used.

\subsubsection*{2. Counts versus tagged products}

Keep the signed and absolute lists, predictors, deterministic denominators and stopped auxiliary lists of TR. Use the following per-exposure tolerances, each multiplied by \(N^{-.0002}\). The ranges in this paragraph are before normalization by \(N\).

\begin{itemize}
\tightlist
\item
  Use \(U^{-7.64}\) for the \textbf{unmodified} counts. In a single-hub sum these are the winner predictions divided by \((1+\eta')w_j\) (use \(1+\eta\) in S). There is no extra transition, slot or direct multiplier. At a fixed incoming target the structural majorant is at most \(100s_j\) per hub, without the extra primary and slot factors. This is the same unmodified array as in \hyperref[src:Host-balls]{Host-balls} §2 and \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE) §1. Hence raw means cost at most \(U^{.1}\): use \(5w_j/N\) at one hub and \(\sum_{j\in i}s_j\le N\) at one guest. At all later steps the group numerator is at most \(U^{.1}D\), since \(N/w_j\le D\) and at any one slot the sum of its pin predictions is at most one. Include also the terminal parent-mask lists in this class. There the coefficient modulus is at most one, the number of possible parents cancels \(1/w_j\), and only unnormalized indicators of masks, physical colors or protections are present. Their raw bound follows as above (or sum the protected means over the single tested guest's slot); the later bound \(U^2\) in \hyperref[src:Tiered-projection]{Tiered-projection} §3 fits \(U^{.1}D\). For this class, even keeping the old auxiliary stop \(2U^{.6}\), the sum of expected absolute values at entry is at most \(2U^{.6}\), because no multiplier which was removed costs more than one. Thus \(U^{.72}D/N\) suffices for the variance sum.
\item
  Use \(U^{-6.9}\) for \textbf{tagged} pin tests, including all absolute comparisons for which an extra coefficient or normalized tag has been retained. Use TR's original raw bound \(U^{1.2}\), later bound \(U^{1.1}D\), stop \(2U^{.6}\), expected absolute sum \(2U^{1.6}\) and variance sum \(U^{2.72}D/N\). In particular any list with a conditional density or a direct tag can use this second bound. Auxiliary stripped majorants used only for stopping can use the same tolerance as the list they control.
\end{itemize}

At raw exposure the read-Hoeffding exponent in either case is at least \(N^{.999}/(U^{16.4}V)>N^{.01}\), using \(10^6V\) reads and the two powers \(2(7.64+.1),2(6.9+1.2)\). At later exposures the read-Bernstein exponent is at least \(N^{.998}/(U^{17.3}D)>N^{.01}\), since \FitDisplay{15.28+.72+.64=16.64,\qquad
      13.8+2.72+.64=17.16 .} The range-times-tolerance term in each case is smaller than its variance proxy. These estimates also apply through the crossing of each auxiliary stop and to the adjacent pilot and final tests. The auxiliary deviations sum to less than one, and all exponents exceed \(10^6v\). They concern the same simultaneous predictable exposure, not a choice of accuracy after observing a realized neighborhood. The nonpin exponents \(N^{.998}/U^{33}\) are still sufficient.

Accumulate the deviations to \(U^{-7.60},U^{-6.86}\). In WE take \(d_*=U^{-16}N^{-.001}\), final thresholds \(U^{-14}\); \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and the second chord exponent exceeds \(N^{.0009}\). Use TR's initial ideal omission bound \(10^7U^{4.2} V/N<U^{-13}\). The late erasure cost is at most \FitDisplay{10^5(U^{-14}+A_pD/N)<U^{-7.596}} times \(1,U,U^{.574}\) on unmodified, direct and other mixed terms respectively. Terminal pin products have the unnormalized indicator bound. The nonzero mixed drift uses the sharper \(100X^3\le U^{.5732}\), so \(800(L+1)U^{.5732}D\epsilon_1<U^{-6.320}\) (including \(N^{-.0001}\le U^{-.0036}\)). Unmodified counts and restored direct terms have no such drift, and terminal parent terms use \(Q_0\). Including the \hyperref[src:Three-accuracies]{Three-accuracies} denominator comparison \(10^3X^2\rho_0\) gives \FitDisplay{\rho_0=U^{-7.55},\qquad \rho_D=U^{-6.53},\qquad \rho_E=U^{-6.30}.} In particular the separate surplus estimate needs only \(\rho_0\), and the \hyperref[src:First-position]{First-position} correction for actual direct prohibitions is unchanged. The restored scalar term before common replication is at most \(2X^4(\rho_D+U\omega_{\rm g})+2X^3\rho_E<U^{-5.73}\).

\subsubsection*{3. Direct tests and the message neighborhood}

At a variable step in \hyperref[src:Tree-messages]{Tree-messages} there is one guest name; the additional earlier or prescribed labels, adjacent endpoint names and tested labels are \textbf{hosts}. Hence the \(K\) arbitrary earlier-label exclusions use the host-host bound \(R_h\), not \(V\). The guest slot and a constant allowance for the other names can use \(20V\). This is a deterministic bound on every eligible history. In particular with \(R=U^{.564}\) at a regular step or \(R=U^{1.94}\) at a specified-child or secondary exception, the omission allowance \FitDisplay{100R[(K+1)R_h+20V]/N} is below \(U^{-14.05}\) or \(U^{-12.68}\), respectively. The raw bias, conditional drift and exposure tolerances of TR thus keep the regular and exceptional errors \(U^{-12.75},U^{-11.2}\). At the one special first step of a pin role add \(100U^{1.94}W/N<U^{-8.38}\). Its drift is bounded by \(800(L+1)U^{1.94}\epsilon_p<U^{-7.67}\); consequently the local allowance \(U^{-7.65}\) suffices. This is once, not per vertex, and \FitDisplay{KU^{-12.75}+3U^{-11.2}+U^{-7.65}<KU^{-12.65}.} The all-order point bound uses no more exceptions. For the extended S first line of (I) and auxiliary (3) in FP, all factors are unnormalized indicators or predictions of these, and the deterministic coefficient has modulus at most one. Their weaker separation costs at most \(800(L+1)\epsilon_p<U^{-9.6}\) in drift. No terminal pin predictor is needed in these two tests; the tests with a pin predictor retain the \(Q_0\) drift or raw protection rule of FP.

Uniform backup pays \(100U^4(K+20)V/N<U^{-8}\). Other nonpins pay \(10^5 U^{3.61}V/N<U^{-14}\), or \(100UV/N\) for pure direct means. The \(U^2\)-range drift is still below \(U^{-11.527}\) including the \(N^{-.0001}\) term. These keep all the grouped and direct-mean inputs, the backup tolerance and all signed and absolute versions.

\subsubsection*{4. Remaining comparisons}

Use TR §3 for the signed and integrated bounds. This time \FitDisplay{\begin{gathered}
 10^4(2X^3) W/N<U^{-9.74},\qquad
 C_*=10^3UV/a_A+10W<U^{-10.30}N,\\
 10^7(U^6 C_{\rm base}+10U^4W)/N<U^{-6.29}
 \end{gathered}} with the S convention of TR for \(a_A\). The restricted omission test in RLc still works because \(23.4+2+6(.188)+5+6/218<.9\cdot36\). Use \(U^{-9.70}\) for the summed signed charge including its centered error. Pay this and \(U^{-7}\) from §1 once at that scale, inside the common replication bracket. Keep \(4U^{-6.25}\) in (R) and allow \(10XU^{-10.30}\) for preliminary marked loss.

Here \(K/T,B_0/N<U^{-17}\), and \(8\zeta U^{.95}K^2/T<U^{-16.9}\) through the link stop as in TR. Thus the per-step fraction is below \(U^{-15}\), and the separate fixed-ball compensator is below \(U^{-14.5}\). Use \(3T|F|<U^{-12}N,\ 3(T/N)V(V+R_h)/N<U^{-12}\). The grouped and late-secondary exponents exceed \(N^{.35}\). We have \(400Vv<cN,\ 4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100\), and the same final Hall bound as TR. The physical intensity comparison uses \(V\), not \(V^2\), as in HB §4. A parity-specific replacement for the square bound is required as in \hyperref[src:Spokes-36]{Spokes-36}. No general smallness of \(V^2/N\) follows. This proves the conditional exposure estimates. \(\square\)
\subsection{Entrance Estimates for Separated Attachments}\label{src:Pin-entrances}
\noindent\emph{Archival source: }\nolinkurl{proof/Pin-entrances.md}\par\smallskip\noindent\emph{Entrance messages with no adjacent pair of attachments}\par\smallskip
This is the exposure and geometry part of \hyperref[src:Pin-deviations]{Pin-deviations} (PD), at \FitDisplay{U\ge10^{218},\quad 100\log U<h\le X\le U^{.188},\qquad
 x=13,\quad z=.95,\quad N\ge U^{35},\qquad v=\log N .} Keep the genuine inputs and application-specific assumptions of PD; in particular require \(1/a_A\le U^4,\ 1/c\le U^{9.5},\ p_-\delta_->U^{-1},\ Y\le U\) in P and the same formal-density upper bound \(X\) as in \hyperref[src:Spokes-36]{Spokes-36}. The ordinary matcher, pressure transfer, calibration, parity-specific estimates and terminal orders are separate requirements. In this lemma the only change to a guest is the \hyperref[src:Short-bridges]{Short-bridges} promotion performed \textbf{before} selecting crops. Its size hypothesis \(N\ge100(q_0+1)K^2\) holds by the first display and \(q_0=3U^{13}v\).

\subsubsection*{1. Size and replacement scales}

Use \(v\le N^{.00056}\) (already at \(10^{7630}\)) and PD's same \(K,T,q_0,B_0,D,V_b,V,R_h\), including the power .0012. The two old stages still absorb \(v^2\), with \(B_0\le D,\ q_0<eD,\ D(q_0+2)<N,\ B_0<N/(10K),\ e^2T>4K^2\). The sorting exclusions and branch-first rejections satisfy \FitDisplay{q_0+2U^{.2}q_0^2<U^{-8.74}N,\qquad
 5V+q_0V_b<U^{-8.68}N .} The former is far smaller than \(\delta_S^2/100\) at \(\delta_S=10^{-41}\); the maximizing-prefix argument uses only this fraction besides \(16U^{-.2}\) at its coarse step. The latter follows from \(26.25+.00176\cdot35+\log_U3<26.315\). Use the PD changed-proposal argument with compensator \(80U^{-8.68}N^2\), threshold \(U^{-8.66}N^2\). The independent averaging at tolerance \(U^{-14}\) has exponent \(>N/U^{33}>N^{.05}\). This gives the following final scalar in (DS), before common replication but \textbf{after} the displayed exterior factors: \FitDisplay{10^4X^3 U^2(U^{-8.66}+10^6 Vv/N+W/N+U^{-14}+2U^{-14.1})<U^{-6}.} All earlier old-image losses still fit \(U^{-8.25}\) and the separate grouped tests still use \(\omega_g=U^{-11.5}\). This last signed comparison does not enter a pointwise role estimate.

\subsubsection*{2. Pin projection and entrance cost}

Keep the same pilot with error \(1000U^{20}N^{-8}<U^{-259}\). Use \FitDisplay{\begin{aligned}
 L+3&\le U^{.03}N^{.0001},\qquad
  100(L+1)q(\ell+1)\le U^{.64}N^{.00065},\\
 (\epsilon_p,\epsilon_0,\epsilon_1)&=(U^{-8.66},U^{-13.57},U^{-6.936}/D)N^{-.0002},\\
 (A_p,A,W)&=(U^{9.31}N^{.0009},U^{14.23}N^{.0009},U^{7.59}D N^{.001}).
 \end{aligned}} The read exponents use \(1.15(.00056)<.00065\). As before the degree additions fit since three times this read factor divided by the corresponding threshold suffices. In particular \FitDisplay{A_pD/N<U^{-7.619},\qquad W/N<U^{-9.336},\qquad
          V^2/N\le U^{1.584}.} Use the two classes in PD §2 with per-exposure tolerances \(U^{-7.64}N^{-.0002}\) and \(U^{-6.66}N^{-.0002}\). The raw pin exponent \(N^{.999}/(U^{16.4}V)>N^{.004}\) still applies. For later exposures the same variance proxies give exponent \FitDisplay{>N^{.998}/(U^{16.78}D)>N^{.002},} since \(15.28+.72+.64=16.64,\ 13.32+2.72+.64=16.68\) and \(35(.998-.00056-.002)>16.78+18.019\). These powers and the same nonpin exponent \(N^{.998}/U^{33}\) dominate \(10^6v\) at the minimum and above. The pin deviations sum to less than \(U^{-7.60},U^{-6.62}\) respectively.

In \hyperref[src:Weighted-erasure]{Weighted-erasure} use \(d_*=U^{-15}N^{-.001}\) and thresholds \(U^{-13}\). We still have \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\) and the second chord exponent is \(>N^{.0009}\). Here \(10^7U^{4.2}V/N<U^{-12}\) for the initial omissions and \(10^5(U^{-13}+A_pD/N)<U^{-7.595}\) before PD's actual late modifiers. Terminal groups use the same bounded indicators. With the nonzero mixed drift still below \(U^{-6.320}\), and unchanged denominator substitution, this gives \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-7.55},U^{-6.53},U^{-6.30}).} The restored direct capture, repeated pin averaging and summed scalar bound \(U^{-5.73}\) are those of PD.

The special first-step range is now at most \(X^5\le U^{.94}\) by Short-bridges §3, not \(UX^5\). Consequently the added entrance drift \(800(L+1)U^{.94}\epsilon_p<U^{-7.67}\) and the added role omission \(100U^{.94}W/N<U^{-8.38}\) fit the \textbf{same} once-only \(U^{-7.65}\) exception. At the other message steps \(100R[(K+1)R_h+20V]/N\) costs less than \(U^{-13.05}\) for regular \(R=U^{.564}\) and \(U^{-11.68}\) for exceptional \(R=U^{1.94}\). Thus all PD §3 message precisions, including the \(K\)-accumulated comparison and the all-order upper bound, persist. The tests (I) first line and (3) in S have drift \(<U^{-8.6}\), enough for their unnormalized coefficients. They must still be listed outside the weaker \(Q_p\), not just outside \(Q_0\). Regular terminal pin tests and primary probabilities are unchanged.

For uniform backup use \(100U^4(K+20)V/N<U^{-7}\); on other nonpins \(10^5U^{3.61}V/N<U^{-13}\), with \(100UV/N\) for the pure direct omissions. The grouped drift \(<U^{-11.527}\) and the pure-direct, regular and exceptional drifts are unchanged. In particular no direct tag at an inserted anchor is presumed to have appeared as a nonraw ordinary factor; the actual predecessor tests use the direct color there.

\subsubsection*{3. Integrated charges}

In \hyperref[src:Host-balls]{Host-balls} §4, the initial missing intensity bound \(\sum_z l_{yz}\le100UV\) may be taken as \(100XV\). Indeed the only density multiplier used there is the original formal pin density with absolute value at most \(X\). Each eligible source hub has \(10V\) forbidden targets at most, their unscaled \(w_j/N\)'s sum to at most one at the source; incoming omissions use \(10V\) forbidden guests each with total unscaled mass at most one. Public physical bans are already separate. Thus discard at most \(200XV/a_A\) partners in the \textbf{comparison}. The remaining requirement \(1/N+100U^4V/N<a_A/2\) holds. No indicator, winner or mask is changed by this intensity estimate.

Use \hyperref[src:Token-roles]{Token-roles} §3, with \FitDisplay{\begin{aligned}
 C_{\rm base}&=10^3 XV/a_A,\qquad
 C_*=C_{\rm base}+10W<U^{-9.30}N,\\
    10^7(U^6 C_{\rm base}+10 U^3 W)/N&<U^{-6.29}.
 \end{aligned}} Use the same S convention omitting \(1/a_A\). The change for \(W\) uses the very same full restored bound \(2UX^6<U^3\) there (primary alone costs \(X^3\)); the term with \(U^4\) in that note used an extra spare power. The integrated multiplicity allowance \(10^7\) and both row/column counts are unchanged. Thus keep \(4U^{-6.25}\) in (R) and allow \(10XU^{-9.3}\) on the separate preliminary marked term. Since \(10^4(2X^3)W/N<U^{-8.74}\), use \(U^{-8.70}\) on the signed single-site test including its centered errors. The separate restricted test still applies: \(23.4+2+6(.188)+5+6/218<.91\cdot35\), giving exponent \(>N^{.09}\). The two charges added once inside the common replication bracket are therefore \(U^{-6}+U^{-8.70}\).

Finally \(K/T,B_0/N<U^{-16}\). The first-crossing partner bound \(8\zeta U^{.95}K^2/T<U^{-15.98}\) gives the same \(U^{-15}\) per-step geometry and a separate fixed-ball compensator below \(U^{-13.5}\). One may omit this particular saturation test altogether if the matching lemma does not require it: the proof uses it only to upper bound a further forbidden set, and all link and hitting counts must still be tested. The older geometry comparisons use \(3T|F|<U^{-12}N,\ 3(T/N)V(V+R_h)/N<U^{-11}\). The unrestricted grouped and LS exponents are above \(N^{.33}\) by \(14+2+12(.188)+5+6/218<.67\cdot35\). The PD last Hall comparisons follow at this height too. As at the preceding height a separate parity-specific argument is necessary. This proves only the stated exposure and geometric comparison. \(\square\)
\subsection{Pin Projections After Late-attachment Averaging}\label{src:Pin-projections}
\noindent\emph{Archival source: }\nolinkurl{proof/Pin-projections.md}\par\smallskip\noindent\emph{Pin projections after late-attachment averaging}\par\smallskip
This is a replacement for the geometric and public part of \hyperref[src:Sliding-hubs]{Sliding-hubs} (SH), including its old-role convention. Take \FitDisplay{U\ge10^{235},\quad 100\log U<h\le X\le U^{.188},
 \qquad 13\le x\le16,\quad r=x+28,\quad
 N\ge U^r,\quad v=\log N,\quad T=U^{-x}N/v.} Use \(K=\lceil100U^5\rceil,\eta=U^{-5}, e=\eta/1000\), and link cap \(\lfloor T/(U^zK^2)\rfloor,\ 1\le z\le2.8\). In P require \(p_-\delta_->U^{-1},\ 1/c\le U^{22},\ 1/a_A\le U^7,\ Y\le U\). Keep \hyperref[src:Quadratic-pilot]{Quadratic-pilot} (QP), its raw-subcolor hypotheses, the two-tier masks of \hyperref[src:Raw-spoke-geometry]{Raw-spoke-geometry} (RG), \hyperref[src:Original-hubs]{Original-hubs} (OH), and actual late-secondary, old-primary and marginal conventions of \hyperref[src:Late-secondary]{Late-secondary} (LS), \hyperref[src:Old-primary]{Old-primary} (OP) and \hyperref[src:Secondary-messages]{Secondary-messages}. Retain main precision \(U^{-12.65}\), grouped accuracy \(U^{-11.5}\), backup precision \(.01\), and all separate accuracy requirements except the following \textbf{public pin} tolerance: \FitDisplay{\rho_{\rm pin}=U^{-7.35},\qquad
 \text{its term in the restored scalar sum is }U^{1.34}\rho_{\rm pin}
 \text{ before the common }4\cdot10^{12}.} This does not relax the actual injection/permutation estimates, any nonpin replacement, the stopped comparisons, nor the marked or measured terminal requirements. The ordinary matching, stopped scalar comparisons, and entrance and terminal estimates are separate hypotheses.

\subsubsection*{1. Which reciprocals are really outside a pin test?}

Use \hyperref[src:Ideal-pin]{Ideal-pin} (IP) §3, including the absolute tests in both signs and the actual denominator substitution. The factor \(10^3X^2\rho_{\rm pin}\) there is the error of a \textbf{public pin sum} including its variable factors. We check that \(2X^5\), not the blanket \(2X^5U^2\) in IP, suffices for any remaining factors on this error. This uses the actual order of the replacements.

\begin{itemize}
\tightlist
\item
  In (3) of \hyperref[src:Separate-shadow]{Separate-shadow} §2 the pin predecessor occurs \textbf{inside} the average with the direct tag. It cannot coexist with another direct predecessor there. Indeed a free pin is the neighbor at the entrance to an off-hull component at an original hub. If the neighbor is a skeleton mark or belongs to the connecting hull it is not a free pin. Every further vertex of this component has only one route back to the skeleton, through this pin. Two-predecessor meetings are on paths between old ends, not in such a component. On a direct step from the pin this leaves at most the unrestricted density, shadow and optional slot, costing \(2X^2\). Allow the three additional factors \(X^3\) of \hyperref[src:Restored-factors]{Restored-factors} (RF) item 2, including the first-child modifier, normal physical factor and even an extra copy of the slot. No later direct step multiplies the error: the predecessor replacement has already been made in the grouped sum. In a primary average at a \textbf{new} anchor, prior direct factors are in that anchor's own numerator, not in a second public pin test.
\item
  In a one-hub average for ordinary positions the conditional density or joint density and possible primary physical tag belong to IP's signed and absolute sum. The one or two tested normal slots and possible internal normal edge cost at most \(X^3\); even the additional slot and bounded first-child coefficient fit \(X^5\). The secondary physical reciprocal does \textbf{not} multiply this comparison. In the slot, column, and internal-edge sums LS §4 first removes the later tag by its predictable comparison, with the stated errors paid there. Only the resulting term is averaged over the primary. The upper majorant used to bound the LS error likewise has no later tag. Special first and secondary attachments in the anchored-edge calculation use the actual number of links and the one-site bound, not a pin comparison times a secondary tag. No special incidence-weight assumption is being added.
\item
  For an incoming primary at fixed \(y\), the extra slot and possible first-child coefficient are already in the guest-variable pin test (B). The remaining common normal physical tag costs at most \(X\); allowing a further density, transition and slot still fits \(2X^5\). The prespecified and unary positive tests do not need an extra direct or secondary factor. For terminal pin \textbf{sites} the other indicators have modulus at most one; ordinary sites below a pin were included above.
\end{itemize}

These are the pin products of \hyperref[src:Tiered-projection]{Tiered-projection} §§3,5, including the comparisons used before the cap stop. Suppressed normal colors use the same upper extensions and separate integrated charges, not an additional factor on the public error. Thus \(2\cdot10^3 X^7\rho_{\rm pin}\) covers each absolute substitution, with the same replication count as RF, since \(7(.188)=1.316<1.34\). For a denominator alone use the unmodified unary bound; \(2\rho_{\rm pin}<U^{-7}\) leaves the injection surplus intact. The positive absolute sums needed for concentration still have the same constant upper bounds, since the comparisons just used have small absolute error without division by the mass of a subfamily.

\subsubsection*{2. Geometry and the two relation thresholds}

Use SH §1 unchanged structurally, in particular its removal of the whole-old-incidence hypothesis. Now \(v\le N^{.00047}\) already at \(N=10^{9635}\). Use \FitDisplay{\begin{aligned}
 q_0&=3N/T,\qquad B_0=7N/(eT)\le U^{x+5.017}v,\qquad
 D=\lceil100K v U^x\rceil\le U^{x+5.018}v,\\
 V_b&=U^{x+.25}N^{.00095},\quad V=U^{x+5.25}N^{.00095},
 \quad R_h=U^{16.3}N^{.00095}.
 \end{aligned}} Again \(B_0\le D,\ q_0<eD,\ D(q_0+2)<N,\ B_0<N/(10K),\ e^2T>4K^2\), so \(T/K-q_0-2\ge2N/D\). The two old caps absorb \(v^2\); \(q_0+2U^{.2}q_0^2<U^{-11.5}N/10\). For the branch-first rejection estimate, \(5V+q_0V_b<U^{-11.68}N\) by \(x+.25+.00142r+\log_U3-28<-11.685\). Use the same pilot, including QP's common no-overload comparison (one total charge \(\le 3N^2 N^{-8}\)). The read bound is now \(U^{.64}N^{.00055}\) by \(1.15(.00047)<.00055\); \(L+3\le U^{.03}N^{.0001}\) as before. Keep the initial \(P^2\) cut and take \FitDisplay{\epsilon_0=U^{-13.57}N^{-.0002},\qquad
 \epsilon_1=U^{-8.005}D^{-1}N^{-.0002},\qquad
 A=U^{14.23}N^{.0008},\quad W=U^{8.66}D N^{.001}.} Both additions still fit three times the read count divided by the relevant threshold within the displayed caps. The resulting ratios are \FitDisplay{W/N\le U^{8.66+5.018+.00147r-28}<U^{-14.257},\quad
 AD/N\le U^{14.23+5.018+.00127r-28}<U^{-8.696},\quad
 V^2/N\le U^{x-17.5+.0019r}\le U^{-1.416}.}

\subsubsection*{3. Public tests}

At each exposure use \(U^{-8.4}N^{-.0002}\) on pins and retain the QP tolerances on all other tests. The raw pin range \(U^2\) and stopped variance \(U^4D/N\) still apply. The read exponents are above \FitDisplay{\frac{N^{.999}}{U^{21.1}V}>N^{.01},\qquad
 \frac{N^{.998}}{U^{21.8}D}>N^{.006},} by \(2(8.4+2)=20.8\), \(16.8+4+.64=21.44\). The nonpin exponent \(N^{.998}/U^{33}>N^{.02}\) is unchanged. Keep the same clipped predictors and absolute tests including the auxiliary totals controlling the stopped variances. For mixed pin drift \(100X^3D\le U^{.573}D\), hence \(800(L+1)U^{.573}D\epsilon_1<U^{-7.389}\); a pin with a raw direct tag has zero drift. Terminal pins keep the \(Q_0\) estimate with range \(U^2\).

For \hyperref[src:Weighted-erasure]{Weighted-erasure} retain \(d_*=U^{-20}N^{-.001}\), final thresholds \(U^{-18}\). Now \(20q U^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.06}\); the second erasure exponent remains above \(N^{.0009}\). The pin costs are at most \(10^5 U^{1.1}(U^{-18}+AD/N)<U^{-7.57}\) and \(10^7U^{12.2}V/N<U^{-10.47}\). Thus all the pin tests fit the stated precision including the initial bias, accumulated deviations and drift.

For the nonpin ranges and omissions in SH §2, \(W/N\) is smaller. The regular and exceptional message omissions \(100R[W+(K+20)V]/N\) remain below \(U^{-13.66},U^{-12.28}\), and the uniform backup omission \(100U^4(K+20)V/N<U^{-13}\) suffices. Other nonpins pay \(10^5(U^{3.61}V+U^2W)/N<U^{-12.22}\); pure direct means use \(100UV/N\). Keep all the SH drift estimates and the at-most-three exceptional message steps. The main tolerance, grouped precision and pure direct accuracy therefore persist. The final-only independent old-label smoothing at \(U^{-17}\) retains exponent \(N/U^{40}\) and final cost \(<U^{-9}\) by the branch-first estimate. The unrestricted grouped exponent \(N/(10^5U^{23})>N^{.43}\) and LS centered exponent at \(U^{-7}\) exceeds \(N^{.4}\) by \(.6\cdot41>14+2+2.4+5+6/235\).

\subsubsection*{4. Remaining size checks}

Use \(K/T,B_0/N<U^{-22}\), and \(8U^zK^2/T<U^{-17.95+z}\le U^{-15.15}\). Thus the per-step geometric bound \(U^{-15}\) is preserved, and SH's separate fixed-ball compensator remains below \(U^{-12.9}\). In OP use \(3T|F|<U^{-12}N\) for \(|F|\le U\), \(3(T/N)V(V+R_h)/N<U^{-17}\). We have \(C_*\le10^3UV/a_A+10W<U^{-14.22}N\), so \(10^7U^6 C_*/N<U^{-8.18}\); the (T2) term \(10^4(2UX^6)W/N<U^{-11.5}/100\). These retain the integrated bound \(4U^{-8}\), keeping preliminary normal omissions separate from actual incidence and raw spending. For (DE) keep \(4V,4V,800V^2,V,4V\): \(1604V^2<p_-\delta_-N/1000\), \(400Vv<cN\), and \(.50905r>x+5.25+1+5/235\). The remaining inequalities \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100,\ (16V+2)/(\delta_-N m_0^2)<\beta^2\) hold with \(m_0\ge p_-\delta_-/2,\ \beta=p_-\delta_-/100\). These checks retain the public and geometric conclusions only. \(\square\)
\subsection{Record the Atom and the Occupied Positions at High Orders}\label{src:Position-induced}
\noindent\emph{Archival source: }\nolinkurl{proof/Position-induced.md}\par\smallskip\noindent\emph{Record the atom and the occupied positions at high orders}\par\smallskip
This replaces the high-order induction of \hyperref[src:Induced-lists]{Induced-lists} (IL), \hyperref[src:Two-triangles]{Two-triangles} (TT) and \hyperref[src:Lower-order-lists]{Lower-order-lists} (OL), including the update out of size 99. It does not change any assignment or token. The improvement is that when a new name is added, fixing its \textbf{position} in a specified atom determines all the old-to-new physical incidences at once. No factor \(20B\) per additional forced token is needed.

Use \(U=10^{224}\), \(U^{25}\le N\le10^{8100}\), \(v=\log N\le N^{.0008}\), \(X\le U^{.188}\), \(K\le U^{4.745},\ B=2K+2<U^{4.746}\). Keep the full entered-round setup of OL with its actual degree and pair tests, preliminary deletion, and ordinary and designated comparisons. Use \(S_j\) for deterministic survival, with \(S_J^{-1}\le U^{3.621},\ J\lambda<U^{.02}\) for the mark rate \(\lambda\). Require the global pair bounds \(b_H,b_L\) to obey \FitDisplay{b_L\ge U^{-19}/v,\qquad B^2 b_L/S_J\le U^{-4.887}/v,\qquad
 8J\lambda(2b_H+B^2 b_L)/S_J<1/8.} An assignment has at most two global heavy pairs. Use the same normalization \(S_j^{l-1}\) on lists of \(l\) tokens. Above pairs the ordinary and restricted ceilings are respectively \(b_L N^{-\alpha}\) and \(U^{4.70}N^{-1-\alpha}\); a restricted list also specifies its original designated endpoint event. Through size 99 keep the true low-order families, with \(\alpha\le.327\cdot97\) at size 99. Their starting and lower updates are separate hypotheses. In particular we require the usual bound \(2UX^{3t}/N^t\) for a specified atom assignment at any \(t\) named positions; a product approximation for arbitrary \(t\) is not assumed.

\subsubsection*{1. High tests}

At \(l\ge100\) do \textbf{not} track the unrestricted list. A separate test fixes the following static data.

\begin{itemize}
\tightlist
\item
  Fix an atom \(A\), even when its atom token is not on the list. Its guest and up to two exterior anchor images are then known.
\item
  Choose \(t\) ordinary positions in \(A\) and prescribe distinct labels for them. Take their slots, every internal edge between them, and every attachment at them, including its anchor label. Include the atom token or not according to a flag \(u=1\) or \(0\). This gives the entire list \(L\). Ignore impossible data. The restricted family keeps its original atom and designated slot.
\item
  Sum the active weights only of assignments of \(A\) obeying these prescriptions (and the restricted event if applicable). No survival of an unlisted token is required beyond activity of the assignment itself. In particular the extra static information about \(A\) is \textbf{not} an additional survival factor. Use \FitDisplay{\alpha=.15l+.59(t+u).}
\end{itemize}

Since \(l\le2t+2\), we have \(t\ge49\) and \(t-\alpha\ge.11t-.89\). In each test the probability bound is for actual positions, so it has \textbf{no} position-count factor. The initial ordinary and restricted ratios are at most \FitDisplay{2U^{20+.564t}v\,N^{-(.11t-.89)},\qquad
 2U^{1+.564t}N^{-(.11t-1.89)} .} Both are below \(1/4\): use \(t=49,\ r=25\) and \(25(.11)>.564\). These comparisons are before any additional nonnegative deletions.

\subsubsection*{2. The outside-token coefficient}

At an entered update of a tracked mass, ignore loss of its named tokens as in IL. For an outside token \(y\) let \(z_y\) be its coefficient: sum the current weights of contributing assignments containing \(y\), multiply by \(S_j^{l-1}\) and divide by the current test ceiling. Then \(\sum z_y\le B\). We prove \FitDisplay{\max z_y\le 2S_j^{-1}N^{-.54}.\quad\text{(1)}}

First let \(l\ge100\). A contributing assignment through \(y\) specifies a unique enlargement: add all the ordinary positions whose names occur in \(y\), recording every resulting slot, internal edge and attachment by §1; add the atom token if it is \(y\). If there is no new ordinary name, \(y\) must be the previously absent atom token. Indeed a slot or physical token with all its ordinary names already prescribed would already be in \(L\). Write \(k\ge1\) for the increment in list length. When \(y\) supplies \(a=1\) or \(2\) new ordinary labels there are at most \(K^a\) possibilities, since the exterior names are already known and choosing those positions determines every new token. The exponent increases by \(.15k+.59a\). Each possibility therefore costs \(S_j^{-k}N^{-.15k-.59a}\) in the ratio, where \(k\) may depend on the choice. As \(S_J^{-1}N^{-.15}\le U^{-.129}\) and \(K\le N^{.1898}\), the total is at most \FitDisplay{S_j^{-1}N^{-.15} (K N^{-.59})^a
           \le S_j^{-1}N^{-.5502}.} For the atom token alone the increase is \(.74\) and there is only one possibility.

Now let \(l=99\). Every contributing assignment determines its atom, hence which of the host names in \(L\cup\{y\}\) are exterior anchor labels. The others prescribe exactly the \(t\) new positions after their indices are supplied. Close these positions as in §1, retaining the atom token just when present in \(L\cup\{y\}\). Static information used at length 99 may be dropped in this upper bound. At most \(2N^2\) choices of atom and \(K^t\) injections per atom are being charged; there is no further choice of which internal edges to record. Here \(l'=99+k\) with \(k\ge1,\ t\ge49\), and the new exponent is at least \(15+.15(k-1)+.59t\). The ratio is therefore bounded by \FitDisplay{2S_j^{-1}N^{2+.327\cdot97-15}
             \sum_{t\ge49}(K N^{-.59})^t
        \le4 S_j^{-1}N^{2+31.719-15-49(.4002)} .} This gives (1), since the last exponent is \(-.8908\). This argument is a sum of bounds at the \textbf{same} entrance time, not an induction assuming that the entire process survives.

\subsubsection*{3. Simultaneous estimates}

Use the identical ignored-token survival identity of IL: the static prescription counts an unchanged subset of assignments, so the absolute cumulative normalized drift is bounded by \(8J\lambda(2b_H+B^2b_L)/S_J\). The normalization is by the number of \textbf{actual} tokens listed in §1. It does not use an inflated rank for a position or for a flag. Applying (M) of \hyperref[src:Marked-pairs]{Marked-pairs} and reciprocal telescoping exactly as in TT §3, with (1) and no exceptional component at these updates, gives the jump and cumulative variance bounds \FitDisplay{4B S_J^{-1}N^{-.54},\qquad
  192B S_J^{-1}N^{-.54}+8B^2 b_L/S_J .} At tolerance \(1/4\) the exponent is greater than \FitDisplay{\min\{N^{.54}U^{-3.621-4.794},\ U^{4.80}v\}.} The first term is above \(v U^5\), since \(25(.54-.0008)-8.415=5.065\). The second also pays the \((10B+40)v\) union. For example the data of each high test can be listed by an atom, a flag, at most \(B\) ordered position-label pairs and, when needed, a designation, at most \(4N^5(B+1)(KN)^B\) choices. The original length-99 tests and all time indices are included in the union as well. Thus no entered update from length 99 upwards can be the first failed one outside events of the same negligible probability. The smaller tests, localized credits, signed and backup inputs and terminal work remain separate. \(\square\)
\subsection{Ordinary Matching with Predictable Backup Incidence}\label{src:Predictable-repair}
\noindent\emph{Archival source: }\nolinkurl{proof/Predictable-repair.md}\par\smallskip\noindent\emph{Ordinary matching with predictable backup incidence}\par\smallskip
This is a matching and repair supplement to \hyperref[src:Reduced-rank]{Reduced-rank} (RR). Use the ordinary tag and assignment laws there, with the same separated-label and pressure hypotheses, except for these changes. Keep the smaller rank of \hyperref[src:Late-secondary]{Late-secondary} and take \FitDisplay{U\ge10^{275},\qquad N\ge U^{56},\quad X\le U^{.2},\quad
 K=\lceil100U^5\rceil,\quad B=2K+2\le U^{5.01},
 \quad \xi=U^{-20},\quad T=\xi N/\log N .} Thus \(\log N\le N^{.0004}\) at the lower endpoint and above. The structural, exposure, scalar, initial pressure and terminal order estimates are independent requirements. In particular this note does not assert that merely changing \(\xi\) leaves those estimates valid.

\subsubsection*{1. Inputs before matching}

Use \hyperref[src:Heavy-primary-pairs]{Heavy-primary-pairs} and change the link multiplicity cap of \hyperref[src:Global-links]{Global-links} (GL) to \(\lfloor T/(UK^2)\rfloor\). Use this in the actual algorithm, checked at the later linked placement. The list of saturated partners has at most \(8NUK^2/T\le U^{31.1}N^{.0004}
<U^{-24}N\) members through the first load crossing, by the same count as GL §1. Use this bound also on the final list in the signed comparisons. It fits both \(\zeta N/Y\) and \(10\zeta N/Y^2\) for \(Y\le U,\ \zeta=10^4U^{-5}\). Retain every attachment and the static heavy classification of GL.

Use the backup offers of RR: slot reciprocal at most \(X\) and physical reciprocal at most \(U\). Denote the actual normalized backup \textbf{physical} tag by \(Z(x,y)\), zero at unavailable addresses. For a position \(v\) of an atom \(A\) in guest \(i\) let \(c_v=1+d_v\) include all its incident atom edges, including both possible attachments. For each host \(y\) use \FitDisplay{k_v(y)={\bf1}_{\{i,y\ \mathrm{far}\}}
       \prod_{a\text{ attached directly to }v}Z(r_a,y),
 \qquad L_{A,y}=\sum_{v\in A}c_vk_v(y).} Here \(r_a\) is an already assigned anchor image, not an ordinary parent. One may further set \(k_v(y)=0\) on fixed prohibitions which make that position at \(y\) impossible throughout repair. Require the simultaneous pre-matching estimate \FitDisplay{\sum_A L_{A,y}\le10^4N^2\quad\text{for every }y .\quad\text{(PB)}} All these tests are fixed \textbf{before} the ordinary matching. In particular this is not a bound assumed on a random missed subfamily. Also require the backup single-sum comparisons of \hyperref[src:Tree-messages]{Tree-messages} (8) with \textbf{uniform} density \(1/N\), continuation one, one backup slot and up to three backup physical tags at pairwise separated prescribed names (including separation from the guest). Accuracy \(1/100\) suffices. Use the same geometry and deterministic omissions for a legal prefix, or just the public sum for an upper bound. These tests replace neither the ordinary message estimates nor (PB).

\subsubsection*{2. Earlier stopping of the ordinary matching}

Take \FitDisplay{\nu=U^{-6.15},\quad \beta=U^{-6.25},\quad\lambda=U^{-11.5},
 \quad s=1-\lambda(1+\beta),\quad
 J=\lceil6.34\log U/\lambda\rceil .} These are ordinary matching parameters only. Then \(J\lambda<U^{.02},\ s^{-B}<2,\ U^{6.34}\le s^{-J}<U^{6.4}\) by the logarithm bounds in RR. For \(l\)-sets use its same normalized masses \(s^{(l-1)j}W_L(j)\) with ceilings \FitDisplay{\begin{aligned}
 \alpha_l&=.214\min(l-2,4)+.305\max(l-6,0),\\
 b_l&=\begin{cases}
 U^{-19.35}/\log N&\text{all pairs},\\
 U^{-29.35}N^{-\alpha_l}/\log N&
        \text{light pairs and ordinary }l\ge3,\\
 U^5 N^{-1-\alpha_l}&\text{restricted endpoint family}.
 \end{cases}
 \end{aligned}} The entered pair caps are \(\bar b=U^{-12.95}/\log N,\ \bar b_{\rm L}=U^{-22.95}/\log N\).

Initially the heavy-pair bound \(20X^3T/N\) fits one eighth of the first ceiling. The two-attachment one-position term \(2UX^3 T/(UK^2N)\) fits one eighth of the light ceiling; \(U^{13}/N+U^{24}/N^2\) fits another eighth. For ordinary \(l\ge3\) use RR §2. At \(d\ge2\) in its notation \(d-\alpha_l\ge.39d+.364\); the ratio to the ceiling is at most \(U^{30.45+11.4d}(\log N)N^{-.39d-.364}<1/4\). At \(d=1,l=3\) use \(U^{41.85}(\log N)N^{-.786}\). At \(d=1,l=4\) use the same forced-attachment count as in GL, giving \(2^9U^{31.55}(\log N)N^{-.572}<1/4\) since \(56\cdot.5716>32\). The restricted pair bound is unchanged. The higher restricted ratios are at most \(U^{5.7t-8.9}N^{-.39t+.636}<1/4\) for \(t\ge2\).

Use the same first-crossing centered estimates as RR §3. Now \(8J\lambda(2\bar b+B^2\bar b_{\rm L})<\beta/32\). For codegrees with slope \(a=.214\) through \(l=5\) and \(a=.305\) thereafter, the normalized jump is \(2BU^{6.4}N^{-a}\) or smaller and the variance bound is \(J\lambda(48BU^{6.4}N^{-a}+4B^2\bar b_{\rm L})\). At tolerance \(1/4\) the exponent exceeds \FitDisplay{\min\{N^a U^{-11.6},\ U^{12.7}\log N\}.} Use \(56(.214-.0004)-11.6>.36\) and \(56(.305-.0004)-11.6>5.45\) to pay the low and high unions respectively. For unit credits the jump bound is \(2B\bar b\), the variance bound \(J\lambda(256\bar b+64B^2\bar b_{\rm L})<U^{-12.86}/\log N\). Thus the exponent at \(\beta/16\) exceeds \(1000\log N\), including the \(N^{200}\) test and round budget.

The full-run drift in RR §4 is \(<\nu N/10\), using \(6.25-6.15=.1,\ 11.5-5.01-6.15=.34\). Its centered estimates use jump \(U^{10.1}\) and variance \(U^{25.3}N\), giving exponent greater than \(U^{-38}N>N^{.31}\) at \(\nu N/100\). The discounted remaining active term fits since \(4s^J<\nu/100\). Thus all signed, vacancy, endpoint and missed-mass estimates hold with this \(\nu\), with the same proposal bound \(\Pi=U^6\).

In particular include \(N\) further uncovered-atom tests, one per \(y\), with coefficient \(L_{A,y}/(10^4 N)\) on atom token \(A\). Its sum is at most \(N\) by (PB); its maximum is at most \(4KU^2/(10^4N)<1\) since \(\sum_{v\in A}c_v\le4|A|\). These are just nonnegative atom-token potentials, but the \textbf{number} of their nonzero coefficients might exceed \(2N\). To keep the bit-probability and support budgets unchanged, list all atoms in a fixed order, lay out successive half-open intervals of those coefficient lengths starting at zero, and for \(0\le u<1\) test just the atoms whose intervals meet \(u+\mathbb Z\), with unit weights. Each such test has at most \(N\) atoms since the whole line of intervals lies in \([0,N)\), and at most \(2N^2+1\) distinct tests occur per \(y\) as the offset crosses the fractional parts of the endpoints. All are fixed before matching and fit the polynomial union. Integrating their conclusions over \(u\) returns exactly the weighted test, without any random thinning or change of the matching. Thus the actual missed set \(\mathcal M\) satisfies simultaneously \FitDisplay{\sum_{A\in\mathcal M}L_{A,y}
                           \le10^4\nu N^2.\quad\text{(1)}} No assumption of independence among missed atoms is made.

\subsubsection*{3. A predictable test during repair}

Only the reserve choices change. Condition on successful preceding stages, including (1). Take the same deterministic atom order and parent-first traversal as in \hyperref[src:Sequential-backup]{Sequential-backup}, rooting at the first position if attached. At the step for \(v\) use uniform weights \(1/N\) times its backup slot and all required backup edge tags to already prescribed neighbors. There are at most two such neighbors. Require all sequential eligibility, distance, unused-slot and unused-edge rules, but do \textbf{not} exclude hosts by a new-position cap. Instead stop just after the first step which brings the new-position charge at any host to \(U^{-a}N\), with \(a=5.3\) in S and \(a=5.8\) in P. Charge \(c_v\) immediately on assigning \(v\).

Through that step, the prior use costs at most \FitDisplay{XU^2[\nu+2(\nu+2U^{-a})]<1/4} by the same missed guest and attachment tests as RR. The one-step normalizer is therefore above \(1/2\), using the public uniform sums and the geometry for arbitrary legal prefixes. No later conditioning on eventual success is used. The step probability is below \(2XU^2/N\), in particular below \(2U^4/N\).

Fix \(y\). Before drawing the label of position \(w\), set \(I_w(y)=1\) if \(y\) is far from the guest and every already prescribed neighbor of \(w\) whose physical tag occurs at this step, and zero otherwise. If a child of \(w\) can later occupy \(y\), then \(I_w(y)=1\): all these prescribed neighbors are earlier positions or attached anchors of this atom. The one-extra-tag upper test and the lower bound on the normalizer give \FitDisplay{\mathbb E[I_w(y) Z(r_w,y)\mid\text{past}]\le 4} on an entered step, with zero contribution when not entered. Here \(r_w\) is the actual sampled image. The test uses at most three physical tags at distinct, mutually far names besides the guest; retaining the other exclusions only decreases its nonnegative numerator.

Sum the nonnegative quantities \FitDisplay{I_w(y) Z(r_w,y)
            \sum_{v\text{ ordinary child of }w} c_v k_v(y)} over the reached steps. Each is at most \(4KU^2\): a nonroot child has at most one attached anchor. Their compensators sum to at most \(4\cdot10^4\nu N^2\) by (1). The exponential chord at scale \(4KU^2\) puts the sum below \(10^5\nu N^2\) simultaneously for all \(y\), except with probability at most \(N\exp[-10^3\nu N^2/(KU^2)]\). One can pause immediately after the corresponding partial sum reaches its threshold, retaining the crossing step.

On this additional stopped run, the compensator of new-position charge at \(y\) is now at most \FitDisplay{(2X/N)(10^4+10^5)\nu N^2
                     < U^{-a}N/10 .} Indeed for roots the point bound uses \(k_v(y)\) and the slot ceiling \(X\); for a nonroot it additionally uses \(I_w(y)Z(r_w,y)\) from its already drawn parent. For every entered step all parent contributions lie in the partial sum from \textbf{before} the step. At a crossing no new parent term of that step is used to bound its own charge. Each charge is at most \(K+2\). The same chord with that scale makes the probability of reaching any new-position cap at most \(N\exp[-U^{-a}N/(2(K+2))]\) in addition to the preceding failure budget. These two probabilities tend downwards from below \(N^{-100}\) already at the stated floor. Hence there is a successful full traversal. The actual new-position, incident, guest, proposal and signed-test charges are as in RR, with the new value of \(\nu\). Their uses in the final endgames must still be verified. \(\square\)
\subsection{Count Only Proposals Whose Atom Survived}\label{src:Proposal-survival}
\noindent\emph{Archival source: }\nolinkurl{proof/Proposal-survival.md}\par\smallskip\noindent\emph{Count only proposals whose atom survived}\par\smallskip
This sharper multiplicity estimate uses the stopped matching of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} (CH), with no change in weights, error tolerances or failure budgets. In CH (H1) and the path prefactor of \hyperref[src:Path-AB]{Path-AB}, one can use \FitDisplay{\Pi=U^6.\quad\text{(PS)}} The same saving applies to any retuning with CH's restricted-pair bound \(s^j W_L(j)\le U^5/N\), individual survival probability \(s\), and \(J\lambda\le120\log U+1\). It does not replace the separate order or pair conditions for achieving that matching.

Fix a list of prescribed endpoint--image events in \textbf{different} atoms. Count only successful experiments having these assignments, without conditioning on success. Split off the prescriptions made by backup; for all the others prescribe a proposal round \(j\in\{0,\ldots,J-1\}\). Necessary events are:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the assigned atom token survives every round \textbf{before} its prescribed round;
\item
  some incident edge with the prescribed endpoint assignment is marked in its prescribed round.
\end{enumerate}

An accepted assignment certainly meets these requirements. At any good history at the start of a round, each current proposal event costs at most \FitDisplay{\lambda s^{-j}U^5/N} by the restricted pair of CH, or is impossible if already inactive. Each required atom survival for a later prescription has conditional probability \(s\) if still active. Within this round all these required events are independent: every candidate edge contains exactly one atom token, so the families of mark bits read at different atom tokens are disjoint, and the extra removal coins there are independent. The survival test at a token means no incident mark and passing its extra removal test. It does not inspect acceptance, which could depend on other marks.

Multiply these upper bounds in chronological order, stopping with zero success after any failure. Thus the \(j\) earlier survival factors for a given prescription cancel its \(s^{-j}\) \textbf{before summing the rounds}. Each prescribed label assigned to a proposal costs at most \(J\lambda U^5/N\) in the resulting product bound. Each backup prescription costs \(2U^4/N\) by the original conditional argument, even when the set of backup atoms and its order are determined by preceding choices. Summing the split between backup and proposals gives cost per label bounded by \FitDisplay{(J\lambda U^5+2U^4)/N \le U^6/N.} For a fixed host pair all distinct paths realizing it lie in distinct guests by injectivity; the two endpoint atoms of each path are distinct. Thus the original union bound uses exactly these lists. No corresponding independence for different labels in a single atom, or for the accepted marks, is asserted. \(\square\)
\subsection{A Provisional Size Floor for the Merged Matchings}\label{src:Provisional-floor}
\noindent\emph{Archival source: }\nolinkurl{proof/Provisional-floor.md}\par\smallskip\noindent\emph{A provisional size floor for the merged matchings}\par\smallskip
These are conditional geometry, public and signed-loss estimates for \hyperref[src:Marginal-overlap]{Marginal-overlap} (MO) with the new slot floor, point bound and exceptional convention of \hyperref[src:Low-child]{Low-child} (LC), including the actual prelists of \hyperref[src:Balanced-offers]{Balanced-offers} (BO) and \hyperref[src:Interior-occupancy]{Interior-occupancy} (IO). Use both laws at \FitDisplay{U=10^{224},\quad U^{13.4}\le N\le10^{8100},\qquad
 v=\log N\le N^{.0013},\quad x=4.94,\quad T=U^{-x}N/v,
 \quad w=2.78,\quad K<U^{2.789}.} Indeed \(\log_{10}(3001.6\log10)<3.85\). Keep \(X=8.5\cdot10^{41}, Y=10^{85}, S\ge10^{-39}\), the actual floor and protection margins and \(1/a_A\le U^{2.15}\) in P. Pressure, matching, spending and completion are separate.

\subsubsection*{1. A temporary increase, not a new demand}

Use the MO sort and all its degree caps with \FitDisplay{q_0=3U^{4.94}v,\quad B_0\le D=U^{7.739}v,\quad
 V_b=U^{5.19}N^{.0026},\quad V=U^{7.76}v,\quad R_h=U^{7.42}v .} Thus the true free count \(w_j\ge 2N/D\) at each hub. Use BO's two true relative surpluses now at \(U^{-2.40}\) for \(w_j\le NU^{-6.35}\) and \(U^{-3.11}\) otherwise. Let \(w_e\) denote the protected conditional intensity of entry \(e\) at hub \(j\), \textbf{already including} that true surplus. The following change is only in the experiment realizing these intensities. Put \FitDisplay{D'=U^{-.90}D,\qquad
        M_j=\max(1,N/(w_jD')),\qquad w_e^+=M_jw_e .} Thus \(1\le M_j\le U^{.90}\). Run the Bernoulli copies, clipping, proper edge coloring and all merges with the \(w_e^+\). They satisfy the required protected capacity slack: at a slot or physical resource at most \(2V_b\) entries are present, and each added mass is at most \(10/D'\), since the original intensities are at most \(10w_j/N\). Here \(20V_b/D'<U^{-1.5}\ll\kappa^2/100\) even at the upper order. Thus even replacing \(1-\kappa/10\) by \(1-\kappa/12\) leaves the clipping estimate with \(\rho=1/h=\kappa/200\) and \(h=8\cdot10^{41}\) unchanged. No extra true entry, retained atom, pin assignment, or terminal reservation is requested.

In \hyperref[src:Realized-layers]{Realized-layers} §2, let \(\bar R^+_e\) be the expectation under these pilots and use the final thinning \FitDisplay{d_e=\frac{w_e}{a_{\rm merge}^{\,L}\bar R^+_e}
          =\frac{d_e^+}{M_j},\qquad
      d_e^+=\frac{w_e^+}{a_{\rm merge}^{\,L}\bar R^+_e}\le1} with the usual zero convention. Use the original final color law \textbf{after} this thinning. Raw restrictions, suppressed addresses and all final conditional color prices are those for the true demand, not for the increased experiment. The predictors before thinning use \(d_e a_{\rm merge}^{L-k}R^+_e(k)\) at layer \(k\). Hence their initial true means given the raw bits are unchanged. Every normalized pin contribution up to that thinning has its old bound with \(D'\) in place of \(D\): \FitDisplay{(M_jw_j)^{-1}\le D'/N .} At a slot the entries still form a single grouped predictor; one output index carries at most one of them. This works with the actual \(100s_j\) majorants and with the separate preliminary link lists divided by \(\eta\), whose masses are restored before the stopped placements. The color predictions are still affine at numbers in \([0,1]\). The one-ended pilot proof is unchanged: a comparison using up to two specified successful copies has the same conditional overload bound, the increase cancels in initial means, and \(1000U^{20}N^{-8}<U^{-87}\).

\textbf{Full overlap.} Do not use the discounted interior score of IO for this experiment: a retained candidate can have a small \(d_e\). Use the full \(c\) of \hyperref[src:Indexed-drift]{Indexed-drift} throughout, with the \hyperref[src:Coin-reads]{Coin-reads} bound \(U^{.227}\), including the fixed degree factors. At all earlier layers a product containing a normalized pin costs its original range in units \(D'\), not \(D\). At the final thinning and coloring split off that last exposure. In a surviving product a pin at \((i,p)\) cannot share the selected matching edge with \((p,y)\) unless \(y\) is a hub of \(i\), already excluded. It cannot share with a distinct slot. The same criterion for a general pair of distinct tested addresses is initial nonadjacency of the fixed names. The conditional product therefore has \textbf{zero} drift at this last step, even for the auxiliary three-label comparisons. Raw multipliers are already fixed. Its read count per list is bounded by a constant: one coin affects at most two addresses, and each address concerns at most two variable names after grouping. This argument does not assume independence conditioned on any later successful occupation or test.

Use the thresholds \FitDisplay{\epsilon_{\rm initial}=U^{-7.30},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)
     =(U^{-3.22},U^{-7.05},U^{-2.69}/D')N^{-.0002}.} Use the \textbf{unweighted} full score, so the MO reweighting is not needed. Build all added cuts with the last pre-thinning matching already known and using no final coins. One may include the final adjacent pairs as in the original full score. With original mates and base cuts we have \FitDisplay{(A_p,A)=(U^{3.45},U^{7.28})N^{.00030},\qquad
           W_f=W=U^{2.925}D' N^{.00030}.} Indeed \(4U^{7.30}+A+2<R_h<V/10\); the larger symmetric bound covers the extra first-role veto in both directions. Here and below \(A_p\) charges only the added first cut. Useful inequalities are \FitDisplay{\begin{gathered}
 e^2T>8K,\quad N>100(q_0+1)K^2,\quad D(q_0+2)<N,\quad
 K/T,\ B_0/N<U^{-5.643},\quad B_0<N/(10K),\\
 V/N<U^{-5.622},\qquad 5V+q_0 V_b<U^{-3.21}N,\qquad
 q_0+2U^{.2}q_0^2+2N/U^2+100/\kappa^3<3U^{-2}N,\\
 A_pD'/N<U^{-3.089},\quad W/N<U^{-3.61},\quad
 C_*/N=(10^3XV/a_A+10W)/N<U^{-3.26}
\end{gathered}} with the usual S convention. The two added-degree calculations use \(6.839+.0016(13.4)-13.4=-6.53956\).

\subsubsection*{2. Recovering the actual winners}

Use the BO four per-exposure powers \(2.71,2.50,2.29,3.16\) times \(N^{-.0002}\) (general unmodified, direct, mixed, large individual count). The raw exponent exceeds \(N^{.999}/(U^{6.54}V_b)\). Up to but not including final thinning, the later exponents exceed \(N^{.999}/(U^{5.76}D')\) for the first three by \FitDisplay{\max\{5.42+.06,5+.39,4.58+.80\}+.227+.046=5.753 .} For the last exposure use true \(D\), but replace \(.227+.046\) by \(.06\): \(10^{10}\) times even 100 for the read count is below \(U^{.06}\). Indeed the same absolute stops price the sum of the conditional first moments, since a final hit is thinned with the true \(d_e\). Use the \(20\) one-direct stop, the stripped \(U^{.03}\) and its old mixed restoration as in IO. Thus \(N^{.999}/(U^{5.54}D)\) suffices. For large individual counts the old \(6.653+6.35\) suffices throughout. These exponents exceed \(N^{.005}\); the tight comparison is \(.994(13.4)>5.54+7.739+.0013(13.4)\). Use \(L+3\le300\) in adding all errors.

\textbf{A measurable erasure bill.} At one hub or incoming target there are at most \(2A_p\) provisionally selected incident entries to be erased for the extra \(Q_p\) cuts, using the same distinct slot and physical token counts as in BO §2. These entries and the fact of their future erasure are already known just before the last thinning. For each such entry use weight \(1/w_j\) on its actually retained indicator. The weights are at most \(D/N\), the indicators are conditionally independent, and the sum of conditional means with weights is at most \(2A_p D'/N\). The chord at \(N/D\) therefore gives \FitDisplay{\sum_{\rm erased,\ retained}1/w_j\le8A_pD'/N} simultaneously, with exponents at least \(A_pU^{-.90}\). For a large hub the deterministic \(2A_pU^{6.35}/N\) also works. This is where the improved count is used; no pointwise bound \(1/w_j\le D'/N\) on a final retained entry is asserted. With arbitrary restrictions of the nonnegative majorants the same bound applies. In particular replace \(400A_pD/N\) in the aggregated direct loss of Indexed-drift §2 by \(1600A_pD'/N\), still summing the raw direct factor to at most \(2N\), and use \(1600X^2 A_pD'/N\) on mixed lists. For the actual normalized incoming coefficients use \(100s_j/w_j\le100N/w_j\) before the usual \(N^{-2}\) scaling. Unmodified lists can use \(10^6 A_pD'/N\).

For \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE), keep the actual weights \(1/w_j\) in its auxiliary sums. In the fixed-neighbor proof allow a factor \(U^{.90}\) on the pilot-success compensator. The bound \(q<2h^2v<U^{.396}\) gives \FitDisplay{20qU^{.2+.90}B_0/N< d_*/10,\qquad
 d_*=U^{-3.98}N^{-.001},\qquad d_*N/D>N^{.04}.} Use \(U^{-3.83}\) as final threshold. Both chord exponents exceed \(10^6v\). The actual old cost is at most \(10^5U U^{-3.83}\); on a single unmodified count it is at most \(10^4 U^{-3.83}\), since each lost target costs just \(1/w_j\). Initial ideal omissions use the true ranges: a hub loses at most \(10V\) labels, an incoming sum loses at most \(30VU^{.2}N\) in structural mass by WE §4, and all nontrivial remaining modifiers outside the pin cost at most \(\max(Y,X^2)\). Thus \(10^7 U^{.60} V/N\) suffices; the individual count keeps \(20V/N\).

The actual count errors are at most \(U^{-2.68}\) generally and \(U^{-3.13}\) on large hubs, by the listed deviations and the separate count charges above. Use \FitDisplay{(\rho_{0,s},\rho_{0,l},\rho_D,\rho_E)
      =(U^{-2.45},U^{-3.13},U^{-2.435},U^{-2.25}).} Indeed \(40U^{-2.68}\) pays the direct normalization and \(10^3X^2U^{-2.68}<U^{-2.29}\) pays the mixed one as in BO. Even the \textbf{unweighted} drift \(800U^{.384}D'\epsilon_1<U^{-2.29}\) suffices. These prices cover the restricted unmodified incoming list on small hubs; its forecast is bounded by \(8q_0 U^{-6.35}\). Both that and \(V_b U^{-6.35}\) are less than \(U^{-1}/10\) in the full interval. Consequently the independent permutation chord of BO bounds the incidence of actually unused winners by \(20U^{-3.11}N\). The provisional excess has already disappeared; it is not an extra set of unused winners.

\subsubsection*{3. Ordinary and raw tests}

Take the five BO powers \(5.48,4.20,5.23,3.8,4.61\), again times \(N^{-.0002}\). Then \FitDisplay{\max\{2(5.48+.564),2(4.20+1.94),2(5.23+.54),
               2(3.8+2),2(4.61)+2\}+.227<12.51 .} The raw remaining lists use \(2(4.61+1.22)\) and the original three-direct split. Thus \(N^{.998}/U^{12.66}>N^{.04}\) suffices with the previous constants. At \(R\le U^{1.22}\) the bias \(10^5R U^{-7.30}\) and drift \(800(L+1)R\epsilon_0\) fit \(U^{-5.78}\) apiece. Uniform backup fits \(.01\) by \(100U^2(K+20)V/N<U^{-.8}\); pure direct keeps \(U^{-5.10}\) by \(100YV/N<U^{-5.22}\).

\textbf{One-direct omissions.} In \hyperref[src:Early-directs]{Early-directs} §2 the remaining lists with no direct tag, and the two-direct lists, have range at most \(U^{.96}\): use \(100X^5,2X^4,2XY^2\). A three-direct numerator is upper only. With one direct tag and range \(2X^4Y\), use the following refinement. This is only a variable-host list, with predeclared direct center \(s\); the guest-variable lists take fixed physical tags outside. Initial omissions of ideal terms do not pay \(Y\). Added proximity exclusions (not old occupied labels or paid edges) cost at most \(10^5 U^{1.22}(R_h+V_b+1)/N\), retaining the true physical support, original masks and mate rule.

For every \(s\) prelist the uncut preliminary direct weight \(f_s(u)\), the direct indicator times \(Y\), with \(\sum_u f_s(u)\le2N\). The total \(f_s\)-weight of old nonhub labels of each fixed guest is at most \(100V\) by the point bound \(4/N\) and the chord at \(1/Y\). The corresponding bound \(200V\) holds on partners of a fixed label \(z\) in skeleton edges played at the old nonhub stage. Indeed the WE §3 argument applies here directly: for an earlier endpoint at \(z\) use compensator at most \(8V\) and jump \(Y\); for a later hit at \(z\) the earlier partner sum is known, and the compensator is at most \((4/N)V\sum_u f_s(u)\le8V\), with jump at most \((q_0+2)Y\). The chord at the reciprocal of this jump has exponent far above \(10^6v\). These are stopped estimates conditional on all the public randomness, not on subsequent legal placement. They cover also deletion of the direct spoke itself. Thus the total old-occupation omission is at most \(10^5 X^4 V/N\) for these lists, keeping a nonnegative majorant through the comparison. These costs and \(10^5U^{.96}V/N\) for the other lists are each below \(U^{-4.63}\). Hence use \(\omega_g=U^{-4.545}\).

Use LC's actual ordinary step price \(200X^2<U^{.385}\) for sparse omissions on regular main steps. This includes the initial exceptional convention; ideal-only deleted values can instead use the single density ceiling. Keep \(U^{.564}\) even for the other regular estimates, the old \(U^{1.94}\) on exceptions, and all the prelisted prescription scales, including \(NS/10\) where used on P and \(N\) for the marked last transition. Thus \FitDisplay{\begin{aligned}
 K[3U^{-5.44}+100U^{.385}(K+20V)/N]+3U^{-3.60}
                    &<U^{-2.43}=\Delta_0,\\
 800U^{.752}\epsilon_p+100U^{.752}W_f/N
                    &<U^{-2.43}=\Delta_p .
 \end{aligned}} Indeed the exceptional omission \(100U^{1.94}(K+20V)/N<U^{-3.66}\); the regular summed omission has power below \(-2.433\). The first-position product uses the full score for all colors; the indicator-only initial S request and witness drifts are below \(U^{-3.20}\). The multiplicative rule at a prescribed first position, additive rule at a variable one, signed scope, all-order continuation upper, uniform backup separation and actual link count do not change.

Include the raw original and augmented rows of MO. For distinct companion addresses at \(t\) or its mate and centers not hubs of \(i\), add the upper tests of the preliminary backup slot \(W_i(t)\) against the actual auxiliary and raw companion marks. In particular the unnormalized count with a primary raw subcolor of probability \(1/Y\) and \(h\le3\) further distinct required raw physical marks has upper \(8p^h N/Y\), using original raw \(p-2a_A\) or the enlarged density \(\le p+2Xa_A\) as appropriate, with incompatible or repeated indices left to the actual spending proof. Indeed after excluding the fixed sites and their mates and hub conflicts all these raw bits are disjoint from the intensity predictors of this slot. The normalized product has range at most \(X Y^4<U^{1.72}\), including the auxiliary mark, since \(1/p<Y\); it has one nonraw factor, hence zero merge drift. The raw oscillation bound, the one-ended pilot and the subsequent conditional read bounds give error less than \(1/10\) in the mean with exponents at least \(N^{.998}/U^4\) (the full prelisted raw ranges suffice). One may split the two reference halves before applying these estimates.

For the auxiliary public comparison (A) of \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} use the same upper test, this time on \(G_i(t)W_j(t)\) and at most three auxiliary physical indicators times \(Y\). Require distinct guests without a common hub image and centers not hubs of either guest. Include the case without the second slot. Use the \textbf{full} guest-only overlap threshold \(U^{-1.64}N^{-.0002}\), with no inverse pin factor, in place of that note's threshold. This supplementary comparison has degree at most \(U^{1.88}N^{.0003}\), and does not remove an actual placement. The fixed-name conditions make the raw slot predictors use disjoint physical and slot bits within each term; paired slots at different variable names only double the oscillation bound. Preliminary slots can be taken before any nonnegative deletions. With range \(X^2Y^3<U^{1.52}\) the additional merge drift is at most \(800U^{1.52-1.64}<1/100\). As above the raw stage uses the coordinate oscillation proof of Weighted-projection (the extra physical bits have bounded multiplicity), and later exposures use the same full-range squared estimate. The upper \(2N\) in (A) follows, with the actual fixed-name, index and mate exceptions paid separately. This is only its public input; any marked comparison using this additional family needs its own subsequent concentration and spending proof.

Include also \(\sum_{i\in J}G_i(y),\sum_{i\in J}W_i(y)
\le2\lambda_+N\) separately for \(J=J_0,J_2\), with the actual \(|J|\le\lambda_+N\) and nonnegative omissions. These are unary slot lists with error at most \(\omega_g N\). Include the restricted first-child lists with a prescribed hub at one of the fixed companion centers or a specified identity among at most three mask rows. These coefficients are fixed by the sort before any protection or pilot draw. They only set other summands to zero and have the same centered and upper estimates. The polynomial number of additional lists and the original stopping times fit the same union bounds.

\subsubsection*{4. Old terms and signed losses}

Use independent smoothing \(U^{-5.10}\) as in Early-directs §5, with exponent \(>N/U^{12.56}>N^{.05}\). The old preliminary tolerance is \(U^{-3.15}\), with single-change threshold \(U^{-3.17}\) by the exclusion \(2U^{-3.21}\). Use \(U^{-5.10}\) on the two old nonbranch boundaries by \(400V/N<U^{-5.60}\).

There is a stronger preliminary charge on the \textbf{basic} old alteration weights \(b(v)\le3T\) of Old-primary, total at most \(10N\) per guest. For nonbranch old sites use at most \(5V\) exclusions per proposal. For branch sites use \(5V+j_v V_b\) with \(j_v\) earlier hull neighbors. The sum of \(j_v\) there is at most \(2q_0\): only marked hubs and branches precede them, and these incidences are distinct edges of the reduced forest. Thus \FitDisplay{\sum_{\rm branches}b(v)j_v\le6Tq_0\le18N .} Charging the full old proposal mass of each alteration, the compensator is at most \(200V\) in one guest, by the old point law. The positive chord with jump \(3T\) gives \(U^{-4.50}N\) simultaneously in each guest, since \(U^{-4.50}N/T>10^6v\). Summing gives the corresponding aggregate estimate (with factor two). The same deterministic budget applies to the probabilities of change themselves. This does not use a \(3T\) bound on regrouped predecessor weights or substitute a one-guest estimate for a fixed-host reversal.

For the final regrouped old cost one can use \FitDisplay{10^4X^3\{Y U^{-3.17}
       +Y^2[4U^{-5.10}+10^6Vv/N+V/N]\}<U^{-2.18}.} On the unweighted link pretest the first term again uses \(10\eta Y U^{-3.17}\), giving \(U^{-3.02}\) in total. On a proposed primary edge with an extra frozen slot \(G_i(z)\), use the same single-change chord also on the structural earlier-contact weights multiplied by \(N/m_i\) as in Height-15 §2. Their per-guest totals are at most \(10N\), since they count distinct first children up to the stated bounded repetition. This prepays \(G_i(z)\) by \(m_i G_i(z)\le N\) (zero weights if \(m_i=0\)). With no extra slot there are already only the shadow and one transition besides the direct factor before the common physical tag. Thus in the \textbf{unmultiplied} P upper the first term can use \(10^4 X^2 Y U^{-3.17}\), and the total is below \(U^{-2.35}\). Either use has the original actual slot and role restrictions.

The remaining inequalities include \FitDisplay{\begin{gathered}
 3(T/N)V(V+R_h)/N<U^{-2.75},\qquad 3T|F_{\rm exc}|/N<U^{-4.34},\\
 400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-4.65},
 \qquad 10^3YX^6K/T<U^{-4.12}.
 \end{gathered}} Use \(U^{-3.70}N\) on the late-secondary centered tests; \(7.40+2(.38)+12(.188)+2.789+6/224,\ 9.09+5/224
<.995(13.4)\). Thus (T2) with \(10^4(2X^3)W/N\) fits \(U^{-2.50}\).

For the weak comparison \(Q'\) of BO §4 keep mates and use the \textbf{full} score with threshold \(U^{-1.30}N^{-.0002}/D'\). Thus \(W'=U^{1.60}D' N^{.00030}<U^{-4.93}N\). As in §1 there is no final drift and even the true range in units of \(D\) gives \(N^{.998}/(U^{4.1}D), N^{.998}/(U^{4.1}V_b)>N^{.10}\). The pre-thinning drift uses \(D'\), so BO's three-label tests and (5)--(7) apply unchanged to the nonexceptional source laws. Both independent-injection tails with jumps \(TU^2X, TX^6\) up to their fixed constants, and the transposition exponent at \(NU^{-2}/(400TX^4)\), still cover the full union. Including the base and comparison-only losses gives \FitDisplay{\frac{10^{10}}{N}
        \left(U^2V+XV/a_A+W+XW_f+X^6W'\right)<U^{-3.10}.} Here \(XW_f\) and \(XV/a_A\) already include the actual exterior factors from the signed-loss proof, and \(100(V+C_*+W+V_bq_0+|Z|+1)<U^{-3.085}N/16\). Neither the true unfilled-edge estimate nor a true marked endpoint claim is inferred from this last inequality. \(\square\)
\subsection{Public Tests and the Ex-post Forbidden Relation}\label{src:Public-tests}
\noindent\emph{Archival source: }\nolinkurl{proof/Public-tests.md}\par\smallskip\noindent\emph{Public tests and the ex-post forbidden relation}\par\smallskip
Use \hyperref[src:Realized-layers]{Realized-layers} (RL), with its \(U,D,M,W,R,R_*\), (L0) and \(\mathcal Q^*\), in the two bulk calls of \hyperref[src:Common-inversion]{Common-inversion}. This inventory replaces the simultaneous-averaging justification for the \textbf{public lists}, i.e.~lists chosen before the merge. The remaining old-skeleton placements, charges and direct-predecessor products are addressed separately in \hyperref[src:Delayed-skeleton]{Delayed-skeleton}, and the subsequent path trimming in \hyperref[src:Delayed-masks]{Delayed-masks}. Write TM, SS, EE for \hyperref[src:Tree-messages]{Tree-messages}, \hyperref[src:Separate-shadow]{Separate-shadow} and \hyperref[src:Exposure-and-errors]{Exposure-and-errors}. Use the branch parameters of \hyperref[src:Lower8]{Lower8}. Here \(Q\) is the raw physical graph in P, not the incidence graph.

\subsubsection*{1. Freezing the lists}

The batched guests, skeleton \textbf{positions}, withheld parity leaves, ordinary and terminal positions, hub images, exceptional sets and source kernels are obtained before the public tag experiment. P selects its path pool as in \hyperref[src:Path-AB]{Path-AB} §2, using the hubs, not the later placements. All conditional \textbf{ideal} densities depend only on this data and the input labels to that kernel. For any unexposed label used as a parameter in the calculations below, take every possible value; this does not allow a random choice of an entire coefficient array. Nonnegative upper calculations extend to these full lists by dropping omitted terms, and two-sided comparisons pay omissions separately.

Call distinct names far when they are not related by \(\mathcal Q^*\). This means distance greater than 8 in the original incidence graph plus the realized-overlap restriction in RL. In each public sum the listed nonraw addresses are stars: one variable name \(y\) and a subset of the fixed names. We use the conclusion only where the latter are pairwise far; single nonraw factors require no such test. The public lists themselves range over all names meeting the original radius-eight condition. Indeed two addresses sharing \(y\) have unordered address distance equal to the original distance of their other two names, by the triangle inequality in the original graph. Raw multipliers have the separate rule below.

\subsubsection*{2. Inventory}

An entry tag \(I_h(u)/[(1+\eta)A_{hu}]\) is read at the \textbf{slot} \(\{i,u\}\) of its guest. Physical and slot tags have their ordinary addresses. The following is the complete list of ways the public replacements are needed.

\begin{itemize}
\tightlist
\item
  \textbf{One host variable \(u\).} The degree and entry totals, the injection normalizer at a hub and its signed averages each use single tags. At a primary or a predecessor the one-hub injection averages in EE §§4--5 take an additional physical tag \(E(u,y)\) or \(D(u,y)\), with fixed names \(i,y\) far by the candidate slot. The unconditioned totals and absolute majorants are included; use the deterministic denominator before inserting \(W_h\) as in EE §2. A factor at a fixed address, independent of \(u\), is taken \textbf{outside} such a sum. A stopped evaluation among earlier exposed labels uses only a prelisted full sum and the adaptive exclusions of SS, not a new list depending on its stopping time.
\item
  \textbf{Anchors.} For denominator (A), the one-site formula (D) and replacement at a new predecessor use \(U_i(u)\), at most two earlier direct tags \(D(r,u)\), and at most one extra physical factor at \(u,y\). In the two-site internal-edge comparison at most one tested ordinary position is incident to the primary attachment. The relevant names are \(i\), the earlier direct labels and any extra target. The meeting order makes \(i\) and the at most two earlier direct labels pairwise far. When there is a further target it is far from \(i\) by slot eligibility; closeness to a direct predecessor precludes the corresponding ordinary assignment, or is removed by the grouped estimate before the predecessor average (EE §§4--6, SS §§2--3). The one- and two-label versions thus use only the stated public estimates. Forbidden histories can always contribute zero in the nonnegative upper calculation, without imposing a conditional law on the predecessor.
\item
  \textbf{Atom messages.} In (8) of TM the variable is the label being assigned. Fixed names are the guest, an incoming parent or primary if present, a secondary if present, and at most three prescribed children. The two attachment labels of a bridge are far by the placement of the second anchor. Earlier choices enforce the remaining separations from the guest and fixed labels. Additional occupied or forbidden labels are charged pointwise as in TM §1, not entered as an adaptive multiplier. The deterministic continuation function there is computed \textbf{without} tags or variable restrictions. Its parameters therefore use only the public kernels, prescribed positions and fixed labels. This also covers backup laws and the \(f=1\) test for all-order upper bounds.
\item
  \textbf{One guest variable \(i\).} For (B) at \(y\) the variable is \(i\), with one pin tag and optionally one further slot tag at \(z\), \(y,z\) far. For (E) after removal of all nonskeleton predecessors the two public slot factors are \(U_i(y)\) and possibly \(G_i(z)\); for the internal pressure the product is \(G_i(y)G_i(z)\), at a normal pair \(y,z\). For the (G) column average there is just one slot factor. Where there are additionally one or two \textbf{old nonhub} predecessors in SS (3), the products at their images are \emph{not} asserted to be public stars in \(i\); use the separate skeleton averaging in Delayed-skeleton §4. The public slot-only sums after this replacement group the predetermined masses by guest. Splitting by a structural role, number of direct predecessors or their position in the guest is done before exposure.
\item
  \textbf{Terminal S.} For (I) use \(R^0_{yz}M_i(z)\) over \(z\) with fixed \(y,i\) far; \(G_i(y)M_i(z)\) or the corresponding pin and slot factors over \(i\) with \(y,z\) far; and \(G_i(y)R^0_{yz}\) or the pin and pair factors over \(y\) with \(i,z\) far. The additional probe (3) of \hyperref[src:Effective-S-terminal]{Effective-S-terminal} has variable \(z\) and fixed \(y,i,j\) pairwise far. Its specified coefficient is fixed and at most one. Use the original protected bits for the first (J) probe with one or two further tips distinct from the parent, collapsing coincident bits. No separation between these further tips is needed: a slot or pin intensity at \((i,y)\) uses that slot and incident \textbf{physical} bits, never the other slots of that guest. The remaining lower bounds on pure protection counts use only independent raw bits. The final terminal lemma only uses the per-name upper bound on nonfar exceptions, so \(R_*\le N^{.01}\) suffices there.
\item
  \textbf{Terminal P.} Use the (P2) comparison in absolute row/column sum \textbf{before} inserting a raw multiplier. In the (P3) row at \(i,v\), a normal slot at \((i,y)\) is multiplied by \(Q(v,y)\). The raw pair does not occur in its intensity because \(i,v\) are far and \(v\) is not a hub image of \(i\). In the column at \(v\), the slot at \((i,v)\) has only the extra raw slot multipliers \(Z_i(z)\), \(z\ne v\), disjoint as in S. These are the only uses of that averaging in (P3). The later common-neighbour and parity tests are on unconditioned raw arrays and the coupled trimming in Delayed-masks.
\end{itemize}

\subsubsection*{3. Counts and losses}

In the guest sums combine all weights using one slot, or using one hub and target, before the public test. A guest has at most \(D\) hubs, so any such list has at most \(D+1\le4M\) terms per variable name. For a fixed host variable in a one-hub or local message test there is only one term at that label. Degree tests can be split by one of the two orientations, and the fixed-host incoming sum again has at most \(D\) terms per guest. A slot or physical address repeats at most \(4M\) times in any of these lists: each indexed variable appears in its address, including the distinct extra raw bits in (J) or (P3). All sums have at most \(RN\) terms. Tests with no variable tags are deterministic. No nonraw product has more than six factors; at most one is a pin. After division by the relevant power of \(N\), the coefficient bound \(U^{20}/N\) follows as in TM §1: the prescribed grouped masses total at most \(10N\) per guest before division by \(N^2\), while an individual injection distribution contributes a density divided by \(N\) times its normalized tag. Use the bounded public coefficient lists of the actual two applications, not an arbitrary function chosen after the reassignment. For example the tests in TM need fewer than \(N^{30}\) choices, and all other lists above together have fewer than \(N^{60}\): there are fewer than \(N^{10}\) root, terminal or structural probes, at most four further guest or position indices, at most six additional labels, and the fixed splits into roles, orientations, signed/absolute majorants and omitted factors. Thus they fit \(N^{100}\). These counts refer only to the averaging lists, not to the later matching union bound.

Apply RL simultaneously. When a subsequent admissibility or skeleton restriction omits entries, the losses of at most \(R_*^3\) terms per public sum cost at most \(R_*^3 U^{40}D/N<U^{-100}\) by (L0). Indeed a fixed row or column loses at most \(R_*\) partners, there are at most \(4M\) terms per variable, and the exclusions in a local test involve at most \(K+10\) names. For pinned physical partners include their incident slots: the union of those exclusions over the at most \(2D\) incident centers is still covered by the extra powers of \(R_*\). Replacing deterministic denominators by retained entry counts uses these perturbed totals, as in EE. This small loss does \textbf{not} cover the adaptive occupancy and saturation losses in SS: those use the original estimates there. For a family of forbidden partners selected after the tags, the fixed small sets of SS §3 can be fixed at that point, before actual pin injections and new-anchor choices. The removed skeleton part uses the separate multiplicity bound and \(10N\) per-position majorant as there. Consequently no independence of a realized forbidden set and an earlier tag was invoked. These bounds preserve the \(U^{-60}\) test tolerance of TM and the \(U^{-35}\) bulk allowance. \(\square\)
\subsection{Quadratic Pilot and Exceptional Message Steps}\label{src:Quadratic-pilot}
\noindent\emph{Archival source: }\nolinkurl{proof/Quadratic-pilot.md}\par\smallskip\noindent\emph{Quadratic pilot and exceptional message steps}\par\smallskip
This supplies the exposure, geometry and public-test part of \hyperref[src:Raw-spoke-geometry]{Raw-spoke-geometry} (RG) at \FitDisplay{U\ge10^{257},\qquad 100\log U<h\le X\le U^{.188},
 \qquad N\ge U^{48},\quad T=U^{-18}N/v,\quad v=\log N.} Retain \(K=\lceil100U^5\rceil,\ e=U^{-5}/1000,\ \rho_{\rm pin}=U^{-9.38},\ \omega_{\rm g}=U^{-11.5},\ \tau_{\rm main}=U^{-12.65}\), the cap \(\lfloor T/(UK^2)\rfloor\) and RG's raw physical subcolors. Require \(p_-\delta_->U^{-1},\ 1/c\le U^{23},\ 1/a_A\le U^8,\ Y\le U\) for the P inputs. Use the RG convention of suppressing the normal physical and normal slot factors, \textbf{not} shadows, on the extra relation. All other hypotheses on laws, admissibility, role counts, and raw disjointness persist. The stopped basic estimates, matching, and terminal comparisons are separate requirements.

\subsubsection*{1. Change the number of pilot copies}

Use \(\rho=1/h\) as before, but take \(q=2^L\) the least dyadic at least \(h^2 v\). The overload estimate in \hyperref[src:Clipped-pilot]{Clipped-pilot} after conditioning on up to two specified successful copies is now \FitDisplay{\exp(2\rho-9\rho^2 q)\le N^{-8}.} Use \(N^{-8}\) in place of \(e^{-8h}\) throughout that estimate: it is smaller than \(\rho/4\), and even \(1000U^{20}N^{-8}\) is below \(U^{-300}\). In particular no positive lower bound on the \textbf{individual} pilot expectation \(q p_e\) is required. The pre-trial comparison remains on products of true means. Keep the pilot clipping, conditional mean correction, and every alternating merge and its final thinning in \hyperref[src:Realized-layers]{Realized-layers}.

Here \(v\le N^{.00037}\) at the lower endpoint and above. For the same run length \(\ell=\lceil16 L h\log(16Lh)\rceil\), \FitDisplay{L+3\le U^{.03}N^{.0001},\qquad
 100(L+1)q(\ell+1)\le16\cdot10^6 h^3 v^{1.15}(\log U)^3
             \le U^{.64} N^{.00043}.} For instance \(L+3\le8(\log h+\log v)\), \(\ell+1\le1000 h(\log h+\log v)^2\), and \(\log h+\log v\le(\log U)v^{.05}\). For the last comparison use \(16\cdot10^6(\log U)^3<U^{.062}\) and \(1.15\cdot.00037<.00043\). The improved count is used for all layer reads, including the last layer. No path metric is iterated across layers.

\subsubsection*{2. The only two refinements of the drift calculation}

\textbf{Main messages.} For a traversal in \hyperref[src:Tree-messages]{Tree-messages} with at most two prescribed positions, at most two variable positions have a prescribed child. At most one variable position carries the secondary tag. Use local error \(U^{-11.4}\) at this union of at most three positions, and \(U^{-12.75}\) at all other variable positions. At a regular step there are at most the slot and an incoming physical factor. Including the transition and the ideal subtree coefficient of magnitude at most one, the range before division by \(N\) is at most \(X^3\le U^{.564}\). At an exceptional step the RG bound \(UX^5\le U^{1.94}\) suffices. The prescribed-child edge is charged at its variable parent once, not at every ancestor: the other future branches occur only through an ideal deterministic coefficient. Thus \FitDisplay{KU^{-12.75}+3U^{-11.4}<K\tau_{\rm main}.} This preserves the prefix mass, telescoping and actual-tag restoration of RG and \hyperref[src:Secondary-messages]{Secondary-messages} (SM). The continuation-one bound for all orders ignores future prescriptions, so needs only the single secondary exception.

\textbf{Other nonpins.} For terms with a \textbf{normal physical} factor \(E(u,y)\) averaging a new primary \(u\), the only relevant new primaries are nonmeetings. Indeed the exceptional-primary class in \hyperref[src:Old-primary]{Old-primary} is exactly the meetings. In the ordinary slot, internal edge and anchored-edge comparisons, their incidences are charged directly by the structural and actual basic bounds, not by averaging their primary law. A nonmeeting has at most one earlier direct neighbor. Thus in the RG count replace \(2X^4U^2\) by \(2X^4U<U^{1.76}\). This does not discard the meetings in the sampling law or upper charge test: (A) at a meeting and the later direct-predecessor averages can contain two or three direct factors, but their shadow is then the only possible nonraw address. As in RG such products have zero conditional overlap drift and no extra-relation omissions. Secondary and backup factors at the late attachment are raw as well. Guest-variable nonpin groups still cost at most \(100X^5\) after taking fixed-label factors outside. Consequently the range \(U^2\) suffices for all drift and extra-relation omission calculations in these nonpin groups, while \(U^{3.61}\) remains available for concentration, raw bias, and smaller-relation omissions. Uniform backup uses the separate \(U^4\) bound.

\subsubsection*{3. Public estimates}

Keep the initial \(P^2\) cut at \(U^{-15.4}\), including adjacency. Use the \hyperref[src:Original-hubs]{Original-hubs} scheduling and caps with \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{23.015}v,\quad
 D=\lceil100KvU^{18}\rceil\le U^{23.016}v,\\
 V_b=U^{18.25}N^{.00075},\qquad V=U^{23.25}N^{.00075},\\
 \varepsilon_0=U^{-13.57} N^{-.0002},\qquad
 \varepsilon_1=U^{-10.015}D^{-1}N^{-.0002},\\
 A=U^{14.23}N^{.00075},\qquad
 W=U^{10.67}D N^{.001},\qquad R_h=U^{16.3}N^{.00075}.
 \end{gathered}} As in RG the additions to each relation cost at most three times the read count divided by the corresponding threshold. The \(v^2\) factors in the two old stops fit. The original hub conditions \(B_0\le D,\ q_0<eD,\ D(q_0+2)<N,\ e^2T>4K^2,\ 40K^2T<\eta N/10\) hold; \(q_0+2U^{.2}q_0^2<\omega_{\rm g}N/10,\ 5V+q_0V_b<U^{-11.68}N\), the latter by \(36.25+.00112\cdot48+\log_U3<36.32\). The useful error ratios are \FitDisplay{W/N<U^{-14.248},\qquad AD/N<U^{-10.700},\qquad
 V^2/N\le U^{-1.428}.} Use \(23.016+10.67+.00137\cdot48-48=-14.24824\) and \(23.016+14.23+.00112\cdot48-48=-10.70024\).

Keep the RG per-exposure deviations, taking \(U^{-13}N^{-.0002}\) on regular message steps and \(U^{-12}N^{-.0002}\) on exceptional ones; the remaining choices before the \(N^{-.0002}\) factor are \(U^{-14.2}\) for pure direct means, \(U^{-12}\) on old and late one-variable means, \(U^{-10}\) on uniform backup, \(U^{-11.8}\) on other nonpins and \(U^{-9.8}\) on pins. The nonpin exponents exceed \(N^{.998}/U^{33}\) as before. For raw pins the \(U^2/N\) range, raw read count \(O(V)\) (even \(10^6V\)), and \(2(9.8+2)=23.6\) give exponent \(>N^{.999}/(U^{24} V)>N^{.01}\). At later stages retain the stopped \(U^4D/N\) variance proxy of \hyperref[src:Host-balls]{Host-balls}. By the read count and \(19.6+4+.64<24.5\) the exponent exceeds \(N^{.998}/(U^{24.5}D)>N^{.006}\). These powers suffice for all previous unions. The estimates concern the full prelisted families, not a conditional distribution given a future relation.

Initial nonpin bias still costs \(10^5 R U^{-15.4}\) with the respective ranges. For the drift \(800(L+1)R\varepsilon_0\), regular steps cost \(<U^{-12.96}\), exceptional ones \(<U^{-11.58}\), and the remaining \(R\le U^2\) calculations \(<U^{-11.528}\). The backup accuracy remains \(.01\). The pin drift requiring \(\varepsilon_1\) uses \(100X^3D\le U^{.573}D\) by RG, hence is below \(U^{-9.400}\); the product with the one raw direct tag has no drift. Terminal pins still use \(U^2\) with \(\varepsilon_0\).

For \hyperref[src:Weighted-erasure]{Weighted-erasure} use \(d_*=U^{-20}N^{-.001}\), final thresholds \(U^{-18}\). Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.08}\) and the second exponent exceeds \(N^{.0009}\). The two pin costs are bounded by \(10^5U^{1.1}(U^{-18}+AD/N)<U^{-9.58}\) and \(10^7 U^{12.2}V/N<U^{-12}\). For the main omissions \(100R[W+(K+20)V]/N\) is below \(U^{-13.67}\) and \(U^{-12.29}\) respectively; uniform backup pays \(100U^4(K+20)V/N<U^{-15}\). Other nonpins pay \(10^5(U^{3.61}V+U^2W)/N<U^{-12.22}\), and pure direct means pay only \(100UV/N\). The displayed errors with the accumulated deviations therefore retain all precisions of RG (including the pure direct \(U^{-14.1}\)), with §2's distribution among message steps. As before, use \hyperref[src:Ideal-pin]{Ideal-pin}'s deterministic normalization first.

\subsubsection*{4. Remaining uses of size}

The final independent old-label comparison keeps the same \(U^{-9}\) cost: \(10^4X^3U^2(U^{-11.66}+10^6Vv/N+W/N)<U^{-9.03}\). The independent smoothing exponent \(N/U^{40}\) suffices. Use \(B_0/N,K/T<U^{-24}\), \(8UK^2/T<U^{-18.95}\), so the weighted fixed-ball expression of \hyperref[src:Faster-hubs]{Faster-hubs} §3 is below \(U^{-16}\) and the separate per-step expression below \(U^{-15}\). In OP use \(3T|F|<U^{-17}N,\ 3(T/N)V(V+R_h)/N<U^{-19}\). The late-secondary centered exponent exceeds \(N^{.5}\) by \(24>14+2+2.4+5+6/257\). The unrestricted scaled grouped exponent \(N/(10^5U^{23})\) exceeds \(N^{.51}\).

The larger relation affects only the indicated normal factors. We have \(C_*\le10^3UV/a_A+10W<U^{-14.23}N\), so \(10^7U^6C_*/N<U^{-8.2}\); in (T2) use the full restored multiplier \(2UX^6\) as in \hyperref[src:Spokes-50]{Spokes-50}, giving \(10^4(2UX^6)W/N<\omega_{\rm g}/100\). Keep the extra normal losses integrated where required; a separate marked test may use \(10X U^{-14.2}\). The (DE) conditions with \(4V,4V,800V^2,V,4V\) hold because \(1604 V^2<p_-\delta_- N/1000,\ 48(.51-.00075)>23.25+1+5/257,\ 400Vv<cN\). The remaining Hall checks use \(4V+8V/\delta_-<N^{.7},\ 4V<a_A N/100,\ (16V+2)/(\delta_-N m_0^2)<\beta^2\) as before. All comparisons improve with \(N\). This is a geometry substitution only. \(\square\)
\subsection{Rare Unit Credits on the Actual Designated Positions}\label{src:Rare-endpoint-credits}
\noindent\emph{Archival source: }\nolinkurl{proof/Rare-endpoint-credits.md}\par\smallskip\noindent\emph{Rare unit credits on the actual designated positions}\par\smallskip
Use either row of \hyperref[src:Shorter-clocks]{Shorter-clocks}, the genuine hypotheses of the ordinary matching, its fractional and pressure inputs, and the marked-path construction of \hyperref[src:Path-tilt]{Path-tilt} §1 and \hyperref[src:Marked-A3-entry]{Marked-A3-entry}. The following additions are made \textbf{before} ordinary matching. They imply neither the raw fractional forecasts nor the one-sided losses on \(Q\); those need their own arguments. We use the notation of \hyperref[src:Endpoint-holes]{Endpoint-holes} (EH), with \(h_iN\le h_*N,\ h_*=4\cdot10^{-42}\) designated positions of a row \(i\in J_0,J_2\).

\subsubsection*{1. No heavy partner in the classified part}

For an ordinary slot \(u=(i,y)\) let \(b_y\in[0,1]\) be the initial fractional weight assigning a designated endpoint to that slot. In the following sum missing slots have weight zero: \(\sum_y b_y\le h_iN\). Use the actual post-deletion law, counting each endpoint only once. At each reached prefix with the slot active we require that its \textbf{classified} current weight differs from \(b_y\) by at most \(\beta_j q_y/8\), where \FitDisplay{q_y=b_y+10^{-43}.} This needs a sharper comparison than an arbitrary unit test. A contributing assignment has \(y\) at a designated endpoint. Its only neighbour is an ordinary position; no designated position has a primary or secondary attachment. Further, no anchor of this guest may be used as any ordinary label. Consequently every pair between \(u\) and another token in that assignment is globally light: by \hyperref[src:Global-links]{Global-links} §1 an incident heavy physical token would have its other end at a preplaced anchor of \(i\).

Follow the ignored-unit proof of \hyperref[src:Continuous-credits]{Continuous-credits} (CC) §2, dividing this classified test by \(q_y\). At an entrance its normalized value is below two. For outside-token masses \(z_a\) in these units, \FitDisplay{\sum z_a\le2B,\qquad
   \max z_a\le b_L/(S_jq_y).} By \hyperref[src:Marked-pairs]{Marked-pairs} (M), the variance in that round is at most \FitDisplay{\frac{\lambda}{S_j}
    (96 B b_L/q_y+16B^2 b_L)
       <112\lambda b_H/S_j .} Indeed \(q_y^{-1}\le10^{43}<B\) and \(B^2 b_L<b_H\). The jump \(2B b_L/(q_y S_j)\) is below \(2b_H/S_j\). The ignored drift is bounded by \(16\lambda(2b_H+B^2b_L)/S_j<48\lambda b_H/S_j\), using the same survival identity and the factor two on the normalized mass (the correction is nonnegative). All three bounds pay the same prefix tests as in Shorter-clocks: changing 40 to 48 in the negligible drift has no effect. This proves the claimed classified credit through first failure, without ever conditioning on the slot remaining active.

\subsubsection*{2. Weighted products with backward physical payments}

Fix the tested host \(x\) of A3. Prelist every combination needed for an eventually free \(x\), including every eligible one with \(x\) not preplaced in guest \(i\); a finally free site cannot have been preplaced. For each \(y\ne x\) where both tokens exist, let \(P_y(j)\) be the actual backward hole payment of \hyperref[src:Pair-vacancies]{Pair-vacancies} (PV) for \(xy\), and \(G_y(j)\) the constant \(b_y\) while the slot is active, changing on retirement to the indicator of an actual accepted designation there. In this section \(G_y\) is a credit, not a slot tag. The earlier estimate of PV yields \FitDisplay{\mathbb E_j P_y(j+1)\le P_y(j)+\lambda d_{xy},
  \qquad r_0< U^{-1.954},} where \(r_0\) is the initial payment and the sum of the fixed \(d_{xy}\)'s is at most \(2U^{-3.085}N\). Indeed \(r_0\le U^{-1.955}+S_J+2U^{-c}/.18+4B\lambda\) in the notation of Shorter-clocks.

An active slot's conditional expected change of \(G_y\) is the classified acceptance probability less \((1-s_j)b_y\). The entered credit and the usual isolated mark comparison therefore bound its absolute value by \FitDisplay{\lambda(3\beta_j+8B\lambda)q_y.} For a retired slot the change is zero. The pair \(xy,(i,y)\) is light because \(x\) is not preplaced in \(i\). Subtracting the two deterministic active next references \(r_{j+1}, b_y\) shows, as in PV §1, that the absolute conditional covariance costs at most \(\lambda b_L/S_j+32\lambda^2\); simultaneous changes from those references require joint retirement. If either token has already retired this covariance is zero. All actual payments and their means lie in \([0,1]\). Thus for \(P_yG_y\) the conditional upper drift is at most \(\lambda d_{xy}\), plus the displayed slot error when active, plus that covariance bound. This uses a product in the same round and the same matching; it is not a product of probabilities for a final chosen endpoint list.

Use also the signed singleton sum of \(G_y\) with any required frozen weights in \([0,1]\), including the raw neighbour indicators on \textbf{both} \(Q,Q^+\). The active support \(\sum_{y\ {\rm active}}q_y\) is at most \(5\cdot10^{-42} S_jN+10^{-488}N\) on the common good prefix event: the initial sum is below \(5\cdot10^{-42}N\), the expected next sum is \(s_j\) times the current one, and the CC discounted centered estimate applies to \(q_y/2\). For clarity take all these centered errors (including the undiscounted sum of the products) at \(10^{-488}N\) after restoring any factor two. For the products each coordinate has distinct tokens, and a change of outcome on one token affects at most one product by at most one. For the signed slot sum and active support use the same bounded slot weights. Thus the two-exposure argument of \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} (TS) applies directly with variance \(U^{5.61}N\) and jump \(U^{5.59}\) in divided units, including the auxiliary stop. Their Bernstein exponents exceed \(10^{650}\) since \(2912-5.61(224)-976-\log_{10}32>650\); the separate support-truncation tail and prefix unions fit as in Shorter-clocks.

The cumulative slot drift per \(N\), for either test, is below \FitDisplay{5\cdot10^{-42}(3U^{-c}/.18+8B\lambda)
 +10^{-488}(3J\lambda\max\beta_j+8JB\lambda^2)
           <10^{-493}.} The covariance sum per \(N\) is at most \(b_L/S_J+32J\lambda^2\), and the exceptional payment at most \(2J\lambda U^{-3.085}\). At the end the still-active slots, if charged by their frozen values, cost below \(2\cdot10^{-488}N\) by the support test and \(S_J\le U^{-c}\). Active physical tokens already count as holes, with \(r_J=1\). It follows that the signed accepted raw-row deviations from their own fractional sums are at most \(4\cdot10^{-486}N\), and the accepted designation count on normal physical holes is bounded above by \FitDisplay{(U^{-1.954}h_i+10^{-486})N .\quad\text{(1)}} The larger slack in (1) includes every preceding drift, centered sum and conversion expense.

\subsubsection*{3. The genuinely missed positions}

For completeness include a tighter upper on the number of designations in missed atoms. If \(C_A\le K\) is their number in an atom of this row before matching, give that atom token weight \(C_A/K\), total at most \(L=h_*N/K+2\). One can instead use the offset sets of \hyperref[src:Predictable-repair]{Predictable-repair}, each of size at most \(L\), then integrate. Take the active and signed centered tolerances \(t=10^{-485}N/K\) on each set. At a good entry, the total probability of incident bits is at most \(4\lambda L\); a proposal meets at most one such atom token. Thus the TS truncation of marked support at \(128\lambda L\) fails with probability at most \(\exp(-100\lambda L)\) per round (independent chord, unit jump). The same TS calculation gives variance at most \(600J\lambda B^2 L\), jump \(8B^2\); use the discounted support prefixes and the signed vacancy prefixes separately. Here \(\lambda L>10^{400}\) and both ratios \FitDisplay{\frac{10^{-970}N}{4800J\lambda B^2K h_*},\qquad
  \frac{10^{-485}N}{32 B^2K}} are \(>10^{95}\), using the order floor \(10^{2912}\), \(J\lambda<3\log U,\ K<U^{2.789},\ B<U^{2.791}\). This pays all the relevant bounded tests simultaneously.

The atom laws lose at most \(N^{-400}\) per atom under support deletion. Follow the frozen original unfilled amount on an active atom, actual vacancy after its retirement. Its absolute drift is at most \(3\lambda\beta_j+8B\lambda^2\) when active by the ordinary credit estimate. The active support is at most \(S_j L+t\) on the simultaneous good event. Summing as in §2 and charging still-active atoms at cost one gives the total number of missed endpoints at most \FitDisplay{K\{N^{-400}L+2t+S_JL+
       (3U^{-c}/.18+8B\lambda)L+
          (3J\lambda\max\beta_j+8JB\lambda^2)t\}
                    <4\cdot10^{-485}N .\quad\text{(2)}} This is a fixed-row statement, not a list selected after the matching. All centered comparisons include the first entered failure and use no success conditioning.

In particular each realized raw-row count after repair differs from the corresponding initial fractional count by at most \(5\cdot10^{-485}N\). Add the true exceptional degree allowance \(2U^{-3.085}N\) of EH for nonnormal edges outside \(Q^+\). Repairs do not create a normal hole, and newly inserted endpoints are covered by (2). Thus (1) yields \FitDisplay{|N_{H_A\setminus Q^+}(x)\cap A_i|<10^{-478}N .} Both raw fractional estimates, the role of the density shift, and the \textbf{lower} loss on \(Q\) still have to be checked separately. \(\square\)
\subsection{Signed Accuracy for Rare Marked Slots}\label{src:Rare-marked-slots}
\noindent\emph{Archival source: }\nolinkurl{proof/Rare-marked-slots.md}\par\smallskip\noindent\emph{Signed accuracy for rare marked slots}\par\smallskip
Use the same matching law, schedule and first-crossing conditions as \hyperref[src:Low-height-credits]{Low-height-credits} and \hyperref[src:Lower-order-lists]{Lower-order-lists}, \(x=8,9\), \(U=10^{224}\). All true entry, exposure, higher-list, reserve and endgame obligations remain separate. Here we give a sharper \textbf{accepted} comparison in the ordinary matching, before any repair.

A fixed test uses at most \(N\) distinct slot tokens. Each such token pays a fixed amount in \([0,1]\) if accepted, allowed to depend on the accepting assignment, and zero otherwise. For example this includes either nonnegative marked test in \hyperref[src:Paired-bulk]{Paired-bulk} §4 after the raw coefficients have been fixed. Put \(c_f\) equal to the total payment on assignment \(f\); thus \(0\le c_f\le B\). Write \FitDisplay{H_j=\sum_{f\ {\rm active}} w_f(j)c_f,\qquad
 A_j=\text{payment accepted before round }j,\qquad A_0=0} using the \textbf{actual} weights after the negligible preliminary deletion. For each of at most \(N^{150}\) such tests, suppose \(H_0\le10^{-82}N\). We claim, simultaneously on the same successful prefixes after adding events of negligible total cost, \FitDisplay{|A_J-H_0| <10^{-891}N.\quad\text{(1)}} The point is to pay the usual contraction error on the active assignment mass carrying the mark, not on the number of available slot tokens. This is not inferred from a small \textbf{realized} number of marks.

\subsubsection*{1. Two conditional means}

Use \(s_j=S_{j+1}/S_j\), \(\lambda\) for the ordinary mark rate, and the exact ordinary weight inflation \(s_j^{1-|f|}\). At an entered round the sum \(H_j\le2N\) by the degree bound. Compute the next value including the entire round that might fail. For each \(f\), survival of all its tokens has probability \(s_j^{|f|}\) times a factor in \([1,1+d_j]\), where \FitDisplay{d_j=8\lambda(2b_H+B^2b_L)/S_j .} Indeed in the product of individual probabilities each proposal \(g\) meeting \(k\ge2\) of the tokens contributes its nonmark factor \(k\) times rather than once. The correction to the logarithm is at most \(2\lambda\sum_g\binom{k}{2}w_g(j)\); the independent extra coins are already exact. Use the actual entered pair ceilings, with at most two global heavy pairs \textbf{in this assignment}, and exponentiate. Thus \FitDisplay{\left|\mathbf E_j H_{j+1}-s_jH_j\right|\le d_jH_j,\qquad
 \left|\mathbf E_j(A_{j+1}-A_j)-\lambda H_j\right|
                                    \le 2\lambda^2 B H_j .} For the latter inequality a marked proposal can lose acceptance only to another incident mark, whose total probability through its tokens is at most \(2\lambda B\). No independence of the accepted indicators is asserted.

\subsubsection*{2. Prefix errors}

For \(H_{j+1}\), write \(D_u=\sum_{f\ni u}w_f(j)c_f\) over active proposals. Then \(D_u\le2B\) and \(\sum_u D_u\le B H_j\). Changing a proposed mark \(g\) can alter survival only via its own tokens. Even including the next inflation, the change is at most \(L_g=2\sum_{u\in g}D_u\le4B^2\); the corresponding extra coin has the singleton version. Hence, summing over bits with their entered probabilities \(p_g\), \FitDisplay{\sum_g p_g L_g\le 8\lambda B H_j\le16\lambda B N .} This is a pathwise bound for the round's independent-bit Doob exposure. Its variance is at most \(64\lambda B^3 N\). For each endpoint \(k\le J\) concatenate the centered differences for \(j<k\) with deterministic multipliers \(S_k/S_{j+1}\le1\), stopping after the first entered failure. The variance is \(<U^{14.29}N\) and jumps are \(<U^{10.03}\). At tolerance \(\epsilon N=U^{-4.60}N\) the exponent exceeds \(N/U^{23.55}>N^{.12}\). For the cumulative accepted payments use \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} §§1--2 on these same slot tests: only the accepting proposal pays and the actual support and changes satisfy exactly its bounds. The variance \(<U^{10.06}N\) and the same jump bound more than suffice at \(\epsilon N\); include the auxiliary truncation failure separately. This proves the two simultaneous centered estimates by the polynomial union under the original law.

\subsubsection*{3. Telescoping}

Write \(D=\sum_{j<J}d_j/s_j\). Reciprocal telescoping as in \hyperref[src:Continuous-credits]{Continuous-credits} gives \FitDisplay{D\le16(2b_H+B^2 b_L)/S_J<U^{-3.70},
 \qquad
 h=H_0+\epsilon N/S_J\le2\cdot10^{-82}N .} Indeed the worse exponents for these two comparisons use, respectively, \(7.35-3.621=3.729\) and \(4.60-4.031=.569\). Along every successful prefix, \FitDisplay{H_k/S_k\le h+\sum_{j<k}(d_j/s_j) H_j/S_j
                   \le h\exp(D)\le2h.} This induction uses the centered discounted bound at \textbf{each} reached endpoint, not absolute sums of separate one-step errors.

Finally \(A_j+H_j\) has drift bounded in absolute value by \((\lambda\beta_j+d_j+2B\lambda^2)H_j\). For the centered \(H\) errors in this last sum one can use the same exposure of §2 with all multipliers equal to one (add this one test). Subtract \(H_J\) at the end. With \(\sum_j\lambda S_j^{.18}\le1/.18\) and \(\sum_j\lambda S_j\le1\), this gives \FitDisplay{|A_J-H_0|
 \le 2\epsilon N+ 2h\left(S_J+\beta_0/.18+D+2B\lambda\right)
 <10^{-891}N,} since \(S_J\le U^{-3.62}\), \(\beta_0\le U^{-3.65}\) and \(2B\lambda\le2U^{-4.154}\). This proves (1). The later payment of a missed endpoint requires a separate bound; it is not an accepted mark of this process. \(\square\)
\subsection{An Upper Test for Rare Physical Spending in the Ordinary Matching}\label{src:Rare-physical-spending}
\noindent\emph{Archival source: }\nolinkurl{proof/Rare-physical-spending.md}\par\smallskip\noindent\emph{An upper test for rare physical spending in the ordinary matching}\par\smallskip
Use the entered law and \(x=6\) parameters of \hyperref[src:Matching-six]{Matching-six}, including \(B<U^{4.131}\), \(N\ge U^{20}\), \(U=10^{224}\), and its genuine unit and higher-list caps. Keep all proofs of initial pressure, available colors and the actual backup separate. This is a \textbf{pre-repair upper count} for accepted assignments.

Prelist at most \(N^{150}\) tests. Each test pays an amount in \([0,1]\) on a set of at most \(N\) distinct physical tokens through a specified type of accepted ordinary assignment. For example, count accepted secondary edges at one fixed host \(x\) whose receiving ordinary position in its guest is special. The type of the accepting assignment can decide the contribution at a token; this is exactly the genuine one-token support accepted-payment comparison. Let \(c_f\) be the sum of these contributions on assignment \(f\); it satisfies \(0\le c_f\le B\). Set \FitDisplay{H_j=\sum_{f\ {\rm active}}w_f(j)c_f,\qquad
 A_j=\text{accepted charge before round }j,\qquad A_0=0 .} Assume \(H_0\le10^{-765}N\) for the actual initial law. For the special edge example, this follows if each fixed secondary \textbf{host label} has at most \(2\zeta N\) such links, the raw secondary color has degree at most \(2N/Y\) at \(x\), and the genuine point upper bound is \(2YX^3/N\). Their product gives \(H_0\le8X^3\zeta N<10^{-765}N\) for \(X=8.5\cdot10^{41}\), \(w\ge4\) and \(\zeta=10^4U^{-w}\). The host cap here is across guests, not per separate vertex with the same host label.

Use \hyperref[src:Rare-marked-slots]{Rare-marked-slots} §§1--2 with these actual token payments. The same survival proof at an entered round gives \FitDisplay{\mathbf E_jH_{j+1}\le(s_j+d_j)H_j,\qquad
 d_j=8\lambda(2b_H+B^2b_L)/S_j .} In this application \(d_j<\lambda/2\). Since \(s_j=1-\lambda(1+\beta_j)\), the conditional drift is nonpositive. Also the conditional mean of the accepted increment is at most \(\lambda H_j\). No individual acceptance independence is used.

At a good entrance \(H_j\le2N\), by the at-most-\(N\) support and the unit upper degree. The same raw-mark and extra-coin Doob calculation therefore bounds the per-round variance for \(H_{j+1}\) by \(64\lambda B^3N\) and the jump by \(4B^2\). Concatenate the \textbf{undiscounted} centered increments through every reached prefix and include the first entered failure, as usual. The full variance is \(64J\lambda B^3N<U^{12.43}N\). In the same stopped run use Thin-signed-exposure on the actual accepted increments at these physical tokens (only a genuine accepted assignment pays), with its larger variance and jump bounds \(U^{10.06}N,U^{10.03}\). With \(t=10^{-750}N\) even the worse of these two Bernstein exponents exceeds \(N/10^{4286}\). This pays all prefixes and tests under \(N\ge U^{20}\); include the auxiliary truncation probability of the accepted test separately. The bound is under the original conditional bit law, not conditioned on the eventual avoidance of a crossing.

On the resulting event \(H_j\le H_0+t<2t\) at every entered round, by its nonpositive drift. Consequently \FitDisplay{A_J\le t+2tJ\lambda<10^{-735}N} using \(J\lambda<U^{.02}\). Nonnegative preliminary deletion only helps the starting mass bound. Additional special charges from earlier stages and actual backup placements are not accepted marks in this test and must be paid separately.
\subsection{The Actual Lower Marked Row at Height}\label{src:Raw-lower-123}
\noindent\emph{Archival source: }\nolinkurl{proof/Raw-lower-123.md}\par\smallskip\noindent\emph{The actual lower marked row at height \(12.3\)}\par\smallskip
Keep the truthful auxiliary, geometric, unweighted and weighted pretests of \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} (ERL), the actual chronology and guards of Predictable-repair and Witnessed-repairs, and the paired stock of \hyperref[src:Inhomogeneous-paired-entry]{Inhomogeneous-paired-entry}. This is \textbf{only} the earlier-accepted/ordinary-backup payment on the lower A3 row, not a true upper A3 claim, an unfiltered raw-degree comparison, a mixed A1 lower theorem, or a bulk supply argument. Require the separately assured real signed, entered matching, pre-deletion message and missed-atom laws at \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{12.3}\le N\le 10^{8100},\quad
 x=4.60,\quad T=U^{-x}N/\log N,\quad w=2.66,\\
 K<U^{2.669},\quad B<U^{2.671},\quad
 \zeta=10^4 U^{-w}=10^{-591.84},\quad
 \nu=U^{-1.985},\quad d=1.955,\quad
 X=8.5\cdot10^{41},\quad Y=10^{85}.
 \end{gathered}} In the P clock use \(\ell=U^{-7.9}\), \(\beta_j=U^{-2.00}S_j^{-.82}\), \(S_J^{-1}<U^{2.001}\), \(S_J\le U^{-2.00}\) and \(J\ell<U^{.020}\) (with the true \(J\ell<3\log U\)). Thus the clock invariants \(\beta_0,S_J\le\nu U^{-.015},\ \min S_j\ge U^{-2.22}\), \(\max\beta_j<U^{-.15}\) of ERL still hold. This argument uses the actual unnormalized physical backup offers at distinct addresses, not a redraw after the endpoints were chosen.

\subsubsection*{1. Public tests and real missed endpoints}

Keep ERL's fixed reference side/mate conventions and its (A) with and without the preliminary normalized backup slot of the repair guest, against up to three distinct nonhub physical auxiliary centers. Require its real designated one-position bound \(2G_i(t)/N\): then each prelisted marked array restricted to the actual accepted endpoint set \(A_i^0\) still has real upper (B), \(5h_*N\), with \(h_*=4\cdot10^{-42}\). The raw probe subcolors are the genuine fixed-probability ones; their upper tests and all marked scalar forecasts respect their actual address restrictions even if \(Q\)'s raw physical probability varies in the deterministic band of Inhomogeneous-paired-entry. The signed test uses error at most \(XY^3\nu N<10^{-147}N\) on this normalized array; it is not conditioned on the later-chosen \(A_i^0\).

The actual ERL rare unit-cardinality proof in its §2 still gives \(<4\cdot10^{-477}N\) missed endpoints on any fixed row by the same offsets of mass \(L=h_*N/K+2\) and centered tolerance \(10^{-477}N/K\). At the new floor the variance exponent \FitDisplay{\frac{10^{-954}N}{4800 J\ell B^2K h_*}} exceeds \(10^{41}\); the jump exponent exceeds \(10^{480}\), and \(\ell L>10^{346}\). The same active-support weighting works: \(L(3\beta_0/.18+8B\ell)\) and \(S_JL\) are smaller than the prior centered threshold, since \(h_*U^{-2}<10^{-489}\). This is the proof on original support tokens, not a test chosen after repair. A separately stronger rare missed bound also suffices, without using this weaker numerical version.

\subsubsection*{2. Charge the earlier secondary on the actual row}

Fix an eligible tested host \(x\) in the path row \(i\). Require that the pre-repair actual raw spending there (skeleton, original direct edges, and incurred accepted-secondary cost) is at most \(10^{-486}N\). The accepted-secondary part may use the independent real companion upper for this new BI stock: a matching proof of that cost, not its initial expectation alone, is needed. Ordinary normal accepted edges never lie in their raw \(Q\). Edges to endpoints backed during repairs cost at most the missed number of §1. For the rest, test only \(t\in A_i^0\), a set now fixed before the repair trials, and use the same four directions as ERL §3.

In direction 2 the earlier \(t\) is a \textbf{secondary} of a repair in another row, and is already present. It costs nothing to test which of its actual labels belongs to \(A_i^0\); do not test the whole degree of \(x\). Only the at most \(h_*N\) allowed labels of \(A_i^0\) are possible, and at each such label there are at most \(3\zeta N\) true secondary links. Charge the prospective hit at \(x\) at the start of its atom. If the secondary carries no ordinary parent factor, its conditional point bound is \(2XY/N\). Otherwise the PR extra-probe test at its ordinary parent integrates out the extra backup physical price with factor at most four, so the atom-start point bound is \(8XY/N\). (There is at most one secondary attachment per atom.) Thus this compensator is at most \FitDisplay{24XY\zeta h_*N<10^{-504}N.} Use the same unit/injective atom chord as for a parent edge. This retains the actual accepted endpoint qualification and never assumes independence between that row and the earlier secondary placements. It replaces the unfiltered \(12XY\zeta N\), which need not fit now.

For the other directions keep the true, already proved ERL conditional estimates. In direction 1 (earlier primary \(t\)) keep the \textbf{fixed} \((t,x)\) weights normalized by \(X\), support \(750N/X+2\), and signed tolerance \(\nu N/X\) before multiplying back. The centered variance exponent is \(>10^{610}\) using the same unit/offset proof. The close case still uses the actual \(|Q_1(x)|\le U^{-1.98}N\) and unweighted \(400N\) first-position cap; its total cost \(800XY\nu|Q_1(x)|\) is already negligible. Direction 3 uses the two actual nonclashing probe factors at the later \(t\). Direction 4 uses the extra prospective edge to \(x\) at its parent \(t\), then the remaining child point price, first conditioning at that parent and then integrating back to atom start with the true weighted missed bound. Their respective compensators per \(N\) are \FitDisplay{7500h_*\nu<10^{-482},\qquad
  10h_*(\nu+2U^{-d})<10^{-478},\qquad
  20\cdot10^4 h_*\nu<10^{-480}.}

For actual probe-center and bad-guest exclusions it suffices here to have a fixed family at most \(U^{-2.75}N\) after adding the own row, all common-hub guests and the weak guest-only relation of (A), with the separate true fixed-family unary errors at most \(U^{-2.25}N\). Use ERL §3's argument with its actual one-direct nonmeeting first-child bound and the limited two-direct meeting mass. The full new/existing exceptional-guest compensator per \(N\) is \(<10^{-483}\), since it is bounded by \(10^5 XY U^{-2.75}+O(U^{-2.25})+3\zeta\). This now only needs a chord threshold \(10^{-480}N\) on the exceptional families, not \(10^{-490}N\). Hubs of the path row that interfere with auxiliary centers have the same parent-first and reached-child counts as ERL. Here \(q_0\le U^{4.625}\); both \(6q_0KXY^2\) and \(6q_0\zeta XY^2\) are \(\ll10^{-490}N\), and fixed-secondary cases cost at most \(3\zeta N\). None of these exclusions changes the count of qualified good repair opportunities.

Apply the actual step and atom chords at \(10^{-474}N\) for the main families, with the stated tighter exceptional bounds. At the floor even a jump \(10T\) gives \(10^{-480}N/(10T)>10^{548}\), so all the stopped thresholds pay their finite unions, including the crossing round. Thus, summing the earlier spending, genuinely missed endpoints, these repair directions and separate exceptions, \FitDisplay{|N_{Q\setminus H_A}(x)\cap A_i|<10^{-473}N .} No conclusion about raw repair incidence on the whole physical row is used or asserted.

The \textbf{separate} A4 larger-group budget remains ample if its independently proved actual accepted and repaired column errors are each at most \(10^{-524}N\), instead of \(10^{-530}N\), since the true minimum larger-group bank \(\Gamma\sigma_{0,-}\lambda_-\delta_-^2 N/100\) is at least \(4\cdot10^{-516}N\) and all prior fractional and exact-index tests stay as before. The actual J1 \(10^{-665}N\) allowances and its unrestricted future-mate tests are unchanged. This numerical observation does not prove either marked column estimate. \(\square\)
\subsection{Slot Witnesses on the Raw Physical Repairs}\label{src:Raw-slot-witness}
\noindent\emph{Archival source: }\nolinkurl{proof/Raw-slot-witness.md}\par\smallskip\noindent\emph{Slot witnesses on the raw physical repairs}\par\smallskip
This is the height-fifteen version of \hyperref[src:Witnessed-repairs]{Witnessed-repairs} (WR), for the actual masked lower tests. Use all WR's hypotheses with the substitutions of \hyperref[src:Larger-allowance]{Larger-allowance} and \hyperref[src:Companion-height-fifteen]{Companion-height-fifteen}. In particular use \FitDisplay{U=10^{224},\quad U^{15}\le N\le10^{8100},\quad
 5.52\le x\le5.95,\quad 3.07\le w\le3.13,\quad
 K<U^{3.139},\quad X=8.5\cdot10^{41},\quad Y\le10^{85},
 \quad \nu=U^{-2.425},\quad d=2.395 .} Take \(a_A=10^{-529}\) and retain the same exact raw mask, pairing and witness laws. Require the actual optional-slot and primary estimates of WR and its prerequisites, the same prescribed opportunities with true charges, the signed, support and missed-atom conclusions and the separate clock conditions. Use \(|Q_1(y)|/N\le U^{-2.90}\) for the larger relation and \(10U^{-6}N\) for the initial sparse costs apart from the separate secondary and anchor payments. The proof does not assert these exposure or matching hypotheses.

The weighted receiver calculation through WR (1) still works: \(400XYU^{-2.90}<10^{-515}\), \(96XY^2K/T<1,\ XY^2(3\nu+4U^{-d})<1/4\), \(2.2\cdot10^5\nu<.042U^{-d}\). Its two exponents exceed \(N^{.55}\) since \FitDisplay{.45(15)>2.425+3.139+.188+2(.38),\qquad .45(15)>2.395+3.14 .} In particular both the atom-start and step comparisons below are on entered histories and include a possible first crossing. They do not condition on a subsequent successful repair.

\subsubsection*{1. Prelist the mixed upper supports}

Fix a retained actual reference test with \(k\ge1\) distinct physical requirements and \(s\le4-k\) effective free-row requirements. For one specified physical factor \(yt\), use WR's variable reference side and other \(h=k-1\) physical requirements \(R(t)\), also allowing \(h=0\). Multiply \(R\) by the indicators that all the required row masks are \textbf{raw} free at their specified labels, either \(t\) or its designated mate. Call the resulting indicator \(R_*(t)\). Use one bit for a double-sided condition in a \(J_0\) row and only the actual distinct free rows, as in \hyperref[src:Masked-relative-paired-entry]{Masked-relative-paired-entry}. Set \FitDisplay{u=\prod_{i\in T}u_i,\qquad b=p^h u,\qquad
 B_*=\Gamma p_-^{h+1}u/10^3,\quad \Gamma=10^{-343}.} These are positive-forecast comparisons; impossible statuses are excluded as before. We prove a total loss at most \(B_*N\) for the chosen factor under its other raw conditions. This budget is measured at the actual \(u\), not at a fictitious product with additional masks.

For the extra centers of WR (2) including all its distinct-address provisos, prelist \FitDisplay{\sum_t R_*(t)\prod_j Z^0(b_j,t)\le 8bN.\quad\text{(1)}} This is enough even if the later repair guest is one of the test rows. The displayed products contain no guest slot color, only independent raw free masks and physical bits. The later slot tag will simply be bounded by \(X\), not resampled or averaged against a mask. On either reference half the summands range in \([0,Y^3]\), are independent over indices, and their means are at most \(p^h\prod_i(u_i+a_A)<1.01b\). Index exclusions are as in WR, with constant exceptional terms at most \(6Y^3\). The same chord pays every list: indeed \(b\ge p_-^3,\ bN/Y^3>N^{.8}\). Include the ordinary unpaired test by splitting into its two fixed halves, with the singleton separate. The number of lists still has a fixed polynomial bound, with at most three mask or physical companion specifications.

For a preassigned first-position primary of image \(t\) recompute WR (3) with \(R_*(t)\). Off the larger ball use the same weighted \(750N\) estimate at \(t,y\) and then (1) with extra center \(y\); inside use the separate \(400XY|Q_1(y)|N\) bound, which is below \(bN^2\). The resulting sum is at most \(10^4 bN^2\). As before divide the contribution of each atom by \(10^4 b N\) and use deterministic translated unit tests: the coefficients are at most \(4KXY/(10^4 bN)<1\), their sum at most \(N\), and the number of supports of size at most \(N\) needed per list is at most \(2N^2+1\). The raw masks and all primary images are known at this stage. This proves the same bound times \(\nu\) on missed atoms.

\subsubsection*{2. Actual losses}

For the steps and atom-start argument of WR §2, insert \(R_*\) in place of \(R\). The four nonexceptional compensators divided by \(N\) are bounded by \FitDisplay{2\cdot10^4 b\nu,\qquad 48b XY\zeta,\qquad
  16Xb(\nu+2U^{-d}),\qquad 32\cdot10^4 Xb\nu .\quad\text{(2)}} The first bound is the missed-primary test of §1. The second is for a secondary image \(t\) earlier than the new position at \(y\): (1) gives at most \(8bN/Y\) possible images with the backup color to \(y\), with at most \(3\zeta N\) links each, and step probability at most \(2XY^2/N\). For the third, \(y\) is earlier and the later position is assigned \(t\); use (1) with all earlier contacts and the pointwise slot bound. For the fourth, integrate the ordinary parent at \(t\) of the later position at \(y\), with (1) and the same guard as WR, before using the weighted missed estimate of WR (1) at the atom's start. This is a unit jump by injectivity. These bounds do not require the mask to be independent of the guest or the entered histories.

All four terms of (2) are below \(B_*/10^4\). For example after division by \(b\) the required comparison is to \(\Gamma p_-(p_-/p)^h/10^7\); even at \(h=3\) this exceeds \(10^{-439}\), whereas the largest of the displayed coefficients of \(b\) is below \(10^{-491}\). The bad-parent compensator \(6hKXY^2/N\) is also below \(B_*/10^4\). At the earlier-contact exceptions still pay all cases with \(y\) itself secondary as well as those with another earlier secondary at a conflicting center; the total deterministic bill is \(3(h+1)\zeta N\). The fixed masks add \textbf{no} such physical center. Apply the same respective unit-jump chords at thresholds \(B_*N/40\); the simultaneous error is negligible since \(B_*\ge\Gamma p_-^4/10^3>10^{-682}\).

Include the earlier sparse losses, the anchor incidences \(3\zeta N\) and the actual accepted receivers from Companion-height-fifteen. Without any slot filtering the latter cost at most \(3.3\cdot10^{-556}N\) at \(h=0\), \(10^{-634}N\) at \(h=1\), and \(10^{-700}N\) at \(h\ge2\). The smallest \(B_*\) at \(h=0\) is \(1.4\cdot10^{-551}\); at \(h=1\) it is above \(10^{-595}\). Also \(3(h+2)\zeta < B_*/4\), even at \(w=3.07,h=3\). Thus the total actual loss is below \(B_*N\). In particular for the unfiltered degree comparison the directly charged bound is \FitDisplay{10U^{-6}+3\zeta+3.3\cdot10^{-556}+2\nu+2U^{-d}<10^{-535}.} The immutable half is unaffected. For the retained \(J_1\) marked repair keep the last section of WR: \(8\cdot10^{-224}\nu<10^{-766}\) gives a charge below \(10^{-760}N\); use the original unfiltered row and column payments at \(\nu,2U^{-d}\) on the larger groups. Their signed and fractional parts, and every ordinary-hole and trim comparison, remain separate. \(\square\)
\subsection{Keep the Shadow at Raw Spokes}\label{src:Raw-spoke-geometry}
\noindent\emph{Archival source: }\nolinkurl{proof/Raw-spoke-geometry.md}\par\smallskip\noindent\emph{Keep the shadow at raw spokes}\par\smallskip
This is a geometry refinement of \hyperref[src:Secondary-messages]{Secondary-messages} (SM), \hyperref[src:Faster-hubs]{Faster-hubs} (FH) and \hyperref[src:Original-hubs]{Original-hubs} (OH), conditional on the same entry kernels, role bounds, colors, pressure and endgame hypotheses. Use \FitDisplay{U\ge10^{265},\quad X,h\le U^{.19},\quad N\ge U^{50},
 \quad \xi=U^{-19},\quad T=\xi N/\log N,\quad K=\lceil100U^5\rceil,
 \qquad p_-\delta_->U^{-1}\ \text{in P}.} Use the stricter link cap \(\lfloor T/(UK^2)\rfloor\) from FH. Retain \(\omega_{\rm g}=U^{-11.5},\ \tau_{\rm main}=U^{-12.65}\); use \(\rho_{\rm pin}=U^{-9.38}\). All direct, secondary and backup \textbf{physical} tags are subcolors of the independent physical protections as in \hyperref[src:Mutable-Q]{Mutable-Q} and \hyperref[src:Mutable-S]{Mutable-S}. This fact matters: the argument is not for an arbitrary coloring conditional on the winning pins.

\subsubsection*{1. The two relations do different jobs}

Keep the two-tier projection \hyperref[src:Tiered-projection]{Tiered-projection} (TP), but on the extra relation \(Q_1\) zero only the \textbf{normal physical and normal slot} factors \(E,G_i\); do not zero the shadow \(U_i\) on that account. All original \(Q_0\) prohibitions, actual availability, occupied-slot and paid-edge rules remain. This change is made before old and new placements and does not reassign any color.

Here is the reason for the change and the corresponding range calculation.

\begin{itemize}
\tightlist
\item
  A normalized pin at the slot \((i,u)\) multiplied by a direct tag at \(uy\) has the latter known from the initial raw bits and subdivisions. The raw average is unchanged: \(i,y\) are nonadjacent, so \(uy\) is not a physical protection needed at this slot. At all later exposures the product is linear in a single predicted pin, with the direct tag fixed. It has \textbf{no overlap drift}, including at final thinning. This is the predecessor comparison multiplied by \(U_i(y)\) in TP §5; it needs \(i,y\) far only in \(Q_0\). The earlier pointwise range \(U^{1.1}D\), stopped auxiliary tests and charged old erasures still apply. This explains why a \(Q_1\) shadow deletion is unnecessary.
\item
  For the nonterminal pin products still needing the \(Q_1\) estimate, use \(U^{.60}D\) as pointwise range in the overlap drift. At a single hub the pin normalization leaves at most \(D\), and at most \(X^2\) in conditional densities and \(X\) for the normal physical tag. At an incoming target, \hyperref[src:Weighted-erasure]{Weighted-erasure} §1 bounds the structural coefficient at each hub by \(100s_j\), with \(\sum_{j\in i}s_j\le N\); the primary and slot modifiers cost at most \(X^2\). Even \(100X^3\le U^{.60}\). These are the only two affected comparisons in TP §5: a normal slot guards the first and a normal physical pair the second. As there, terminal pin tests use \(Q_0\) and range \(U^2\).
\item
  Keep the range \(U^{3.61}\) for concentration in SM's other nonpin averages. With \textbf{three direct tags} the anchor-variable list has only its one shadow as a possible nonraw tag, so it has no realized drift. It also has no \(Q_1\) changes. This includes a direct factor at a predecessor whose own placement law has two earlier direct factors. For lists with an additional \textbf{normal physical} tag, two direct tags, the shadow and the remaining coefficient cost at most \(2X^4U^2\le U^{2.77}\) together, by the same address count as SM. Fewer direct factors or a raw multiplier of modulus one fit this bound. A guest-variable group actually has at most two slot factors, \(10N\) mass on the \(N^{-2}\) scale and up to \(X^3\) in coefficients. Physical tags at fixed labels do not vary with the guest; keep these factors outside the public test. Thus the \(U^{2.77}\) allowance suffices for all other nonpin \textbf{drifts and \(Q_1\) changes} in this class. In particular when testing an old direct mean by itself the physical tag is raw and has zero drift. Initial raw-bias estimates may still use the old larger ranges; nonadjacency supplies the disjointness for incident raw multipliers throughout.
\item
  In the ordinary message test with at most two prescriptions, there are at most four normal factors (a slot, one incoming edge and up to two specified-child edges). Including the transition, the range is \(X^5\le U^{.95}\) except at the special position with the additional secondary tag, where the range is at most \(U^{1.95}\). There is at most \textbf{one} such variable step per atom. If that position itself is specified, its tag was restored in (S1) of SM and it is not a variable step. Use local errors \(U^{-12.75}\) and \(U^{-12.1}\) respectively. Their sum over any traversal is at most \(KU^{-12.75}+U^{-12.1}<K\tau_{\rm main}\). Consequently every prefix mass in \hyperref[src:Tree-messages]{Tree-messages} §2 is at most \(\exp(K\tau_{\rm main})\), the telescoping error is at most \(2K\tau_{\rm main}\), and all conclusions of SM §1, including normalization and the unrestricted upper estimate, are unchanged. No single large error is charged once per vertex.
\end{itemize}

\subsubsection*{2. Exposure and old positions}

Now \(v=\log N\le N^{.00035}\) already at \(10^{13250}\). Use \FitDisplay{q_0=3N/T,\quad B_0\le U^{24.015}v,\quad D\le U^{24.016}v,\qquad
 V_b=U^{19.25}N^{.0007},\quad V=U^{24.25}N^{.0007}.} The branch-first proof retains \(q_0<eD,\ D(q_0+2)<N,\ 40K^2T<\eta N/10,\ e^2T>4K^2\). Its two occupancy stops fit by \(v^2\le N^{.0007}\). The sorted smaller-occupancy loss \(q_0+2U^{.2}q_0^2<\omega_{\rm g}N/10\) holds, and \(5V+q_0V_b<U^{-11.68}N\) follows from \(38.25+.00105\cdot50+\log_U3-50<-11.68\).

Use initial \(P^2\) threshold \(U^{-15.4}\), and \FitDisplay{\varepsilon_0=U^{-14.34}N^{-.0002},\qquad
 \varepsilon_1=U^{-10.06}D^{-1}N^{-.0002}.} Keep the pilot and layer algorithm unchanged. The read estimate improves to \FitDisplay{100(L+1)q(\ell+1)\le U^{.82}N^{.00041},} since \(16\cdot10^6(\log U)^3<U^{.06}\), \(h^4\le U^{.76}\) and \(1.15\cdot.00035<.00041\). Keep \(L+3\le U^{.03}N^{.0001}\). As in FH this permits \FitDisplay{A=U^{15.18}N^{.0007},\quad W=U^{10.89}D N^{.001},
                       \quad R_h=U^{16.3}N^{.0007}.} Indeed the respective realized additions cost at most three times the read estimate divided by \(\varepsilon_j\), and the initial host-host contribution is at most \(4U^{15.4}\). Initial bipartite adjacency is charged by the actual hub caps. In particular \FitDisplay{W/N\le U^{-15.026},\qquad AD/N\le U^{-10.751},
                            \qquad V^2/N\le U^{-1.43}.\quad\text{(RS1)}} For the first two use \(24.016+10.89+.00135\cdot50-50=-15.0265\) and \(24.016+15.18+.00105\cdot50-50=-10.7515\).

Use SM's per-exposure tolerances with one adjustment: for the ordinary steps without secondary tag use \(U^{-13}N^{-.0002}\), with it \(U^{-12.35}N^{-.0002}\). The old-primary one-normal-tag and LS means can use \(U^{-12}N^{-.0002}\), requiring final accuracy \(\omega_{\rm g}\). Keep the separate \(U^{-14.2}N^{-.0002}\) for pure direct means. For uniform backup, remaining nonpins and pins use \(U^{-10},U^{-11.8},U^{-9.8}\), respectively, times \(N^{-.0002}\). The raw/nonpin exponents still exceed \(N^{.998}/U^{33}\); for raw pins use \(N^{.999}/(U^{25}V)>N^{.01}\) and for later pins use \(N^{.998}/(U^{24.7}D)>N^{.02}\). The last checks use \(50(.999-.0007-.01)>49.25\) and \(50(.998-.00035-.02)>48.716\). Thus the original unions are valid.

The initial nonpin bias is at most \(10^5 R U^{-15.4}\) with the applicable ranges in §1. Charge \(800(L+1)\varepsilon_0 R\) only for products with at least two nonraw addresses. With \(R=U^{2.77}\) this is \(<U^{-11.528}\), and with \(R=U^{.95},U^{1.95}\) it is \(<U^{-13.34},U^{-12.34}\), respectively. Backup at \(R=U^4\) easily retains \(.01\); direct-only means are averages of the raw tags themselves. For pins the nonterminal overlap drift is now \FitDisplay{800(L+1)\varepsilon_1 U^{.60}D<U^{-9.418}.} Terminal pins and the one-variable old and late tests use at most \(U^2\) with \(\varepsilon_0\). These are uniform over the realized admissible tests in the sense of TP, not estimates conditional on the final relation.

In the two weighted erasure comparisons take \(d_*=U^{-21}N^{-.001}\) and final threshold \(U^{-19}\) in each. Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.08}\) and the second exponent still exceeds \(N^{.0009}\). By (RS1) the two pin costs in SM are below \(U^{-9.62}\) and \(U^{-13}\). Nonpin omissions in the ordinary steps cost at most \(100R[W+(K+20)V]/N<U^{-13.06}\) even at the larger \(R=U^{1.95}\). Backup pays \(100U^4(K+20)V/N<U^{-16}\); the remaining nonpins pay \(10^5(U^{3.61} V+U^{2.77}W)/N<U^{-12.23}\). For applications using the sharper pure-direct tolerance only \(100UV/N\) is needed. Together with the accumulated layer tolerances these bounds establish the claimed precisions, including \(U^{-14.1}\) for the pure means and the full \(U^{-9.38}\) precision with deterministic pin denominators. Use the unchanged absolute normalizer restoration of \hyperref[src:Ideal-pin]{Ideal-pin} after these estimates.

\subsubsection*{3. Remaining size uses}

The old-proposal loss and the independent old smoothing in SM §3 still fit \(U^{-9}\). In the elementary comparisons use \(B_0/N<U^{-25},\ K/T<U^{-25},\ 8UK^2/T<U^{-19}\). This last bound is on the fraction, and pays the fixed-ball and actual per-step inequalities just as in SM, using \(U^{-16}\) instead of \(U^{-17}\) on the combined weighted fixed-ball expression. In OP one may use \(3T|F|<U^{-18}N\), \(3(T/N)V(V+R_h)/N<U^{-20}\). Its separate basic centered costs still require the actual stopped comparison. LS's exponent exceeds \(N^{.5}\) because \(25>14+2+2.4+5+6/265\). The unrestricted scaled grouped exponent \(N/(10^5U^{23})\) is still above \(N^{.53}\).

For the extra integrated geometry costs of SM use \(C_*<U^{-15.01}N\), by \(10^3 UV/a_A+10W\) at \(1/a_A\le U^8\). Thus \(10^7 U^6 C_*/N<U^{-8.9}\) and \(10^4 U^3 W/N<\omega_{\rm g}/100\). The larger-relation losses are only fewer, and still integrated on both sides. All parity, trimming and Hall estimates there remain valid because \(1604V^2<p_-\delta_-N/1000,\ 50(.51-.0007)>24.25+1+5/265,\ 400Vv<cN\) for \(1/c\le U^{23}\); \(4V+8V/\delta_-<N^{.7}\), and the same \(a_A\) and \(m_0,\beta\) inequalities apply. This note retains only the indicated public and geometric obligations. In particular it does not extend the matching rates by assumption. \(\square\)
\subsection{Use Real Path Ranks and the Actual Absorber Budget at Stock 43}\label{src:Real-rank-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Real-rank-path.md}\par\smallskip\noindent\emph{Use real path ranks and the actual absorber budget at stock 43}\par\smallskip
Keep the complete conditional stock, input, (DE), quotas, parity, raw/error budgets, branch geometry and \(\Pi\le U^6,\ U\le10^{264}\) of \hyperref[src:Stock-forty-three-path]{Stock-forty-three-path} (S43). No such input is inferred from this smaller local order. Use \(N=2n+1,\ m=2n\). Then the prescribed-path argument A--G, including its auxiliary finite tests, fits \FitDisplay{m\ge10^{10600}.\quad\text{(RP43)}} All operations use the same physical edges and guest slots. In D/E we discard private padding tokens, not any real resource; in G we pay the same cubic absorber against the actual loss budgets.

\subsubsection*{1. Actual finite supports in A, C and D/E}

In the A/C finite comparisons of S43 use \(b_{\rm loc}=10^{-1170}\) instead of \(10^{-1450}\). The hypotheses and the retained tests are the same as \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} §1. In A test 1 at most four physical or mask factors cost at most \(4\log_{10}(1/p_-)<776\); test 2 has at most sixteen mask factors and one group factor, costing \(16\log_{10}(2/\delta_-)
+\log_{10}(2/\sigma_{1,-})<1062\). The single count with two marked fractions and two mask factors costs fewer than 700. Here occupied factors may be bounded by the smaller mask floor. In C four physical and eight mask factors, with the correct outside fraction at least \(1/3\), cost \FitDisplay{4\log_{10}(1/p_-)+8\log_{10}(2/\delta_-)+\log_{10}3
                  <1157 .} The separate anchor-side and guest comparisons have at most one group, one anchor and eight statuses, or one mark and one physical factor. Their additional constant side factors do not approach \(1170\). Thus the same finite deviation \(d_*=\Gamma b_{\rm loc}N/(10^{12}9^4)\) gives the C transposition exponent at least \(N^{.4}/10^{3730}\). A independent-bit errors are smaller. The deterministic edits \(O(N^{.7}+\sqrt N+1)\) and the actual C Hall inequalities fit (RP43). \(N^{.3}>4\mathrm e\Pi^2\) also holds. This does not spend \(d_*\) on a separate raw, actual spending or (P3) premise.

For D/E use \(\zeta_D=\zeta_E=10^{-1810}\). For completeness, even at the worse \(t=47\) factors the actual D index forecast has at most four \(\lambda_-^2\), eight \(\delta_-/2\), four \(\lambda_-\), four \(.9\) and the outside \(1/3\), costing fewer than \(1678\) decades. For D guest/status tests the product of eight \(\delta_-/2\), four \(\lambda_-/2\), two \(\sigma_{1,-}/8\) and one \(\sigma_{1,-}/2\) costs fewer than \(1796\) decades, allowing the at most eight occupied fractions \(\ge.9\). For E index forecasts use the same bound with four \(\lambda_-/2\) as marked factors and four vacancies \(10^{-8}\) instead of \(.9\), costing fewer than \(1712\). The positive star forecasts have at most two physical factors, four vacancies and a nonempty side fraction at least \(\min(\sigma_{1,-}/8,\delta_-^2/5,\lambda_-/2)\). Zero classes stay exact. Hence the positive retained targets still exceed \(2\zeta m\) or \(2\zeta N\) in the appropriate normalization, including the D signed expansion's positive terms before the differences. Keep all statements of Relative-pressure about individual supports, not just aggregate density.

The (W-D) bound \([10^{10}9^4/(\Gamma\zeta_D)]^3\) is now below \(10^{7500}\). Use exactly the aggregate version of (23) from S43: \(100\lambda_-^{-2}/N<c\); no per-guest stock is changed. The direct E comparisons remain valid: \(k m^{-.4}\le e^2\) with \(\log_{10}(1/e)<2091\), \(N^{.4}\ge2/\sigma_{1,-}\), \(k/(\tau^3m)\le h\), \(100m^3\exp(-e^4m/10^4)<1\), and \(\exp(30L_E/(\delta_-N))-1\le\gamma_D\). The same correction cap and both exact side counts are used. F and its tightened \(\gamma_F\) remain as in S43.

\subsubsection*{2. D/E matching with actual ranks}

Use the same ordinary fractional path law after the fixed reserve split and path normalization. An assignment token set consists only of the path token, its interior guest slots, and its physical edges. Thus each edge \(f\) has rank \(k_f\le14\); there are no private padding tokens. Mark an active \(f\) with probability \(\lambda_{\rm PN}\) times its original fractional weight multiplied by \(s_{\rm PN}^{-(k_f-1)j}\) in round \(j\). Use the same \(s_{\rm PN},J,A,\mu_{\rm path}\) and the same extra-removal coins, attaining each active token's conditional survival marginal \(s_{\rm PN}\). More explicitly, use initial fractional totals per real token as before, stop at the same degree/credit bounds, and choose the extra coin on an untouched token with conditional parameter \(1-s_{\rm PN}/\Pr(\text{no incident mark}\mid
\text{entered history})\). There is no assumption of joint independent survival. This is the variable-rank law already used in \hyperref[src:Degree-credit]{Degree-credit} and \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy}.

In the initial rank calculation of Fast-terminal-stock §2, use the ceilings \FitDisplay{b_l=m^{-.68-.20(l-2)},\qquad 2\le l\le14 .} Pair mass is still at most \(4Q/m\le b_2/4\), since \(\log_{10}Q<2080<.32\log_{10}m-\log_{10}16\). There is no private-token case. In any remaining status split use the same notation \(j,r,d_{\rm lab}=j-r\): \(j\) prescribed new labels, at most \(m^r\) paths after that split, \(d_{\rm lab}\ge1,\ j\le2d_{\rm lab}\), and \(l\le2d_{\rm lab}+2\). If \(d_{\rm lab}=1\) then \(l\le3\). Each specified-position probability after the split is at most \(4\tau^{-3j}m^{-j}\) by Fast-terminal-stock §2, and \(2^{2l}14^j\) covers all its label and position choices. Since \(\log_{10}(1/\tau)<205\), for \(d_{\rm lab}=1\) this factor costs fewer than \(1235\) decimal decades; its available slack is \(.12\log_{10}m\ge1272\). For \(d_{\rm lab}\ge2\) it costs fewer than \(1236d_{\rm lab}\) decades: use \(j\le2d_{\rm lab}, l\le2d_{\rm lab}+2\). The available exponent is \((.60d_{\rm lab}-.68)\log_{10}m\ge.26d_{\rm lab}\log_{10}m\). Thus every initial joint mass is below \(b_l/4\).

Track \(Y_L(j)=s_{\rm PN}^{(l-1)j}W_L(j)\) with the same entered-round proof. In its auxiliary update ignore removal of \(L\) itself and expose the full first failed round. Conditional on the history an assignment of rank \(k\) contributes its weight inflation \(s_{\rm PN}^{-(k-1)}\) and a joint survival probability \(s_{\rm PN}^{k-l}(1+\text{bounded pair error})\) for its other tokens. The additional normalization \(s_{\rm PN}^{l-1}\) cancels these powers \textbf{at every rank}. The uniform bound on the relative pair error holds as usual with \(k\le14\). The value equals the true next sum on survival of \(L\) and otherwise upper bounds it. All bit changes are still bounded by the sum of at most \(14\) next-order masses, with one-step inflation at most two; the sum of their probability weights uses the same \(8\lambda_{\rm PN}B\) bound. Thus the normalized jump now uses \(2B\,10^{2080}m^{-.20}\) and variance at most \(8B(J\lambda_{\rm PN})\) times this. The same fixed \(1/4\) centered tolerance gives exponent \(>m^{.20}/10^{2090}\), which at (RP43) exceeds \(10^{30}\), paying the polynomial union. The active pair bound is still \(10^{2080}m^{-.68}\).

Without padding each assignment still touches at most 14 real tokens, and each test or provisional isolated matching reads no more survival or proposal bits than before. Thus the same unit-credit drift and \(m^{.68}/10^{6400}\) tail, the bounded potential drift, and the same split and conditional repair apply. With \(\zeta'=e_0\,10^{-1810}/100\) the support exponent is at least \(m/10^{6800}\), by \(2\log_{10}(1/\mu_{\rm path})+\log_{10}(1/\zeta')+185<6800\). There is no new relative error on an arbitrary small weighted set. All exact physical and row counts are preserved: the only tokens deleted from the definition of an assignment were private, with no physical edge or guest site attached. The two matchings still keep their actual simultaneous forecasts and prescribed paths.

\subsubsection*{3. The actual G absorber margin}

Use the same cubic menu, integral switch, nested tests and whole-run triangle matching as \hyperref[src:Cubic-absorber]{Cubic-absorber} §§1--2, at \(s=s_G\) of S43. Take instead \FitDisplay{M=\lceil s^{-27.1}\rceil,\quad
                        b=m/2\ge s^{-101.55}.} In the nested sampling, at sample size \(u\), use deviation \(u^{3/5}\). The hypergeometric tail is at most \(2\exp(-2u^{1/5})\); the same conditional polynomial unions succeed, including the complement of the three first sets of physical labels. The summed relative error after division by tested products \(\ge s^8\) is at most \(4M^{-2/5}s^{-8}\le4s^{2.84}<10^{-34}s^2\).

The last per-role size \(v\le2M/\alpha\) with \(\alpha=10^{-4}\). Hence the cubic menu uses fewer than \(10^{19}s^{-81.3}\) new labels and edges, including its degree cap \(\Delta(A)\). We use the weaker but sufficient bound \FitDisplay{\Delta(A),\ \text{labels used}
          < s^{20}n_1,\qquad n_1\ge\alpha b/2 .} Indeed the right side is at least \(.5\cdot10^{-4}s^{-81.55}\) and \(2\cdot10^{23}s^{.25}<1\). To check this substitution everywhere the removed graph matters, recall its edges all meet the complement of \(V_1\).

\begin{itemize}
\tightlist
\item
  Fresh choices before removing the graph are at least \(p^4b/3\) in the sampled complement; the total number of used labels, smaller than \(s^{20}n_1\), is negligible.
\item
  At the first level the actual lost candidates in any tracked common-neighbor test are at most \(4\Delta(A)\), and the smallest forecast is \(p^4\alpha^2 b/4\). Since \(p\ge 2s^2\) and \(n_1\le\alpha b\), the relative cost is at most \(s^{12}/\alpha\ll10^{-34}s^2\). This fits both the original induction tolerance and the stronger original-graph comparison. At subsequent levels no edge of the absorber lies inside the next active set, as before.
\item
  For each projection through a role-vertex, after the last tracked level the total neglected triangle count from the absorber and ordinary tail is at most \(2s^5 b+\Delta(A)\). The forecast satisfies \(P b\ge2s^4 b\), so the same \(10^{-8}Pb\) error bound is valid.
\end{itemize}

The \(s^{35}b\) cap on \textbf{orientation score reversals} is unchanged, not enlarged to the absorber cap. Its exponent \(s^{100}b\ge s^{-1.55}\) dominates the original unions. At each \(n\ge M\) the whole-run triangle pair bound \(s^{-14.6}/n\le s^{12.5}\) still fits the drift, and the credit/support exponents \(ns^{27},ns^{19.4}\) dominate the same polynomial lists. In the tighter first exponent compare \(s^{-.1}\ge10^{10}\) at \(s=10^{-100}\) with \(\log(10 M)<6300\) there; the ratio improves for smaller \(s\) and larger levels. All later conditional exact repair and fibre bounds are larger: in particular \(D\ge25s^3m_{\rm chest}\) and the large-cut error terms \(3\gamma|U|/j\le12\gamma/(\pi d_6)\le12\gamma/(25s^2)\) and \(O((s^{10}b)^{-1})\) give the same robust final factor. No case of exact ownership or the final fibre assignment is changed.

Here \(2s^{-101.55}+2<10^{10166}\) and the other (LG) size terms are smaller. This and §§1--2 prove (RP43). \(\square\)
\subsection{Realized Layers: Replacing the Exponential Pin Radius}\label{src:Realized-layers}
\noindent\emph{Archival source: }\nolinkurl{proof/Realized-layers.md}\par\smallskip\noindent\emph{Realized layers: replacing the exponential pin radius}\par\smallskip
This is a \textbf{pre-skeleton} averaging lemma. It replaces the radius argument in \hyperref[src:Short-locality]{Short-locality} (SL) for the public, one-coordinate sums of \hyperref[src:Tree-messages]{Tree-messages}. It does not assert conditional independence of final colors after a random forbidden relation has been selected. A separate construction is required to place the nonhub skeleton, pay its affected rows and preserve the tests with skeleton predecessors.

\subsubsection*{1. Size convention and public tests}

Use \hyperref[src:Common-inversion]{Common-inversion} §1 for \(U,h,\rho,L,q,\ell,K,\eta,\omega,\xi,T,D,M\); the old \(H,R\) and lower bound on \(\log N\) are \textbf{not} used. Put \FitDisplay{W=(UM)^{10},\qquad R=(UM)^{200},\qquad R_*=R^{20},\qquad
 \varepsilon_* = U^{-300}D^{-5},\qquad
 \frac{N}{\log N}\ge U^{10^7}R_*^{100}.\quad\text{(L0)}} Names are the disjoint guest and host names, at most \(3N\) in total. The original hub-incidence graph on names has maximum degree at most \(D\). A resource address is either a slot \(\{i,y\}\) or a physical pair \(\{x,y\}\); use the slot address to read one specified pin indicator. Each pin entry joins a slot and a physical resource differing in one name by a hub-incidence step. No slot or physical resource has more than \(2D\) incident entries. Choose the public admissibilities, weights and raw bits as in the applicable branch, \textbf{before} the nonhub skeleton. We require SL's protected-load bound \(1-\kappa/10\), with \(\kappa\ge200\rho\), and the prescribed final coloring probabilities to fit. Conditional on winning an entry its two resources are occupied; final tag colors use independent coins at distinct resources conditional on the occupancy and raw arrays. The expected value of a resource tag given its occupancy and raw bits is affine in the indicator of occupancy, and that of a normalized pin tag is linear in its entry indicator. Every tag has range in \([0,U]\), except one normalized pin tag per term may have range in \([0,UD]\). Raw multipliers in \([0,1]\) are allowed, under the original disjointness rules in SL §2.

Consider at most \(N^{100}\) lists fixed before drawing the protections, with at most \(RN\) terms per list, coefficients of absolute value at most \(U^{20}/N\), at most 20 factors per term, and at most \(R\) occurrences of any address per list. Identical raw bits can be collapsed. Write each summand's nonraw addresses as \(\{a,y\}\) where the distinct fixed names \(a\) are taken from a fixed set of at most 20 names for that list and \(y\) is the variable name. Use at most \(4M\) terms per \(y\). A pin indicator may specify a different hub at a repeated slot address in different terms. The raw addresses need not have this form. Require the following for every term: * Its distinct nonraw addresses have distance greater than 8 in the unordered address metric on the original incidence graph. This follows, in particular, from pairwise distance greater than 8 between its fixed names. * Each extra raw multiplier is disjoint from the bits used in the \textbf{final conditional intensities} of the other tags and from other distinct raw multipliers. A raw bit need not be disjoint from preliminary overload tests.

The claim is that one can simultaneously obtain a symmetric forbidden relation \(\mathcal Q^*\) on distinct names of maximum degree at most \(W\) and the prescribed replacement by products of means, to additive error \(U^{-80}\), for \textbf{every list whose fixed names are pairwise outside \(\mathcal Q^*\)}. Include distance at most 8 in the original hub graph in \(\mathcal Q^*\). The event has failure probability below \(N^{-100}\). Lists with a single nonraw factor per term need no pair condition. This concerns the entire prescribed sum: further post-exposure omissions must be charged separately, e.g.~at cost at most \(U^{40}D/N\) per term. A signed coefficient can be used directly.

\subsubsection*{2. Exact one-layer thinning}

Condition on the raw arrays and perform the preliminary Bernoulli copies, overload erasure and arbitrary proper \(q\)-coloring of SL §2, with the zero-entry convention there. Write \(w_e\) for a protected conditional intensity, \(R_e(0)\) for the retained multiplicity divided by \(q\), and \(\bar R_e\) for its conditional expectation given the raw arrays. Then \FitDisplay{\bar R_e\ge (1-\rho/4)w_e/(1-\rho).} Set \(a=1-\rho/(4L)\). At each layer pair the current matchings by a fixed rule using just their indices. In each paired union perform the deletion and run test of SL, and take alternate edges by a fair phase on each surviving short component. Conditional on the input of that layer each entering edge has chance at least \(a/2\) of selection. Thin a selection independently by the ratio of \(a/2\) to this conditional chance. Thus each copy has \textbf{exact} conditional retention \(a/2\) at each layer. This ratio is a fixed number at the start of the layer. At the very end thin a surviving copy of entry \(e\) by the independent probability \FitDisplay{d_e=\frac{w_e}{a^L\bar R_e},} zero if the denominator is zero. This lies in \([0,1]\) by \(a^L\ge1-\rho/4\). Ties, parallel copies and phase choices are treated as in SL; for instance use independent phase coins indexed by the least edge of each surviving component, with a deterministic origin for its two alternating classes.

At layer \(j\), let \(R_e(j)\) be the current multiplicity divided by \(q/2^j\). Assign to this entry the prediction \FitDisplay{Z_e(j)=d_e\,a^{L-j}R_e(j).\quad\text{(L1)}} At every resource the sum of predictions is at most one by the matching property in each color. They are martingales across the layers; \(Z_e(0)=w_eR_e(0)/\bar R_e\), and averaging the preliminary trials recovers \(w_e\) exactly. At stage \(j\) predict a pin tag by its normalized \(Z_e(j)\), and a color tag by its affine formula at the sum of incident \(Z_e(j)\)'s. Raw bits stay fixed. These are nonnegative predictions with the same range bounds as the original tags. For each list, use the sum of \textbf{products} of these predictions. This product need not be a martingale: we now bound its drift.

\subsubsection*{3. Realized overlap and projection}

Expose one layer at a time. Given its input, each paired union has maximum degree two. The output at a specified address reads only the independent deletion, phase and thinning coins within distance at most \(2\ell+5\) along the input paths or cycles in its paired unions. Indeed one can stop after finding more than \(\ell\) surviving edges; otherwise the whole short component and its boundaries are seen. As each address belongs to at most \(q\) unions, a symmetric overlap graph on addresses of maximum degree at most \(100q(\ell+1)\) suffices: link addresses at distance at most \(4\ell+12\) in a common union. An independent set uses disjoint coin sets in this conditional exposure. At the final thinning and independent coloring expose both together, linking equal or adjacent resource addresses in the last matching; the same bound holds. In particular a pin tag read from a slot is included even when its indicator is also read by a physical resource.

Take \(\mathcal R\) to be the union of these realized graphs over all layers and the final thinning. Its degree is at most \(100(L+1)q(\ell+1)\le U\), since \(h\le U^{.1}\), \(L\le4.34\log h,\ q\le2h^3,\ \ell\le76h(\log h)^2\). Add \(a,b\) to \(\mathcal Q^*\) when at least \(\varepsilon_* N\) names \(y\) have \(\{a,y\}\mathcal R\{b,y\}\), using only valid addresses. For fixed \(a\) the total number of such witnesses, summed over \(b\), is at most \(3NU\). Thus even with the original radius-eight exclusions the degree is at most \(3U/\varepsilon_*+2D^8\le W\).

Consider any surviving list. In any single conditional layer the product of predictions at a term has the correct expectation unless two queried nonraw addresses overlap in that layer. The number of potentially affected terms on this realized history is at most \(400\cdot4M\varepsilon_*N\). Each absolute term, including its coefficient, is at most \(U^{40}D/N\). The \textbf{total} possible magnitude of all such drifts is consequently at most \FitDisplay{3200 (L+1)M\varepsilon_* U^{40}D < U^{-150},\quad\text{(L2)}} using \(M\le U^{47}D\). This is a pathwise bound, not an assertion about the conditional law given \(\mathcal Q^*\).

\subsubsection*{4. Concentration on the complete public family}

At the preliminary-trial exposure the initial predictions (L1) depend only on trials at the endpoints and their incident entries; products factor since distinct queried addresses have distance greater than 8. At the raw exposure the same holds for the conditional means, with the extra raw disjointness requirement exactly as in SL §2. At each of these two stages the single-address dependence graph has degree at most \((4D)^8\) by the bounded incidence degree. At each later stage the conditional dependence graph was given in §3. The preliminary coloring need not be local: it vanishes from (L1) at \(j=0\), and in a later layer the entire input is conditioned upon.

In any of these exposures, conditional on the previous outcomes, the summands of any one public list can be colored into at most \(R^3\) independent classes: each term uses at most 20 addresses, each interacting with at most \((4D)^8+U+1\) addresses, each repeated at most \(R\) times. The range at a term is bounded by \(2U^{40}D/N\). Thus the class count times the sum of squared ranges is at most \(4R^4 U^{80}D^2/N\). The Hölder--Hoeffding bound at \(U^{-100}\) gives failure below \(N^{-300}\) by (L0). Use this conditional bound for \textbf{every} list, whether or not its fixed names will eventually survive. Sum the errors over the \(L+3\) exposures, and only now retain histories and lists satisfying the relation condition. Adding (L2) gives the asserted \(U^{-80}\) bound with the claimed joint failure probability.

The number of layers only multiplies the per-layer error and overlap degree. One never takes a ball of radius \(L\ell\) in the original degree-\(D\) graph. \(\square\)
\subsection{Charge the Backup Slot Only Where It Is Offered}\label{src:Receiver-27}
\noindent\emph{Archival source: }\nolinkurl{proof/Receiver-27.md}\par\smallskip\noindent\emph{Charge the backup slot only where it is offered}\par\smallskip
This changes \hyperref[src:Backup-mass]{Backup-mass} (BM) and \hyperref[src:Predictable-repair]{Predictable-repair} (PR), not the distribution of a legal backup placement. Work at \(U=10^{224},\ U^{27}\le N\le10^{8100},\
 v=\log N\le N^{.00070},\ T=U^{-8}N/v,\ X=8.5\cdot10^{41}\), with \(4.70\le j\le4.735,\ \eta=U^{-j},\
 K=\lceil100/\eta\rceil,\ Y=10^{120}\) on both branches. Use the actual \hyperref[src:Direct-support]{Direct-support} laws including the paired indices, the structural and absolute anchor tests of \hyperref[src:Height-28]{Height-28} §1 at these powers, and the additional public inputs below. Use the genuine one-more-tag mean, full separation throughout each backup atom, contact ordering, point and incidence rules of PR. Require the atom-token comparisons of the matching at tolerance \(\nu=U^{-3.61}\). We show how to stop at charge \(U^{-3.55}N\), with \textbf{no} factor \(X\) on the total missed mass in the repair compensator. The ordinary matching procedure does not change.

\subsubsection*{1. Inputs and a weighted first-tag sum}

Let \(W_i(y)\le X\) be the normalized \textbf{backup} slot tag, after all permanent prior suppressions and before paying any ordinary repairs. Use \(B(r,y)\le Y\) for the actual normalized backup physical tag. Write \(Q\) for the raw physical protection, not a paid graph. We use these public inputs: \FitDisplay{\sum_i W_i(y)\le3N,\qquad
 \sum_{i\in J}W_i(y)\le2\lambda_+N,\qquad
 \sum_t W_i(t)1_Q(vt)\le2pN.\quad\text{(W)}} The latter two are needed only in P, the last for the legal pairs \(i,v\) in the first marked test. One may use preliminary upper versions, before erasing sites. At a fixed \(r\) outside the larger \(Q_1\)-neighborhood of \(y\) (including its paired index), require the same \textbf{upper} pin (B), one-slot and shadow-times-slot tests as in Separate-shadow (SS) §2 with the optional exterior \(G_i(y)\) replaced by \(W_i(y)\). Only the one-site-per-index, genuinely separated address cases are used. In particular we do not claim that \(W_i(y)\) is zero whenever a normal tag is suppressed on \(Q_1\). Here \(|Q_1(y)|/N<U^{-7.50}\) suffices.

For prescribed weights \(b_a=\sum_{v\text{ first at }a}(1+d_v)\) use BM §1 at the actual powers: \(b_a\le3T,\ \sum_{a\in i}b_a\le10N\). As there, retain the simultaneous unweighted \(400N\) actual bound for every \(r\). We need, for the foregoing far \(r,y\), \FitDisplay{\sum_{a:r_a=r}b_a W_i(y)\le750N.\quad\text{(1)}} First consider old nonhubs. Before their draws use the preliminary slot upper tag in (W). The \(4/N\) point bound gives total conditional expectation at most \(120N\). The injection class uses the absolute pin comparison (B) with this extra tag, inside the tested sum, not outside at its maximum. Its ideal sum is bounded by \(2\sum b_a/N\le40N\), so even \(100N\) suffices. For the new class use the SS (3) calculation \textbf{before} the realized-hit comparison, now with the optional slot. Extend the lists at a reached predecessor, retaining its earlier-neighbor restriction and the possible other fixed direct tag. Apply the all-guest grouped upper estimates first, then the exposed address estimates. The external slot stays inside the latter and is already allowed by the grouped coefficient ceiling. The same estimate covers meetings: the three-direct test is upper only. This gives \(3\sum b_a/N+o(N)\le61N\) for the conditional sum, where for example the additive terms multiplied by \(4\cdot10^{12}\) in Height-28 §1 are below \(N\) in these units even with one extra factor \(X\) on the precursor errors. The denominators are as in SS. No effective independence at a realized host is assumed.

Use a predictable cap of \(130N\) separately for each conditional sum; on the grouped good events the preceding bounds apply including the contemplated increment. Each actual hit is at most \(3TX\), with one per individual anchor or injection block. The positive chord at this scale gives failure at most \(\exp(-(250-130(\mathrm e-1))N/(3TX))\) for exceeding \(250N\) in a class on this stopped process. This proves (1) with the usual union, independently of the later matching.

The column sums of the upper dummy physical tags are at most \(2N\) as in BM. For every \(y\) we can therefore pay the first-tag total by \FitDisplay{\sum_{A,v\ {\rm first}} (1+d_v)W_i(y) B(r_{\rm pri},y)
 \le 1500N^2+400NXY |Q_1(y)| <1501N^2 .\quad\text{(2)}} The second term is precisely where no optional-slot comparison across the larger neighborhood is made. The untagged positions cost at most \(30N^2\) by (W) and the per-guest mass bound.

\subsubsection*{2. The actual missed family and stopped repairs}

In BM use the new coefficients \FitDisplay{d'_{A,y}=\frac{1}{10^4N}\sum_{v\in A}(1+d_v) W_i(y)
       1_{\{i,y\ {\rm far}\}}
       \prod_{a\text{ attached directly to }v} B(r_a,y).} These are fixed before matching. For a meeting secondary pay \(96XY^2 K/T<1\) in units of \(N^2\). For other secondaries BM §2 uses the same public one-variable upper test with no extra variable slot: \(W_i(y)\) is simply a fixed multiplier on the already predictable \(f_q\). Thus the conditional mean of the last physical tag is still at most two. The new coefficient sum is at most \(1600N^2\) by (2) and the untagged bound. The positive chord with jump \(4KXY^2\) gives failure at most \(\exp(-1000N^2/(4KXY^2))\) for simultaneously exceeding \(7000N^2\) in the secondary sum and staying below that predictable coefficient total. This is the stopped intersection argument of BM, not conditioning on (2). Adding (2), the untagged and meeting terms proves \FitDisplay{\sum_A d'_{A,y}\le N,\qquad
       0\le d'_{A,y}\le4KXY^2/(10^4N)<1 .} Use the deterministic translated unit-interval tests of PR §2 to apply the actual missed result. Thus after matching, for the missed set \(\mathcal M\) we have \(\sum_{A\in\mathcal M}10^4N d'_{A,y}\le10^4\nu N^2\). The missed-guest and attachment tests remain in force separately.

During repair, retain PR's rejection rules, placements and stop after the first charge crossing, now at \(U^{-3.55}N\). Indeed \(XY^2[\nu+2(\nu+2U^{-3.55})]<1/4\), so every reached normalizer remains above \(1/2\). Replace \(k_v(y)\) in PR §3 by \(W_i(y) k_v(y)\), determined before starting the repairs. The extra-tag conditional expectation stays \(\le4\). The additional predictable sum for nonroot children now has jump at most \(4KXY^2\) and total compensator at most \(4\cdot10^4\nu N^2\). Hence it is at most \(10^5\nu N^2\) with the same chord proof, using \(10^3\nu N^2/(KXY^2)>N^{.6}\). Through this stop, the charge compensator at \(y\) is at most \FitDisplay{(2/N)(10^4+10^5)\nu N^2 < U^{-3.55}N/10 ,} since the normalized slot is \textbf{already} included. The final jump is at most \(K+2\), and \(U^{-3.55}N/(2(K+2))>N^{.6}\). Thus each host's new-position charge is at most \(2U^{-3.55}N\). This replaces only the general cap in Low-height-credits; no change was made to a single-label conditional placement bound.

\subsubsection*{3. Marked repair tests}

For P use \(\lambda_+=8\cdot10^{-43},\ p\le33\lambda_+^2\). In addition to the preceding tests let \(m_A\) count the designated endpoints in \(A\), zero unless \(i\in J\). For every \(y\) request the missed-atom estimate with coefficients \FitDisplay{m_A W_i(y)/(10^{-82}N).} Each is at most \(KX/(10^{-82}N)<1\); their sum is at most \(4\lambda_+^2 N/10^{-82}<N\) by (W), since at most \(2\lambda_+N\) endpoints occur in a marked row. Apply the same unit-interval construction. Hence the actual missed family has \(\sum_{A\in\mathcal M}m_A W_i(y)\le10^{-82}\nu N^2\).

The atom-start argument in Height-28 §2 now gives the sharper conditional bound \(8W_i(y)/N\) per designated position at \(y\). It uses the same ordinary parent, with the extra physical tag averaged at the parent, retaining the possibility of zero payment at unreached positions. Thus the marked column payment has total compensator at most \(8\cdot10^{-82}\nu N\), jumping at most one per atom. For a row test against \(Q(v,\cdot)\) the corresponding payment probability is at most \(16p\) per designated position, by (W). The missed-guest bound gives at most \(\nu N\) such positions, so its total compensator is \(\le16p\nu N\). Use jumps \(K\) per atom in this row test. In both cases the compensator is below \(10^{-889}N\), and the chord at scale \(K\) gives failure at most \(\exp(-10^{-888}N/(2K))\) for crossing \(10^{-888}N\). This covers all row and column tests. Extra raw slot conditions can only decrease the column payments. These are bounds on real repair hits, not on their forecasts under the ordinary assignment law. \(\square\)
\subsection{A Shorter Ordinary Matching at the Reduced Atom Rank}\label{src:Reduced-rank}
\noindent\emph{Archival source: }\nolinkurl{proof/Reduced-rank.md}\par\smallskip\noindent\emph{A shorter ordinary matching at the reduced atom rank}\par\smallskip
Use \hyperref[src:Late-secondary]{Late-secondary} for the structural input and keep the actual secondary tags in every assignment. This is a matching lemma, not a source of the structural, exposure, pressure or terminal estimates. Use \FitDisplay{U\ge10^{275},\quad N\ge U^{64},\quad X\le U^{.2},\quad
 \xi=U^{-26},\quad T=\xi N/\log N,\quad
 K=\lceil100U^5\rceil,\quad B=2K+2\le U^{5.01}.} Use the input laws and role bounds of \hyperref[src:Global-links]{Global-links} (GL), including its placement cap \(\lfloor T/K^2\rfloor\) and the static global classification of slot--attachment pairs. The saturated lists now have at most \(8NK^2/T\le
U^{36.1}N^{.0003}<U^{-27}N\) entries, using \(\log N\le N^{.0003}\). This fits the earlier \(\zeta/Y,\ 10\zeta/Y^2\) bounds for \(Y\le U\). Require the continuation estimates for the main law at \(U^{-16}\) or better, for backup at \(1/100\). The all-order point upper bound (1) in GL holds unchanged because \(K U^{-16}\le101U^{-11}\). No special incidence-weight bound from the older spine cuts is used.

\subsubsection*{1. Two slot budgets}

Use backup slots of probability \(\kappa/100\) \textbf{in both branches} with \(100/\kappa\le X\). In P this is the offer already made in \hyperref[src:Weighted-spokes]{Weighted-spokes}; in S it is the same repartition of unused probability, retaining the normal, shadow and protected shares. In particular the slot margin \(\kappa/3\) pays \(\kappa/20+\kappa/100+\kappa/50+\kappa/100\) with slack for pin inflation and the stated sparse terms. This is done \textbf{before} the raw and pilot tests; no color can be spent twice. In S keep the physical offers \(200/U\); in P use the physical backup bound \(Y\) and assume \(X^2Y^2<U^2\). Thus the new backup slot has normalized ceiling \(X\), smaller than the old \(U\). No pre-existing tag or mask is redistributed.

Use \FitDisplay{\nu=U^{-7.88},\quad\beta=U^{-7.98},\quad\lambda=U^{-13.2},
 \quad s=1-\lambda(1+\beta),\quad
 J=\lceil8.08\log U/\lambda\rceil .} In this note the rates refer only to the ordinary matching. Then \(s^{-B}<2,\ J\lambda<U^{.02}\), and \(U^{8.08}\le s^{-J}\le U^{8.1}\), by \(1-s\le-\log s\le(1-s)/s\).

\subsubsection*{2. Initial families}

At this smaller rank it suffices to use GL directly, with no label-status splitting of the tracked families and no exceptional bit estimate. For \(l\)-sets bound \(s^{(l-1)j}W_L(j)\) as follows: \FitDisplay{\begin{aligned}
 \alpha_l&=.213\min(l-2,4)+.30\max(l-6,0),\\
 b_l&=\begin{cases}
 U^{-24.3}/\log N&\text{all pairs},\\
 U^{-34.3} N^{-\alpha_l}/\log N&
         \text{light pairs and ordinary } l\ge3,\\
 U^5 N^{-1-\alpha_l}&\text{restricted endpoint family}.
 \end{cases}
 \end{aligned}} Thus the actual entered caps are \(\bar b=U^{-16.2}/\log N,\ \bar b_{\rm L}=U^{-26.2}/\log N\). We check initial values below \(b_l/4\).

\begin{itemize}
\tightlist
\item
  The only one-label pairs not specifying the atom are covered by \(2UX^3T/N\) for heavy pairs and \(2UX^3T/(K^2N)\) for the two attachments. Other pairs have total contribution at most \(U^{13}/N+U^{24}/N^2\): use \(K^t\) choices for \(t\) new positions in a fixed atom, \(NK^2\) choices at \(t=2\) without a fixed atom, \(\sum_A |A|^3\le K^2 N^2\) at \(t=3\) over all atoms, and \(N^2K^4\) at \(t=4\), then (1) of GL. The bounds include the at most 16 status choices in this count.
\item
  For \(l\ge3\) write \(d=t-r\) as in \hyperref[src:Pair-types]{Pair-types} §2. We have \(t\le2d,\ l\le2d+2\). The generic numerator factor, including the label splits, is at most \(U^{5.7t+1.1}\) by \(K^t\) and GL (1). At \(d\ge2\), \(d-\alpha_l\ge .4d+.348\); the ratio is at most \(U^{35.4+11.4d}(\log N)N^{-.4d-.348}<1/4\). At \(d=1,l=3\) use \(U^{46.8}(\log N)N^{-.787}\). At \(d=1,l=4\) the forced-attachment argument in GL §2 gives ratio at most \(2^9 U^{36.5}(\log N)N^{-.574}<1/4\), since \(64\cdot.5737>36.71\). This includes the quadruple with the atom, its single slot and two attachments at that same position.
\item
  For restricted pairs the position is specified, so use the one-point estimate. For larger lists \(t\ge2\); \(K^{t-1}\) choices and \(l\le2t+2\) give ratio \(U^{5.7t-8.9} N^{-.4t+.652}\) or smaller, again below \(1/4\).
\end{itemize}

\subsubsection*{3. Entered estimates}

Keep GL's auxiliary first-failure updates without conditioning. The error from joint survival uses \(\Delta=2\bar b+B^2\bar b_{\rm L}\) and satisfies \(8J\lambda\Delta<\beta/32\). At \(2\le l\le5\) use slope \(a=.213\), and at \(l\ge6\) use \(a=.30\), with zero extension at maximum rank. By \hyperref[src:Marked-pairs]{Marked-pairs} (M), the normalized jump and cumulative variance bounds for codegrees are \FitDisplay{2B U^{8.1}N^{-a},\qquad
  J\lambda(48B U^{8.1} N^{-a}+4B^2\bar b_{\rm L}).} The Bernstein exponent at \(1/4\) exceeds \(\min(N^a U^{-13.35},U^{16}\log N)\). The low-order comparison uses \(64(.213-.0003)-13.35>.26\); the high-order comparison uses \(64(.30-.0003)-13.35>5.8\). Thus the respective exponents exceed \(1000\log N\) and \((10B+40)\log N\).

For unit tests the untruncated jump \(2B\bar b\) now suffices. The cumulative variance from \hyperref[src:Pair-moments]{Pair-moments} is at most \FitDisplay{(J\lambda)(256\bar b+64B^2\bar b_{\rm L})
                            < U^{-16.14}/\log N .} The exponent at tolerance \(\beta/16\) exceeds \(1000\log N\) since \(2(7.98)=15.96\). This covers all unit tests and rounds within \(N^{200}\), retaining the first crossing. The degree and unit credit conclusions hold to \(\beta/8\).

\subsubsection*{4. Actual tests and repair}

The potential drift of GL §4 satisfies \FitDisplay{JN[4(3\lambda\beta+8B\lambda^2)+11(\lambda\bar b+16\lambda^2)]
                                                          <\nu N/10} since \(7.98-7.88=.1,\ 13.2-5.01-7.88=.31\). In the same two-stage exposures the jump from Marked-pairs §3 is now at most \(U^{10.1}\), using that an atom-weighted test has at most one such token in any assignment. The cumulative variance is at most \(32(J\lambda)B U^{20.2}N\le U^{25.3}N\). At tolerance \(\nu N/100\) the exponent exceeds \(U^{-42}N>N^{.34}\). The active absolute support uses the same discounted increments and ends below \(4s^JN+\nu N/100<\nu N/50\). Thus the signed, vacancy and actual missed-mass estimates hold to \(\nu N\), and the unchanged restricted-pair calculation gives the joint proposal coefficient \(\Pi=U^6\).

Use the sequential backup with saturation thresholds \(U^{-a}N\) for \(a=5.3\) in S and \(a=5.8\) in P. Before normalization the one-position bound is \(U^b/N\), with \(b=2.4\) in S because the transition and backup slot cost \(X^2\) and there are at most two physical tags, and \(b=2\) in P by the stated \(X^2Y^2\) bound. In either case \FitDisplay{U^b[8\nu U^a+\nu+2(\nu+2U^{-a})]<1/4;} the leading terms are \(8U^{-.18}\) and \(8U^{-.08}\). The last increment \(K+2\) fits \(U^{-a}N\), so the total charge at each new label is at most \(2U^{-a}N\), and actual incident use including attachments is at most \((2U^{-a}+\nu)N\). The backup point bound is still below \(2U^4/N\). Downstream raw, sparse and terminal estimates at these new tolerances are required independently. \(\square\)
\subsection{Spoke and Backup Comparisons with Direct Averaging of the Late Attachment}\label{src:Reduced-spokes}
\noindent\emph{Archival source: }\nolinkurl{proof/Reduced-spokes.md}\par\smallskip\noindent\emph{Spoke and backup comparisons with direct averaging of the late attachment}\par\smallskip
This is an \textbf{endgame input comparison}, not a proof of exposure, matching or terminal order. Use \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS), \hyperref[src:Short-spokes]{Short-spokes}, \hyperref[src:Late-secondary]{Late-secondary} (LS) and \hyperref[src:Further-spokes]{Further-spokes} (FS). Retain their test families, admissibility, actual structural and stopped hypotheses, with the following two alternative numerical rows. \FitDisplay{(t,u)=(49,284)\quad\text{or}\quad(52,300),\quad
 \theta=10^{-t},\quad U=10^u,\quad X=10^{t+5},\quad N\ge U^{64},} \FitDisplay{\eta=U^{-5},\quad e=\eta/1000,\quad \zeta=10^4\eta,\quad
 K=\lceil100U^5\rceil,\quad T=U^{-26}N/\log N .} Use LS's unpromoted spines and the corresponding input bounds on contacts and links, including the \hyperref[src:Global-links]{Global-links} cap. A separately proved structural variant may be used if it gives these same charge, meeting and rank inputs. Use \(\omega\le U^{-11.5}\) on the actual injection and singleton estimates, \(\rho_{\rm pin}\le U^{-10}\) on the public pin means and normalized winning counts, and \(\tau_{\rm main}\le U^{-16}\) for the public main terms. Retain total restored scalar error \(\le U^{-5.9}\) including the actual last smoothing and LS scalar terms. Assume the actual geometry and sparse outputs of \hyperref[src:Matched-spokes]{Matched-spokes} §1 (in particular its \(U^{-15}\) bounds) and \(4U^{-8}\) integrated loss (R), not their old sufficient order or inverse-\(c\) proxies. Require the ordinary assignment estimates at this smaller rank and the same matching, signed, vacancy, triple and proposal tests with output \(\nu\le U^{-7.88}\). The independent proofs of these hypotheses may use their own values of \(D,V,R_h\).

\subsubsection*{1. Slots, singleton and structural tests}

Use \(\kappa_P=\theta/10,\ \delta_S=\theta/100,\ \kappa_S=\delta_S/4\). Both \(h=200/\kappa\) satisfy \(100\log U<h\le X\le U^{.2}\). In either case give the backup slot the unconditional probability \(\kappa/100\); thus \(100/\kappa\le X\). As in WS use the disjoint slot colors. The same \(\kappa/3\) margin pays the two additions of at most \(\kappa/20\) for the normal and terminal slots, the shadow and backup at \(\kappa/100\) each, even allowing a further \(\kappa/50\) for protection and the negligible inflation and sparse terms. In S this is a change in the \emph{slot} ledger of \hyperref[src:Separate-shadow]{Separate-shadow} §6, not an attempt to fit the backup slot inside the protected fraction. Keep the raw slot protections, the S physical subcolors of WS §5 at \(200/U\) each and the P raw and subcolor laws unchanged. Use pin inflation \(1+\eta\) in S, \(1+U^{-7}\) in P.

Use the usual rounded P half-endpoints and precision \FitDisplay{\begin{gathered}
 \delta_-=10^{-t-4}/2,\quad\lambda_-=10^{-2t-11}/2,\quad
 \sigma_{0,-}=10^{-2t-16}/2,\quad \sigma_{1,-}=10^{-5t-84}/2,\\
 \Gamma=10^{-10t-246},\quad p_-=7\lambda_-^2,\quad
 Y=100/p_-,\quad a=10^{-16t-289},\quad b_0=10^{-14t-279}.
 \end{gathered}} Then \(X^4\le Y<10^{4t+24}\), \(X^2Y^2<U^2\), \(p_-\delta_->U^{-1}\), \(20XY^2\zeta<.001\). The requirement on the exposure in WS §2 holds because \FitDisplay{\lceil Y/\zeta\rceil\omega/\zeta
   \le 2\cdot10^{4t+16}U^{-1.5}<10^{-213}.} As in Short-spokes only the actual prespecified singleton estimate enters this product; public pin error is used in a pointwise majorant, not once per exceptional center. Also \(X\omega\ll U^{-5.9}\). The mean error \(\rho_{\rm pin}\) fits less than half of either inflation. Since \(\log N\le N^{.0003}\) at the two floors and above, the former cardinality budgets with \(B_0=7N/(eT)\) satisfy \FitDisplay{\frac{B_0}{N}<U^{-32},\qquad \frac{8K^2}{T}<U^{-27},\qquad
 12B_0XY^2<10^{-10}X\zeta p_-^2 N .} Thus the saturated fraction is below both \(\zeta/Y\) and \(10\zeta/Y^2\). These bounds cover the two-direct and triple cases. The all-set chord and intersection unions of WS and FS retain their margins: \(10\log(\mathrm e/(10\zeta))<36000\), \(\log(1/\zeta)<X\) and \(N/(4Y^4)>N^{.9}\). LS uses \(K/T<U^{-20}\) and its additional one-address mean and predictable sums, not a small incidence assumption for special positions.

\subsubsection*{2. Assignment and repair}

In S use the one-position cost \(X^2(U/100)^2/N\le U^{2.4}/N\) and in P use \(X^2Y^2/N<U^2/N\). These are the unnormalized sequential estimates of WS §1 with one transition, one slot and at most two physical tags. At \((g,d)=(2.4,5.3)\) or \((2,5.8)\) respectively impose saturation at \(U^{-d}N\). The extra cap and collision losses are bounded by \FitDisplay{U^g[8\nu U^d+\nu+2(\nu+2U^{-d})]<1/4 .} Indeed the leading term is at most \(8U^{-.18}\) in S or \(8U^{-.08}\) in P. One crossing costs \(\le K+2<U^{-d}N\), so the new-position cap is \(2U^{-d}N\) and the full backup incidence is bounded by \((\nu+2U^{-d})N\). The point costs and the prior \(\Pi=U^6\) proposal allowance still fit, without exposing any slot twice. These changes do not alter which missed atoms must be embedded.

\subsubsection*{3. Numerical transfers}

For P require \(S\ge\theta\), as in WS §3. By LS the extra structural terms after averaging the late tag are at most \(10^3 X^2Y\zeta\). In particular we can bound the WS lower and upper structural errors, \textbf{including this charge}, by \(2\cdot10^{10}X^4Y\zeta\) and \(2\cdot10^8 X^2Y\zeta\). In the order \(t=49,52\), upper bounds before doubling are \(10^{-970},10^{-1026}\) for the lower error, and \(10^{-1080},10^{-1142}\) for the upper error. The latter even doubled, with scalar, matching and backup errors, fits \(a/1000\); the former doubled with scalar terms and \(X(a+2/N)\) fits \(b_0\), with (R) separate.

The actual uniform last-position estimate (not a \(10\eta\) proxy) gives \FitDisplay{100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})
 < \Gamma\sigma_{1,-}^2\delta_-^2/100 .} The left sides are below \(10^{-1644},10^{-1737}\), respectively, and the right sides exceed \(10^{-1504},10^{-1570}\). All four raw comparisons of FS §2 use the same original spokes and the changed cap: \FitDisplay{\begin{aligned}
 10^5X^3\zeta &<\Gamma\min\{p_-\delta_-^3,p_-\delta_-^2,p_-^2\delta_-,p_-^2\}/10^8,\\
 10U^{-15}+2\nu+2U^{-5.8}&<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5,\\
 (2Xa+b_0+3/n)/p_-+a/\delta_-&<\Gamma/10^6 .
 \end{aligned}} For the first the left sides equal \(10^{-1249},10^{-1320}\), the right sides exceed \(10^{-1233},10^{-1290}\). For the second the left sides are below \(10^{-1646},10^{-1739}\), the right sides exceed \(10^{-1616},10^{-1694}\). The third is looser and in the fourth \(b_0/p_-<10^{-747},10^{-777}\). Also \(12a/\delta_-<\Gamma/10^5\) and \FitDisplay{a<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
 \Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,
 \Gamma p_-\lambda_-/10^5\}.} This supplies the actual P entry comparisons only.

For S use \(\chi=\delta_S/1000,\ \epsilon_S=10^{-26}\delta_S^8\); \(600/U<\chi\) and \(X^5\le(U/100)^2\). Even doubling WS §5 for the LS charge gives structural errors at most \(2\cdot10^{14}X^2(U/100)^3\zeta\), respectively \(2\cdot10^{-448},2\cdot10^{-474}\). Together with the scalar and sparse costs and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\), these are below \(\epsilon_S/1000=10^{-437},10^{-461}\) respectively. Use the original surviving-set and marked-slot comparison of \hyperref[src:Mutable-S]{Mutable-S}; the larger slot offer is not charged as an actual loss. No external order bound has been changed here. \(\square\)
\subsection{Relative Inheritance in G}\label{src:Relative-G}
\noindent\emph{Archival source: }\nolinkurl{proof/Relative-G.md}\par\smallskip\noindent\emph{Relative inheritance in G}\par\smallskip
This optional version of \hyperref[src:Smooth-G]{Smooth-G} changes the size of the admissible tolerance, not the order-four test list. It relies on a new vacancy test in its matching step and on \textbf{conditional hit bounds} in place of charging the entire degree loss at a vertex to the smallest test. Retain the hypotheses and notation there, with \FitDisplay{d=\lambda_-\sigma_{0,-}=s^2,\quad
      0<\gamma_F\le10^{-40}d,\quad
      \rho=10^{-18}d,\quad \beta=10^{-24}.\quad\text{(RG)}} Use the same (S1) lower bound on \(N\) with this \(\gamma_F\). All preceding stages must supply F's conclusions at the chosen tolerance; changing only the final threshold in a joined bound would not suffice.

\subsubsection*{1. Changed errors}

The chest still has \(\gamma=400\gamma_F\) and (S2) holds. In Smooth-G §2 the orientation bias argument gives relative error at most \(3000\gamma+20/b\) before concentration. The same \(e=s^{50}\) and \(s^{35}\) score-repair cap work because the scores are centered \textbf{exactly} in expectation. As every product over at most four names is at least \(s^8\), the post-repair relative error is at most \FitDisplay{3000\gamma+20/b+(e+12s^{35})s^{-8}< 2\cdot10^{-34} d .} The sampling and absorber of its §3 therefore give the original directed tests on each required nested set to relative error \(\epsilon_0=10^{-33}d\): the added sampling error is at most \(4M^{-1/3}s^{-8}\). Recall \(s\le10^{-32}\), and \(p=d_6|U|/b<d_6\le\min(d_4,d_5)\) by the parameter restrictions. The physically fresh absorber choices and the final \(s^5 b\) tracking stop are unchanged.

At the start of a level assume balance, an untouched graph internal to \(I\), and relative error \(\beta\) on the current tests of Smooth-G §4. This holds at level zero after deleting \(A\), since for each tested set at most \(4\Delta(A)\) candidates are lost from a target at least \(p^4\alpha^2b/4\). We give the induction below. The original tests within \(I\) are still at error \(\epsilon_0\). In the crossing transport, the required relative vacancy correction is at most \FitDisplay{600(\beta+6\epsilon_0 u/(\rho w))<10^{-13},} since \(u/w\le2\cdot 10^{-4}\). Thus use \(B_e=\rho(1\pm10^{-13})\) in the matching. Since \(10^{-13}\rho\le\beta\), the initial deficit bound \(2\beta\) still holds, and \(3\cdot10^7\beta/(p^2 w)\) still perturbs the starting weights by less than \(10^{-15}\) relatively. All transport, cone and exact-load conclusions of Smooth-G §4 follow.

\subsubsection*{2. Additional two-vacancy tests}

Use the matching of Smooth-G §5 with its unchanged numerical rank-three ledger and \(\nu=s^{3600}\). The relative error \(10^{-13}\) in \(B_e\) and the current \(\beta\) still suffice for all its tests including the \(10^{-10}\) relative bound in item 2. The new \(\rho\) is larger than the old one, so the matching error is still less than \(10^{-12}\) times \(p^3\rho^2u\) and \(\alpha p^2\rho u\).

For \textbf{every} directed inner edge \(yz\), require in addition that the number of outer vertices \(v\) of the third role with both \(vy\) and \(vz\) vacant be at most \(2p^2\rho^2w\), ignoring directions in this notation. The two fixed labels are distinct since adjacent. The predictor uses at most \((1+\beta)p^2w\) terms of product at most \((1+10^{-13})^2\rho^2\). Each term uses distinct graph edges and no edge is repeated in that test, so this is a permissible two-vacancy observation. The additional \(3u^2\) tests fit the same \(n^8\) envelope and \(\nu n\) additive error. Greedy completion of outer edges can only reduce these counts.

\subsubsection*{3. Simultaneous preservation}

Carry out the same sequential inner matchings as in Smooth-G §5. The veto cost and the stopped bound for previously spent edges still hold: the latter uses \(192p^2\rho^2n < .0001pt_v\) since \(t_v\ge p\rho\alpha n/4\). Thus the probability of a first deletion-budget failure is less than \(1/4\) by that same calculation at \(n\ge M\).

Now fix a test needed at the \textbf{next} level, into one of its classes, including the next-next subsample if requested there. Use its counted set \(Y\) in the original oriented graph before any deletions. It lies in the current \(I\), and each of its fixed physical labels belongs to the current \(I\). There are no losses there before the current matchings. Guest masks do not change. For each fixed physical label \(y\) in the test monitor how often its incident edge to some \(z\in Y\) is spent by these matchings. A given \(yz\) can be spent only in matchings at the outer vertices counted in §2. At each such step the conditional probability is at most \FitDisplay{\frac{16}{pt_v}\le\frac{32}{p^2\rho u}.} The matching step can spend at most one edge at \(y\), so with zero increments after stopping the sum of conditional hit probabilities for this test is at most \FitDisplay{|Y|\cdot 2p^2\rho^2 w\cdot\frac{32}{p^2\rho u}
                     \le(128\rho/\alpha)|Y|<10^{-29}|Y| .} By the exponential moment at 1 the probability of at least \(10^{-26}|Y|\) hits is below \(\exp(-10^{-27}|Y|)\). Here \(|Y|\ge p^4\alpha^2 u/8\) whenever a test is required, by the original sampling and density product lower bounds. There are fewer than \(10^6 n^{13}\) test--label pairs: the fixed labels are in the next nested classes, and a next-level guest test is required only when \(m\le 2s^{-5}u\). Their total failure bound is below \(1/4\) by \(u\ge M,\ n\le2u/\alpha,\ p\ge2s^2\). The concentration event thus holds jointly with completion at this level.

At most four fixed labels can cause loss in a test, so this gives every required next-level count to relative error at most \FitDisplay{\epsilon_0+4\cdot10^{-26}(1+\epsilon_0)<\beta .} The veto still leaves the next inner set untouched. This proves the induction: an error from earlier levels does \textbf{not} get added at this step because each relevant edge was internal to the previously untouched set. On the last sets simply apply the same balanced absorber.

\subsubsection*{4. Projections and guest assignment}

The weighted relative error in Smooth-G §6 is again below \(10^{-12}\); after rounding, \(P=pab'\ge pd\), where \(a,b'\) are any two of the three mask densities. The unmonitored completions per level cost at most \((3p\rho+2\nu)n\), and \(3\rho/d=3\cdot10^{-18}\). The same per-level error \(10^{-8}Pn\), geometric sum, untracked tail and absorber bounds give (5).

The only four-role estimate sensitive to the changed tolerance is the restricted-fibre cut. In Smooth-G §7, \(D=\pi d_6|U|\), and now the \textbf{product} satisfies \(\pi d_6\ge25d\). For \(i,j\ge D/4\) the squared relative cut error is bounded by \FitDisplay{3\gamma |U|/j+3|U|/(\pi^2ij)
                \le 12\gamma/(25d)+48|U|/(\pi^2D^2)<.03^2} by (RG), (S1) and (S2). The other degree, projection and matching losses in that section are unchanged, using \(\gamma<10^{-10}\). Hence all edges and guest incidences are paid exactly as there. \(\square\)
\subsection{Relative Neighborhood Costs for the Initial Path Graph}\label{src:Relative-neighborhoods}
\noindent\emph{Archival source: }\nolinkurl{proof/Relative-neighborhoods.md}\par\smallskip\noindent\emph{Relative neighborhood costs for the initial path graph}\par\smallskip
Use \hyperref[src:Balanced-stock]{Balanced-stock} (BS), \hyperref[src:Mutable-Q]{Mutable-Q} (MQ), \hyperref[src:Side-exits]{Side-exits} (SE), \hyperref[src:Smaller-floor]{Smaller-floor}, \hyperref[src:Pair-moments]{Pair-moments} (PM), \hyperref[src:Parity-scale]{Parity-scale}, and \hyperref[src:Direct-path-size]{Direct-path-size}. This supplement changes P only. The main point is that the tiny common-neighbor counts need not pay the whole symmetric difference from the raw graph. We count the \textbf{vacancies on normal edges} in products of order at most four, and control the raw losses separately.

Use BS's stock table except for \FitDisplay{u=6t+100,\quad U=10^u,\quad X=10^{t+5},\quad Y=100/p_-,
 \quad a=a_A=10^{-18t-360},\quad b_0=10^{-16t-300}.} Here \(96\le t\le537,\ p_-=7\lambda_-^2\), and \(b_0\) is a physical vacancy bound, not a matching parameter. In particular \FitDisplay{10^{14}X^3Y^2\zeta<10^{-19t-419}<a/1000,\qquad
 10^{11}X^4Y\zeta<10^{-22t-441}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .} Use the SE structural change and the second estimate \textbf{directly} for (P3); do not use a cubic bound on \(2a/U^2\). We replace just the two last restrictions in (TA): the fourth via §§1--5 here and the fifth via Parity-scale. The previously required \(4aN\) symmetric-difference bound still holds by MQ §§3--4 with SE, \(2U^{-6}\) in place of the old weighted-backup allowance, and the geometric errors below. In particular \(a\le200/U,\ 1/c<10^{100t+857}<U^{18}\); all reciprocal bounds in Direct-path-size still hold. Keep its (DE) as separate hypotheses. Write \(\eta=U^{-5},\zeta=10^4\eta,\omega=U^{-26}\).

This proof uses the \hyperref[src:Mass-exits]{Mass-exits} (ME) geometry and the exposure and averaged replacement estimates with the extra single-slot version of (E), as detailed below. It also works with a smaller-size geometry if it gives the same comparisons, in particular both signs on the additional lists in §2. For the elementary counting below it suffices that \(N\ge U^{165}\), \(D^2/N\le U^{-15}\) for the hub count cap \(D\), and that physical suppressions, played skeleton pairs and lost pin winners (in either direction) are each at most \(U^{-15}N\) per host. ME has ample room for these bounds. Here \(D\) is not the test-order parameter \(D_{\rm path}=8\).

\subsubsection*{1. A uniform raw upper graph}

Work in the delayed pin experiment before the nonhub erasures. Apart from \(10D^2\) pairs per host we may suppose that the two sites \(y,z\) are distinct, the physical pair is outside \(Z\times Z\) (\(Z\) the hub images of exceptional guests), and no guest has a hub at \textbf{both} sites. The last condition removes at most \(D^2\) partners of any one host. Public physical distance suppressions can also be charged to the separate sparse budget. Every initial prospective pin from a hub at \(y\) to \(z\), and conversely, is now eligible before the raw protections. Indeed the opposite slot isn't a hub slot of that guest, no hub skeleton edge was played there, and an exceptional guest cannot be aiming at an exceptional site. The public guest-to-host proximity rule of \hyperref[src:Weighted-projection]{Weighted-projection} adds no such exclusion: between different sides \(P^2\) vanishes, leaving only adjacency. Post-exposure winner erasures are paid separately, not included in this assertion.

Thus by the two formulas for \(r\) in \hyperref[src:Joint-pins]{Joint-pins}, the preliminary total vacancy \(v_f\) of \hyperref[src:Atom-bulk]{Atom-bulk} §3 satisfies \FitDisplay{v_f\le r(y,z)+1/N+100U^4D^2/N < r(y,z)+a .} In fact with unmodified pin marginals the sum of their base loads is \((1-1/N)(1-r)\), inflation only decreases the vacancy, and restricting exceptional sources changes each allowed marginal by at most \(100U^4D^2/N\) in density. Indeed the forbidden host set has size at most \(U\); on the ordinary square of EE §1 the mass change is at most \(2U^2/N\) before renormalizing, and the missing part of a fixed row is at most \(U^2/N\). This uses absolute densities at most \(U\), and covers signed formal values. At all admissible pairs the opposite inequality needed for MQ's coloring is unchanged.

On unprotected, provisionally vacant pairs the probability not assigned normal color is therefore at most \FitDisplay{\frac{v_f-r+a}{v_f-p+2a}\le 2Xa ,} since the normal intensity \(r-p+a\) has inverse at most \(X\). Implement this extra choice by a fresh uniform variable per pair with the nonnormal alternative first. Put \(Q^+\) equal to the raw \(Q\) augmented by \textbf{all} pairs whose fresh variable is at most \(2Xa\), including at addresses where that coin was never needed. It is an independent pair graph of density at most \(p+2Xa\), independent of the raw mask bits. This coupling keeps the original coloring law and all public tests.

The retained pin winners not used in the actual uniform injections cost at most \(20\eta N\) incident pairs per host. Indeed each hub has \(W_h=(1+\eta\pm\eta/2)w_h\) winners, so the outgoing surplus is at most \(2\eta N\) (the load ceiling is \(2n<N\)); for a fixed incoming host at most one winning entry is present at each hub and there are at most \(N\) such entries, independently discarded across hubs with probabilities at most \(2\eta\) conditional on the winners. Hoeffding at \(10\eta N\) and the union over hosts fit the same failure budget. Consequently, besides at most \(30\eta N\) pairs per host, every edge in the actual graph \(H_A\) belongs to \(Q^+\) or is a normal edge left vacant by the ordinary matching. Further real assignments can only decrease this upper count.

\subsubsection*{2. Pointwise lower pressure on a normal edge}

We show that every retained normal pair \(yz\) has fractional ordinary load at least \(1-b_0\). It is enough to check \(yz\) outside the sparse set of §1. We give the lower comparison explicitly: a lower \textbf{degree} bound alone would not suffice. Keep the estimates of \hyperref[src:Separate-shadow]{Separate-shadow} (SS), \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE) and SE with their specified counts and ceilings. Nonnegative omitted actual terms are harmless on this side; each omission must nevertheless pay its ideal term. The estimates are for the law before matching; conditioning on a future matching output is never used.

\textbf{Internal edges.} Follow SS §4 step 2 and EE §6 in both orientations. Omit exceptional guests from the lower calculation at their ideal cost (at most \(UD\) guests, each with at most \(N\) edges and allowed ideal density at most \(X^2\) per edge). Omit exceptional-primary atoms and edges at special positions at the same cost as in the upper calculation. The nonmeeting primary integration, including exclusions at its sampling step and the shift of its normalizer, has absolute error at most \(10^7 YX^7\zeta\) for both orders, by SS step 2: this estimate bounds the omitted labels by their absolute contribution. The same integration with no earlier direct factor uses the free-pin or unattached law.

There are two additional distance losses in reversing the upper calculation: a direct predecessor of the primary near either prescribed label, or the secondary anchor near either label. Group the deterministic edge counts on these anchors before the draws, once per opposite label and direction. At a direct predecessor use the SS §3 fixed-neighborhood estimate on that group, before doing the primary conditional average. At a later secondary use the same estimate \textbf{on the actual removed terms}, not as a coefficient in the earlier conditional average. In each case the affected mass is at most \(\omega N^2\) per array. A term stripped to its normalized two-position scale costs at most \(2YX^6\) by SS §4, or less for its ideal replacement. These grouped arrays have total at most \(10N\) per guest: an internal edge is counted at most once at each specified predecessor type. Exclusions of a sampled primary near a prescribed label are charged inside its average by the same omitted-label bound; inadmissible guest slots are paid by the original sparse two-slot estimate. Thus allowing \(10^6 U^{19}\omega\) for the remaining scalar and geometric terms as in SS, the upper comparison here is also a lower comparison with the displayed losses. In particular no incidence at a realized forbidden address is presumed independent of the blocked choice.

\textbf{Primary edges.} Consider primary at \(y\) and child at \(z\). In SS §3 (3a) and SE §2 use the weights \FitDisplay{b_a=N\sum_v\Pr(v\mapsto z\mid a\mapsto y)\le X m_a} on first children at the primary, and the extra factor \(G_i(z)\le X\). Here \(m_a\) counts its primary edges, \(G_i\) is the normal slot tag, and the conditional law in the formula is the ideal transition law. Use the nonexceptional guest and nonexceptional primary classes. Discard all bridges at their primary edge in this lower calculation: each has only one primary edge, there are at most \(4\eta N^2\) links in total, and its ideal point cost is at most \(X^2/N^2\) before restoring the physical tag. These omissions are fixed by the input. In particular there is now no later attached anchor to test, nor a special first child. The exceptional-primary and two-earlier-direct meeting-child costs are as in SE, after multiplication by the stated extra bounds.

All adaptive excluded sets in SE are still charged by the same \emph{unweighted} structural majorants. The fixed extra slot is bounded by \(X\) on each such loss. In the earlier replacement it is just the additional factor already tested in EE §5: use (B) with the extra slot for a free pin, the two-slot star \(U_i(y)G_i(z)\) after removal of a new predecessor, and the old-label smoothing followed by that same star for an old one. The names \(y,z\) are far on the normal edge. Thus the SE fixed-host error \(10^{11}X^2Y^2\zeta\) is multiplied by at most \(X^3\), including the restored physical tag. No averaging step gains a new direct factor.

One extra restriction requires care. A direct predecessor \(p\) of this primary might be near \(z\), so the child would be forbidden. At the sampling of \(a\) this is already known. Include the restricted list in the stopped fixed-host estimate of SS, using zero contribution when \(p\) is not near \(z\). Its predictable total, on the same normalized scale, is at most \(3XY\cdot X^3\omega\): the primary has at most one earlier link, placement at \(y\) costs at most \(3XY/N\), and the grouped \(m_a\)-mass at such predecessors is at most \(\omega N^2\) by the fixed-neighborhood test. Equivalently, remove this predictable part before evaluating the full predecessor test. No conditioning on a successful later placement is needed. If the earlier neighbor is linked by a bridge, it does not impose this child restriction. This exhausts the free-position restrictions of Atom-bulk §5. Both orientations are treated.

These additional tests are just the old scalar lists with one prescribed label or a structural subclass and the same \(10N\) majorants. The stopped placement estimate uses weights \(\le m_a\) after dividing out \(X^3\); the predictable near-predecessor indicator can only decrease its jump and conditional second moment. The raw/slot lists are already the EE and \hyperref[src:Public-tests]{Public-tests} ones, not arbitrary late choices of arrays. The fixed finite replication (two orders, two labels, role and predecessor types) fits their polynomial budgets.

Summing, including the original ideal count error and using \(Y\ge X^4\), the total additive pressure loss is below \FitDisplay{10^{16}X^5Y^2\zeta+10^9 U^{19}\omega
                <10^{-17t-406}+10^9 U^{-7}.} Indeed the structural meeting and bridge costs are bounded by \(100X^3\eta\); the SS and SE error terms just enumerated are smaller than the first allowance. The ideal numerator by (P1) is \((1-1/N)(r-p)\) up to the structural and sparse terms just paid. Dividing by \(r-p+a\) loses at most \(X(a+2/N)\) from one. Together these errors are below \(b_0\). This proves the claimed lower pressure.

\textbf{Row-error version.} It suffices for the lower proof to have the following weaker conclusion if an exposure suppresses extra positions. On retained normal pairs let \(q_{yz}=1-\text{ordinary load}(yz)\). Allow instead \FitDisplay{q_{yz}\le b_0+d_{yz},\qquad d_{yz}\ge0,\qquad
                   \sum_z d_{yz}\le U^{-8}N\quad\text{(R)}} for every \(y\). This is a hypothesis to check for a modified exposure, not a consequence of a row total alone. For example it suffices to sum each additional nonnegative omitted term over \(z\) at fixed \(y\), including the opposite orientation and its bounded multipliers. Pairs discarded in §1 can always be put in its deterministic loss instead.

\subsubsection*{3. Tests on the unmatched pairs}

For each test 1 list of distinct host labels \(S_0\) and distinct row indices \(T_0\), \(|S_0|+|T_0|\le4\), and nonempty \(L\subset S_0\), count the sites \(w\notin S_0\) with: * raw successes \(Z_i(w)\) for \(i\in T_0\); * membership in \(Q^+\) for \(vw\), \(v\in S_0\setminus L\); * retained normal edges \(vw\), \(v\in L\), left vacant by the ordinary matching.

After exposure and before matching the first two conditions and the normal token identities are fixed. We claim that the observed count differs by at most \(\nu N\) from the sum over the same terms with the last vacancy indicators replaced by \(\prod_{v\in L}q_{vw}\), using PM's \(\nu=U^{-21}\). No independence between the removed edges is asserted.

Use the \hyperref[src:Split-rates]{Split-rates} potential of a token with terminal observable one if left vacant, zero otherwise. It equals \(q_{vw}\) until removal. In each term multiply the at most four factors, using frozen values at removed tokens. Given current history the first-order increments each have mean of modulus at most \(3\lambda\beta+8B\lambda^2\), with \(\lambda,\beta,B\) here the matching parameters. Any higher-order term is bounded in absolute mean by \(\lambda\bar b+16\lambda^2\): two distinct specified tokens must be removed, which requires a shared mark, with total probability at most \(\lambda\bar b\), or distinct incident bits, with total probability at most \((4\lambda)^2\) by independence and PM §2. The total drift is therefore at most \FitDisplay{JN\{4(3\lambda\beta+8B\lambda^2)+11(\lambda\bar b+16\lambda^2)\}
      <\nu N/10} by \(\bar b=U^{-45}/\log N,\ J\lambda<U^{.01}\).

The supports of different \(w\)'s in one test are disjoint as \(w\notin S_0\). Use PM §3's two exposures: at most \(4N\) tokens in the support, then at most \(4BN\) in edges potentially isolated on it. A change of a mark costs at most \(2(B^2+2B)\): telescope affected products in factors of range one; each token is read at most once. The variance proxy is at most \(16\lambda BN\cdot[2(B^2+2B)]^2<U^{19}N\). At \(U^{-55}N\) deviation per exposure the exponent is at least \(U^{-131}N\). The final active support count has the same estimate using just the first exposure and conditional survival exactly \(s\). Its final upper bound \(4s^JN+JU^{-55}N\le5U^{-22}N\), plus the two-exposure deviations \(2JU^{-55}N\le2U^{-22}N\) and drift, is below \(\nu N\). The extra lists number less than \((4N)^8\); the estimates hold at \(N\ge U^{165}\) with the same stopped convention, degree and codegree budgets. The matching and actual backup remain unchanged.

\subsubsection*{4. Raw losses on the lower side}

For the secondary color use one extra degree test at each host. Its raw degree is at most \(2N/Y\) by independent subcolors of intensity \(1/Y\). The special-position test of MQ §4 has a sharper initial mean than its unrestricted bound. For a given host \(y\) and a special position to be assigned there, the opposite, already placed anchor \(x\) must satisfy that \(xy\) has secondary color. Each such \(x\) has at most \(2\zeta N\) incident links, deterministically. Thus the initial total at \(y\) is at most \FitDisplay{(2N/Y)(2\zeta N)(2YX^3/N)=8X^3\zeta N .} The estimate is conditional on the realized anchors; this is a counting bound, not an independence assertion. Retain the MQ one-site test and actual backup charges, counting lost raw pairs at the two anchor ends separately as before. Then \FitDisplay{\Delta(Q\setminus H_A)/N
       \le 10U^{-15}+2\zeta+8X^3\zeta+2\nu+2U^{-6}
       <10^{-27t-470}<\Gamma p_-^4/10^8 .\quad\text{(L)}} For example the principal term satisfies \(8X^3\zeta<10^{3t+20-5u}=10^{-27t-480}\). The new raw-degree test fails with probability at most \(N\exp(-N/(3Y))\), within the physical test allowance.

\subsubsection*{5. Mixed common neighbors}

Write \(s_0=|S_0|,\ j=|T_0|\), and \(u_i\) for the required free fraction at row \(i\) (not the logarithmic size \(u\)). Use the raw independent upper arrays \(Q^+,Z\) before exclusions. For every \(L\subseteq S_0\), the first two conditions of §3 have count at most \FitDisplay{N(p+2Xa)^{s_0-|L|}\prod_{i\in T_0}(u_i+a)} plus the independent-array deviation of Direct-path-size §2. These are ordinary sums of independent bounded variables over the variable sites, and the constant-factor enlarged family is covered by that same proof. The actual free rows after exclusions are subsets of the raw successes.

Expand an upper bound on the actual intersection, choosing at each physical factor either \(Q^+\) or an unspent normal token. Charge \(30s_0\eta N\) separately for the exceptional edges of §1. For nonempty \(L\), §3 bounds the vacancy term by \(b_0^{|L|}\) times the raw count plus \((\nu+4U^{-8})N\); the latter summand uses (R) by telescoping products in \([0,1]\). This gives the upper estimate \FitDisplay{N(p+2Xa+b_0)^{s_0}\prod_{i\in T_0}(u_i+a)
               +\big[120\eta+16(\nu+4U^{-8})\big]N} plus at most 16 finite deviations. On the lower side use the independent comparison arrays and their delayed replacements in \hyperref[src:Delayed-masks]{Delayed-masks} as in \hyperref[src:Tuned-AB]{Tuned-AB} test 1. The count is at least \FitDisplay{N(p-2a)^{s_0}\prod_{i\in T_0}u_i
                    -4\cdot10^{-27t-470}N} apart from the same finite allowances and the row errors explicitly paid in Direct-path-size. The physical change here uses (L), not the coarser symmetric-difference estimate.

Compare both to \(N d_A^{s_0}\prod_{i\in T_0}u_i\), where \(d_A=p+(1+\delta)/n\). Indeed \FitDisplay{\frac{2Xa+b_0+3/n}{p_-}+\frac{a}{\delta_-}<\frac\Gamma{10^6},
 \qquad
 120\eta+16(\nu+4U^{-8})+4\cdot10^{-27t-470}
               <\Gamma p_-^4/10^5 .} The reference is at least \(p_-^4N\), and the direct finite allowances are below \(\Gamma b_*N/100\), with \(b_*\le p_-^4\). Hence this is the required relative accuracy \(\Gamma/10\), simultaneously including mixed parity rows.

Finally the retained test 3 groups need only the original \(8aN\) loss at reference \(2p_-\lambda_-N\), since \(a<\Gamma p_-\lambda_-/10^5\). Test 4 uses the direct absolute (P3) estimate in the opening display and \(12a/\delta_-\ll\Gamma/100\), not the superseded cubic comparison. Tests 2 and 5, with all fixed occupancy and endpoint multiplicity constraints, are unchanged. The parity condition \(a<\delta_-^2p_-/10^5\) and Parity-scale apply; the remaining sparse and path conditions must still be checked by the calling join. \(\square\)
\subsection{Relative Mixed Physical Tests at the Paired Path Entrance}\label{src:Relative-paired-entry}
\noindent\emph{Archival source: }\nolinkurl{proof/Relative-paired-entry.md}\par\smallskip\noindent\emph{Relative mixed physical tests at the paired path entrance}\par\smallskip
This replaces only the absolute order-four physical comparison in \hyperref[src:Paired-path-entrance]{Paired-path-entrance}, \hyperref[src:Restricted-AB]{Restricted-AB} and \hyperref[src:Thicker-path-stock-entry]{Thicker-path-stock-entry}. Keep their actual graph and free sites, parity leaves, request quotas, all \(\mathrm{DE}\) inputs and the full/active convention. This is a terminal transfer, not a new exposure, vacancy or backup lemma.

Use \(U=10^{224}\), \(N=2n+1\), \(m=N-1\ge10^{4900}\), the same \(\delta,\lambda,\sigma_0,\sigma_1,p,\Gamma\) as in Thicker-path-stock-entry, including \FitDisplay{p_-=1.12\cdot10^{-84}\le p\le 2.112\cdot10^{-83},
 \quad \delta_-=.5\cdot10^{-40},\quad \Gamma=10^{-343},
 \quad a=a_A=3\cdot10^{-576}.} Continue to use \(c=\xi_{\rm path}=10^{-1350}\) and \(\Pi\le U^{4.8}\). Set \(q_A=p+(1+\delta)/n\), the density of the actual physical remainder \(H_A\) before paying parity. Keep the original real edge budget and \(\Delta(H_A\triangle Q)<4aN\), where \(Q\) is the original raw graph of density \(p-2a\). The difference cap is used only at order one and for the retained per-row marked adjacencies, not for the large mixed tests.

\subsubsection*{1. The smaller local physical input}

A \textbf{test} has \(k\) fixed physical requirements and at most \(4-k\) fixed guest-row requirements (\(0\le k\le4\)). Use the unpaired variable label with the mixed union \(J\cup K\) for A1/B.v, and both fixed reference orientations of the paired test with disjoint lists \(T_1,T_2,T_3\) for C. In a paired test each candidate is one index, and the physical requirements each specify the tested side. Exclude indices meeting any fixed physical name, and for the ordinary test omit the fixed names themselves. The fixed singleton is dealt with by the original unpaired tests, not by a fictitious mate. A \(J_0\) row asking for both sites of a tested index uses just one raw bit. Distinct paired indices in a single variable-guest test instead use distinct bits, with incompatible requirements having count zero. Write \(M=N\) or \(n\) according to the test, \(u(T)=\prod_{i\in T}u_i\) with one factor for each distinct required row, and \FitDisplay{E_k=\Gamma p_-^k\delta_-^{4-k}N/10^5 .}

Use the following \textbf{pre-trim} comparisons. They concern real leftover edges, not just their expected degrees.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There is an upper raw graph \(Q^+\) of density \(p_+\!'\) between \(p-2a\) and \(p+10^{-500}\); it contains \(Q\). For \(Q\) and \(Q^+\), their raw mixed counts concentrate about their independent predictions \(M(p-2a)^k\prod_i(u_i+a)\) and \(M(p_+\!')^k\prod_i(u_i+a)\), respectively, with error at most \(E_k\). An independent-pair coupling with raw mask bits suffices; no such independence of \(H_A\) is needed. In addition the \(Q^+\)-only support of any \(k-1\) physical requirements has size at most \(2(2p)^{k-1}N\) for \(k\ge2\).
\item
  Outside a graph of maximum degree \(U^{-3.40}N/8\), every edge of \(H_A\setminus Q^+\) is an uncovered ordinary physical token. For each list through one specified normal physical factor and \(k-1\) actual \(Q^+\) factors, include the one-hole test of \hyperref[src:Pair-vacancies]{Pair-vacancies}. For each two specified normal factors include its pair-hole test, dropping the other conditions if convenient. These are fixed lists when ordinary matching begins. Across variable sites each tested physical token occurs at most once in each coordinate (and the two in one term are distinct). Actual later use of a normal hole can only decrease its count. Require the one-hole bound \(U^{-2.36}m'+U^{-3.17}N\) on a list of length \(m'\) and the pair bound \(U^{-3.17}N\).
\item
  For \(k\ge2\), for each specified position \(j\) of each physical test, the number of candidates where its \(j\)-th physical edge lies in \(Q\setminus H_A\) and the other \(k-1\) required edges lie in \(Q\) is at most \(E_k\). It is enough to compare with the upper count on \textbf{all} such candidates, ignoring raw masks. Alternatively keep the raw masks in this test, as exactly in item 1. This is a relative raw-loss input on actual repairs and previous raw spending. It is not implied by the symmetric-difference cap.
\end{enumerate}

These assumptions are simultaneous for the declared finite tests. In particular in item 2's one-hole support it is not necessary to multiply by a factor coming from any mask.

\subsubsection*{2. From raw tests to actual A1, B.v and the two C sides}

For \(k\ge2\) upper-bound the actual graph contribution by the raw \(Q^+\) contribution, counts with a single exceptional normal hole and every other physical factor in \(Q^+\), and counts with two normal holes. Also allow the exceptional degree in item 2 at each fixed name. The excess beyond \(Q^+\) is at most \FitDisplay{N\left(2kU^{-2.36}(2p)^{k-1}
          +(k+\tbinom{k}{2})U^{-3.17}+kU^{-3.40}/8\right)< E_k .} Indeed the first term's reciprocal decimal exponents for \(k=2,3,4\) exceed \(610.4,692.6,774.8\), respectively; those of \(E_k/N\) are below \(596.51,640.16,683.81\), and the other terms have reciprocals exceeding \(10^{708}\). This upper bound is valid for \textbf{actual} trimmed masks since they are subsets of their raw masks. For a lower bound begin with \(Q\), removing only the at most \(kE_k\) raw qualified candidates lost from the graph by item 3. Neither argument requires independence after matching. For \(k=1\) instead use \(4aN<E_1\). For \(k=0\) leave the old independent mask comparison unchanged.

To use the actual trim on the lower side, qualify the remaining candidate set on all raw bits and on the physical comparison before drawing any trim order. Deterministic forbidden labels (and full forbidden pairs in \(J_0\)) cost at most the unchanged row caps. In any tested row the allowable successes are then thinned by independent uniform order. The set of whole indices discarded is a uniform subset of the allowed raw successes, of size \(O(aN)\); the optional partial index and singleton cost at most two exceptional candidates. The analogous unpaired deletion is a uniform subset of the allowed labels. Therefore for a fixed qualified set \(I\) the conditional loss at one row is at most \(20a|I|/\delta_-+d_A^*+2\), using the same hypergeometric deviation as in the old finite ledger, with \(d_A^*=a\Gamma b_{\rm loc}N/(10^{12}(D+1)^4)\). Here a row requiring both sites on an index counts the one removed index once, not two independent trials. For at most four rows sum these bounds without conditioning on another row's trim. This is loss within support; a worst-case \(O(aN/\delta_-)\) subtraction would not prove the result.

Replacing the raw mask probabilities by \(u_i\) and either raw physical probability by \(q_A\) changes the full product relatively by at most \(100(a/\delta_-+(10^{-500}+3/N+2a)/p_-)
<\Gamma/10^5\). All finite exclusions and deviations, and the positive comparison errors in the preceding paragraph, have total below \((\Gamma/10)M q_A^k u(T)\): the leading order is at least \(N/3\), and the errors proportional to \(E_k\) total at most \(6E_k\). The old finite ledger for \(b_{\rm loc}=10^{-835}\) is stronger than needed for omitted names, forbidden indices and independent trim exponents here; the tolerance \(a\) has only increased. After B pays the existing real parity leaves, compare on the same remaining \(H_B\) using its unchanged at-most-\(4cN\) incident cost, \(8DcN+8D\) bound and density change. They are far below \(\Gamma p_-^4N\). Thus the old B.v and both paired-reference inputs to C hold on the intended restricted test list, with the original relative tolerances. The fresh reference signs of C are not conditioned on any of these counts.

\subsubsection*{3. Retained marked tests and the suffix}

For the \textbf{row} comparison A3 only \(J_0,J_2\) are used. Their anchor density is \(2\lambda\); it is enough to have raw P3 row error at most \(\Gamma p_-\lambda_-N/100\). Changing the graph, the density and the subsequent B edits still costs \(O(aN+cN+1)\) and fits this positive forecast. All tested free labels are still in the original allowed raw mask, so the P3 separation guard is unchanged.

For the \textbf{column} comparison A4 the quantitative raw P3 allowances may be taken separately: \FitDisplay{\begin{array}{c|c|c}
 \text{rows}&\text{free labels in the retained list}
           &\text{absolute raw error divided by }N\\ \hline
 J_0&0,1,2&\Gamma\sigma_{0,-}\lambda_-\delta_-^2/100\\
 J_1&0,1&\Gamma\sigma_{1,-}^2\delta_-/100=5\cdot10^{-656}\\
 J_2&0,1&\Gamma\sigma_{0,-}\lambda_-\delta_-^2/100 .
 \end{array}} Indeed the minimum positive products are respectively at least \(2\sigma_{0,-}\lambda_-\delta_-^2\), \(2\sigma_{1,-}^2\delta_-\), and \(\lambda_-^2\delta_-\). For \(J_0\), collapse repeated tested indices and keep the exact zero if an anchor's own index is requested free. For \(J_1\) both the anchor-and-free and the separate unmarked two-free A2 forecasts are required on \emph{all} distinct labels, including eventual mates. No doubled-mask marked A4 test for \(J_1\) is used: the thicker F proof asks for one free site with the anchor, or for two free sites with no anchor. The old conditioned qualified-row thinning across different guests gives the same relative bounds, since \(12a/\delta_-\ll\Gamma/10^5\). No use of A2 or of endpoint multiplicity A5 changes.

All other entrance inequalities remain in force, independently of these comparisons. For example \(a<\beta^4\delta_-/10^9\) for \(\beta=p_-\delta_-/100\); the real parity budgets and Hall estimates have their old inputs. Using this comparison in place of (RA), the paired trimming and C sign comparisons, the real-rank D/E, thicker F and paired fibres G use exactly the same forecasts, thresholds and maps as Thicker-path-stock-entry. In particular the bound that results is \textbf{conditional} local \(m\ge10^{4900}\), not a new common cutoff or a claim that any approximate degree graph suffices.
\subsection{Relative vacancy tests for the explicit path packing}\label{src:Relative-Path-PN}
\noindent\emph{Archival source: }\nolinkurl{proof/Relative-Path-PN.md}\par\smallskip
This is a supplement to \hyperref[src:Path-PN]{Path-PN}, not a new assumption on the host or path law. Keep its hypotheses, rank, parameter choices, and (D1). The improvement is that an error on a fixed test with \(s\) surviving candidate terms is charged against \(s\), not the whole host order \(m\). This avoids feeding small anchor classes or high-order common-neighbour densities into the tolerance \(h\). It applies to the one- and two-block versions.

\subsubsection*{Statement}

Specify the vacancy tests of Path-PN §1 before the path packing. Each uses at most \(m\) terms, each a coefficient of modulus at most one times a product of at most \(4k\) distinct vacancies; each resource token belongs to at most \(4k\) terms of that test. Drop identically zero terms or combine them as desired before fixing the support size. Fix \(0<\zeta\le1\) and require every nonempty test to have \(s\ge\zeta m\) terms. Empty tests are exact. In addition to (D1) require \FitDisplay{m\ge
 \max\left\{\left(\frac{4a_\star H_0}{\zeta}\right)^2,\quad
            \left(\frac{1000(k+1)}{\zeta h}\right)^2\right\}.\quad\text{(RPN)}} Here \(a_\star,H_0\) are the two parameters in \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} for the actual Path-PN call, with \(\alpha=\mu=(h/(100kZ))^4\) and \(Z=Qh^{-2k}\). Then one completion satisfies every such test with absolute error at most \(Q^2 h s\) from its prediction using the Path-PN target vacancy fractions. Auxiliary matching tests for unmatched paths in an entire forest or incident at a fixed endpoint still have error \(\mu m\), even when that count has few possible terms.

If a paired-index test has to drop at most \(2k\) terms containing a repeated physical token, apply this statement to the reduced test with the appropriate lower \(\zeta\); restore the terms with absolute error at most \(2k\). This is also at most \(hs\) under (RPN). Deterministic class restrictions are imposed before counting \(s\). In particular the statement uses neither relative accuracy on a possibly tiny \emph{weighted sum} nor a minimum size on every subset of the host.

\subsubsection*{1. The local scale in the bounded-rank matching}

The proof of the quantitative potential nibble allows a different scale \(s_t\le m\) for each test, with at most \(Cs_t\) terms and at most \(BCs_t\) supported vertices, provided \(s_t\ge\zeta m\). The individual observable values and their term incidences are unchanged. In the proof ledger, the entire preservation of active vertex sums, the pair cap \(\kappa_{\rm PN}/\log m\) and the union count of their observations still use the ambient \(m\). Only the per-test potential estimates use \(s_t\):

\begin{itemize}
\tightlist
\item
  The drift bound is a per-term bound summed over at most \(Cs_t\), hence at most \(M s_t\lambda(\beta+\xi+\lambda+b_\star)\). Over the \(J\) rounds it is below \(\alpha s_t/10\).
\item
  The two-stage exposure at a fixed test investigates the marks meeting its support and the outside marks hitting its provisional matching. Both sets of probabilities sum to at most \(4(B+1)^2(C+1)s_t\): the support bound is \(BCs_t\), and there are at most that many provisional edges, since they are disjoint and each meets the support. The test's change bound \(L\) uses only incidences per vertex, not the number of terms. At tolerance \(\nu s_t/2\) in each stage the original Bernstein calculation gives failure at most \(4\exp(-s_t/H_0)\). The still-active support count has the same bound using just the first exposure.
\item
  Since \(s_t\ge\zeta m\) and \(\log m\le\sqrt m\), (RPN) makes this failure at most \(4m^{-2a_\star}\). The original union bound over all tests and rounds, including the ambient active-sum estimates, therefore still applies. The active support ends at at most \(e^{-A}BCs_t+J\nu s_t\), and replacing its potentials by uncovered values and summing the deviations costs at most \(\alpha s_t\), exactly as in the ledger.
\end{itemize}

Thus the same hypergraph matching gives error \(\mu s\) for a vacancy test with scale \(s\), and still gives \(\mu m\) when the scale is set to \(m\) for the auxiliary missing-path tests. Using either scale concerns only proof estimates, not different matching runs.

\subsubsection*{2. Relative control of the reserved split}

Use Path-PN §§2--3 with its same fractional laws and independent reservation of each physical and slot resource with probability \(h\). Fix the usual mass, per-resource load and star events. Also require at most \(8kh s\) reserved tokens in the support of each designated test. The support has at most \(4ks\) distinct tokens, and its indicators are independent; a Chernoff bound gives probability at most \(\exp(-hs)\) of failure, for example by comparing with \(4ks\) trials. Its union bound is below \(1/10\) under (RPN), with room for the mass and star events from (D1). All supports were fixed before exposing the split.

Run the matching with the scales from §1. In a test after this ordinary matching, terms touching any reserved token cost at most \(32k^2 hs\) in all, by the term incidence bound. Off these terms each vacancy's fractional prediction differs from its required target by at most \(4Qh\), and the product costs at most \(16kQh\). The additional matching deviation is \(\mu s\). In particular this part is bounded by \((32k^2h+16kQh+\mu)s\).

\subsubsection*{3. Relative control of the actual repairs}

Fix the split and an ordinary matching with its required estimates. In each successive backup embedding sample from the normalized backup law conditioned on being legal and avoiding the prescribed saturation caps in Path-PN §3. Its acceptance probability before this conditioning is at least \(1/2\) for every admissible history, by that section's deterministic loads. Consequently any specified placement of \(j=1,2\) distinct interior positions costs at most \(4Z/m^j\) \textbf{conditional on the past}. No choice is conditioned on successful future repairs. The unmatched set is already fixed and has at most \(\mu m\) paths in any forest or at any fixed anchor label, and at most \(\mu m^2\) total.

For a particular physical token \(xy\), the sum over the repair sequence of its conditional use probabilities is at most \(8(k+1)Z\mu\). Indeed at most \(2\mu m\) paths have one of \(x,y\) as anchor; use the one-position bound on its prescribed next position if it could spend the edge as an attachment. All other uses need two interior positions at the two labels. There are at most \(2k\) ordered roles per path and at most \(\mu m^2\) paths, so the two-position bound pays the other term. A path cannot spend an edge between two fixed anchors (all paths have length at least four). A slot token of one guest likewise costs at most \(4k Z\mu\), by at most \(k\) roles on each of its at most \(\mu m\) missed paths. These are deterministic compensator bounds, uniform in histories, not assertions of independence across repairs.

For a test with \(s\) terms, let a hit be a backup path consuming any token in its support. The cumulative predictable probability of hits is at most \(64k^2 Z\mu s\le hs/100\) by the support size. For adapted zero-one variables, multiplying conditional moment bounds at parameter one shows \FitDisplay{\Pr(\#\text{hits}\ge hs)\le
       \exp[-hs+(\mathrm e-1)hs/100]\le\exp(-hs/2).} Indeed the exponential of their cumulative sum minus \((\mathrm e-1)\) times their cumulative conditional means is a supermartingale. The union bound under (RPN) again succeeds. A hit can alter at most \(8k^2\) terms, because a single embedding consumes at most \(2k\) resource tokens and each occurs in at most \(4k\) terms. Each product is in \([0,1]\) before its coefficient, so repairs change the test by at most \(8k^2hs\). Combining with §2 gives total error less than \(Q^2hs\). This includes all repairs, not just the main matching. Exact edge and slot packing, and exact block densities from the prescribed side counts, are unchanged. \(\square\)
\subsection{C: Rescaling the Aggregate Stock Without Changing the Packing Criterion}\label{src:Rescaled-C}
\noindent\emph{Archival source: }\nolinkurl{proof/Rescaled-C.md}\par\smallskip\noindent\emph{C: rescaling the aggregate stock without changing the packing criterion}\par\smallskip
This supplement gives an alternative to \hyperref[src:Tuned-C]{Tuned-C} using exactly its packing construction, with a revised three-cell heavy/light threshold and explicit resource rebalancing. It does not alter the frozen C, M, VL, or earlier cutoff files.

Write \(N=2n+1\). For every integer \(n\ge10^{1800}\), a finite list of trees of at most \(n\) edges and total at most \(Nn\) packs into \(K_N\) if \FitDisplay{\sum_F (s(F)-1)^+\le \Gamma n^2,\qquad
       \Gamma=10^{-920}/4 .} Here \(s(F)\) counts nonleaves. More precisely both conclusions of C hold with \(c=\gamma/4\), \(\epsilon=10^{-20}\gamma^2\) and the same interpretation as in C. The abundance threshold passed to S/P is \(\Gamma/162=10^{-920}/648\). Relative to Tuned-C this increases the admissible aggregate stock by a factor \(10^{2700}\). It does not by itself bound or settle the other two quantitative branches.

\subsubsection*{1. Replacement parameters and minimum scales}

Use \hyperref[src:Aggregate-core]{Aggregate-core} (C), \hyperref[src:Mixed]{Mixed} (M), \hyperref[src:Variable-linear]{Variable-linear} (VL), \hyperref[src:Effective-C]{Effective-C} (E), and \hyperref[src:Tuned-C]{Tuned-C} (T). Retain E §§1--5 and T only to the extent specified below, and never use E §6 (the original profile/offset benchmark). All parameters are fixed before \(n\); \(\theta_h\) below is the heavy-site threshold called \(\theta\) in VL, not the abundance of the joint proof.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Function
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Values
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Near/far split and block reserve & \(\eta=10^{-16}\), \(\delta=10^{-22}\), \(\rho=10^{-43}\), \(\theta_h=10^{-45}\), \(\alpha_{\rm sample}=10^{-10}\). \\
Blocks and active-core scale & \(\beta=10^{-142}\), \(\gamma=10^{-300}\), \(b=2\lfloor\beta n/2\rfloor\), \(T=\lceil4\gamma n\rceil\), \(\gamma'=T/n\). Take \(c=\gamma/4\) everywhere. \\
Regular placement & \(C_g=10^{43}\) (the good-site multiplier), \(K=10^{49}\) (the load multiplier), \(\lambda=10^{-53}\), \(\varepsilon=10^{-31}\), \(z_m=\rho^8=10^{-344}\) (the mask discrepancy), \(\sigma_m=.001\) in diffuse pools. \\
Exceptional count and donor size & Set \(f_{\max}=10^{-53}n\) in place of the old \(\rho^2 n\) bound on \(f\). In the far case \(h=|W|\in[10^{-23}n,1.5\cdot10^{-23}n]\); in the near case \(h\in[10^{-9}n,1.5\cdot10^{-9}n]\). \\
C ordinary mass and damage cap & \(\epsilon=10^{-20}\gamma^2\), \(B_*=10^{-30}\beta n\), \(a=10^{-33}\beta\), \(D_0=\lceil64/\gamma\rceil\), \(\zeta=10^{-4}\gamma^2\), \(\sigma=10^{-4}\), \(\delta_*=10^{-12}\); \(\alpha_{\rm C}=(1000D_0)^{-1}\). \\
Exceptional-site classes in VL §6 and M §§2--4 & Use \(w> m^{.95}\) for heavy and \(w\le m^{.95}\) for light, with \(m^{.05},m^{.10},m^{.15}\) in place of \(m^{.01},m^{.02},m^{.03}\) for counting. All weight and degree caps, \(J=10^{30}, K_0=10^{50}, H=10^4\), are unchanged. \\
\end{longtable}

We have \(1/n\le10^{-1800}\), \(b\ge\beta n/2\ge n^{.9}\), \(T/b\le10^{-157}\), and \(T\le5\gamma n\). Here \(a\) is C's threshold fraction for high vertices, not a bin mean. We retain all integer roundings, as with \(D_0\) and \(B_*\).

\subsubsection*{2. Blocks and reserves}

Use the class and permutation construction of E §2, with the bounds below replacing the estimates in T §2. There are at most \(100\rho^{-2}=10^{88}\) classes. With \(r=2/\theta_h=2\cdot10^{45}\) and \(L=100r^3=8\cdot10^{137}\), there are fewer than \(10^{136}\) rank-weight buckets per class. Pruning deletes fewer than \(10^{507}\) guests (class count times bucket count times \(100L/\beta\)); short final blocks cost at most \(10^{88}b\le10^{-54}n\). Thus \(f<f_{\max}\). With the same \(100L/\beta\) rare-bucket threshold, at most \(6\cdot10^{136}/\beta\) hypergeometric tests of probability \(e^{-2L}\) are needed. Exact nonreciprocal permutations, their number of earlier or forbidden partners, the diagonal regularization, and the heavy load error \((\rho/10+2\theta_h)n\) follow as in E §2. In particular \(2\theta_h+b/n<.9\rho\). Every unplaced weight remains at most \(2\rho t\).

Replace the old \(T/b\) selection in VL §2.1 by direct tests, as in T. The charge multipliers satisfy \(12000C_g+2\cdot10^7+2r+20<K\). For \(b/22\le q\le b\), the insertion and fixed-host exclusions are bounded by \(\lambda q\) and \(\lambda qt\), respectively, since \FitDisplay{\begin{aligned}
22(T/b)(1+K+14000+(2001+r)K)&<10^{-61}<\lambda,\\
22(T/b)(2K+2+32000K+K^2)&<10^{-57}<\lambda .
\end{aligned}} Also \(11KT\le 1.1\cdot10^{-107}b<10^{-10}b\). Owner exclusion, sample expansion and heavy-reserve arguments are otherwise unchanged. The owner-count estimate \(10^{12}/b<.01\), and the expansion estimates of E §3, apply; \(b\) is already greater than \(10^{1600}\). The lower tail of the sample only improves with \(\rho=10^{-43}\): the coefficient \(.08\alpha_{\rm sample}/(2\rho)\) exceeds \(10\) and the large-\(h\) exponent coefficient exceeds \(100\).

Use T §3's tiny-weight split at \(\varepsilon^2/(1000\log n)\) and its \(k_*\), not E's earlier \(\rho\) split. Mask discrepancy tests in E §3 hold with \(z_m^2 b\ge10^{-688}n^{.9}\); in particular this divided by \(1000\) exceeds \(1+\log(10^6 b^3)\), and \(z_m^2 b/22^4>10\), so the tests over all cuts, including \(42\cdot4^b\) choices, have total probability below .01. The mean mask intersection tested at \(k\le k_*\) is at least \FitDisplay{.001b(\varepsilon^2/(1000\log n))^7\ \ge\ n^{.57}.} Here \(\varepsilon^2=10^{-62}\ge n^{-62/1800}\), \(1000\log n\le n^{.005}\) and \(.001\ge n^{-3/1800}\). The bound \(\exp(2(\log n)^2-n^{.57}/3)\) is below .01 already at \(n=10^{1800}\) and decreases thereafter. The owner/expansion and mask choices can be made separately by block as before.

The deterministic reachability and random-rule compensation used in T §3 hold directly: \FitDisplay{2z_m/(\sigma_m\rho)<\varepsilon,\quad
 \lambda<\min(\sigma_m\rho/2,\sigma_m\varepsilon/6),\quad
 \sigma_m\varepsilon/12000>\rho,\quad
 2\rho<10^{-10}\varepsilon,\quad 10^5\lambda<\varepsilon .} Apply T's denominator correction (error \(2\lambda q\)) and its chord bound, giving failure at most \(2n^{-125}\) per test. The stock bound \(k\tau<.05\) in E §3 still holds since \(\tau\le2\rho\). The terminal mean in the mask test is based on \(\varepsilon\), not \(\sqrt{\rho}\), and \(\sigma_m\varepsilon/2>z_m\). The bound \(1000t/b\) for cell-rounding errors is well below \(\rho t\). All load errors of VL §3 fit in \(\delta t/10\) by the same estimates as T: \FitDisplay{2\cdot10^5\varepsilon+2\cdot10^7/C_g+10^6\rho+100\rho
          <\delta/10 .} Since \(2b<10^{-140}n\) and \(\delta\ll\alpha_{\rm sample}\), VL §4 proves the same \(\lfloor .65t\rfloor\)-regular reserve and remaining degree bounds with that section's original internal-edge ownership.

\subsubsection*{3. Exceptional vertices and narrow donors}

Here \(p\le2\epsilon n\), \(|D|\le2\epsilon n\), as \(\epsilon n\ge1\). The bound \(f_{\max}\) replaces all uses of the old upper cap on \(f\) and \(m\) in VL §§5--7, M §§1--5.3, C §§1--3 and §7, and E §4. These uses are only quantitative smallness comparisons, not lower bounds on reservoir sizes. The following ledger discharges the affected tests. Far averaging still gives at least \(\eta n/10\) donor candidates before excluding \(E,D\); the size class width \(\rho n<(\eta/8)n\) keeps their blocks eligible. Near the ordinary block candidate count is at least \(N-p-|D|-|U_0|-f\), and \(|U_0|\le10\eta M_0+10\) also in C: the extra mass is at most \(\eta M_0 n+n\), each of these extras uses at least \(.1n\). The donor sets \(Y_1,Y_2,W_D,W_0\) can each be chosen as in C since \(b<h/100\); the whole of each block remains in one set. The total \(s=|S|\) is below \(3\cdot10^{-23}n\) far and \(3\cdot10^{-9}n\) near. These also bound the case without giants or ordinary guests (the pure VL branch).

For the original special placements, \(F\le f_{\max}\) far; near \(F\le f+22\eta M_0+3\le45\eta n\). Thus \FitDisplay{F/5+2F/\chi+.042m+.42m < h/100} with \(\chi=\eta/100\) far and \(\chi=.01\) near. Indeed the leading terms are bounded by \(2.01\cdot10^{-35}n\) far and \(9.1\cdot10^{-13}n\) near, versus \(h/100\ge10^{-25}n\) or \(10^{-11}n\). The other donor-placement costs satisfy \FitDisplay{15T+b+J10^{-100}f+2500\gamma'f<h/100,\qquad
             401|D|+15T+b<h/20 .} Moreover \(.2m+.001q<h/100\) for \(q\le9p/8\). In particular this fits the actual \(W_0\) supply, not the full \(W\) with \(Y,W_D\) double-counted.

The M well-separated-slot proof itself is not needed. For its hand-off where \(D_0\) is used in earlier checks, replace the \(10^{-300}\beta\) coefficient in the sufficient bound of M §1 by \(10^{-29}\beta\); indeed \(10^6D_0\epsilon<10^{-29}\beta\) and \(10^6J\epsilon<\rho^3\). The actual ordinary forest and damaged-pair bounds use \(B_*\) (see §§4--5 below), not the \(B_0\) asserted by M for a wholly different placement. The bound \(\gamma'<10^{-200}\) remains valid.

Both exceptional three-cell arguments receive at least \(m\ge1/(150\gamma)>10^{297}\) whenever those arguments are needed, by the same maximum-pile and nontrivial leaf-stock comparison as in E §4. The small assisted remainder in C skips those arguments and retains its separate \(q>K_0\) test. The intervals in the previous footing of E §4 are not assumed. The heavy-site arguments use the new exponent with multiplicity and sites per guest bounded by \(L_m=10^{32}m^{.05}\) including all auxiliary positions. The two losses are \(2L_m^3<10^{-100}m\) and \(20018L_m^3<10^{-100}m\), the latter multiplied by \(m\) in the total lost-weight estimate. In both cases this follows from \(20018\cdot10^{96}(10^{297})^{-.85}<10^{-100}\). For the light random choices the same chord parameters of E §4 give total failure at most \(4m^2\exp(-10^{-6}m^{.05})<.01\). This holds at the stated minimum and persists since the exponent beats \(2\log m\) increasingly. The previously established stopping, rounding, pair-cooccurrence, and Hall bounds are unchanged. The selected/auxiliary-only degree cap remains valid since \(100\gamma'(10209+(J+200)8)<10^{-100}\). In the three-cell stage \(p\le8m\), so this is the needed normalization. The separate spread and guard probability tests need only their original \(d_{\rm spread}\ge K_0/20\) or \(q/L\ge1000\), respectively.

Stocks in C §§2--3 obey \((H+18)m+(J+102)p+3\cdot10^6q<10^{-6}n\). In the spread or assist charge caps use the same absolute parameters in M and C as before: these involve \(\gamma'\) with \(p,q,m\) as shown in their proofs, and their bounds hold already with \(5\cdot10^{-300}\). In particular the \(.001q\) donor incidence exclusion and the \(.001q\) guard-neighbor degree exclusion are distinct tests; the latter follows from \(2\cdot100\gamma'(10^{10}+1)q<.001q\). After the \(K_E,K_P\) and assisted payments, no edge between different \(R\) blocks has yet been spent.

\subsubsection*{4. Ordinary forests, giants and palette join}

Use T §1's same induced matching bound, since deleting degree \(>D_0\) still leaves \(3\gamma n/32\) edges and \(2D_0-1\) colors still give \(\zeta n\) slots. The C requirements of §§1.2,4--7 hold: \FitDisplay{\begin{gathered}
  D_0\le65/\gamma < an,\quad an<B_*/2,\quad
  2\epsilon n/a<h/20,\quad p<\zeta n,\quad D_0p<B_*;\\
  4\epsilon n/B_*+2D_0p/(\alpha_{\rm C}n)+(2p+1)/n<10^{-11},\\
  2D_0^2p/(.03n)<6\cdot10^{-15},\qquad
             2D_0 n^{-1/3}\le130\gamma .
\end{gathered}} For the second line the only non-negligible term is at most \(4\cdot1000\cdot65^2\,10^{-20}=1.69\cdot10^{-13}\). The forest and protected-slot tests and the probability bounds in E §5 thus work without changing any matching or charging rule. The safe-partner bound \(.53\ell b>1.05n\) follows already from \(s<3\cdot10^{-9}n\), preserving the \(.03n\) low-forest slack. For the far Galvin palettes \(s+B_*<.01\eta n\) and \FitDisplay{10209m+(J+200)p+(10^{10}+1)q<10^{-48}n .} Thus the degree bound \((2-.23\eta)n\) stays below the available palette floor. In the near case all linear list slacks exceed \(s+B_*\), including the lists \(>|R|-n>.99n\). At \(Y\) the available-palette bound \((1+\sigma/2)n\) still holds, as \((s+1)/n<\sigma/2\). The unaltered giant pivot supply, distinct off-pivot sets and \(K_U\) orientations do not use any old absolute donor scale. Hence the whole partial decomposition leading into C §7 costs at most \(B_*\) missing degree on each \(R\) label, and every such missing edge lies on a safe pair.

\subsubsection*{5. Exact damaged-pair finish at the new scales}

Here \(\ell=|R|/b\ge1/\beta\), \(\ell/(2n),1/b<10^{-100}\), and \(B_*/b\le2\cdot10^{-30}\). The probability estimate \(6\ell\exp(-10^{-11}\eta^2\ell)<.01\) of M §5.2 holds also at this \(\eta,\beta\); its exponent already exceeds \(10^{99}\) and dominates the logarithm for all larger \(\ell\). The arithmetic of safe selections, edge-disjoint congruence correction on the cycle, and the equality of the remaining totals in M §7 are unchanged. We give the new row, share, and chunk constants explicitly to avoid using any of M §7's old powers of ten.

Write \(u=\max_i(\delta t_i+s+2b)\). Then \(u<2.4\cdot10^{-22}n\) far and \(u<3.01\cdot10^{-9}n\) near. The row difference \(\big|\sum_{j:ij\in G}x_{ij}-t_i\big|\) is at most \(|(\ell-1)b/2-\bar t|+2b\), at most \(5\cdot10^{-23}n\) far and \(1.6\cdot10^{-9}n\) near. For the far bound use \(|\bar t-n|\le1+2ns/|R|\), including the lost giant bins and all other omitted labels; for the near bound use \((1-\eta)n\le\bar t\le n\). The fractional initial shares remain in \([.24\eta,1-.24\eta]b\) far since the bin span is at most \((1-\eta/2)n\), and in \([.495,.505]b\) near. Thus preliminary row changes, rounding, and the \(B_*\) charge give \FitDisplay{(|(T'_i-C_i)/b|)< .001\eta n \quad\hbox{far},
 \qquad
 (|(T'_i-C_i)/b|)<5\cdot10^{-9}n\quad\hbox{near}.} In the near case take correction capacity \(\lfloor10^{-6}b\rfloor\) per pair per direction, replacing \(\lfloor10^{-40}b\rfloor\). In the far case keep \(\lfloor.005\eta b\rfloor\). The cut with smaller side \(j\) has at least \(j(\ell/2-2)\) edges as before, so the two capacities support the corrections: after flooring their available amount per unit smaller side is greater than \(.004\eta n\) or \(9\cdot10^{-7}n\), respectively. The actual complementary shares retain M's far and near intervals, including \(.49b\) as the safe first-share upper bound. The sums on the second side are at most \(.56t_i+.011n\) (the extra near row charge is at most \(1.6\cdot10^{-9}n+\ell/2+2\cdot10^{-6}n\)); hence \(D_i\le .59t_i\) and \(P_i\ge .19n\). The untouched reserve remains of degree at least \(.64t_i\).

In the first graph the excess of maximum degree over its mean \(P_i\) is at most \(2u\): before splitting off the regular second graph, both \(T'_i/b\) and every degree lie within \(u\) of \(t_i\). Consequently the equitable matching sizes are at least \FitDisplay{(1-10^{-20})b\quad\text{far},\qquad
  (1-5\cdot10^{-8})b\quad\text{near},} allowing the loss of one edge from rounding each size. If \(k\) is the actual first share after charging the missing edges, then \(k\ge(\eta/6)b\) far, \(k\ge.43b\) near, and \(k\le(1-\eta/5)b\) far, \(k\le .56b\) near. For either matching fraction \(1-d\) in this display, \(2+k/(1-d)<b\) and \(2+k/(1-d)\le(1+10^{-6})k\). Indeed \(2/b<10^{-100}\), \(d<\eta/50\) far and \(d<10^{-7}\) near. The M §6 damaged-pair recoloring uses \(B_*\le10^{-6} k\) since \(B_*/b\le2\cdot10^{-30}\). The compatible list sizes and prescribed head counts follow unaltered. Thus M §7's final proper colorings cover every edge once. The direct VL §8 finish if the unrestricted guests are all transferred uses the same initial share bounds and even easier undamaged chunks: its adjustment ratio \(5/b+20/\ell<.01\eta\), \(P_i,D_i\ge.22n\), and matching-size bounds \((1-\eta/20)b\) or \(.9b\) all hold for the new \(u\). Nothing changes in undoing padding or mergers.

\noindent\textbf{Dependence pins.}\par
\noindent VL \nolinkurl{a586bda4e25be3c86af156b9e82fda10259a8802817989bfe59764fd175352fc}\par
\noindent M \nolinkurl{f57d645bf658d409990a3979702025743d87b35b13dac36abe5c9733971e468b}\par
\noindent C \nolinkurl{1d162a8dbd37a6d92491b7f2815ff7a4eb27e1f10ec4672d3c7be171898bf2bc}\par
\noindent E \nolinkurl{254132db84eb8ed56d6bd59600c3d17e3629e92e6bdbe4df799af55d2a32256d}\par
\noindent T \nolinkurl{0011cfa79e2a07e10e211dc2c65574e1ee600402a61cadaca0e6c73ae4a63c1f}\par
\subsection{Restore the Actual Factors of a Comparison}\label{src:Restored-factors}
\noindent\emph{Archival source: }\nolinkurl{proof/Restored-factors.md}\par\smallskip\noindent\emph{Restore the actual factors of a comparison}\par\smallskip
This changes the scalar estimates and the old structural size checks of \hyperref[src:Normalized-stops]{Normalized-stops} (NS), for both S and P. It is conditional on a compatible \textbf{independent geometry calculation}: require the public, old, admissibility, exposure, omission, signed and prespecified-set comparisons at the stated accuracies. Restore only the factors in the actual normal or auxiliary role, not a power for each of the at most three hypothetical positions of the earliest estimate. As before, the separate structural, adaptive, integrated suppression and raw-spending costs do not follow from a scalar estimate.

Take \FitDisplay{\begin{gathered}
 U\ge10^{390},\qquad X,h\le U^{.2},\qquad N\ge U^{105},\qquad
 K=\lceil100U^{10}\rceil,\quad\eta=U^{-5},\qquad e=\eta/1000,\\
 \xi=U^{-40},\quad T=\xi N/\log N,\quad
 \omega=U^{-16},\quad \rho=U^{-14},\quad \tau=U^{-22}.
 \end{gathered}} Here \(\rho\) is just an allowed additive error for pin-specific public tests and relative error of the winning counts; it is not a pilot probability. All other normalized comparisons and prespecified-ball mass tests use \(\omega\), except the messages, which use \(\tau\). For backup and higher upper bounds require only continuation one. Retain the same tag bounds as NS.

\subsubsection*{1. Count directions, not the entire skeleton}

We have \(\log N\le N^{.00013}\) by checking at \(N=10^{40950}\) and taking the ratio thereafter. Use \hyperref[src:Mass-exits]{Mass-exits} (ME) and the \hyperref[src:Side-exits]{side-neighbor change}. Thus \FitDisplay{B_0=7N/(eT)\le U^{45.01}N^{.00013},\qquad
 D=\lceil4Ke^{-2}\log N/\xi\rceil\le U^{60.1}N^{.00013}.} We cannot require \(B_0+2<2N/D\) at this order. Instead every hub has at most \(q_0=3N/T\) neighbors in the original hull. Indeed each distinct direction along that hull ends at or leads to one of the original marks, disjointly after deleting the hub. Those marks are the at most \(2N/T\) vertices of effective mass above \(T\), and the extra two parents. This is true also for a promoted hub. All swallowed old neighbors are in the hull; apart from the two withheld leaves every direction out of the hull at a hub is available as a free pin, by the boundary rule. Hence \FitDisplay{q_0+2<2N/D\le e^2T/(2K),\qquad
 w_h\ge e^2T/K-q_0-2\ge 2N/D .} In the first comparison use \(D(q_0+2)\le4U^{100.1}N^{.00026}<N\). We retain \(B_0<N/(10K),\ B_0<eD,\ e^2T>4K^2\), and \(40K^2T<\eta N/10\) directly. No change is made to the definitions of links, meetings, slots, effective masses, or basic and grouped charges. The earlier dyadic-list condition on \(\xi\) is not used; as in NS, the actual pair bounds have to be imposed separately.

\subsubsection*{2. Scalar ledger}

Normalize the stopped coefficients by \(U^6\) as in NS §1. The exponent at tolerance \(\omega N\) remains at least \(\omega^2 N/(10^5U^4T)=10^{-5}U^4\log N\), including the crossing increment. In particular no extra factor of \(K\) is incurred in a basic mass, and the all-guest predecessor masses up to \(10N\) are still scaled before using the squared bounds. Per normalized comparison, the costs from these stopped steps, public averages, pin denominators and atom messages, including the summations and multipliers below, are together at most \FitDisplay{10^{12}\big(U^9\omega+U^7\rho+U^{15}\tau\big)< U^{-5.9}.\quad\text{(SC)}} Here are the details of restoration; the estimates concern the same comparisons as in \hyperref[src:Short-exit-estimates]{Short-exit-estimates} and \hyperref[src:Separate-shadow]{Separate-shadow} (SS), with its extension to \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Normal and direct factors.} Ordinary transition densities, normal slot and normal edge tags and the shadow tag each cost at most \(X\); direct and secondary tags cost at most \(U\). In (C) and an internal-edge comparison the exterior factors on the nonspecial terms cost at most \(X^6\): at most two transitions, two slots, one primary factor and the tested edge. A special or exceptional incidence either uses its explicit exceptional charge or the corresponding marginal error in item 3. The fixed-neighborhood losses for later secondaries and earlier direct neighbors use \(2UX^6\) or less. No extra mask or signed multiplier in (I), (J) or (P3) has modulus above one.
\item
  \textbf{Parent and predecessor.} In SS §2 (3) the multiplier on an averaged unit comparison before the three extra coefficients of the signed lower test is at most \(2X^2U^2\) (initial density at most two, shadow, optional extra slot and at most two direct factors). In the predecessor replacement one of the two direct factors is precisely the one being averaged: the additional direct factors at that predecessor are \emph{inside} its public test. Already used labels and denominator shifts pay the unchanged structural charges separately. Release the main term before smoothing an old predecessor or averaging slots over guests; there is no multiplication of its earlier error by a new error bound. The supplemental RN §2 coefficients (bounded first-child weight, extra slot and normal physical factor) cost at most \(X^3\) more, even counting the extra slot twice. Thus the multiplier on a scalar comparison is at most \(2X^5U^2\le2U^3\). The predictable near-predecessor loss uses \(3X^4U\) or less. The stopped comparison itself, including on an absolute majorant, costs at most \(U^6\omega\) after reversing its normalization. Public comparisons other than the pin terms use the same allowance or less. This gives the first term of (SC), with fixed constants and replications absorbed as below. In particular the error used before the charge stop is no longer the unnecessary \(10^5U^{12}\omega\) estimate; (SC) is small compared with \(\eta\) and still permits the one-sided charge proof.
\item
  \textbf{Messages.} In the main law of \hyperref[src:Tree-messages]{Tree-messages} §2 restore at most two prescribed labels, costing \(U^2\) for their ideal factors. The fixed tags are at most two slots, the internal and primary edges and at most one secondary edge, hence at most \(X^4U\), also covering a single prescribed label. Therefore the absolute marginal error on the natural scale, including normalization, is at most \(8K\tau U^3X^4\). This is an error on the \textbf{whole} prescribed marginal with fixed tags restored. Do not multiply it a second time by slot or edge factors. In (C) and the tested degrees, sum against the absolute guest role weights (at most \(10N\) per guest before restoring \(1/N\)); in the internal pressure sum against at most \(2N^2\) edges before restoring \(1/N^2\). For primary and secondary incidence at a fixed host use the unweighted attachment counts: they are at most \(100N\) by SS (2) without the extra slot, (B), the exceptional-primary cap and the secondary link bound. These estimates precede marginal use: (2) uses only the old, pin and anchor samples. Orientation reversal and the raw multipliers require no additional factor depending on \(U\). Even allowing \(X^3\) once more gives \(8K U^3 X^7\le808U^{14.4}\). The all-order bound uses the unrestricted continuation-one calculation of TM §3, not a three-position approximation. Sequential backup needs \(\tau<1/100\) in that same one-step estimate.
\item
  \textbf{Pin normalization.} In the signed and absolute public pin tests use deterministic denominators and the genuine normalizer estimates at tolerance \(\rho\). The cost on replacing the denominator in an \emph{unmodified} pin indicator is at most \(2\rho\) times its absolute majorant sum, since \(|W_h/[(1+\eta)w_h]-1|\le\rho\) (replace \(\eta\) by \(\eta'\) in P). In (B) the unmodified absolute sum is bounded by \(100\) on the normalized scale: at most \(20N^2\) total unscaled mass, allowed pin density at most two, with the unary public comparison. For a single injection it is at most two by the normalizer bound. Any further modifiers \emph{inside} a pin test cost at most \(10U^4\) even by maxima: the possible normal transition and incident edge on a one-site role (\(X^2\)), the two transitions, primary and internal tags and slots on internal roles (\(X^6\)), or the tested direct predecessor and remaining shadow and fixed direct factors in SS (3) (\(2X^2U^2\)); the terminal raw multipliers are bounded by one. These are alternatives. Thus even without cancellation in a signed sum a \(10^4 U^4\rho\) allowance pays the public error and denominator correction. External coefficients cost at most \(2U^3\) as above. This is an error on the public comparisons, not a relaxation of the normalized injection martingale: the independent injection or permutation comparison still uses \(\omega\). Winner rounding and injection feasibility hold since \(\rho<\eta'/2\le\eta/2\).
\end{enumerate}

There are fewer than \(10^6\) scalar or omission terms per comparison as counted in the short-exit ledger; the preceding absolute constants are covered by \(10^{12}\). The losses treated here are additive: in particular the \(U^6\) restored after a stopped comparison is not an extra factor on a message error or a public pin denominator. This proves (SC) for the SS and matched-spoke calculations, including the extra signed lower comparisons of RN. Terminal tests, integrated suppressions, structural losses and the ordinary matching estimates remain independent inputs. \(\square\)
\subsection{Use the Retained Test Floor in the Parity Clipping Budget}\label{src:Retained-parity-clipping}
\noindent\emph{Archival source: }\nolinkurl{proof/Retained-parity-clipping.md}\par\smallskip\noindent\emph{Use the retained test floor in the parity clipping budget}\par\smallskip
Use the actual restricted path chain \hyperref[src:Restricted-AB]{Restricted-AB}, \hyperref[src:Total-order]{Total-order} at order \(l=4,D=8\), \hyperref[src:Parity-scale]{Parity-scale}, \hyperref[src:Direct-path-size]{Direct-path-size}, and its finite reference substitutions from \hyperref[src:Real-rank-path]{Real-rank-path}. This does not recover the full B.v test family. Keep all actual A, (P3), (DE), raw, mask and parity hypotheses, including the geometric inequality \(P_1<cN/\log N\) with the \(c\) \textbf{chosen here}, and the exact aggregate request loss in (23).

Let \(b_{\rm ret}N\) be a verified lower bound for every nonzero \textbf{retained} forecast in B.v and the marked adjacency tests feeding C. This may be the common finite floor \(b_{\rm loc}N\) from Real-rank-path §1, or a separately verified smaller floor. For example it is at least \(10^{-1170}N\) throughout the stock 38 and 39 rows of \hyperref[src:Larger-P-stock]{Larger-P-stock} and \hyperref[src:Smaller-stock-paths]{Smaller-stock-paths}. The A test 2, marked columns and parity anchor tests have their original actual references and are unaffected. It suffices to choose \FitDisplay{c\le \min\{a/100,\ \Gamma b_{\rm ret}/[10^8(D+1)],\
                                p_-^2\delta_-^2/10^4\},
 \qquad 4+8cN+2/c<.9p^2\delta^2 N ,
 \qquad cN/\log N\ge2,\quad\text{(RBC)}} and to impose the same direct finite inequalities on \(\xi_{\rm path}\) and the finite comparison deviations, using inputs actually proved for those tests. In particular if using the exact aggregate (23), require \((4D+3)/N\le \xi_{\rm path}\), \(100\lambda_-^{-2}/N<\xi_{\rm path}\), and \(8D/N+4/N<\Gamma b_{\rm ret}/10^8\). There is no need for the old product \(p_-^{2D}\delta_-^{2D}\sigma_{1,-}^2\) in choosing \(c\). This assertion is not an improved small-support estimate for discarded tests.

\textbf{Verification.} The first orientation, Hall and the actual geometric witness multiplicities in Parity-scale are unaffected. In Path-AB §5 the remaining exact parity pairs each still choose a common legal target, removing previously assigned sites in the two guests, spent edges at the two parent hosts, and at most \(2/c\) saturated targets. The cap is the very same \(\lceil cN\rceil\)-scale and the physical spend is still bounded by \(4cN\) per host. The greedy comparison is exactly the second inequality in (RBC). The B.v conversion loses at most \(8DcN+8D\); on the retained targets (and only those) this is below \(\Gamma b_{\rm ret}N/100\) by (RBC) and the displayed finite condition. In Stage-C §2 the marked-row adjacency loss from the same parity edges is at most \(4cN+4\), also below \(\Gamma b_{\rm ret}N/100\). The independent special-label and same-index deletions still use their former finite deviations and exact counters. These are the only forecast changes charged to the physical parity spend. The direct finite arguments of Direct-path-size and Real-rank-path replace the former uses of \(B_*^{20}\) and do not require a stronger \(c\) for a proof of an omitted test.

At the enlarged P stock of Larger-P-stock, at \(m\ge10^{8400}\), one may set \(c=\xi_{\rm path}=10^{-2000}\). For the upper bound on \(c\), even the smaller \(b_{\rm ret}=10^{-1170}\) gives \(\log_{10}(10^8(D+1)/(\Gamma b_{\rm ret}))<1796\). The greedy and finite inequalities in (RBC) follow at once: \(p^2\delta^2\ge p_-^2\delta_-^2>10^{-433}\), while \(2/c=2\cdot10^{2000}\). Rounding and exact (23) have still smaller size requirements. In particular \(1/c<U^{19}\) in this stock range. It is still the caller's responsibility to verify the actual (DE) conditions; no multiplicity or successful parity trials have been inferred from this inequality alone. \(\square\)
\subsection{An Asymmetric Fourth Level for Ordinary Matching}\label{src:Rigid-four}
\noindent\emph{Archival source: }\nolinkurl{proof/Rigid-four.md}\par\smallskip\noindent\emph{An asymmetric fourth level for ordinary matching}\par\smallskip
Use \hyperref[src:Predictable-repair]{Predictable-repair} (PR), with the same algorithm, conditional tests, first-failure convention, prescribed pressure, pre-match weights, and backup requirements. This concerns the \textbf{ordinary} matching only. Take \FitDisplay{U\ge10^{260},\quad N\ge U^{50},\quad X\le U^{.2},\quad
 K=\lceil100U^5\rceil,\quad B=2K+2\le U^{5.01},\quad
 v=\log N\le N^{.0004},\qquad T=U^{-20}N/v.} Retain all actual link, attachment and normalization conditions, including \(B(a)\le T\) at every anchor incident to an ordinary atom, \(B(a)\) being the sum over its first-neighbor branches of the branch order truncated at \(K\). For the main law require the all-order upper bound (1) of \hyperref[src:Global-links]{Global-links} (GL) and its first-position versions retaining actual incident tags. These follow by the same continuation-one argument whenever the message error \(\tau\le U^{-12}\), since \((1+\tau)^K/(1-2K\tau)<2\). The signed approximations and the pressure hypotheses do not follow from that upper bound; they are required separately.

\subsubsection*{1. A sparse class of extensions}

Use the same rates as PR: \FitDisplay{\nu=U^{-6.15},\quad\beta=U^{-6.25},\quad\lambda=U^{-11.5},
 \quad s=1-(1+\beta)\lambda,\quad
 J=\lceil6.34v_U/\lambda\rceil,\qquad v_U=\log U .} Then \(s^{-B}<2,\ J\lambda<U^{.02},\
U^{6.34}\le s^{-J}<U^{6.4}\). Use the PR pair bounds and the ordinary and restricted higher ceilings with \FitDisplay{\alpha_l=.233\min(l-2,4)+.339\max(l-6,0).} The only exception is a \textbf{rigid ordinary quadruple}, for which use \(\alpha_4^*=.364\) in place of \(.466\). Specifically a rigid quadruple consists of the token for an atom, a slot \((i,y)\) of its guest, and the two physical edges \(yz,yw\) from that slot label to the two assigned anchors of this atom. The two attachments must be to the \textbf{same} ordinary position. Impossible lists have zero weight and may be ignored. Once the atom and its two anchor images are fixed, neither of those images can label an ordinary position in that guest. Thus every contributing assignment of this list uses those attachments and the one specified ordinary label. This is a fixed classification before the ordinary matching. It includes every order-four case with only one new label: there can be only one slot, no internal edge and at most two attachments at that position.

For any triple there are at most four possible single-token extensions to a rigid quadruple. If the atom is missing, the slot fixes the guest and the other endpoints of the two physical edges fix the two anchors. In a tree at most one atom links them. If the slot is missing, the atom fixes the guest and the two physical edges fix their common label. If a physical token is missing, the atom and slot give both possible physical edges. There is no dependence on a bound on the total number of tokens of the hypergraph. A restricted list includes its designated, nonattached endpoint, so a restricted quadruple cannot be rigid in this sense.

\subsubsection*{2. Initial ceilings}

Keep the cap \(\lfloor T/(UK^2)\rfloor\) in the actual anchor algorithm. The saturated fraction \(8UK^2/T<U^{-18.95}\) follows from \(8\cdot101^2<U^{.02}\) and \(50(1-.0004)-31-.02=18.96\). This fits \(\zeta/Y\) and \(10\zeta/Y^2\) at \(Y\le U\) and \(\zeta=10^4 U^{-5}\); require its effect in the exposure tests separately. The heavy-pair chord of \hyperref[src:Heavy-primary-pairs]{Heavy-primary-pairs} holds since \(T/Y_*\ge U^{-21}N^{.9996}>N^{.57}\) for \(Y_*\le U\); all its conditional and structural inputs are kept. The \hyperref[src:Backup-mass]{Backup-mass} size conditions also hold, including \(K/T<U^{-24}\). PR's heavy bound \(20X^3T/N\), two-attachment bound \(2UX^3T/(UK^2N)\) and remaining \(U^{13}/N+U^{24}/N^2\) terms still yield initial masses below one quarter of the respective pair ceilings: \(U^{-19.35}/v\) for all pairs and \(U^{-29.35}/v\) for light portions. The restricted ceiling \(U^5/N\) is unchanged.

For higher ordinary orders use the \hyperref[src:Pair-types]{Pair-types} notation \(d=t-r\) where \(t\) counts prescribed new labels, and \(N^r\) bounds the number of atoms. As there and in \hyperref[src:Reduced-rank]{Reduced-rank} (RR), \(d\ge1,\ t\le 2d,\
l\le2d+2\). The denominator is now \(U^{-29.35}N^{-\alpha}/v\). Here are bounds on each initial ratio, paying for label splits.

\begin{itemize}
\tightlist
\item
  For \(d\ge2,\ r\le1\), we have \(t\le d+1,\ d-\alpha\ge .322d+.424\). Thus use \(U^{30.45+5.7(d+1)}v N^{-.322d-.424}<1/4\); the least slack is at \(d=2\). If \(r=2\), then \(t=d+2,\ l\le d+1\). At \(d=2\) use \(\alpha\le.233\); for \(d\ge3\) the same coarser \(.322d+.424\) estimate pays \(U^{30.45+5.7(d+2)}v\) already.
\item
  At \(d=1,\ l=3,\ t=1\) use \(U^{36.15}v N^{-.767}<1/4\). At \(t=2\), the \(2N\) count of \hyperref[src:Direct-labels]{Direct-labels} §1 gives \(2^8U^{31.55}v N^{-.767}<1/4\). Indeed, with a slot and no attachment there is an internal edge, giving at most \(2|A|\) choices per atom; with a slot and an attachment one position is fixed. The atoms here belong to one guest. Two attachments with a slot would fix the atom. With physical tokens alone two attachments are necessary, so the link cap pays for the possible atoms and at most \(K\) choices after fixing the first attached position.
\item
  At \(d=1,\ l=4,\ t=1\) the rigid quadruple has ratio at most \(2^9U^{31.55}vN^{-.636}<1/4\), since \(50(.636-.0004)=31.78\). At \(t=2\) the tokens must comprise two slots, one internal edge and one attachment. In the fixed guest this attachment names the unique anchor. In each atom its attached position is fixed, leaving at most \(|A|\) possibilities. Different atoms through that anchor use different first neighbors and each order is at most \(K\), so their sum is at most \(B(a)\le T\), not \(N\). Hence use \(2^9U^{31.55}(T/N)vN^{-.534}<1/4\).
\item
  For restricted higher lists \(t\ge2,\ l\le2t+2\). As in RR the ratio is at most \(U^{5.7t-8.9}N^{-.322t+.576}\). At \(t=2\), \(50(.644-.576)=3.4>2.5\), and the comparison improves thereafter.
\end{itemize}

The generic numerator estimates already include the status choices. As in Pair-types, one may bound their sum by the number of splits times the maximum before including this allowance.

\subsubsection*{3. Extension and actual matching estimates}

For a normalized list let \(z_i\) be its normalized current extension mass by token \(i\), as in \hyperref[src:Marked-pairs]{Marked-pairs} (M). Keep the same auxiliary updates ignoring removals of the named tokens and the same stopped, concatenated martingales. For \(l=3\) separate the at most four rigid extensions, with \FitDisplay{z_i\le U^{6.4} N^{-.131},\qquad
               \sum_{\rm rigid} z_i\le4 .} The first inequality uses \(s^{-J}\) and the difference \(.364-.233\); the second uses the current-list ceiling on entry. For all remaining extensions the maximum is at most \(U^{6.4}N^{-a}\) and their sum is at most \(B\), where \(a=.233\) through \(l=5\), and \(a=.339\) thereafter. An extension from a rigid quadruple has gap at least .233; extensions of restricted triples use only the ordinary slope. At maximum rank there is nothing to extend.

Write \(\bar b=U^{-12.95}/v,\ \bar b_{\rm L}=U^{-22.95}/v\) for the same PR entered pair caps. A normalized jump bound is \FitDisplay{2BU^{6.4}N^{-a}+8U^{6.4}N^{-.131}.} Split the square by a factor two and apply (M) to each part; a cumulative variance bound is \FitDisplay{2J\lambda\left(48BU^{6.4}N^{-a}+4B^2\bar b_{\rm L}
       +192 U^{6.4}N^{-.131}+64\bar b_{\rm L}\right).} Omit the rigid terms outside \(l=3\). At \(1/4\) tolerance the Bernstein exponent exceeds \FitDisplay{\min\{N^a U^{-11.6},\ U^{12.7}v,\ N^{.131}U^{-6.50}\},} again omitting the last term outside \(l=3\). Indeed \(2J\lambda\cdot192U^{6.4}<U^{6.44}\), with ample room for the jump and the constant in Bernstein at exponent 6.50. Explicitly, \FitDisplay{50(.233-.0004)-11.6=.03,\quad
 50(.339-.0004)-11.6=5.33,\quad
 50(.131-.0004)-6.50=.03 .} These pay the low and high unions respectively since \(U^{.03}>1000,\ U^{5.33}>10B+40\). No special term is present in the high union. The upward drift uses \(2\bar b+B^2\bar b_{\rm L}\) as before, independent of whether a quadruple was rigid.

All remaining concentration, first-crossing and matching estimates of PR are unchanged. Specifically the unit jump is \(2B\bar b\) and its cumulative variance \(<U^{-12.86}/v\); the active and full tests at \(\nu N/100\) have exponent \(>U^{-38}N>N^{.23}\). The interval decomposition, uniform backup tests, parent-before-child compensators and chord estimates of PR §§2--3 still hold, since \(N\ge U^{50},\ \nu=U^{-6.15},\ X\le U^{.2}\) give the same prior-use, compensator and tail inequalities. In particular the signed, vacancy and missed estimates hold at \(\nu N\), \(\Pi=U^6\), and actual incident bounds \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3,5.8\) in S,P respectively, conditional on the independently verified entry, geometry, and public backup tests. \(\square\)
\subsection{A Second Sparse Level for the Survival-dependent Matching}\label{src:Rigid-six}
\noindent\emph{Archival source: }\nolinkurl{proof/Rigid-six.md}\par\smallskip\noindent\emph{A second sparse level for the survival-dependent matching}\par\smallskip
Use \hyperref[src:Continuous-credits]{Continuous-credits} (CC) with \hyperref[src:Rigid-four]{Rigid-four} (R4) and \hyperref[src:Two-epochs]{Two-epochs} (TE). This supplies the missing \textbf{ordinary matching} hierarchy under their actual initial, role, assignment, pressure, attachment, pre-match, and conditional reserve hypotheses. No geometric, entry or terminal estimate follows from the order alone. Assume \FitDisplay{U\ge10^{235},\quad X\le U^{.2},\quad 13\le x\le15,\quad
 r=x+30,\quad N\ge U^r,\quad v=\log N\le N^{.00045},
 \qquad T=U^{-x}N/v .} Here \(r\) is the order exponent, not the atom-count index. Use \(K=\lceil100U^5\rceil,\ B=2K+2\le U^{5.01}\) and the actual linked-pair cap \(\lfloor T/(UK^2)\rfloor\). Keep the all-order upper estimate and the one-position estimates of PR/R4; in particular the continuation-one argument needs only the stated \(U^{-12}\) or better error, with the more precise pressure estimates imposed separately.

\subsubsection*{1. Bounds and the sparse sextuple}

Use CC's exact deterministic \(S_j,\beta_j,s_j,\lambda,J,\nu\). At each entered round use the same ordinary, light and designated endpoint families as TE. The normalized mass is \(S_j^{l-1}W_L(j)\) at size \(l\). Set \FitDisplay{\alpha_l=.265\min(l-2,4)+.380\max(l-6,0),\qquad
 b_H=U^{-(x-.65)}/v,\quad b_L=U^{-(x+9.35)}/v.} The ceilings are \(b_H\) for all pairs, \(b_L N^{-\alpha_l}\) for light pairs and ordinary higher lists, and \(U^5 N^{-1-\alpha_l}\) for restricted lists. There are just two exceptions:

\begin{itemize}
\tightlist
\item
  On ordinary rigid quadruples of R4 use \(\alpha_4^*=.265+6.31/r\).
\item
  On restricted sextuples specifying just two new labels use \(\alpha_6^*=.95\), rather than \(1.06\).
\end{itemize}

For the latter, the restriction fixes the atom \(A\), its guest, one designated nonattached position with label \(y\), and both the atom token and the slot at \(y\). To reach six tokens on two new labels \(y,z\), the other four tokens must be the slot at \(z\), the internal edge \(yz\), and both attachments at \(z\). Both anchors are already fixed and their images are unavailable as ordinary labels. This makes the exception a static classification, even if the positions of \(A\) not named here have many possible assignments. In any restricted five-list admitting such an extension, at least three of the four additional tokens remain. The other new name \(z\) is visible and is the only name besides \(y\) which is not one of the assigned anchors. Thus there are at most four possible extension tokens for the exception, just as for the ordinary triple-to-quadruple exception. It is harmless if a list does not have any such extension. No restricted test is used as a bound on an unrestricted portion.

\subsubsection*{2. Starting ratios}

The pair bounds hold below one quarter of their respective ceilings by the same \(20X^3 T/N,\ 2UX^3T/(UK^2N)\) and \(U^{13}/N+U^{24}/N^2\) estimates of TE. The restricted pair is unchanged. Retain R4's count of ordinary prescriptions: write \(t\) for new labels and \(d=t-i\) when the possible atoms are counted at scale \(N^i,\ i\le2\). Then \(d\ge1\), \(l\le2d+2\), and when \(i=2\), \(l\le d+1\). All ratios below include the split over which labels are new, as in \hyperref[src:Reduced-rank]{Reduced-rank} §2.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) take \(U^{x+16.15}vN^{-.735}\) and \(2^8U^{x+11.55}vN^{-.735}\) for the two cases \(t=1,2\). Each is below \(1/4\). For the rigid quadruple take \(2^9U^{x+11.55}vN^{-.735+6.31/r}\); the spare exponent before \(2^9\) is at least \(.73455(45)-6.31-26.55>.19\) since the worst \(x\) is 15. The other order-four case uses \(2^9U^{x+11.55}(T/N)vN^{-.47}\), still below \(1/4\). This uses the actual first-neighbor order sum \(B(a)\le T\) at a fixed attachment, as in R4.
\item
  At \(d\ge2,\ i\le1\), the generic ratio is at most \(U^{x+10.45+5.7(d+1)}v N^{-.24d-.46}\). For \(d=3\) the spare exponent is already \(1.17955r-x-33.25>4\); it increases thereafter. At \(d=2,l\le5\) use \(2-\alpha_l\ge1.205\) instead. At \(d=2,l=6\) the only borderline case is \(i=1,t=3\). It has a slot, since three new labels permit at most two internal and two attachment edges and there is at most one atom token. Thus the guest is specified. Rather than \(NK^3\) for the sum of position choices use \(\sum_{A\text{ in guest}}|A|^3\le NK^2\). This saves at least \(U^5\) in the generic estimate; \(.93955r-x-27.55+5>4\) throughout. If \(i=0\) the same saving follows just from \(t=2\).
\item
  When \(i=2,d\ge2\), pay the generic numerator \(U^{x+10.45+5.7(d+2)}v\). Since \(l\le d+1\), \(d-\alpha_l\ge .62d+.38\), which gives ratio below \(1/4\) already at \(d=2\) and increasingly thereafter.
\item
  For the restricted family \(t\ge2,\ l\le2t+2\) use \(U^{5.7t-8.9}N^{-(t-1-\alpha_l)}\). At \(t=2\), \(l\le5\) leaves at least \(.205\) in the denominator power. The exceptional sextuple fixes both positions: the designation fixes the first and an attachment the other. Use \(2^{12}\cdot 2UX^6 U^{-5}N^{-.05}<1/4\). At \(t=3,l\le7\) use \(t-1-\alpha_l\ge.56\). At \(t=3,l=8\) both attachments occur, so besides the designated position at least one further position is fixed by an attached anchor. Remove one factor \(K\) from the generic position count, saving \(U^5\), and use \(t-1-\alpha_l=.18\). For \(t\ge4\) use \(t-1-\alpha_l\ge .24t-.54\); \(43(.24\cdot4-.54)>5.7\cdot4-8.9\). The margin increases. At \(l=6\) every nonempty exceptional list has \(t=2\) as noted above, so using the unexceptional ceiling for all other six-lists does not omit a two-label part.
\end{itemize}

\subsubsection*{3. All entered-round ratios}

Use the same auxiliary changes ignoring the named tokens, including the entire first failed round, as in CC. At a triple with ordinary rigid extensions or a restricted five-list with exceptional sextuple extensions, separate the corresponding extension coefficients. Their sum is at most four by §1 and the current normalized ceiling. Their maximum is \(U^{6.13}N^{-a_*}\), where \(a_*=\min(6.31/r,.95-3\cdot.265)=6.31/r\). All other increments have the usual slope \(a=.265\) through \(l=5\), then \(a=.380\); extending an exceptional list itself gives at least this gap. Corresponding coefficients sum to at most \(B\) and have maximum \(U^{6.13}N^{-a}\).

Let \(\bar b=U^{-(x-6.78)}/v,\ \bar b_{\rm L}=U^{-10}\bar b\); these dominate the entered pair bounds because \(S_J^{-1}<U^{6.13}\). As \(x\ge13\), the cumulative codegree drift \(8J\lambda(2\bar b+B^2\bar b_{\rm L})<1/8\). For normalized tests the jumps and variances in R4 §3 are bounded respectively by \FitDisplay{\begin{aligned}
 &2BU^{6.13}N^{-a}+8U^{6.13}N^{-a_*},\\
 &2J\lambda\left(48BU^{6.13}N^{-a}
       +4B^2\bar b_{\rm L}+192U^{6.13}N^{-a_*}
       +64\bar b_{\rm L}\right).
\end{aligned}} Indeed use (M) on each part separately and split the square by two. Omit the starred terms and the final light term when there is no exceptional extension. At \(1/4\), the Bernstein exponent exceeds \FitDisplay{\min\{N^a U^{-11.22},\ U^{6}v,\
                                     N^{a_*}U^{-6.24}\},} again omitting the last term outside the exceptional cases. For the middle bound note that \(B^2\bar b_{\rm L}
\le U^{-6.20}/v\) and \(J\lambda<U^{.02}\). The powers remaining over \(v\) are at least \FitDisplay{43(.265-.00045)-11.22>.15,\quad
 43(.380-.00045)-11.22>5.10,\quad
 6.31-.00045\cdot45-6.24>.049.} Thus even the exceptional terms cover the low unions at \(1000v\); the other high terms cover \((10B+40)v\). This supplies the hierarchy obligation with failure probability below \(.01\), in the same process as the unit tests. No future conditioning is used.

\subsubsection*{4. Other powers}

CC now applies with the present \(U,v\) endpoints. For clarity, \(\log_U 202<.01,\ 8\cdot101^2<U^{.021}\) at \(U\ge10^{235}\); the saturation fraction \(8UK^2/T<U^{-18.95}\) follows using \(.021+.00045\cdot45<.05\). Also \(T/Y_*>N^{.59}\) for \(Y_*\le U\), \(K/T<U^{-24}\), and \(N/U^{37.8}>N^{.12}\). The deterministic recursion has \(6.03-.82(6.13)=1.0034>1\), and the two CC prefix exponents retain powers at least \(.25,.1966\) over \(v/4096,v/64\), respectively. Its drift and reserve comparisons use \(6.03-5.95=.08\) and \(5.95-5.7-.2=.05\), still sufficient for their displayed constants. Thus the signed, missed and vacancy estimates, the proposal bound \(U^6\), and the two incidence conclusions of CC all hold with \(\nu=U^{-5.95}\), conditional on the same genuine input estimates. \(\square\)
\subsection{Put the Extra Prohibition on the Pin Role, Not on the Token}\label{src:Role-local}
\noindent\emph{Archival source: }\nolinkurl{proof/Role-local.md}\par\smallskip\noindent\emph{Put the extra prohibition on the pin role, not on the token}\par\smallskip
This is the geometric and public part of \hyperref[src:First-position]{First-position} (FP) at \FitDisplay{U\ge10^{230},\quad 100\log U<h\le X\le U^{.188},\qquad
 x=13,\quad N\ge U^{38},\quad v=\log N,\quad T=U^{-13}N/v.} Use \(z=.95\), \(K=\lceil100U^5\rceil\), all FP laws, roles, stock hypotheses and tolerances except as noted; require \(1/c\le U^{19}\) in P. The link cap is \(\lfloor T/(U^z K^2)\rfloor\), and we use the actual first-crossing link-incidence estimate of \hyperref[src:Shorter-epoch]{Shorter-epoch} §1. This lemma does not supply the separate matching, pressure, stopped-estimate and terminal hypotheses.

\subsubsection*{1. Role-specific eligibility}

Retain the entire preliminary physical coloring and slot allocation. Make the following adjustment \emph{before} applying the ordinary matching. The candidate assignments, their weights, and each real conditional support are always tested with the rules below.

\begin{itemize}
\tightlist
\item
  Retain the FP separation exception and all the initial exclusions, including old occupancy, paid pairs, occupied slots and earlier endpoint geometry. As in FP, suppress a winning pin using \(Q_p\); all retained entries consume their original two resources. A pin can be the earlier end of a bridge to a new anchor; it cannot be one of the two old ends of a meeting component.
\item
  The normal physical and normal slot tags are zero on \(Q_0\). In addition, for a \textbf{first position immediately attached to a free pin} at \(p\) in guest \(i\), require the proposed image \(u\) to satisfy \FitDisplay{(i,u)\notin Q_1,\qquad (p,u)\notin Q_1 .} These are respectively its normal slot and its actual primary attachment. Use no additional \(Q_1\) veto on other roles, including internal edges and other positions in this atom. Keep the same normalizing reciprocals. The direct, shadow, secondary, backup and terminal factors have exactly their FP rules. In particular the changes alter no probability law on the raw colors and allow no use of a backup color as normal.
\item
  A physical edge, or a guest slot, is still \textbf{one token} independent of which roles can use it. These are extra tests of a \emph{position on an assignment}, not new tokens, multiplicities, or an adaptive alteration of the assigned hyperedges after exposure. In the upper pressure argument do not divide by a changed availability: at a normal token sum only over the roles actually using it, with their \textbf{original} common factor. A role prohibited there contributes zero.
\end{itemize}

Here are the entries in the public and signed comparisons that require attention.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The main message average for the first position is the only variable step with the new \(Q_1\) exclusions. It is already the special entrance in FP §1. For every other variable position use \(Q_0\); a specified first child has its slot and its attachment to the pin fixed, so at its variable parent there is no new \(Q_1\) test. In the rooted traversal of this component the first position is the root. In particular no later variable step is required to avoid all \(Q_1\) neighbors of the pin. Restrictions and collisions among the variable labels and against the fixed names keep the ordinary \(Q_0\) bounds. The upper estimate with arbitrarily many prescriptions and the continuation law for backups are unchanged.
\item
  In the actual one- or two-site expansion with a pin at variable label \(p\), the extra physical factor \(E(p,y)\) occurs only when \textbf{that first position} has prescribed image \(y\). Thus \(G_i(y)\) there is zero unless \(i,y\) are \(Q_1\)-separated. If it is zero, omit these terms for the upper estimate; otherwise restore the late geometric deletions in the \(E\)-multiplier for the public pin test as in FP. In the incoming comparison for a pin at fixed \(y\), the extra slot \(G_i(z)\) is for the first child on the actual primary edge \(yz\). The role can contribute only when that edge is outside \(Q_1\). This is exactly the other mixed guard of \hyperref[src:Tiered-projection]{Tiered-projection} (TP) §5. Thus \textbf{both} mixed pin replacements retain their \(Q_1\) tests. After those replacements, restore the omitted nonnegative terms for an upper estimate with full original ideal mass. The remaining guest-variable normal-slot products and the internal physical tests have fixed names separated by \(Q_0\); they need no mixed pin comparison. When \(i,y\) are in \(Q_1\setminus Q_0\) the first-position slot may vanish even though the same slot can be used by a different role. This incurs no pointwise \emph{lower} assertion for the suppressed role.
\item
  For a signed estimate count the actual suppression on the affected terms. In (T2) the mass majorants, at realized pin images \(p_a\), are \FitDisplay{H_i(y)=N^{-1}\sum_{a\text{ pin in }i}m_a{\bf1}_{p_a\in Q_1(y)},
   \qquad {\bf1}_{i\in Q_1(y)}\,N^{-1}\sum_{a\text{ pin in }i}m_a .} Here \(m_a\) are the same basic majorants as TP. Their row sums and column sums are at most \(100W\) each, by the per-guest \(10N\) total, degree \(W\) in both directions, and \textbf{unmodified} unary \(100N\) host estimate. The incoming slot omission and the two orientations of an internal comparison are still bounded by FP and TP: for a missing primary physical pair count at most \(W\) partners per endpoint; for an omitted slot use at most \(W\) guests at the fixed target or \(W\) targets in the fixed guest. All restrictions have been applied only to a subset of those terms.
\item
  In the one-site (T2) comparison first perform the \hyperref[src:Late-secondary]{Late-secondary} (LS) replacement on the actual leading marginal. Both role indicators are functions of the guest, the earlier pin and the prescribed label, known before the later anchor. A bridge from this pin to a new anchor cannot end in a meeting; it is in a one-old component. Hence LS §§2--4 apply, with the same predictable arrays and no effect on its separate errors. After this replacement the one-site majorants in item 3 cost at most \(2X^3\), from the transition, normal slot and primary factor. In particular the possible secondary reciprocal is \textbf{not} multiplied by \(W\). For the LS upper error on \textbf{retained} roles use the upper comparison in item 2, including its slot guard. On a prohibited first slot never invoke a pin average requiring the unavailable separation. One can charge its missing ideal summands directly by the second majorant in item 3. To cover even a comparison on actual omitted terms, prelist both corresponding omission sums in LS. Use only roles with the base (\(Q_0\)) slot available. For their nonnegative predictable coefficients \(F_q\), (2) there gives conditional mean of \(C(q,y)\) below two. Thus \(\sum F_qC(q,y)\le2\sum F_q+U^{-11.7}N\) simultaneously at each guest and label, with the same stopped convention. Here \(\sum F_q/N\) is bounded directly by \(2X^3\) times the corresponding majorant in item 3, with no pin averaging at the forbidden pair. The factor two fits the \(10^4\) allowance below and the centered terms fit separately in \(\omega_{\rm g}\). Indeed the absolute one-site range coefficient there is \(2UX^3\), and the same squared-weight bound \(30KN\) would even give exponent \(>N^{.1}\) at tolerance \(U^{-11.7}N\), since \(23.4+2+6(.188)+5+6/230<.9\cdot38\). All integrated two-position losses below retain the full old allowance. No concentration conditional on successful future injections is used.
\end{enumerate}

These changes neither relax the actual first-child tests on a pin role nor impose the larger relation on the rest of the ordinary traversal. In particular normal masks at \(Q_0\)-separated pairs are still the base masks used in the preliminary degree calculation. The comparison of vacancies permits an omitted role, not an additional paid edge.

\subsubsection*{2. Finite projection estimates}

Use FP's \(q_0,B_0,D,V_b,V,R_h\), pilot and initial cut. Still \(v\le N^{.0005}\), \(B_0\le U^{18.017}v,\ D\le U^{18.018}v\). We have \(B_0\le D,\ q_0<eD,\ D(q_0+2)<N,\ B_0<N/(10K),\ e^2T>4K^2\). Both stages of the old occupancy estimates absorb \(v^2\), and \FitDisplay{q_0+2U^{.2}q_0^2<\omega_{\rm g}N/10,\qquad
 5V+q_0V_b<U^{-11.68}N,} since \(26.25+.0015\cdot38+\log_U3<26.31\). In the last changed-proposal estimate of \hyperref[src:Original-hubs]{Original-hubs}, use \(U^{.02}>10^4>160(\mathrm e-1)\): the actual compensator \(80U^{-11.68}N^2\) at moment \(1/(10N)\) gives failure at most \(\exp(-U^{-11.66}N/20)\) for threshold \(U^{-11.66}N^2\). No larger shorthand for \(U^{.02}\) is needed. Independent smoothing at \(U^{-16}\) keeps exponent \(N/U^{37}\) and the same final \(U^{-9}\) bound. The old public eligibility comparison in (DS) can use the old normal-slot majorant \(W\) even though the new rule there requires only \(Q_0\).

The read bound \(U^{.64}N^{.00058}\), \(L+3\le U^{.03}N^{.0001}\) follow as in FP, with \(16\cdot10^6(\log U)^3<U^{.067}\). The common pilot comparison costs \(1000U^{20}N^{-8}<U^{-283}\). Take \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)
    =(U^{-11.34},U^{-13.57},U^{-6.936}D^{-1})N^{-.0002},
 \quad A_p=U^{11.995}N^{.0008},\quad
 A=U^{14.23}N^{.0008},\quad W=U^{7.59}D N^{.001}.} The added degrees fit the three bounds since \(3U^{.64}N^{.00058}/\epsilon_j\) suffices. In particular \FitDisplay{A_pD/N<U^{-7.937},\qquad W/N\le U^{-12.335},
                        \qquad V^2/N\le U^{-1.424}.}

For pins use deviations \(U^{-7.65}N^{-.0002}\) per exposure. Raw read-Hoeffding with range \(U^2\), read count at most \(10^6 V\), has exponent \(>N^{.999}/(U^{19.38}V)>N^{.005}\) since \(2(7.65+2)=19.3\). After raw exposure use \hyperref[src:Host-balls]{Host-balls} §2 with the \textbf{actual} variance bound \(U^{2.8}D/N\): the sum of expected absolute terms on entry is at most \(2U^{1.6}\), and the supremum per group is \(U^{1.1}D/N\), including terminal terms since \(U^2\le U^{1.1}D\). The same auxiliary nonnegative lists, deterministic normalization and stop at \(2U^{.6}\) apply. Read-Bernstein gives exponent \(>N^{.998}/(U^{19.1}D)>N^{.01}\) since \(15.3+2.8+.64=18.74\). The nonpin power \(N^{.998}/U^{33}\) suffices. All of these exponents dominate \(10^6v\) at the stated floor and relatively thereafter.

In \hyperref[src:Weighted-erasure]{Weighted-erasure} take \(d_*=U^{-18}N^{-.001}\) and thresholds \(U^{-16}\): \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\) and the second exponent exceeds \(N^{.0009}\). For the resulting late losses use FP §3 with \(U^{-16}\) replacing \(U^{-17}\); these are at most \(10^5(U^{-16}+A_pD/N)\) times \(1,U,U^{.573}\) respectively. The old initial cost \(10^7U^{12.2}V/N<U^{-7.47}\) suffices for both mixed sums. For the unmodified one-hub count use its actual omitted ideal entries: at most \(10V\) labels per hub, scaled density at most \(U\), hence \(10UV/N\), with no inverse pin gain. The accumulated deviations are below \(U^{-7.61}\). This retains FP's \(\rho_0=U^{-7.55},\rho_D=U^{-6.61},\rho_E=U^{-6.30}\) with its same direct restoration, denominator comparison, mixed drift \(<U^{-6.320}\) and separate terminal pin estimates.

The special first step now costs at most \(100U^{1.94}[W+(K+20)V]/N<U^{-10.38}\) in omissions, plus drift \(800(L+1)U^{1.94}\epsilon_p<U^{-9.35}\). The S request-row tests, including (3) in FP, have drift at most \(800(L+1)U^2\epsilon_p<U^{-9.29}\). For all other main message steps take \(V\) instead of \(W\) in the omission bound: \(100U^{1.94}(K+21)V/N<U^{-12.74}\), and the regular step has the much smaller \(U^{.564}\) range. Use the same separate \(U^{-9},U^{-11.2},U^{-12.75}\) tolerances as FP. The uniform backup cost \(100U^4(K+20)V/N<U^{-10}\) suffices. Other nonpin comparisons use \(10^5 U^{3.61}V/N<U^{-16}\) besides the role-specific losses of §1. They retain the same grouped tolerance by the old raw bias, drift \(<U^{-11.527}\) for the \(U^2\) range and the \hyperref[src:Quadratic-pilot]{Quadratic-pilot} deviations. The one-direct means still use only \(100UV/N\). The proofs concern the prelisted tests and signed majorants, including the raw witnesses, not averages conditioned on later geometry.

\subsubsection*{3. Remaining size comparisons}

Use \(B_0/N,K/T<U^{-19}\). The sharpened cap of Shorter-epoch §1 gives \(8\zeta U^{.95}K^2/T<U^{-18.9}\) for saturated partners, including the first crossing, since each prior label has at most \(2\zeta N\) charged links. The ordinary per-step geometric fraction is therefore \(<U^{-15}\) and the separate SH fixed-ball compensator \(<U^{-16}\), with the actual \(8\zeta\) coefficient there. The grouped exponent exceeds \(N^{.39}\); the LS exponent exceeds \(N^{.38}\) since \(14+2+12(.188)+5+6/230<.62\cdot38\). Keep \(3T|F|<U^{-12}N,\ 3(T/N)V(V+R_h)/N<U^{-14}\) in the old-primary estimates.

With the earlier actual raw-loss bookkeeping and the additional role masks, \FitDisplay{\begin{aligned}
 C_*&\le10^3 UV/a_A+10W<U^{-12.30}N,\qquad
                        10^7U^6C_*/N<U^{-6.26},\\
                 10^4(2X^3) W/N&<\omega_{\rm g}/100 .
 \end{aligned}} The first line includes the full integrated costs in both directions, the second the one-site (T2) discrepancy of §1. Thus use \(4U^{-6.25}\) in (R) and \(10XU^{-12.3}\) in the separate preliminary marked charge. No \(Q_1\) omission is counted as an actual raw expenditure. For (DE) at \(4V,4V,800V^2,V,4V\) use \(400Vv<cN,\ 1604V^2<p_-\delta_-N/1000,\ .509\cdot38>18.25+1+5/230\). The remaining FP Hall comparisons follow at these orders directly. This proves the stated conditional replacements. \(\square\)
\subsection{Basic and Grouped Scalar Checks at Height 29}\label{src:Scalar-29}
\noindent\emph{Archival source: }\nolinkurl{proof/Scalar-29.md}\par\smallskip\noindent\emph{Basic and grouped scalar checks at height 29}\par\smallskip
This is the stopped scalar comparison in the notation and with the actual role and public inputs of \hyperref[src:Local-messages]{Local-messages} (LM), \hyperref[src:Paired-small-heights]{Paired-small-heights} and \hyperref[src:Compensated-basic]{Compensated-basic} (CB). It does not replace their structural, exposure, matching and terminal hypotheses. Use \(U=10^{224}\), \(X=8.5\cdot10^{41}\), \(v=\log N\), \(x=10\) or \(11\), \(N\ge U^{x+19}\), \(T=U^{-x}N/v\). Use \(4.735\le j\le4.80\), \(\eta=U^{-j}\), \(e=\eta/1000,\ \zeta=10^4\eta,\ K=\lceil100/\eta\rceil\). Retain the actual rank in all thinning, separator and link counts; use \(\bar K=\lceil100U^5\rceil\) only as a numerical upper bound on the number of main-message steps. Use the ungrouped and grouped tolerances \FitDisplay{\omega_b=U^{-(x-.20)/2},\qquad\omega_g=U^{-11.5}.} In particular \(\omega_b\le U^{-4.90}\le U^{-.10}\eta\) even at \(x=10\). This last inequality does not extend to \(j=5\) at \(x=10\).

\subsubsection*{1. Capped compensators at the actual role sizes}

Use the old, new and free-pin upper comparisons and their order in CB §1. In particular keep the independent nonnegative all-guest upper test obtained \textbf{before} substituting the actual fixed-host error; an ungrouped hit estimate is not a premise for its own variance. The old step costs at most \(80N\), since its point probability is at most \(4/N\). Injection at the actual winning entries has at most one contribution per hub, and the absolute pin comparison (B) still gives \(100N\). For the nonmeeting new part use the reached-predecessor calculation of CB with the existing weighted arrays at their full grouped accuracy, including the old and slot comparisons and the indicated upper restoration at three direct factors. The bound \(3T_b+o(1)\) there is \(<61\) for \(T_b\le20\): all errors in that upper comparison below are \(<1\), and it uses only the grouped and precursor terms, not the centered hit on the new draw. At the meetings the crude charge suffices as \FitDisplay{(72eN^2)(3XU^2/N)<N.} Thus the \(400N\) compensator threshold is still not reached on the grouped good event, by the same stopped argument including the contemplated step. In the uses with total weight \(O(\eta N^2)\) in the link-degree-plus-occurrence caps, the estimates of Separate-shadow §2 cost \(o(\eta N)\) for each centered hit and precursor, apart from the multipliers on their own mass. For clarity, the charge here uses the link counts, \textbf{not} all basic incidence weight at meetings. Even the largest pin precursor \(U^{-4.74}\) in LM is the restored bound with exterior factors for a \emph{different} estimate: for link counts use the unmodified (B) bound \(U^{-6.05}\). The link bound with \(W_i=1\) uses the absolute grouped comparison, the stripped pin precursor, the once-only (DS) and the actual one-site denominator as in CB. The meeting conditional upper can also be included directly in this calculation by Separate-shadow (2), keeping the three-direct \textbf{upper} comparison of LM. There is no direct factor at a free-pin predecessor conditional expectation beyond its extra tag; if that tag is needed in (2), its raw direct comparison costs \(U^{-5.505}\) with the earlier fixed multiplier at most \(2X\). Indeed \(W_i=1\), and the child whose predecessor is a free pin has no other direct predecessor. A meeting is on a two-old interval; its earlier images are not free pins. Thus these cap errors, including \(2XU^{-5.505}\), \(U^{5.5}\omega_g\), (DS) and \(\omega_b\), are \(o(\eta)\) in the quantitative sense that even \(4\cdot10^{12}\) times their sum is \(<\eta/100\). Consequently the earlier \(100\eta N\) bounds per charge class and the sum below \(\zeta N\) remain valid. One never estimates a link cap by the final, coarser pressure allowance.

After the same normalization as CB, a basic hit has jump at most \(40T\) and conditional variance sum at most \(10^4TN\). The corresponding per-guest and free-pin tests use the same squared ranges through the decreasing-mass permutation exposure. The Bernstein exponent is at least \FitDisplay{\omega_b^2N/(10^5T)=10^{-5}U^{.20}v.} This pays the polynomial union at both heights. For the unrestricted two-position terms and predecessor groups use only the grouped tolerance: \(N/(10^5U^{23})>N^{.19}\). The Late-secondary centered exponent also exceeds \(N^{.19}\) as \(14+2+12(.188)+5+6/224<.81(29)\), and its meeting loss \(10^3UX^6K/T<U^{-11}\) fits. The singleton and weighted-ball costs are the separate ones of LM, not a basic hit with an extra factor.

\subsubsection*{2. Old proposals and pressure after restoration}

Use §1 of \hyperref[src:Low-old-roles]{Low-old-roles} with LM's powers. The signed reversal at actual host \(y\) still counts at most \(V(V+R_h)\) obstructed previous incidences, each of basic weight \(\le3T\). In particular with \(V=U^{x+5.25}N^{.00135},\ R_h=U^{13.85}N^{.00135}\) one has \FitDisplay{V/N<U^{-13.70},\qquad
 3(T/N)V(V+R_h)/N\le 6U^{x+10.5}N^{-.9973}/v<U^{-8.40},
 \quad 3T|F|/N<U^{-9}\quad(|F|\le U).} The \(40(V+V_0)\) and \(400B_0\) compensator estimates for the two directions of the old slot correction still fit, as \(V_0\le V,\ B_0/N<U^{-13.95}\). In particular these use the same actual ordering and the ungrouped earlier-hit tolerance, not a count of all the possible modified guests times their whole order. Before additional role-local exclusions, the old single-argument error is \(U^{-7.65}\) and the extra preliminary marked allowance is \(U^{-7.46}\). Even charging the latter on both old terms, their full supplementary costs fit \FitDisplay{\begin{aligned}
 10^8X^6(U^{-7.65}+10U^{-7.46}+2U^{-8.40}+U^{-9})
   +10^7UX^3(U^{-7.65}+10U^{-7.46})+10^3U^{-7}<U^{-5.80}.
 \end{aligned}} The shadow and secondary upper comparisons refer to the actual regime of LM. For an old predecessor of a new anchor the possible extra slot in (DS) uses \(V\), not \(W\). The single budget from LM, \(U^{-5.55}\), is sufficient; it uses \(Y_*\le U^{.76}\) for the genuine auxiliary tags. No physical auxiliary intensity is inferred merely from a numerical ceiling.

In the final scalar restore only \(2X^3\le U^{.61}\) on an ungrouped hit: the transition and a possible edge and slot, as in CB §2. The supplementary terms above, the grouped terms, LM's actual pin terms, (DS), (T2) and the main-message error are then bounded by \FitDisplay{4\cdot10^{12}\left(
 U^{.61}\omega_b+U^{5.5}\omega_g+U^{-4.74}
 +U^{-5.55}+U^{-6.8}+8\bar K X^6U^{-11.4}
 +U^{-5.80}+U^{-7}\right)< U^{-4.20}.} Here \(8\bar K X^6U^{-11.4}<U^{-5.25}\). This is the signed scalar allowance used by Paired-small-heights; the tilt, actual raw expenditure and support of the missed and backup laws are checked separately. \(\square\)
\subsection{Sum the Actual Secondary Factors in the Message Errors}\label{src:Secondary-messages}
\noindent\emph{Archival source: }\nolinkurl{proof/Secondary-messages.md}\par\smallskip\noindent\emph{Sum the actual secondary factors in the message errors}\par\smallskip
This is a geometry and message-error substitution for \hyperref[src:Faster-hubs]{Faster-hubs} (FH) at \FitDisplay{U\ge10^{265},\quad X,h\le U^{.2},\quad x=20,\quad N\ge U^{52},
 \quad K=\lceil100U^5\rceil,\quad T=U^{-20}N/\log N.} Retain its hypotheses on the auxiliary and ordinary colors, physical margins, saturation cap \(\lfloor T/(UK^2)\rfloor\), and genuine occupancy and stopped estimates. Keep the roles of \hyperref[src:Original-hubs]{Original-hubs} (OH), \hyperref[src:Old-primary]{Old-primary} (OP), \hyperref[src:Late-secondary]{Late-secondary} (LS) and \hyperref[src:Backup-mass]{Backup-mass}. The public precisions here are \FitDisplay{\tau_{\rm main}=U^{-12.65},\qquad \rho_{\rm pin}=U^{-9.5},\qquad
 \omega_{\rm g}=U^{-11.5}\ \text{for the remaining nonpin averages},} except that uniform backup tests require only error \(.01\). Keep the basic versus grouped split in \hyperref[src:Two-tolerance-stops]{Two-tolerance-stops} (TS); the \textbf{single} use of the message error and all necessary order adjustments are specified below. Matching, repair and endgame rates are not proved here.

\subsubsection*{1. Which marginals are needed}

For the ordinary atom law, take \hyperref[src:Tree-messages]{Tree-messages} (TM) §2 only with \(j=0,1,2\) specified positions, scaling each by \(N/X\) instead of \(N/U\), as permitted by the point bound for the ideal transitions. Use only the continuation-one calculation of TM §3 for the higher-order inequalities. Thus the all-order and heavy-pair upper estimates still incur an amplitude factor less than two, since \(K\tau_{\rm main}\le101U^{-7.65}\). These upper bounds do not use a summed error.

Consider instead the ordinary \textbf{pressure and marked sums} of \hyperref[src:Restored-factors]{Restored-factors} item 3. The comparison at a permitted prescription on the \(N^j\) scale, before restoring fixed tags and including normalization, has error \(\le 8K\tau_{\rm main} X^j\). Indeed the ideal continuation factors are bounded by one after the scaling and the TM telescoping argument and denominator bounds apply. Restore at most two ordinary slot factors and two ordinary edge factors, paying \(X^4\). There is at most one remaining fixed factor, a secondary tag \(C(q,y)\) at a specified special position with label \(y\) and actual later anchor image \(q\). Thus for \(j\le2\) the error envelope is \FitDisplay{8K\tau_{\rm main}X^6
            \begin{cases}
              C(q,y)&\text{if the special position is specified},\\
              1&\text{otherwise}.
            \end{cases}\quad\text{(S1)}} It is on the full marginal with the resource factors \textbf{already included}. A zero fixed tag gives zero on both sides. Other omitted prescriptions are handled separately in the signed comparisons.

For a fixed guest \(i\) and name \(y\) far from it, let \(w_v=1+d_v\) count a special position's ordinary incidence weight, as in Backup-mass. Bound \FitDisplay{\sum_{v\ {\rm special\ in}\ i} w_v C(q_v,y)
                                      \le100N .\quad\text{(S2)}} For each nonmeeting \(q_v\), the actual stopped placement has conditional expectation of this tag at most two by LS (1)--(2). Keep only eligible steps, through first crossing. There is one incoming bridge and one such position for the later anchor. The weights are prescribed, each at most \(4K\) and with total at most \(10N\). The exponential chord at \(4KU\) puts their sum below \(90N\) except with probability \(\le\exp[-(90-20(\mathrm e-1))N/(4KU)]\). This holds simultaneously over guests and labels; if the required normal slot vanishes there is no such term in (S1). For the at most \(4q_0\) bridges with meeting secondary charge \(16K q_0 U<N\) deterministically, with \(q_0=3N/T\). This proves (S2) on the successful histories, without conditioning the trial law on success.

In a fixed guest the one-site sum, including the ordinary degree test, now uses at most \(110N\) as the total coefficient in (S1), paying \(10N\) for nonspecial terms. Its column uses at most \(2N\) guests with the corresponding further normalization. In an oriented internal-edge pressure test at prescribed \(y,z\), each special position contributes at most its degree in copies of the tag at \(y\) or \(z\); apply (S2) twice and use at most \(2N\) guests, before restoring \(N^{-2}\). For a primary edge anchored at one fixed image, there are at most \(400N\) primary incidences by the actual basic-host counts, already preceding the message comparison. The first children which are special account for at most \(2\zeta N\) links, so the tag-weighted part is at most \(2\zeta NU<N\). At a secondary attachment the entire count is at most \(2\zeta N\) by the same link charge. Thus those two uses need no conditional averaging at a fixed realized endpoint. All masks, signs and extra raw probes multiplying these \textbf{full} marginal errors have modulus at most one. No incoming direct tags from a subsequent predecessor comparison are paid on an error already released at this stage.

Consequently, in TS §3 use \(8K X^6\tau_{\rm main}\) instead of \(U^{10}\tau_{\rm main}\) inside the parentheses with outer \(4\cdot10^{12}\); the fixed replication allowance of item 3 absorbs these counts, orientation splits and absolute majorants. With \(\omega_{\rm b}=U^{-8.7}\) the new scalar total fits \(U^{-5.9}\): the respective exponents before constants are \(-6.2,-6,-6.1,-6.45,-7\) (the message term includes \(8\cdot101\)). TS's all-guest centered estimate can use exponent \(N^{.54}\), as \(52\cdot.46>23+5/265\). Its LS centered estimate keeps exponent \(N^{.5}\) by \(52/2>14+2+2.4+5+6/265\). The elementary weight and crossing bounds for all other TS tests are unchanged.

\subsubsection*{2. Exposure at the new accuracy}

Use FH throughout with \(v=\log N\le N^{.00033}\) at \(10^{13780}\) and above, \(B_0\le U^{25.015}v,\ D\le U^{25.016}v\), and \FitDisplay{V_b=U^{20.25}N^{.0007},\quad V=U^{25.25}N^{.0007}.} We have \(q_0<eD,\ D(q_0+2)<N,\ B_0<N/(10K),\ e^2 T>4K^2,\ 40K^2T<\eta N/10\) as before. For the two-stage old placement use \(5V+q_0V_b<U^{-11.68}N\), by \(40.25+.00103\cdot52+\log_U3-52<-11.68\). The two sorted insertion and occurrence caps still apply since \(.00066<.0007\); \(q_0+2U^{.2}q_0^2<\omega_{\rm g}N/10\).

For initial \(P^2\) separation use \(U^{-15.4}\), with \FitDisplay{\varepsilon_0=U^{-15.22}N^{-.0002},\qquad
 \varepsilon_1=U^{-10.75}D^{-1}N^{-.0002}.} The FH bound \(100(L+1)q(\ell+1)\le U^{.9}N^{.00038}\) still holds by \(1.15\cdot.00033<.00038,\ 16\cdot10^6(\log U)^3<U^{.1}\). Thus for the two realized additions and the smaller host ball use \FitDisplay{A=U^{16.19}N^{.0007},\qquad
 W=U^{11.70}D N^{.001},\qquad R_h=U^{16.3}N^{.0007}.} The initial adjacency and actual smaller degree still fit \(V/10\). In particular \FitDisplay{W/N\le U^{-15.214},\quad AD/N\le U^{-10.740},
          \quad V^2/N\le U^{-1.427}.\quad\text{(S3)}} Indeed \(25.016+11.70+.00133\cdot52-52=-15.21484\) and \(25.016+16.19+.00103\cdot52-52=-10.74044\).

Use the FH ranges with one further count. For remaining nonpin averages the group range can be \(U^{3.61}\): the anchor-variable calculation still costs at most \(2X^3U^3\), and in the guest-variable groups of \hyperref[src:Weighted-erasure]{Weighted-erasure} §2 the structural weight is at most \(10N\) per guest before scaling by \(N^{-2}\). The one- or two-position coefficient costs at most \(X^2\) and the optional primary coefficient at most \(X\), with at most two slots at \(X^2\), and masks of modulus at most one. Even allowing two further direct factors at actual ceiling \(U\) costs only \(100X^5 U^2\). A fixed factor outside the group stays outside as there. The two other nonpin ranges remain \(U^2,U^4\), with the pure one-direct means used in the last independent-old smoothing bounded by \(2U\). Keep the backup test with the extra physical factor, the test at a later anchor with one backup instead of secondary factor, and the fixed basic-mass tests. Pin tests retain the exact FH ranges and auxiliary lists.

Take per-exposure tolerances \(N^{-.0002}\) times \(U^{-13}\) for main/old/LS means, \(U^{-14.2}\) for the pure direct means, \(U^{-10}\) for uniform backup, \(U^{-11.8}\) for remaining nonpins, and \(U^{-9.8}\) for pins. For a nonpin range \(R\) use bias \(10^5 R U^{-15.4}\) and drift \(800(L+1)R\varepsilon_0\), as before. For example with \(R=U^{3.61}\) the drift is below \(U^{-11.56}\), using \(L+3\le U^{.03}N^{.0001}\). For terminal pins use \(U^2\) in this drift and otherwise \(U^{1.1}D\) with \(\varepsilon_1\), giving \(<U^{-9.60}\). Raw oscillation and nonpin read exponents exceed \(N^{.998}/U^{33}>N^{.02}\), since \(2(11.8+3.61)+.9<33\). Raw pin exponents exceed \(N^{.999}/(U^{25}V)>N^{.02}\); later use the same \(U^4D/N\) variance with read-Bernstein exponent \(>N^{.998}/(U^{24.7}D)>N^{.03}\), since \(2\cdot9.8+4+.9<24.7\) and \(52(.998-.00033-.03)>25.016+24.7\). This includes terminal and auxiliary lists and first crossing. These exponents suffice for all the polynomial unions.

Use \hyperref[src:Weighted-erasure]{Weighted-erasure} §§3--4 with \(d_*=U^{-22}N^{-.001}\) and each final threshold \(U^{-20}\). Here \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.08}\); the second exponent still exceeds \(N^{.0009}\). By (S3), \FitDisplay{\begin{aligned}
 10^5U^{1.1}(U^{-20}+AD/N)&<U^{-9.61},\qquad 10^7 U^{12.2}V/N<U^{-14},\\
 100U^2[W+(K+20)V]/N&<U^{-13.19},\\
 100U^4(K+20)V/N&<U^{-17},\\
 10^5U^{3.61}(V+W)/N&<U^{-11.58}.
 \end{aligned}} The pure direct means, with one physical direct tag and no slot, lose at most \(100UV/N\) because only normal physical tags are suppressed on the larger relation. Thus after charging step tolerances, bias, drift and omissions, the requested main, pin and other means are proved, the uniform backup error is below \(.01\), and the pure direct means have error \(<U^{-14.1}\). The absolute pin normalization comparison of \hyperref[src:Ideal-pin]{Ideal-pin} §3 gives the same \(U^{3.4}\rho_{\rm pin}\) term in the restored ledger, with \(\rho_{\rm pin}\) still smaller than either inflation margin. It is not paid once per exceptional center.

\subsubsection*{3. Other losses}

Use OH's \(-11.68,-11.66\) proposal-change powers and the same independent-old smoothing: the first cost is \(<U^{-9.03}\) by (S3), and \(1000X^3U^2 U^{-14.1}\) also fits the internal \(U^{-9}\) allowance at the final product. The independent concentration at \(U^{-17}\) has exponent \(N/U^{40}\). No earlier step is permitted to use this final-product estimate as a basic-hit comparison. We have \(B_0/N<U^{-26},\,K/T<U^{-26},\,8UK^2/T<U^{-20}\), and this last fraction fits \(U^{-15},\zeta/Y,10\zeta/Y^2\) at \(Y\le U\). The FH weighted fixed-ball upper bound is \(<U^{-17}\) instead of \(U^{-20}\), sufficient for \(\omega_{\rm g}\). Use the same per-step bound \(U^{-15}N\), apart from the distinct adaptive occupation budget. For OP use \(3T|F|<U^{-18}N,\ 3(T/N)V(V+R_h)/N<U^{-20}\).

For the additional integrated losses use FH §4 with \FitDisplay{C_*<U^{-15.19}N,\qquad 10^7 U^6 C_*/N<U^{-9}.} The first follows from \(10^3UV/a_A+10W\) using \(1/a_A\le U^8\). In the second we no longer multiply the older \(U^6\) allowance by a further \(U^3\): missing tested pairs and lost internal slots cost \(U^6\) already inclusive, and the actual fixed-anchor internal term, \textbf{including} all restored tags and marginal factors, is at most \(2Y_*X^6\le U^3\). Indeed conditional one-/two-position densities cost \(X^2\), two normal slots and the common and primary physical factors cost \(X^4\), and there is at most one secondary factor. The primary-edge term costs \(X^3\) on its basic mass, with bridges discarded in the lower comparison as in FH. Those terms multiply the actual row and column sums of (T2) or the extra-slot analogue from FH; no extra \(U^6\) factor is present. In particular (T2) separately costs at most \(10^4 U^3 W/N<\omega_{\rm g}/100\), even allowing the host bound \(400N\). This is only the extra geometric cost, not the full lower estimate in (R).

All FH parity, trimming and Hall checks apply with \(P_0,P_1\le4V\), actual \(E\le V\), \(H=800V^2,\ R_q\le4V\). Indeed \(1604V^2<p_-\delta_-N/1000\), \(52(.51-.0007)>25.25+1.2+5/265\), \(400Vv<cN\) if \(1/c\le U^{23}\), and \(4V+8V/\delta_-<N^{.7}\) with the same Hall inputs as FH. The power comparisons all improve at larger \(N\). \(\square\)
\subsection{Keeping the Incidence and Pressure Charges Separate}\label{src:Separate-charges}
\noindent\emph{Archival source: }\nolinkurl{proof/Separate-charges.md}\par\smallskip\noindent\emph{Keeping the incidence and pressure charges separate}\par\smallskip
One may use \hyperref[src:Stock-family]{Stock-family} with \FitDisplay{u=\max(1100,10t+50),\qquad U=10^u,\qquad X=10^{t+5}.} All other data defined from the stock \(t\) are unchanged. This is an estimate for the \textbf{same} experiment. Here is what changes.

In \hyperref[src:Mutable-Q]{Mutable-Q} §1 replace the left side of the first error test by \(10^{14}X^2Y^3\zeta\). Indeed \(Y=100/p_->10^{4t+23}\), so \(Y^2\ge X^5\). In its §3 each of the incidence, site and pressure costs is bounded separately using \FitDisplay{XY^2,\quad X^2Y^3,\quad YX^4,\quad YX^7,\quad X^3Y^2
                              \ \le\ X^2Y^3.} The largest displayed coefficient there is \(10^{11}\); the same allowance \(10^{14}\) covers their sum with multiplicities, \(10b\), the structural errors and \(10^6 U^{19}\omega\). No estimate uses \(X^7Y^3\) as an intermediate multiplier. The actual-loss estimate of §4 costs at most \(2\zeta+8YX^3\eta+2\nu+2(K+1)\sqrt\nu\) and the same sparse omission as before, still below \(a_A/100\). Keep the separate (P3) comparison.

For \(96\le t\le537\) the two resulting costs are at most \FitDisplay{\begin{aligned}
 10^{14}X^2Y^3\zeta &<10^{14t+100-5u}\le 10^{-36t-150}<10^{-34t-315},\\
 10^{11}X^4Y\zeta &<10^{8t+59-5u}\le 10^{-42t-191}<10^{-38t-358}.
 \end{aligned}} The S cost is unchanged since \(X\le U^{.1}\), and \(200/U\le10^{-9t-42}\) there. Both branches retain \(h\le X\), \(U\ge10^{1100}\), and in P \(Y<U/2\), \(a_A\le200/U\), \(\log(1/\zeta)\le XY^2\). All path inequalities in terms of \(t\) are unchanged. In the auxiliary check use \(1/c<10^{116t+787}<U^{12}\) in place of \(U^{11}\), still within the \(U^{20}\) inverse-scale allowance for the geometry. Consequently the nonproposal entries of \(B_*\) are at most \(U^{12}\); with \hyperref[src:Proposal-survival]{Proposal-survival} the size test is now met at \(N\ge U^{240}\), and with \(\Pi=U^{124}\) it is unchanged. All matching and geometry powers are imposed separately. \(\square\)
\subsection{The Stripped Denominator and Adjacent Prescriptions at Height Nineteen}\label{src:Separate-denominators}
\noindent\emph{Archival source: }\nolinkurl{proof/Separate-denominators.md}\par\smallskip\noindent\emph{The stripped denominator and adjacent prescriptions at height nineteen}\par\smallskip
Use \hyperref[src:True-tagged-cost]{True-tagged-cost} (TC), \hyperref[src:Unweighted-links]{Unweighted-links} (UL) and \hyperref[src:Signed-probes]{Signed-probes} (SP), with their actual support restrictions, predeclared classes, raw experiments, conditional histories through the first failure, and the true \(X=8.5\cdot10^{41},Y=10^{105}\). Keep the paired law on P, \(a_A^{-1}<U^{2.58}\) there, and use the pin surplus \(U^{-4}\) on both branches. This note changes only the exposure, geometric and public comparisons. It assumes true payment of the pin inflation and all margin hypotheses as in TC, and makes no scalar, matching or downstream order conclusion. Take \FitDisplay{U=10^{224},\quad U^{19}\le N\le10^{8100},\quad
 v=\log N\le N^{.001},\quad T=U^{-6}N/v,\quad
 \alpha=3.55,\quad K=\lceil100U^{3.55}\rceil<U^{3.559}.} The log check at the minimum is \(3.992<.001(4256)\).

\subsubsection*{1. Counts}

Keep SP's finite lengths and paired factors. We have \(1000U^{20}N^{-8}<U^{-131}\). Use \FitDisplay{q_0=3U^6v,\quad B_0,D\le U^{9.569}v,\qquad
 (V_b,V,R_h)=(U^{6.25},U^{9.82},U^{9.80})N^{.002}.} These absorb \(U^{.2}q_0v,U^{.2}B_0v\). We have \(K/T,B_0/N<U^{-9.40},\ e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\), and \FitDisplay{q_0+2U^{.2}q_0^2<U^{-6.74}N,\quad
 5V+q_0 V_b<U^{-6.68}N,\quad V/N\le U^{-9.142}.} Use the initial two-step threshold \(U^{-9.68}\), and \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-4.80},U^{-9.24},U^{-4.17}/D)N^{-.0002},
 \qquad(A_p,A,W)=(U^{5.027},U^{9.467},U^{4.397}D)N^{.00030}.} Then \(4U^{9.68}+A+2<R_h<V/10\); \(A_pD/N<U^{-4.379}\) and \(W/N<U^{-5.009}\) since \(5.027+9.569+.0013(19)-19=-4.3793\) and similarly \(-5.0093\). Thus \(C_*/N=(10^3 XV/a_A+10W)/N<U^{-4.96}\) in P, and likewise in S without the reciprocal.

\subsubsection*{2. Restoring a direct test}

Use TC's three pin classes with per-stage errors \(U^{-4.20},U^{-3.96},U^{-3.56}\) times \(N^{-.0002}\). The raw exponent exceeds \(N^{.999}/(U^9 V)>N^{.005}\) by \FitDisplay{\max\{2(4.20+.03),2(3.96+.49),2(3.56+.60)\}=8.90 .} The later exponent exceeds \(N^{.999}/(U^{9.224}D)>N^{.008}\), using \FitDisplay{\max\{8.40+.06,7.92+.62,7.12+1.43\}+.628=9.178 .} They include the auxiliary stops through crossing and both allow the constants of TC, including the \(10^{10}\) later allowance. After summing over \(L+3\le300\), the three errors are below \(U^{-4.18},U^{-3.94},U^{-3.54}\), respectively.

In \hyperref[src:Weighted-erasure]{Weighted-erasure} take \(d_*=U^{-8.30}N^{-.001}\), old thresholds \(U^{-7.60}\). Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and the two lower bounds \(d_*N/(2D), U^{-7.60}/(5d_*)\) on chord exponents exceed \(10^6v\). The initial and old erasures cost at most \(10^7U^{4.2}V/N<U^{-4.91}\) and \(10^5 U U^{-7.60}\). The entrance loss \(10^5 A_pD/N<U^{-4.35}\) is before the mixed multiplier \(U^{.574}\); the aggregated lower loss with a direct tag is still \(400A_pD/N\) by \hyperref[src:Indexed-drift]{Indexed-drift} §2 (ID). The mixed drift \(800(L+1)U^{.5732}D\epsilon_1<U^{-3.57}\).

Use \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-4.14},U^{-3.89},U^{-3.45}) .} For mixed lists \(10^3X^2\rho_0<U^{-3.75}\) covers the normalizer. For the direct case do not pay this supremum: the one-hub numerator has only the variable direct factor, with absolute majorant bounded by the auxiliary list of ID §2 with stop 20. All frozen coefficients are outside that calculation. Thus the numerator in initial normalization by \((1+U^{-4})w_j\) is at most 20 in absolute value, also after any erasures by positivity of the majorant. The relative change to the actual denominator costs at most \(2\rho_0\), so use \(40\rho_0\) before applying the same external factors, including in the aggregated comparison. This uses exactly the same winning entries and surplus convention as TC. Neither an individual direct lower claim after erasure nor a third multiplier on a pin is introduced. Consequently \(2\rho_0<U^{-4}\), \FitDisplay{2X\rho_D+\rho_0<10^{-20}\eta,\qquad
 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-2.87}} at the following grouped tolerance.

\subsubsection*{3. Messages and public groups}

Take \(\omega_g=U^{-7.86}\), including UL's unweighted precursor. Include also the unweighted average over guests of the two normal slots at every eligible fixed separated pair, in particular each prescribed distinct nonmate pair under the same normal guard in P. The actual two-slot tests retain their own subclasses, weights and pre-activation time. The additional average uses the ordinary guest-variable inventory (both tags \(\le X\)), not an independence assumption on final ordinary uses or a lower bound through a veto.

Use the TC tolerance order with \(N^{-.0002}\) times \FitDisplay{U^{-8.44},\quad U^{-7.04},\quad U^{-8.18},\quad U^{-4.30},\quad U^{-7.90}.} The nonpin raw remaining-list bound uses \(2(7.90+1.22)=18.24\) and the separate conditional three-direct comparison. The later bound is \FitDisplay{\max\{2(8.44+.564),2(7.04+1.94),2(8.18+.54),
                          2(4.30+4),2(7.90)+2\}+.628=18.636.} Hence the exponents exceed \(N^{.998}/U^{18.75}>N^{.01}\). With \(R\le U^{1.22}\) on two-sided remaining products the bias \(10^5R U^{-9.68}\), drift \(800(L+1)R\epsilon_0\) and omission \(10^5 RV/N\) are below \(U^{-8.43},U^{-7.99},U^{-7.89}\). The three-direct numerator still uses the single-address upper. These costs plus stages fit \(\omega_g\). The pure direct means retain \(U^{-8.08}\) since \(100UV/N<U^{-8.13}\). Backup and extra-tag comparisons retain \(.01\) by \(100U^4(K+20)V/N<U^{-1}\).

For the regular and exceptional main messages use the same bias and drift bounds with \(R=U^{.564},U^{1.94}\), and the omissions \(100R(K+20V)/N\). This gives errors \(U^{-8.39},U^{-6.99}\), respectively. At the one pin entrance use the sharper range \(X^4\le U^{.752}\): there is no secondary there by Short-bridges, and \hyperref[src:Local-messages]{Local-messages} §1 uses only a singleton or \textbf{adjacent} prescriptions, so at a variable position at most one prescribed child. The ideal transition, slot, primary physical factor and one child physical factor suffice. For the all-orders upper proof there is no future prescription at the variable step. Thus the extra error \FitDisplay{800(L+1)U^{.752}\epsilon_p+100U^{.752}W/N<U^{-4.02}.} The first-row and witness raw drifts remain \(<U^{-4.77}\). Hence \FitDisplay{K U^{-8.39}+3U^{-6.99}+U^{-4.02}<\bar K U^{-8.93}} and \(\tau_{\rm main}=U^{-8.93}\) is allowed.

\subsubsection*{4. Signed and summed uses}

Use \hyperref[src:Early-directs]{Early-directs} §5 for independent old smoothing at \(U^{-8.05}\), exponent \(>N/U^{18.40}>N^{.03}\), with preliminary and final comparisons \(U^{-6.65},U^{-4.90}\): as in TC the final term is bounded by \FitDisplay{10^4X^3Y^2(U^{-6.66}+10^6Vv/N+V/N+U^{-8.05}+2U^{-8.08}).} Use \(3(T/N)V(V+R_h)/N<U^{-5.20},\ 3T|F|/N<U^{-5.40}\). The unweighted sparse fraction is below \(10U^{-9.10}\); the fixed-ball expression \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-7.95}\). The true meeting term \(10^3YX^6 K/T<U^{-7.80}\) is taken only on its final scale.

Use centered \(U^{-5.95}N\) for the separate one-position loss and later secondary. The exponents exceed \(N^{.01}\), by \(11.90+2(.47)+12(.188)+3.559+6/224,\ 15.72+5/224<.99(19)\). Thus the (T2) loss including \(10^4(2X^3)W/N\) is below \(U^{-4.35}\). UL §5 still gives \FitDisplay{4\cdot10^{12}(U^4\omega_g+\rho_0+2X\rho_D+
                       U^{-4.35}+U^{-4.90}+U^{-5.95})<\eta/100 .} The multiplier on the other stopped grouped errors is a separate scalar calculation.

For the signed orientations keep SP §4 with all occupied and fixed-primary mixed tests. Here are the more precise \textbf{integrated} geometric charges in that argument:

\begin{itemize}
\tightlist
\item
  A missing tested physical pair may be charged once at cost one for a lower bound of one minus its deficit. On an internal comparison a suppressed slot at a prescribed label has a normalized majorant at most \(2YX^6\) per incident unit as in TC: an edge has two specified positions, with at most one secondary. After summing the other variable, use the same row/column majorants for the lost guest slots and tested primary spokes as in SP. Fixed-primary losses use \(X^3\) on their basic weights, or are on terms discarded for the lower bound. These cover the base \(V\) losses; the intensity-only discard is still counted without a tag multiplier.
\item
  Only a \textbf{first} ordinary position below a free pin, or its primary attachment, is vetoed additionally by the larger relation. The actual position is nonspecial. Furthermore if it participates in a tested ordinary edge, the other prescribed position is nonspecial as well. Otherwise the bridge from primary to secondary would have length at most three, impossible by Short-bridges even after cropping. Thus the corresponding majorant is \(2X^6\), with no secondary multiplier. This uses the single and adjacent comparison \textbf{after} message error is charged. Effects on other marginal tests in which that position is not prescribed have already been bounded in the variable-step message comparison of §3. In particular no conditioning on the absence of a future forbidden label is used. Keep the unary incoming and per-guest weights for those first positions exactly as in SP and TC (up to \(100W\) after summing the other label), and the same separately paid actual ordered old and injection losses.
\end{itemize}

Thus even allowing \(U^5\) for every base loss, the two-direction integrated geometric cost is at most \FitDisplay{10^7(10^3 U^5 V+10^3 XV/a_A+20 X^6 W)/N < U^{-3.62}.} Its dominant last exponent including constants is below \(-3.84\). This comparison never invokes a signed estimate on a missing mixed address. It supplies only the geometric costs, not the actual physical lower bound, paid structural losses, repair, or terminal proof. \(\square\)
\subsection{Sequential Backup of the Missed Atoms}\label{src:Sequential-backup}
\noindent\emph{Archival source: }\nolinkurl{proof/Sequential-backup.md}\par\smallskip\noindent\emph{Sequential backup of the missed atoms}\par\smallskip
This refines only the \textbf{ordinary matching} of \hyperref[src:Lower17]{J17}. Use the current fractional assignments, all initial token and supply hypotheses of \hyperref[src:Pair-moments]{Pair-moments} (PM), and the actual exposed tag estimates for the main and backup colors. Retain the four-token vacancy tests of \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN). It is sufficient here that \FitDisplay{U\ge10^{300},\qquad N\ge U^{125},\qquad
               0<\xi\le U^{-53},\qquad T=\xi N/\log N.} In particular no earlier size requirement for the abstract ordinary nibble is used. Any stronger requirements for exposures, structural separators, the final S matching and the path substitutions remain separate.

\subsubsection*{1. One position at a time}

Keep \(K=\lceil100U^{10}\rceil,\ B=2K+2\le U^{10.01}\), the saturation threshold \(U^{-6}N\) of \hyperref[src:Weighted-mass]{Weighted-mass} (WM) §3 and its missed-position and anchor tests. We now require only \(\nu=U^{-11}\) for the matching tolerances. We first prove that this accuracy suffices. In particular the earlier four-event union bound over an \textbf{entire} atom is not used.

After the matching, take uncovered atoms in a fixed order. Within one such atom traverse its actual tree starting at the primary attachment, parent before child, or at an arbitrary root if unattached. Direct links have already been paid. Upon inserting each new position require:

\begin{itemize}
\tightlist
\item
  its backup slot, and the backup physical pair to its parent if present and to its assigned secondary anchor if this is the special position;
\item
  no previous backup-slot or edge use at these resources, and no currently capped host;
\item
  the usual separation from the guest, all attached anchors, earlier direct neighbors of the primary, and labels already inserted in this atom.
\end{itemize}

Use the ideal marginal or conditional transition times the stated normalized backup tags as weights. Before previous backup uses and the cap are excluded their sum is \(1\pm\tau\) by \hyperref[src:Tree-messages]{Tree-messages} (8) with continuation one and the geometry's omission bounds, where \(\tau\le U^{-30}\) suffices here. At most \textbf{two} physical neighbors are already prescribed: the parent and the secondary if relevant. They and the guest are pairwise far, by earlier choices or the two-anchor rule. Earlier direct neighbors of the primary impose an extra distance exclusion, not additional tags. There is no future-child tag to pay. Every single weight is at most \(U^4/N\), including an attachment at each end of a one-position atom.

Charge a new host immediately by one plus the full number of incident atom edges of this position, including still future edges. The charge per atom of order \(d\ge1\) is at most \(4d\) since there are at most two attachments. Any one increment costs at most \(K+2\), so the largest charge at one host after a step is at most \(2U^{-6}N\). There are at most \(2\nu N^2\) unmatched positions, hence at most \(8\nu U^6N\) capped hosts. At most \(\nu N\) slots of the current guest have been used in backup. At any prescribed neighbor the earlier backup incidences number at most \((\nu+2U^{-6})N\) by the unweighted attachment test and the charge just defined. Consequently all extra exclusions at this step cost weight at most \FitDisplay{U^4[8\nu U^6+\nu+2(\nu+2U^{-6})]<1/4 .} This applies after every possible successful prefix; there is no dead end and no future conditioning. After normalization the point cost is at most \(2U^4/N\). The assigned resources are disjoint from those already used outside the reserve by the actual color and availability rules (in S and P the auxiliary color may also belong to the raw future reservoir, but actual spending is subtracted there). All guest, physical and marked tests change by at most the WM allowances with the new \(\nu\): \(\nu N\) per guest, \(2U^{-6}N\) for new positions in a column and \((\nu+2U^{-6})N\) for incidences per host. In particular \(10bN\) for \(b=U^{-5}\) still suffices. Only the exposure of the backup was changed, not the fractional law for the ordinary matching.

\subsubsection*{2. Matching parameters}

Take \FitDisplay{\lambda=U^{-22},\quad \beta=U^{-11.5},\quad
   s=1-\lambda(1+\beta),\quad J=\lceil12\log U/\lambda\rceil .} Here \(\lambda,\beta\) refer only to the matching. We have \(J\le U^{23},\ J\lambda<U^{.02},\ s^{-B}\le2,\ s^J\le U^{-12}\) and \(s^{-J}\le U^{12.05}\), by \(-\log s\le (1-s)/s\). Use the normalized codegree families of PM, with \FitDisplay{\begin{aligned}
 \alpha_l&=.20\min(l-2,4)+.27\max(l-6,0),\\
 b_l&=\begin{cases}
 U^{-48}/\log N &\text{all pairs},\\
 U^{-58}N^{-\alpha_l}/\log N &\text{light pairs and ordinary }l\ge3,\\
 U^5N^{-1-\alpha_l}&\text{restricted family, }l\ge2 .
 \end{cases}
 \end{aligned}} The entered-round actual pair bounds are \(\bar b=U^{-35}/\log N,\ \bar b_{\rm L}=U^{-45}/\log N\).

As in PM the initial values are below a quarter of these normalized bounds. For pairs use (DC1) with \(4U^4\xi\le4 U^{-49}\) and \(U^{54}/N\); the light part uses only the second term. For the higher ordinary orders, write \(t,r,d=t-r\) as in \hyperref[src:Pair-types]{Pair-types} §2, so \(l\le2d+2,\ t\le2d\). For \(d=1\), the orders 3,4 have respective ratios at most \(U^{88}(\log N)N^{-.8}\) and \(2^8U^{66}(\log N)N^{-.6}\) by PM's fixed-attachment improvement. For \(d\ge2\), \(d-\alpha_l\ge .46d+.28\); hence use \FitDisplay{U^{58+30d}(\log N)N^{-.46d-.28}<1/4 .} The displayed ratios already include all possible subsets of labels. For the restricted family of \hyperref[src:Proposal-survival]{Proposal-survival} the atom and one new position are fixed. For \(l\ge3\) there are at least two prescribed new labels. If \(t=2,\ l\le6\), only the second position needs a choice within the atom. The ratio is at most \(2^{12}K U^8 N^{-.2}<1/4\), including the subsets and even dropping the favorable \(U^{-5}\). If \(t\ge3\), then \(t-1-\alpha_l\ge.46t-.72\ge .22t\), so \(U^{15t}N^{-.22t}<1/4\). These bounds use \(\log N\le N^{.001}\), increasing in slack thereafter.

\subsubsection*{3. Whole-run credit checks}

Follow the same entered-round martingales, ignoring removal of the named tokens only in their auxiliary quantities, with the first failed round retained. For the extension ratios of the normalized bounds take \(a=.20\) for \(2\le l\le5\) and \(a=.27\) thereafter. The maximum extended coefficient for a normalized codegree in PM §2 is \(U^{12.05}N^{-a}\). Its jump and cumulative variance proxy are at most \FitDisplay{2B U^{12.05}N^{-a},\qquad
   (J\lambda)[16B U^{12.05}N^{-a}+4B^2\bar b] .} Indeed (PM1) still applies to the independent mark and extra-removal bits on entry. Drift at most \(2B^2(J\lambda)\bar b<1/8\) and Bernstein at \(1/4\) give exponent at least \(\min(N^a U^{-22.2},U^{14}\log N)\). This beats \(1000\log N\) for the low orders, and \((10B+40)\log N\) for high orders by \(125\cdot.269-22.2=11.425\). The unions are those of PM §2, with the extra polynomial family of RN.

For unit observables and degrees apply the heavy/light calculation there. The variance proxy is at most \FitDisplay{(J\lambda)(256\bar b+64B^2\bar b_{\rm L})
                  \le U^{-24.9}/\log N .} The jump is at most \(2B\bar b\); absolute drift is bounded by \(4B^2(J\lambda)\bar b<\beta/16\). At deviation \(\beta/16\) the exponent exceeds \(1000\log N\), paying the full unit-credit union.

\subsubsection*{4. Potentials and multiplicity}

For the weighted singleton supports and the order-four vacancy products, the absolute drift is at most \FitDisplay{JN[4(3\lambda\beta+8B\lambda^2)
                        +11(\lambda\bar b+16\lambda^2)]<\nu N/10 .} Use \hyperref[src:Split-rates]{Split-rates} §2 and RN §3; the first term also covers the singleton coefficient sum \(2N\). In either exposure of one round the bit-probability sum is at most \(16\lambda BN\); the jump is at most \(2K(B^2+2B)\le U^{30.1}\) even for the products, by support disjointness within each such test. Thus the variance proxy is at most \(U^{48.3}N\). At tolerance \(U^{-35}N\) the exponent is at least \(U^{-119}N\ge N^{.04}\). These estimates include the absolute support test for the remaining active terms. As in PM the sum of the centered tolerances is at most \(2JU^{-35}N\le2U^{-12}N\); the final active absolute mass is at most \(4s^J N+JU^{-35}N\le5U^{-12}N\). Changing every survivor to its uncovered value therefore leaves all errors below \(\nu N\), including the actual missed-mass and incidence claims used at the start. These events remain simultaneous with every polynomial test used there.

For endpoint images in different atoms a specified backup witness costs at most \(2U^4/N\) at its step conditional on all earlier choices. The rest of Proposal-survival uses the unchanged restricted pair bound, the assigned survival probability \(s\) and \(J\lambda\le12\log U+1\). Thus \(\Pi=U^6\) is valid without conditioning on final success. This concludes the ordinary matching; in terminal and raw-spending comparisons one must use the new \(\nu=U^{-11}\), not the old \(U^{-21}\). \(\square\)
\subsection{Smaller Path Scales by Sequential Backup and Relative Tests}\label{src:Sequential-paths}
\noindent\emph{Archival source: }\nolinkurl{proof/Sequential-paths.md}\par\smallskip\noindent\emph{Smaller path scales by sequential backup and relative tests}\par\smallskip
This is a replacement for the two path-matching size checks (D1) and the terminal size check (S1). In the path stages of the \textbf{first column} of \hyperref[src:Lower4]{Lower4}, or the parameters of \hyperref[src:Lower7]{Lower7} §1, all nonbulk path estimates apart from the separate \(B_*^{20}\) condition hold when \FitDisplay{m=N-1\ge10^{20\,000\,000}.\quad\text{(SP)}} Here we use \hyperref[src:Relative-G]{Relative-G} (RG) in either case: \(d^4\le10^{-40}d\) in the first column. The nonbulk leaf threshold is unaffected. No proposal or bulk threshold is replaced by this calculation.

\subsubsection*{1. Path setup and resources}

Use \hyperref[src:Relative-pressure]{Relative-pressure} (RP), \hyperref[src:Total-order]{Total-order} with \(l=4\), and \hyperref[src:Restricted-AB]{Restricted-AB}. In each D and E call keep \(h,\tau,Q,\zeta,k\) of RP. In the following sections \(\sigma\) is a \emph{new repair reserve}, not a path-stock fraction, and \(\mu\) is the \emph{path matching tolerance}, not a discrepancy variable in F. Put \FitDisplay{\sigma=10^{-40} h,\qquad L=4(\tau\sigma)^{-3},\qquad
                       \mu=10^{-16}\sigma/L^2 .} The point is to build each missing path \textbf{sequentially}, paying at most two physical incidences and one slot at a time; the repair law need not be the uniform law on all complete embeddings.

For both parameter sets, as in \hyperref[src:Direct-DE]{Direct-DE} and by the increased lower endpoints in Lower7, \FitDisplay{\tau\ge10^{-3721},\quad Q\le10^{37240},\quad
 \zeta\ge10^{-894720},\quad \sigma\ge10^{-20622},\quad
 L\le10^{73030},\quad \mu\ge10^{-166698}.} We use \(k=5,8\) respectively. Every positive vacancy test has predicted sum at least \(\zeta m\), before dropping at most \(2k\) repeated-token terms. By Total-order §3 each product has at most four vacancies; a token occurs in at most two terms of any test. The terms have coefficients in \([0,1]\); below we allow even nonbinary coefficients. Each target vacancy is at least \(10^{-8}\).

Keep the fractional law of \hyperref[src:Path-PN]{Path-PN} §§1--2, using the \textbf{relative} hypotheses and calculations of RP §2. The \(k/(\tau^3m)\le h\) check follows immediately from (SP). Each path has initial mass one, each physical or slot token has load within \(50kh\) of target usage, and each pair of tokens has joint mass at most \(Q/m\). Reserve each resource independently with probability \(\sigma\); path tokens are not reserved. For the ordinary fractional matching multiply weights by \(\mathbf1_{\rm unreserved}/(1-\sigma)\) on every resource. Achieve the old mass estimates with concentration tolerance \(\sigma\): each path total is within \(\sigma\) of one and each unreserved resource total within \(\sigma\) of its old load divided by \(1-\sigma\). Indeed an independent bit other than the conditioned one has effect at most \(2Q/m\) by the pair bound, since \((1-\sigma)^{-2k}\le2\), and the effects sum to at most \(4k\). Thus bounded differences gives failure at most \(2\exp(-\sigma^2m/(8kQ))\) per total. After normalizing the ordinary law separately at each path its nonreserved load errors are at most \(100kh\), and loads stay at most one. The pair bound is \(4Q/m\).

Simultaneously, for every forest, free side and collection of \(j=0,1,2\) distinct fixed physical labels, require at least \FitDisplay{(\sigma\tau)^3 m/3} sites in that side with the forest slot reserved and all \(j\) required edges present and reserved. The starting common-neighbor lower bound is \((1-h)\tau^{1+j}m\) by RP. At different candidate sites the \(1+j\) bits are disjoint since no candidate is a fixed neighbor. Chernoff bounds failure by \(\exp(-(\sigma\tau)^3m/20)\). The ordinary mass and common-neighbor failures over fewer than \(20m^4\) tests together have probability below \(1/10\).

\subsubsection*{2. Local vacancy tests and matching}

After removing repeated-token terms, reduce a weighted test to its level sets: write \(c=\int_0^1\mathbf1_{c\ge t}\,dt\) for each coefficient, using at most \(m+1\) distinct subsets in the integral. Put \(\zeta'=\sigma\zeta/100\). Ignore subsets of size below \(\zeta'm\) for now. For each other subset of size \(s_0\), require at most \(8\sigma s_0\) reserved tokens in its support. There are at most \(4s_0\) possible tokens, hence failure is bounded by \(\exp(-\sigma s_0)\) by Chernoff. Fewer than \(m^{105}\) subsets suffice, so the additional failure is below \(1/10\) by (SP). Fix a successful split.

Apply \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} (PN), with \(B=14,C=260,\alpha=\mu\), to the ordinary matching. A path on at most eight vertices uses its path token, at most six slots and at most seven edges. The factors per test are within rank; assignment counts and tests including the enlarged list fit \(m^C\), and all auxiliary unmatched-path tests are retained. For each level set use the local test scale \(s_0\), as in \hyperref[src:Relative-Path-PN]{Relative-Path-PN} §1: at most \(s_0\) terms, each vertex in at most two, so the potential drift and total probability mass of the two exposures use \(s_0\) instead of \(m\). The error is \(\mu s_0\). The active-sum and pair bounds remain at ambient \(m\), as do the unmatched-path tests. In particular there are at most \(\mu m\) missed paths per forest and per endpoint label, at most \(\mu m^2\) overall. The extra local-scale size requirement is \((4a_\star H_0/\zeta')^2\le m\), checked below.

Here is the matching arithmetic. In this paragraph use subscripts PN where the same letters have other meanings, and use decimal logarithms of the bounds. Since \(B=14,C=260\), \(L_0,L_{\rm PN},M_{\rm PN},V_1<10^{250}\). The parameter formulas imply \FitDisplay{\begin{gathered}
 A/\log 10 \le 167200,\quad
 1/\lambda_{\rm PN}\le10^{168000},\quad J\le10^{168100},
 \quad 1/r_{\rm PN}\le10^{336200},\quad a_\star\le10^7,\\
 1/\nu_{\rm PN}\le10^{336200},\qquad H_0\le10^{673000}.
 \end{gathered}} Also \(-\log s_{\rm PN}\le1.01\lambda_{\rm PN}\) as \(\lambda_{\rm PN}<1/240\), so \FitDisplay{\log_{10}F\le1.01\cdot 13\cdot167201 <2\,200\,000.} Thus \(B_0\le10^{2200010}, V_0\le10^{4400020}\), and \FitDisplay{1/\kappa_{\rm PN}\le10^{7300000},\qquad
   (8Q/\kappa_{\rm PN})^2<10^{14700000}.} For example the last term in the reciprocal maximum has decimal logarithm at most \(2200000+8+4400021+2\cdot336200\). This supplies the pair bound using \(\log m\le\sqrt m\). The ambient order and extra local size requirement both fit \(10^{3200000}\), using \(\zeta'\ge10^{-915344}\).

\subsubsection*{3. Sequential repairs at the actual clearance}

Fix a successful matching and the split. For each missed path independently generate its interiors in order along the path, choosing a uniform legal \textbf{reserved} label at each step, initially ignoring earlier repairs. Require the designated side and fresh labels within the path, a reserved slot and all edges to earlier neighbors or fixed endpoints present and reserved. The previous common-neighbor estimate, after excluding at most \(k\) sites, gives at least \(m/L\) choices at every step. Consequently prescribing any \(j=1,2\) interior labels costs at most \((L/m)^j\), by conditioning in order, irrespective of intervening choices.

Use the caps of Path-PN §3 and condition each path law on avoiding prior repair collisions and saturated sites. At any history there are at most \(k\sqrt\mu m\) saturated sites, at most \(k\mu m\) prior slots in this forest, at most \(k\mu m^2\) used edges overall and at most \(\mu m+2\lceil\sqrt\mu m\rceil\) used edges at each host. The union bound over positions, attachments and internal edges is at most \FitDisplay{100k^2(L\sqrt\mu+L^2\mu)<1/2 .} Thus every repair succeeds and the prescription costs at most double. All repairs use the correct sides, avoid collisions and pay exactly their prescribed edge counts.

For any individual resource the sum of its conditional probabilities of use along these repairs is at most \(8(k+1)L^2\mu\). A slot occurs in at most \(\mu m\) paths with up to \(k\) possible roles. A physical edge can be an attachment in at most \(2\mu m\) paths (anchored at either end); an internal use has at most \(2k\) ordered roles per missed path and requires two labels. Thus in a monitored subset of \(s_0\) terms, the cumulative conditional probability of a hit on any of its at most \(4s_0\) tokens is below \(\sigma s_0/100\). By the conditional exponential moment at 1, failure to have at most \(\sigma s_0\) hits has probability at most \(\exp(-\sigma s_0/2)\), simultaneously avoidable by the same subset count and (SP). Each hit affects at most \(4k\) terms by token incidence.

On terms not touching any reserved token, the ordinary product differs from the target relatively by at most \((1+10^{10}kh)^4-1\le10^{12}h\), by the minimum target vacancy. The additive cost on a monitored subset from terms touching reserves, the matching and repairs together is at most \FitDisplay{(16\sigma+\mu+4k\sigma)s_0\le 50\sigma s_0 .} Its predicted sum is at least \(10^{-32}s_0\), giving additional relative error at most \(50\cdot10^{32}\sigma<h\). Integrate the level sets. Ignored small subsets and the at most \(2k\) removed terms together cost at most \(\zeta'm+2k\le\sigma\zeta m\). Divide by the original \(\zeta m\) lower bound, without requiring a lower bound on each individual coefficient. This proves RP §2's same relative error \(10^{15}h\); all positive-output comparisons and signed expansions in its §§3--4 are unchanged.

\subsubsection*{4. A shorter size ledger for G}

Use \hyperref[src:Smooth-G]{Smooth-G} with RG, \(s=\sqrt{\lambda_-\sigma_{0,-}}\le10^{-32}\), and make these changes throughout: \FitDisplay{\nu=s^{20},\qquad M=\lceil s^{-500}\rceil,\qquad
           2s^{-700000}+2\text{ in (S1) replaced by }2s^{-2100}+2.} We give details because the anchor-to-guest counts have to survive the \textbf{whole} nested construction.

\begin{itemize}
\tightlist
\item
  The orientation and tracking exponents \(50,35,5\) are unchanged. Sampling error \(4M^{-1/3}s^{-8}\) is below \(10^{-34}s^2\). In the absorber replace the auxiliary bound \(10^4 v^4<s^{1000}n_1\) by \(10^4 v^4<s^{35}n_1\): indeed \(v\le 2M/\alpha\), \(n_1\ge\alpha b/2\), \(b=(N-1)/2\), and \(\alpha=10^{-4}\). This suffices for the fresh choices among \(p^4 b/3\), the initial deletion against \(p^4\alpha^2 b/4\) at relative tolerance \(10^{-24}\) in RG, and the final absorber contribution against \(Pb\) where \(P\ge 2s^4\).
\item
  For the triangle matching use PN at \(B=3,C=8,\alpha_{\rm PN}=1/X\) with \(X=s^{-20}\ge10^{640}\). As in \hyperref[src:Vortex]{Vortex} §3, \(L_0=8192,L_{\rm PN}=122880,M_{\rm PN}=1434890700\). Substitution gives \FitDisplay{\begin{gathered}
   A\le1.02\log X,\quad \lambda_{\rm PN}\ge X^{-1.05},\quad
   J\le X^{1.1},\quad F\le X^{2.1},\quad
   B_0\le X^{2.2},\quad V_0\le X^{4.3},\\
   r_{\rm PN}\ge X^{-2.2},\quad a_\star\le X^{.01},\quad
   \nu_{\rm PN}\ge X^{-2.2},\quad H_0\le X^5,\quad
   \kappa_{\rm PN}\ge X^{-12}.
   \end{gathered}} Here \(A=1+\log(240\cdot8193X)\), \(-\log s_{\rm PN}\le1.01\lambda_{\rm PN}\); constants and logarithmic factors fit the indicated powers already at \(10^{640}\), and \(\log X/X^c\) decreases in this range for \(c\ge.01\). At every level \(n\ge M\) the order threshold \(X^{11}\) is covered, and the pair comparison is \FitDisplay{2\log n/(p^2n)\le 2s^{246}\le X^{-12}} using \(p\ge2s^2\) and \(\log n\le\sqrt n\).
\item
  The additive matching error \(\nu n\) is less than \(10^{-12}\) times both \(p^3\rho^2 u\) and \(\alpha p^2\rho u\), using \(\rho=10^{-18}s^2\), \(u\ge\alpha n/2\). This includes RG's simultaneous-vacancy tests. All later union bounds still hold: \(pt_v\ge p^2\rho\alpha n/4\), and every counted set \(Y\) in RG §3 has size at least \(p^4\alpha^2 u/8\), with \(u\ge M\), \(n\le2u/\alpha\). Thus the exponents \(.004pt_v\) and \(10^{-27}|Y|\) both exceed \(100\log(10n)\). The same size bounds more than cover the earlier sampling and orientation failure sums and the fourth-role cut and stopped estimates.
\item
  In the projection telescoping sum the untracked completions per level still cost at most \((3p\rho+2\nu)n\), and the rounding error is \(\nu n\). The total of these errors divided by \(Pb\) is at most \(2(3\rho/s^2+3\nu/(2s^4))<10^{-12}\), summing over \textbf{all} levels containing the vertex by \(\sum n\le2b\). The tracked multiplicative errors, untracked tail and final absorber therefore still give (5) of Smooth-G. This does not change the masks or route of any obligation.
\end{itemize}

\subsubsection*{5. Other numerical comparisons}

In the two calibrations \(d>10^{-3720}\), so the new (S1) fits \(10^{4000000}\). In (TD-size) the decimal exponent on \(N\) is below \(10(20+20596+2\cdot894720)<20000000\). In (TA-size) the bound is below \(10(20+35500+20596+105914)<2000000\). The (RP-size) exponent is below \(2300000\). In (F1) use \(L=4,\ B>10^{-45000}\), \(\gamma_F>10^{-14880}\), and \(\sigma_{1,-}>10^{-10261}\), so the exponent is below \(130000\), also covering the extra (CF) size. All other rounding and projection comparisons fit as before. These claims concern large enough \(N\) under (SP) and the stated unchanged extra constraints, not the as-yet smaller host orders. \(\square\)
\subsection{Promotion of Short Bridges}\label{src:Short-bridges}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-bridges.md}\par\smallskip\noindent\emph{Promote the two shortest bridges before cropping}\par\smallskip
Use the actual old marks of \hyperref[src:Original-hubs]{Original-hubs}, the low exits of \hyperref[src:Side-exits]{Side-exits} and the size cuts and meetings of \hyperref[src:Late-secondary]{Late-secondary} (LS), with its corrected old-role rule \hyperref[src:Old-primary]{Old-primary}. Let \(N=2n+1,\ \eta=U^{-5},\ K=\lceil100U^5\rceil,\ q_0=3N/T\). Assume \(K\ge100,\ N\ge100(q_0+1)K^2\). This is a deterministic change of separator, before any terminal selections, placements or random bits. No extra hub is introduced.

\subsubsection*{1. Slack in the number of anchors}

Perform the size pruning, add the designated meetings and take the branching closure, without any further promotion yet. In each guest there are at most \((n+1)/(K+1)\) size marks by disjoint charges, since a batched guest has at most \(n+1\) vertices. At most \(2q_0\) designated meetings are added. In each component there are at most two attached old ends, so the number of additional branching marks is at most the prior number of new marks there. Thus the initial new count \(a_0\) satisfies \FitDisplay{a_0\le\frac{N+1}{K+1}+4q_0\le\frac N K-\frac{N}{2K^2}.} Indeed the difference between \(N/K\) and \((N+1)/(K+1)\) is \((N-K)/(K(K+1))\). In the link forest, each link enters one new anchor and no new anchor has more than one incoming link except a meeting, which has at most two. Hence the number of links is at most \(a_0+2q_0\), not just \(2a_0\).

Consider the unique spine of each bridge between its two anchors. When the spine has two or three edges, promote \textbf{all} its one or two internal vertices to new anchors. These are nonhubs, and each was already an ordinary nonleaf. Off-spine pieces separate into one-attachment atoms of size at most \(K\). There is no new two-ended atom. Replace that link, in its original direction \(p\to q\), by the path of two or three direct links, ordered from \(p\) to \(q\). The new anchors can be inserted immediately before \(q\), in path order, including if two such paths enter a meeting. The indegrees of all earlier marks are unchanged; every inserted mark has indegree one. Existing meetings are not moved. In particular no insertion creates a third earlier link or a new meeting. An originally inward path between old ends remains inward to the same meeting.

If there are \(b\) promoted bridges, the new count \(a\) is at most \(a_0+2b\), and at most \(a_0+2q_0-b\) special positions are left. Therefore \FitDisplay{\begin{aligned}
 a+\#\{\text{special positions}\}
  &\le 3a_0+4q_0<3N/K\le .03\eta N,\\
 \#\{\text{links}\}&\le a+2q_0\le 3a_0+6q_0<3N/K .
 \end{aligned}} The general bound of \(2a\) links is still valid by the forest count. The intermediate bound \(a\le2N/K\) used at the former size cut is \textbf{not} required of the final system; both actual budgets \(a<.03\eta N\) and \(\#\{\text{links}\}<4N/K\) hold.

\subsubsection*{2. Crop, placements and pressure}

Select the S parents and P paths only now, with the ordinary exclusions for all marks, adjacent edges, special positions and designated endpoints. The total excluded skeleton, new and special positions beyond the pin accounting are bounded by \(B_0+4N/K+4q_0\) per guest, with the same constant neighborhoods for path stock. No promoted vertex was a parity leaf or selected tip, and no parity parent changes. All original ordering and component rules apply if the pruning order is restarted on the surviving forest: a deleted path interior or pendant leaf cannot create new attachments or shorten the distance between two retained anchors. If a component loses an old end one can use the original outward rule there; any surviving two-old component still has the original meeting. No direct link is contracted. The new anchors use the existing shadow slots; their direct edges use the existing direct color, not the former normal or secondary resource. Every surviving edge is still either an old or pin edge, a direct link, an atom edge (including its attachments), or a reserved terminal edge, exactly once.

Here are the corresponding charges.

\begin{itemize}
\tightlist
\item
  All new marks had \(B(v)\le T\) in the original guest. At any active nonhub anchor, the incident atoms still occupy distinct first-neighbor branches of the original tree and have sizes bounded both by their branch order and by \(K\). Their basic mass is at most \(3B(v)\le3T\); the link degree is at most the original degree. Thus neither a bridge charge nor an entire branch mass is added a second time. All depth-zero, one and two grouped structural arrays are recomputed for this forest before exposure. Their per-guest \(10N\) bounds use the same one-count per descendant at a prescribed depth, and all pin charges lie in their former disjoint off-hull branches. The bound on \(\sum s_j\) and the later \(100s_j\) majorants are unchanged.
\item
  The overall slot, link and special budgets use the actual counts in §1. In particular the conditional mean for old nonhub link load at a host is bounded by \(4(2N)(2\max_i a_i)/N<.48\eta N\) as before. No bound on the total old primary mass has been substituted for its averaging argument. Saturated-partner tests use the actual link forest through its first crossing; a promoted bridge is \textbf{not} also tested as an unpromoted link. At an entered placement there are still at most two earlier distinct linked images.
\item
  Special positions on surviving bridges are treated by LS. Every nonmeeting late anchor with an incoming bridge still has that bridge as its unique incoming link, so it has no earlier direct factor. An inserted anchor has only a direct predecessor. Meetings retain the structural \(B\)- and side-neighbor \(A\)-charges. A meeting can now acquire two earlier \textbf{direct} neighbors when one or both incoming paths were promoted. In this event they must still be its two original hull neighbors, and every direct child is off the hull. Hence the total primary-edge count of all such children is at most \(\sum_{\rm meetings} A(v)\le6eN\) exactly as in Side-exits §1. This includes newly inserted direct children. The exceptional mass and the lower estimate excluding those children still use their original bounds. No direct-edge count is presumed unchanged.
\item
  The altered incoming direct tests use the full existing one- and two-predecessor tests. In particular a free pin followed by an inserted anchor falls under \hyperref[src:First-position]{First-position} §1's raw direct rule. This may replace a bridge by a two-step chain of direct links; it does not put a second earlier neighbor at any nonmeeting anchor. The direct predecessor, its predecessor and the grouped hit arrays are covered by the same cases. The ordinary upper comparison, the prelisted signed estimates and the backup hypotheses are required as before; they are not consequences of this structural operation alone.
\end{itemize}

\subsubsection*{3. Two consequences}

Every remaining two-ended atom has attachment positions at distance at least two from one another inside the atom. In particular no ordinary position in an atom is incident to two anchors, and a list of tokens supported on at most two new labels cannot use both attachments \textbf{and} an internal edge between those labels. A one-label rigid quadruple and a two-label sextuple are therefore impossible; this includes restricted endpoint lists. No assignment with these tokens needs to be discarded from a fractional law.

In a main-message step at the first position of an atom attached to a free pin, the secondary physical tag is absent. With up to two prescribed positions the range in \hyperref[src:Quadratic-pilot]{Quadratic-pilot} §2 is consequently at most \(X^5\), from the ideal transition, normal slot, primary edge and at most two prescribed-child edges. A later variable position may still carry the secondary tag, and the late-attachment averaging is retained. This assertion does not bound a conditional expectation given future success. \(\square\)
\subsection{Shorter C Stock at the Enlarged Far-donor Scale}\label{src:Short-C-stock}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-C-stock.md}\par\smallskip\noindent\emph{Shorter C stock at the enlarged far-donor scale}\par\smallskip
\textbf{Downstream interface.} Use \hyperref[src:Near-safe-pairs]{Near-safe-pairs} (NS) with the replacements below. Assume its full regular-block interface at \FitDisplay{\eta=10^{-4},\quad\delta=5\cdot10^{-8},\quad
 \beta=10^{-20},\quad\gamma=10^{-45},\quad n\ge10^{1800},} size width at most \(10^{-9}n\), exception cap \(f\le2\cdot10^{-9}n\). The precise same-own-block internal coverage, host and guest degree accuracy \(\delta t_i\) and untouched \(\lfloor.65t_i\rfloor\) regular reserve remain required. Take \(\epsilon=\gamma/128\). This gives \(\Gamma_{\rm C}
=10^{-90}/512\) with \(\Gamma_{\rm C}/162>10^{-95}\), hence also the \(\theta=10^{-96}\) stock of the existing P/S calibrations. No smaller-order limit of those calibrations is inferred.

\subsubsection*{1. Donors, passive lists and the higher low-vertex ceiling}

Take whole donor blocks up to \(h\ge10^{-7}n\) far, and keep the NS near choice \(h\ge.0044n\), with overshoot less than \(b\). All far SF pool ratios are unchanged since both \(h,f\) grew by a factor ten. Use the same dedicated heavy-only \(W_H\), the separate small budget, and the same \(\sigma=.02\) giant scheme. The near actual-mass argument of WD2 and NS continues to give \(F<8.01\eta n\), mass \(<6.01\eta n^2\) and \(|U_0|<4.01\eta n\). Therefore \(s<1.021\cdot10^{-7}n\) far and \(s<.00481n\) near. The near prior charges are \(<.002565n\), and all other excluded counts are still negligible relative to \(h\), including \(15T+b+J10^{-31}f+2500\gamma'f\) and \(401|D|+15T+b\) both \(<2\cdot10^{-20}n\). In particular the heavy/small and Y/\(W_D\)/\(W_0\) disjoint donor restrictions and the near bin Hall proof do not change.

Use \(B_*=10^{-11}\beta n=10^{-31}n,\ a=10^{-13}\beta=10^{-33}\). The actual high-count test \(2\epsilon n/a<h/20\) gives \(2\epsilon n/a<1.563\cdot10^{-14}n\); \(D_1<an<B_*/2\), \(D_0p<B_*\), and \(4\epsilon n/B_*<4\cdot10^{-16}\). Use \(D_0=64,\ D_1=64/\gamma,\ p\le1.01\epsilon n<\gamma n/100\). All ordinary protected forest tests are the same as NS. The deferred-leaf budget \(D_1p\le.505n\) still gives early lists \(>.49n\) in both cases. The two ET early-tail maximum degrees ( at a tail and at a guest) now are below \(2.05\cdot10^{-5}n\): the largest \(Z\)-tail contribution is \(10209m\) and the largest guest contribution on \(Z\) is \((H+18)m\), with \(m\le2\cdot10^{-9}n\). The \(q\)- and \(p\)-terms are negligible, with \(Jp<8\cdot10^{-39}n\). This sharper actual number is used, rather than \(3\cdot10^{-5}n\): \FitDisplay{s+2.05\cdot10^{-5}n<.23\eta n
                         \qquad\text{in the far case}.} Hence the final far palette still beats the proven common \((2-.23\eta)n\) degree bound. Near the remaining degree test again accounts for all already used guest heads exactly, and the donor, giant and separate \(W_D\) lists retain their slack. No interblock edge inside \(R\) is spent by these earlier steps.

\subsubsection*{2. Fixed-size exceptional cells at the new \(\gamma\)}

Keep \(J=10^9,\xi=10^{-9},H=10^4\); use \(K_0=10^{39}\), which still meets every \(K_0\) use of NS §2 (in particular \(((H+18)+8(J+102))/K_0<10^{-10}\) and \(101/K_0\ll10^{-10}/20\)), while \(K_0T<10^{-5}n\) preserves the initial leaf stock. The actual incidence and prefix tests, not a legacy sufficient hierarchy on \(\rho\), are \FitDisplay{\begin{gathered}
 100\gamma'(10209+8(J+200))<10^{-31},\qquad
 200\gamma'(10^{10}+1)<2\cdot10^{-32},\\
 (H+18)m+(J+102)p+3\cdot10^6q<2.01\cdot10^{-5}n,\qquad
                 3\cdot10^6q<(J+102)p \quad(p>0).
\end{gathered}} The new core cap \(10^{-31}m\) yields \(J10^{-31}m\) donor exclusions, \(2\cdot10^{-25}m^2\) blocked child weight, \(10^{-31}(H+9)m^2\) light injectivity weight and \((10^{-31}m+1)(H+9)/.333\) earlier-\(y\) mean in the light pair test. These are far below all actual margins. The smaller \(K_0\) still gives sufficiently large spread, cyclic and guard counts (\(p>K_0,d\ge K_0/20,q>K_0\) when these are needed). No selected/auxiliary/guard cap is normalized by host order in a fixed finite remainder.

In a used three-cell step, \(m\ge 1/(150\gamma)>6\cdot10^{42}\). Use light \(\le m^{.83}\) and heavy \(>m^{.83}\) for the whole selected/auxiliary class. With \(L_m=2J+12000m^{.17}\), \FitDisplay{20018 L_m^3/m
 \ \le\ 80072\left[(2J)^3/m+12000^3m^{-.49}\right]<2\cdot10^{-4}.} Thus insertion choice loss is \(<2\cdot10^{-8}m\) and the lower-load error is \(<.001m\) after division by the cell size, both within the same strict margins. For the light test \textbf{use its actual deviation}: M has \(A\le11000m\) conditional mean and target deviation \(m\), so the chord exponent at \(v=1/22000\) is at least \(m^{.17}/44000\). VL has \(A\le25m\) and deviation \(.4m\); take \(v=.008\) giving exponent \(.0016m^{.17}\). Both yield \FitDisplay{4m^2\exp(-2\cdot10^{-5}m^{.17})<.01} already at \(6\cdot10^{42}\) (exponent greater than 370 there) and at all larger \(m\). The smaller \(10^{-6}\) coefficient used for a common rough chord bound at earlier scales would not suffice here. The stopped arguments and all concluded load and paired-occurrence inequalities are unchanged.

\subsubsection*{3. Row budgets and exact finishing}

Keep NS's near safe orientation, cap \(.008b\), and \(\chi_0=.02\) when \(k\le.325b\). The same near table holds (in particular \(u<.004811n\), and \(|(T'_i-C_i)/b|<.00732n\)); the change of \(\delta\) is already within those strict margins, so \(d_n=.014\), \(P_i>.36n\) and the second reserve still hold. The larger \(B_*/b\le2\cdot10^{-11}\) fits the prescribed-count tolerances of both branches.

Far \(u<2.022\cdot10^{-7}n\), the mean-row error is \(<1.6\cdot10^{-7}n\), and adding \(10^{-4}\eta n\), rounding and the charge \(B_*\) gives \FitDisplay{|(T'_i-C_i)/b|<.00373\eta n<.004\eta n .} The old sufficient \(.001\eta n\) comparison is replaced here, but the \textbf{actual} old capacity \(\lfloor.005\eta b\rfloor\) still exceeds \(.004\eta n\) per unit smaller side on every cut. No share interval or safe-pair count changes: keep the \(k\le.49b\) safe bound and \(\chi_0=6\cdot10^{-5}\) there. In the first graph use the actual degree excess \(2\delta t_i+s+2b\) as in NS, below \(3.022\cdot10^{-7}n\) and hence at most \(1.591\cdot10^{-6}P_i\) since \(P_i\ge.19n\). Thus \(d_f=1.7\cdot10^{-6}<\eta/50\) suffices including rounding, and all old strict chunk-size and head-count inequalities hold. In either branch \(\ell\ge10^{20}\) is enough for the direction union: use the actual bounded ranges \(.08b\) far and \(.38b\) near to obtain exponent at least \(10^{-8}\eta^2\ell\), not the earlier coarse constant. At the endpoint this exponent is \(10^4\), larger than \(\log(600\ell)\), and the ratio increases thereafter. Also \(1/b,\ell/n\) are negligible at the same \(n\)-floor. The pure VL near span still gives \(\left|x_{ij}/b-.5\right|<.005\); both its unshifted sides have the same regular share/degree proof. All exact modulus, integer-color counts and parity statements are unchanged. \(\square\)
\subsection{Shorter Exit and Scalar Estimates}\label{src:Short-exit-estimates}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-exit-estimates.md}\par\smallskip\noindent\emph{Shorter exit and scalar estimates}\par\smallskip
Use \hyperref[src:Mass-exits]{Mass-exits} (ME) §§1--2, with the extra low test of \hyperref[src:Side-exits]{Side-exits} (SE) when needed. This note concerns the \textbf{structural, stopped and propagation} estimates only. Independently supply the public tag comparisons, common denominator, adaptive and geometric bounds of the chosen projection, the substantive S and P charges and the matching. In particular the old overlap-degree construction of ME §3 is not claimed at this order. We use \FitDisplay{\begin{gathered}
 U\ge10^{390},\quad N\ge U^{155},\quad X,h\le U^{1/5},\quad Y\le U,\quad
 K=\lceil100U^{10}\rceil,\quad
 \eta=b=U^{-5},\quad \zeta=10^4\eta,\quad e=\eta/1000,\\
 \xi=U^{-60},\qquad T=\xi N/\log N,\qquad
 \omega=U^{-20},\qquad \tau=U^{-35}.
 \end{gathered}} Here \(\omega\) is the common scalar tolerance and \(\tau\) the tolerance in \hyperref[src:Tree-messages]{Tree-messages} (TM) (8), not a load parameter. Use \(\log N\le N^{.0001}\), true at the stated minimum and thereafter.

\subsubsection*{1. Structural and stopped inputs}

The actual old skeleton satisfies \FitDisplay{B_0=7N/(eT)\le U^{65.01}N^{.0001},\qquad
 D=\lceil4Ke^{-2}\log N/\xi\rceil\le U^{80.1}N^{.0001}.} Here \(B_0\) is an upper bound, not the skeleton's exact size. The proof in ME and SE uses \(e^2T>4K^2\), which holds since \(e^2T=10^{-6}U^{-70}N/\log N\). For the free-pin count replace the old sufficient comparison \(60KD+2<2N/D\) by \FitDisplay{B_0+2<2N/D\le e^2 T/(2K),\qquad B_0<N/(10K),\quad B_0\le eD.} Indeed \(U^{145.11}N^{.0002}\le U^{-9}N\). The only positions lost to the skeleton and parity at a hub number at most \(B_0+2\), so \(w_h\ge e^2T/K-B_0-2\ge2N/D\). All nonhub charge counts, selected meeting bounds and ordinary-role majorants are unchanged. In particular \(\xi\le1/[200(K+1)^4U^{12}]\), and with the usual kernel choices \(100e/\kappa^3\le1\) since \(h=200/\kappa\le U^{1/5}\).

Use the \textbf{actual} stopped exponent of ME §2. A basic mass is at most \(10T\); a regrouped predecessor mass up to \(10N\) is used only after scaling or in the separate exponential-moment test. The conditional basic jumps are at most \(20U^6T\), variance proxy \(10^4U^{16}TN\) and injection-permutation squared jumps total at most \(10^4U^{12}TN\), exactly as there. Thus the exponent at \(\omega N\) is at least \FitDisplay{\omega^2 N/(10^5U^{16}T)=10^{-5}U^4\log N>10^5\log N .} This is the comparison needed, not the stronger sufficient bound \(\xi\le\omega^2/(200U^{20})\). It pays all the polynomial tests and retains each first hit. The unscaled adaptive-set test still uses its own sum of compensators and its entropy bound. The fixed neighborhoods for that argument must satisfy the chosen projection's small-ball estimates. No average is taken over a relation chosen from future outcomes.

\subsubsection*{2. Keep the message tolerance separate}

The older allowance \(10^6 U^{19}\omega\) in \hyperref[src:Separate-shadow]{Separate-shadow} (SS) §4 is not used. For the accumulated error from the public, martingale, message and sparse replacements \textbf{other than separately displayed structural costs and any additional suppression deficits}, use \FitDisplay{E_* = 10^{12}\big(U^{14}\omega+U^{28}\tau\big)<U^{-5.9}.\quad\text{(1)}} Here is the accounting. Throughout, prescribed small-set omissions already included at tolerance \(\omega\) are counted at that tolerance, whereas the restrictions of (A) involving \(\zeta\) keep their earlier explicit costs.

\begin{itemize}
\tightlist
\item
  At normalization and the one- or two-position comparisons the TM §2 error in units \(N^{-j}\) is at most \(8K\tau U^{4j}\) for \(j\le3\). This uses its normalizer \(1\pm2K\tau\), not a product of \(K\) absolute tag bounds. Even restoring \(U^6\) of exterior coefficients as in the error table of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC) costs at most \(808U^{28}\tau\). The same TM estimate with continuation one gives the original all-order point ceilings. In particular none of these errors is charged at \(U^{13}\omega\).
\item
  For the other scalar replacements use the original normalized tests at tolerance \(\omega\). An injection denominator adjustment costs at most \(4U^6\omega\) by the signed and absolute majorants of AC. The (C) one-position and internal-edge, two-position comparisons in \hyperref[src:Exposure-and-errors]{Exposure-and-errors} pay at most \(U^6\) outside factors in total: transition densities at most \(X^2\), two normal slots, a primary and the tested physical tag. In the special incidence or exceptional-primary bounds a secondary tag costs at most \(U\); these are the explicit structural terms or use the actual TM error above. The masks and signed coefficients in the last layer of (I), (J) and (P3) have modulus at most one. Thus each ordinary scalar replacement costs at most \(4U^{12}\omega\) after restoring any exterior factors.
\item
  In SS (2) the nonstructural allowance is \(10^5U^{12}\omega\); its proof pays at most \(U^6\) of outside coefficients on a normalized pin error, and also covers the two-direct case. In (3a) the lower calculation uses the same scalar steps; the omitted sets are assessed separately at their actual \(\zeta\)-cost. For the supplementary two-sided test in \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} §2 the three extra multipliers (the \(b_a/m_a\) bound, extra slot, restored normal physical tag) cost at most \(X^3\le U^{.6}\). A further predictable near-predecessor loss costs at most \(3XY X^3\omega\) and a removed internal incidence costs at most \(2YX^6\omega\) in the fixed neighborhood calculation. These all fit \(10^5 U^{14}\omega\) per class. The supplementary integrated loss (R) from large-relation suppressions is not inferred from a scalar replacement; it has its own budget.
\item
  These estimates are additive. In particular a new predecessor and then its old predecessor are \textbf{not} two successive multiplications by \(U^6\): replace the first direct factor by its average on the main term, with the other factor already included in its coefficient, and keep its error aside. Then smooth the remaining old factor on the main term. The same is true of slot averaging after a primary replacement. There are fewer than \(10^6\) terms for any one final comparison: one can allow both orientations, three predecessor types (new, old, pin), three direct counts, two choices of prior old factor, two endpoints, either primary type, and one hundred scalar or omission terms per combination in SS §§2--4 and the two-sided calculation. This gives (1), including both signs. Simultaneous lists are handled by the preceding probability estimates; their number does not multiply the error.
\end{itemize}

The cap proof of SS remains valid: \(10^5U^{12}\omega\ll\eta\); normalized-denominator allowance \(\omega\) is below \(\zeta\). When using the SE structural replacements \(X,Y\) in the main terms, keep (1) separately, and retain the actual raw-site and matching costs. For example at \(u=6t+100,\ U=10^u,\ t\ge96\), it is less than \(10^{-35t-580}\), hence smaller than the S accuracy, the marked P3 budget, and all entry and vacancy tolerances, with spare room. Use \(\nu=U^{-11}\) in \hyperref[src:Sequential-backup]{Sequential-backup}. Its support error \(\nu\), new-position and physical backup costs \(2U^{-6}+\nu\), and post-matching \(10b\) comparisons still have their indicated separate bounds. \(\square\)
\subsection{Shorter Decimal Inputs for Host-ball Geometry}\label{src:Short-height}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-height.md}\par\smallskip\noindent\emph{Shorter decimal inputs for host-ball geometry}\par\smallskip
In \hyperref[src:Host-balls]{Host-balls} and \hyperref[src:Restored-factors]{Restored-factors} retain \(x=40,\ N\ge U^{105},\ \omega=U^{-16},\ \tau=U^{-22}\) and their other hypotheses, except allow \FitDisplay{U\ge10^{300},\qquad h,X\le U^{.225},\qquad
 p_-\delta_->U^{-1.2},\quad 1/c<U^{23}.} The last two are for their P mask and geometry checks. This supplies no new stock or path, structural or matching estimate requiring these parameters elsewhere. In particular \(h\ge100\log U\) and \(1/a_A\le U^{20}\) are retained. The original \(X,h\le U^{.2}\) may still be used for the matching.

Use \(\log N\le N^{.00016}\): at \(10^{31500}\) the left side is below \(72600\) and the right side above \(109000\); the ratio decreases thereafter. In both notes replace \FitDisplay{\begin{gathered}
 B_0\le U^{45.013}N^{.00016},\qquad D\le U^{60.1}N^{.00016},\\
 V_0=U^{45.25}N^{.0004},\qquad V=U^{45.95}N^{.0004}.
 \end{gathered}} Indeed \(7000<U^{.013}\), and \(D(q_0+2)\le4U^{100.1}N^{.00032}<N\). Use \(U^{.225}\) in place of \(U^{.20}\) in both sorting caps and the nonhub stop. The cumulative earlier weights are still below \(V_0/10\), since \(45.013+.225<45.25\) and \(.00032<.0004\). At most \(2U^{.225} B_0\cdot100/\kappa^3<V/100\) exceptional guests occur, using \(.225+.675+.013=.913\). The prefix and per-step exclusion proofs still apply: \(3V+q_0V_0<U^{-19.6}N\), and the \(20qU^{.225}B_0/N\) pilot comparator is below \(d_*/10\).

Keep both overlap thresholds and \(A,W,R_h\). The realized overlap degree is at most \(U^{.96}N^{.00019}\) since \(h^4\le U^{.9},\ 16\cdot10^6(\log U)^3<U^{.06}\) and \((\log N)^{1.15}\le N^{.000184}\). Thus \(.96+26.3<27.3,\ .00019+.0002<.0004\) suffice even after the factor 30 in the \(Q_0\) bound, and \(Q_1\) also fits. The main message range is now \(X^5U\le U^{2.125}\), so its sparse change costs at most \(100U^{2.125}[W+(K+20)V]/N<U^{-23.5}\); the \(U^4\) concentration range is unchanged. The remaining nonpin bound \(U^8\) and sharp pin range \(U^{1.1}D\) still hold, since \(X^3\le U,\ 100X^2<U\), and a predecessor direct factor costs at most \(U\). The old read exponents \(N^{.999}/(U^{54}V)\) and \(N^{.998}/(U^{39}D)\) are still above \(N^{.04}\). The tight late loss remains below \(U^{-16.4}\) by \FitDisplay{27.3+60.1+.00056\cdot105+1.1+5/300<88.6 .} The (DS) change in Host-balls §3 still costs less than \(U^{-16.8}\) since \(3(.225)+2-19.5+4/300<-16.81\); use \(U^{-16.5}\) in place of \(U^{-16.7}\) on the fixed-ball bound, since \(45.95+40.1+2.225+.0008\cdot105+5/300<88.5\). Neither change affects the scalar tolerance. For the P comparisons, \(V^2/N\le U^{-13.016}\), \(N^{.4996}\ge U^{52.458}\) and \(\delta_-,p_-\delta_->U^{-1.2}\) imply all parity, mask, Hall and proposal inequalities there; \(400U^{23}V\log N<N\).

If using the larger \(X\) also in the scalar ledger, take \FitDisplay{10^{12}(U^{9.2}\omega+U^{7.2}\rho+U^{15}\tau)<U^{-5.9},
                \qquad \rho=U^{-14}.} Indeed \(2X^5U^2\le2U^{3.125}\), the internal pin-test bounds are still at most \(10U^4\), and \(8KU^3X^7\le808U^{14.575}\). The stopped variance exponent and the normalization by \(U^6\) are unchanged. This concerns only the scalar and geometric parts of the construction. \(\square\)
\subsection{Short Local Pin Rounding and a Smaller Bulk Envelope}\label{src:Short-locality}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-locality.md}\par\smallskip\noindent\emph{Short local pin rounding and a smaller bulk envelope}\par\smallskip
Use \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}, abbreviated AC, except as specified here. This works for \textbf{both} branches of \hyperref[src:Bulk-integration]{Bulk-integration} with its same input \(a,U\), requiring additionally \(U\ge10^{1000}\), as in the numerical applications. The conditional claim below concerns the choice of a pin \emph{entry} prior to the uniform injection of the actual pins. There is no assumption of independence of the final vacancies.

\subsubsection*{1. Stopping instead of excluding charge-saturated hosts}

Replace the numerical choices in AC by \FitDisplay{b=\frac{a}{U^{20}},\qquad
 \zeta=b,\qquad \eta=\frac{b}{100U^5},\qquad
 \omega=\eta/U^{10}.} Use the same \(K,J,\nu,\xi,T,D,M\) formulas as AC with these inputs. The charge rule in (A) now \textbf{stops} the process on the first host reaching \(\zeta N\), rather than first forbidding that host and continuing. Count already placed skeleton and free-pin charges before the new anchors. For each fixed test retain the increment on the first hit and replace only subsequent martingale differences by zero. For a test which exposes an entire injection, expose the injection normally and check the cap against all free-pin charges before starting the new placements.

Before any new choice, all prior per-host charges are less than \(\zeta N\). An overshoot by one new anchor is less than another \(\zeta N\), since its charge is at most \(T+1\), and (Q) below with AC's \(\xi\) suffices. Thus the denominator estimate in AC uses just \FitDisplay{(\eta+4\zeta)N+R^2} omissions. There is no \(10\eta/\zeta\) loss. Indeed at most two earlier direct neighbours have incident spent pairs, each bounded by the charges there; the distance and linked-pair multiplicity rules are unchanged. The denominator error is below \(U^5b\), giving the same \(2U^4/N\) probability bound. The original stopped Bernstein--Freedman calculation applies to the first hit: each class of link/occurrence charges has compensator at most \(100 U^4\eta N\) plus the averaging errors, by at most \(5\eta N\) total in each of at most \(2N\) guests and that point-probability bound, or the normalized pin average (B). At tolerance \(\omega N\), each class is below \(U^5\eta N=bN/100\), and there are just skeleton, pin, and new-anchor classes. The same upper estimates hold separately for the two exceptional \(K\)-weighted degree classes. The bounds on the preceding skeleton and pin phases concern their completed placements, and all charges are nonnegative. Thus a first hit is excluded on simultaneous success. This does not condition the distribution of the next location on future success.

In the small-set test of AC, sets now have size at most \(10bN\). Their number is at most \(\exp(10bN\log(\mathrm e/(10b)))\le\exp(UbN)\) since \(U\ge200/a\) gives \(b\ge 200U^{-21}\). The compensator before dividing by \(10N\) is at most \(500U^4bN^2\), still sufficient for failure at most \(\exp(-U^5bN/20)\) at threshold \(U^5bN^2\) by the same chord bound. This beats the new entropy. Consequently AC's grouped charge allowance \(U^6 bN^2\) for adaptive sets, including both levels of predecessors, is unchanged in form. The per-class fixed-host and single-row martingale estimates use exactly \(\omega,\xi\) as redefined, without a further relation between \(\zeta\) and \(\eta\). In the error ledger \(\eta,\zeta\le b\), \(U^{19}\omega=bU^4/100\), and \(U^{18}b=a/U^2\); these still give the required \(a/100\) final error. The same separator construction bounds the exceptional mass by \(7\eta N\), and all unexposed loss terms in that ledger have the same indicated bounds.

\subsubsection*{2. Exact conditional intensities at short radius}

Set \FitDisplay{\rho=1/U,\qquad L=\lceil 150\log_2 U\rceil,\qquad q=2^L .} Use AC's definitions of \(\ell,H,R\) with these choices. The only role of this new \(\rho\) is as an intermediate allowance for the local merge. It is \textbf{not} an error passed into the averaging calculation.

Condition on all protection bits after the skeleton. In the bipartite conflict graph (a slot on one side and a physical pair on the other), let \(w_e\) be each conditional protected, inflated pin intensity: \FitDisplay{w_e=(1+\eta)A_e
       \frac{(1-P_s)(1-P_t)}{(1-\rho_s)(1-\rho_t)}
       \quad(e=st),} where \(\rho_s,\rho_t\) are the unchanged protection probabilities. This notation does not use \(w_h\) for the size of a single entry. Entries of weight zero are \textbf{always absent}. At either vertex the sum of \(w_e\) is at most \((1+\eta)(1-\kappa/5)/(1-\kappa/50)^2\le1-\kappa/10\), by the common interface; \(\eta\le\kappa/100\). In particular, since \(\kappa\ge a\ge200/U\), the probabilities \(p_e=w_e/(1-\rho)\) have sums at most \(1-10\rho\).

For each entry use \(q\) independent Bernoulli copies of parameter \(p_e\), independently across entries. Delete \textbf{all} copies at any endpoint whose preliminary degree exceeds \(q\). Denote the surviving multiplicity divided by \(q\) by \(R_e\), and put \(\bar R_e=\mathbb E(R_e\mid\text{protections})\). This is a function only of the protection bits at the two endpoints and their incident entries' endpoints. For any specified successful copy the other trials at an endpoint are independent with total mean at most \((1-10\rho)q\). The exponential moment at \(\rho\), using \(e^\rho-1\le\rho+\rho^2\), bounds the probability of at least \(q\) other copies by \(e^{-9\rho^2q}\). Thus \FitDisplay{(1-\rho/4)p_e\le \bar R_e\le p_e.} The factor \(\rho/4\) covers both endpoints since \(q\ge U^{150}\).

Conditional also on the preliminary trials, properly edge-colour the retained bipartite multigraph with \(q\) colours, using any deterministic tie breaking. Run AC's \(L\) local merges of the resulting matchings, with the same deletion probability \(\rho/(8L)\) and length limit \(\ell\). The per-level loss relative to a fair half is at most \(\rho/(4L)\). Summing probabilities for the mutually exclusive retained copies of an entry, its final conditional selection probability \(P_e^*\) lies in \FitDisplay{[(1-\rho/4)R_e,\ R_e] .} Define the target \(T_e= w_eR_e/\bar R_e\) when \(\bar R_e>0\), zero otherwise. Since \((1-\rho)/(1-\rho/4)\le1-\rho/4\), \(0\le T_e\le P_e^*\). If \(P_e^*>0\), keep a selected entry with probability \(T_e/P_e^*\), independently using a fresh coin for each entry; zero-probability entries need no coin. These probabilities exist by the finite merge experiment; no efficient enumeration is claimed. The outcome is still a matching. Its conditional marginal given the preliminary trials is exactly \(T_e\), and averaging those trials gives \textbf{exactly} \(w_e\).

\subsubsection*{Why global edge colouring does not create an averaging assumption}

In the first exposure, conditional on protections and preliminary trials, the colouring and ratios \(T_e/P_e^*\) may be global but are deterministic. Merge decisions use the same radius \(4L(\ell+2)<H/10\) as AC; the extra independent coins and the following colour coins use only the tested address and its incident choices. Hence the same separation under the unordered address metric makes the tested tags independent at this conditional stage. Their conditional mean functions use only \(T_e\) for the entry and \(1-\sum_{e\ni v}T_e\) for a vacancy, with the usual normalization and conditional colour probabilities. In particular they \textbf{do not contain} \(P_e^*\) or the global colouring.

In the second exposure, fix only protections. These replacement functions use preliminary trials within a bounded radius: \(R_e\) uses the trials at both endpoints, hence at most two incidence steps from a tested vacancy. For separated tags their trial sets are disjoint. Each function is affine in the required entry indicators' expectations \(T_e\) at its address. Their expectations therefore substitute \(w_e\) for \(T_e\) exactly. Only in the third exposure do we average over protections. Here the functions are the original local protected intensities and vacancy formulas of \hyperref[src:Exposure-and-errors]{Exposure-and-errors} §2, with disjoint bit sets at separated addresses. Extra raw protection factors are held fixed during the first two exposures. They need to be disjoint only from the \textbf{final} intensity bit sets, not from the preliminary overload tests. This is essential for the double-slot and (P3) probes.

For a sum with \(d'\) variable labels, use AC's identical address, coefficient and omission estimates. At each of the three exposures the term dependence graph has a colouring with at most \(R^4N^{d'-1}\) colours by the same radius argument. The first two exposures can have a large normalized pin factor, but every nonconstant term uses at most one: pin counts and a pin-predecessor or fixed-location average are linear in one tested entry, and the atom laws use only slot and physical colour tags. Its bound is \(UD\) since \(A_e\ge1/(UD)\), and the other tags have the original supremum. The same is true of their conditional expectations. Thus the term range is at most \(R^2 U^{4K+30}/N^{d'}\) as in AC. Apply the same Hölder--Hoeffding bound at \(\omega/10\) in each exposure; the additional factor of three in the failure sum is covered by (Q). With the geometric omissions the error is less than \(\omega\); there is \textbf{no} rounding bias to add. This proves the same \(W_h\) estimates and absolute-majorant replacements even for very small \(w_e\). Keep all selected resources unavailable until final subtraction, exactly as in AC.

Neither the rank nor the probability bound for any fixed placement in the ordinary atom matching has changed. In particular the (P3) row/column errors are at most \(2a/U^2\), as needed by \hyperref[src:Tuned-AB]{Tuned-AB}, and the upper pressure error for the physical remainder remains at most \(a/100\), and the prescribed-label cost summed over PN proposals is still \(U^4J_{\rm PN}\lambda_{\rm PN}F_{\rm PN}/N\). This is not a statement about independence after the final matching.

\subsubsection*{3. Uniform size inversion}

For the common atom stage and its proposal prefactor \(\Pi\) in \hyperref[src:Path-AB]{Path-AB} it suffices that \FitDisplay{N\ge\left\lceil\exp(U^{134})\right\rceil .\quad\text{(SL)}} This replaces \(\exp(U^{1500})\) \textbf{only} in the bulk estimate. Other path-stage thresholds and the entries of \(B_*\) other than \(\Pi\) must still be imposed.

Here are bounds to verify (SL). Since \(U\ge10^{1000}\), \(b\ge 200 U^{-21}\) and \(\eta\ge 2 U^{-26}\) give \FitDisplay{K\le30 U^{52},\quad J\le 2\cdot10^6 U^{130},\quad
 \omega\ge 2 U^{-36},\quad \nu\ge U^{-275}.} In the notation of \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble}, \(B,C\le U^{53}\), \(\alpha\ge U^{-275}\). Then \FitDisplay{\begin{aligned}
 \log L_0,\log L_{\rm PN},\log M_{\rm PN}&\le U^{54},&
 A_{\rm PN},\log(1/\lambda_{\rm PN})&\le U^{55},\\
 \log J_{\rm PN},\log(1/r_{\rm PN}),a_\star,\log(1/\nu_{\rm PN})&\le U^{56},&
 \log H_0,\log N_{\rm PN}&\le U^{58},\\
 \log F_{\rm PN}&\le U^{109},&
 \log(1/\kappa_{\rm PN}),\log(1/\xi),\log\Pi&\le U^{111}.
\end{aligned}} For example \(\log M_{\rm PN}=\log(100B^3)+(B+1)\log(3C+3)\), \(J_{\rm PN}\le2A_{\rm PN}/\lambda_{\rm PN}\), and \(\log F_{\rm PN}\le 2B(A_{\rm PN}+1)\). The last denominator of the reciprocal \(\kappa_{\rm PN}\) costs at most \(3\log F_{\rm PN}+U^{58}\) including the outer factor. These bounds also show \(\Pi^{20}\le N\).

Put \(u=\log N\). Then \(\log(UM)\le U^{132}+\log u\), since \(D=\lceil4\cdot2^J u/\xi\rceil\). Here \(M\) is AC's occurrence cap. The new locality quantities satisfy \(L\le U^{.01}\), \(\log(16LU)\le U^{.01}\), \(\ell\le U^{1.03}\), \(H\le U^{1.05}\). These follow directly from the logarithmic definitions; for instance \(220\log U<U^{.01}\) at \(10^{1000}\) and the ratio on the left to the right decreases thereafter. Thus \FitDisplay{\log R\le U^{1.06}(U^{132}+\log u).} To verify (Q), it suffices that \(u\ge U^{1.2}(U^{132}+\log u)\), absorbing \(\log u+\log 200+40K\log U+2\log(1/\omega)\) and \(20\log R\). This holds at \(u=U^{134}\) and persists since \(u/(U^{132}+\log u)\) increases. This also covers \(N_{\rm PN}\). The construction is uniform in every rounded fraction for which the input margins in Bulk-integration hold. \(\square\)
\subsection{Short-message Geometry at Order}\label{src:Short-message}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-message.md}\par\smallskip\noindent\emph{Short-message geometry at order \(U^{130}\)}\par\smallskip
This is a size refinement of \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE), for the \textbf{public comparisons and geometry only}. It is not a matching, scalar-error, or terminal statement. Keep \(U\ge10^{390}\), \(X,h\le U^{.2}\), \(h\ge100\log U\), \(K,\eta,e\) as in WE, and the same branch hypotheses, including \(p_-\delta_->U^{-1}\) in P. Pin inflation in P may equally be \(1+U^{-7}\) in all formulas, since the exposure errors below are smaller than \(U^{-20}\) and the protection ceilings are unchanged.

Take \FitDisplay{N\ge U^{130},\quad  x=46,\quad T=U^{-46}N/\log N,\qquad
 \omega=U^{-20},\quad\tau_{\rm msg}=U^{-30}.} Use TM §2's approximate prescribed-label formula only at orders \(j\le2\) in the main law. For higher upper bounds retain TM §3 verbatim, using the one-step test with no prescribed children. Only the one-position-at-a-time backup in \hyperref[src:Sequential-backup]{Sequential-backup} §1 is needed: no approximate prescribed-position formula for the backup is assumed. In particular every use of \(\tau_{\rm msg}\) after restoration of fixed tags, and the separate structural, stopped, and pair-size conditions on \(T\), must be checked at the calling step.

\subsubsection*{1. Parameters}

In WE use \FitDisplay{B_0\le U^{51.01}N^{.0001},\qquad D\le U^{66.1}N^{.0001},\qquad
 V=U^{51.85}N^{.0003},\quad A=U^{35.4}N^{.0003},\quad W=U^{31}D N^{.001}.} The same logarithmic estimate holds (\(\log N\le N^{.0001}\) already at \(N=10^{50700}\)). Thus \(B_0+2<2N/D,\ B_0\le eD,\ e^2T>4K^2,\ B_0<N/(10K)\), so both versions of the ME paired construction have the structural margins used in WE. Use the same occupation and off-hull caps, including the public \(F\times F\) rule. The counts of exceptional guests and of public occupations stay below \(V/100\) per relevant name. Take \FitDisplay{(P^2)_{ab}\ge U^{-46},\qquad
 \varepsilon_0=U^{-34.4}N^{-.00015},\qquad
 \varepsilon_1=U^{-29.3}D^{-1}N^{-.00015}} for initial extra proximity and the two overlap thresholds. The added \(Q_0,Q_1\) degrees are bounded by \(A/10,W/10\), respectively, by \(3U^{.9}N^{.000125}/\varepsilon_j\).

\subsubsection*{2. The smaller message list}

For main TM (8) at a variable position there is one transition or marginal, one slot, possibly an incoming physical tag, at most two tags to prescribed children, and at most one secondary tag. The child ideal factors and unexposed messages are at most one. Thus the absolute group bound before division by \(N\) is at most \FitDisplay{X^5 U\le U^2.} Here the secondary tag alone may cost \(U\); there is no direct tag in the atom. The same bound covers the continuation-one calculation for all higher upper estimates. In the sequential backup there are at most two physical tags and one slot with transition, hence bound \(U^4\). \textbf{None} of these backup tags is suppressed by \(Q_1\setminus Q_0\). This last fact avoids multiplying \(W\) by \(U^4\). For direct-tag smoothing means use \(2U\). For the remaining nonpin groups use \(U^{12}\), since there are at most five tags (at most four in the public predecessor calculation and up to three in a terminal star), with the same \(100U^6\) coefficient estimate as WE. Raw multipliers have modulus at most one. All pin estimates, with or without another factor, keep WE's actual ranges.

The raw-product discrepancy of any nonpin list is at most \(10^5U^{12-46}\); the realization drift at the message and direct tests is at most \(800(L+1)U^4\varepsilon_0<U^{-30.35}\), and at all remaining nonpin tests at most \(800(L+1)U^{12}\varepsilon_0<U^{-22.3}\). Use per-exposure tolerance \(U^{-30.4}N^{-.00015}\) for messages and direct means and \(U^{-21}N^{-.00015}\) otherwise. As in WE §2, the read-Hoeffding exponent at raw nonpin and pin means, and for nonpins at subsequent steps, is at least \(N^{.999}/(U^{70}V)>N^{.04}\), since \(2\cdot30.4+8=68.8\) is the largest squared-range exponent. The stopped pin read-Bernstein exponent is at least \(N^{.998}/(U^{60}D)>N^{.02}\). Thus the accumulated pre-omission errors are below \(U^{-30.3}\) and \(U^{-20.8}\) respectively. The latter includes normalized pin lists with the same drift as WE; terminal pins use their bounded group estimate with the shorter \(Q_0\) threshold.

The tag omission cost in a main message is at most \FitDisplay{100[W+(K+20)V]U^2/N<U^{-30.7}.} In a backup message use \(100(K+20)VU^4/N<U^{-60}\); the direct means need only \(100VU/N\). Hence all (8) tests actually used have the specified precision. The other nonpin changes cost at most \(10^5U^{12}(V+W)/N<U^{-20.7}\).

\subsubsection*{3. Weighted pin loss and terminal counts}

The proof of WE §3 now applies at these values without changing its spikes or jumps. Indeed \(q\le 2U^{.6}N^{.0001}\), \(20qU^{.20}B_0/N<d_*/10\) and \(d_*N/D>N^{.2}\), with \(d_*=U^{-32}N^{-.001}\). The only tight loss comes from the newly realized \(Q_0\)-exclusions: \FitDisplay{10^5 U^{8.01}(U^{-30}+AD/N)<U^{-20.3},} using \(35.4+66.1+.0004\cdot130=101.552\). Public omissions in pin averages are charged at the ideal scale of WE, costing at most \(10^5U^{12}(30U^{.2}V)/N<U^{-60}\). This establishes the old \(\omega\) tolerance before normalizing. The raw displacement, (DS) and SS prespecified-set margins of WE all improve, as \(V^2/N<U^{-26.2}\). In particular \(400XU^2[100(V+1)^2+8N/T]/N<U^{-23}\). The larger-relation losses of TP §5 are unchanged in form, with \FitDisplay{10^5U^{12}(V^2+W)/N<U^{-14},\qquad
                100U^6W/N<\omega/100 .} Use the same two-sided RN handoff, and \(P_0,P_1\le4V,\ E_{\rm erase}\le V,\ H=800V^2,\ R_{\rm mask}\le4V\) as in WE §5. The four displayed terminal comparisons there still hold at \(N=U^{130}\), and every left-to-right ratio decreases thereafter. This gives the claimed exposure and geometric estimates, conditional on the separate nongeometric inputs stated above. \(\square\)
\subsection{Short Projection Scales}\label{src:Short-projection}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-projection.md}\par\smallskip\noindent\emph{Short projection scales}\par\smallskip
Use \hyperref[src:Weighted-projection]{Weighted-projection} (WP) at the sharper \textbf{exposure-only} scales \FitDisplay{U\ge10^{1100},\quad 83\le x\le100,\quad \xi=U^{-x},\quad
                 \omega=U^{-26},\quad N\ge U^{2x+134}.\quad\text{(PS)}} Thus \(x=83\) gives \(N\ge U^{300}\). Keep all its other hypotheses and impose \(p_-\delta_-\ge U^{-30}\) in P. This last bound follows for \hyperref[src:Stock-family]{Stock-family} with \hyperref[src:Separate-charges]{Separate-charges} since \(p_-\delta_->10^{-(5t+27)}\) and \(U\ge10^{10t+50}\). Keep all terminal, matching and pressure conditions separate.

Use \FitDisplay{\varepsilon_*=U^{-35.5}/D,\qquad W=U^{37}D N^{.0001},\qquad
 U^{x+30}\le D\le U^{x+30.1}N^{.0001}.} For the latter bound use \(e^{-1}=1000KU^5\le101000U^{15}\) for the paired-exit threshold \(e\) and \(\log N\le N^{.0001}\). The sharp arithmetic replacing (WP1) is \FitDisplay{\frac{U^{73.4} D^2 N^{.0001}}N<N^{-.0008},\qquad
 \frac{U^{177}D}N<N^{-.02}.\quad\text{(PS1)}} Indeed the first numerator exponent is at most \(2x+133.6\) with an additional .0003 power of \(N\), and the second uses \(x+207.1\) with .0001. The \(\omega\)-based \(\xi\) and jump conditions at the beginning of WP still hold: \(200K\le U^{11}\), \(83-52-16-10.01-.005>4\). In WP §1 replace the aggregate skeleton-degree threshold \(U^{39}D\) at hubs by \(U^{31}D\); in §4 replace \(U^{40}D\log N\) at nonhubs by \(U^{32}D\log N\). The new \(4U^{-31}N\) sorting cost plus all remaining exclusions stays below \(\omega N\), with threshold still inactive in the maximizing prefix. The nonhub stop probability bound remains valid with \(32\) in place of \(40\); the changed-vertex compensator and \(H=100DW\) still apply.

\subsubsection*{1. Actual test ranges}

Keep WP §2's raw projection and pilot comparison. Now \(3U/\varepsilon_*+D+U^{120}<W/10\). At the raw and preliminary stages a single coordinate enters at most \(12D\) variable groups by BR §1 (two groups per address, at most \(4D+2\) addresses). In later rounds use \(3U\) by RL §3. The same polynomial list and layer unions apply.

\begin{itemize}
\tightlist
\item
  In groups without pins only six factors at most are nonraw, by \hyperref[src:Public-tests]{Public-tests} §3. The absolute bound per group in every exposure is \(U^{26}/N\), not \(U^{40}/N\), by the same coefficient sum. Apply conditional read-Hoeffding at \(s=U^{-61.5}\). Its exponent is at least \(N/(100U^{175}D)>N^{.02}\) by (PS1). The grouped overlap drift is at most \(800(L+1)U^{26}\varepsilon_*<U^{-90}\). The raw discrepancy and pilot comparison of WP are unchanged, so total pre-omission error is below \(U^{-61}\).
\item
  For pin groups the earlier absolute coefficient sum is at most \(20U^6/N\): the \(10N\) basic mass, density at most two, and \(U^6\) modifiers of WP §3. With the normalized pin and at most one further nonraw tag, each group's absolute range bound is \(U^{8.01}D/N\), and its preliminary and raw mean absolute bound is \(3U^{8.01}/N\). Apply conditional read-Bernstein as in CP §2 at \(s=U^{-26.5}\). At raw and preliminary stages use variance sum \(9U^{16.02}D/N\) with \(k=12D\); at later stages use squared-range sum \(12U^{16.02}D^2/N\) with \(k=3U\). Both exponents exceed \(N/(U^{70.1}D^2)>N^{.008}\) by (PS1). The projected overlap drift is at most \(800(L+1)U^{8.01}\varepsilon_*<U^{-27.3}\) since \(L\le U^{.1}\). The earlier unaltered raw and pilot errors still fit. Thus, allowing \(L+3\) exposures, the accumulated error before omissions is below \(U^{-26.3}\).
\end{itemize}

These errors are in the deterministic-denominator comparisons, before the normalizer substitutions of AC.

\subsubsection*{2. Sparse ledger}

The \(Z\times Z\) omissions retain the \textbf{public}, ideal cost in WP §4. In (8) of \hyperref[src:Tree-messages]{Tree-messages} the ideal cost is bounded by \(6UD^2/N\): the probability kernel is at most \(U/N\), the message at most one. Every additional geometric exclusion, including arbitrary given labels and later suppressed tags, costs at most \(100(K+20)WU^7/N\) on the actual scale by the same six-tag count. Their sum plus \(U^{-61}\) is below \(U^{-60}\) as needed for (8). In the other nonpin comparisons even \(100(K+20)(D^2+4W)U^{26}/N<U^{-35}\) suffices because only \(\omega\) is needed. The deterministic exceptional-law correction \(100U^4D^2/N\) is below \(U^{-68}\).

For pin lists use \(10^4 U^{8.01}(D^2+DW)/N<U^{-28}\) in the winning-entry bound of WP; the one-hub relative count loss \(4DW/N\) is below \(U^{-36}\). Thus all the required pin averages including normalizers have the earlier \(\omega\) tolerance before the AC substitutions. The DS §4 cost is \FitDisplay{U^{10}(8W+8(102D)W+H)/N<U^{-26.4}} by (PS1). For its conditional averaging over proposals use tolerance \(U^{-40}\) in place of \(U^{-60}\), with Hoeffding exponent at least \(N/(10U^{100})\), and its one-label direct means have error below \(U^{-50}\) by the direct-tag ideal bound. The resulting error is below \(\omega\). The SS small-neighborhood counts \(100(102D+1)(W+1)\) and \(100(D+1)(W+1)+8N/T\), divided by \(N\), are below \(U^{-36}\); their fixed-set compensator factor \(400XU^2\) still gives less than \(\omega/10\). The adaptive-neighborhood and shock estimates are unchanged. At a fixed structural link bound use \(\omega\), not the smaller tolerance reserved for the atom message.

Finally in S \((4W+D^2)/N<\epsilon/100\); in P \(2H+400DW<\delta_-p_-N/1000\) and \(p_-\delta_-N/(10^5D)>N^{.5}\) since \(p_-\delta_-\ge U^{-30}\). Also \(4W+8W/\delta_-<N^{.7},\ 4W<a_A N/100\) and \(4M_0<cN/\log N\), using \(M_0=100D\). For the parent Hall comparison use \(m_0=d_A\delta/2\ge p_-\delta_-/2\), so \FitDisplay{\frac{4M_0+2}{\delta_- N m_0^2}
         \le 2000U^{80}D/N<(p_-\delta_-/100)^2.} These fit all other instances of a sparse bound in WP. No other scale is changed. \(\square\)
\subsection{Shorter Exposure and Predictable Repair: Two Endgame Rows}\label{src:Short-repair-spokes}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-repair-spokes.md}\par\smallskip\noindent\emph{Shorter exposure and predictable repair: two endgame rows}\par\smallskip
Use \hyperref[src:Reduced-spokes]{Reduced-spokes} (RS), \hyperref[src:Old-primary]{Old-primary} (OP), \hyperref[src:Late-secondary]{Late-secondary} (LS), the actual S and P slots and subcolors of RS, and the marked, signed, triple, occupancy and raw tests specified there. Use the two alternatives \FitDisplay{(t,u)=(47,275)\quad\text{or}\quad(49,284),\qquad
 \theta=10^{-t},\quad U=10^u,\quad X=10^{t+5},\quad N\ge U^{56},} \FitDisplay{\eta=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
 K=\lceil100U^5\rceil,\qquad T=U^{-20}N/\log N .} This verifies the \textbf{transfer}, not the stock, geometry, stopped multiplier or independent terminal theorems. Require the corresponding actual public, structural and stopped estimates of LS and OP with the changes below. Retain per-name sparse fractions \(\le10U^{-15}\), the integrated loss (R) \(\le4U^{-8}\), and the total restored scalar error \(\le U^{-5.9}\). The pin and one-address estimates retain their own tolerances; in particular pin error \(\le U^{-8}\) suffices for either inflation \textbf{as such}, not for multiplying by the number of exceptional centers.

\subsubsection*{1. Old and late comparisons at the smaller order}

For OP take \(V_0(V_0+R_h)/N\le U^3\), retaining its other sparse inputs. Allow error \(U^{-8.65}\) for its basic centered tests, single preliminary means and per-step old excluded fraction. In particular the latter is paid before multiplying exterior factors, not interpreted as a bound for an already restored structural predecessor product. The old occupancy estimates, opposite boundary rule, normalizers and two-hit comparison are applied as in OP, with the following explicit changes.

\begin{itemize}
\tightlist
\item
  The basic old-hit and single-guest exponent at tolerance \(U^{-8.65}N\) is still at least \(10^{-5}U^{20-17.3}\log N\). Keep the original unweighted stopped-link and exceptional counts, with this accuracy in their centered estimates. If the crossing of \(100N\) basic hits is included in a subsequent upper majorant one may use \(100N+3T\) there.
\item
  At an exceptional guest the old forbidden images have mass \(\le3T|F|<U^{-18}N\). The normalized reverse old-edge and boundary loss is \(\le3(T/N)U^3\le3U^{-17}\). These estimates are paid at the actual anchor with basic weight, not by the whole guest.
\item
  In LS the rank reduction still uses the actual unpromoted special positions, and not a small bound on their weight. Its \(U^{-7}\) centered trial has exponent \(>N^{.5}\), since \(.5\cdot56>14+2+2.4+5+6/275\). The conditional backup-color test of \hyperref[src:Backup-mass]{Backup-mass} is an additional one-direct test, \textbf{not} an extra factor on the main-law trial. The grouped predecessor and late losses keep the separate small-set and prespecified ball estimates, at \(\omega_G=U^{-11.5}\) on the normalized scale of these estimates.
\item
  Therefore for the new OP and LS scalar terms a valid envelope is \FitDisplay{10^8 X^6(U^{-8.65}+U^{-15}+U^{-18})
   +10^7 U X^3(U^{-8.65}+10U^{-15})+10^3U^{-7}<U^{-6.5}.} This uses \(X\le U^{.2}\); it is to be \textbf{included} in the stated overall \(U^{-5.9}\) scalar allowance. Retain independent verification of normalizations and the other stopped and message multipliers. In particular this is not substitution of the basic tolerance in every old scalar proxy.
\end{itemize}

\subsubsection*{2. Geometric lists, assignment and incidence}

Use the stronger cap \(\lfloor T/(UK^2)\rfloor\) on linked pairs of images. Since \(\log N\le N^{.0004}\) here, \FitDisplay{B_0/N=7/(eT)<U^{-30},\qquad K/T<U^{-30},\qquad
 8UK^2/T<U^{-24}.} Thus in all the LS and spoke tests use the last fraction for the saturated partners. It fits \(U^{-15}\), \(\zeta/Y\), and \(10\zeta/Y^2\); also \(12B_0XY^2<10^{-10}X\zeta p_-^2 N\) for \(Y=100/p_-\le U\). The MS and WS singleton input is the actual \textbf{grouped} estimate, through depth two, on mass at one fixed name in units of \(N^2\): \FitDisplay{\frac{\lceil Y/\zeta\rceil\omega_G}{\zeta}
       \le 2\cdot10^{4t+16} U^{-1.5}<10^{-207}.} It is not a basic fixed-host test in units of \(N\). For example a fixed-name chord with \(10N\) increments and compensator at most \(100U^{2.2}N\) has the required tail at \(\omega_G N^2\). At pins use the fixed-name conditional majorant for the independent injections, not an accumulated pin-normalizer error. As in RS, the all-set and intersection unions fit: \(10\log(\mathrm e/(10\zeta))<36000\), \(20XY^2\zeta<.001\), \(\log(1/\zeta)<X\), \(N/(4Y^4)>N^{.9}\). Use the actual sparse terms separately from the grouped estimate.

Use the pre-match weights of Backup-mass, the heavy-pair and matching estimates and the uniform parent-first backup of \hyperref[src:Predictable-repair]{Predictable-repair}. In particular the added public backup sums include one slot and up to three physical factors at separated names. The conditional mean in the extra-tag test is not obtained by asserting independence after matching. Here \FitDisplay{\nu=U^{-6.15},\qquad a_S^{\rm rep}=5.3,\qquad a_P^{\rm rep}=5.8.} The earlier RS deterministic bound on the \textbf{number of saturated labels} is no longer used; the procedure stops and proves a successful complete traversal by its predictable sums. Use full backup incidence \((\nu+2U^{-a^{\rm rep}})N\) including attachments, with the original proposal and signed tests. The largest pre-normalization backup point cost \(XU^2/N\) and the tests of (PB) fit the stated assumptions. This does not alter any mask exclusion, reserve edge, anchor or charge on a successful traversal.

\subsubsection*{3. Numerical pressure comparisons}

Use the formulas of RS §§1 and 3 at the displayed \(t\), with \FitDisplay{\delta_-=10^{-t-4}/2,\quad \lambda_-=10^{-2t-11}/2,\quad
 \sigma_{0,-}=10^{-2t-16}/2,\quad\sigma_{1,-}=10^{-5t-84}/2,} \FitDisplay{p_-=7\lambda_-^2,\quad Y=100/p_-,\quad
 \Gamma=10^{-10t-246},\quad a_A=10^{-16t-289},\quad b_0=10^{-14t-279}.} Thus \(X^4\le Y<10^{4t+24}\), \(X^2Y^2<U^2\), \(p_-\delta_->U^{-1}\), \(\Gamma<(p_-\delta_-/100)/10^4\). Both slot ledgers retain \(\kappa_P=\theta/10,\ \kappa_S=\theta/400\) and \(100\log U<200/\kappa\le X\). Keep \(S\ge\theta\) for P and its uniform last transitions. In each pair of values below the order is \(47,49\).

\begin{itemize}
\tightlist
\item
  Including LS, the lower structural costs \(2\cdot10^{10} X^4Y\zeta\) are below \(2\cdot10^{-941},2\cdot10^{-970}\), hence with \(X(a_A+2/N)\) and the scalar costs they fit \(b_0=10^{-937},10^{-965}\), leaving (R) separate. Upper structural costs \(2\cdot10^8 X^2Y\zeta\) are below \(2\cdot10^{-1047},2\cdot10^{-1080}\), hence with the scalar, matching and backup charges fit \(a_A/1000=10^{-1044},10^{-1076}\).
\item
  For the actual marked comparison use \FitDisplay{100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})
      <\Gamma\sigma_{1,-}^2\delta_-^2/100 .} The left sides are below \(10^{-1592},10^{-1644}\), and the right sides exceed \(10^{-1460},10^{-1504}\). A direct \(XU^{-8.65}\) term also fits the scalar budget.
\item
  For all mixed raw comparisons \(10^5 X^3\zeta\) equals \(10^{-1210},10^{-1249}\), whereas \(\Gamma\min(p_-\delta_-^3,p_-\delta_-^2,p_-^2\delta_-,p_-^2)/10^8\) exceeds \(10^{-1195},10^{-1233}\). Also \FitDisplay{10U^{-15}+2\nu+2U^{-5.8}<\Gamma p_-^4/10^8,} since the left sides are below \(10^{-1594},10^{-1646}\) and the right sides exceed \(10^{-1564},10^{-1616}\). The comparison \(120U^{-7}+16(\nu+4U^{-8})<\Gamma p_-^4/10^5\) is looser. Finally \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\), using \(b_0/p_-<10^{-727},10^{-747}\). The direct entry inequalities on \(a_A\) at the end of RS §3 follow with these same powers (in particular \(a_A<\Gamma p_-\lambda_-/10^5\)).
\item
  For S, \(\delta_S=\theta/100,\ \chi=\delta_S/1000,\ \epsilon_S=10^{-26}\delta_S^8\). Both \(600/U<\chi\) and \(X^5<(U/100)^2\). The structural allowance \(2\cdot10^{14}X^2(U/100)^3\zeta\) equals \(2\cdot10^{-434},2\cdot10^{-448}\); together with the scalar, sparse and measured charges \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) this is below \(\epsilon_S/1000=10^{-421},10^{-437}\). Protected sets and actual retained resources are compared as in RS.
\end{itemize}

These are endgame-input calculations only. In particular no P-path or aggregate-core result at a new \(t\) follows just by changing its symbol. \(\square\)
\subsection{Shorter Stopping with the Rigid Fourth Level}\label{src:Short-rigid}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-rigid.md}\par\smallskip\noindent\emph{Shorter stopping with the rigid fourth level}\par\smallskip
This adapts \hyperref[src:Rigid-four]{Rigid-four} (R4) and \hyperref[src:Two-tolerance-stops]{Two-tolerance-stops} (TS) to \FitDisplay{U\ge10^{265},\qquad N\ge U^{50},\quad X\le U^{.2},\quad
 K=\lceil100U^5\rceil,\qquad T=U^{-19}N/v,\quad v=\log N\le N^{.0004}.} Keep all genuine structural, pressure and conditioning assumptions: in particular the same separated-label law and the estimates on the number of old and meeting positions, at most \(3T\) basic mass per ordinary anchor, at most \(10N\) per basic or grouped array in one guest, and the actual point and occupancy laws. This is not a geometric, endgame or stock theorem.

\subsubsection*{1. Basic versus grouped errors}

Use \(\omega_{\rm b}=U^{-8.25}\), and keep \(\omega_{\rm g}=U^{-11.5}\) in the normalized all-guest and prespecified-name tests. Only for the two \textbf{basic} classes of TS §1 use the actual combined ceiling \(2UX^6\le U^{2.21}\) instead of its coarser \(U^{2.5}\). Indeed the listed factors are \(1,X^4,2UX^3,2UX^6\), and none is multiplied by the later direct factors again. Keep the evaluated divisor \(U^{2.5}\) and exterior \(2X^5U^2\) in TS §2. In particular this changes neither the auxiliary layers nor the precision needed at the last predecessor smoothing.

The basic variance proxy \(10^4U^{2.2}TN\) now gives exponent \FitDisplay{\omega_{\rm b}^2N/(10^5U^{2.2}T)=U^{.3}v/10^5 ,} and \(N/(10^5U^{23})>N^{.53}\) for the scaled all-guest tests. For the old nonhub terms, require the same OP comparisons as \hyperref[src:Short-repair-spokes]{Short-repair-spokes} §1 with the old excluded fraction and preliminary single means at most \(U^{-8.25}\), sparse terms \(\le10U^{-14}\), and \(V_0(V_0+R_h)/N\le U^3\). Thus \(3(T/N)V_0(V_0+R_h)/N\le3U^{-16}\); \(3T|F|<U^{-17}N\) for \(|F|\le U\). The two-hit argument through the basic-weight stop is unchanged. The old-hit terms of §1 there are at most \FitDisplay{10^8X^6(U^{-8.25}+10U^{-14}+U^{-17})+
 10^7UX^3(U^{-8.25}+10U^{-14})+10^3U^{-7}
                < U^{-6.5}.} The late-secondary Azuma test still has exponent \(>N^{.5}\) by \(50/2>14+2+2.4+5+6/265\). In the scalar restoration use \(U^{2.21}\omega_{\rm b}\) and \(U^{5.5}\omega_{\rm g}\) inside TS §3's \(4\cdot10^{12}\) allowance, keeping the same \(U^{-7}\) term. These three together cost less than \(U^{-5.9}/10\). They do not include the separate message and pin terms, the signed integrated deficit, the structural allowance or sparse losses.

\subsubsection*{2. Ordinary matching and missed tests}

Keep R4, including the sparse rigid extensions and the cap \(\lfloor T/(UK^2)\rfloor\). The saturated fraction is now at most \(8UK^2/T<U^{-19.95}\), and \(T/Y_*>N^{.59}\) at \(Y_*\le U\). With the same actual link and heavy-pair assumptions, \hyperref[src:Predictable-repair]{Predictable-repair} (PR) applies with the following rate changes: \FitDisplay{\nu=U^{-5.95},\qquad\beta=U^{-6.03},\qquad
 \lambda=U^{-11.25},\qquad s=1-(1+\beta)\lambda,\qquad
 J=\lceil6.10\log U/\lambda\rceil .} Thus \(J\lambda<U^{.02},\ s^{-B}<2,\ U^{6.10}\le s^{-J}<U^{6.13}\). In the initial ceilings of PR and R4 replace exponents \(19.35,29.35\) by \(18.35,28.35\), leaving both fourth levels, all slopes and all restricted lists unchanged. The heavy initial estimate \(20X^3T/N\) and the two-attachment estimate \(2UX^3T/(UK^2N)\) both grow by exactly \(U\) in their displayed bounds. The \(d=1,l=4,t=2\) case involving \(B(a)\le T\) does too. The corresponding ceilings increase by exactly that factor and all other ratios only improve. This includes \(K/T<U^{-24}\) for \hyperref[src:Backup-mass]{Backup-mass}.

Use entered pair caps \(\bar b=U^{-12.22}/v\), \(\bar b_{\rm L}=U^{-22.22}/v\). The relation \(8J\lambda(2\bar b+B^2\bar b_{\rm L})<\beta/32\) holds and the jumps in R4 §3 only decrease. The codegree variance calculation there still gives the same exponents with \(U^{12}v\) in place of \(U^{12.7}v\); the other two terms are unchanged or better. For unit tests \FitDisplay{(J\lambda)(256\bar b+64B^2\bar b_{\rm L})<U^{-12.16}/v,
 \qquad 2B\bar b < U^{-7.20}/v.} These give exponent above \(1000v\) at \(\beta/16\) since \(12.16-2(6.03)=.10\). Thus both polynomial and higher-order unions apply as before through the first failure. The signed and vacancy drift is below \(\nu N/10\) using \(6.03-5.95=.08,\ 11.25-5.01-5.95=.29\). The jump \(U^{10.1}\) and variance \(U^{25.3}N\) remain valid and give exponent \(>U^{-38}N>N^{.23}\) at \(\nu N/100\). The discounted term satisfies \(4s^J<\nu/100\). Include all the PR offset-subset tests; (1) there holds with this \(\nu\), and \(\Pi=U^6\) is unchanged.

\subsubsection*{3. Through the reserve traversal}

Use PR §3 with \(a=5.3\) for S and \textbf{\(a=5.7\) for P}. With the same conditioned uniform laws and one-extra-tag tests, \FitDisplay{XU^2[\nu+2(\nu+2U^{-a})]<1/4,\qquad
 2X(10^4+10^5)\nu<U^{-a}/10 .} For the second inequality the exponent margin in P is \(5.95-5.7-.2=.05\). The two chord exponents in PR §3 are at least \(10^3\nu N^2/(KU^2)\) and \(U^{-a}N/(2(K+2))\), still more than \(110\log N\). Thus the successful traversal gives the full incidence allowance \((\nu+2U^{-a})N\). All downstream uses must apply \textbf{these} rates, not the earlier numerical examples. \(\square\)
\subsection{A Shorter First Separator Scale}\label{src:Short-separators}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-separators.md}\par\smallskip\noindent\emph{A shorter first separator scale}\par\smallskip
In \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}, including its short-locality variant, keep \(K=\lceil100/\eta^2\rceil\), \(T=\xi N/\log N\), and replace \textbf{only} the first dyadic depth by \FitDisplay{J=\lceil4000K/\eta\rceil .} Use the same formulas for \(D,M,R\) with this smaller \(J\). Require \(0<\eta\le10^{-2}\) and the same numerical consequences \(40K^2 T\le\eta N/10\) and \(60KD+2<T_i/2\) as before. These follow with the same \(\xi\) and (Q): the first uses \(\xi\le 1/[200(K+1)^4U^{12}]\), \(K\ge100/\eta^2\) and \(U\ge10^5\); for the second \(T_i\ge 4N/D\) and \(N\ge R^{20}\) suffice. Here \(\xi\) denotes the atom threshold parameter. A variant with its own \(\xi,\omega\) may instead verify the two displayed consequences directly.

Use the original degrees in each guest. Dyadic averaging now gives \(|H_i|T_i\le\eta N/(1000K)\) because the degree sum is at most \(N\), so the summed threshold contributions are at most \(2N\). Form the hull of the hubs plus the at most two extra parity-parent marks in the path case. Mark its branching points as before. On \textbf{every} segment between consecutive marks include only the first neighbour of each endpoint as well as the endpoints in the old skeleton \(B_i\). Thus segments of length at most three are entirely included. Count vertices only once. A tree with \(q\) initial marks has at most \(2q\) marks after adding branching points and at most \(2q\) segments; the empty and one-mark cases require no segments. Hence \FitDisplay{|B_i|\le 20(|H_i|+2),\qquad
 |B_i|KT_i \le 20\eta N/1000+40KT\le .12\eta N .} Outside the skeleton the neighbours of a hub still head disjoint pendant branches, apart from withheld parity leaves; all hull neighbours of a hub were retained. Thus the original pin lower bound, incidence and exceptional-charge allowances in (1) of \hyperref[src:Atom-bulk]{Atom-bulk} are valid. In particular the old size upper bound \(60KD\) continues to hold.

What the old long-segment rule ensured was that no atom directly connected two old anchors. Enforce this explicitly. After the size-\(K\) upward pruning, but \textbf{before} branching closure, put one extra new mark on the first remaining interior vertex of each segment not fully included, taking either end. A segment of length four has just one such vertex. It has original degree at least two, so this mark never selects an original leaf. Such segments correspond to the components with two old attachments; every such attachment is a nonhub skeleton vertex. This guarantees a new separating anchor on each relevant path. There are at most \(|B_i|\le N/(10K)\) extra marks, by the preceding charge bound and \(T_i>1\). Together with the original at most \((n+1)/(K+1)\) size marks the total is at most \(N/K\). Branching closure therefore still leaves at most \(2N/K\) preliminary new anchors and at most \(4N/K\) links, by the original forest argument. The subsequent high-degree spine promotions and special-position bounds in Atom-random-cutoff are unchanged.

Choose the first new anchor on each surviving two-old path from the designated end as its meeting. Even if this is the only interior vertex, its two earlier neighbours are distinct old nonhub skeleton sites already required to be far apart; otherwise the old/new separation rule applies. The number of such meetings is at most \(|B_i|\), as required by the exceptional-degree estimate. The selected leaves are not marks. In P only crop paths whose central 13-edge subpaths avoid every anchor and skeleton mark, by \hyperref[src:Path-tilt]{the crop guard}. Thus no mark is removed; the allowed deletions cannot create an attachment or bypass a separator in a tree. This proves the required reduction without changing the exposure order or the atom laws. In particular, for \(\eta=U^{-5}\) this gives \(J\le5\cdot10^5U^{15}\). \(\square\)
\subsection{Spokes at the Shorter Link and Precision Scales}\label{src:Short-spokes}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-spokes.md}\par\smallskip\noindent\emph{Spokes at the shorter link and precision scales}\par\smallskip
This is a numerical extension of \hyperref[src:Weighted-spokes]{Weighted-spokes} (WS). It is conditional on the same outputs of exposure, matching, stock and repair as WS, not a new proof of any of these. Allow either \((t,u)=(55,310)\) or \((52,300)\). Use \(\omega\le U^{-13}\) for singleton capture and the actual injection martingale, but allow \(\rho_{\rm pin}\le U^{-10}\) for the separate public pin averages and winning normalizers, with the restored error assumed below. Permit the larger absolute saturated-partner list of \hyperref[src:Global-links]{Global-links} (GL). Use \(N\ge U^{87}\), \(U=10^u\), \(X=10^{t+5}\), \(\zeta=10^4U^{-5}\), \(T=U^{-31}N/\log N\) in the link estimates. Retain the restored scalar bound \(U^{-5.9}\), per-site and sparse bounds of \hyperref[src:Matched-spokes]{Matched-spokes} (MS) §1, integrated (R) bound \(4U^{-8}\), and all of WS's test requirements. In particular \(\nu\le U^{-8.65}\); the P backup uses \(\kappa_P/100\) at slots, where \(\kappa_P=10^{-t-1}\), and the S auxiliary physical offers are \(200/U\) each.

\subsubsection*{1. Common estimates}

Use \(Y=100/p_-\), where \(p_-=1.75\cdot10^{-4t-22}\). Then \(X^4\le Y<10^{4t+24}\), \(X\le U^{.2}\), \(X^2Y^2<U^2\). The public pin tolerance \(\rho_{\rm pin}\) is much less than half the inflation surplus \(U^{-7}\) or \(U^{-5}\), and \FitDisplay{\frac{\lceil Y/\zeta\rceil\omega}{\zeta}
   \le 2\cdot10^{4t+16}U^{-3}<10^{-660}.} Thus even the weighted exceptional-center estimate of WS §2, the unweighted predecessor estimate of MS §2, the pin test and upper denominator allowance still hold. Prespecified-ball errors in the marked comparison enter the restored scalar bound separately as before. In the singleton capture the pin normalizer enters only through a positive pointwise majorant: the unary (B) comparison gives at most \(100N\) on a fixed name, not a global error of \(\rho_{\rm pin}N^2\) per name. Thus the original stopped capture estimate at \(\omega N^2\) uses the actual injection martingale, with its prespecified conditional expectation already small. In particular a direct \(\omega\) loss times the slot reciprocal \(X\) is far smaller than \(U^{-5.9}\).

With \(K=\lceil100U^{10}\rceil,\ e=U^{-5}/1000,\ B_0=7N/(eT)\), \FitDisplay{B_0/N\le U^{-50},\qquad
 8K^2/T\le U^{51.1}N^{-.9998}<U^{-35},\qquad
 12 B_0XY^2<10^{-10}X\zeta p_-^2 N .} In particular the GL list divided by \(N\) is smaller than both \(\zeta/Y\) and \(10\zeta/Y^2\), as required even in the two-direct small-set bound. This replaces the old cardinality estimate \(4N/T\) in WS §2; it does not change the adaptive-set chord or require the final saturated set to be predictable. Also \(20XY^2\zeta<.001\), \(\log(1/\zeta)<X\) and \(10\log(\mathrm e/(10\zeta))<36000\), so all mask, direct, two-slot and marked tests have the same margins.

\subsubsection*{2. Additional row at \(t=52\)}

Use the stock endpoints \FitDisplay{\begin{array}{r|rrrrrr}
 &\delta_-&\lambda_-&\sigma_{0,-}&\sigma_{1,-}&\Gamma&p_-\\\hline
 &10^{-56}/2&10^{-115}/2&10^{-120}/2&10^{-344}/2&10^{-766}
   &1.75\cdot10^{-230}.
 \end{array}} Then \(p_-\delta_->U^{-1}\), \(S\ge10^{-52}\) in P, \(a=a_A=10^{-1121}\), \(b_0=10^{-1007}\). The WS §4 lower and upper errors are respectively bounded by \FitDisplay{10^{10} X^4Y\zeta<10^{-1026},\qquad
 10^8 X^2Y\zeta<10^{-1142}.} The upper cost plus scalar, matching and repair errors is below \(a/1000\), and the lower cost plus scalar errors and \(X(a+2/N)\) is below \(b_0\), with (R) kept separate as before. The conditional backup cap and proposal proof of WS §1 applies unchanged; using actual charge, not an unspecified \(10b\) term, gives \FitDisplay{100(U^{-5.9}+XU^{-15}+2\nu+2U^{-6.25})
 <10^{-1767}<\Gamma\sigma_{1,-}^2\delta_-^2/100.} For the four raw comparisons of \hyperref[src:Further-spokes]{Further-spokes} (FS) §2 we have \FitDisplay{\begin{aligned}
 10^5 X^3\zeta=10^{-1320}
 &<\Gamma\min\{p_-\delta_-^3,p_-\delta_-^2,
               p_-^2\delta_-,p_-^2\}/10^8,\\
 10U^{-15}+2\nu+2U^{-6.25}&<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5,\\
 (2Xa+b_0+3/n)/p_-+a/\delta_-&<\Gamma/10^6.
 \end{aligned}} The entry tests in FS §2 hold directly: in particular \(a<\Gamma p_-\lambda_-/10^5\), \(12a/\delta_-<\Gamma/10^5\), and \(\Gamma<10^{-4}(p_-\delta_-/100)\). For S let \(\delta_S=10^{-54},\chi=10^{-57},\epsilon_S=10^{-458}\). The auxiliary offers fit since \(600/U<\chi\). Then \(10^{14}X^2(U/100)^3\zeta=10^{-474}\), which together with the unchanged scalar and sparse errors and \(2\zeta+8UX^3 U^{-5}+2\nu+2U^{-5.3}\) is below \(\epsilon_S/1000\). This proves the WS output comparisons in the second row. No separate terminal order or pin-geometry test is inferred here. \(\square\)
\subsection{Exact C Finishing with Fewer Selected Leaves and an Exact Row Total}\label{src:Short-stock-87}
\noindent\emph{Archival source: }\nolinkurl{proof/Short-stock-87.md}\par\smallskip\noindent\emph{Exact C finishing with fewer selected leaves and an exact row total}\par\smallskip
\textbf{Downstream supplement.} Use \hyperref[src:Short-C-stock]{Short-C-stock} (SC), \hyperref[src:Near-safe-pairs]{Near-safe-pairs} (NS), and their dependencies. Assume their full regular-block interface with width at most \(10^{-7}n\), fewer than \(2\cdot10^{-9}n\) exceptions, and \FitDisplay{\eta=10^{-4},\quad\delta=2.5\cdot10^{-7},\quad
 \beta=10^{-18},\quad\gamma=10^{-41},\qquad n\ge10^{1800}.} In particular each block spends its entire internal clique on its own guests, no other edges yet, and provides the same integral \(\lfloor.65t_i\rfloor\)-factor and per-tail and per-guest bounds at actual mean \(t_i\). \hyperref[src:Four-owner-tiles]{Four-owner-tiles} supplies this input. We show that the same C theorem, allowing arbitrary original sizes and counts, holds with \FitDisplay{\epsilon=\gamma/128,\qquad
 \Gamma_{\rm C}=\gamma\epsilon/4=10^{-82}/512,\qquad
 \Gamma_{\rm C}/162>10^{-87}.} This is the C input only; it does not assert new S/P thresholds.

\subsubsection*{1. Fewer selected leaves for the exceptional clique}

Keep \(J=10^9,\ \xi=10^{-9}\) and take \(K_0=10^{35}\), so \(K_0T<5.01\cdot10^{-6}n\). Keep the pure VL three-cell assignment unchanged. In the mixed assignment (M §§2--4) replace \(H=10^4\) by \(H=300\). Select total weight in \([300m,309m]\) after the same prefixes. The mixed stop at \(10200m\) is replaced by \(400m\). Including an overshoot its selected load is at most \(409m\); as before this is not yet the asserted final bound.

Use hosts' final allocation of both heavy and light totals into three almost equal cells as in M. A single guest gives at most \(230m\) weight to any two cells: with weights within \(9m\) the omitted cell has weight at least one third of its total minus \(6m\), hence the other pair has at most \(2(309m)/3+6m<230m\). The heavy chosen load stays below \(\mu_H+22m\), by the same \(.333m\) availability; the smaller \(\mu_H\le309m\) only helps. Its lower bound is \(\mu_H-10m\) after the fixed-label test below. The light conditional mean is at most \(\mu_L+12m\), at least \(\mu_L-.01m\) on completion, and the pair mean still \(<.01m\). These last statements use M §4 with smaller total weights, the same available counts, and the relaxed core cap checked below. In particular \(350m\) bounds all conditional means in the stopped light tests. Deviation \(m\) therefore gives upper \((309+22+12+1)m<400m\) and excludes the stop, and the completed lower bound is at least \(280m\). The pair \(Q_{xy}\) still costs at most \(20m\) including the earlier auxiliary partners. Thus each incoming tail has \((280-20-1)m=259m>230m\) eligible weight at a tip. The original Hall payment works exactly.

For the entire selected/auxiliary class retain light \(\le m^{.83}\). Excluding the at most \(2J\) cyclic or one-off positions from the count using the weight bound, any label has weight at most \(409m+200p\le2009m\) of remaining heavy sites during a prefix, and any guest at most \((100+\xi)p+309m<1110m\). Pure VL is easier. Thus use \(L_m=2J+2200m^{.17}\) in the original pair-avoidance and fixed-label incidence ledger. Whenever a three-cell assignment is needed, \(m\ge1/(150\gamma)>6\cdot10^{38}\), and \FitDisplay{20018 L_m^3/m
    \le80072\big[(2J)^3/m+2200^3m^{-.49}\big]<10^{-4}.} Consequently \(2L_m^3/m<10^{-8}\) and the total weight loss after division by a cell size is \(<.001m\). For M's light chord use conditional mean \(350m\), deviation \(m\) and \(v=1/700\), giving exponent at least \(m^{.17}/1400\). VL retains \(.0016m^{.17}\). Thus \(4m^2\exp(-.0007m^{.17})<.01\) at the endpoint and thereafter. All cell estimates account for the fixed \(m\) endpoint, not a deduction that \(m\) grows with \(n\).

For mixed donor/safe-prefix tests use \FitDisplay{100\gamma'(409+8(J+200))<10^{-27},\qquad
               200\gamma'(10^{10}+1)<2\cdot10^{-28}.} Thus the earlier terms at a three-cell label have maximum core degree \(10^{-27}m\). The four corresponding estimates in SC use \(J10^{-27}m,\ 2\cdot10^{-21}m^2,\ 10^{-27}(H+9)m^2,\) and \((10^{-27}m+1)(H+9)/.333\), respectively. All have slack; the degree-independent caps on donor parents and on spread labels are unchanged (their threshold, not the negligible minimum prior deficit, controls candidate exclusion). The spread degree bounds with \(\gamma'\le5\gamma\) and \(101p/K_0\), and the guard budgets with \(3\cdot10^6q/K_0\), fit explicitly. The possible guard-prefix spend \(3\cdot10^6q<(J+102)p\) remains unchanged. The new injectivity bound for the assisted/selected assignment follows from \(((H+18)+8(J+102))/K_0<10^{-10}\). This does not presume a large three-cell \(m\) in the small assisted remainder.

\subsubsection*{2. Ordinary, donor and first-crossing budgets}

Use the same special and donor sets as SC and NS; in particular \(h\ge10^{-7}n\) far, \(h\ge.0044n\) near, with overshoot \(<b\). The far heavy-only and small-pool ratios are unchanged; near \(F<8.01\eta n\), total mass \(<6.01\eta n^2\), and \(s<.00481n\). Far \(s<1.021\cdot10^{-7}n\). All remaining restrictions in SC's donor-count checks, including \(15T+b+J10^{-27}f+2500\gamma'f\) and \(401|D|+15T+b\), still lie below \(2\cdot10^{-17}n\). The far original donor degree is at most \((2-.23\eta)n\): \((1+\delta)(1+\eta/4)+(1-\eta/2)<2-.23\eta\). Heavy placements, the \(.75n\) small pool cap and the disjoint giant-partner and high-vertex donor assignments do not change.

Set \(B_*=10^{-11}\beta n=10^{-29}n\), \(a=10^{-13}\beta=10^{-31}\), \(D_0=64,\ D_1=64/\gamma\), \(p\le1.01\epsilon n\). Thus \(p<\gamma n/100,\ D_1<an<B_*/2,\ D_0p<B_*\), and \(2\epsilon n/a<1.563\cdot10^{-12}n<h/20\). The other forest inequalities remain strictly within those in Donor-C §2: \(4\epsilon n/B_*<4\cdot10^{-14}\), \(2D_0p/(\alpha_{\rm C} n)+(2p+1)/n<10^{-31}\), \(2D_0^2p/(.03n)<10^{-34}\), and \(2D_0n^{-1/3}<130\gamma\). This pays all safe low-forest checks and the same matching-slots argument. In particular \(D_1p\le.505n\) remains the only large earlier removal at a deferred-leaf tail. As in SC use \(I=Q\cup C\) for its early crossing color. Its pending tail degree is at most \((10^{10}+1)q+409m+(J+200)p\), or \(25m\) on the pure VL part where applicable. Guest degree on these tails is at most \(3\cdot10^6q+(H+18)m+(J+102)p\). Both are below \(10^{-6}n\); here \(Jp<8\cdot10^{-35}n\). The far comparison is now \(s+10^{-6}n<.23\eta n\); in both branches previous heads are still removed only at the same guest and the early palette still exceeds \(.49n\). Neither the giant nor the separate donor palette needs a shorter list allowance. Every edge added in these steps is either in \(S\) or crosses \(R,S\); only the already-budgeted low forest can damage an interblock pair within \(R\).

\subsubsection*{3. Exact row error and the remaining chunk deficit}

The total unfinished edges of the guests of an \(R\) block, immediately after its exact internal coverage, is \textbf{exactly} \(bt_i-\binom b2\). No external edge of these guests is used before crossing payments. Those later payments spend at most \(bs\) in the block, one reserve matching per external head, and the final modular cycle uses at most \(2b^2\) more. Consequently \FitDisplay{t_i-s-2.5b\le T'_i/b\le t_i.} This is a total, not a per-vertex error statement. Use it for the correction row in M §7 and for the pure VL scores \(w_i\); \(\delta\) is absent in those two comparisons. All earlier rounding, damage and state terms remain. Thus the same near correction is \(<.00732n\), with capacity \(.008b\), and the far correction is \(<.004\eta n\), with capacity \(.005\eta b\). Safe-pair k caps, the share ranges, untouched cycle and number of regular matching copies used second are as in NS/SC. In particular \(P_i\ge.19n\) far and \(P_i>.36n\) near, and \(P_i,D_i\ge.22n\) in the pure VL return. The original far span of \(t_i\) or its exact-row-corrected \(w_i\) still gives the share lower margin \(.24\eta\) before corrections.

For per-vertex degrees, subtracting second matching copies does not alter maximum minus mean. Thus the excess is no more than \(\delta t_i+s+2.5b\), using the exact row lower bound and the original per-vertex upper bound. Far this is \(<6.022\cdot10^{-7}n\), so \(d_f=4\cdot10^{-6}\) bounds the fractional deficit in equitable first matchings, including an edge of rounding. This is \(<\eta/20\); it gives \(2+k/(1-d_f)<b\) even for \textbf{undamaged} \(k\le(1-\eta/5)b\), and \(2+k/(1-d_f)\le(1+6\cdot10^{-5})k\) for all damaged first chunks \(k\ge(\eta/6)b\). Near the degree excess is \(<.004811n\); \(d_n=.014\) still suffices (\(.004811/.36<.014\)). The near damaged list lemma retains \(\chi_0=.02\) only on safe first shares \(\le.325b\). Both lists' forbidden-head counts and imbalances still fit \(B_*/b\le2\cdot10^{-11}\). The pure VL near span has only grown via the just displayed exact total and is still \(|x_{ij}/b-.5|<.005\). The direction concentration of SC applies with actual \(\ell\ge10^{18}\) (exponent \(10^{-8}\eta^2\ell\ge100\), larger than \(\log(600\ell)\) at the endpoint and thereafter). This completes the same integer totals, exact color lists and host edge ownership in C and the pure VL cases. \(\square\)
\subsection{A Single Step-price Bound in Two Shorter Clocks}\label{src:Shorter-clocks}
\noindent\emph{Archival source: }\nolinkurl{proof/Shorter-clocks.md}\par\smallskip\noindent\emph{A single step-price bound in two shorter clocks}\par\smallskip
This is a \textbf{conditional ordinary matching lemma}. Retain the actual public and placement antecedents, the two short-bridge promotions, true initial pressures, signed tests, support deletion, and chronological reserve requirements of \hyperref[src:Endpoint-holes]{Endpoint-holes} (EH) and \hyperref[src:Moving-ceiling]{Moving-ceiling} (MC). No geometry, terminal or repair conclusion is inferred from the order alone. Write \FitDisplay{U=10^{224},\quad U^r\le N\le10^{8100},\quad v=\log N<U^{.020},
 \quad T=U^{-x}N/v,\quad X=8.5\cdot10^{41},\quad Y=10^{85}.} Use \(w=2.78,\ \eta=U^{-w},\ \zeta=10^4\eta,\) \(K=\lceil100U^w\rceil<U^{2.789},\ B=2K+2<U^{2.791}\). The two permissible rows, in the order \((r,x,b,l,c,\nu_0,d_{\rm rep})\), are \FitDisplay{(13.4,4.94,4.48,10.08,2.216,2.201,2.171),
 \qquad
 (13,4.86,4.13,9.75,2.040,2.025,1.995).} One may increase either \(x\) through 5.07 with all required external estimates still supplied.

\subsubsection*{1. What is needed before the matching}

In place of three separate maxima on each ordinary step require the following true bound on the product of its transition, physical and normal slot prices: \FitDisplay{F E G\le Z,\qquad Z=200X^2<U^{.385}.\quad\text{(1)}} For an unconstrained first step omit absent factors. An extra secondary tag \(C\le Y\) at its one possible position is \textbf{not} included. Keep the legal-prefix continuation-one tests with summed error below .01, including the unprescribed continuation just after each such step. Keep also \hyperref[src:Matching-seventeen]{Matching-seventeen} (M17), (S), on permitted slots. Thus the genuine pre-deletion costs at \(t\) specified positions are at most \(2(Z/N)^t\) times the extra secondary tag if present at a prescription, by the same unprescribed-prefix and suffix summation. In particular the prefix-conditional next point bound is \(2Z/N\), times that tag if present. These are not estimated by conditioning a law on the later support deletion.

Use \(b_H=U^{-b}/v,\ b_L=U^{-l}/v,\ b_{\rm des}=U^{2.20}/N\). The primary attachment bound is \(2Z/N\), since no first position carries a second attachment. As in \hyperref[src:Local-heavy-credits]{Local-heavy-credits}, at most two secondary roles occur at an anchor, so its localized pair starts at most \(2Z(m_i(z)+2Y)/N\). Use the multiplier \(\min(1,m_i(z)/T+U^{-2.805})\): \(8Z<U^{.390}\), \(x-b\ge.46\), \(2Y/T\ll U^{-2.805}\), \(BZ/T\ll1\), \(BU^{-2.805}<1\). This gives the factor-four starting margin, weighted deletion below \(N^{-400}\) per atom as there, and the same normalized entered unit jump bound \(1020v b_H/S_j\). The heavy extension divisor is at most \(U^{-2.795}\) in both rows. The \hyperref[src:Matching-nineteen]{latest-name} estimate is \FitDisplay{512[(K+Y)Z+(1+\zeta K)YZ^2]/N<U^{3.189}/N<b_L/8,} since \(3.189+l+.020+\log_U8<r\). The true designated pair costs at most \(2YZ/N\).

\subsubsection*{2. Starting the whole hierarchy}

As in MC, through length 99 keep every list, with static ordinary/exterior statuses above length two. For length \(a\), \(t\) ordinary names, \(i\) the atom choice power and \(d=t-i\), use \FitDisplay{\alpha=.176(a-2)+.216(d-1)\le .568d-.216 .} The two generic starting ratios are now \FitDisplay{U^{l+.39+3.18t}vN^{-d+\alpha},\qquad
 U^{3.18t-4.60}N^{-(t-1-\alpha)},} using \(16KZ<U^{3.18}\), \(32Y/(KU^{2.20})<U^{-4.60}\). For the designated family \(i=0\). Here are the comparisons for both rows; put \(P_t=l+.39+3.18t\). All use the actual counts of M17, MC and EH.

\begin{itemize}
\tightlist
\item
  For \(d=1\) the two-slot internal triple costs \(404Z^2/N\) by (S), retaining the actual additional tag at the prescribed position when needed. The atom-slot attachment triple uses \(2YZ/N\). Both pass since \(r(.824)>l+.770+.020+\log_U(4\cdot404)\). The other triples with attachments and length four use \(r(.648)>l+.380+.770-x+\log_U(4\cdot2^{10})\) with the attachment-incidence saving \(T/N\).
\item
  For \(d=2,i=1\), use \(r(1.608)>P_3+.020\) at length three and \(r(1.256)>P_3-5.56+.020\) at four and five by the \(O(NK)\) counts. At six take \(6KT\) and \(r(1.080)>P_3-5.56-x\). At \(i=0\), two names cannot support a sextuple; at five one attachment fixes a position, so use \(r(1.256)>P_2-2.78+.020\), and at smaller lengths \(r(1.432)>P_2+.020\). At \(i=2\) only the triple is possible and the ordered edge gives \(r(1.608)>P_4-2.78+.020\).
\item
  At \(d=3,i=0\), use \(r(1.688)>P_3+.020\) through length seven. At length eight at least one attachment is compulsory (the atom, three slots and at most two internal edges do not suffice); hence \(r(1.512)>P_3-2.78+.020\). At \(i=1\) use \(r(1.512)>P_4-5.56+.020\) above six by the compulsory slot and ordered edge, and \(r(1.864)>P_4+.020\) otherwise. At \(d=4,i\le1\) through length nine use \(r(2.120)>P_5+.020\); at ten use \(r(1.944)>\max(P_5-5.56,P_4)+.020\), since \(i=1\) has a slot and an ordered edge. At \(d\ge5,i\le1\) use \(r(2.376)>P_6+.020\) and \(.432r>3.18\). For \(i=2,d\ge3\) use \(r(.608d+.392)>P_{d+2}+.020\).
\item
  Restricted: \(r(.256)>1.76\) at \(t=2\) and \(r(.432t-.784)>3.18t-4.60\) from three.
\end{itemize}

In particular each estimate has the original factor-four margin. A saved power means counting actual positions before applying the upper bound \(K\), exactly as in MC.

\subsubsection*{3. The two entered rounds calculations}

Take \(\lambda=U^{-7.9},\ J=\lceil c\log U/\lambda\rceil\), \(S_0=1,\ \beta_j=U^{-c} S_j^{-.82},\
s_j=1-\lambda(1+\beta_j),\ S_{j+1}=s_j S_j\). Thus \(S_J^{-1}<U^{c+.001},\ S_J\le U^{-c},\
\beta_j<U^{-.36},\ s_j^{-B}<2\), as in EH. The MC low gains are \(.392,.176\), using the extra heavy divisor as in §1. Its one-sided variance is at most \FitDisplay{10^7(U^{-.244}+2U^{-.141}+U^{-2.12}/v).} Indeed \(.392r-2.791-c-.001\ge.244,\ .176r-c-.001>.141\) and \(l-5.582-c-.001>2.12\) in both rows. Together with the positive jump \(4\lambda\) it beats the same \(10^4v\) exponent at tolerance \(1/4\).

Keep the moving high powers \(.17a+(.55-.02j/J)(t+u)\) and the induced positions of MC §4. We have \(K<N^{.215}\); \(13(.11t-1.89)>1+.385t\) from \(t=49\). As \(.17r-c-.001>.060\), additional survival powers are affordable; the one-position gain is at least \(.17+.53-.215>.48\), and \(2+.176(97)-17-49(.53-.215-.216)<-2\) at the boundary. The same contraction \(1-.05\lambda t\) holds as \(v\ge13\log U,\ J\lambda<3\log U\). The high variance satisfies \FitDisplay{(20/t)(96B S_J^{-1} N^{-.48}+4 B^2 b_L/S_J)<U^{-1.20}/t .} This pays the actual union grouped by \(t\) using the same positive jump and stopped recursion.

Use exactly EH's 450, 40 and \(U^{.04}\) unit multipliers: \(B^2b_L/b_H<U^{-.018}\), \(b-2c\ge.048\), and \(b-.04-c-.18(c+.001)>1.65\). They suffice on all reached prefixes by EH §2. For the signed and support tests \(\lambda N/B>N^{.17},\ 2304\lambda B<1\), \(600J\lambda B^2 N<U^{5.61}N,\ 8B^2<U^{5.59}\). At \(U^{-2.45}N\) the exponent exceeds \(N/U^{10.55}>N^{.18}\). With \(\nu=U^{-\nu_0}\), \FitDisplay{15U^{-c}/.18+40B\lambda+11b_H/S_J+176J\lambda^2<\nu/10,
 \qquad 10U^{-c}<\nu/10 .} Thus the same conclusion holds for signed and missed sets. With genuine opportunities and credit in the separate reserve test, \(\Pi\le J\lambda U^{2.20}+2XU^2<U^{2.22}\) and \(2.2\cdot10^5\nu<.042 U^{-d_{\rm rep}}\). The identical \hyperref[src:Pair-vacancies]{physical hole} prelisting, including the masked and bare lists of EH, still works at \(Q_{\rm def}=U^{-1.955}\) with exceptional deficits and omissions at most \(2U^{-3.085}N\) each. The centered exponent at \(U^{-3.30}N/2\) is \(>N/U^{12.25}>N^{.05}\), and \(S_J+2U^{-c}/.18+4B\lambda\ll Q_{\rm def}\). The one-hole coefficient \(U^{-1.945}\) and additive and pair bounds \(U^{-3.065}\) are unchanged. At the first row only, EH §3 applies unchanged to the fixed row of endpoints. The second row requires a separate weighted estimate there. \(\square\)
\subsection{Real Secondary Spending and Rare Marked Columns at Height Thirteen}\label{src:Shorter-companions}
\noindent\emph{Archival source: }\nolinkurl{proof/Shorter-companions.md}\par\smallskip\noindent\emph{Real secondary spending and rare marked columns at height thirteen}\par\smallskip
Use either row of \hyperref[src:Shorter-clocks]{Shorter-clocks} with the actual geometry, prices and genuine repair tests of \hyperref[src:Earlier-anchor]{Earlier-anchor} (EA), at \(w=2.78,\ U=10^{224},\ \zeta=10^4 U^{-w},\
X=8.5\cdot10^{41},\ Y=10^{85}\). Keep the two physical orientations of \hyperref[src:Both-companions]{Both-companions} (BC) and the actual prelisted color products of \hyperref[src:Raw-slot-witness]{Raw-slot-witness}, including the appropriate reference side and collapsed paired indices. The following two claims are independent of the remaining losses on prior direct and later backup physical edges; they do not assert those losses are negligible.

\subsubsection*{1. Secondary edges in the accepted ordinary matching}

Use the real law and mixed probe (1) of BC with \(h\le3,\ b'=p^h u(T),\
B_*=\Gamma p_-^{h+1}u(T)/10^3\), \(h+|T|\le3\), where \(T\) here denotes effective slot factors, not the ordinary attachment threshold. The public bound \(8b'N/Y\) is unchanged since \(p_-^3N/Y>N^{.88}\) at \(N\ge10^{2912}\). All reference indices and addresses are kept as in BC. For the full list and each qualified list the \textbf{combined} initial marked mass for both orientations now satisfies \FitDisplay{H_0/N\le96b' X^3\zeta <\min(10^{-490},10^{-55}B_*).} Indeed \(\log_{10}(96X^3\zeta)<-490.9\), \(p/p_-<19\) and \(u(T)\le1\). This uses even the old special point upper \(2YX^3/N\); there is no loss of a raw factor for a conditional choice of the earlier anchor.

Apply \hyperref[src:Decaying-companions]{Decaying-companions} with \(t_0=N\min(10^{-489},B_*/100)\). Thus \(H_0<t_0,\ t_0/N>10^{-684}\) and \(8(2b_H+B^2 b_L)/S_J<1/2\). Here \(B<U^{2.791},\ J\lambda<3\log U,\ \lambda N/B>N^{.17}\) and \(2304\lambda B<1\). The active and accepted variances through the entered stops are at most \(U^{8.40}t_0\) and \(U^{5.61}N\), since \(64J\lambda B^3<U^{8.40},\ 600J\lambda B^2<U^{5.61}\). The jumps are at most \(8B^2<U^{5.59}\) for either calculation. The individual Bernstein exponents at \(t_0\) exceed \(N/10^{2630}\): the costs in decimal powers are below \(8.40(224)+684+\log_{10}8\) and \(5.61(224)+1368+\log_{10}8\). The separate auxiliary truncation and simultaneous unions are affordable as well. Thus the actual acceptance cost is \FitDisplay{A_J\le2H_0+3t_0
                  < N\min(4\cdot10^{-489},B_*/20).\quad\text{(1)}} If the caller allows a larger bank using realized \(p\) in place of \(p_-\), the smaller (1) still suffices for this part.

\subsubsection*{2. A fixed marked column only has one hit per proposal}

Retain the precise raw coefficients of EA §3, including the actual zeros and future-mate requirements. For \(J_0,J_2\) require the earlier public upper estimates on every column \(y\), separately for each group \(I\): \FitDisplay{\sum_{i\in I}G_i(y),\quad
             \sum_{i\in I} W_i(y)\ \le\ 2\lambda_+ N,
             \qquad\lambda_+=8\cdot10^{-43}.} These refer to the genuine normalized normal and preliminary backup slot tags, before any further nonnegative deletions. Require the actual uniform-last-transition upper \(2G_i(y)/N\) per designated endpoint, and use the \(h_i\le4\cdot10^{-42}\) endpoint fractions. Then the initial classified payment divided by \(N\), and the full repair coefficient sum \(\sum_A m_AW_{i(A)}(y)/N^2\), are each at most \(2\cdot10^{-83}\); \(m_A\) counts designated endpoints in the atom. For \(J_1\) use the original common bound \(10^{-225}\) for these two quantities by \(2\sigma_{1,+}^2 N^2\) endpoints and \(G_i,W_i\le X\). The other raw coefficients have absolute value at most one.

Apply \hyperref[src:Rare-marked-slots]{Rare-marked-slots}. For a \textbf{column} the total classified payment of any one proposal is at most one, not \(B\): different ordinary labels of a proposal are distinct. Thus in §2 there, \(D_u\le2\) and \(\sum D_u\le BH_j\), so \(L_g\le4B\) and \(\sum p_gL_g^2\le32\lambda B^2 H_j\). Even the bound \(H_j\le2N\) now suffices on every good entrance. With the same discounted and undiscounted prefix tests the variance is at most \(U^{5.61}N\) for either active or accepted increments, with jumps at most \(U^{5.59}\). At \(\epsilon N\), for \(\epsilon=10^{-540},10^{-670}\) respectively, both exponents exceed \(10^{300}\), since \(2912-5.61(224)-1340-\log_{10}8>300\). Retain the true support truncation and entered laws.

Write \(c\) for the applicable clock exponent. The same excess-survival computation gives \(D\le16(2b_H+B^2 b_L)/S_J<U^{-c-.03}\) by \(b-2c\ge.048\) and \(v>6000\). Use the actual \(H_0\) above and retain the \(\epsilon/S_J\) term in the discounted comparison: \FitDisplay{|A_J-H_0|/N
 \le 2\epsilon+2(H_0/N+\epsilon/S_J)
              (S_J+U^{-c}/.18+D+2B\lambda)
 <\begin{cases}
     10^{-530} & (J_0,J_2),\\
     10^{-665} & (J_1).
   \end{cases}} In fact \(S_J\le U^{-c}\), \(U^{-c}/S_J\le U^{.001}<2\) and \(c\ge2.04\); one need not compare \(\epsilon/S_J\) to the initial marked mass.

Finally use the EA §3 translated atom tests with the new normalizing bounds \(2\cdot10^{-83}N,10^{-225}N\). The coefficients are at most one because \(KX<10^{-225}N\). Assume as there the genuine parent-integrated backup bound \(8W_i(y)/N\), through first failure. This gives actual compensators per \(N\) at most \(8\nu\) times the respective normalized bounds, with \(\nu\le U^{-2.025}\). The same entered atom chord at jump \(K\) gives payments per \(N\) below \(10^{-530},10^{-665}\), respectively, since even \(10^{-665}N/K>10^{1600}\). These are separate from the accepted-mark errors. No averaging over raw colors after conditioning on the final placement is used. \(\square\)
\subsection{Matching Through a Shorter Final Epoch}\label{src:Shorter-epoch}
\noindent\emph{Archival source: }\nolinkurl{proof/Shorter-epoch.md}\par\smallskip\noindent\emph{Matching through a shorter final epoch}\par\smallskip
This is a numerical and capped-link refinement of \hyperref[src:Closed-triples]{Closed-triples} (CT). Keep all its actual hypotheses on the assignment, roles, signed observations and conditional backup, except for the following order and cap substitutions. It supplies the ordinary matching, not the surrounding geometry or terminal inputs. Use \FitDisplay{U\ge10^{235},\quad X\le U^{.188},\quad x=13,\quad
 N\ge U^{38},\quad v=\log N\le N^{.0005},\quad
 K=\lceil100U^5\rceil,\quad T=U^{-13}N/v .} Here the logarithm bound follows already at \(N=10^{8930}\). Use \(z=.95\) and the actual cap \(\lfloor T/(U^z K^2)\rfloor\) on linked pairs.

\subsubsection*{1. Cap and finite continuation}

At \(N\ge U^{39}\) the crude fraction of labels excluded by saturated partners remains at most \FitDisplay{8U^zK^2/T<U^{-15},} since \(8\cdot101^2<U^{.021}\) and \(13+.95+10+.021-39(.9995)<-15\). At \(U^{38}\) the same calculation gives \(<U^{-14}\). There is also the following sharper estimate through the stop of \hyperref[src:Atom-bulk]{Atom-bulk} §4. Each earlier label has incurred at most \(2\zeta N\) links, including bridges: the charge is the degree in the whole link forest, not merely the direct degree, and the earlier endpoint was charged before the proposed later choice. A possible first crossing adds at most \(T+1<\zeta N\) at an anchor; there is no link test after a failed prefix. Thus by \hyperref[src:Global-links]{Global-links} §1 the monotone partner set for the two earlier labels together has fraction at most \(8\zeta U^zK^2/T<U^{-18.9}\) at either order, using \(\zeta=10^4U^{-5}\). This applies also to the final lists on success. In particular the \(U^{-15}\) geometric allowance for this one source is sufficient. No inference about a different source of proximity exclusions is made here.

We have \(K/T<U^{-19},\ T/Y_*>N^{.63}\) at \(Y_*\le U\). Thus \(96U^2K/T<1\) and the other local height comparisons in CT §3 hold, with the following interpretation of the one-position term. The light pair from two physical attachments costs \FitDisplay{\frac{2UX^3 T}{U^zK^2N}
 \le 2\cdot10^{-4} U^{-22.386}/v ,} and \(20X^3T/N,\ U^{13}/N+U^{24}/N^2\) have ample slack. All initial pair bounds still start below one quarter of their unchanged ceilings. The other uses of the cap in the hierarchy are unchanged: the \(d=1\) two-label count of Rigid-four needs the linked count only bounded by \(N\), and the single-anchor order sum is a structural branch bound. No ordinary position has been deleted.

\subsubsection*{2. Schedule and initial higher lists}

Use \hyperref[src:Continuous-credits]{Continuous-credits} (CC) with its same \(\lambda=U^{-11.25},\ \beta_j=U^{-6.03}S_j^{-.82}\), but with \(J=\lceil5.99\log U/\lambda\rceil\). The identical deterministic first-crossing calculation gives \FitDisplay{U^{5.99}\le S_J^{-1}<U^{5.995},\qquad J\lambda<U^{.02},} since \((5.99\log U+\lambda)(1+2U^{-1})<5.995\log U\). Keep all the fixed open, full, rigid and restricted families of CT with powers \FitDisplay{\alpha_l=.295\min(l-2,6)+.425\max(l-8,0),\qquad
 \alpha_{4,\rm rigid}=.334,\qquad
 \alpha_{5,2}=.78,\quad\alpha_{6,2}=.95 .} The last two replacements are restricted lists on two new labels only. The incoming restricted exceptional gaps are \(.19,.17\); the gaps out to the nonexceptional family are at least the usual slope.

For the initial ordinary ratios use precisely the sharpened counts of CT §2. At \(d=1,l=3\) the two forced bounds have numerator at most \(2^8 U^{24.55}v\) against \(N^{.705}\). At \(l=4\) use \(2^9U^{24.55}v/N^{.666}\) in the rigid case and \(2^9U^{11.55}/N^{.410}\) in the other case, using \((T/N)v=U^{-13}\). All are below \(1/4\).

For \(d=2,i\le1,l\le5\), the denominator power \(2-\alpha_l\) is at least \(1.115\), enough for \(U^{40.55}v\). At \(l=6\) use the \(NK\) or \(K\) count saving \(U^{10}\) in CT; even allowing the extra factor six, \(38(.82-.0005)=31.141>30.55+\log_U24\). At \(d\ge3,i\le1\), \FitDisplay{d-\alpha_l\ge .15d+.78,\qquad
 38(.15d+.78-.0005)>23.45+5.7(d+1)+.47 .} Both sides have the same slope; the spare term is uniform, including at the top ranks. If \(i=2\) the exponent is at least \(.575d+.425\), enough from \(d=2\) on. For restricted lists on \(t=2\) labels the unexceptional comparison \(U^{2.5}N^{-.115}\) suffices at \(l\le5\); at \(l=6\) both positions are forced as in Rigid-six. For \(t\ge3\) use \(t-1-\alpha_l\ge.15t-.22\) and \(38(.15t-.22)\ge5.7t-8.9+.54\). Thus the same initial quarter bounds hold.

\subsubsection*{3. Concentration and completion}

In CT §3 use the same two-part coefficients, with ordinary maximum \(U^{5.995}N^{-a}\), \(a=.295\) through \(l=7\) and \(.425\) thereafter, and the exceptional term \FitDisplay{\delta_*=4U^{11.99}N^{-.334}+U^{5.995}N^{-.17}} only at the indicated steps. The second survival factor for closed completions has been retained. With \(B\le U^{5.01}\), the same jumps and variances at tolerance \(1/4\) give exponent greater than \FitDisplay{\min\{N^a U^{-11.08},\ U^6v,\ 
                  N^{.334}U^{-12.11},\ N^{.17}U^{-6.12}\},} again omitting the last two terms where there is no exceptional extension. Indeed \(J\lambda<U^{.02}\) and the first coefficient exponent is \(5.01+5.995=11.005\), leaving more than \(.05\) of a power for fixed constants after summation; the exceptional terms have still more room. The respective first powers over \(v\) are at least \(.111,5.051\); the exceptional ones exceed \(.56,.32\). These pay the \(1000v\) and \((10B+40)v\) unions. Drift and entered pair caps only improve.

Keep every CC credit and support prefix test. The two unit ratios still have powers at least \(.25,.1966\) over the stated constant multiples of \(v\). Now \(N/U^{37.8}>N^{.005}\); this still exceeds \(1000v\) at the floor and improves relatively thereafter. The drift uses the same concavity and reciprocal estimates; the residual active charge is at most \(10U^{-5.99}N<\nu N/50\) at \(\nu=U^{-5.95}\). Thus the original allowance on every signed, vacancy and missed test holds, not a separate weaker one. The chronological factor \(J\lambda U^5+2U^4<U^{5.1}\) in the simultaneous proposal bound decreases. Conditional on the same real uniform and weighted reserve inputs, the prior-use and parent compensators retain the cap exponents \(5.3,5.7\) from CC, with all first-crossing exponents still above \(110\log N\). This proves the stated local substitution. \(\square\)
\subsection{Shorter Local P Size at T=55}\label{src:Shorter-fifty-five-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Shorter-fifty-five-path.md}\par\smallskip\noindent\emph{Shorter local P size at t=55}\par\smallskip
This is an optional finite comparison for \hyperref[src:Stock-fifty-five-path]{Stock-fifty-five-path}, with its same \(v=72,\ t=55,\ U\le10^{335}\), and the same independently verified A entry, (DE), terminal stock and proposal cap \(\Pi\le U^6\). Use the exact same local law and tests of \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} (FT), including its stopped D/E codegrees and its whole-run rank-three matching. In place of the coarse \(10^{400v}\) we can take \FitDisplay{m=N-1\ge10^{21500}.} No ordinary or geometric assumptions are altered. In particular smaller \(U\) has to meet all the A-entry, scalar, stock and geometry hypotheses separately.

\subsubsection*{1. A–F inequalities actually used}

\begin{itemize}
\tightlist
\item
  In FT §1 the independent and C transposition exponents are at least \(N/10^{119v}\) and \(N^{.4}/10^{119v}\). At \(m\ge10^{21500}\) the latter exceeds \(10^{32}\), well beyond every existing polynomial union. The geometric and finite deterministic errors \(O(N^{.7}+\lceil\sqrt N\rceil+1)\) are smaller than their original \(\Gamma 10^{-40v}N\) budgets. Ratios to the required logarithms improve thereafter. The old paired proposal multiplicity uses \(N^{.3}\ge10^{6450}> 4\mathrm e\Pi^2\), since \(\Pi\le10^{2010}\).
\item
  In FT §2, \(4Q/m<b_2/4\) follows from the actual \(\log_{10}Q<2520\) and \(.32\log_{10}m\ge6880\). In the private-token case the tight exponent slack \(.16\log_{10}m=3440\) at equality exceeds the worst \(36v=2592\) for three fixed positions (larger \(b\) gives additional whole powers of \(m\)). For the other fixed-label cases with label cost \(10^{25dv}\), the exponent slack is at least \(.14\log_{10}m\ge3010\) for \(d=1\), or \(.3d\log_{10}m\ge6450d\) otherwise. The ordinary initial probability and actual positive supports are unchanged.
\item
  In FT §3 the entered codegree exponent \(m^{.18}/10^{51v}\) is at least \(10^{198}\). The active credit exponent \(m^{.68}/10^{146v}\) is at least \(10^{4108}\), and its drift \(4CB^2(A+1)\bar b\ll\lambda/64\) follows directly from \(\bar b\le10^{48v}m^{-.68}\), \(\lambda\ge10^{-47v}\). The retained test exponents \(m/10^{168v}\) are larger still. The actual reserve and repair size exponents are no bigger: use \(\log_{10}(1/\tau)\le249,\ \log_{10}Q<2520,\ \log_{10}(1/h)\le782,\ 1/e_0\le10^{842},\ 1/\zeta'<10^{4805}\). For instance \(h^2m/(8kQ)> m/10^{4090}\), \(e_0^2\zeta'm/8> m/10^{6490}\); all repeated-term, greedy-repair and conditional support comparisons of \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} retain their exact constants. No fresh conditioning on a surviving codegree or successful repair is used.
\item
  The unchanged (W-D) comparison costs less than \(220v=15840\) in decimal exponent, and estimated density (23) uses \(100\lambda_-^{-2}N^{-.4}<c\) here since \(\log_{10}(1/c)<6341\). The actual (RP) comparisons hold: \(km^{-.4}\le e^2\) with \(e^2\ge10^{-104v}\), and \((10^5/\gamma_D)^{20}=10^{15220}\). All other A--F comparisons of FT §5, including the live-set corrections, are smaller. These are only their used finite consequences, not \(B_*^{20}\), (TA-size) or (RP-size) wholesale.
\end{itemize}

\subsubsection*{2. G with the same whole-run exponents}

In FT §4 replace \(M=\lceil s^{-40}\rceil\) by \(\lceil s^{-33}\rceil\) and \(b\ge s^{-200}\) by \(b\ge s^{-170}\). Here \(s=10^{-123.5}/2\). The nested sample error is now \(4M^{-1/3}s^{-8}\le4s^3<10^{-34}s^2\). The same absorber has \FitDisplay{10^4v_{\rm abs}^4<10^{22}s^{-132}<s^{35}n_1,\qquad
 v_{\rm abs}\le 3s^{-33}/\alpha,\quad n_1\ge\alpha b/2.} Thus all unchanged fresh-choice, initial score, capacity and projected fibre comparisons still hold. The whole-run rank-three variance, deterministic pair bound \(\bar b\le s^{-14.6}/n\), drift and support calculations in FT use the same rates: their exponents \(n s^{27}\), \(n s^{19.4}\) at \(n\ge M\) are at least \(s^{-6}\) and \(s^{-13.6}\). In particular all original tests, including actual two-vacancy upper/lower bounds and the crossing and next-inner budgets, beat the same polynomial unions. In the unit credit drift use now \(\bar b\le s^{18.4}\), still far below \(\lambda/[256CB^2(A+1)]\); all absolute main-potential drift terms stay below \(\mu q/10\). LG's conditional exact repair, absorber switch and guest-projection assignment are unchanged. The host bound \(2s^{-170}+2\) is smaller than \(10^{21050}\) including its fixed constants, and the other two (LG) terms are smaller again. Thus G fits this \(m\) as well. \(\square\)
\subsection{Exits that control the side neighbours of a meeting}\label{src:Side-exits}
\noindent\emph{Archival source: }\nolinkurl{proof/Side-exits.md}\par\smallskip
This refines only the P pressure and incidence comparison of \hyperref[src:Mutable-Q]{Mutable-Q} (MQ) and \hyperref[src:Separate-charges]{Separate-charges}, using \hyperref[src:Mass-exits]{Mass-exits} (ME), \hyperref[src:Paired-exits]{Paired-exits} and \hyperref[src:Separate-shadow]{Separate-shadow} (SS). Keep their full geometric, concentration, testing and matching hypotheses except for the explicit substitutions below. No terminal matching or finite path lemma is used to obtain the saving.

\subsubsection*{1. A directional mass at the hull}

Before any cropping build the original hull \(\mathcal H\) from the same initial marks as ME, before the boundary scan. As in ME let \(B(v)\) be its effective vertex mass in the original guest, \(T=\xi N/\log N,\ e=\eta/1000,\ \eta=U^{-5}\). Additionally define \FitDisplay{A(v)=\sum_{w\sim v,\ w\notin\mathcal H} d(w)
                           \qquad(v\in\mathcal H)} with original guest degrees. Since the hull is connected in a tree, each off-hull vertex occurs in at most one such sum. Thus \(\sum_{\mathcal H} A(v)\le N\), even if one original hull vertex has extremely many neighbours.

Call an interior hull position low only if \textbf{both} \(B(v)\le eT\) and \(A(v)\le eT\), and perform the same paired-exit scan. The two hub thresholds still apply to \(B\) alone. There are at most \(3N/(eT)\) non-lows by ME and the preceding sum. The old skeleton has size at most \FitDisplay{6N/(eT)+15q_0\le7N/(eT)\le eD} using \(q_0=3N/T,\ D=\lceil4Ke^{-2}\log N/\xi\rceil\). Its nonboundary nonhub charge in ME §1 becomes at most \(7eN\); the boundary charge stays at most \(12eN\). The total meeting \(B\)-charge stays at most \(6eN\), and their \(A\)-charge is at most \(6eN\) too. All earlier uses of \(\eta N,eD\) thus hold. Every two-old component still has its meeting at a designated low position. The old skeleton, hubs, pins, placements and crops retain the properties already proved in ME and Paired-exits: every remaining hub has all its hull neighbours in the skeleton, and the new definition of low can only enlarge the swallowed part for that hull. In particular it is not necessary to promote any extra side vertex as a new hub.

For a meeting with \textbf{two earlier direct links}, the two earlier neighbours are exactly its two original hull neighbours on the segment: each side of that segment must lead toward one of the old boundaries. This is true also after cropping, because two surviving old attachments imply their unique original connecting path survived. Any direct child of this meeting in the ordered anchor structure is therefore off the original hull. Write \(m_a\) for the primary-edge count at an anchor \(a\). The sum of \(m_a\) over all direct children of all such meetings is at most \(6eN\) \textbf{in each guest}, since \(m_a\le d(a)\). This is a deterministic bound; the comparable assertion for a whole descendant subtree is not needed.

\subsubsection*{2. One fewer sparse direct tag in the lower estimate}

Keep SS §§1--2 including the two-predecessor \textbf{upper} estimate with physical auxiliary tag bound \(Y\) as in MQ. This proves the same charge stop cannot occur; in particular it does not omit the meeting children. The only refinement needed is for SS §3, the lower fixed-host estimate with \(b_a=m_a\) and no extra slot factor. On this side we may drop all the children identified in §1: the omitted actual mass is nonnegative, and their ideal target at a fixed host in the normalized comparison is at most \(24e\) by density at most 2 and at most \(2N\) guests. Their identity is predetermined after cropping. All tests with a restriction to these structural classes or their complements use the same bounds, including the full original pre-cropping sums as nonnegative majorants.

For a remaining nonexceptional new primary \(a\) having an earlier direct predecessor \(p\), that predecessor now has at most \textbf{one} earlier direct neighbour. If there is no earlier direct predecessor the fixed-host lower test has no such direct tag. Here are the resulting changes from SS §3.

\begin{itemize}
\tightlist
\item
  In (2a), when a factor \(D(p,y)\) is present, the only adaptive set of physical direct neighbours or saturated link partners needs to capture mass at \(p\) itself. There is only one earlier link at \(a\). For these grouped weights the new predecessor point probability is at most \(3XY/N\), by SS (1) with \(j\le1\). In the adaptive set estimate of SS §3 replace \(10^6XY^2\zeta\) by \(10^6XY\zeta\) for these arrays. The same compensator proof applies with \(\log(1/\zeta)\le XY\); free-pin and old skeleton bounds did not need the second factor. Every other loss in this case is a guest occupancy, a geometric ball or an earlier-neighbour \textbf{distance} loss, so does not need this adaptive estimate at depth two. The latter losses retain the sparse or prespecified-ball bounds with the full previous ceilings. Multiplying the adaptive loss by at most \(2XY\) costs at most \(10^9X^2Y^2\zeta\), allowing the same multiplicities as (2a).
\item
  If the one earlier link is instead a bridge, keep the original adaptive cost \(10^6XY^2\zeta\), since the multiplying factor now costs only \(2X\). No additional predecessor factor is to be averaged. A primary with no earlier link has neither loss.
\item
  In replacing \(D(p,y)\) itself, a new predecessor numerator uses at most \textbf{two} direct tags, its one possible earlier tag and this extra tag. The cost is at most \(100XY^2\zeta\) per unit of grouped mass before multiplying by \(O_0(y)U_i(y)\le2X\), by SS §3. This uses the original averaging before the realised choice, not a claim of conditional independence given that choice. For a free pin or old predecessor keep the old injection or fixed-label proof. The earlier-direct-neighbour distance omission on the predecessor uses the original prespecified-ball bound, not the adaptive-set factor.
\end{itemize}

Thus (3a) of SS in the MQ notation costs at most \(10^{11}X^2Y^2\zeta\) in the structural terms; the allowance for averaged errors stays separate. In particular no adaptive loss at the two-direct meeting was multiplied by a later direct tag. The unmodified terms of MQ §3 cost at most \(10^6YX^4\zeta,\ 10^7YX^7\zeta,\ 10^6X^3Y^2\zeta\) respectively for slots, internal and primary/secondary pressures. All multiplicities and the \(10^6U^{19}\omega\) allowance, with \(\omega=U^{-26}\), are covered by \FitDisplay{10^{14} X^3Y^2\zeta} whenever \(Y\ge X^4,\ \zeta=10^4 U^{-5}\). This replaces the first cost in MQ (Q+), not the raw tests or terminal setup. The actual-loss and backup bounds of MQ §4 are unchanged. The (P3) estimate still uses \(10^{11} X^4Y\zeta\) only.

\subsubsection*{3. Decimal comparison}

For \(96\le t\le537,\ X=10^{t+5},\ Y=100/p_-\) with \(10^{4t+23}<Y<10^{4t+24}\), let \(U=10^u,\ u=6t+100\). Then \(Y\ge X^4\), \(2Y\le U\) and \(\log(1/\zeta)\le XY\). At these scales \FitDisplay{\begin{aligned}
 10^{14}X^3Y^2\zeta &<10^{11t+81-5u}=10^{-19t-419}
                                   < 10^{-16t-348}/1000,\\
 10^{11}X^4Y\zeta &<10^{8t+59-5u}=10^{-22t-441}
                                   <\Gamma\sigma_{1,-}^2\delta_-^2/100
 \end{aligned}} using \hyperref[src:Balanced-stock]{Balanced-stock} for the last three quantities. Also \(8YX^3\eta+2\zeta+2\nu+2U^{-6}+U^{-149}<10^{-16t-348}/100\). This verifies these particular P charges at \(a_A=10^{-16t-348}\); it does not by itself relax the size, geometry, raw test or A--B precision hypotheses. \(\square\)
\subsection{Stopped Scalar Tests at the Side-root Scales}\label{src:Side-root-stops}
\noindent\emph{Archival source: }\nolinkurl{proof/Side-root-stops.md}\par\smallskip\noindent\emph{Stopped scalar tests at the side-root scales}\par\smallskip
This is a scalar supplement to \hyperref[src:Direct-side-roots]{Direct-side-roots} and \hyperref[src:Final-smoothing]{Final-smoothing}, not a matching or geometric lemma. Use their actual geometry, capped point probabilities, deterministically bounded weights, initial and realized public tests and mask hypotheses. Use the same tests as \hyperref[src:Moderate-stops]{Moderate-stops} (MSX) and its restoration ledger, with \(X,h\le U^{.2},U\ge10^{300},\xi=U^{-x}\), \(26\le x\le31,\ T=\xi N/\log N\). Set \FitDisplay{\omega=U^{-11.5},\qquad \rho_{\rm pin}=U^{-10},\qquad
 \tau_{\rm main}=U^{-21}.} These are tolerances on different tests. In particular the public pin mean does not supply the actual injection martingale tolerance.

\subsubsection*{1. The smaller evaluated modulus}

Use the same deterministic scaling of the extra factors as in MSX §1, but divide the \textbf{evaluated} modifier by \(U^{2.5}\). The primary or old-label structural comparison before restoring the outside factors has evaluated pointwise modulus at most \(2X^2U^2\le2U^{2.4}\). The one-site or internal-edge test costs at most \(UX^6\le U^{2.2}\), and each basic host-hit costs at most \(X^2\). The fixed constants fit \(U^{2.5}\). The three supplemental \(X\)-factors of MSX are scaled down termwise as there; an earlier predecessor's sampling probability and a pin divisor are \textbf{not} additional factors of this modifier. The normalized modulus is at most one. Basic and prespecified singleton mass tests are not divided by this ceiling.

If \(x\ge28\), the unchanged MSX \(U^4\) variance proxy already gives exponent \(\omega^2N/(10^5U^4T)\ge U\log N/10^5\). For the lower \(26\le x<28\), one can use the actual point bounds. The normalized expected absolute contribution at a fixed host is at most \(100U^{2.2}N\): for new anchors the point probability is at most \(3XU^2/N\) and total basic mass at most \(20N^2\); for old placements the point bound is \(4/N\); for independent hub injections use the (B) absolute majorant \(100N\). The sums use their own phase filtrations. For grouped masses at a predecessor, use the same all-guest scaling of \(1/N\) as in MSX: the maximal grouped mass per summand is \(10N\) before that division, and total expected absolute mass is bounded by the already available deterministic scaled sum. In the single-guest cases the total basic mass is at most \(10N\), with increments bounded at their \(T\) scale.

Before stopping, a normalized fixed-host contribution has magnitude at most \(10T\), and hence its conditional second moment is at most \(10T\) times its conditional expected absolute value. For fixed-host injections a hub can assign at most one actual pin to that host, so the same bound applies per independent hub. For the permutation tests revealing in decreasing mass order, retain the standard squared-difference bound \(16\) times the sum of squared basic masses (and the same all-guest division when used). These are at most \(10^4 U^{2.2}TN\) in every case. The maximum jump is at most \(40T\), allowing the permutation constant. The resulting failures have exponent at least \FitDisplay{\frac{\omega^2 N}{10^5 U^{2.2}T}
       =\frac{U^{x-25.2}\log N}{10^5}>1000\log N .} These estimates retain the first crossing. Nothing is conditioned on final test survival or on an old proposal being accepted. No prior ordinary-matching restriction on \(\xi\) is reinserted here; that matching must be proved separately at this \(\xi\).

\subsubsection*{2. Final restoration and singleton checks}

Undo the divisor \(U^{2.5}\) and retain the exterior multiplier \(2X^5U^2\le2U^3\). The changed-proposal smoothing of \hyperref[src:Final-smoothing]{Final-smoothing} §3 is used only in the final DS structural replacement. Its full internal cost \(<U^{-10}\) is below the \(U^{2.5}\omega=U^{-9}\) allowance; it is not a separate bare-\(\omega\) input. Use the same replication, ideal pin restoration and message counts as MSX. Their total after exterior factors is bounded by \FitDisplay{10^{12}\bigl(U^{5.5}\omega+
                  U^{3.4}\rho_{\rm pin}+U^{15}\tau_{\rm main}\bigr)
                        < U^{-5.9}.} The preliminary normalizers, actual injection and singleton tests keep their distinct estimates. The relaxed \(\omega\) still obeys \(\omega\ll\eta'=U^{-7}\) where that comparison is required, and the normalized signed near-neighbor and internal-incidence terms \(3X^4U\omega,2UX^6\omega\) fit the preceding scalar allowance. For \hyperref[src:Short-spokes]{Short-spokes} with \(Y<10^{4t+24}\) and \(\zeta=10^4U^{-5}\), its actual prespecified singleton comparison is \FitDisplay{\frac{\lceil Y/\zeta\rceil\omega}{\zeta}
    \le2\cdot10^{4t+16} U^{-1.5}<10^{-225}} at \((t,u)=(52,300)\) and \((55,310)\). Thus there is ample room for its grouped singleton loss without multiplying the public pin error by the number of exceptional centers. The direct \(X\omega\) marked loss also remains below its separate measured budget. The retained sparse, physical, raw and exact terminal requirements are not consequences of this calculation. \(\square\)
\subsection{Two Grouped Accuracies and Signed Slot Probes at Height 22}\label{src:Signed-probes}
\noindent\emph{Archival source: }\nolinkurl{proof/Signed-probes.md}\par\smallskip\noindent\emph{Two grouped accuracies and signed slot probes at height 22}\par\smallskip
Change the exposure in \hyperref[src:Smaller-auxiliary]{Smaller-auxiliary} (SA) at \FitDisplay{U=10^{224},\quad U^{22}\le N\le10^{8100},\quad x=6,\quad
 v=\log N\le N^{.00085},\quad T=U^{-6}N/v,\qquad 4\le\alpha\le4.12.} The log check at \(10^{4928}\) is \(4.056<4928(.00085)\). Use its \(X,Y=10^{105}\), actual structural \(\eta,e,K\), surplus \(U^{-5}\), paired roles, and all earlier public and active tests, including Optional-slot, with \(a_A^{-1}<U^4\) on P. The ordinary slot, shadow slot and normal physical tags cost at most \(X\). Below, the link comparisons refer to the small precursor with \textbf{no extra slot}, not an ordinary pressure measurement. This is a conditional geometry estimate, not a scalar stop, degree estimate, matching or terminal threshold.

\subsubsection*{1. Relation counts and reads}

Keep the original-hub construction with \(q_0=3U^6v,\ B_0,D\le U^{10.139}v\) and \FitDisplay{(V_b,V,R_h)=(U^{6.25},U^{11.04},U^{11.02})N^{.0018}.} The two old caps dominate \(U^{.2}q_0v,U^{.2}B_0v\). We have \(K/T,B_0/N<U^{-11.84},\ e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\) and \FitDisplay{q_0+2U^{.2} q_0^2<U^{-9.74}N,\quad
 5V+q_0V_b<U^{-9.68}N,\quad V/N\le U^{-10.9204}.} In the quadratic pilot \(1000U^{20}N^{-8}<U^{-155}\). Use the \textbf{finite} \(v\le18651,\ h\le8.5\cdot10^{41}\), so \FitDisplay{q\le2h^2v,\quad L+3\le300<U^{.0112},\quad
 \ell+1\le16\cdot297\cdot h\cdot110+2,\quad
 603(\ell+1)<U^{.226},\quad100(L+1)q(\ell+1)<U^{.628}.} Keep all paired raw-read factors. Use \(U^{-10.966}\) as initial two-step host threshold, and the indexed thresholds and bounds \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-6.20},U^{-10.78},U^{-5}/D)N^{-.0002},\qquad
 (A_p,A,W)=(U^{6.442},U^{11.007},U^{5.244}D)N^{.00030}.} Then \(4U^{10.966}+A+2<R_h<V/10\), and \(A_pD/N<U^{-5.393}, W/N<U^{-6.591}, C_*/N<U^{-6.54}\), since \(6.442+10.139+.00115(22)-22=-5.3937\) and likewise \(-6.5917\) for \(W\); use \(C_*=10^3 XV/a_A+10W\) in P, omitting the reciprocal in S.

\subsubsection*{2. Ranges and tolerances}

Keep \hyperref[src:Early-directs]{Early-directs} (ED) §2 and its conditional true shadow-vector proof. An (A) denominator or the predecessor test for the positive link precursor with \(W_i=1\) has at most the multiplier \(2X\) before the direct factors, using the full three-direct upper at a predecessor. The last slot average in this link precursor has only the tested shadow and its deterministic weights, so \(100X\) suffices. Thus:

\begin{itemize}
\tightlist
\item
  On link lists the zero- or one-direct range is at most \(U^{.68}\), the two-direct range is at most \(U^{1.13}\), and there is exactly one nonraw factor in these anchor tests.
\item
  These products at fixed prescribed labels are retained even when an extra \textbf{fixed} normal or backup slot is present outside the predecessor average. For all remaining lists, including the final multi-slot averages and a nonmeeting primary with a normal physical term, use SA's \(U^{1.22}\) range when there are at most two direct factors.
\end{itemize}

Take per-exposure errors \(N^{-.0002}\) times \FitDisplay{U^{-9.91},\quad U^{-8.69},\quad U^{-9.87},\quad U^{-4.30},
 \quad U^{-9.742},\quad U^{-9.53}} for regular main, exceptional main, pure direct, backup, link lists and remaining nonpins respectively. Use the link tolerance on all three-direct numerators. The raw power without later reads is at most \(2(9.742+1.13)=21.744\) on link lists with at most two direct factors. The conditional raw three-direct calculation uses \(4X^2Y^3<U^{1.79}\) for the variance multiplier. At later exposures the one-, two-, three-direct link supports use \(8X^2Y^k\le U^{1.79}\), \(1\le k\le3\), while the ordinary squared supports (including zero directs) use SA's \(U^2\). The largest later squared power including reads is bounded by \FitDisplay{\max\{2(9.91+.564),2(8.69+1.94),2(9.87+.54),2(4.30+4),
        2(9.742)+1.79,2(9.53)+2\}+.628=21.902.} The later read-Hoeffding exponents are \(>N^{.999}/U^{21.94}>N^{.001}\): the squared support already includes the numerical factors in ED, and even \(10^6<U^{.027}\) covers the constant, split tolerances and paired doubling. The raw exponents have the same lower bound with the original oscillation constants.

Take \FitDisplay{\omega_{\rm link}=U^{-9.72},\qquad \omega_g=U^{-9.45}.} For the link slot and direct-star products use exact single-address predictions with no drift; two-sided omissions cost at most \(10^5U^{1.13}V/N<U^{-9.76}\). The three-direct numerator remains upper only. On other two-sided lists use \(R\le U^{1.22}\). The bias \(10^5 R U^{-10.966}\), drift \(800(L+1)R\epsilon_0\), and omission \(10^5 R V/N\) are less than \(U^{-9.72},U^{-9.53},U^{-9.67}\) respectively. The summed deviations and these terms fit the stated accuracies. The pure direct term keeps \(U^{-9.80}\) after its \(100UV/N\) cost; the backup and extra-tag tests keep \(.01\), since \(100U^4(K+20)V/N<U^{-2}\).

The bias and drift formulas with the respective main ranges \(R=U^{.564},U^{1.94}\) and omissions \(100R(K+20V)/N\) give local errors \(U^{-9.86},U^{-8.64}\). The SA special entrance and raw witness estimates persist with smaller \(W/N\). Thus \FitDisplay{K U^{-9.86}+3U^{-8.64}+U^{-5.20}<\bar K U^{-9.80},
 \qquad \tau_{\rm main}=U^{-9.80}.} All-order upper bounds use the local support, ordinary marginal approximations only singletons and adjacent pairs, and backup the full previous-label rule.

\subsubsection*{3. Pins, old images and final comparisons}

Use SA's three pin classes with errors \(U^{-5.19}, U^{-4.85}, U^{-4.43}\) times \(N^{-.0002}\). The raw and later exponents exceed \(N^{.999}/(U^{10.80}V)>N^{.003}\) and \(N^{.998}/(U^{11.36}D)>N^{.01}\), respectively, by \(2(4.85+.49)=10.68\) and SA's unchanged variance calculation. Their sums are below \(U^{-5.17},U^{-4.83},U^{-4.41}\). In Weighted-erasure retain \(d_*=U^{-10.5}N^{-.001}\), final threshold \(U^{-8.5}\): \(20qU^{.2} B_0/N<d_*/10,\ d_*N/D>N^{.03}\) and both chords still have exponent \(>N^{.0009}\). Initial omissions cost at most \(10^7U^{4.2} V/N<U^{-6.68}\) and actual old losses at most \(10^5 U U^{-8.50}\). The new entrant, mixed drift, grouped direct erasure and normalization inequalities of SA §3 all hold as stated. Thus use the same \((\rho_0,\rho_D,\rho_E)=(U^{-5.15},U^{-4.73},U^{-4.30})\), \(2X\rho_D+\rho_0<10^{-20}\eta\), and restored pin term \(<U^{-3.72}\). In a direct restoration use \(\omega_{\rm link}\) where required for unweighted charges.

For independent old smoothing use ED's variance with tolerance \(U^{-9.78}\), exponent \(>N/U^{21.8}>N^{.005}\). Retain the old preliminary \(U^{-7.65}\), final \(U^{-5.97}\) and \(3(T/N)V(V+R_h)/N<U^{-5.8},\ 3T|F|/N<U^{-5.40}\). Unweighted sparse fractions are below \(10U^{-10.90}\); the weighted fixed-ball bound \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-9.75}\) fits even the link tolerance. Use centered \(U^{-7.15}N\) in (T2) at the final scale, with \(14.30+2+6(.188)+4.12+6/224<.99(22)\). With the omission \(10^4(2X^3)W/N\) this fits \(U^{-5.90}\). The grouped and late-secondary exponents exceed \(N^{.02}\) by \(19.44+5/224,\ 14+2(.47)+12(.188)+4.13+6/224<.98(22)\), with the \textbf{true} \(Y,K\). The meeting term \(10^3 Y X^6 K/T<U^{-10.20}\) fits the final scale.

\subsubsection*{4. Both signs for the paired lower comparison}

Prelist also the deterministic subclasses and orientations in \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN) §2 and Old-primary §§2--3, with the normal slot \(G_i(z)\) in the fixed-primary test. Use the paired mask only off mates in a tested normal pair, since normal pairs at mates are suppressed. This adds tests with one specified label and boundedly many structural restrictions to the same lists. No late choice of a structural array is made.

\begin{itemize}
\tightlist
\item
  On an oriented internal edge test use the signed two-label weight at its adjacent positions and both orders. Only a nonmeeting new primary is averaged with an ordinary physical multiplier. Its extra incoming factor is at most one direct. The transition coefficient is the same normalized ideal one- or two-site function. The fixed normal slot product \(G_i(y)G_i(z)\) is evaluated in the final guest comparison at distinct nonmate sites, thus with SA's paired law. At an old primary use the single public normal edge against the deterministic coefficient before drawing the old position. At a free-pin primary the extra physical multiplier occurs only at a fixed first position; it has the slot guard of Role-local §1, item 2.
\item
  At the fixed primary label omit all meetings and also the direct children of two-direct meetings on the \textbf{lower} side by Side-exits §2, and all bridges by RN §2 at their stated ideal costs. In the remaining predecessor test even the conditional numerator has at most two direct factors (including the queried one). Thus for signed averages one never uses the one-sided three-direct upper as a lower bound. Keep the optional \(G_i(z)\) outside the predecessor average and include the actual final two-slot law at \(y,z\), and the public single-slot test for the old-primary contribution. For the incoming free-pin comparison use the original mixed pin test at \(y,z\) outside \(Q_0,Q_1\). On the \(Q_1\)-forbidden portion do \textbf{not} claim a mixed average; charge the loss as below. A direct on an earlier pin uses the true restored raw factor and the separate aggregated and injection losses in Indexed-drift §2, for either sign.
\item
  For the additional raw upper probes in the backup calculation, predeclare all one-to-three companions \(Q(z_j,u)\) or \(Q(z_j,\bar u)\) at the real, nonrepeated addresses, against the physical backup subcolors on up to three prescribed edges incident at \(u\). Here \(\bar u\) is the mate, not a new independent slot. Off the fixed names and their mates these independent physical requirements within a term have the product expectation when the physical addresses are distinct. Group both candidates of a pair, paying a factor two for the squared range as in Mate-pilots; different indices use disjoint physical addresses. Coincident addresses, singleton and omitted indices must be treated separately by the caller. In particular this is a \textbf{raw} qualification, not any independence claim on realized backup choices. The original Optional-slot tests apply independently of these probes.
\item
  In the signed calculation pay the added erased-role loss only once in the integrated estimate, not by asserting a pointwise lower bound after a veto. At a missing first slot sum the majorants in Role-local §1, item 3 over one label at the other fixed, or over guests at a fixed label. They have sums bounded by \(100W\), by the actual unary and per-guest estimates. For a missing primary physical pair allow at most \(W\) partners through a host. In the internal-edge comparison the first-position incidence degree is included in the basic mass, and summing over the other prescribed label costs at most the same \(2UX^6\) two-position multiplier. Use the centered and positive-majorant rules at the actual times of the earlier pins and the later secondary; no signed averaging is performed on a suppressed address. These are just the two orientations of the Role-local and Indexed-drift losses with the original \(Q_0\) costs and the separate comparison-only discard. Consequently the extra integrated charge in Indexed-drift §3 is bounded by \FitDisplay{\frac{10^7}{N}\left(10^3 U^6 V+10^3 X V/a_A +20UX^6 W\right)
       <U^{-4.40}.} Here the three exponents before numerical constants are at most \(-4.9204,-6.7324,-4.463\), respectively. This is \textbf{only} the geometric/extra suppression part of the row deficit. The actual signed primary, internal and degree estimates through the stopped placements, and the final lower and marked calculations, require their separate proofs. \(\square\)
\end{itemize}
\subsection{A Single Test in the Ordinary Matching}\label{src:Single-observable}
\noindent\emph{Archival source: }\nolinkurl{proof/Single-observable.md}\par\smallskip\noindent\emph{Single-observable atom matching}\par\smallskip
This supplement affects \textbf{only} the common S and P bulk call of \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} (PN), not either path call or the triangle call. It keeps the edge weights, matching algorithm, number and accuracy of the tests, and rank, and exploits the fact that every summand of a monitored test in \hyperref[src:Atom-bulk]{Atom-bulk} §7 and (P3) is an observable on a \textbf{single token}, not a product of several observables. For a marked position the value can depend on the incident hyperedge selecting that position. A raw mask multiplier is a known number before this call and is not a second matching observable.

\subsubsection*{1. Numerical specialization of PN}

Keep the hypotheses, parameters \(B,C,\alpha\), notation and proof of PN, with the additional restriction just stated. Replace only \FitDisplay{L_0=2C^2,\qquad M=100 B^3(3C+3)^2} before computing all later quantities from the same formulas. In the potential calculation each changed vertex affects at most \(C\) terms of values in \([-C,C]\); a potential is a convex combination of such values, so \(L_0\) bounds the resulting total change at one vertex. This holds both for the two-stage exposure and for the final conversion to the uncovered value. A proposal changes at most \(B^2+2B\) vertices as before. The drift of a single term is at most \(12B(C+1)\lambda(\beta+\xi+\lambda)\) by the one-observable computation in PN. No product expansion is needed; multiplying by \(CN\) gives at most \(MN\lambda(\beta+\xi+\lambda+b_\star)\). All active-sum, variance, support and probability estimates therefore hold unchanged. In particular \(A,\lambda,J,F,\kappa_{\rm PN},N_{\rm PN}\) in later applications must be recomputed; retaining the old inflation \(F\) while reducing the cutoff would not be valid.

\subsubsection*{2. Inversion}

Use \hyperref[src:Separate-shadow]{Separate-shadow} (SS), both S and P, including its own \(U,X,\eta,\omega,K,\nu\). For the ordinary matching apply §1. A sufficient bulk threshold, replacing SS §5, is \FitDisplay{N\ge\lceil\exp(U^{t+1})\rceil,
                 \qquad \log\Pi\le U^{10.3},\quad\text{(SO)}} where the second estimate is a conclusion and \(\Pi\) is the expression in \hyperref[src:Path-AB]{Path-AB}. Use \(t=15\) with \hyperref[src:Short-separators]{Short-separators}. Equally one can use \textbf{\(t=10\)} when the structural lemma supplies a multiplicity cap \(D\) with \FitDisplay{D\le 10^6 K^3\, 2^{\,10^6 U^{10}}\log N/\xi\quad\text{(7)}} and the same charge and geometry inputs. In (7) \(\xi\) denotes the bulk input computed from the revised PN constants. The alternative must supply the separator conclusions, not merely (7).

Indeed the PN numerical inputs satisfy \(B,C\le U^{10.01},\ \alpha\ge U^{-75}\). Thus \(L_0\le U^{21},L\le U^{42},M\le U^{51}\). The updated parameters satisfy \FitDisplay{\begin{gathered}
 A\le120\log U,\qquad 1/\lambda\le U^{127},\quad
 J_{\rm PN}\le U^{128},\quad 1/r_{\rm PN}\le U^{257},\\
 a_\star\le U^{11},\qquad 1/\nu_{\rm PN}\le U^{225},\quad
 V_1\le U^{116},\quad H_0\le U^{568},\quad N_{\rm PN}\le U^{1160},\\
 \log F_{\rm PN}\le2B(A+1)\le U^{10.1},\qquad
 \log(1/\kappa_{\rm PN}),\ \log(1/\xi),\ \log\Pi\le U^{10.3}.
 \end{gathered}} Here \(-\log s_{\rm PN}\le 2\lambda\), \(J_{\rm PN}\lambda\le A+1\), and for example the last candidate in the reciprocal pair bound costs at most \(3\log F_{\rm PN}+10^4\log U\) on the log scale, with all polynomial factors included. The same support bound \(\xi\le1/(200(K+1)^4U^{12})\) holds by the new minimum. In particular \(\Pi^{20}\le N\).

Returning to SS, write \(u=\log N\). Either the short depth \(J\le5\cdot10^5 U^{15}\) or (7) at \(t=10\) now gives \(\log(UM)\le U^{t+.4}+\log u\), with \(M\) now the occurrence cap. The locality bounds \(\log R\le U^{.12}(U^{t+.4}+\log u)\) and the sufficient test \(u\ge U^{.2}(U^{t+.4}+\log u)\) of SS §5 apply without change: \(40K\log U\le U^{10.1}\), even for \(t=10\). This proves (SO) for all larger \(N\), including (Q). The other path and leaf conditions remain separate. \(\square\)
\subsection{A Sliding Threshold for Original Hubs}\label{src:Sliding-hubs}
\noindent\emph{Archival source: }\nolinkurl{proof/Sliding-hubs.md}\par\smallskip\noindent\emph{A sliding threshold for original hubs}\par\smallskip
This note extends only the public and geometric conclusions of \hyperref[src:Quadratic-pilot]{Quadratic-pilot} (QP), including RG's two relation rules and raw subcolor hypothesis. Keep its separate stock hypotheses, \(K=\lceil100U^5\rceil,\eta=U^{-5}, e=\eta/1000\), and take \FitDisplay{U\ge 10^{235},\quad 100\log U<h\le X\le U^{.188},
 \qquad 13\le x\le18,\quad r=x+30,\quad N\ge U^r,\quad
 T=U^{-x}N/v,\quad v=\log N .} The actual link cap may be any \(\lfloor T/(U^z K^2)\rfloor,\ 1\le z\le4.8\). Use QP's public tolerances (and, as before, \textbf{not} \(\omega_{\rm g}\) as a requirement for every basic stopped array). This result is conditional on the separate scalar, pressure, matching and terminal estimates.

\subsubsection*{1. Old sites}

Use \hyperref[src:Original-hubs]{Original-hubs} (OH), not the old dyadic degree rule. In particular drop the auxiliary inequality \(40K^2T<\eta N/10\); it need not hold. Here is the scope of this change.

\begin{itemize}
\tightlist
\item
  Its original purpose in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} §2 was to charge the two extra old marks of the P parity step as part of a bound on the \textbf{whole} old atom incidence via \(|B_i|KT_i\). This is not the bound used with original hubs. \hyperref[src:Old-primary]{Old-primary} (OP) averages ordinary atom roles at \textbf{all} old nonhubs, including the additional marks. They are not charged to a small exceptional-primary class. At those sites \(B(v)\le T\) unless designated a hub. The \(3T\) basic bound at nonhubs uses distinct first neighbors and the atom order cap \(K\), not the discarded inequality.
\item
  Explicitly \(e^2 T>4K^2\) and \(q_0=3N/T\) accommodates the parity parents. In the hull of sites \(B(v)>T\), each incident hull direction costs at most \(K\) and the off-hull branches are disjoint between sites. With \(a\) such marks the total of their \(B\)'s is at most \(N+2Ka\) by the hull degree sum (contract unmarked degree-two sites). Thus \(a\le N/(T-2K)\) and \(a+2\le q_0\); the same bound is immediate with zero or one mark. These are deterministic counts before cropping. The \hyperref[src:Side-exits]{Side-exits} paired scan, the two extra parity parents, and meetings are consequently covered by the same \(7N/(eT)\) total old positions and \(2q_0\) meetings. In particular the meetings have total mass \(\sum B(v)\le2q_0eT=6eN\) per guest; this is the structural exception, not a claim about all old positions.
\item
  Old nonhub \textbf{links} to new anchors still use the \hyperref[src:Late-secondary]{Late-secondary} cuts and OP. There are at most two per incident new-component attachment count in OP, charged by the number of new anchors, bounded there by \(4N/K+4q_0\) after size marks, meetings and branching closure. In particular \(4q_0\ll N/K\) here. Old occurrences, original hull and played degrees are subject to the actual stops below. No old-to-old edge or ordinary role is deleted by changing the numerical threshold.
\end{itemize}

Here \(v\le N^{.00045}\) already at \(10^{10105}\), and \(40K^2/N<e^2 T/N\). Use \FitDisplay{B_0=7N/(eT)\le U^{x+5.017}v,\quad
 D=\lceil100K v U^x\rceil\le U^{x+5.018}v,\qquad
 V_b=U^{x+.25}N^{.0009},\quad V=U^{x+5.25}N^{.0009}.} We have \(B_0\le D,\ B_0<N/(10K),\ q_0<eD,\ D(q_0+2)<N\), so the free-pin check \(T/K-q_0-2\ge2N/D\) holds. The two occupancy stages fit \(V_b,V\), since \(v^2\le N^{.0009}\). The sorted losses satisfy \(q_0+2U^{.2}q_0^2<\omega_{\rm g}N/10\); the rejection test \(5V+q_0V_b<U^{-11.68}N\) holds by \FitDisplay{x+.25+.00135(x+30)+\log_U3-30
       \le -11.75+.0648+\log_{10^{235}}3<-11.683 .}

\subsubsection*{2. QP substitutions}

Keep QP's pilot \(q\), both thresholds \(\varepsilon_j\), and all its local test tolerances. Now \(100(L+1)q(\ell+1)\le U^{.64}N^{.00052}\), since \(16\cdot10^6(\log U)^3<U^{.067}\) and \(1.15\cdot .00045<.00052\). Keep \(L+3\le U^{.03}N^{.0001}\). Take \FitDisplay{A=U^{14.23}N^{.0008},\qquad W=U^{10.67}DN^{.001},
                        \qquad R_h=U^{16.3}N^{.0009}.} These still fit three times the read bound divided by the relevant thresholds for the additions, and the \(4U^{15.4}\) initial host-host contribution. The controlling quantities are \FitDisplay{\begin{aligned}
 W/N &\le U^{10.67+5.018+.00145r-30}<U^{-14.242},\\
 AD/N&\le U^{14.23+5.018+.00125r-30}\le U^{-10.692},\\
 V^2/N&=U^{x-19.5}N^{.0018} U^r/N\le U^{-1.413}.
 \end{aligned}} The last line uses the maximum at \(N=U^r\), then \(x=18\). Since \(V\) is at least \(U^{18.25}N^{.0009}\), the initial bipartite adjacency and all smaller-relation degrees continue to fit their per-name caps.

Use the same nonpin, raw pin, and later pin failure exponents: \(N^{.998}/U^{33}>N^{.02}\), \(N^{.999}/(U^{24}V)>N^{.01}\) and \(N^{.998}/(U^{24.5}D)>N^{.006}\). For the latter two use \(.75>.0119r\) and \(.482>.00845r\). QP's \(d_*=U^{-20}N^{-.001}\) and final \(U^{-18}\) erasure thresholds work throughout, by \(20q U^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.08}\). The additional deterministic pin charge is at most \(10^5U^{1.1}(U^{-18}+AD/N)<U^{-9.57}\); the initial charge \(10^7U^{12.2}V/N\) is below \(U^{-12}\). With \(100X^3\le U^{.573}\) the nonterminal drift is \(<U^{-9.399}\). This retains \(\rho_{\rm pin}=U^{-9.38}\) with the remaining errors.

For the regular and exceptional message steps the respective local omission costs \(100R[W+(K+20)V]/N\) are below \(U^{-13.66},U^{-12.28}\), and uniform backup still pays less than \(U^{-15}\). Other nonpins pay \(10^5(U^{3.61}V+U^2 W)/N<U^{-12.21}\) and pure direct means use only \(100UV/N\). In QP's drift calculation the extra factor \(800\) has \(\log_U800<.01236\); hence the \(R\le U^2\) loss is below \(U^{-11.527}\), and the regular and exceptional losses below \(U^{-12.96},U^{-11.58}\). These retain QP's precision, including the allocation of at most three exceptional steps. The unrestricted grouped exponent \(N/(10^5U^{23})\) is above \(N^{.46}\); the LS centered exponent is above \(N^{.4}\) by \(.6\cdot43>14+2+2.4+5+6/235\). The independent old-label comparison at \(U^{-17}\) retains exponent \(N/U^{40}\) and final loss \(<U^{-9}\), using the same branch-stage bound as in QP.

\subsubsection*{3. Saturation, integrated and parity estimates}

Since \(K/T,B_0/N<U^{-24}\) and \(T/(U^zK^2)>2\), the maximum fraction lost to saturated partners at a placement is \FitDisplay{8 U^zK^2/T < U^{-19.95+z}\le U^{-15.15}.} Indeed \(8\cdot101^2 v\,U^{-20}\le U^{-20+.021+.00045r}\) at the lower endpoint and the ratio \(v/N\) decreases thereafter. Use the actual incidence cap in \hyperref[src:Global-links]{Global-links}, with the increased denominator and the same margin for the integer floor. Even the maximum displayed fraction fits \(U^{-15},\zeta/Y,10\zeta/Y^2\) and leaves the earlier cardinality stop intact. The separate fixed-ball compensator \FitDisplay{400 X U^2 [10^6(R_h+1)v+100(V+1)+8NU^z K^2/T]/N} is now below \(U^{-12.9}\), still \(<\omega_{\rm g}/100\). This is not the number of omitted labels: the actual per-step geometric fraction is at most \(10(V+1)/N+8U^zK^2/T<U^{-15}\) before the distinct adaptive occupations.

Keep OP's geometric checks with \(3T|F|<U^{-12}N\) for \(|F|\le U\), and \(3(T/N)V(V+R_h)/N<U^{-19}\) since \(V^2/N\le U^{x-19.5+.0018r}\). These are sufficient for the preliminary old-hit terms; controlled basic and grouped accuracies remain separate. We have \(C_*<U^{-14.22}N\) from \(10^3 UV/a_A+10W\). Thus \(10^7U^6 C_*/N<U^{-8.18}\) and \(10^4(2UX^6)W/N<\omega_{\rm g}/100\). In (DE) use \(4V,4V,800V^2,V,4V\) as in QP. The checks follow from \(1604V^2<p_-\delta_-N/1000,\ 400Vv<cN\) and \FitDisplay{.5091(x+30)>x+5.25+1+5/235} for the two parity tails. The remaining Hall comparisons are the same with smaller or equal arguments than QP after division by \(N\). This proves the stated geometric obligations only. \(\square\)
\subsection{Direct Path-size Comparison for Smaller Stocks}\label{src:Small-paths}
\noindent\emph{Archival source: }\nolinkurl{proof/Small-paths.md}\par\smallskip\noindent\emph{Direct path-size comparison for smaller stocks}\par\smallskip
This is a stand-alone replacement for the \textbf{nonbulk} path sizes in \hyperref[src:Sequential-paths]{Sequential-paths} (SP), not a change in its assignment laws, error windows or the upstream bulk assumptions. In particular the \(B_*^{20}\) check and any finite restriction for the source of the stock are separate. Fix \(96\le t\le537\); take \(\theta=10^{-t}\), order \(l=4\) with \hyperref[src:Total-order]{Total-order}, half the upper endpoints as lower endpoints, and the following decimal reciprocal exponents (an entry \(e\) denotes \(10^{-e}\)): \FitDisplay{\begin{array}{c|cccc}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}\\\hline
 e&t+4&2t+11&2t+16&9t+67\\
\end{array}
\qquad
\begin{array}{c|cccccc}
 &\mu_F=\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 e&18t+144&18t+170&18t+210&18t+196&18t+164&34t+312
\end{array}} Use \(d=\lambda_-\sigma_{0,-},\ \gamma_F=10^{-40}d,\ s=\sqrt d\) as in \hyperref[src:Relative-G]{Relative-G}. Conditional on the same interface hypotheses, a sufficient \textbf{size} for these comparisons is \FitDisplay{u=t+17,\qquad m=N-1\ge10^{7400u}.\quad\text{(SP2)}} For example the exponent is \(4\,099\,600\) at \(t=537\). Nothing here supplies a new \(\theta\) from the small-core case.

\subsubsection*{1. Support and entrance}

Use \hyperref[src:Relative-pressure]{Relative-pressure} with \(k_D=5,\ k_E=8\), except that we use SP instead of scaled reserves, and replace the support parameter in \hyperref[src:Tuned-D]{Tuned-D}, including (TD-size), by \FitDisplay{\zeta_D=(\sigma_{1,-}/10)^{40}.} Here \(\sigma_{1,-}\) is below each of \(\lambda_-^2,\delta_-/2,\lambda_-/2,\sigma_{0,-}/2\). In the indexed tests Tuned-D §1 charges at most \(2k_D+2k_D+3k_D=35\) factors of at least \(\sigma_{1,-}/2\), apart from an outside factor of at least \(N/3\). The guest tests charge at most \(6k_D=30\) old statuses or group, terminal and anchor factors. More explicitly, on the retained list even the full two-site old status enumeration uses at most eight statuses, four additional inclusion/exclusion factors and one group factor. A positive single-star test has at least \(\sigma_{1,-}N/8\) anchor sites before its density and survival factors. With at most four additional vacancy factors each at least \(10^{-8}\), all positive targets are still above \(2\zeta_D N\). The small errors in moving between full and active counts, the \(O(\sqrt N)\) changes and the falling-factorial comparison in Tuned-D §2 retain their proofs: for the last comparison all three denominators \(R,M-R,M\) there are at least \(\min(\lambda_-/2,\delta_-^2/5)N\), and at most \(3k_D\) sites are fixed. The same additive \(N^{.9}\) deviation estimates under (TD-size) suffice. This substitution uses the actual list; it makes no assertion for a larger independent collection of markers.

In either call \(\tau\ge10^{-4u},\ Q\le10^{41u}\); in E keep \(\zeta_E=\min(\tau^{80},\sigma_{1,-}\tau/100)\ge10^{-320u}\). As \(\sigma_{1,-}/10\ge10^{-9u}\), both support parameters are at least \(10^{-360u}\). Now (TD-size) needs a decimal exponent on \(N\) at most \(10(20+18u+720u)<7400u\). The size bounds \(N^{.4}\ge2/\sigma_{1,-}\), \(k/(\tau^3m)\le h\), and (RP-size) follow directly, the last needing at most \(50(6+4u+18u)\) in the exponent.

\subsubsection*{2. Matching and repairs}

Keep the SP definitions of repair reserve \(\sigma\), prescription cost \(L\), matching tolerance \(\mu_{\rm path}\), and truncated support \(\zeta'\). They give \FitDisplay{\sigma=10^{-40}h\ge10^{-18u},\quad L=4(\tau\sigma)^{-3}\le10^{67u},
 \qquad \mu_{\rm path}=10^{-16}\sigma/L^2\ge10^{-153u},
 \qquad \zeta'=\sigma\zeta/100\ge10^{-379u}.} In particular each of \(\sigma^2m/(8kQ),(\tau\sigma)^3m/20,\sigma\zeta'm/2\) exceeds \(200\log m\), covering the mass, reserve, level-set and repair failure sums. All steps of SP §§1--3 other than their earlier numerical comparison are unchanged.

Use \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} with \(B=14,C=260,\alpha=\mu_{\rm path}\). The following upper bounds are \textbf{decimal logarithms}. As \(L_0,L_{\rm PN},M_{\rm PN},V_1<10^{250}\) and in fact \(L_0<10^{37}\), substitution gives \FitDisplay{A/\log 10\le154u,\quad
 \log_{10}(1/\lambda_{\rm PN})\le157u,\quad
 \log_{10}J\le158u,\quad \log_{10}(1/r_{\rm PN})\le316u,
 \qquad a_\star\le10^7 .} Also \(\log_{10}(1/\nu_{\rm PN})\le312u,\ \log_{10}H_0\le630u\). Since \(-\log s_{\rm PN}\le1.01\lambda_{\rm PN}\), \FitDisplay{\log_{10}F\le1.01\cdot13(154u+1)<2023u,\quad
 \log_{10}B_0\le2024u,\quad \log_{10}V_0\le4047u .} The reciprocal maximum defining \(1/\kappa_{\rm PN}\) then has decimal logarithm at most \(6750u\); e.g.~the final term costs at most \(2023u+8+4047u+1+632u\). Use \(\log m\le m^{.01}\) instead of \(\sqrt m\). Then \(m^{.99}\ge 8Q/\kappa_{\rm PN}\), paying the pair comparison with room. Finally \((4a_\star H_0/\zeta')^2\le10^{2020u}\) covers the ordinary and localized test thresholds.

\subsubsection*{3. Other comparisons}

In \hyperref[src:Tuned-AB]{Tuned-AB} we have \(p_-\ge10^{-4u}, \delta_-\ge10^{-u}\), hence \(b_*\ge10^{-98u}\). The exponent for (TA-size) is at most \(10(20+34u+18u+98u)\). In \hyperref[src:Stage-F]{Stage-F} \(B=(2d)^8\delta_-^8\lambda_-^4\ge10^{-48u}\) and \(\gamma_F\ge10^{-5u}\). Thus (F1) and the extra size from \hyperref[src:Crossing-F]{Crossing-F} fit \(10^{110u}\). Finally \(10^{-2u}\le s\le10^{-32}\), so the SP §4 terminal requirement \(N\ge2s^{-2100}+2\) fits \(10^{4201u}\). The projection, absorption and exact quota checks there are unchanged. This proves (SP2) with the stated separate bulk and stock requirements. \(\square\)
\subsection{A Smaller True Auxiliary Reciprocal at Height 23}\label{src:Smaller-auxiliary}
\noindent\emph{Archival source: }\nolinkurl{proof/Smaller-auxiliary.md}\par\smallskip\noindent\emph{A smaller true auxiliary reciprocal at height 23}\par\smallskip
This is a substitution into \hyperref[src:Early-directs]{Early-directs} (ED), with its exposure, fixed support assumptions and actual two probabilities of the optional-slot test. It does not itself assert the scalar, matching or either terminal calibration. Take \FitDisplay{U=10^{224},\quad x=7,\quad N\ge U^{23},\quad
 v=\log N\le N^{.0008},\quad 4.27\le\alpha\le4.29,\quad
 X=8.5\cdot10^{41},\quad Y=10^{105}.} The log check at \(10^{5152}\) is \(4.075<5152(.0008)\). Require the true direct, secondary and backup physical subcolor reciprocals \(Y\) on both branches, keeping the structural envelope \(X^4\) distinct from this actual bound; \(2X^5<Y^2\) and \(3/Y\ll p_-,\chi\). Keep the surplus \(U^{-5}\), the paired raw rules, and \(a_A^{-1}<U^4\) on P.

\subsubsection*{1. Counts and relations}

Use \(B_0,D\le U^{11.309}v,\ q_0=3U^7v\) and \FitDisplay{(V_b,V,R_h)=(U^{7.25},U^{11.60},U^{11.565})N^{.0017}.} They cover the same \(U^{.2}q_0v,U^{.2}B_0v\) controls as ED. Then \(K/T,B_0/N<U^{-11.66},\ e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\), and \FitDisplay{q_0+2U^{.2}q_0^2<U^{-8.74}N,\quad
 5V+q_0 V_b<U^{-8.68}N,\quad V/N\le U^{-11.3609}.} Use ED's unchanged bounds for \(L,\ell\), pilot and read lengths with \(1000U^{20}N^{-8}<U^{-163}\). Use \(U^{-11.54}\) in the initial two-step host test and put \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-6.20},U^{-11.30},U^{-5}/D)N^{-.0002},
 \qquad(A_p,A,W)=(U^{6.442},U^{11.543},U^{5.244}D)N^{.00030}.} The same indexed row bound gives \(4U^{11.54}+A+2<R_h<V/10\). Thus \(A_pD/N<U^{-5.223},\ W/N<U^{-6.421},\ C_*/N<U^{-6.38}\), using \(6.442+11.309+.0011(23)-23=-5.2237\) and similarly \(-6.4217\) for \(W\).

\subsubsection*{2. Nonpin and message estimates}

In ED §2 the raw ranges except for the separately conditioned three-direct test are \(\le U^{1.22}\), since \(2X^4Y<U^{1.22},\ 2XY^2<U^{1.13}\). In the exceptional three-direct test still condition on the true shadow-mean vector; \(4X^2Y^3<U^{1.79}\) and \(2XY^3<U^{1.60}\). The later squared ranges sum to at most \(U^{2}/N\), as \(8X^8Y,8X^2Y^2,8X^2Y^3<U^2\). Use the same stages and the following tolerances times \(N^{-.0002}\) for regular, exceptional, pure direct, backup and remaining nonpin respectively: \FitDisplay{U^{-10.30},\quad U^{-9.09},\quad U^{-10.30},\quad U^{-4.30},\quad U^{-10.08}.} Then the raw squared power for the remaining lists is at most \(2(10.08+1.22)=22.60\), and \FitDisplay{\max\{2(10.30+.564),2(9.09+1.94),2(10.30+.54),
           2(4.30+4),2(10.08)+2\}+.64=22.80.} With the same paired doubling and division of tolerance in the raw three-direct argument, the exponents exceed \(N^{.998}/U^{22.89}>N^{.002}\).

Use \(\omega_g=U^{-10.02}\). On two-sided remaining lists the bias \(10^5 R U^{-11.54}\), drift \(800(L+1)R\epsilon_0\), and omission \(10^5 R V/N\), for \(R\le U^{1.22}\), are below \(U^{-10.29},U^{-10.037},U^{-10.11}\) respectively. Retain the one-sided extension for the three-direct comparison with only one nonraw predictor. The pure direct precision is \(U^{-10.20}\), by \(100UV/N<U^{-10.35}\). The backup and extra-tag tests retain \(.01\), since \(100U^4(K+20)V/N<U^{-3}\).

For main messages at ranges \(U^{.564},U^{1.94}\) the same bias and drift bounds with their respective ranges and omissions \(100R(K+20V)/N\) give local errors \(U^{-10.23},U^{-9.02}\). At the unique entrance the special term \(800(L+1)U^{.94}\epsilon_p+100U^{.94}W/N\) is below \(U^{-5.20}\). The raw terminal first-row and witness tests retain \(<U^{-6.15}\) drift. Hence \FitDisplay{KU^{-10.23}+3U^{-9.02}+U^{-5.20}<\bar K U^{-10.10}.} Use \(\tau_{\rm main}=U^{-10.10}\) with the previously stated single and adjacent approximations and all-order upper.

\subsubsection*{3. Pin estimates}

In ED §4 use the three tolerances \(U^{-5.21},U^{-4.93},U^{-4.43}\), each times \(N^{-.0002}\). The raw direct range \(5Y\) fits \(U^{.49}\); keep \(U^{.60}\) for the others with modifiers and \(U^{.1}\) when stripped. The raw and later exponents exceed \FitDisplay{N^{.999}/(U^{10.94}V)>N^{.01},\qquad
 N^{.998}/(U^{11.36}D)>N^{.01},} since \(2(4.93+.49)=10.84\) and \(\max(10.42+.20,9.86+.62,8.86+1.43)+.64=11.26\). The auxiliary stops and summed errors \(U^{-5.17},U^{-4.89},U^{-4.39}\) follow just as in ED. Take \(d_*=U^{-10.50}N^{-.001}\), final thresholds \(U^{-8.50}\) in Weighted-erasure. Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.03}\), and both chords have exponent \(>N^{.0009}\). Initial omissions and old losses cost at most \(10^7U^{4.2}V/N<U^{-7.12}\) and \(10^5 U U^{-8.50}\), respectively.

Use \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-5.15},U^{-4.73},U^{-4.30}).} Indeed the new entrance erasures cost at most \(10^5 A_pD/N<U^{-5.20}\) before the normal modifier \(U^{.574}\); the direct test has the aggregated \(400A_pD/N\) charge. The mixed drift \(800(L+1)U^{.5732} D\epsilon_1<U^{-4.38}\) and normalization cost \(10^3X^2\rho_0<U^{-4.76}\) fit. The absolute stripped, optional and restored conclusions use \FitDisplay{2\rho_0<U^{-5},\qquad
 2X\rho_D+\rho_0<10^{-20}\eta,\qquad
 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-3.72}.}

\subsubsection*{4. Final checks}

In the independent old comparison use ED's variance and threshold \(U^{-10.12}\) with exponent \(>N/U^{22.50}>N^{.02}\). Keep the old preliminary \(U^{-7.65}\) and the final \(U^{-5.97}\) using its last display with \(U^{-10.12},2U^{-10.20}\) in place of the last two terms. Further \(3(T/N)V(V+R_h)/N<U^{-6.70}\), \(3T|F|/N<U^{-6.40}\). The unweighted sparse fraction is below \(10U^{-11.35}\) and the fixed-ball bound \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-10.20}\).

Use centered \(U^{-7.40}N\) for (T2), since \(14.80+2+6(.188)+4.29+6/224<.98(23)\); together with \(10^4(2X^3)W/N\) this fits \(U^{-5.78}\). Use the actual \(K\) for the grouped and late-secondary exponents \(>N^{.01}\), as \(20.04+5/224,\ 14+2+12(.188)+4.30+6/224<.99(23)\). The meeting allowance \(10^3 Y X^6 K/T<U^{-10.05}\) uses the true \(Y\). All counts refer to the same exposed lists and to the first failures, not to assignments conditioned to survive. \(\square\)
\subsection{Floor for the Actual Matching and Exposure Estimates}\label{src:Smaller-floor}
\noindent\emph{Archival source: }\nolinkurl{proof/Smaller-floor.md}\par\smallskip\noindent\emph{Floor for the actual matching and exposure estimates}\par\smallskip
This checks the \textbf{bulk only}, with the substitutions of \hyperref[src:Mass-exits]{Mass-exits} (ME), \hyperref[src:Pair-moments]{Pair-moments} (PM), and optionally \hyperref[src:Side-exits]{Side-exits}. Keep the branch-specific tolerances, supplies, margins and size requirements as separate hypotheses. For this combination one may replace the numerical floor \(U\ge10^{1100}\) and the bounds \(h,X\le U^{1/8}\) by \FitDisplay{U\ge10^{650},\qquad 100\log U\le h\le X\le U^{1/6},
 \quad \log h\ge100,\qquad h=200/\kappa_{\rm branch}.} Take \(x=73,\ \xi=U^{-73},\ \omega=U^{-26},\ \eta=b=U^{-5},\ \zeta=10^4\eta,\ K=\lceil100U^{10}\rceil,\ N\ge U^{260}\). Keep the inverse-scale requirements of the geometric checks including the \(U^{20}\) allowances, \(p_-\delta_-\ge U^{-30}\) in P and the physical-loss, auxiliary and endpoint-precision tests. The numerical substitutions do not make the superseded large-order bounds of \hyperref[src:Stock-family]{Stock-family} part of this argument.

\subsubsection*{1. Scalar and matching checks}

Here \(U^{.01}\ge10^{6.5}\) and \(22\log U+1<U^{.01}\); indeed the left-to-right ratio is decreasing in this range. The stronger \(10^4\log U<U^{.01}\) and \(101^4<U^{.01}\) in the original Stock-family §3 calculation were for \textbf{its} \(U^{-74}\)-scale nibble and are not needed in PM. We have \FitDisplay{K\le101U^{10},\qquad 2K+2\le U^{10.01},
 \quad\log N\le N^{.0001},\quad N^{.008}>10^6\log N ,} already for \(N\ge U^{165}\). The logarithmic comparisons hold at equality and improve thereafter.

For PM, \(J\lambda\le22\log U+1\) and \(s^{-J}\le U^{22.05}\) follow using \(1+\beta\le1+U^{-21.5}\) and \(-\log s\le(1-s)/s\). In PM §1 the initial inequalities with \(N^{-.48d},N^{-.8},N^{-.6}\), even at \(N=U^{165}\), have spare powers of \(U\) before the factor \(\log N\) of at least \(9.4,13,2\) respectively; e.g.~\(165\cdot .48d-89-30d\ge9.4\) for \(d\ge2\). The factors \(2^8,\log N\) are absorbed, and the two restricted cases use \(165\cdot .2=33>30,\ 165\cdot.14>15\). The bounds on \(J\lambda, B=2K+2\) give \FitDisplay{2BU^{22.05}\le2U^{32.06},\qquad
 (J\lambda)16BU^{22.05}\le16U^{32.07},\qquad
 (J\lambda)4B^2\bar b\le4U^{-24.97}/\log N .} They imply the PM exponent stated there, since the remaining numerical factors fit \(U^{.1}\). At the smaller floor the high-order union still uses \(165\cdot.259-32.2>10.01\); \(N^{.001}\) covers the logarithm. One-token drift and variance satisfy the original \(4B^2(J\lambda)\bar b<\beta/16\) and \(U^{.1}\bar b\) tests; \(256+64B^2 U^{-21}<300\). In PM §3 the variance bound follows from \(8 U^{-32}U^{10.01}U^{60.2}<U^{38.3}\), and \(N U^{-149}\ge N^{.09}\). Its tolerances, the probability ceiling \(J\lambda U^5+2U^4\le U^6\), and \hyperref[src:Split-rates]{Split-rates}'s drift \(2(22\log U+1)(3U^{-21.5}+8BU^{-32})<U^{-21}/10\) all hold at this floor. This leaves the same matching and backup budgets, not the older size test or its larger power of \(U\).

\subsubsection*{2. Exposure and branch dependence}

In the thinned pilot, with \(L=\lceil3\log_2 h\rceil,\ q=2^L,\ \ell=\lceil16Lh\log(16Lh)\rceil\), we still have \FitDisplay{L\le4.34\log h,\quad L+3\le U^{.1},\quad q\le2h^3,\quad
 \ell\le76h(\log h)^2,\quad
 100(L+1)q(\ell+1)\le10^5h^4(\log h)^3\le U .} For the last inequality use \(10^5(\log U)^3<U^{1/3}\), increasing in slack. The clipped-pilot error \(e^{-8h}\le U^{-800}\) is unchanged. The overloaded prefix uses \(4/\kappa\le X\ll U^{31}D\), \(100/\kappa^3\le U,\ 100e/\kappa^3\le1\), where \(e=\eta/1000\), so both \hyperref[src:Weighted-projection]{Weighted-projection}'s prefix test and the sharper exceptional union \(\le D^2\) are retained.

Use ME's actual \(D=\lceil4K e^{-2}\log N/\xi\rceil\). The constant \(4\cdot101\cdot10^6+1<U^{.1}\) gives \(U^{93}\le D\le U^{93.1}N^{.0001}\). Thus \FitDisplay{\frac{U^{73.4}D^2N^{.0001}}N\le U^{259.6}N^{-.9997}<N^{-.0008},\qquad
 \frac{U^{147}D}N\le U^{240.1}N^{-.9999}<N^{-.02}.} In particular \(N/(U^{70.1}D^2)>N^{.008}\). The ME list powers \(137,145,105\) have at least two spare powers in the second comparison, and the pin constants fit \(U^{.01}\ge10^{6.5}\) for the \(20U^6\) grouped coefficient and \(U^{.08}\) in \(70.1\) after the \(16.02+53+1\) raw/layer estimates. As before \(800(L+1)U^{8.01-35.5}<U^{-27.3}\) and \(800(L+1)U^{26-35.5}/D<U^{-90}\). The \(10^5 U^{16}TN\) stopped comparison gives \(\omega^2N/(10^5U^{16}T)>U^4\log N\) and both deterministic inequalities on \(\xi\) in ME hold. The \(D^2\) and \(D\) ratios above also give the same sparse comparisons there; explicitly \(W=U^{37}DN^{.0001}\) satisfies \(4W/N<U^{-129}\) and \(U^{37}D^2N^{.0001}/N<U^{-36.4}\). Hence the fixed-set compensator \(400XU^2\) still carries the sparse bounds \(U^{-36}\) below \(\omega/10\), and all order checks using \(100D\), \(100DW\) and the unchanged path inverse-scale assumptions retain their slack. None requires an \(X\) factor in the read ceilings.

For S, use the \textbf{individual} displayed bounds of \hyperref[src:Separate-shadow]{Separate-shadow} §§1--4, 6. Their costs before constants are \(XU^2,\ X^2U^3,\ UX^4,\ UX^7,\ X^3U^2\), all at most \(X^2U^3\) since \(X^5\le U^2\). Thus the total error with multiplicities, structural terms, \(10^6U^{19}\omega\) and \(10b\) is below \FitDisplay{10^{14}X^2U^3\zeta\le10^{18}U^{-5/3}< (200/U)/1000 .} This is the S comparison for the ordinary bulk; the independent terminal accuracy still has to absorb it. For P use the two comparisons of Side-exits or otherwise verify the individual charge bounds. This does \textbf{not} absorb a separate path-size or auxiliary requirement into \(U^{260}\) by assuming an earlier value of \(1/c\). \(\square\)
\subsection{Position Induction at the Smaller Ranks}\label{src:Smaller-position}
\noindent\emph{Archival source: }\nolinkurl{proof/Smaller-position.md}\par\smallskip\noindent\emph{Position induction at the smaller ranks}\par\smallskip
Use \hyperref[src:Position-induced]{Position-induced} (PI) with its unchanged static prescriptions, normalized tests, exact token supports, stopping rules and labels. As there, a \textbf{separate} proof of the actual assignments, ordinary and restricted low hierarchies, localized unit credits, signed and backup estimates, geometry and endgames is required. The assumptions through length 99 are for all low lists with the requisite subfamilies, not just induced collections.

The following row of PI works under \FitDisplay{\begin{gathered}
 U=10^{224},\quad 20\le r\le24,\quad U^r\le N\le10^{8100},
 \qquad v=\log N\le N^{.001},\\
 K\le N^{.203},\quad B=2K+2<U^b,\quad b\le4.47,\qquad
 S_J^{-1}\le U^s,\quad s+.02\le.14r,\\
        r(.58-.001)-s-b-.048\ge4.60,\\
 b_L\ge U^{-19}/v,\qquad B^2 b_L/S_J\le U^{-4.66}/v,\qquad
       8J\lambda(2b_H+B^2 b_L)/S_J<1/8.
 \end{gathered}} Allow \(\alpha\le.335\cdot97\) at size 99, using the same two leading scales \(b_L,\ U^{4.70}/N\) for the ordinary and restricted groups. In particular no saturation or marked accuracy is inferred from these inequalities.

Use the atom and its fixed positions, names, induced token list and true atom-token flag \(u\) of PI. For \(l\ge100\) take \FitDisplay{\alpha=.14 l+.645(t+u).} Since \(l\le2t+2,\ t\ge49\), \(t-\alpha\ge.075t-.925\). For the ordinary initial ratio use \(2U^{20+.564t}vN^{-(.075t-.925)}\); for restricted use \(2U^{1+.564t}N^{-(.075t-1.925)}\). Both are below \(1/4\), already at \(r=20,t=49\); the weaker two powers of \(N\) are then \(2.75,1.75\), and \(20(.075)>.564\). These estimates count the actual prescriptions \textbf{after} the atom and positions are known.

The gain when an outside token requires \(a=1,2\) new names and \(k\ge1\) new tokens in the closed list is \(.14k+.645a\). Charge the at most \(K^a\) choices as in PI §2. Since \(S_J^{-1}N^{-.14}\le U^{-.02}\), the normalized coefficient is at most \FitDisplay{S_j^{-1}N^{-.14}(KN^{-.645})^a
       \le S_j^{-1}N^{-.582}.} An atom-token-only insertion costs \(S_j^{-1}N^{-.785}\). At the boundary from size 99 charge the atom index anew, sum over all prescribed-position choices, and use \FitDisplay{2S_j^{-1}N^{2+.335\cdot97-14}
                \sum_{t\ge49}(KN^{-.645})^t
       \le 4S_j^{-1}N^{2+32.495-14-49(.442)}
       =4S_j^{-1}N^{-1.163}.} Each enlargement uses its actual \(S_j^{-k}\) as in PI, the extra factors beyond the first absorbed by the \(.14(k-1)\) gain. This proves the common coefficient bound \(2S_j^{-1}N^{-.58}\).

The same realized-support sum, ignored-token identity, reciprocal telescoping and entered-process application of (M) give the cumulative drift at most \(1/8\), jump and variance at most \FitDisplay{4B S_J^{-1}N^{-.58},\qquad
 192B S_J^{-1}N^{-.58}+8B^2 b_L/S_J .} Thus at tolerance \(1/4\) the exponent is larger than \(\min\{N^{.58}U^{-s-b-.048},\,U^{4.60}v\}\). The two terms pay \((10B+40)v\) even for all prefixes and all high tests and the length-99 boundary together. This replaces only PI's numerical high-order estimates; no earlier induction from size 33 is invoked. \(\square\)
\subsection{Two Smaller Local Prescribed-path Orders}\label{src:Smaller-stock-paths}
\noindent\emph{Archival source: }\nolinkurl{proof/Smaller-stock-paths.md}\par\smallskip\noindent\emph{Two smaller local prescribed-path orders}\par\smallskip
This is a \textbf{conditional} local A--G substitution. Keep the exact supply, full-\(N\) integer quotas, active projections, actual masks, separate raw and marked tests, (DE) counts or verified tail substitutes, parity leaves, ordinary matching and backup inputs of \hyperref[src:Stock-forty-one-path]{Stock-forty-one-path}. Set \(N=2n+1\), \(m=N-1\), and \(D_{\rm path}=8\). Neither order supplies its own stock, common construction or C/S packing.

\subsubsection*{1. Stock 41 with a narrower \(U\) range}

For \(10^{249}\le U\le10^{254}\), keep the full stock-41 argument at \(m\ge10^{10200}\) without another parameter change. Its C transposition exponent exceeds \(N^{.4}/10^{3690}\) and \(N^{.3}\ge10^{3060}>
4\mathrm eU^{12}\). The real-rank \(d_{\rm lab}=1\) exponent \(.12\log_{10}m\ge1224\) exceeds \(1163\). The live exponent exceeds \(m^{.20}/10^{2000}\ge10^{40}\); unit and support exponents exceed \(m^{.68}/10^{6100}\) and \(m/10^{6600}\). Direct E has \(4080>2(2007)+\log_{10}8\) for \(k m^{-.4}\le e^2\). All other A--F comparisons in that note have lower thresholds. G is unchanged and fits \(10^{10186}\).

\subsubsection*{2. Stock 39 and exact entrance windows}

Use \(t=39,\ \theta=10^{-39},\ U\ge10^{240},\ X=10^{44}\). Keep the actual proposal comparison \(N^{.3}>4\mathrm e\Pi^2\). In the first four columns use these upper bounds and their halves as lower bounds: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
-\log_{10}&43&89&94&279.5&566&592&632&618&586&913 .
\end{array}} Then \(b_0=10^{-829}\), \(p_-=1.75\cdot10^{-178}\), \(p_-\delta_-=8.75\cdot10^{-222}>U^{-1}\), and \(d=\lambda_-\sigma_{0,-}=10^{-183}/4\). The clipping constant \(c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\) satisfies \(\log_{10}(1/c)=4737.484\ldots<20\log_{10}U\).

For G alone multiply the original \(\lambda_-,\sigma_{0,-}\) by \(10^{-2.5}\), so \(s_G=10^{-94}/2\), and set \(\gamma_F=10^{-40}s_G^2\). In \hyperref[src:Live-free]{Live-free} use the original \(d\) for the first restriction on \(\sigma_{1,+}\) and for the actual F paths. The squared condition has right reciprocal logarithm \(60+\log_{10}(1/\gamma_F)+\log_{10}(1/d)
+2\log_{10}(1/\delta_-)=558.80618\ldots<559\). Also \(\gamma_E=10^{-566}<10^{-6}\sigma_{1,-}^2\). All standard (RP) ratio conditions hold, including \(5\cdot10^{-6}\lambda\le\sigma_0\le10^{-4}\lambda\) for the actual fractions.

Suppose the true entry law gives scalar error \(U^{-5.65}\), actual sparse loss \(10U^{-15}\), \(\nu\le U^{-5.95}\) and actual full incidence \((\nu+2U^{-a_{\rm rep}})N\), with 5.3 and 5.7 for S and P. Put \(Y=100/p_-\), \(\zeta_{\rm bulk}=10^4U^{-5}\). Then \(X^4\le Y<10^{180}\), \(X^2Y^2<U^2\), and \(1/a_A<U^4\). At \(U=10^{240}\) the doubled lower and upper structural costs \(2\cdot10^{10}X^4Y\zeta_{\rm bulk}\) and \(2\cdot10^8X^2Y\zeta_{\rm bulk}\) are below \(1.15\cdot10^{-830},1.15\cdot10^{-920}\), fitting \(b_0\) and \(a_A/1000\) with the measured \(X(a_A+2/N)\), scalar, matching and incidence corrections. The marked cost \(100(U^{-5.65}+10XU^{-14.1}+2\nu+2U^{-5.7})\) is \(<10^{-1353}<\Gamma\sigma_{1,-}^2\delta_-^2/100\). The mixed raw cost \(10^5X^3\zeta_{\rm bulk}\le10^{-1059}<
\Gamma p_-^2\delta_-/10^8\). Actual four-raw spending is \(<10^{-1367}<\Gamma p_-^4/10^8=9.37890625\cdot10^{-1352}\). Do not add the generic scalar cost to that test. The separate \(120U^{-7}+16(\nu+4U^{-8})\) comparison against \(\Gamma p_-^4/10^5\) holds. Also \(b_0/p_-<10^{-651}\), \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\) and \(12a_A/\delta_-<\Gamma/10^5\). The direct \(a_A\) inequalities of Stock-forty-one-path survive: in particular \(a_A<\Gamma p_-\lambda_-/10^5=
8.75\cdot10^{-905}\). These are numerical consequences only; keep the actual signed, marked, spent and trimming comparisons separate.

For S the analogous row is \(\delta_S=10^{-41}\), \(\chi=10^{-44}\), \(\epsilon_S=10^{-354}\), with local \(N\ge10^{6240}\). The doubled structural cost \(2\cdot10^{-380}\) and the separate measured, scalar and sparse losses fit \(\epsilon_S/1000\). The conditions \(600/U<\chi\) and \(X^5<(U/100)^2\) hold.

\subsubsection*{3. Stock 39: A–F at \(m\ge10^{9600}\)}

Use the actual proposal condition from §2. In particular, it holds at \(N\ge U^{40}\) if \(\Pi\le U^{5.1}\). The \hyperref[src:Proposal-survival]{Proposal-survival} bound has this sharper form whenever its actual two factors apply: summing distinct-atom survival-adjusted proposals gives \(J\lambda_{\rm bulk}U^5/N\) per prescription, with \(J\lambda_{\rm bulk}<U^{.02}\) from \hyperref[src:Continuous-credits]{Continuous-credits}, and its conditional backup term is at most \(2U^4/N\). This is a bound on the same simultaneous prescribed-label events, not independence of accepted assignments.

A/C retain positive reference \(b_{\rm loc}=10^{-1170}\) and deviations from \hyperref[src:Real-rank-path]{Real-rank-path}; all positive stock factors there have increased. The transposition exponent exceeds \(N^{.4}/10^{3640}\). All \(O(N^{.7}+\sqrt N+1)\) finite edits and actual Hall comparisons fit. In D/E retain \(\zeta_D=\zeta_E=10^{-1810}\), for the same reason. The (W-D) threshold is below \(10^{7370}\). Keep the exact aggregate (23), hence \(100\lambda_-^{-2}/N<c\), and the separate \(k/(\tau^3m)\le h\), \(N^{.4}\ge2/\sigma_{1,-}\) and \(\exp(30L_E/(\delta_-N))-1\le\gamma_D\). (F1) and Live-free fit \(N\ge10^{6160}\) at \(L_F=4\).

Only for the E side-bit deviations in Relative-pressure §4, take \(e_{\rm side}=10^5\gamma_D^2\tau_E^4\) in that proof's three side comparisons, its aggregate comparison and its flip cap. The stronger condition used elsewhere on \(\gamma_D,\tau_E\) is unchanged. In the anchor class and pressure step the terms divided by the small forecasts are bounded respectively by \(12e_{\rm side}/\tau_E^2\) and \(2e_{\rm side}/\tau_E^3\); both are much below \(\gamma_D\). The per-guest correction of at most \(25e_{\rm side}m\) is likewise negligible beside \(\gamma_D q_s\), with \(q_s\ge .99\lambda m\). The excluded flips \(3e_{\rm side}^2m^2+3e_{\rm side}m^2\) are still fewer than \(q/50\), \(q\ge.99\lambda^2N^2\). The count closed by parity is the same. Here \(\log_{10}(1/e_{\rm side})<1917.41\), and \(.4\log_{10}m\ge3840>2(1917.41)+\log_{10}8\), so \(k m^{-.4}\le e_{\rm side}^2\) and \(100m^3\exp(-e_{\rm side}^4m/10^4)<1\). The independent \(30m^{-.4}\) pressure error is still less than \(\gamma_D\tau_E\), and no vacancy tolerance changes.

For the two real-rank calls put \(\tau_D=\lambda_-^2/2,\tau_E=d/10\). Their reciprocal decimal logarithms are \(178.90309\ldots,
184.60206\ldots\); those of \(\mu_{\rm path}\) are \(1844.62266\ldots,1846.81648\ldots\). Thus \(A_{\rm WP}+1<4362,\ \lambda_{\rm path}>10^{-1951}\), \(s_{\rm PN}^{-J}<10^{1915}\), and \(Q<10^{1890}\). Use ceilings \(b_l=m^{-.68-.202(l-2)}\). At \(d_{\rm lab}=1\) the initial label-split cost is \(<1116\) decades versus \(.118\log_{10}m\ge1132.8\). At larger deficits its cost is \(<1116d_{\rm lab}\) versus \((.596d_{\rm lab}-.68)\log_{10}m\ge.256d_{\rm lab}\log_{10}m\). These comparisons include the factor four for the initial caps, and the pair check \(4Q/m\) fits with spare power \(.32\).

Every entered real-rank auxiliary update still cancels its own survival powers. The normalized jump is \(\le 2B10^{1915}m^{-.202}\), and cumulative variance is at most \(8B(J\lambda_{\rm path})\) times this. Bernstein at \(1/4\) gives exponent \(>m^{.202}/10^{1925}\ge10^{14.2}\). This exceeds \(1000\log m\) at the lower endpoint, and the ratio increases. The active pair cap \(10^{1915}m^{-.68}\) and credit tolerance \(\lambda_{\rm path}/32\) give unit exponent \(>m^{.68}/10^{5900}\). The potential and support exponents \(>m/10^{6400}\) use reciprocal logs \(1847\) for \(\mu\), \(678\) for \(e_0\), and \(2490\) for \(\zeta'\) in \(\mu^2\zeta'm/10^{185}\). The other reserve, split, level-set and repair checks have smaller floors: in particular reciprocal logs of \(8kQ/h^2,\ 20/(\tau\sigma)^3,\ 8/(e_0^2\zeta')\) are below \(3135,600,3850\). This uses the exact same real tokens, supported predictions, conditional repairs and edge and slot payments.

\subsubsection*{4. Stock 39: G at the actual scale}

Use Real-rank-path §3 with \(s=s_G=10^{-94}/2\), \(M=\lceil s^{-27.1}\rceil\) and \(b=m/2\ge s^{-101.55}\). Here \(2s^{-101.55}+2<10^{9577}\). The remaining global terms \(1000L_F/(\gamma_F\delta_-)\) and \(2/\lambda_{G,-}\) are smaller. The shorter nested deviation gives \(4s^{2.84}<10^{-34}s^2\); the cube fits \(10^{19}s^{-81.3}<s^{20}n_1\) because \(2\cdot10^{23}s^{.25}<1\). The actual absorber, first deletion cost \(s^{12}/\alpha\), projection tail, score cap \(s^{35}b\), score exponent \(s^{100}b\), and precise Relative-G fibre error \(12\gamma/(25s^2)\) are unaltered.

In the whole-run numerical checks of Fast-terminal-stock §4 use the same rank-three rules, with \(x=\log(1/s)\). We have \(A+1<5.2x\le s^{-.05}\), \(\lambda_{\rm G}\ge s^{6.1}\), \(\lambda_{\rm G}/32\ge s^{6.12}\), \(J\le s^{-6.2}\) and \(z^{-2J}\le s^{-10.6}\). For instance \(\log_{10}(A+1)<3.06\), and \(100+3.06<1.1\log_{10}(1/s)\) while \(100+3.06+\log_{10}32<1.12\log_{10}(1/s)\). The pair cap is \(s^{-14.6}/n_{\rm level}\le s^{12.5}\); its drift is below \(\lambda_{\rm G}/64\). The unit-credit variance, jump and exponent \(n_{\rm level}s^{27}\) still hold, exceeding \(10^9\) at the smallest level. On the same support \(q\) the auxiliary potential and support variances and jump are still bounded by \(s^{-.25}q\), \(s^{-.06}\), respectively. Use \(\mu q/(100L_0)\ge s^{5.065}q\) since \(.065\log_{10}(1/s)>\log_{10}(819200)\). This gives exponent at least \(s^{10.41}q\ge
n_{\rm level}s^{19.41}\); the original uncovered precision \(\mu q\) is unchanged.

In Local-greedy-G §§2--4 use the actual \(\mu/\rho^2=10^{36}s=5\cdot10^{-59}\) in place of the older upper bound \(10^{-64}\). The relative vacancy cost \(2\mu/\rho^2<10^{-13}\) and \(64\mu p^2n_{\rm level}<10^{-3}p^2\rho^2u_{\rm inner}\) follow directly, using \(u_{\rm inner}\ge\alpha n_{\rm level}/2\). The second first-loss test has cost relative to \(p^k D_*\) at most \(64\mu/(\alpha\rho)<10^{-14}\). The local scales remain valid since \(p^4\alpha^2/8\ge s^9\). The veto, subsequent hit and fibre tests still have the same \(10^{-60}s^8 n_{\rm level}\) lower exponents when invoked, and the projection allowance \(2(3\rho/s^2+3\mu/s^4)<10^{-12}\) holds. Their tail and union comparisons improve since the power-to-logarithm ratios increase for larger orders. No different matching per test or condition on later success was introduced.

Thus the local stock-39 order is \(m\ge10^{9600}\), under the separate actual proposal test. This does not assert the geometry or joined cutoff at \(U^{40}\). \(\square\)
\subsection{Sparse Final-edge Indexing for Stage G}\label{src:Sparse-final-G-3808}
\noindent\emph{Archival source: }\nolinkurl{proof/Sparse-final-G-3808.md}\par\smallskip\noindent\emph{Sparse final-edge indexing gives Stage G at \(10^{3808}\)}\par\smallskip
Retain the \textbf{actual Stage F output} and the rounded thicker paired stock of \hyperref[src:Thicker-path-stock-entry]{Thicker-path-stock-entry}, including its degree identities, order-four tests, and \(\gamma_F=10^{-40}s^2\). Use the G algorithm of \hyperref[src:Paired-path-4900]{Paired-path-4900} §3, \hyperref[src:Paired-fibres]{Paired-fibres}, and the exact-landing convention of \hyperref[src:Path-4032]{Path-4032} §3. The variables in G are in the chest notation of \hyperref[src:Smooth-G]{Smooth-G}: \(b=(N-1)/2\), \(p=d_1\ge2s^2\), \(s^2=1.6\cdot10^{-90}\), \(\alpha=10^{-4}\), and \(\rho=10^{-18}s^2\). Here \(p\) is the directed \textbf{G} density, not the earlier raw path-supply density.

The resulting G-only sufficient order is \FitDisplay{m=N-1\ge10^{3808}.\quad\text{(G3808)}} No output of A--F, ordinary matching, or common packing cutoff is inferred from this local assertion.

\subsubsection*{1. Land at a slightly smaller final order}

Set \(M=\lceil s^{-26.67}\rceil\) and choose the nested classes with last size exactly \(v=M\). The exact-landing calculation is unchanged: \(c=\log(b/M)>6000\), so the interval \FitDisplay{[\,c/\log(1/(.6\alpha)),\ c/\log(1/(.9\alpha))\,]} has length greater than one. An integer \(L\) therein gives geometric intermediate sizes rounded down, with every actual successive ratio in \([\alpha/2,\alpha]\) and the last rounded size fixed to \(M\). In particular \textbf{every nonfinal matching level} has size \(n\ge M/\alpha\); no matching is invoked at \(M\) itself.

Keep the same marginally uniform nested samples, including physically disjoint first samples and their tested complement. Use additive deviation \(u^{.59}\) for a sample of size \(u\). The hypergeometric probability of a failure on one list is at most \(2\exp(-2u^{.18})\); it beats the earlier polynomial union at \(u\ge M\), with the parent size at most \(2u/\alpha\). The previous geometric sum of relative-to-size errors is now at most \(4M^{-.41}\). For the G stock this contributes at most \FitDisplay{4M^{-.41}s^{-8}\le4s^{2.9347}
                      <10^{-34}s^2 .} Thus all original required tests into nested sets, differences and the first physical complement have the same untouched error \(\epsilon_0=10^{-33}s^2\) of \hyperref[src:Relative-G]{Relative-G}. In particular the final induced directed graph \(G_*\) has each in- and outdegree at most \(1.001 p v\) (and \(pv>10^{1100}\)). The chosen nested sets have not yet been subjected to any deletion.

\subsubsection*{2. Index by actual possible edges instead of complete rectangles}

Let \(d_x=\max\{\deg^+_{G_*}(x),\deg^-_{G_*}(x)\}\) at a final role vertex \(x\). In \hyperref[src:Cubic-absorber]{Cubic-absorber} §1 make exactly \(d_x\) outgoing hub paths from \(x\) and \(d_x\) incoming hub paths to \(x\). Index the former by all actual predecessors \(z\) for the path \(P_{z,x}\), and the latter by all actual successors \(y\) for the path \(Q_{x,y}\), padding whichever index list is smaller with distinct dummy indices. Keep the same hub \(h\), role-dependent path lengths, and globally fresh internal labels. The menu is:

\begin{itemize}
\tightlist
\item
  for each arc \(x\to y\) in \(G_*\), the cycle consisting of that arc, \(P_{x,y}\), and \(Q_{x,y}\);
\item
  for each \(x\) and each pair of indices from its two lists (including dummies), the cycle consisting of its two indicated hub paths.
\end{itemize}

All ring cycles remain simple and have the same allowed lengths and role sequences. Use the old two-mode ring absorbers, with all the same distinct-name exclusions and globally fresh auxiliary labels. None of the input sides of a ring is reserved again as an auxiliary edge.

For any balanced remainder \(H\subseteq G_*\), use a first-kind cycle exactly when its actual arc belongs to \(H\). These cycles use each hub path at most once. At each \(x\) the used numbers in its two lists are \(\deg_H^-(x)\) and \(\deg_H^+(x)\), respectively, hence equal. Pair the unused indices bijectively and use just their second-kind cycles. This covers every edge of \(H\) and every hub-path edge once. Choose the positive ring mode on these cycles and the negative mode on every other cycle. Thus the reserved graph \(A\) is balanced (take \(H=\varnothing\)), and for every balanced \(H\) the union \(A\cup H\) is paid exactly by directed triangles. This conclusion uses \textbf{no} balance assumption on \(G_*\) itself.

There are at most \(6.006pv^2\) hub paths and at most \(3.003pv^2+3(1.001)^2p^2 v^3\) menu cycles. At most four edges are used per hub path and 36 new edges per ring. The total number of reserved edges, the number of auxiliary physical labels, and \(\Delta(A)\) are each less than \(110p^2v^3\). The available \(p^4b/3\) choices for one fresh label still suffice: even with \(p=2s^2\) and the minimum \(b\), \FitDisplay{330v^3/(p^2 b)<10^{-33}.} This is a bound on \textbf{all} fresh labels, not only the nonhub degrees. No reserved edge is internal to the first inner class union, just as in the original construction.

At the first level at most \(4\Delta(A)\) choices are lost per test from its target at least \(p^4\alpha^2 b/4\). The relative loss is therefore less than \FitDisplay{1760M^3/(p^2\alpha^2 b)<7\cdot10^{-26},} using \(\log_{10}(1/s)=44.8979400\ldots\). This fits the same first-level \(\beta=10^{-24}\) in Relative-G. It is \textbf{not} charged against \(\epsilon_0\) on untouched inner sets. Also \(110p^2M^3<10p\rho b/\alpha\), and the projection exception \(2s^5 b+110p^2M^3<10^{-8}Pb\) holds for every projection density \(P\ge p s^2\): divide the second summand by \(Pb\) and use \(110M^3/(s^2 b)<10^{-123}\), since \(p\le1\). The original initial two-path orientation and repair at deviations \(s^{40}b\) and cap \(s^{25}b\) still apply; \(2s^{80}b>10^{216}\).

\subsubsection*{3. Recompute the one tight matching exponent}

Retain all rank-three physical matching parameters of Paired-path-4900 §3; in particular \FitDisplay{\mu_G=10^{-8}s^5,\quad
 A_G=1+\log(10^{10}(8192+1)/\mu_G),\quad
 \ell_G=\mu_G/[10^{20}(A_G+1)],\quad
 J=\lceil A_G/\ell_G\rceil,\quad z=1-\ell_G(1+\ell_G).} Here \(A_G+1<570\), \(\ell_G/32>10^{-256.751}\), \(J\le s^{-6.2}\), and \(z^{-2J}<10^{494.55}\) by \(J\ell_G\le A_G+1\) and \(-\log z <(1+2\ell_G)\ell_G\). Two distinct physical tokens determine at most one triangle. Thus before an entered stop the same deterministic pair mass cap, using the actual rate, is \FitDisplay{\bar b=\frac{2z^{-2J}}{p^2n}
                                  < 10^{673.841}/n.} Use the same entered \hyperref[src:Whole-paths]{Whole-paths} unit-credit calculation at \(B=3,C=8\). With \(t=\ell_G/32\) its total conditional variance and maximal jump are at most \(V=18432(A_G+1)\bar b\) and \(D=48\bar b\). The drift is still at most \(4CB^2(A_G+1)\bar b<\ell_G/64\) at \(n\ge M/\alpha\). Using the weaker Bernstein exponent \(\min(t^2/(8V),t/(8D))\), the variance exponent is greater than \(n/10^{1195.269}\), and the jump exponent is greater than \(n/10^{933.18}\). At the smallest matching level \(\log_{10}n\ge26.67\log_{10}(1/s)+4>1201.428\). Thus the smaller exponent exceeds \(10^{6.15}\) at the floor and exceeds \(200\log(4n)\) at every level by monotonicity of \(n/\log(4n)\). This pays the unchanged polynomial token/prefix union, including an entered first failed round. There is no conditioning on a successful matching.

The other actual potential and still-active exponents \(n s^{20.03}\) from Paired-path-4900 are already much larger than this at every matching level. The local support normalization, signed drifts, outer greedy completion, next-inner hit tests and relative error induction of \hyperref[src:Local-greedy-G]{Local-greedy-G} and Relative-G have the same lower bounds (all relevant sample sizes remain at least \(M\)). For example the weaker conservative greedy exponent \(10^{-60}s^8M\) is more than sufficient for its polynomial union. The nest, tracking cut and exact balance are unaltered. The paired fourth-role fibres use the same actual \(\pi d_6\) and \(d_6/d_4,d_6/d_5\) estimates; their finite \(48/(\pi^4s^4 m_{\rm ch})\) term at \(m_{\rm ch}\ge b\ge10^{3808}/2\) and their concentration bounds have ample slack. No additional typicality order or new guest constraint is used.

The exact triangle and fibre completions therefore pay every remaining path with its required endpoints at (G3808). \(\square\)
\subsection{The Localized Unit Ceiling and One More Sparse List}\label{src:Sparse-four}
\noindent\emph{Archival source: }\nolinkurl{proof/Sparse-four.md}\par\smallskip\noindent\emph{The localized unit ceiling and one more sparse list}\par\smallskip
This is an ordinary matching result for \(x=12\), conditional on the actual surrounding exposure and reserve hypotheses of \hyperref[src:Two-triangles]{Two-triangles} (TT). Use \hyperref[src:Short-bridges]{Short-bridges} at the new \(T\), including no common or adjacent attachment positions. Retain the ordering and link \textbf{degree} stops and the actual incidence bounds. There is no need for a cap on the multiplicity of a linked pair for this matching argument. Keep the all-order assignment upper bound, with the same one-factor saving when the secondary is not prescribed. Require the true pre-match and backup inputs of \hyperref[src:Predictable-repair]{Predictable-repair}, including the legal choices and the actual weighted, vacancy and additional tag tests. No calibration of the external pressures or terminal stocks is asserted.

Use \hyperref[src:Local-heavy-credits]{Local-heavy-credits} (LH) at \FitDisplay{\begin{gathered}
 U\ge10^{218},\qquad U^{32}\le N\le10^{8100},\quad
 v=\log N\le N^{.00065},\quad X\le U^{.188},\\
 T=U^{-12}N/v,\quad K=\lceil100U^5\rceil,\quad
 B=2K+2<U^{5.011},\qquad
 \lambda=U^{-10.9},\quad J=\lceil 5.53\log U/\lambda\rceil,\\
 S_0=1,\quad\beta_j=U^{-5.60}S_j^{-.82},\quad
 S_{j+1}=S_j(1-\lambda(1+\beta_j)).
 \end{gathered}} The log bound already holds at \(10^{6976}\). Use LH's deletion of negligible weight \textbf{before} matching, applied to the actual ordinary fractional law. Here \(U^{5.53}\le S_J^{-1}<U^{5.531}\), \(\beta_j\le U^{-1}\) and \(J\lambda<U^{.02}\). As in LH, the upper cutoff is genuine; no estimate below uses it to infer success at larger orders.

\subsubsection*{1. A compatible hierarchy}

Take LH's (Hloc) for each actual global heavy pair, of scale at most \(b_H=U^{-11.35}/v\), and \(b_L=U^{-22.35}/v\) for each remaining pair. Every assignment that contains a global heavy pair realizes that slot and that attachment in the same guest. At most two are present per assignment. We may use the global \(b_H\) for all heavy pairs when bounding a simultaneous hit, but divisor (Hloc) when following the credit of one particular heavy pair. The initial and localized jump bounds of LH are deterministic after the fractional law has been restricted; no conditional choice of a sparse subfamily is made at an entered round.

As in TT, both families use exact survival exponent \(l-1\) at length \(l\). Use \(b_LN^{-\alpha}\) for ordinary lists above pairs, and \(U^{4.70}N^{-1-\alpha}\) on the designated endpoint family. Take \(\alpha=.333(l-2)\) through \(l=33\), except for: * the same two ordinary triangle types of TT, with \(\alpha=.22\); * the ordinary four-list consisting of two slots in a guest, their internal edge and one attachment to a specified anchor of the guest, with \(\alpha=.59\); * the restricted five-list with two new labels, and restricted eight-list with three new labels, with \(\alpha=.88,1.93\) respectively.

The four-list exception is a type fixed by the real tokens: the guest is known, and so is its anchor image set. No other interpretation of an occurring list of this type is possible. For \(l\ge34\) use the same induced test and name count \(m(L)\) of \hyperref[src:Induced-lists]{Induced-lists}, with \FitDisplay{\alpha=.333\cdot31+.489+.332(l-34)+.157(m(L)-16).}

\subsubsection*{2. Initial masses}

LH supplies the localized initial ratios \(<1/4\). TT's light pair bound \(U^8/N+U^{24}/N^2\) is below \(b_L/8\), even with \(N=U^{32}\); the restricted pair check of TT is unchanged. Use TT's \(t,i,d=t-i\) for ordinary lists; the same coarse ratio is \(U^{23.45+5.59t}vN^{-d+\alpha}\), and \(U^{5.7t-8.60}N^{-(t-1-\alpha)}\) for restricted lists. The estimates here are upper bounds before deleting any negligible ordinary subweight.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) the sparse ratios are at most \(2^8U^{24.55}vN^{-.78}\). All other possibilities use the one fixed attachment position and \(\sum |A|\le T\) through its anchor, with bound \(2^8U^{24.55}(T/N)vN^{-.667}\). Both are below \(1/4\).
\item
  At \(d=1,l=4\) we are in the new exceptional four-list. In the primary case neither of the two prescribed sites carries a secondary tag. Its assignment count before the point probabilities is at most \(T\) by the incident-order sum. In the secondary case the count is at most \(2K\) by the two incoming links, and \(2KU<T\). Thus the ratio, including status choices, is at most \(2^{10}U^{11.55}N^{-.41}<1/4\).
\item
  The \(d=2,i\le1\) checks of TT at \(l\le4,5,6\) now use respectively \FitDisplay{32(1.334-.00065)>40.55,\quad
     32(1.001-.00065)>30.55,\quad
     32(.668)>40.55-10-12+\log_U24.} At length five the \(NK\) count in the named guest, or one forced position for a fixed atom, is used exactly as in TT. At length six the \(6KT\) count is the reason for the 12 instead of 13 in the final comparison.
\item
  For \(3\le d\le5,\ i\le1,\ l=2d+2\) use the savings \(K^2\), and additionally \(N/T\) when \(i=1\), as in TT. At \(d=3\) the smaller margin is \(32(1.002-.00065)>40.55-10\), and the slack increases with \(d\). At \(d=3,l=7,i=1\) the fixed guest still saves \(K\), so \(32(1.335-.00065)>46.25-5\); at \(i=0\) compare instead to \(40.55\). At \(d=3,l\le6\) compare \(32(1.668-.00065)>46.25\). For \(4\le d\le5,l\le2d+1\) and for \(d\ge6,l\le2d+2\) use, respectively, \FitDisplay{32(.334d+.333-.00065)>23.45+5.7(d+1),\qquad
  32(.334d-.00065)>23.45+5.7(d+1).} For \(i=2,d\ge2\), \(d-\alpha\ge.667d+.333\).
\item
  For restricted lists, use \(32(.12)>2.8,\ 32(.335)>8.5\) at \(t=2,l\le5\) and \(t=3,l\le7\). At \(t=3,4,\ l=2t+2\) the two distinct attachment positions are forced in addition to the designation; use \(32(.07)>8.5-10,\ 32(.336)>14.2-10\). At \(t=4,l\le9\) the denominator power is at least \(.669\), and for \(t\ge5\) use \(32(.334t-1)>5.7t-8.60\).
\item
  At the high levels the bound \(m(L)\le d+6\) gives \(\alpha\le.821d-1.382\). Thus \(32(.179d+1.382-.00065)>23.45+5.59(d+2)\). For restricted lists \(m(L)\le t+4\) gives \(t-1-\alpha\ge.179t+.696\) (indeed \(.696\) is conservative), which works with the same fine numerator \(5.59t-8.60\) as in TT.
\end{itemize}

All the higher-list ratios therefore start below a quarter.

\subsubsection*{3. Propagation through the first failed round}

Use TT's two-part change calculation with the following checks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For a localized heavy pair the ratio for any ordinary extension has the additional multiplier \(b_L/b^{\rm H}_{(i,y),yz}\le U^{-5.8}\). This absorbs even \(B\) choices of an atom token in the slot-attachment triangle step. Its total coefficient is at most one by the current heavy-pair ceiling, because each contributing assignment has exactly one atom token. All other triangle steps have the TT bounded-choice or ordinary extension proof.
\item
  For an extension to the new four-list from the two-slot triangle, the gap is \(.59-.22=.37>.333\), so the regular bound suffices. Otherwise both slots and an attachment determine the internal edge, or the two physical tokens and one slot determine the missing slot: of the three physical labels, precisely one is a known anchor in the named guest. The gap is \(.59-.333=.257\) and at most four special completions are possible. The outgoing gap to the ordinary level is \(3(.333)-.59>.333\).
\item
  In the restricted steps the exceptional gaps are \(.88-.666=.214,\ 1.93-5(.333)=.265\). The two or three ordinary labels remain visible when deleting a token eligible for this extension. Thus there are still at most 16 options, with the same regular outgoing estimates. For all sparse cases a common lower gap of \(.21\) suffices.
\item
  At length 33 and higher use IL's induced enlargement, with a gain of \(.489+.332(k-1)\) in the exponent for \(k\) added tokens. It pays the whole geometric sum because \(20B S_J^{-1}N^{-.332}<1/2\). No sparsity assumption is imposed here.
\end{enumerate}

The usual simultaneous-hit estimate on each actual assignment gives cumulative drift at most \(8J\lambda(2b_H+B^2b_L)/S_J<1/8\). Use (M) of \hyperref[src:Marked-pairs]{Marked-pairs} and TT §3, with \(a=.333\) at lengths at most 32 and \(a=.489\) thereafter. In its two variance and jump displays replace the exceptional gap by \(.21\). Thus at tolerance \(1/4\) the exponent exceeds \FitDisplay{\min\{N^aU^{-10.59},\ U^6v,\ N^{.21}U^{-5.61}\},} omitting the last term outside sparse steps. Indeed \(5.011+5.531=10.542,\ 2(5.011)+5.531-22.35<-6.79\); the remaining powers absorb the constants in TT. The low, high and sparse powers over \(v\) exceed \(.045,5.037,1.08\), since \(32(.333-.00065)-10.59=.0452\) and \(32(.489-.00065)-10.59=5.0372\). These pay \(1000v\) or \((10B+40)v\) as appropriate. The unit tests and these estimates run on the same first-failure histories as in LH; each uses only the bounds available on entry. There is no conditioning on a complementary success event.

Consequently the LH unit, signed and proposal conclusions hold with this hierarchy. In particular at \(\nu=U^{-5.50}\) the signed exponent is \(>N/U^{31.7}>N^{.009}\), \(\Pi<U^{4.72}\) and \(4\mathrm e\Pi^2<N^{.3}\). The actual sequential backup charge \((\nu+2U^{-5.25})N\) is allowed under LH's genuine inputs. All these comparisons are conditional on the same external laws and tests as at the start of the note. A statement using this rate must verify the actual incidence and repair costs against its own terminal requirements. \(\square\)
\subsection{Separate far donor pools for the large secondary roles}\label{src:Split-far-donors}
\noindent\emph{Archival source: }\nolinkurl{proof/Split-far-donors.md}\par\smallskip
Keep \hyperref[src:Wide-donor]{Wide-donor} (WD), \hyperref[src:Compact-C]{Compact-C} and \hyperref[src:Early-tail-palettes]{Early-tail-palettes} with the substitutions below. Assume exactly the full regular-block interface of WD at \(\eta=10^{-8},\delta=10^{-12},\rho=10^{-21},
\beta=10^{-33},\gamma=10^{-76}\), except allow \(f\le2\cdot10^{-16}n\). The size width is still \(\le10^{-15}n\). At \(n\ge10^{1800}\), taking \(\epsilon=\gamma/128\) gives \FitDisplay{\Gamma_{\rm C}=10^{-152}/512,\qquad
             \theta=10^{-157}<\Gamma_{\rm C}/162 .} This is the \textbf{whole downstream} C and pure VL argument under the specified regular-block output, not a claim about the later S/P thresholds.

\subsubsection*{1. Far heavy/small donor division}

Keep \(h\ge10^{-14}n\) far and \(h\ge10^{-5}n\) near, and \(b\) as the overshoot upper bound. In the far case only, choose a union \(W_H\subset W_0\) of whole regular donor blocks of size in \([h/5,h/5+b]\). In pure VL use the same rule with its whole donor set \(W\) in place of \(W_0\); in C the \(Y_1,Y_2,W_D\) sets remain separate. The original regular cores and internal edges are already paid there, as at every other donor block.

Reserve \(W_H\) for the original special donor roles of weight \(>.5n\), and forbid \(W_H\) for all other original special donor roles. Each such large role belongs to a \textbf{peeled} guest: the only original special guests far are exceptions, and each unpeeled weight is \(<m+p\ll.5n\) (for \(p=0\) it is \(<m\)). The peeled guest uses its largest role as its primary at its own label. Thus a large secondary role has weight at most \((1-\eta/2)n\) because its guest's size is at most \((2-\eta)n\). There are at most \(4F\) large secondary roles in total by their individual lower weight and total size at most \(2nF\).

Place each such large role parent-first at a globally unused special label of \(W_H\), avoiding its parent's entire block if the parent is in a donor block. There is no extra prescribed selected, auxiliary or guard neighbor: a peeled guest's core has only the one earlier parent in this order. At an unused special label no earlier special core or leaf edge is incident, because all earlier peel/assisted leaves are within the exceptional and passive sets, and other special edges have both ends already placed. The regular placements here have spent only internal block edges; avoiding the parent's block suffices. The forbidden count is at most \(4F+b<h/5\). The new host has only this one special role for the rest of the construction, hence never exceeds its allowed original special core degree \(T\) or its load \((1-\eta/2)n\). If such a host is later an earlier parent for a small site, its core degree fits the unchanged previously-played-edge test for that new insertion.

Use \(\chi=.25\) for the original small donor roles \textbf{both far and near}, so their final load at a tail is at most \(.75n\). The prior weight cap is tested only at small-role choices, which exclude \(W_H\) altogether. The other donor caps retain their original values and global counts. Far the feasible small donor pool has size at least \(.425h-b\), while the original four charge tests cost \(F/5+2F/.25+.042m+.42m\le8.662 f<.174h\). The extra mixed/assisted tests cost at most \(.2m+.001q<.0041h\). The earlier core-edge, whole-block and injection costs \(15T+b+J10^{-62}f+2500\gamma'f\) are below \(2\cdot10^{-33}n\) (cf.~the core cap in §2). Hence the combined forbidden count is \(<.179h\), smaller than the actual small pool. Near no donor split is used; WD's bound \(<.37h\) remains valid since \(m\le2\cdot10^{-16}n\) adds less than \(10^{-9}h\), and the new \(b\) and ordinary mass costs are still negligible. The disjoint \(W_D\) tests, with their \(.51n\) leaf-load cap, are unaffected: \(401|D|+15T+b<2\cdot10^{-33}n<h/20\).

Regular donor guests still spend only matching copies towards the actually assigned unused heads in \(S\); all donor blocks are in the same previously allocated class \(W_0\) (or \(W\)). The extra split does not introduce any restrictions on those ordinary guests' subsequent heads. In the far \(R\) crossing, the common maximum degree at a donor tail is bounded by \FitDisplay{(1+\delta)(1+\eta/4)n+\max(.75,1-\eta/2)n
                 \ \le (2-.23\eta)n .} This is the original final far target; it does \textbf{not} charge both the large and small special leaf caps at one tail. Near use WD's list bounds unchanged.

\subsubsection*{2. Exceptional cells and crossing checks}

Keep \(J=10^9,\xi=10^{-9}, K_0=10^{50},H=10^4\); all Compact-C cyclic, spread and guard arguments hold, with \(10^6J\epsilon<10^{-63}=\rho^3\). Using \(\gamma'\le5\gamma\), we have \FitDisplay{K_0T<10^{-25}n,\quad
 100\gamma'(10209+8(J+200))<10^{-62},\quad
                  200\gamma'(10^{10}+1)<2\cdot10^{-63}.} The middle one is the new cap in ET §2.1: its four replacements cost \(J10^{-62}m\) choices, \(2\cdot10^{-56}m^2\) donor child weight, \(10^{-62}(H+9)m^2\) fixed-label injectivity weight and \((10^{-62}m+1)(H+9)/.333\) expected light-pair weight, respectively. Each fits the same section's slack. The larger selected/auxiliary and guard incidence totals still satisfy M §3.1 and C §3.1; for the three-cell formulas \(p\le8m\) still holds. The small remainder uses its own \(q>K_0\) and guard proof, with no lower bound on \(m\).

In the three-cell step \(m\ge1/(150\gamma)>6\cdot10^{73}\). Take light weights \(\le m^{.88}\), heavy \(>m^{.88}\) for the entire selected/auxiliary class. As in ET the heavy bound on either side is \(L_m=2J+12000m^{.12}\). Then \FitDisplay{20018 L_m^3/m
 \le80072[(2J)^3/m+12000^3m^{-.64}]<10^{-20},
           \qquad 4m^2 e^{-10^{-6}m^{.12}}<.01 .} Both estimates hold increasingly strongly after the stated cell lower bound. Neither the count of small-weight choices nor the independent donor charge bounds are weakened.

Set \(B_*=10^{-21}\beta n,\ a=10^{-24}\beta\) as before. Now \(p\le1.01\epsilon n<\gamma n/100,\ D_1p\le.505n\), \(D_0p<B_*\), \(D_1<an<B_*/2\) and \(2\epsilon n/a<h/20\). The prescribed-contact forest tests hold as before, e.g. \(4\epsilon n/B_*<4\cdot10^{-24}\) and \(10^6D_0\epsilon<10^{-29}\beta\). The two ET early-\(I\) demand bounds (tail and guest) are now \(<3\cdot10^{-12}n\) and the initial \(I\)-lists still exceed \(.49n\), also sufficient for deferred-leaf insertions. Since \(s<1.021\cdot10^{-14}n\) far, the subsequent palette deletions of \(s+3\cdot10^{-12}n\) leave the common degree target intact. Near \(s<1.022\cdot10^{-5}n\) and the same two-tier counting of all already used guest heads applies. The global loose stock bound \((H+18)m+(J+102)p+3\cdot10^6q<3\cdot10^{-12}n\) still gives the selected/auxiliary stock supply and does not affect any \(O(q)\) cap. No new \(R\)-interblock edge was spent.

The row-error bounds of WD §3 remain valid, including the far \(u<2.011\cdot10^{-12}n\) and mean-row error \(<1.6\cdot10^{-14}n\) (use the stated slightly larger \(s\)). Here \(b\le10^{-33}n,\ \ell\ge10^{33}\), so the random orientation probability and rounding tests still hold: \(6\ell e^{-10^{-11}\eta^2\ell}<.01,\ 1/b,\ell/(2n)<10^{-100}\). The actual capacity cuts, safe first shares, chunk-size inequalities and color counts are therefore exactly the validated WD outputs. This includes the pure-active VL return with the separate far donor split above. \(\square\)
\subsection{Two Ordinary Rates with a Common Height}\label{src:Split-rates-123}
\noindent\emph{Archival source: }\nolinkurl{proof/Split-rates-123.md}\par\smallskip\noindent\emph{Two ordinary rates with a common height}\par\smallskip
This is a conditional ordinary matching result, using \hyperref[src:Shorter-clocks]{Shorter-clocks} (SC), \hyperref[src:Endpoint-holes]{Endpoint-holes} (EH), \hyperref[src:Moving-ceiling]{Moving-ceiling} (MC) and their actual input hypotheses, in particular initial pressures and legal tagged point bounds, the separate (S) of \hyperref[src:Matching-seventeen]{Matching-seventeen} on permitted slots, and the real repair lists and opportunities. No geometry or terminal claim follows from this order alone. Use \FitDisplay{\begin{gathered}
 U=10^{224},\quad U^{12.3}\le N\le10^{8100},\quad v=\log N<U^{.020},
 \quad T=U^{-4.60}N/v,\\
 X=8.5\cdot10^{41},\quad Y=10^{85},\quad w=2.66,\quad
 K=\lceil100U^w\rceil<U^{2.669},\quad B=2K+2<U^{2.671}.
 \end{gathered}} For P use \hyperref[src:Balanced-interior]{Balanced-interior} (BI). For S use global size cut \(K\) and the original alternation and exceptional rules of \hyperref[src:Low-child]{Low-child} with the corrected low-child sign of \hyperref[src:Height-134]{Height-134}. Both give the point upper \(2(Z/N)^t,\ Z=2X^2<U^{.376}\), times the actual secondary tag if its position is prescribed. Use either of the legal normalizer conditions of BI §3, including the actual pointwise assumptions before support deletion. On S this follows from LC (1) on forward steps and LC §2's reverse calculation, the same for unattached roots and exceptional steps. Every current light initialization and (S) sum uses this \textbf{original} law, not one conditioned on a later deletion.

\subsubsection*{1. Pairs and the calendar}

Use \((b,l,c,\nu_0,d_{\rm rep})\) respectively \FitDisplay{\begin{array}{c|ccccc}
       &b&l&c&\nu_0&d_{\rm rep}\\ \hline
 P&4.048&9.409&2.000&1.985&1.955\\
 S&3.850&9.210&1.900&1.885&1.855
 \end{array}} and \(b_H=U^{-b}/v,\ b_L=U^{-l}/v,\ b_{\rm des}=U^{2.20}/N\). Let \(\lambda=U^{-7.9}, J=\lceil c\log U/\lambda\rceil\), \(S_0=1,\ \beta_j=U^{-c}S_j^{-.82}\), \(s_j=1-\lambda(1+\beta_j),\ S_{j+1}=s_jS_j\). Then \(U^c\le S_J^{-1}<U^{c+.001}\), \(\beta_j<U^{-.34}\), \(J\lambda<3\log U\), \(s_j^{-B}<2\) by first crossing as in SC. Use \(\nu=U^{-\nu_0}\).

On P use BI (4), \(U^{2.862}/N<b_L/8\); on S the unaltered latest-name bound \(512[(K+Y)Z+(1+\zeta K)YZ^2]/N<U^{3.058}/N<b_L/8\) suffices, where \(\zeta=10^4 U^{-w}\). Indeed \(2.862+9.409+.020+\log_U 8<12.3\) and \(3.058+9.210+.020+\log_U 8<12.3\). The designated bound \(2YZ/N<b_{\rm des}/4\) fits. Use the heavy multiplier \(\min(1,m_i(z)/T+U^{-2.68})\) with actual anchor incidences \(m_i(z)\). The initial weight is at most \(2Z(m_i(z)+2Y)/N\) by the separate primary and two possible secondary costs. As \(8Z<U^{.381}\), \(4.60-b\ge.552,\ 2Y/T\ll U^{-2.68}\), the starting margin holds. The same weighted deletion and unit jump as in SC apply since \(BZ/T\ll1,\ BU^{-2.68}<1\). The light divisor from a localized heavy pair is at most \(U^{-2.68}\).

\subsubsection*{2. All low and high lists}

Through length 99 use all MC lists and its actual status partitions. With \(a\) tokens, \(t\) ordinary names and \(d=t-i\) as in SC, use \FitDisplay{\alpha=.170(a-2)+.220(d-1)\le.560d-.220 .} The generic ratios are bounded by \FitDisplay{U^{P_t}v N^{-d+\alpha},\qquad
          U^{3.052t-4.47} N^{-(t-1-\alpha)},\qquad
          P_t=l+.39+3.052t ,} since \(16KZ<U^{3.052}\), \(32Y/(KU^{2.2})<U^{-4.47}\). All saved powers of \(K\) below are the same true position counts as in SC §2, with \(K_i\le K\). Put \(r_0=12.3\) in these starting comparisons.

\begin{itemize}
\tightlist
\item
  \(d=1\): the two-slot internal triple costs \(404Z^2/N\) by (S); the atom-slot attachment triple costs \(2YZ/N\). Use \(r_0(.830)>l+.752+.020+\log_U(4\cdot404)\) and \(r_0(.830)>l+.756+.020+\log_U8\). Other triples and length four have the fixed attachment saving \(T/N\): \(r_0(.660)>l+.380+.752-4.60+
  \log_U(4\cdot2^{10})\).
\item
  \(d=2,i=1\): \(r_0(1.610)>P_3+.020\) at three; the \(O(NK)\) counts yield \(r_0(1.270)>P_3-5.32+.020\) at four and five. At six the \(6KT\) bound gives \(r_0(1.100)>P_3-5.32-4.60\). For \(i=0\) two names cannot support six; at five an attachment fixes a position, so \(r_0(1.270)>P_2-2.66+.020\); otherwise \(r_0(1.440)>P_2+.020\). With \(i=2\) the only case is a triple; the ordered edge gives \(r_0(1.610)>P_4-2.66+.020\).
\item
  \(d=3,i=0\): \(r_0(1.710)>P_3+.020\) through seven; at eight there is a compulsory attachment and \(r_0(1.540)>P_3-2.66+.020\). With \(i=1\) a compulsory slot and ordered edge give \(r_0(1.540)>P_4-5.32+.020\) above six and \(r_0(1.880)>P_4+.020\) otherwise.
\item
  \(d=4,i\le1\): \(r_0(2.150)>P_5+.020\) through nine, and \(r_0(1.980)>\max(P_5-5.32,P_4)+.020\) at ten by the compulsory slot and ordered edge when \(i=1\). With \(d\ge5,\ i\le1\), use \(r_0(2.420)>P_6+.020\) and \(.44r_0>3.052\). For \(i=2,d\ge3\) use \(r_0(.610d+.390)>P_{d+2}+.020\).
\item
  Restricted: \(r_0(.270)>2(3.052)-4.47\) at two names, \(r_0(.440t-.780)>3.052t-4.47\) from three.
\end{itemize}

These strict estimates retain factor-four starting slack. The new-name and same-name low gains are \(.390,.170\). By MC §3 the total variance is at most \FitDisplay{10^7\{U^{-.125}+2U^{-.090}+U^{-1.96}/v\},} since \(.390r_0-2.671-2.001=.125,\ .170r_0-2.001=.090\) and \(l-5.342-c-.001>1.96\) in either row. With the same positive jump \(4\lambda\) this beats \(10^4 v\) in the exponent at tolerance \(1/4\). Use the original moving high exponents \(.17a+(.55-.02j/J)(t+u)\) in MC §4. Here \(K<N^{.218}\), and \(r_0(.11t-1.89)>1+.376t\) from \(t=49\). Additional survival powers fit by \(N^{-.17}S_J^{-1}\le U^{-.090}\). The one-position gain is at least \(.17+.53-.218>.48\), and \(2+.170(97)-17-49(.53-.218-.220)<-3\). Thus the length-99 boundary also pays the actual atom and all position choices. As \(v\ge12.3\log U,\ J\lambda<3\log U\) the same contraction \(1-.05\lambda t\) holds. The variance \FitDisplay{(20/t)(96B S_J^{-1}N^{-.48}+4B^2 b_L/S_J)<U^{-1.20}/t} pays the high union grouped by actual \(t\).

\subsubsection*{3. The other credits}

Use EH §2 with the same 450,40 and \(U^{.04}\): \(B^2 b_L/b_H<U^{-.018}\), \(b-2c\ge.048\), \(b-.04-c-.18(c+.001)>1.56\). The ratio \(vU^{.048}/(4096\cdot450)\), even divided by four, exceeds \(1000v\). Thus the entered unit credit proof holds. For the signed and support tests \FitDisplay{2304\lambda B<1,\quad \lambda N/B>N^{.14},\quad
 600J\lambda B^2N<U^{5.37}N,\quad 8B^2<U^{5.35}.} At \(U^{-2.45}N\) the Bernstein exponent exceeds \(N/U^{10.29}>N^{.16}\). Prefix conversion holds since \(15U^{-c}/.18+40B\lambda+11b_H/S_J+176J\lambda^2<\nu/10\) and \(10U^{-c}<\nu/10\). Retain the actual weighted reserve requirements; then \(2.2\cdot10^5\nu<.042 U^{-d_{\rm rep}}\) and \(\Pi\le J\lambda U^{2.20}+2XU^2<U^{2.22}\).

For P, impose the true \hyperref[src:Pair-vacancies]{Pair-vacancies} inputs on all required masked and bare physical lists at \(Q_{\rm def}=10^{-433}\), with summed exceptional deficits and deterministic omissions at most \(2U^{-3.085}N\) each. The backward initial payment is then \FitDisplay{r_0^{\rm pay}\le Q_{\rm def}+S_J+2U^{-2}/.18+4B\lambda
                            <1.01\cdot10^{-433}.} Use the centered tolerance \(10^{-688}N/2\) on the divided tests. Their exponent exceeds \(10^{160}\) by \(12.3\cdot224-5.37\cdot224-1376-\log_{10}32>160\). The covariance sum per \(N\) is at most \(b_L/S_J+32J\lambda^2\), and the exceptional and omitted cost at most \(2(1+J\lambda)U^{-3.085}\). Both together are below \(10^{-686}\). This gives a one-hole upper of \(10^{-432}m'+10^{-683}N\) on a qualified list of size \(m'\le2N\), and the two-hole upper \(10^{-683}N\). A separate omitted graph of degree \(2U^{-3.085}N\) also fits the \(10^{-683}N\) allowance. The actual lower raw loss, marked tests and local hypotheses are separate. \(\square\)
\subsection{Separate the Allowed Credit Deviation from the Proposal Rate}\label{src:Split-rates}
\noindent\emph{Archival source: }\nolinkurl{proof/Split-rates.md}\par\smallskip\noindent\emph{Separate the allowed credit deviation from the proposal rate}\par\smallskip
Use \hyperref[src:Pair-types]{Pair-types} (PT) with \hyperref[src:Weighted-mass]{Weighted-mass} (WM) for the ordinary atom matching, keeping the same initial degree, placement, attachment and test hypotheses. We allow \FitDisplay{U\ge10^{1100},\quad N\ge U^{300},\qquad 0<\xi\le U^{-83}.} The geometry, physical experiment and terminal bounds are imposed separately and must use the same \(\xi\). In particular any independent requirement \(\xi\le\omega^2/(200KU^{20})\) has not been dropped: it holds for instance at \(\omega=U^{-26}\), since \(200K\le U^{11}\). Likewise \(\xi\le1/(200(K+1)^4U^{12})\). The purpose is to keep the collision charge proportional to the \textbf{proposal} rate without multiplying the credit error by the rank.

\subsubsection*{1. Entered-round estimates}

Take the original WM values of \(K,B,\nu=U^{-21},\lambda=U^{-32},J=\lceil22\log U/\lambda\rceil\), but now use \FitDisplay{\beta=U^{-21.5},\qquad s=1-\lambda(1+\beta).} Stop when a degree or observed unit credit differs from its initial value by more than \(\beta/8\), or any of the modified PT bounds below fails. On entry, an incident mark at a token has probability at most \((1+\beta/8)\lambda\) by a union bound. Thus the independent extra-removal coin attaining survival \(s\) exists with parameter at most \(1-s\le2\lambda\). The inequalities \(s^{-B}\le2,\ s^{-J}\le U^{23}\) still hold by \(-\log s\le(1-s)/s\).

For all pairs use normalized bound \(U^{-78}/\log N\) instead of \(U^{-100}/\log N\). Its quarter dominates (DC1), since \(4U^4\xi\le 4U^{-79}\) and \(U^{54}/N\) fits the remaining margin. All higher, light and restricted bounds stay unchanged. In particular the next-order ratio is still at most \(N^{-1/5}\) and the entered-round cap here is \FitDisplay{\bar b=U^{-55}/\log N,\qquad \bar b_{\rm L}=U^{-89}/\log N .} The PT codegree drift \(2B^2(J\lambda)\bar b\) is below \(1/8\), and the codegree concentration calculation is unchanged. For active credits the drift \(4B^2(J\lambda)\bar b\) is below \(\beta/16\), jump at most \(2B\bar b\), and by PT §3 the variance proxy still satisfies \FitDisplay{(J\lambda)(128B\bar b+64B^2\bar b_{\rm L})\le U^{11}\bar b.} The Bernstein exponent at \(\beta/16\) exceeds \(U^{-43}/(1024U^{11}\bar b)>1000\log N\). The same union and stopping argument therefore applies, using the full first failed round for the auxiliary quantities.

\subsubsection*{2. The rank-free part of the potential drift}

For an active token with unit observable \(f\), let \(f_0=f(\varnothing)\) and \(a_j=\sum_e w_e(j)(f(e)-f_0)\) over its current incident edges. Its active potential stays \(f_0+a_0\) until removal. We have \(|a_0|\le2\) and \(|a_j-a_0|\le\beta/4\) by the two unit tests for \(f\) and the degree. Write \(q_e\) for the conditional probability an edge is accepted given that it is marked and given the starting history. As before \(1-q_e\le2B\lambda\) by the other marks touching the edge. The additional coins do not prevent acceptance of an isolated marked edge; they remove otherwise untouched tokens. Hence the conditional drift of this one potential is \textbf{exactly} \FitDisplay{-(1-s)a_0+\lambda\sum_e w_e(j)q_e(f(e)-f_0).} Its absolute value is at most \(3\lambda\beta+8B\lambda^2\). Summing with the absolute coefficients in WM gives total drift at most \FitDisplay{2N(22\log U+1)(3\beta+8B\lambda)<\nu N/10.} In this estimate only the blocked-mark term pays a rank factor. Products of multiple matching outcomes are not being tested.

All weighted-support, two-exposure and final vacancy estimates of WM §2 use the unchanged bounds \(J\le U^{33}\), \(s^J\le U^{-22}\) and the same proposal and extra-coin probability ceilings. The per-exposure exponent exceeds \(U^{-200}N\ge N^{1/3}\). We recover the WM matching and actual-mass backup, including the \(10bN\) final allowance and the \hyperref[src:Proposal-survival]{proposal} bound \(\Pi=U^6\): the same restricted pair cap, \(J\lambda\) bound and extra-coin independence hold. \(\square\)
\subsection{Paired Masks and Parity Multiplicity}\label{src:Spokes-36}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-36.md}\par\smallskip\noindent\emph{Larger masks with the same stock split and a parity-only multiplicity bound}\par\smallskip
This is a conditional transfer over \hyperref[src:Spokes-37]{Spokes-37}, using its corrected maximizing-prefix version. The C theorem and \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply} in its both-branches form are unchanged: \(\Gamma_C=2.10\cdot10^{-39},\ \theta=10^{-39}\). As there, \textbf{both} branches have \(S>\theta\), before sorting or testing any conclusions of the bulk. The active path parameters are those of \hyperref[src:Larger-P-stock-36]{Larger-P-stock-36}; the number 36 does not refer to a new core threshold.

\subsubsection*{1. Bulk protection and margins}

Use \FitDisplay{\kappa=\theta/4=2.5\cdot10^{-40},\qquad h=200/\kappa=8\cdot10^{41},
 \qquad X=8.5\cdot10^{41}} in both bulk applications. Keep \(\delta_S=10^{-41},\chi=10^{-44},\epsilon_S=10^{-354}\) in the leaf application and use \FitDisplay{(\delta_+,\lambda_+,\sigma_{0,+},\sigma_{1,+})
       =(10^{-40},10^{-83},10^{-88},10^{-262})} with half lower bounds in P. In particular \(\lambda_+\le\delta_-^2/100\). The heights below satisfy \(100\log U<h<X\le U^{.188}\).

Keep \hyperref[src:Spokes-37]{Spokes-37} §1's sorting argument. At these heights the crude exclusion fraction \(16U^{-.2}+(q_0+2U^{.2}q_0^2)/N\) is below \(\kappa/4\). In the heavy maximizing prefix the extra caps are inactive: at most \(4/\kappa\) occurrences per host, each at cost at most \(2q_0,N\). For \textbf{this sorting estimate} it is enough that the other exclusions satisfy \FitDisplay{(q_0+2U^{.2}q_0^2)/N<U^{-9}<\delta_S^2/100.} Indeed \(q_0=3U^{13}v\) and \(v=\log N\le N^{.00054}\) throughout §2. This is not the accuracy required for separate grouped exposure tests.

Use (1) of \hyperref[src:Effective-S-terminal]{Effective-S-terminal} with \(a_{\rm law}=1-S/2\). After the exceptional-domain errors and the P tilt, each at most \(\kappa/100\) on permitted entries (for the latter \(600\lambda_+^2/S^2<\kappa/100\)), the permitted one-site densities are in \([1.30\kappa,2-1.30\kappa]\), since \(S/3>4\kappa/3\). This includes the S terminal law and P uniform endpoint laws. Thus all positions together consume at most \((2-1.30\kappa)(n+1)/N<1-.64\kappa\) at a slot, including forecast and terminal positions. As in Spokes-37, forbidden positions contribute zero and the formal temporary terms are not extra demands. A physical pair has pre-protection pin load at most \(1-.49S\) plus the exceptional errors, or zero at two exceptional hosts. Both pre-protection pin maxima are below \(1-.63\kappa\).

The P slot protection is at most \(\delta_++10\lambda_++2a_A+2/N<.401\kappa\), and the physical protection is at most \(33\lambda_+^2<.001\kappa\). Both S protections are \(\chi<.001\kappa\). A surviving pin entry pays \textbf{one} denominator of each kind, and even at the larger inflation \FitDisplay{\frac{(1+U^{-5})(1-.63\kappa)}
                 {(1-.401\kappa)(1-.001\kappa)}
        <1-\kappa/10 .} The normal and terminal slacks of \(\kappa/20\) each (terminal only in S) and shadow and backup of \(\kappa/100\) each cost with protection less than \(.48\kappa\) in P and \(.13\kappa\) in S. This fits the actual \(.64\kappa\) clearance including small inflation and errors. Use the original vacant-cell construction with its deterministic forecasts and actual exclusions; these are not independent assignments to the same slot.

The reciprocal bounds use the actual \(8/S\) transition estimate in (1) (allow \(10/S\) after perturbation or restriction), \textbf{not} a bound \(10/\delta_S\). Both \(10/S\) and the formal \(4/\delta_S\) are below \(X\). So are \(100/\kappa\) and the normal physical reciprocals, as \((S-\lambda_S+\epsilon_S)J^*>.4\theta\) and the P normal physical probability is at least \(.48S\). Raw S tests use indicators, not \(1/\chi\).

In \hyperref[src:Mutable-S]{Mutable-S} and \hyperref[src:Weighted-spokes]{Weighted-spokes} §5 offer each of the three auxiliary physical subcolors at \textbf{\(2\cdot10^6/U\)}. They are still disjoint within the same protected color, since \(6\cdot10^6/U<\chi\). Their normalized factors cost at most \(U/10^6\); the unsplit law, dummy inputs, raw protected witnesses and legal uses are unaltered. The same independent-address tests apply, and the individual upper ranges used for all pilots and messages only decrease. This does not replace an actual-spending test by the amount offered.

\subsubsection*{2. Conditional exposure and matching inputs}

Write \(U=10^u,\ 224\le u\le230,\ N=2n+1\ge U^r,\ 36\le r\le38\), \(T=U^{-13}N/v,\ K=\lceil100U^5\rceil,\ e=U^{-5}/1000,\ \eta=b=U^{-5},\ \zeta=10^4U^{-5},\ z=.95\). Use the actual hypotheses of Spokes-37 with its prelisted tests, absolute majorants, signed lower estimates, the retained S pin-parent triples, actual measured losses and independent candidate-proposal and matching lemmas. The following allowances refer to \textbf{outputs}, not consequences of the height: * Keep basic accuracy \(U^{-6.40}\), grouped \(\omega_g=U^{-11.5}\), main \(U^{-12.65}\), backup \(.01\), public winner errors \(<U^{-7}/2\), restored pin term at most \(U^{-5.73}\) before common replication and total scalar at most \(U^{-5.65}\). The smallness against \(4\cdot10^{12}\) follows as in Spokes-37. Retain the actual \(10U^{-15}\) sparse and incidence tests, \(\nu\le U^{-5.95}\), actual backup charge \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3,5.7\) respectively, and \(N^{.3}>4\mathrm e\Pi^2\) (true for \(\Pi\le U^{5.1}\)). * For preliminary normal losses allow \(C_*/N\le U^{-10.25}\), \textbf{provided} the role-specific omissions, (T2), and integrated (R) estimate are verified separately. The actual integrated allowance is still \(4U^{-6.25}\) for four factors. The signed one-site discrepancy (T2) after removing a later secondary factor as in \hyperref[src:Role-local]{Role-local} §1 can be charged directly at \(U^{-9.6}\) in each normalized row or column. Indeed it is a loss in the final one-site signed sum, after its prescribed transition, slot and primary factors and the unary actual-hit estimate, not an input multiplied anew by the restored grouped coefficient. No pointwise lower bound at a suppressed role is used. Integrated internal and primary losses instead need their own two-direction (R) bounds; \(C_*/N\) alone does not establish those. No such omission is counted as a raw expenditure. * Use old-step and preliminary losses \(U^{-8.25}\), \(3T|F|<U^{-12}N\) and \(3(T/N)V(V+R_h)/N<U^{-12}\) in \hyperref[src:Old-primary]{Old-primary}, with \(V\le U^{18.25}N^{.0012}, R_h\le U^{16.3}N^{.0012}\). The last inequality follows directly at this height. Thus \FitDisplay{10^8X^6(U^{-8.25}+2U^{-12})+
10^7UX^3(U^{-8.25}+10U^{-10.25})+10^3U^{-7}<U^{-6.5}.} The last (DS) error after all exterior factors can be \(U^{-7}\) (\(U^{-8}\) at \(r=37\)), a separately charged summand inside the common replication bracket; it is not an accuracy for an earlier denominator or grouped hit. The normalization stop, preliminary erasure and weighted old comparisons must be verified at the actual accuracies used.

For clarity on sizes, \(2K+2<U^{5.011},\ B_0=7N/(eT)\le U^{18.018}v\), \(K/T,B_0/N<U^{-17}\). For \(r\ge37\) the last two are below \(U^{-18}\). The actual link stop of \hyperref[src:Shorter-epoch]{Shorter-epoch} gives \FitDisplay{8\zeta U^{.95}K^2/T<U^{-16.9}} since \(8\cdot101^2<U^{.022}\) and \(-36(.99946)+13+.95+10+.022+4/224-5<-16.9\). This pays \(U^{-15}\) and both small-set link losses, retaining the first crossing in the stop. We have \(T/Y_*>N^{.60}\) for \(Y_*\le U\). The grouped exponent \(N/(10^5U^{23})>N^{.35}\), and the late-secondary exponent exceeds \(N^{.35}\) by \(.65\cdot36>14+2+12(.188)+5+6/224\). Both exceed \(N^{.36}\) when \(r\ge37\). The compensated tests keep \(2X^3\le U^{.61}\) and exponent at least \(10^{-5}U^{.2}v\). The backup comparisons retain \(96U^2K/T<1,\ 4KU^2<10^4 N,\ .99-12X\zeta>.98,\ 2X(10^4+10^5)\nu<U^{-5.7}/10\) and the two tails as in Spokes-37. The exceptional counts fit Direct-stock, and for \(Y=100/p_-\) in P, \FitDisplay{12B_0 XY^2<10^{-10}X\zeta p_-^2N,\quad
\lceil Y/\zeta\rceil\omega_g/\zeta\le 2\cdot10^{160}U^{-1.5}<10^{-175},
\quad N/(4Y^4)>N^{.9}.} Also \(10\log(\mathrm e/(10\zeta))<36000\). These comparisons do not by themselves prove the stopped or matching hypotheses for any lower \(r\).

\subsubsection*{3. The parity part of (DE)}

The coarse square \(V^2\) need not be used for the parity parents. The following argument uses the old placement laws of \hyperref[src:Original-hubs]{Original-hubs}, the initial parity choices before any raw drawings, at most two such leaves per guest, and the usual stopped convention. There are at most \(2N\) selected parity leaves. The number at any one host whose parent is a hub is at most \(4U^{.2}q_0\), by the existing hub occurrence cap. No new sorted cap is necessary.

For the other parents count their provisional independent images and their actual images in separate tests. The proposal probability of any host is at most \(2/N\), the conditional probability through the actual stop at most \(4/N\), and the counted weight at one draw is at most two. Thus the chord bound, at moment \(1/2\), gives failure at a host at most \(\exp(4(\mathrm e-1)-500v)\) for either count to exceed \(1000v\). Also at a given draw the conditional probability of changing the proposal is at most \(2U^{-8.25}\) by the old-step exclusions. At the same moment the probability of more than \(U^{-6}N\) changed \textbf{parity leaves} is at most \(\exp(2(\mathrm e-1)U^{-8.25}N-U^{-6}N/2)\). Use the old order and expose a still independent proposal when its step is reached; count each parent once with its one or two leaves. These estimates are on the joint experiment, not conditional on a future success or the raw tests. The extra failure probabilities sum to less than \(N^{-10}\).

Consequently use in \hyperref[src:Direct-path-size]{Direct-path-size} (DE) \FitDisplay{P_0,P_1\le 4U^{.2}q_0+1000v<U^{13.22}v,\qquad
 H\le U^{-6}N,\qquad E\le V,\qquad R_q\le4V.} The latter two bounds are on the immutable erasures and the \textbf{raw slot} exclusions respectively; larger preliminary normal omissions are not raw exclusions. With \(c=10^{-2000}>U^{-9}\), \(p_-\delta_->U^{-1}\), and \(m_0\ge p_-\delta_-/2\), these imply \FitDisplay{R_q+2R_q/\delta_-\le N^{.7},\qquad
 H+P_0E+P_0<p_-\delta_-N/1000,\qquad
 p_-\delta_-N/(1000\max(P_0,P_1,1))>N^{.5},} \FitDisplay{P_1<cN/v,\qquad (P_1+2)/(\delta_-Nm_0^2)<(p_-\delta_-/100)^2 .} For example \(P_0 E/N\le U^{31.47}N^{-.99826}<U^{-4}\), and \((.5-.00054)36>13.22+1+3/224\). As in \hyperref[src:Delayed-masks]{Delayed-masks}, compare the provisional independent witnesses with the actual survivors, not an independent final set.

\subsubsection*{4. Entry arithmetic}

Use the larger-P stock and \hyperref[src:Retained-parity-clipping]{Retained-parity-clipping}: \FitDisplay{\gamma_E=10^{-531},\quad \gamma_D=10^{-557},\quad
 \Gamma=10^{-597},\quad a_A=10^{-852},\quad b_0=10^{-770},
 \qquad c=\xi_{\rm path}=10^{-2000}.} Here \(p_-=1.75\cdot10^{-166},\ p_-\delta_-=8.75\cdot10^{-207},\
 X^4<Y<10^{168},\ X^2Y^2<U^2,\ 1/a_A<U^4\). At the worst \(u=224\) the structural costs are \FitDisplay{2\cdot10^{10}X^4Y\zeta<6.0\cdot10^{-771},\qquad
  2\cdot10^8X^2Y\zeta<8.3\cdot10^{-857}.} For the substitution in Weighted-spokes §4 one need not retain its old \(1/S\le X/10^5\): \(1/S\le X\) already gives the two-order internal cost \(4\cdot10^6 XY\zeta/S^3\le4\cdot10^6X^4Y\zeta\) and the incidence-column cost \(4\cdot10^4XY\zeta/S\le4\cdot10^4X^2Y\zeta\); the remaining upper comparisons use \(Y\ge X^4\). These fit the same doubled constants. They fit \(b_0\) with \(X(a_A+2/N)\) and scalar errors, and \(a_A/1000\) with the measured upper losses. The relevant comparisons including the relaxed preliminary term are \FitDisplay{\begin{aligned}
100(U^{-5.65}+10XU^{-10.25}+2\nu+2U^{-5.7})&<10^{-1263}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
10^5X^3\zeta&<10^{-985}<\Gamma p_-^2\delta_-/10^8,\\
10U^{-15}+2\nu+2U^{-5.7}&<10^{-1276}<\Gamma p_-^4/10^8,\\
120U^{-7}+16(\nu+4U^{-6.25})&<10^{-1331}<\Gamma p_-^4/10^5,\\
(2Xa_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6.
\end{aligned}} The third line concerns only actual expenditure. The other entry comparisons are unchanged: \(\Gamma<(p_-\delta_-/100)/10^4,\ 12a_A/\delta_-<\Gamma/10^5\) and \(a_A<\min\{\Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,\Gamma p_-\lambda_-/10^5\}\).

Finally \(X^5<(U/10^6)^2,\ 1/\epsilon_S<U^2\). Using §1's physical marks in Weighted-spokes §5 gives the doubled S structural charge \FitDisplay{2\cdot10^{14}X^2(U/10^6)^3\zeta<2\cdot10^{-364}.} This uses at most three normalized auxiliary tags, with the same smaller-term comparison there. Together with scalar, sparse and measured costs \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) this fits \(\epsilon_S/1000\). The S terminal order \(10^{6240}\) is unchanged. The independent path-order floor \(10^{8100}\) still applies, including when \(U^r\) is smaller. \(\square\)
\subsection{Separate the Kernel Margin from the Number of Terminal Leaves}\label{src:Spokes-37}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-37.md}\par\smallskip\noindent\emph{Separate the kernel margin from the number of terminal leaves}\par\smallskip
Use \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply} in its \textbf{both-branches} form. The classification and C thresholds have not changed: \FitDisplay{\Gamma_C=2.10\cdot10^{-39},\qquad \theta=10^{-39}.} The row number 37 refers only to the enlarged path parameters. This is a conditional transfer and supply calculation, not an independent proof of the public tests, matching, local bounds or joined order.

\subsubsection*{1. The margins}

In the non-C case each normalized guest with \(c_i=(s_i-1)^+\), \(P_i\) leaf parents and \(h_i\) hubs has at least \(c_i-P_i-2h_i\) nonhub core edges, and in addition at least \(P_i-h_i\) distinct nonhub pendant edges. Here omit the singleton from these two estimates; its contribution to \(c\) is zero. The first assertion is the core-leaf incidence estimate in Direct-stock §3; the second uses an arbitrary leaf per nonhub parent. These two edge sets are disjoint. Thus on \textbf{both} branches, independently of the number of parents retained for actual requests, \FitDisplay{S\ge\frac{\sum c_i-3\sum h_i}{nN}>
   1.049\theta-\frac{6\theta N^2}{10^6 nN}>\theta .} This uses that the free-pin edges are incident to original hubs and does not invoke an output of the later sorted insertion.

Accordingly take for the common bulk margin and reciprocal cap \FitDisplay{\kappa_S=\kappa_P=\kappa=\theta/10=10^{-40},\qquad
 h=200/\kappa=2\cdot10^{42},\qquad X=8.5\cdot10^{42}.} This replaces \(\kappa_S=\delta_S/4\) \textbf{in the bulk}. Keep the actual S leaf count \(\delta_S=10^{-41}\), raw protection \(\chi=10^{-44}\), precision \(\epsilon_S=10^{-354}\) and the original S terminal argument. Keep the path fraction upper bounds \FitDisplay{(\delta_+,\lambda_+,\sigma_{0,+},\sigma_{1,+})=
              (10^{-41},10^{-85},10^{-90},10^{-267})} with full-\(N\) rounding and half lower bounds.

Here are the checks for this change of margins, including the use of \(\delta_P\le\kappa/10\) instead of the assumption in \hyperref[src:Spokes-38]{Spokes-38}. * The input kernel in \hyperref[src:Effective-S-terminal]{Effective-S-terminal} §1 has one-site densities in \([S/3,2-S/3]\), using \(a_{\rm law}=1-S/2\) and the same sorted loss. More explicitly, use \hyperref[src:Original-hubs]{Original-hubs} §1 and \hyperref[src:Weighted-erasure]{Weighted-erasure} §1, not an assumption that the extra caps bar only a fraction \(\delta_S^2/100\) at every step. The full exclusion ratio \(16U^{-.2}+\omega_g/10\) is smaller than \(\kappa/4\), so the preliminary load bound and heavy maximizing-prefix argument apply. At an overloaded maximum the last pile has size at least \(S-\kappa/2>\kappa/2\), and all earlier piles were at least this large. Hence at most \(4/\kappa\) occurrences per host, each at cost at most \(2q_0,N\), keep both extra caps inactive throughout this prefix. The other exclusions \(q_0+2U^{.2}q_0^2<\omega_g N/10\) are negligible even against \(\delta_S^2N/100=\theta^2N/10^6\). This recovers the maximizing-step accuracy in (1); the underloaded case needs no such step. The P tilt costs at most \(600\lambda_+^2/S^2<\kappa/100\). The separate exceptional restrictions at the stated precision have errors \(<\kappa/100\) on the permitted entries, and the P endpoint laws are uniform. Thus the one-site bounds there, including S terminal tips, can be taken as \([3\kappa,2-3\kappa]\). The combined pin and forecast position mass at an allowed slot remains at most \((2-3\kappa)(n+1)/N<1-\kappa\), counting all tip positions as well in S. Equivalently, in \hyperref[src:Atom-bulk]{Atom-bulk} §2 use these bounds on each distribution contributing to \(A,F,B^*\). At a restricted slot the pin mass alone has the same upper bound by nonnegativity and the permitted one-site bound, with forbidden entries absent. Physical base pin load is at most \(1-.49S\) plus the exceptional errors by \hyperref[src:Bulk-integration]{Bulk-integration}; at a pair of exceptional hosts the directions are absent. In particular both pre-protection pin maxima are below \(1-\kappa/2\). * In P, \(\lambda_+\le\delta_-^2/100\). The raw slot has probability at most \(\delta_++10\lambda_++2a_A+2/N<.101\kappa\), and the raw physical protection has probability at most \(33\lambda_+^2<.001\kappa\). The corresponding probabilities in S are both \(\chi\). A surviving pin entry has \textbf{one physical and one slot} protection denominator. Its weighted load bound, using the larger of the S and P pin inflations, is \FitDisplay{\frac{(1+U^{-5})(1-\kappa/2)}
                       {(1-.101\kappa)(1-.001\kappa)}
                        <1-\kappa/10 .} This is the precondition of the locality and pilot estimates, without using the old \(\kappa/50\) slot cap. On a P slot pay the raw fraction, \(\kappa/20\) normal slack and \(\kappa/100\) each for shadow and backup. On an S slot pay \(\kappa/20\) twice for the normal and terminal slacks and \(\kappa/100\) each for shadow and backup. The raw slot protection is included in the terminal intensity in S (even counting it again would fit). Both sums cost less than \(\kappa/5\), with spare room for the same small errors and inflation. * In S the terminal site intensity \(B_i^*(y)+\kappa/20\) and the terminal physical intensity \((\lambda_S-2\epsilon_S)J^*\) exceed \(\chi\), where \(\lambda_S\) is the actual reserved leaf fraction. As in \hyperref[src:Mutable-S]{Mutable-S}, keep the same physical subdivision of protected pairs, using the actual offers \(200/U\) and \(\chi>600/U\). Since \(S\ge\theta\), \((S-\lambda_S+\epsilon_S)J^*\ge .49(S-1.01\delta_S)>.4\theta\). In P the normal physical probability is at least \(.48S\). The marginal and transition reciprocals needed in the bulk retain the bounds in \hyperref[src:Mutable-Q]{Mutable-Q} and \hyperref[src:Separate-shadow]{Separate-shadow}: transition densities at most \(10/S\) on the permitted laws (or use \(10/\delta_S\) in S), normal and terminal slot reciprocals at most \(20/\kappa\), shadow and backup slot reciprocals at most \(100/\kappa\), all below \(X\). Unused formal values at most \(4/\delta_S\) also fit. The small S raw protection probability is \textbf{not} used as a reciprocal in this list: the raw witness estimates involve indicators, the normalized terminal slot divides by the full site intensity on permitted entries, and the physical subdivision uses its own specified factor. The effective terminal proof keeps the same request supply, \(\chi,\lambda_S\), shift and terminal error, including its original weaker lower bounds. In particular its estimates requiring \(S\ge8\delta_S\) still hold.

Thus this is a change to the bulk margin and the P mask sizes, not a rescaling of the final S witnesses or any old constants attached to \(\delta_S\).

\subsubsection*{2. Lower height}

Use \(U=10^u,\ 230\le u\le235,\ N=2n+1\ge U^r,\ r=38\) or \(39\), \(x=13,\ z=.95\), and retain the definitions of \(K,T,e,\zeta,\eta,b,v\) of Spokes-38. Use all the actual entry, exposure, matching, parity and stopped hypotheses of Spokes-38, with these finite allowances: * As there keep basic accuracy \(U^{-6.40}\), grouped \(\omega_g=U^{-11.5}\), main \(U^{-12.65}\), backup \(.01\), public winner errors \(<U^{-7}/2\), restored pin term at most \(U^{-5.73}\) before common replication and scalar at most \(U^{-5.65}\). Retain the absolute majorants, the actual independent injections, the separate geometric, closeness and centered tests (including the S witness triples at retained pin parents), actual measured sparse charges \(10U^{-15}\), \(\nu\le U^{-5.95}\) and actual incidence \(\nu+2U^{-a_{\rm rep}}\) with \(a_{\rm rep}=5.3,5.7\) respectively. The comparisons below do not derive these tests from the ambient height. * Require the verified grouped (T2) estimate and per-step, per-name and signed estimates as in Spokes-38. For the \textbf{additional preliminary normal} suppression, allow \(W/N\le U^{-12.32},\ C_*/N\le U^{-12.30}\), with the larger loss paid on precisely those normal terms supported by the separate exposure proof. This bound alone does not establish (T2). With the same \(10^7U^6\) multiplier the integrated loss is below \(U^{-6.26}\), so in (R) permit \(4U^{-6.25}\) as a four-factor charge. Retain the old step and preliminary losses \(U^{-8.25}\), \(3T|F|<U^{-12}N\), with reverse loss \(3(T/N)V_0(V_0+R_h)/N<U^{-14}\). Thus \FitDisplay{10^8 X^6(U^{-8.25}+U^{-14}+U^{-12})
 +10^7UX^3(U^{-8.25}+10U^{-12.30})+10^3U^{-7}
 < U^{-6.5}.} The common bound of Spokes-38, including \(4\cdot10^{12}\), is still below \(U^{-5.65}\). The larger errors neither spend raw edges nor provide an excuse to omit a normal comparison. * Match using an independently checked ordinary lemma and proposal schedule at this height. In particular \(N^{.3}>4\mathrm e\Pi^2\) when \(\Pi\le U^{5.1}\). No \(B\le U^{5.01}\) assumption is made in this transfer; \(2K+2<U^{5.011}\).

Indeed \(v\le N^{.0005}\) from \(N\ge10^{8740}\). We have \FitDisplay{K/T,\ B_0/N<U^{-19},\quad
 8\zeta U^zK^2/T<U^{-18.9},\qquad T/Y_*>N^{.63}\quad(Y_*\le U).} For the middle estimate use \hyperref[src:Shorter-epoch]{Shorter-epoch} §1's actual \(\zeta\)-scale link stop, with both old and new endpoints charged the full link degree. Here \(8\cdot101^2<U^{.022}\); the upper exponent is at most \(-38(.9995)+13+.95+10+.022+4/230-5<-18.9\). This pays \(U^{-15}\) for that geometric source and both small-set bounds in Spokes-38, without asserting the same strength for the cruder unweighted incidence cap. For the last estimate \((.37-.0005)38>14\).

In particular the old and new losses and post-sorting exceptional counts in Direct-stock fit even with \(U^{-19}\) in place of \(U^{-20}\) in Spokes-38 §1. Moreover, with \(Y=100/p_-\) in P, \FitDisplay{12B_0 XY^2<10^{-10}X\zeta p_-^2N,\qquad
 \lceil Y/\zeta\rceil\omega_g/\zeta\le 2\cdot10^{164}U^{-1.5}<10^{-180}.} The all-set and intersection inequalities of Spokes-38 remain valid: \(10\log(\mathrm e/(10\zeta))<36000,\ N/(4Y^4)>N^{.9}\). The grouped exponent \(N/(10^5U^{23})>N^{.39}\); the late-secondary exponent exceeds \(N^{.38}\) by \(.62\cdot38>14+2+12(.188)+5+6/230\). Thus both pay their polynomial unions as before. The compensated one-site and all-guest centering still use \(2X^3\le U^{.61}\) and exponent at least \(10^{-5}U^{.2}v\). All actual backup tests are retained, with \(96U^2 K/T<1,\ 4 KU^2<10^4N,\ .99-12X\zeta>.98,\ 2X(10^4+10^5)\nu<U^{-5.7}/10\), and the two independent tail comparisons of Spokes-39 unaffected.

\subsubsection*{3. Revised stock arithmetic}

Take \FitDisplay{\gamma_E=10^{-541},\quad\gamma_D=10^{-567},\quad
 \Gamma=10^{-607},\quad a_A=10^{-875},\quad b_0=10^{-789}.} Use the retained forecast route of \hyperref[src:Retained-parity-clipping]{Retained-parity-clipping} with \(c=\xi_{\rm path}=10^{-2000}\); here \(1/c<U^9\). The actual (DE) conditions still apply. Put \(p_-=7\lambda_-^2=1.75\cdot10^{-170}\); then \(p_-\delta_-=8.75\cdot10^{-212}>U^{-1},\ X^4<Y<10^{172},\ X^2Y^2<U^2,\ 1/a_A<U^4,\ \Gamma<(p_-\delta_-/100)/10^4\).

Use \(u=230\) as the worst case. The structural costs are \FitDisplay{2\cdot10^{10} X^4Y\zeta<6.0\cdot10^{-793},\qquad
   2\cdot10^8 X^2Y\zeta<8.3\cdot10^{-881}.} They fit \(b_0\) with \(X(a_A+2/N)\) and scalar error, and \(a_A/1000\) with sparse, scalar, matching and measured losses. The terminal inequalities in this row are \FitDisplay{\begin{aligned}
 100(U^{-5.65}+10XU^{-12.30}+2\nu+2U^{-5.7})
   &<10^{-1297}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10^5X^3\zeta&<10^{-1012}<\Gamma p_-^2\delta_-/10^8,\\
 10U^{-15}+2\nu+2U^{-5.7}
   &<10^{-1310}<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-6.25})
   &<10^{-1367}<\Gamma p_-^4/10^5,\\
 (2Xa_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6 .
\end{aligned}} The third comparison, threshold \(9.37890625\cdot10^{-1295}\), charges \textbf{actual} spending. The fourth telescopes the larger integrated (R) allowance for four factors exactly as in \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} §4. Also \(12a_A/\delta_-<\Gamma/10^5\) and \(a_A<\min\{\Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,\Gamma p_-\lambda_-/10^5\}\).

In S the original comparisons \(600/U<\chi,\ X^5<(U/100)^2\) and \(1/\epsilon_S<U^2\) hold. The doubled structural allowance \(2\cdot10^{14}X^2(U/100)^3\zeta<2\cdot10^{-362}\), the scalar and sparse costs, and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) fit \(\epsilon_S/1000\). The terminal S order \(10^{6240}\) is unchanged. This completes the conditional comparison only. \(\square\)
\subsection{An Enlarged P Protection Allowance at the Original Core Threshold}\label{src:Spokes-38}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-38.md}\par\smallskip\noindent\emph{An enlarged P protection allowance at the original core threshold}\par\smallskip
This is a \textbf{conditional entrance estimate}, using \hyperref[src:Spokes-39]{Spokes-39}, \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply} and the same ordinary laws. It gives neither the exposure nor the matching nor the terminal A--G theorem. The true core parameters remain \FitDisplay{\Gamma_C=2.10\cdot10^{-39},\qquad \theta=10^{-39},
 \qquad \kappa_S=\theta/400,\quad\kappa_P=\theta/10 .} Only certain P parameters use the numerical row formerly associated with stock \(10^{-38}\); \textbf{there is no claim} of that larger combinatorial stock. Use \(U=10^u,\ 235\le u\le240,\ X_S=10^{44},\ X_P=8.5\cdot10^{43}\), with \(X\) denoting the respective upper bound. Thus \(100\log U<h=200/\kappa\le X<U^{.188}\). The smaller P cap bounds the same reciprocals: \(10/S\), the vacancy and shadow bounds \(20/\kappa_P,100/\kappa_P\), the backup slot \(100/\kappa_P\), and the normal physical factor. It does not reduce any actual sampled intensity.

\subsubsection*{1. Change of the reserve size}

In the P application alone allow the following upper endpoints, using their halves for lower bounds and retaining full-\(N=2n+1\) integer quotas: \FitDisplay{(\delta_+,\lambda_+,\sigma_{0,+},\sigma_{1,+})
   =(10^{-42},10^{-87},10^{-92},10^{-272}).} In particular the required number of path rows and the number per row are still \(\lambda_P N\) with \(\lambda_P\le\theta/10^5\), and the parity count is \((1+\delta_P)N\) with \(\delta_P<.01\). The membership and exceptional losses in Direct-stock continue to fit since \(B_0/N,K/T<U^{-20}\), \(4/K+4q_0/N+B_0/N<\theta/10^6\) and \(200U^{.2}q_0/(\kappa^3 N)<\min(\theta/10^6,\lambda_-/2)\), where \(q_0=3N/T,\ B_0=7N/(eT)\). In particular \(S\ge\theta\) for P before sorting.

Replace \(\delta_P\le\kappa_P/1000\) in the bulk hypotheses of \hyperref[src:Path-AB]{Path-AB}, its tuned variant and \hyperref[src:Bulk-integration]{Bulk-integration} by \(\delta_P\le\kappa_P/100\). The comparison to the kernel margin is used to accommodate the independent protections. In detail, \(\lambda_+\le\delta_-^2/100\), \(600\lambda_+^2/S^2<\kappa_P/100\), and \FitDisplay{\delta_P+10\lambda_++a_A+2/N<\kappa_P/50,\qquad
      0<p-2a_A\le p<\kappa_P/50.} Here \(a_A=10^{-894}\) and \(7\lambda_-^2\le p\le 33\lambda_+^2\) as in the path quotas. This covers the raw slot for each path or parity group. The pin base maximum \(1-\kappa_P/5\), inflated by \(1+U^{-7}\) and divided by the two survival factors, stays below \(1-\kappa_P/10\). The ideal combined load at a slot is at most \(1-\kappa_P/3\); paying \(\kappa_P/20+\kappa_P/100+\kappa_P/100+\kappa_P/50\) for normal slack, shadow, backup and protection still leaves more than \(\kappa_P/5\) for inflation and small errors. The physical subdivision uses exactly the old fractions of the raw mask. These are the same protection and normalizer bounds, not a change to the raw-bit comparisons. All stock ratios, deviations and actual A--G inputs other than these bulk comparisons must still be verified separately.

\subsubsection*{2. Supporting heights}

Take \(N\ge U^r,\ x=13,\ r=39\) or \(40\), respectively \(z=.95\) or \(1\) in the cap \(\lfloor T/(U^z K^2)\rfloor\). Use \(v=\log N,\ T=U^{-13}N/v,\ K=\lceil100U^5\rceil,\ \eta=b=U^{-5},\ e=\eta/1000,\ \zeta=10^4\eta\). Keep the actual structural, signed, stopped, grouped, backup, parity and public tests of Spokes-39 §1, and the following bounds: * Basic \(U^{-6.40}\), grouped \(\omega_{\rm g}=U^{-11.5}\), main \(U^{-12.65}\), backup \(.01\), actual pin winner errors \(<U^{-7}/2\), restored public pin term at most \(U^{-5.73}\) before common replication, total scalar \(U^{-5.65}\). Keep the actual independent-injection estimates and absolute tests. * Keep old step and preliminary losses \(\le U^{-8.25}\), exceptional \(3T|F|<U^{-12}N\), and allow reverse \(3(T/N)V_0(V_0+R_h)/N<U^{-15}\). Use \(W/N\le U^{-13.33}\) only for preliminary normal suppressions, \(C_*/N\le U^{-13.31}\), actual sparse cost \(10U^{-15}\). Require the verified grouped (T2) comparison, not the coarse double-prescription range for a single site. * Use \(\nu\le U^{-5.95}\), actual full incidence \((\nu+2U^{-a_{\rm rep}})N\) with \(a_{\rm rep}=5.3,5.7\) for S,P respectively. Keep all pre-match and actual weighted repair tests.

Indeed \(v\le N^{.00048}\) from \(N\ge10^{9165}\). At the minimum and hence at all larger orders we have \FitDisplay{K/T,\ B_0/N<U^{-20},\qquad
 8U^zK^2/T<U^{-(r-13)+10.041+z}<U^{-15}.} For the latter use \(8\cdot101^2<U^{.021}\) and \(.00048r\le .0192\). This pays the same three bounds \(U^{-15},\zeta/Y,10\zeta/Y^2\) on saturated partners for \(Y\le U\). Also \(12B_0XY^2<10^{-10}X\zeta p_-^2N\), \(10^3UX^6K/T<U^{-17}\). The adaptive set and intersection inequalities persist: \(10\log(\mathrm e/(10\zeta))<36000\), \(N/(4Y^4)>N^{.9}\) for P with \(Y=100/p_-\), and the grouped singleton quotient satisfies \FitDisplay{\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta\le 2\cdot10^{168} U^{-1.5}<10^{-184}.} The grouped exponent \(N/(10^5U^{23})>N^{.40}\); the late-secondary exponent also exceeds \(N^{.40}\) since \(.6\cdot39>14+2+12(.188)+5+6/235\). Use the actual compensated basic stop of Spokes-39; its exponent remains above \(10^{-5}U^{.2}v\). The old-primary envelope still fits \(U^{-6.5}\) using \(10U^{-13.3}\) for the extra preliminary errors instead of \(10U^{-14.1}\). With the stated inputs, \FitDisplay{4\cdot10^{12}\left(U^{.61-6.40}+U^{5.5-11.5}
  +U^{-5.73}+8KX^6U^{-12.65}+U^{-6.5}+U^{-7}\right)<U^{-5.65}.} For (R), \(10^7U^6 C_*/N<U^{-7.27}\). Even if the separate integrated comparison uses \(4U^{-7.25}\) instead of \(4U^{-8}\), telescope (R) in \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} §4 with this larger term as in §3 below. This is not an additional fraction of raw physical edges spent.

For \hyperref[src:Backup-mass]{Backup-mass} and \hyperref[src:Predictable-repair]{Predictable-repair} use precisely the Spokes-39 §1 checks: \(96U^2 K/T<1,\ .99-12X\zeta>.98,\ 4KU^2<10^4N\), and both stated tails below \(N^{-100}\). We have \(T/Y_*>N^{.64}\) for \(Y_*\le U\), since \((.36-.00048)39>14\), and \(2X(10^4+10^5)\nu<U^{-5.7}/10\). The multiplicity test \(N^{.3}>4\mathrm e\Pi^2\) holds whenever the sharper \(\Pi\le U^{5.1}\) from the actual proposal and repair schedules is verified.

\subsubsection*{3. Numerical transfer at the new P row}

Take \FitDisplay{\gamma_E=10^{-551},\quad\gamma_D=10^{-577},\quad
 \Gamma=10^{-617},\quad a_A=10^{-894},\quad b_0=10^{-807}.} We have \(p_-=7\lambda_-^2=1.75\cdot10^{-174},\
 p_-\delta_-=8.75\cdot10^{-217}>U^{-1}\). Now \(X_P^4=5.2200625\cdot10^{175}<Y=100/p_-<10^{176}\), \(X_P^2Y^2<U^2\), \(1/a_A<U^4\) and \(\Gamma<(p_-\delta_-/100)/10^4\). The actual clipping reciprocal is \FitDisplay{\log_{10}\frac{9\cdot10^8}{\Gamma p_-^{16}\delta_-^{16}
                \sigma_{1,-}^2}=4627.484\ldots<20\log_{10}U.}

Evaluate at \(u=235\) and, only for upper bounds, replace \(X_P\) by \(10^{44}\). The lower and upper structural costs \(2\cdot10^{10}X_P^4Y\zeta,\ 2\cdot10^8X_P^2Y\zeta\) are below \(1.15\cdot10^{-809},\ 1.15\cdot10^{-899}\) respectively. They fit \(b_0\) with \(X_P(a_A+2/N)\) and scalar error, and \(a_A/1000\) with the actual sparse, scalar, matching and repair charges. The terminal comparisons are \FitDisplay{\begin{aligned}
 100(U^{-5.65}+10X_P U^{-13.3}+2\nu+2U^{-5.7})
      &<10^{-1325}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10^5X_P^3\zeta&<10^{-1034}<\Gamma p_-^2\delta_-/10^8,\\
 10U^{-15}+2\nu+2U^{-5.7}
      &<10^{-1339}<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-7.25})&<\Gamma p_-^4/10^5,\\
 (2X_P a_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6 .
\end{aligned}} Only the third line uses the four-raw \textbf{actual} spending comparison, with threshold \(9.37890625\cdot10^{-1321}\); add no generic scalar or preliminary suppression error there. Also \(12a_A/\delta_-<\Gamma/10^5\) and \FitDisplay{a_A<\min\{\Gamma\delta_-^2/(9\cdot10^5),\
               \delta_-^2p_-/10^5,\ \Gamma p_-\lambda_-/10^5\}.} These estimates improve for larger \(U\).

For S keep \(\delta_S=10^{-41},\ \chi=10^{-44},\ \epsilon_S=10^{-354}\). Again \(600/U<\chi,\ X_S^5<(U/100)^2\), and the doubled structural cost \(2\cdot10^{14}X_S^2(U/100)^3\zeta\le2\cdot10^{-370}\) together with the separate scalar, sparse and measured costs from Spokes-39 fits \(\epsilon_S/1000\). This completes the conditional comparisons. \(\square\)
\subsection{Spokes with the Direct Core Stock and Shorter Geometry}\label{src:Spokes-39}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-39.md}\par\smallskip\noindent\emph{Spokes with the direct core stock and shorter geometry}\par\smallskip
This extends the \textbf{conditional entrance comparisons} of \hyperref[src:Spokes-41]{Spokes-41} to \FitDisplay{(t,u)=(39,u),\quad 240\le u\le247,
 \quad\text{or}\quad (t,u)=(41,249),(43,257),
 \qquad \theta=10^{-t},\quad U=10^u,\quad X=10^{t+5}.} For \(t=39\) the classification uses \hyperref[src:Direct-stock-both]{Normalized Stock and Nonpin Supply}, including \(S\ge\theta\) independently of the number of paths. The other two rows can retain the original split. Use \(N=2n+1,\ v=\log N,\ T=U^{-x}N/v,\ 13\le x\le16\), and retain all other conventions of Spokes-41. Allow \(N\ge U^r,\ r=x+j,\ 27\le j\le30,\ 1\le z\le j-25.2\), with actual link cap \(\lfloor T/(U^zK^2)\rfloor\). Here \(z\) is the link exponent only. The lower end of this range \textbf{does not itself supply} a geometry, matching or local terminal theorem.

Require the same actual exposure, signed, stopped, weighted, parity and backup tests as there, with total scalar \(\le U^{-5.65}\), integrated (R) at most \(4U^{-8}\), and the actual sparse terms \(\le10U^{-15}\) separate from the larger preliminary normal omissions. Keep basic accuracy \(U^{-6.40}\) for \(x<14\), \(U^{-6.75}\) otherwise, grouped \(\omega_{\rm g}=U^{-11.5}\), main \(U^{-12.65}\), backup \(.01\), and \(\nu\le U^{-5.95}\), full backup incidence at most \((\nu+2U^{-a_{\rm rep}})N\), \(a_{\rm rep}=5.3\) for S and \(5.7\) for P. In place of the older pin term one can use \hyperref[src:Pin-projections]{Pin-projections} with \(\rho_{\rm pin}=U^{-7.35}\) and exterior \(U^{1.34}\). More generally require the actual winner errors \(<U^{-7}/2\), actual signed and absolute unary/extra-tag comparisons and a verified public pin term \(\le U^{-5.85}\) before the common replication factor. Do not weaken the actual injection or grouped tests.

\subsubsection*{1. Supporting heights}

At both terminal margins, \(100\log U<200/\kappa\le X<U^{.187}\). At \(t=39\) it is enough for the supply estimates of Direct-stock to use \(K/T,B_0/N<U^{-21}\), \(B_0=7N/(eT)\), since \(q_0=3N/T\), \(200/\kappa\le X\) and \FitDisplay{\frac{B_0+4N/K+4q_0}{N}<\theta/10^6,\qquad
 \frac{200U^{.2}q_0}{\kappa^3N}<\theta/10^6 .} These cardinalities include the possible extra parity marks. In particular the required old and new losses are paid even if the whole designated path stock is only the lower stock in that argument.

\begin{itemize}
\tightlist
\item
  We have \(v\le N^{.00047}\) from \(N\ge10^{9600}\), thus \FitDisplay{K/T,\ B_0/N<U^{-21},\quad
   8U^zK^2/T<U^{-j+10.05+z}\le U^{-15.15}.} For the latter use \(8\cdot101^2<U^{.021}\) and \(.00047r\le .02162\) at the minimum, then monotonicity of \(v/N\). Retain \(10^3UX^6K/T<U^{-17}\), \(12B_0XY^2<10^{-10}X\zeta p_-^2N\) and the adaptive, categorical and intersection bounds in Spokes-41; their logarithmic bounds still fit \(10\log(\mathrm e/(10\zeta))<36000\), \(N/(4Y^4)>N^{.9}\). The grouped singleton bound is now \FitDisplay{\lceil Y/\zeta\rceil\omega_{\rm g}/\zeta
    \le 2\cdot10^{4t+16}U^{-1.5}<10^{-187}.} The prespecified capture uses the same positive conditional majorant, not a public pin denominator error on each exceptional name.
\item
  The grouped exponent \(N/(10^5U^{23})>N^{.424}\), and the late-secondary exponent at \(U^{-7}\) exceeds \(N^{.4}\) since \(.6\cdot40>14+2+2.4+5+6/240\). Use \hyperref[src:Compensated-basic]{Compensated-basic}'s actual \(400N\) compensator, all-guest two-position centering, and one-site divisor \(2X^3\le U^{.61}\). Its basic exponent still exceeds \(10^{-5}U^{.2}v\); the special-first and secondary estimates use the true link counts. Require old step and preliminary losses \(\le U^{-8.25}\), exceptional \(3T|F|<U^{-12}N\), and reverse \(3(T/N)V_0(V_0+R_h)/N<U^{-16}\). The larger preliminary omissions affect only the normal edge and normal slot, never a raw, direct, backup or actual physical count. It suffices that \(W/N\le U^{-14.1}\) and \(C_*/N\le U^{-14.08}\), since \(10^4(2UX^6)W/N<\omega_{\rm g}/100\) and \(10^7U^6C_*/N<U^{-8.05}\). Thus in the OP scalar estimate of Spokes-41 replace \(10U^{-14.2}\) by \(10U^{-14.1}\), retaining the same \(U^{-6.5}\) bound. Even with the general pin term the combined estimate holds: \FitDisplay{4\cdot10^{12}\big(
   U^{.61}\omega_{\rm b}+U^{5.5}\omega_{\rm g}+U^{-5.85}
   +8KX^6U^{-12.65}+U^{-6.5}+U^{-7}\big)<U^{-5.65}.} Here Pin-projections itself pays \(U^{1.34-7.35}=U^{-6.01}\). This inequality alone is not a public test.
\item
  For clarity, the local heights of \hyperref[src:Backup-mass]{Backup-mass} are also valid here. Its actual upper estimates for old, new and pin primaries follow with the same \(400N\) cap from the separate one-sided tests there and the new accuracy above; no height power enters them directly. The joint meeting contribution uses \(96U^2K/T<1\); the extra backup-color conditional numerator uses its own \(.01\) test and \(.99-12X\zeta>.98\). The raw row tail \(2N\exp(-N/(4U))\) and the secondary tail \(N\exp(-1000N^2/(4KU^2))\) are each \(<N^{-100}\). Also \(4KU^2<10^4N\). This proves the same individual and total coefficient bounds (1) at the new order. Retain the actual \hyperref[src:Predictable-repair]{Predictable-repair} weighted tests, including the variable-parent estimate and offsets: \(2X(10^4+10^5)\nu<U^{-5.7}/10\) as before.
\end{itemize}

\subsubsection*{2. The new stock}

For the two prior rows every terminal comparison of Spokes-41 remains valid. In the marked inequality use \(10XU^{-14.1}\) in place of \(10XU^{-14.2}\); the former is below \(U^{-13}\) and does not come close to consuming even the tight \(100U^{-5.65}=10^{-1450.05}\) margin in the \(t=43\) row. For \(t=39\) use \FitDisplay{\delta_-=10^{-43}/2,\quad\lambda_-=10^{-89}/2,\quad
 \sigma_{0,-}=10^{-94}/2,\quad\sigma_{1,-}=10^{-282}/2,} \FitDisplay{p_-=7\lambda_-^2=1.75\cdot10^{-178},\qquad
 \Gamma=10^{-638},\quad a_A=10^{-913},\quad b_0=10^{-829}.} Then \(Y=100/p_-\) satisfies \(X^4\le Y<10^{180},\ X^2Y^2<U^2\); \(p_-\delta_-=8.75\cdot10^{-222}>U^{-1}\), \(\Gamma<(p_-\delta_-/100)/10^4\), \(1/a_A<U^4\).

Here and below take \(u=240\) for the worst case, with the sharper \(u=241\) values given as well. The lower and upper structural costs \(2\cdot10^{10}X^4Y\zeta,\ 2\cdot10^8X^2Y\zeta\) are bounded respectively by \(1.15\cdot10^{-830},1.15\cdot10^{-920}\), or \(1.15\cdot10^{-835},1.15\cdot10^{-925}\) at 241. They fit \(b_0\) with \(X(a_A+2/N)\) and the scalar allowance, and \(a_A/1000\) with the scalar, incidence and matching charges. Keep the integrated losses separate. We have \FitDisplay{\begin{aligned}
 100(U^{-5.65}+10XU^{-14.1}+2\nu+2U^{-5.7})
   &<10^{-1353}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10^5X^3\zeta&\le10^{-1059}<\Gamma p_-^2\delta_-/10^8,\\
 10U^{-15}+2\nu+2U^{-5.7}&<10^{-1367}<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5,\\
 (2Xa_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6 .
\end{aligned}} At 241 the first three left sides are \(<10^{-1359},=10^{-1064},<10^{-1373}\), respectively. The four-raw threshold is \(9.37890625\cdot10^{-1358}\); it uses only \textbf{actual spending}. Also \(b_0/p_-<10^{-651},\ 12a_A/\delta_-<\Gamma/10^5\) and \FitDisplay{a_A<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
         \Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,
         \Gamma p_-\lambda_-/10^5\},} with last endpoint \(8.75\cdot10^{-911}\). For the same parity and delayed-mask tests \(1/c<10^{4749}<U^{20}\).

In S at \(t=39\) take \(\delta_S=10^{-41},\chi=10^{-44},\epsilon_S=10^{-354}\). Again \(600/U<\chi,\ X^5<(U/100)^2\); keep \(200/U\) physical offers. The doubled cost \(2\cdot10^{14}X^2(U/100)^3\zeta\le2\cdot10^{-380}\) (at 241, \(2\cdot10^{-382}\)) plus the scalar, sparse and measured costs \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) fits \(\epsilon_S/1000\). This closes the conditional entrance only. \(\square\)
\subsection{Spoke Transfers with the Compensated Basic Tolerance}\label{src:Spokes-41}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-41.md}\par\smallskip\noindent\emph{Spoke transfers with the compensated basic tolerance}\par\smallskip
This note is a \textbf{conditional entrance comparison}, not a stock, geometry, matching or terminal theorem. Use \hyperref[src:Spokes-43]{Spokes-43}, \hyperref[src:Spokes-50]{Spokes-50} and their earlier transfers through \hyperref[src:Short-repair-spokes]{Short-repair-spokes}, with either row \FitDisplay{(t,u)=(41,249)\quad\text{or}\quad (43,257),\qquad
 \theta=10^{-t},\quad U=10^u,\quad X=10^{t+5},} \FitDisplay{13\le x\le18,\quad r=x+30,\quad N\ge U^r,\quad v=\log N,\quad
 T=U^{-x}N/v,\quad \eta=U^{-5},\quad
 e=\eta/1000,\quad\zeta=10^4\eta,\quad K=\lceil100U^5\rceil .} Require the actual public, signed, weighted, stopped, marked and sparse comparisons as there, including the extra backup tests. Use \hyperref[src:Sliding-hubs]{Sliding-hubs} for the geometry, \hyperref[src:Compensated-basic]{Compensated-basic} for the two classes of centered tests and \hyperref[src:Secondary-messages]{Secondary-messages} for the weighted message comparisons, or their actual conclusions at the chosen parameters. In particular take grouped tolerance \(\omega_{\rm g}=U^{-11.5}\), pin tolerance \(U^{-9.38}\), main precision \(U^{-12.65}\), backup precision \(.01\), and basic centered tolerance \(\omega_{\rm b}=U^{-6.40}\) for \(13\le x<14\), \(U^{-6.75}\) otherwise. Require total restored scalar error \(\le U^{-5.65}\), integrated (R) at most \(4U^{-8}\), and actual per-name losses \(\le10U^{-15}\) apart from the same preliminary normal omissions as in Spokes-50. Use the actual matching, vacancy, incidence and missed-weight conclusions with \(\nu\le U^{-5.95}\) and complete backup incidence per host at most \((\nu+2U^{-a_{\rm rep}})N\), \(a_{\rm rep}=5.3\) in S and \(5.7\) in P.

\subsubsection*{1. Supporting estimates}

Use \(\kappa_P=\theta/10,\ \kappa_S=\theta/400\), so \(100\log U<200/\kappa\le X<U^{.187}\) in both rows. Keep the earlier slot margins and \(\kappa/100\) backup slot. The two pin inflations have at least twice the pin tolerance as slack.

\begin{itemize}
\tightlist
\item
  In \hyperref[src:Old-primary]{Old-primary} (OP), keep the single preliminary means and step exclusions at \(U^{-8.25}\) or less, not the looser basic centered accuracy. Use the reverse cost \(3(T/N)V_0(V_0+R_h)/N<U^{-19}\) and the exceptional-mass bound \(3T|F|<U^{-12}N\), \(|F|\le U\). Retain the two temporal directions of the old occupation tests. The compensator exponent at unit scale is at least \(10^{-5}U^{.2}v\), since \(x-2(6.40)\ge.2\) in the first range and \(x-2(6.75)\ge.5\) in the second. In particular \(40V+\omega_{\rm b}N\ll\eta N\) for the exceptional basic hits. The actual special-first and secondary charges still use the link counts, not a high secondary multiplier on a centered basic error. The two-position internal sums including both slots are centered on the all-guest scale, not at basic accuracy. The grouped exponent \(N/(10^5U^{23})>N^{.46}\) and the \hyperref[src:Late-secondary]{Late-secondary} centered exponent at \(U^{-7}\) exceeds \(N^{.4}\) by \(.6\cdot43>14+2+2.4+5+6/249\).
\item
  The extra relation \(W\le U^{-14.2}N\) per name applies only to preliminary normal edges and slots, not raw direct masks, physical protections, backup or old incidences. Thus \(10^4(2UX^6)W/N<\omega_{\rm g}/100\). With \(C_*<U^{-14.22}N\), \(10^7U^6 C_*/N<U^{-8.18}\) fits inside (R). The OP and late terms other than the separately charged basic and grouped centering fit \FitDisplay{10^8X^6(U^{-8.25}+10U^{-14.2}+U^{-12})
   +10^7UX^3(U^{-8.25}+10U^{-14.2})
   +10^3U^{-7}<U^{-6.5}.} In particular the stated scalar bound accommodates the actual restorations since \FitDisplay{4\cdot10^{12}\big(
   U^{.61}\omega_{\rm b}+U^{-6}+U^{3.4-9.38}
   +8KX^6U^{-12.65}+U^{-6.5}+U^{-7}\big)<U^{-5.65}.} This does not put the basic tolerance into the predecessor, pin, prespecified-ball or singleton comparisons.
\item
  With \(v\le N^{.00045}\), \(B_0=7N/(eT)\) and link cap \(\lfloor T/(U^zK^2)\rfloor\), \(1\le z\le4.8\), one has \FitDisplay{B_0/N,\ K/T<U^{-24},\qquad
   8U^zK^2/T<U^{-19.95+z}\le U^{-15.15}.} The last fraction fits \(U^{-15},\zeta/Y,10\zeta/Y^2\) for \(Y=100/p_-\) below. Also \(10^3UX^6K/T<U^{-17}\), \(12B_0XY^2<10^{-10}X\zeta p_-^2N\). The grouped singleton comparison gives \FitDisplay{\frac{\lceil Y/\zeta\rceil\omega_{\rm g}}{\zeta}
   \le 2\cdot10^{4t+16}U^{-1.5}<10^{-193}.} For the same categorical, adaptive-set and intersection comparisons, \(10\log(\mathrm e/(10\zeta))<36000,\ 20XY^2\zeta<.001,\ \log(1/\zeta)<X,\ N/(4Y^4)>N^{.9}\). In backup \(2X(10^4+10^5)\nu<U^{-5.7}/10\); this uses the additional-tag and propagated-parent comparisons with the actual missed-weight bound of \hyperref[src:Predictable-repair]{Predictable-repair}.
\end{itemize}

\subsubsection*{2. Terminal comparisons}

In P retain \(S\ge\theta\) and uniform designated last transitions. Use the following negative base-ten exponents: the first four entries after \(t\) represent \textbf{twice} the indicated lower endpoints, and the last three are for the indicated quantities themselves. \FitDisplay{\begin{array}{c|rrrr|rrr}
 t&2\delta_-&2\lambda_-&2\sigma_{0,-}&2\sigma_{1,-}
       &\Gamma&a_A&b_0\\ \hline
 41&45&93&98&292&658&945&853\\
 43&47&97&102&299&676&977&881
\end{array}} For example \(p_-=7\lambda_-^2\) equals \(1.75\cdot10^{-186}\) and \(1.75\cdot10^{-194}\), respectively. In each row \(X^4\le Y<10^{4t+24},\ X^2Y^2<U^2,\ p_-\delta_->U^{-1},\ \Gamma<(p_-\delta_-/100)/10^4,\ 1/a_A<U^4\).

In the comparisons below a pair of expressions in brackets gives the values or bounds for the two rows, respectively. The lower structural cost \(2\cdot10^{10}X^4Y\zeta\) is less than \(1.15[10^{-859},10^{-883}]\). It fits \(b_0\) with \(X(a_A+2/N)\) and the scalar costs. The upper cost \(2\cdot10^8X^2Y\zeta<1.15[10^{-953},10^{-981}]\) fits \(a_A/1000\) with the scalar, matching and repair charges. Keep integrated losses separate. In both rows \FitDisplay{\begin{aligned}
 100(U^{-5.65}+10XU^{-14.2}+2\nu+2U^{-5.7})
   &<[10^{-1404},10^{-1450}]<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10^5X^3\zeta=[10^{-1098},10^{-1132}]
   &<[10^{-1083},10^{-1119}]<\Gamma p_-^2\delta_-/10^8,\\
 10U^{-15}+2\nu+2U^{-5.7}
   &<[10^{-1418},10^{-1464}]<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5,\\
 (2Xa_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6 .
\end{aligned}} Here \(p_-^2\delta_-\) is the smallest of the mixed products since \(p_-<\delta_-^2\). The four-raw test is for \textbf{actual spending}, not a scalar-error comparison: the preliminary larger relation does not spend raw edges. Its right side is \(9.37890625[10^{-1410},10^{-1460}]\). Also \(b_0/p_-<[10^{-667},10^{-687}]\), \(12a_A/\delta_-<\Gamma/10^5\), and \FitDisplay{a_A<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
 \Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,
 \Gamma p_-\lambda_-/10^5\},} with last endpoint \(8.75[10^{-943},10^{-973}]\). The parity and delayed-mask tests may use \(1/c<[10^{4949},10^{5141}]<U^{21}\) for \(c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\).

In S take \(\delta_S=10^{-t-2},\ \chi=10^{-t-5},\ \epsilon_S=10^{-26}\delta_S^8\). Then \(600/U<\chi,\ X^5<(U/100)^2\). Keep the physical offers \(200/U\). The doubled structural cost \(2\cdot10^{14}X^2(U/100)^3\zeta=2[10^{-394},10^{-406}]\) plus the scalar, sparse and measured costs \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) is below \(\epsilon_S/1000=[10^{-373},10^{-389}]\). This proves the conditional entrance comparisons only. \(\square\)
\subsection{Entrance Comparisons at Stock}\label{src:Spokes-43}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-43.md}\par\smallskip\noindent\emph{Entrance comparisons at stock \(10^{-43}\)}\par\smallskip
This is a \textbf{conditional transfer}, not an assertion about the preliminary law, matching, aggregate stock or terminal completion. Use \hyperref[src:Spokes-50]{Spokes-50}, \hyperref[src:Spokes-45]{Spokes-45} and their underlying \hyperref[src:Short-repair-spokes]{Short-repair-spokes} (SRS), with \FitDisplay{t=43,\quad \theta=10^{-43},\quad U=10^{257},\quad X=10^{48},
 \qquad (x,r)=(18,48)\ \text{or}\ (19,50),} \FitDisplay{N\ge U^r,\quad T=U^{-x}N/v,\quad v=\log N,\quad
 \eta=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad
 K=\lceil100U^5\rceil .} Require the actual inputs there, changing only the order, parameters and numerical tolerances below. In particular require the host and guest basic tests and grouped predecessor tests separately, the actual public (including the extra backup tests), signed and stopped conclusions, and the weighted message comparison of \hyperref[src:Secondary-messages]{Secondary-messages} or its conclusions at the new order. Use the same prespecified grouped tolerance \(\omega_{\rm g}=U^{-11.5}\), pin accuracy \(U^{-9.38}\), main precision \(U^{-12.65}\), and backup precision \(.01\). Use basic centered tolerance \(U^{-8.3}\) at \(x=18\), or \(U^{-8.25}\) at \(x=19\), with the actual basic divisors and variance estimates. Require total restored scalar error at most \(U^{-5.9}\), integrated (R) at most \(4U^{-8}\), and the SRS sparse bounds at \(10U^{-15}\) except for the same preliminary omissions allowed in Spokes-50. Use its proposal, incidence, signed, vacancy and missed tests with \(\nu\le U^{-5.95}\), and complete backup incidence per host at most \((\nu+2U^{-a_{\rm rep}})N\), where \(a_{\rm rep}=5.3\) in S and \(5.7\) in P. None of these conclusions is deduced solely from the change of stock.

\subsubsection*{1. Structural comparisons}

Use \(\kappa_P=\theta/10,\ \kappa_S=\theta/400\); thus \(100\log U<200/\kappa\le X<U^{.187}\) in both cases. Keep the actual slot margins and \(\kappa/100\) backup slot. Both pin inflations still have at least twice the pin tolerance as slack.

\begin{itemize}
\tightlist
\item
  For old nonhubs, allow preliminary single means and step exclusions \(U^{-8.25}\), and suppose \(V_0(V_0+R_h)/N\le U^2\). Then the reverse old-edge loss is at most \(3(T/N)U^2\le3U^{-16}\), and the exceptional mass \(3T|F|<U^{-17}N\) for \(|F|\le U\). Keep the actual two-hit and earlier-occupation tests. The basic old-only exponent before multipliers is at least \(10^{-5}U^{18-16.6}v\) at the first order, and larger at the second. For the new-anchor basic tests at \(x=18\) use the meeting-sensitive variance, not the unmodified \(U^{2.2}\) variance. The grouped exponent satisfies \(N/(10^5 U^{23})>N^{.51}\), and the late-secondary \(U^{-7}\) centered exponent exceeds \(N^{.5}\) since \(24>14+2+2.4+5+6/257\).
\item
  The extra relation of size \(W\le U^{-14.2}N\) per name applies only to preliminary normal edges and slots, not raw direct masks, physical protections, backup or old incidences. As in Spokes-50, \(10^4(2UX^6)W/N<\omega_{\rm g}/100\). With \(C_*<U^{-14.15}N\), \(10^7U^6 C_*/N<U^{-8.1}\) fits inside (R). For the old and late scalar terms \FitDisplay{10^8X^6(U^{-8.25}+10U^{-14.2}+U^{-17})
   +10^7UX^3(U^{-8.25}+10U^{-14.2})
   +10^3U^{-7}<U^{-6.5}.} Include this cost in the stated scalar bound. For example the total with actual basic ceiling \(2UX^6\le U^{2.21}\) fits since \FitDisplay{4\cdot10^{12}\left(U^{2.21-8.25}+U^{-6}+U^{3.4-9.38}
        +8KX^6U^{-12.65}+U^{-6.5}\right)<U^{-5.9}.} This does not replace the separate weighted-mean or signed estimates.
\item
  With \(v\le N^{.0004}\), \(B_0=7N/(eT)\) and link cap \(\lfloor T/(UK^2)\rfloor\), \FitDisplay{B_0/N,\ K/T<U^{-24},\qquad 8UK^2/T<U^{-18.95}.} The latter fits \(U^{-15},\zeta/Y,10\zeta/Y^2\) for \(Y=100/p_-\) below. In particular \(10^3UX^6 K/T<U^{-17}\) and \(12B_0XY^2<10^{-10}X\zeta p_-^2N\). The grouped singleton comparison gives \FitDisplay{\frac{\lceil Y/\zeta\rceil\omega_{\rm g}}{\zeta}
      \le 2\cdot10^{188}U^{-1.5}<10^{-197}.} Also \(10\log(\mathrm e/(10\zeta))<36000,\ 20XY^2\zeta<.001,\ \log(1/\zeta)<X,\ N/(4Y^4)>N^{.9}\). Thus the same intersection, categorical, two-direct and adaptive comparisons apply. In backup the compensator test fits since \(2X(10^4+10^5)\nu<U^{-5.7}/10\); this uses the actual missing-weight and additional-tag hypotheses, not an independent hit model.
\end{itemize}

\subsubsection*{2. Actual S and P estimates}

In P retain \(S\ge\theta\) and uniform designated last transitions. Take \FitDisplay{\delta_-=10^{-47}/2,\quad \lambda_-=10^{-97}/2,\quad
 \sigma_{0,-}=10^{-102}/2,\quad \sigma_{1,-}=10^{-299}/2,} \FitDisplay{p_-=7\lambda_-^2=1.75\cdot10^{-194},\qquad
 \Gamma=10^{-676},\quad a_A=10^{-977},\quad b_0=10^{-881}.} Then \(X^4\le Y<10^{196},\ X^2Y^2<U^2,\ p_-\delta_-=8.75\cdot10^{-242}>U^{-1}\), \(\Gamma<(p_-\delta_-/100)/10^4\), and \(1/a_A<U^4\).

The lower structural cost including the late-secondary comparison is \(2\cdot10^{10}X^4Y\zeta<1.15\cdot10^{-883}\), which fits \(b_0\) together with \(X(a_A+2/N)\) and the scalar costs. The upper cost \(2\cdot10^8X^2Y\zeta<1.15\cdot10^{-981}\) fits \(a_A/1000\) with the scalar, matching and repair charges. The integrated loss is still kept separate. The marked and raw tests satisfy \FitDisplay{\begin{aligned}
 100(U^{-5.9}+10XU^{-14.2}+2\nu+2U^{-5.7})
 &<10^{-1462}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10^5 X^3\zeta=10^{-1132}
 &<10^{-1119}<\Gamma p_-^2\delta_-/10^8,\\
 10U^{-15}+2\nu+2U^{-5.7}
 &<10^{-1464}<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5,\\
 (2Xa_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6 .
\end{aligned}} Here \(p_-^2\delta_-\) is the smallest SRS mixed product since \(p_-<\delta_-^2\). The four-raw right side is \(9.37890625\cdot10^{-1460}\) and \(b_0/p_-<10^{-687}\). Also \(12a_A/\delta_-<\Gamma/10^5\) and \FitDisplay{a_A<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
 \Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,
 \Gamma p_-\lambda_-/10^5\},} the last endpoint being \(8.75\cdot10^{-973}\). For the separate parity and delayed-mask tests one may use \(1/c<10^{5141}<U^{21}\), not \(1/c<U^{20}\).

In S, \(\delta_S=10^{-45},\chi=10^{-48},\epsilon_S=10^{-386}\). Thus \(600/U<\chi\), \(X^5<(U/100)^2\); keep physical offers \(200/U\). The doubled structural cost \(2\cdot10^{14}X^2(U/100)^3\zeta=2\cdot10^{-406}\), plus scalar, sparse and measured costs \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\), is below \(\epsilon_S/1000\). This concludes the entrance comparisons only. \(\square\)
\subsection{Spoke Comparisons on the Stock}\label{src:Spokes-45}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-45.md}\par\smallskip\noindent\emph{Spoke comparisons on the \(10^{-45}\) stock}\par\smallskip
This is an \textbf{endgame-input} substitution for \hyperref[src:Short-repair-spokes]{Short-repair-spokes} (SRS) at a smaller stock exponent and exposure order. It does not supply the stock, public geometry, entry pressure, matching or path terminal theorem by itself. Use the same hypotheses, slot offers and physical subcolors with \FitDisplay{\theta=10^{-45},\quad U=10^{266},\quad X=10^{50},
 \quad N\ge U^{52},\quad v=\log N,\quad T=U^{-20}N/v,
 \quad \eta=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta,\quad K=\lceil100U^5\rceil .} Keep the SRS §1 basic tolerance \(U^{-8.65}\) and prespecified-name tolerance \(\omega_{\rm g}=U^{-11.5}\) in their separate roles. Require the same full test and actual stopped conclusions, allowing pin precision \(U^{-9.5}\), main precision \(U^{-12.65}\) with the weighted restoration of \hyperref[src:Secondary-messages]{Secondary-messages}, total restored scalar error \(\le U^{-5.9}\), per-name sparse costs \(\le10U^{-15}\), and integrated loss (R) \(\le4U^{-8}\). Keep the old-primary, late-secondary and actual basic and attachment conditions, and \(V_0(V_0+R_h)/N\le U^3\). Use the actual matching and backup tests with \(\nu=U^{-6.15}\), pre-match bound (PB), uniform backup with the additional third physical factor, incident cap \((\nu+2U^{-a_{\rm rep}})N\) including attachments, \(a_{\rm rep}=5.3\) in S and \(5.8\) in P, as in \hyperref[src:Predictable-repair]{Predictable-repair}. These are all \textbf{inputs}, in particular the scalar bound cannot be deduced by substituting the new main precision in the old \(U^{10}\tau_{\rm main}\) proxy.

\subsubsection*{1. Structural transfer}

Both slot margins remain as in \hyperref[src:Reduced-spokes]{Reduced-spokes}, with \(\kappa_P=10^{-46},\ \kappa_S=10^{-47}/4\); \(100\log U<200/\kappa\le X<U^{.2}\). The actual unconditional backup slot is \(\kappa/100\). Keep pin inflation \(1+U^{-5}\) in S and \(1+U^{-7}\) in P; the stated pin tolerance fits half of either inflation. The SRS §1 basic exponent still dominates \(10^{-5}U^{2.7}\log N\) at its stated basic tolerance before fixed multipliers. The old forbidden mass is \(<U^{-18}N\), the normalized reverse old-edge loss is \(\le3U^{-17}\), and the additional old-primary and late-secondary scalar envelope there is \(<U^{-6.5}\), \textbf{included} in the overall scalar allowance. The late-secondary centered exponent remains above \(N^{.5}\), since \FitDisplay{52/2>14+2+2.4+5+6/266 .} Thus the unpromoted spines, predictable averaging of late tags and all structural tests there apply. The actual ordinary law retains those tags during matching.

Here \(v\le N^{.00033}\), and with \(B_0=7N/(eT)\) and link cap \(\lfloor T/(UK^2)\rfloor\), \FitDisplay{B_0/N<U^{-26},\qquad K/T<U^{-26},\qquad 8UK^2/T<U^{-20}.} In particular \(10^3UX^6 K/T<U^{-17}\) for the actual meeting terms. The last fraction fits \(U^{-15},\zeta/Y,10\zeta/Y^2\) at \(Y\le U\). For the P scales below, \(12B_0XY^2<10^{-10}X\zeta p_-^2N\), and \FitDisplay{\frac{\lceil Y/\zeta\rceil\,\omega_{\rm g}}{\zeta}
 \le 2\cdot10^{196}U^{-1.5}<10^{-202}.} The latter uses the actual grouped estimate, not a normalized pin error. Also \(10\log(\mathrm e/(10\zeta))<36000,\ 20XY^2\zeta<.001,\ \log(1/\zeta)<X,\ N/(4Y^4)>N^{.9}\). These are the parameters in the two-direct, triple, singleton, intersection and adaptive-set arguments of SRS; none requires the former upper bound \(10^{-207}\) as a target.

\subsubsection*{2. P comparisons}

Use \(S\ge\theta\) with the original designated uniform last transition. The relevant endpoints are \FitDisplay{\delta_-=10^{-49}/2,\quad\lambda_-=10^{-101}/2,\quad
 \sigma_{0,-}=10^{-106}/2,\quad \sigma_{1,-}=10^{-309}/2,\quad
 p_-=1.75\cdot10^{-202},\quad Y=100/p_-,} \FitDisplay{\Gamma=10^{-696},\qquad a_A=10^{-1009},\qquad b_0=10^{-909}.} In particular \(X^4\le Y<10^{204},\ X^2Y^2<U^2,\ p_-\delta_-=8.75\cdot10^{-252}>U^{-1},\ \Gamma<10^{-4}(p_-\delta_-/100)\), and \(1/a_A<U^4\).

\begin{itemize}
\tightlist
\item
  The lower structural cost, including late-secondary, is \(2\cdot10^{10}X^4Y\zeta<1.15\cdot10^{-912}\). With \(X(a_A+2/N)\) and scalar costs it fits \(b_0\), retaining (R) separately. The upper cost \(2\cdot10^8X^2Y\zeta<1.15\cdot10^{-1014}\) fits \(a_A/1000\) with scalar, matching and repair charges.
\item
  For the actual marked comparison, \FitDisplay{100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})
   <10^{-1540}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .}
\item
  The four raw comparisons of SRS hold: \FitDisplay{\begin{aligned}
   10^5X^3\zeta&=10^{-1171}<10^{-1157}<
   \Gamma\min\{p_-\delta_-^3,p_-\delta_-^2,p_-^2\delta_-,p_-^2\}/10^8,\\
   10U^{-15}+2\nu+2U^{-5.8}&<10^{-1542}<\Gamma p_-^4/10^8,\\
   120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5,\\
   (2Xa_A+b_0+3/n)/p_-+a_A/\delta_-&<\Gamma/10^6 .
   \end{aligned}} Indeed the second right side exceeds \(10^{-1512}\) and \(b_0/p_-<10^{-707}\). The remaining direct inequalities are \(12a_A/\delta_-<\Gamma/10^5\) and \FitDisplay{a_A<\min\{\kappa_P/100,\theta/10^4,\lambda_-^2,
   \Gamma\delta_-^2/(9\cdot10^5),\delta_-^2p_-/10^5,
   \Gamma p_-\lambda_-/10^5\},} where the last upper endpoint is \(8.75\cdot10^{-1005}\). These calculations do not replace the actual Hall and parity inputs.
\end{itemize}

\subsubsection*{3. S comparisons}

Here \(\delta_S=10^{-47},\ \chi=10^{-50},\ \epsilon_S=10^{-402}\). Then \(600/U<\chi\) and \(X^5<(U/100)^2\). The S physical subcolors still have offers \(200/U\) each. The doubled structural allowance \(2\cdot10^{14}X^2(U/100)^3\zeta=2\cdot10^{-420}\), together with the scalar, sparse and measured charges \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\), fits \(\epsilon_S/1000\). Thus the SRS actual surviving-set and marked-slot comparisons are preserved, not just the preliminary masks. \(\square\)
\subsection{Spokes at Order}\label{src:Spokes-50}
\noindent\emph{Archival source: }\nolinkurl{proof/Spokes-50.md}\par\smallskip\noindent\emph{Spokes at order \(U^{50}\)}\par\smallskip
This is a \textbf{conditional} adjustment of \hyperref[src:Spokes-45]{Spokes-45} (S45). Keep its stock \(10^{-45}\), \(U=10^{266}\), \(X=10^{50}\), \(K,\eta,\zeta\), the same slot and physical offers, matching tests and backup procedure. Use \FitDisplay{N\ge U^{50},\qquad T=U^{-19}N/\log N,\quad
 \omega_{\rm b}=U^{-8.25},\quad \omega_{\rm g}=U^{-11.5}.} Retain the actual geometry, public and restored estimates, including scalar error \(\le U^{-5.9}\), (R) \(\le4U^{-8}\), and the separate actual single-guest, grouped, old-hit, prior-use and normalized pin conclusions, with the changes below. In particular the scalar bound is a hypothesis, not obtained by substituting \(\omega_{\rm b}\) in a formula with divisor \(U^{2.5}\). Keep \(U^{-9.38}\) pin precision and \(.01\) backup precision. Require the weighted main-message estimate of \hyperref[src:Secondary-messages]{Secondary-messages}, or its conclusions at this order. Require ordinary matching accuracy \(\nu\le U^{-5.95}\), the same proposal bound and actual complete backup incidence at each host \FitDisplay{(\nu+2U^{-a_{\rm rep}})N,\qquad
                 a_{\rm rep}=5.3\ \text{in S},\quad 5.7\ \text{in P}.} The new pin tolerance fits half of either inflation (the term \(4\cdot10^{12}U^{3.4}U^{-9.38}<U^{-5.92}\) must be paid inside the total scalar bound). Neither matching nor exposure follows just from the change of order.

\subsubsection*{1. The changed charges}

For \hyperref[src:Old-primary]{Old-primary} and \hyperref[src:Late-secondary]{Late-secondary} take the S45 basic-hit, single old mean and per-step old excluded fraction tolerances at \(U^{-8.25}\) in place of \(U^{-8.65}\). The basic bound at unit scale gives exponent at least \(10^{-5}U^{19-16.5}\log N\). The late \(U^{-7}\) comparison still has exponent \(>N^{.5}\) by \(25>14+2+2.4+5+6/266\). Require \(V_0(V_0+R_h)/N\le U^2\), so the reverse basic comparison costs at most \(3U^{-17}\), while \(3T|F|<U^{-18}N\) since \(|F|\le U\). Retain the actual \(10U^{-15}\) per-name, per-step and skeleton bounds of \hyperref[src:Matched-spokes]{Matched-spokes} (MS) for physical losses, old occurrences and partner exclusions.

The \emph{preliminary normal} physical and slot prohibitions on the larger relation may have size \(W\le U^{-14.2}N\) per name. They do not delete a raw reserved edge, delete a direct mask, prohibit backup, or create a new old skeleton incidence. Use the larger bound only for these extra preliminary normal omissions. Thus the paid-edge counts of MS §§2,4 and \hyperref[src:Further-spokes]{Further-spokes} §2 retain their \(10U^{-15}\) term. Charge the larger-relation loss in the ordinary signed comparison via the assumed integrated bound (R) as in Secondary-messages §3, not as a pointwise assertion. In particular, with \(C_*<U^{-14.15}N\), its additional cost \(10^7U^6 C_*/N<U^{-8.1}\) fits inside that budget, and the fixed-anchor restoration in (T2) can use \(2UX^6\), so \(10^4(2UX^6)W/N<\omega_{\rm g}/100\). These are the same actual counts: the physical edge and two normal slots in an internal comparison and the one possible primary edge cost \(X^4\), the scaled marginal costs \(X^2\), and the only remaining possible tag is the secondary. For the ordinary primary-edge comparison use the same lower deletion of bridges, as before. For the uniform marked test even \(10XU^{-14.2}\) in place of \(XU^{-15}\) suffices. For proximity or erasure losses in the old/late envelope one may pessimistically pay \FitDisplay{10^8 X^6(U^{-8.25}+10U^{-14.2}+U^{-18})
 +10^7 UX^3(U^{-8.25}+10U^{-14.2})
 +10^3U^{-7}<U^{-6.5}} as part of the scalar allowance. The larger relation is not used to truncate the ideal law a second time.

Here \(\log N\le N^{.0004}\) and \FitDisplay{B_0/N=7/(eT)<U^{-25},\qquad K/T<U^{-25},
 \qquad 8UK^2/T<U^{-19.95}.} Use the same link cap \(\lfloor T/(UK^2)\rfloor\). The last fraction fits the \(U^{-15},\zeta/Y,10\zeta/Y^2\) tests. All singleton and categorical comparisons of S45 §1 are unchanged, including \(12B_0XY^2<10^{-10}X\zeta p_-^2 N\), \(10^3UX^6 K/T<U^{-17}\) and \(N/(4Y^4)>N^{.9}\). The earlier grouped tests still use \(\omega_{\rm g}\), not the basic accuracy.

\subsubsection*{2. Endgame inputs}

The structural errors of S45 §§2--3 are unchanged. The new repair exponent is consistent with the parent-first compensator test since \FitDisplay{2X(10^4+10^5)\nu < U^{-5.7}/10 .} This comparison uses the full quantitative missed-weight, propagated-parent and preceding backup hypotheses of \hyperref[src:Predictable-repair]{Predictable-repair}, not a saturated-site count. For P the only changed numerical transfers are \FitDisplay{\begin{aligned}
 100(U^{-5.9}+10XU^{-14.2}+2\nu+2U^{-5.7})
     &<10^{-1513}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10U^{-15}+2\nu+2U^{-5.7}
     &<10^{-1515}<\Gamma p_-^4/10^8,\\
 120U^{-7}+16(\nu+4U^{-8})&<\Gamma p_-^4/10^5.
\end{aligned}} The tight second threshold is \(9.37890625\cdot10^{-1512}\). Upper scalar, matching and incidence costs still fit alongside \(1.15\cdot10^{-1014}\) in \(a_A/1000\); S retains its \(2\cdot10^{-420}\) structural cost and the allowance \(\epsilon_S/1000=10^{-405}\) including the changed errors. No terminal theorem is being applied here. \(\square\)
\subsection{Calibrating Both Large-stock Branches}\label{src:Stock-family}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-family.md}\par\smallskip\noindent\emph{Calibrating both large-stock branches}\par\smallskip
This is an interface for a variable stock, \textbf{not} a derivation of an improved small-core constant. Let \(96\le t\le537\) be an integer. Assume that the normalized family has the S or P stock of \hyperref[src:Lower12]{Lower12} with \(\theta=10^{-t}\). A proof for \textbf{all} families still needs a small-core statement yielding this dichotomy, the size bound on that statement, and the nonbulk path estimates indicated below. This note gives the large-stock calibration, the ordinary matching and the geometric checks.

\subsubsection*{1. Stocks and tolerances}

Write \(u=\lceil(53t+445)/5\rceil\), \(U=10^u,\ X=10^{t+5}\). Then \(u\ge1107\), \(X\le U^{1/10}\). Keep the orders, construction and actual \(N\)-based rounding of Lower12. Use \(N\ge U^{3000}\); a smaller power may be used only with separate replacements for the three checks in §3. We state a sufficient set of scales, not exact optimization.

\begin{itemize}
\tightlist
\item
  In S use \(\delta_S=10^{-t-2},\ \kappa_S=\delta_S/4,\ \epsilon_S=10^{-9t-42}\), and \(a_S=200/U\le\epsilon_S\). We have \(h=200/\kappa_S=8\cdot10^{t+4}\le X\). As before the normal physical density is at least \(.49\delta_S\), the transition and slot reciprocals are bounded by \(X\), and the nonbulk S bound is \(N\ge10^{144t+624}\).
\item
  In P use \(\kappa=\theta/10\), so \(h=2\cdot10^{t+3}\le X\). In the following table an entry \(z\) denotes the parameter \(10^{-z}\). \FitDisplay{\begin{array}{c|rrrr}
   &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}\\\hline
   &t+4&2t+11&2t+16&9t+67\\
  \end{array}\qquad
  \begin{array}{c|rrr}
   &\gamma_E&\gamma_D&\Gamma\\\hline
   &18t+144&18t+170&18t+210
  \end{array}} Take half-endpoint lower bounds, \(d=\lambda_-\sigma_{0,-}=10^{-4t-27}/4,\ \gamma_F=10^{-40}d,\ h_D=10^{14}\Gamma,\ h_E=10^6\gamma_D\), and \(a_A=10^{-34t-312}\). Thus \(h_D,h_E\) have exponents \(18t+196,18t+164\). The bounds \(\delta_+\le\kappa/1000,\ \lambda_+\le\delta_-^2/100,\ \sigma_{0,+}\le\lambda_-/10^4,\ 5\cdot10^{-6}\le\sigma_0/\lambda\le10^{-4}\) and \(\sigma_{1,+}\le\sigma_{0,-}/10\) give the same tilt, allocation and two-block margins. The path tolerances obey (RP) and (RG) exactly. For (CF), use \FitDisplay{10^{-6}d^2\delta_->10^{-9t-67},\quad
   10^{-60}\gamma_F d\delta_-^2>10^{-10t-166},\quad
   10^{-6}\sigma_{1,-}^2>10^{-18t-142}.} The first bound, for example, follows from \(d>10^{-4t-28}\) and \(\delta_->10^{-t-5}\). Since \(10t+166\le18t+134\), these are sufficient. In the final triangle comparison \(s=\sqrt d\le10^{-32}\).
\end{itemize}

Use \(p_-=7\lambda_-^2>10^{-4t-22}\), \(\beta=p_-\delta_-/100>10^{-5t-29}\). Then \(\Gamma\le\min(\sigma_{1,-},\beta/10^4)\), \(p_-\le\min(\lambda_-,\delta_-)\) and \FitDisplay{\Gamma p_-^4/[10^5(D_{\rm path}+1)]>10^{-34t-304},\qquad
 \beta^4\delta_-/10^9>10^{-21t-130}.} Thus \hyperref[src:Restricted-AB]{Restricted-AB} and the remaining (TA) conditions hold. Also \(b_*>10^{-98t-568}\) since \(16(5t+27)+2(9t+68)=98t+568\). With \(c=\xi_{\rm path}=\min(a_A/100,\Gamma b_* /(10^8(D_{\rm path}+1)))\) we have \(1/c<10^{116t+787}<U^{11}\). All the inverse path scales required by the geometry are therefore below \(U^{20}\), and all nonproposal entries of \(B_*\) are below \(U^{11}\).

\subsubsection*{2. Error and physical spending}

Use \hyperref[src:Mutable-Q]{Mutable-Q} with the delayed exposure of \hyperref[src:Lower11]{Lower11}. Its \(Y=\max(X,100/p_-)\) is less than \(10^{4t+24}<U/2\). We have \(a_A\le\min(200/U,p_-/10)\), and \(\log(1/\zeta)\le 5\log U<10^6<XY^2\) for \(\zeta=10^4 U^{-5}\). The actual exponent comparisons are \FitDisplay{\begin{aligned}
 10^{14}X^7Y^3\zeta
     &<10^{19t+125-5u}\le10^{-34t-320}<a_A/1000,\\
 10^{11}X^4Y\zeta
     &<10^{8t+59-5u}\le10^{-45t-386}<10^{-38t-358}
                                      <\Gamma\sigma_{1,-}^2\delta_-^2/100 .
 \end{aligned}} Consequently both (P3) errors, including that for the small group, and the \(4a_A N\) physical difference are paid. In S, \(10^{13}X^7U^3\zeta< (200/U)/1000\) as \(X\le U^{.1}\). All of these statements include the same post-rounding and backup costs as Lower12.

\subsubsection*{3. Exposure, matching and proposal size}

Use the following in place of the larger common powers in Lower12:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use \hyperref[src:Tight-geometry]{Tight-geometry} at \(x=485,\ \xi_{\rm bulk}=U^{-485}\), so \(5x+575=3000\). Its pilot separation and completed geometry replace the previous \(W,R,R_*\) estimates, including the separate payment of the changed proposals and the immutable edges in P.
\item
  Use \hyperref[src:Whole-credit]{Whole-credit} at the same \(\xi_{\rm bulk}\). Its stopped, unpadded matching gives the required incidence and endpoint bounds, retaining the extra single-token subcolor tests.
\item
  With its \(\Pi=U^{124}\) the auxiliary (1) condition is \(N\ge B_*^{20}\le U^{2480}\). Alternatively \hyperref[src:Proposal-survival]{Proposal-survival} applies to the restricted pairs of (W2) and gives \(\Pi=U^6\), so \(N\ge U^{220}\) suffices for this condition. This latter change does not lower either of the first two powers on its own.
\end{enumerate}

Here are checks on the smaller \textbf{numerical floor} on \(U\) in these substitutions. All logarithms below are natural. Already \(10^4\log U<U^{.01}\) and \(U^{.01}\ge10^{11}\); the initial inequality holds at \(10^{1100}\) and its margin increases. The bounds \(K\le101 U^{10}\), \(B,C\le U^{10.01}\), \(U^{-74.01}\le\nu\le U^{-74}\) hold since \(101^4<10^{11}\). Thus \(L_0\le U^{20.1}, L_{\rm PN}\le U^{41}, U^{50}\le M_{\rm PN}\le U^{51}, A\le116\log U\), and the powers of \hyperref[src:Whole-credit]{Whole-credit} §1 remain as written: for instance \(100(A+1)M_{\rm PN}/\nu\le U^{127}\), \(s_{\rm PN}^{-J}\le\exp(1.001(A+1))\le U^{117}\). Its jump, union and credit comparisons have only unchanged powers of \(N,U\) and numerical factors smaller than \(U^{.01}\); in particular \(\log N\le N^{.001}\), \(N^{.05}>1000U^{20.02}\log N\). The original exact thinning and pilot bounds use \(100\le\log h\le(\log U)/10\) and \(10^5(\log h)^3h^4\le U\).

The geometry bounds \(D\le U^{x+31}\log N,\ M\le U^{47}D\) follow as in Lower12. The logarithmic absorption \(\log N\le N^{.0001}\) holds at \(N=U^{3000}\) and increases in slack thereafter. Thus (TG1) and its power comparisons persist. In particular \(N^{.02}>10^6\log N\), and the constants in the concentration, sparse-loss and trimming estimates fit unchanged. The largest displayed fixed coefficients of the main-term estimates of \hyperref[src:Separate-shadow]{Separate-shadow} and Mutable-Q were kept explicitly in §2, not absorbed into this smaller floor. All placement costs and physical losses therefore remain within the asserted tolerances.

In addition to \(N\ge U^{3000}\), impose the applicable small-core, S, and \textbf{nonbulk P} thresholds. These path requirements include the checks for A through G; none is removed by a sharper estimate on the ordinary matching. \(\square\)
\subsection{Direct Finite P Stages at Stock T=55}\label{src:Stock-fifty-five-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-fifty-five-path.md}\par\smallskip\noindent\emph{Direct finite P stages at stock t=55}\par\smallskip
This only extends the local finite comparison of \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} (FT) to the endpoint \(t=55\) with the stock and A entry of \hyperref[src:Further-spokes]{Further-spokes}. Use every FT path, count, protection, (DE), physical/guest resource and tolerance hypothesis, except the stated stock range. In particular the ordinary assignment, actual masks, proposal bound \(\Pi\le U^6\), A entrance comparisons and the stock itself must already be verified. This gives \textbf{additional A--G} size \(m=2n\ge10^{28800}\), not a new global or geometric bound.

Set \(v=t+17=72,\ N=m+1,\ U=10^{335}\), and use the original full-\(N\) rounded quotas with half-endpoint lower bounds. The reciprocal exponents are \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D&h_E&a_A\\\hline
 &59&121&126&359&730&756&796&782&750&1169 .
\end{array}} Thus \(p_-=1.75\cdot10^{-242}\), \(p_-\delta_-=8.75\cdot10^{-302}>U^{-1}\), \(d=10^{-247}/4\), \(\gamma_F=10^{-40}d\), \(s=10^{-123.5}/2\). The fixed-ratio conditions on \(\lambda,\sigma_0,\sigma_1\) are unchanged; specifically \(\sigma_{1,+}/(10^{-50}d\delta_-)=.008\) and \(\gamma_E/(10^{-6}\sigma_{1,-}^2)=4\cdot10^{-6}\). All (RP) relations are exact. The live-set extra threshold is below \(10^{2592}\).

As in the ordinary entry and parity comparisons of Further-spokes, the larger \(a_A\) is allowed only with its checked upper pressure, marked, mixed and witness estimates, not old absolute replacement errors in test 1. The path minimum remains \(c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\): its reciprocal exponent is between \(6340\) and \(6341\), whereas \(100/a_A=10^{1171}\). In particular \(1/c<U^{20}\), \(1/a_A<U^4\), and \(U<10^{9v}\). Every lower scale in (P0) of DP holds for \(v=72\) with these inputs.

The finite deviations of FT §1 and the \(10^{-55v}\) supports are justified by the same factor counts: \(p_-\ge10^{-4v},\ \lambda_-\ge10^{-2v},\ \delta_-\ge10^{-v},\ \sigma_{1,-}\ge10^{-9v}\). In particular the C transposition exponent \(N^{.4}/10^{119v}\) has slack \(41v\) in the power of \(10\), and \((N^{.7}+\lceil\sqrt N\rceil)/N\) fits the required \(\Gamma 10^{-40v}\) errors. Include the true geometric (DE) rather than concluding it from this local order. As \(U=10^{335}<10^{9v}\), \(N^{.3}\ge4\mathrm e\Pi^2\) at \(m\ge10^{400v}\).

For clarity, the one old comparison that used a larger lower \(v\) can be checked directly. In FR, \(\log_{10}(1/\tau)\le249\), \(\log_{10}Q<2520\), \(\log_{10}L<784\) and \(\log_{10}(1/h)\le782\), because \(\tau_D=\lambda_-^2/2,\ \tau_E=d/10\). Hence \(\log_{10}(1/\mu_{\rm path})<2430<45v\) even with the \(10^{80}\) constant, \(1/e_0\le10^{842}<10^{19v}\), and \(1/\zeta'<10^{4805}<10^{75v}\). The FT hierarchy uses exactly the same \(b_l=m^{-.68-.18(l-2)}\): the initial costs \(10^{25dv}m^{-d}\) for \(d\) free labels minus forest multiplicity, and the active error bounds \(m^{.18}/10^{51v}\), \(m^{.68}/10^{146v}\), \(m/10^{168v}\) all have the same exponent slack at \(400v\). The projection, W-D, F, and RP requirements in FT §5 are directly covered; for example \(m\ge(10^5/\gamma_D)^{20}=10^{15220}\) and \(km^{-.4}\le e^2\) since \(e^2\ge10^{-104v}\). The G argument has \(s<10^{-100}\), \(2s^{-200}+2<10^{24764}<10^{28800}\), and its other two host requirements smaller. All comparisons increase in slack thereafter.

At the separately supplied \(N\ge U^{105}=10^{35175}\), these local orders fall below the bulk order. No term of \(B_*^{20}\), no unchecked narrower absolute marked budget, and no old higher \(\theta\)-index threshold has been reinserted. \(\square\)
\subsection{Local Path Endgame at the Stated Stock}\label{src:Stock-fifty-two-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-fifty-two-path.md}\par\smallskip\noindent\emph{Local P endgame at stock \(t=52\)}\par\smallskip
This note extends the \textbf{conditional local comparison} of \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} (FT) and \hyperref[src:Shorter-fifty-five-path]{Shorter-fifty-five-path} to stock \(t=52\). Keep every actual A-entry, geometry (DE), parity, protected-slot, rounding, path-injectivity and proposal hypothesis of those notes. In particular, require the \(t=52\) row's actual raw, vacancy, marked and ordinary estimates as in \hyperref[src:Short-spokes]{Short-spokes}, not its older sufficient common size or its particular source of those estimates. Require \(\Pi\le U^6,\ U\le10^{300}\). If these inputs hold, the full local prescribed-path endgame through G requires only \FitDisplay{m=N-1\ge10^{20600}.\quad\text{(52)}} No common exposure or ordinary matching order follows from this.

\subsubsection*{1. Parameters and actual finite supports}

Put \(v=t+17=69\). With full-\(N\) rounding, use the following reciprocal decimal exponents and the usual half-endpoint lower bounds: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma &h_D&h_E&a_A\\\hline
 &56&115&120&344&700&726&766&752&720&1121 .
\end{array}} Thus \(p_-=1.75\cdot10^{-230}\), \(p_-\delta_-=8.75\cdot10^{-287}\), \(d=10^{-235}/4\), \(\gamma_F=10^{-40}d\) and \(s=10^{-117.5}/2\). The fixed ratios of \hyperref[src:Large-stock-path]{Large-stock-path} §1 and (RP) still hold, including \(\sigma_{1,+}/(10^{-50}d\delta_-)=.008\) and \(\gamma_E/(10^{-6}\sigma_{1,-}^2)=4\cdot10^{-6}\). The actual live-set size is below \(10^{38t+502}=10^{2478}\). The path clipping/selection parameter is \FitDisplay{c=\frac{\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2}
                  {9\cdot10^8},\qquad
                  \log_{10}(1/c)<6041 .} The other candidate \(a_A/100\) in the minimum is larger. At \(U=10^{300}\), \(1/c\) is larger than \(U^{20}\); do not use the older convenience inequality in place of the actual (DE). The lower-scale bounds (P0) of \hyperref[src:Direct-path-size]{Direct-path-size} and the local parity scale comparisons continue to hold. Any absolute \(4a_A N\) charge still belongs only to the tests that allow it.

The FT order counts are the same because \(p_-\ge10^{-4v},\delta_-\ge10^{-v},\lambda_-\ge10^{-2v}\) and \(\sigma_{1,-}\ge10^{-9v}\). Use precisely its \(10^{-40v}\) finite A/C reference floor, \(10^{-55v}\) local D/E forecast floor and \(d_*=\Gamma10^{-40v}N/[10^{12}(D_{\rm path}+1)^4]\) with \(D_{\rm path}=8\). At (52) the transposition exponent \(N^{.4}/10^{119v}\ge10^{29}\), and the independent deviation bound is stronger. The deterministic losses \(O(N^{.7}+\lceil\sqrt{N}\rceil+1)\) in those comparisons cost at most \(O(N^{-.3})\) relatively, below the required \(\Gamma10^{-40v}\) times their fixed slack. This does not use that \(d_*\) to pay the actual raw or systematic marked estimates. The proposal multiplicity uses \(N^{.3}\ge10^{6180}>4\mathrm e\Pi^2\) even at \(\Pi=10^{1800}\). The B finite term \(4+2/c\) is negligible against \(p_-^2\delta_-^2N\); its linear term \(8cN\) remains below the same threshold. All parent, erasure and (DE) input comparisons remain separate.

\subsubsection*{2. D/E and F}

Keep the same \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve} and FT algorithm with the entered-round codegree, support and repair tests. In decimal logarithms the actual bounds are \FitDisplay{\log(1/\tau)<237,\quad \log Q<2400,\quad \log L<748,\quad
 \log(1/h)\le752,\quad \log(1/\mu_{\rm path})<2328,\quad
 \log(1/e_0)\le812,\quad \log(1/\zeta')<4610.} Here the \(\log\)'s in this display are base ten. For instance \(\tau_D=\lambda_-^2/2,\tau_E=d/10\), \(L=4(10^{-12}\tau)^{-3}\), \(\mu_{\rm path}=10^{-80}h/L^2\) and \(\zeta'=10^{-60}h10^{-55v}/100\). Thus \(\tau\ge10^{-4v},\mu_{\rm path}\ge10^{-45v},
e_0\ge10^{-19v},\zeta'\ge10^{-75v}\) as actually used in FT. The split and repair concentration exponents, e.g. \(h^2m/(8kQ)>m/10^{3910}\) and \(e_0^2\zeta'm/8>m/10^{6236}\), beat their unchanged unions. The constant counts and repeated-term/conditional repair budgets there also fit at (52).

For the hierarchy \(b_l=m^{-.68-.18(l-2)}\), the pair cap \(4Q/m<b_2/4\) follows from \(.32\log_{10}m\ge6592\). For private padding use the same maximum initial cost \(4\tau^{-3b}m^{-b}\) with \(b\ge3\); at \(b=3\) the spare \(.16\log_{10}m\ge3296\) pays \(36v=2484\) and the fixed constants; larger \(b\) adds whole powers of \(m\). For the other initial masses the \(d=1\) spare \(.14\log_{10}m\ge2884\) pays \(25v=1725\); for \(d\ge2\) the spare \(.3d\log_{10}m\ge6180d\) more than pays \(25dv\). The \(d\) here is the free-label deficit in FT §2, not the terminal density. The entered codegree, active-credit and retained-test exponents of FT §3 are at least \FitDisplay{m^{.18}/10^{51v}\ge10^{189},\qquad
       m^{.68}/10^{146v}\ge10^{3934},\qquad
       m/10^{168v}\ge10^{9008},} respectively. The same absolute drift follows from \(\bar b\le10^{48v}m^{-.68}\) and \(\lambda_{\rm path}\ge10^{-47v}\). Keep the first-failure round and unchanged conditional repair proof.

The (W-D) bound uses less than \(220v=15180\) and the density comparison \(100\lambda_-^{-2}N^{-.4}<c\) has spare decimal exponent \(8240-232.603-6041>1900\). All remaining actual (RP) comparisons hold, including \(km^{-.4}\le e^2\) with \(e^2\ge10^{-104v}\) and \((10^5/\gamma_D)^{20}=10^{14620}\). The F1 bound \(10^{110v}\) and the original live-set threshold are smaller. No old \(B_*^{20}\) or full (TA-size) or (RP-size) proxy enters.

\subsubsection*{3. G}

Use \hyperref[src:Shorter-fifty-five-path]{Shorter-fifty-five-path} §2 with this value of \(s\): \(M=\lceil s^{-33}\rceil,\ b\ge s^{-170}\). All estimates there only use \(s<10^{-100}\); in particular the nested error \(4s^3<10^{-34}s^2\), the absorber \(10^{22}s^{-132}<s^{35}n_1\), the \(ns^{27}\), \(ns^{19.4}\) whole-run exponents, and the original integral projection and repair bounds are unchanged. The host floor \(2s^{-170}+2<10^{20030}\) and the other two local G requirements fit (52). The interfaces of all stages, including exact edge, guest-slot, parity and full-/active-order accounting, are unchanged. \(\square\)
\subsection{Conditional Prescribed-path Order at Stock}\label{src:Stock-forty-five-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-forty-five-path.md}\par\smallskip\noindent\emph{Conditional prescribed-path order at stock \(t=45\)}\par\smallskip
This is a finite local calibration of \hyperref[src:Stock-forty-seven-path]{Stock-forty-seven-path}, not a stock, ordinary matching or global threshold theorem. Use the original \(N=2n+1,\ m=N-1\), full-\(N\) rounded quotas, and actual A-entry tests, marked endpoints, parity-leaf supply and injectivity, all six (DE) inputs (or their verified tails), and a conditional proposal cap \(\Pi\le U^6\) with \(10^{266}\le U\le10^{284}\). The order below does not imply these conditions. With these inputs all local A--G and auxiliary comparisons fit \FitDisplay{m\ \ge\ 10^{12500}.\quad\text{(L45)}}

\subsubsection*{1. Stock and the numerical entry margins}

Set \(v_0=t+17=62,\ X=10^{50},\ \zeta_{\rm bulk}=10^4U^{-5}\). The usual half endpoints are used in the first four columns: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&49&101&106&309&630&656&696&682&650&1009 .
\end{array}} Then \(p_-=1.75\cdot10^{-202}\), \(p_-\delta_-=8.75\cdot10^{-252}\), \(d=10^{-207}/4,\ s=10^{-103.5}/2,\ \gamma_F=10^{-40}d\), and \(b_0=10^{-909}\). Use the same (RP) and stock ratios, including \(\sigma_{1,+}/(10^{-50}d\delta_-)=.008\) and \(\gamma_E/(10^{-6}\sigma_{1,-}^2)=4\cdot10^{-6}\). The clip \(c\) is the same minimum as in the \(t=47\) note, attained at \(\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\). Its reciprocal has decimal logarithm \(5340.484\ldots\), hence \(1/c<10^{5341}<U^{21}\). The live-set order is below \(10^{38t+502}=10^{2212}\). All half-bound and positivity comparisons, including (P0), hold. This does not check actual geometric loads.

For a caller using the error laws of \hyperref[src:Short-repair-spokes]{Short-repair-spokes} at this new stock, the following numerical margins explain the lower limit \(U\ge10^{266}\). They are not substitute hypotheses for the restored scalar, signed, mixed, vacancy, marked or backup tests. At \(Y=100/p_-\) we have \(X^4\le Y,\ X^2Y^2<U^2\). The doubled lower/upper structural bounds \(2\cdot10^{10}X^4Y\zeta_{\rm bulk}\) and \(2\cdot10^8X^2Y\zeta_{\rm bulk}\) are below \(2\cdot10^{-912}\) and \(2\cdot10^{-1014}\), respectively, fitting \(b_0\) and \(a_A/1000\). If the actual error and backup allowances are \(\nu\le U^{-6.15}\) and \(2U^{-5.8}N\) in P, the marked expression \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})<10^{-1540}\) fits \(\Gamma\sigma_{1,-}^2\delta_-^2/100>10^{-1416}\). The mixed raw term \(10^5X^3\zeta_{\rm bulk}\le10^{-1171}\) fits all four raw thresholds: the worst reciprocal log is \(\Gamma_{\log}+2\log_{10}(1/p_-)+\log_{10}(1/\delta_-)+8
<1157\), with \(\Gamma_{\log}=\log_{10}(1/\Gamma)\). The raw loss \(10U^{-15}+2\nu+2U^{-5.8}<10^{-1542}\) fits \(\Gamma p_-^4/10^8>10^{-1512}\), and \(120U^{-7}+16(\nu+4U^{-8})\) fits \(\Gamma p_-^4/10^5\). Finally \(b_0/p_-<10^{-707}\) and the other terms in \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\) are smaller. The two signed comparisons are still separate.

The analogous S check, conditional on the same old actual scalar and sparse hypotheses and cap \(2U^{-5.3}N\), has \(\delta_S=10^{-47},\ \chi=10^{-50},\ \epsilon_S=10^{-402}\). Thus \(600/U<\chi\), the doubled structural term is at most \(2\cdot10^{-420}\), and the usual residual charge \(2\zeta_{\rm bulk}+8UX^3U^{-5}+2\nu+2U^{-5.3}\) fits its unchanged target. The separate local S order is \(N\ge10^{144t+624}=10^{7104}\).

\subsubsection*{2. Through F: use actual finite consequences}

In A/C use the \(10^{-1450}\) reference floor of \hyperref[src:Cubic-absorber]{Cubic-absorber} §3 and \(D_{\rm path}=8\). All its \(t=52\) positive reference factors have increased. The smallest transposition exponent is at least \(N^{.4}/10^{4330}\), and the independent-bit exponents are larger. \(N^{.7}+\lceil\sqrt N\rceil+1\) costs fit the same finite error margin at (L45); \(N^{.3}\ge10^{3750}>4\mathrm e\Pi^2\). None of these replaces a raw, parity-parent or (P3) premise.

For D/E retain \(\zeta_D=\zeta_E=10^{-55v_0}\) and the same \hyperref[src:Fixed-path-reserve]{Fixed-path-reserve}, \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} §§2--3, and stopped whole-run law. In decimal reciprocals, using \(\tau_D=\lambda_-^2/2,\ \tau_E=d/10\), \FitDisplay{\log(1/\tau)<209,\ \log Q<2120,\ \log L<664,\
 \log(1/h)\le682,\ \log(1/e_0)\le742,\
 \log(1/\zeta')\le4154,\quad
                  \log(1/\mu_{\rm path})<2090 .} Then \(A_{\rm WP}+1<4925\), \(\lambda_{\rm path}>10^{-2194}\) and \(s_{\rm PN}^{-J}<10^{2165}\). For the initial codegree cases use \(.32\log_{10}m\ge4000\) for \(16Q\), \(.16\log_{10}m\ge2000>9\log_{10}(1/\tau)+\log_{10}16\) for private padding at three interiors, and \(.14\log_{10}m\ge1750>25v_0\) or \(.3d_{\rm lab}\log_{10}m>25v_0d_{\rm lab}\) for the other two cases. Extra private interiors add whole powers of \(m\). The entered normalized-codegree, unit-credit and support exponents exceed \(m^{.18}/10^{2175}\), \(m^{.68}/10^{6600}\) and \(m/10^{8600}\). In fact the first jump is \(2B\,10^{2165}m^{-.18}\); its variance bound uses \(8B(J\lambda_{\rm path})\) times that quantity, \(J\lambda_{\rm path}\le4925\). The unit-credit variance is at most \(10^{2180}m^{-.68}\), with tolerance exceeding \(10^{-2196}\). The support exponent follows from \(\mu_{\rm path}^2\zeta'm/10^{185}\). The old drift comparison, reserve-split and common-neighbour exponents, the repeated-token allowance and conditional repair all fit with these same bounds. The union includes the first entered failure, not a process conditioned on completing.

Two earlier convenient size proxies are not retained: * In D (23) use \hyperref[src:Stock-forty-seven-path]{Stock-forty-seven-path} §3. The total loss of the two exact request sums in C is at most \(3N/2\); the scalar error is consequently at most \(100\lambda_-^{-2}/N<c\), since \(\log_{10}(100\lambda_-^{-2}/c)<5546\). Every per-guest error bound, in particular \(N^{.6}\), stays unchanged. * In \hyperref[src:Stage-E]{Stage-E}, \hyperref[src:Tuned-E]{Tuned-E} and \hyperref[src:Relative-pressure]{Relative-pressure} the older \((10^5/\gamma_D)^{20}=10^{13220}\) and the larger (RP-size) were proxies for definite comparisons. Use instead the full/active product distortion \(\exp(30L_E/(\delta_-N))-1\le\gamma_D\), \(N^{.4}\ge2/\sigma_{1,-}\), and \(km^{-.4}\le e^2\) for \(e=\gamma_D^2\tau_E^4\). Here \(\log_{10}(1/e)<2147\), also giving \(30m^{-.4}<\gamma_D\tau_E\) and \(100m^3\exp(-e^4m/10^4)<1\). In the side-bit repair \(3(e+e^2)m^2<q/50\) with \(q\ge.99\lambda^2N^2\), as before. The projection factors, retained anchor-pool lower bounds and tight side-bit comparison therefore still hold, with the exact same (RP) relative pressure estimates and repair. Use the fixed reserve and live tests above for the old (D1), not the baseline tiny reserve. No exact counts or label tests are dropped.

The actual (W-D) threshold costs less than \(12360\) decades: use \([10^{10}9^4/(\Gamma\,10^{-55v_0})]^3\). All required F sizes fit below \(10^{110v_0}\), including (CF), (F1) at \(L_F=4\), and the low-order rounding.

\subsubsection*{3. Cubic absorber at the actual G host}

Use \hyperref[src:Cubic-absorber]{Cubic-absorber} §§1--2 with \(M=\lceil s^{-28}\rceil\), and only decrease the host floor there to \(b\ge s^{-120}\) for the role size \(b=m/2\). The cubic menu still needs fewer than \(10^{19}s^{-84}\) labels, edges, and incidence at a vertex. With \(\alpha=10^{-4}\) and \(n_1\ge\alpha b/2\) this is less than \(s^{35}n_1\ge(\alpha/2)s^{-85}\), because \(s\le10^{-100}\). It is also less than the fresh-complement supply \(p^4b/3\). The orientation failure uses \(s^{100}b\ge s^{-20}\) with the same two-path capacities. All other G matching and nested sample size bounds there depend on \(M\), not this host exponent: in particular the entered credit and projection-test exponents \(ns^{27}\), \(ns^{19.4}\) are at least \(s^{-1}\) and \(s^{-8.6}\) per applicable level. No changes to either absolute balancing or the final integral fibre test/quotas are needed; those numerical comparisons use the same \(s^{35}n_1\) loss margin, or \(s^3b\) and its larger powers in concentration. The other two (LG) entry orders stay below \(10^{400}\). Finally \(2s^{-120}+2<10^{12457}\), which fits (L45). Exact ownership of every physical edge and every guest slot is unchanged. \(\square\)
\subsection{Conditional Local-path Calibration at Stock}\label{src:Stock-forty-nine-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-forty-nine-path.md}\par\smallskip\noindent\emph{Conditional local-path calibration at stock \(t=49\)}\par\smallskip
Use the full/active orders \(N=2n+1,\ m=N-1\), the original \(N\)-rounded quotas, and every actual input of \hyperref[src:Direct-path-size]{Direct-path-size}, \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} (FT) and \hyperref[src:Stock-fifty-two-path]{Stock-fifty-two-path}. Require the actual ordinary matching at this scale, masks, raw and marked entry comparisons, geometry (DE), parity and injectivity, and conditional proposal cap \(\Pi\le U^6\). None follows merely from the local order. For the branch estimates below use \(t=49,\ U=10^{284},\ X=10^{54},\ \zeta=10^4U^{-5}\). If the exact inputs hold, \textbf{all local A--G and auxiliary} sizes are covered by \FitDisplay{m\ge10^{15000}\quad\text{(L49)}} using the independently checked cubic absorber. Even retaining the older quartic ring menu, the alternative \(m\ge10^{18400}\) suffices.

\subsubsection*{1. Stock and pressure allowances}

With \(v_0=t+17=66\), use the following reciprocal exponents (the first four columns are upper endpoints with half those values as lower endpoint): \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&53&109&114&329&670&696&736&722&690&1073 .
\end{array}} Then \(p_-=1.75\cdot10^{-218}\), \(p_-\delta_-=8.75\cdot10^{-272}>U^{-1}\), \(Y=100/p_-<10^{220}\), \(X^4\le Y\), \(d=10^{-223}/4\), \(\gamma_F=10^{-40}d\), and \(s=10^{-111.5}/2\). Use \(b_0=10^{-965}\), not the terminal reserve notation \(b\). All fixed endpoint ratios and (RP) identities in Stock-fifty-two hold, including the exact .008 and \(4\cdot10^{-6}\) ratios. The actual live-set floor is below \(10^{38t+502}=10^{2364}\). The minimum in the path threshold is \(c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\) with \(1/c<10^{5741}<U^{21}\) (not \(U^{20}\)). Thus (P0) holds. This does not enforce (DE): the actual six geometry conditions still belong in the joined ledger.

For a caller using \hyperref[src:Short-spokes]{Short-spokes}'s actual upper tests, at this row the same scalar, sparse and backup estimates suffice. Here is the numerical comparison, not an inference of the estimates themselves. The lower and upper structural terms \(10^{10}X^4Y\zeta,\ 10^8X^2Y\zeta\) are below \(10^{-970}\) and \(10^{-1080}\), respectively, with respective targets \(b_0\) and \(a_A/1000=10^{-1076}\). At \(\nu\le U^{-8.56}\) and actual after-repair cap \(2U^{-6.25}N\), the marked cost \FitDisplay{100(U^{-5.9}+XU^{-15}+2\nu+2U^{-6.25})
     <10^{-1673}<\Gamma\sigma_{1,-}^2\delta_-^2/100 .} The mixed raw cost \(10^5 X^3\zeta=10^{-1249}\) is below all four mixed thresholds there (the worst has reciprocal exponent \(<1233\)). The raw loss \(10U^{-15}+2\nu+2U^{-6.25}\) fits \(\Gamma p_-^4/10^8\), and \(120U^{-7}+16(\nu+4U^{-8})\) fits \(\Gamma p_-^4/10^5\). The remaining relative comparison \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\) holds because \(1/(b_0/p_-)>10^{747}\), with other terms smaller. The entry inequalities \(a_A<\Gamma p_-\lambda_-/10^5\), \(12a_A/\delta_-<\Gamma/10^5\) and \(\Gamma<10^{-4}(p_-\delta_-/100)\) also hold. Use these only with the already verified normal cap and both signed tests (R and interference kept separate). For the looser \hyperref[src:Reduced-rank]{Reduced-rank} matching and repair tolerances use \hyperref[src:Reduced-spokes]{Reduced-spokes} in place of these old-cap numerical comparisons.

Likewise the S row, if needed by the caller, has \(\delta_S=10^{-51},\chi=10^{-54},\epsilon_S=10^{-434}\); \(600/U<\chi\) and \(10^{14}X^2(U/100)^3\zeta=10^{-448}\). At the same \(\nu\) and the actual S new-position cap \(2U^{-5.3}N\), the scalar and sparse terms and \(2\zeta+8UX^3 U^{-5}+2\nu+2U^{-5.3}\) fit \(\epsilon_S/1000\). The separate S terminal floor is \(N\ge10^{144t+624}=10^{7680}\).

\subsubsection*{2. Actual A–F sizes}

Use \(10^{-1450}\) for the A/C finite reference floor, unchanged from \hyperref[src:Cubic-absorber]{Cubic-absorber} §3: all its \(t=52\) positive lower factors have only increased. Thus \(d_*=\Gamma10^{-1450}N/[10^{12}(D_{\rm path}+1)^4]\) with \(D_{\rm path}=8\). Its transposition exponent is at least \(N^{.4}/10^{4410}\), and A independent deviations are stronger. The same deterministic \(N^{.7}\) and \(\sqrt N\) terms fit their original finite budget at (L49). The proposal test \(N^{.3}\ge10^{4500}>4\mathrm e\Pi^2\) is unchanged. The finite corrections in parity Halls, including \(4+2/c\), fit, without paying systematic A or (P3) errors here.

Use the original fixed reserve and FT live codegrees with \(\zeta_D=\zeta_E=10^{-55v_0}\) in their forecast tests. In base ten \FitDisplay{\log(1/\tau)<225,\quad \log Q<2280,\quad \log L<712,\quad
 \log(1/h)\le722,\quad \log(1/\mu_{\rm path})<2226,\quad
 \log(1/e_0)\le782,\quad \log(1/\zeta')\le4414 .} These are obtained by substitution of \(\tau_D=\lambda_-^2/2,\tau_E=d/10\), \(L=4(10^{-12}\tau)^{-3}\) and the normalized reserve definitions. For the whole-run parameters \(A_{\rm WP}+1<5240\), \(\lambda_{\rm path}>10^{-2330}\), \(s_{\rm PN}^{-J}<10^{2300}\). At (L49) the initial codegree checks of FT fit \(.32\log_{10}m\ge4800>\log_{10}(16Q)\), \(.16\log_{10}m\ge2400>36v_0+\log_{10}16\) and \(.14\log_{10}m\ge2100>25v_0\), with the stronger linear-in-deficit margin for \(d\ge2\). The normalized whole-run codegree and unit-credit exponents exceed \(m^{.18}/10^{2310}\) and \(m^{.68}/10^{6990}\); the support exponent exceeds \(m/10^{9100}\). These use the respective jumps \(2B\,10^{2300}m^{-.18}\) and \(10^4\bar b\), where \(\bar b=10^{2300}m^{-.68}\), and their original variance sums and drift calculation. All split, repeat and repair bounds use their same constants. This is the same stopped scheme, with no later conditioning.

The (W-D) size costs less than \(220v_0=14520\). The physical density projection uses \(100\lambda_-^{-2}N^{-.4}<c\), since \(6000>220.603+5741\). For (RP) use \(e=\gamma_D^2\tau_E^4\), with \(\log_{10}(1/e)<2291\); this checks \(km^{-.4}\le e^2\) and the side-rounding exponent \(e^4m/10^4\). The actual \((10^5/\gamma_D)^{20}=10^{14020}\), F and live-set requirements also fit. Thus the earlier F stage and exact budgets are unchanged.

\subsubsection*{3. G}

Use \hyperref[src:Cubic-absorber]{Cubic-absorber} §§1--2 with the present \(s\); its theorem does not require the \(t=52\) stock in these two sections. Then \(\log_{10}(2s^{-122}+2)<13641\), and its other two host floors are smaller.

Alternatively retain the old quartic menu with \(M=\lceil s^{-31}\rceil\), \(b\ge s^{-162}\). The original sampling deviation \(u^{2/3}\) now costs at most \(4s^{31/3-8}=4s^{7/3}<10^{-34}s^2\). The absorber satisfies \(10^{22}s^{-124}<s^{35}n_1\) and the rank-three exponents \(ns^{27},ns^{19.4}\) remain sufficient at \(n\ge M\), with drift controlled by \(\bar b\le s^{16.4}\). All orientation, fresh-choice and projection arguments of the shorter t55 note apply. As \(2s^{-162}+2<10^{18113}\), the older menu fits \(m\ge10^{18400}\). Neither option changes any real edge, mask, endpoint or guest assignment. \(\square\)
\subsection{Local Path Completion with Tightened Stage F Stock}\label{src:Stock-forty-one-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-forty-one-path.md}\par\smallskip\noindent\emph{Local P with tightened F stock at \(t=41\)}\par\smallskip
This is a conditional transfer of \hyperref[src:Real-rank-path]{Real-rank-path} and \hyperref[src:Stock-forty-three-path]{Stock-forty-three-path}. Keep every actual path supply, A-entry, raw, physical and marked witness, (DE) (or its verified tail substitute), protection, injectivity and matching premise there. Keep full-\(N=2n+1\) integer quotas and \(m=N-1\), \(D_{\rm path}=8\), \(\Pi\le U^6\). Use \(10^{249}\le U\le10^{257},\ X=10^{46}\). Only the local endgame is proved here, at \FitDisplay{m\ge10^{10300}.\quad\text{(41)}} Neither stock nor bulk geometry follows from this size. In particular the separately stated S and P error laws used below are conditional.

\subsubsection*{1. Quotas, smallness and the actual entry}

Take \(t=41,\ \theta=10^{-41}\), and the usual half endpoints in the first four columns: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&45&93&98&292&592&618&658&644&612&945 .
\end{array}} In particular use the smaller \(\sigma_{1,+}=10^{-292}\) and \(\gamma_E=10^{-592}\), not the generic \(t\)-formulas for these two entries. The original path stock is still positive, and the half endpoints satisfy every integer quota tolerance. Then \(p_-=1.75\cdot10^{-186},\ p_-\delta_-=8.75\cdot10^{-232}>U^{-1}\), \(d=\lambda_-\sigma_{0,-}=10^{-191}/4,\ b_0=10^{-853}\).

For G only multiply both original bookkeeping lower endpoints \(\lambda_-,\sigma_{0,-}\) by \(10^{-4.5}\), so \(s_G=10^{-100}/2\). Set \(\gamma_F=10^{-40}s_G^2\). In F use \hyperref[src:Live-free]{Live-free}'s first restriction \(\sigma_{1,+}\le10^{-50}d\delta_-\) with the original \(d\) and the tighter F transfer tolerance \(\gamma_F\). The required squared restriction \(\sigma_{1,+}^2\le10^{-60}\gamma_F d\delta_-^2\) holds: the right reciprocal logarithm is \(582.807\) or less, and \(1/\sigma_{1,+}^2=10^{584}\). Also \(\gamma_E=10^{-592}<10^{-6}\sigma_{1,-}^2=2.5\cdot10^{-591}\). The actual F packing uses the original fractions and the stronger squared condition; only the final tolerance is smaller. All (RP) relations, including the displayed ratios of \(\lambda\) and \(\sigma_0\), are unchanged. Retain the actual \(c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\), with \(\log_{10}(1/c)=4948.484\ldots<20\log_{10}U\). The other direct clip candidate is larger. These checks alone do not produce actual (DE) counts.

For a caller using the \hyperref[src:Spokes-50]{Spokes-50} type of true entrance estimates, set \(Y=100/p_-\), \(\zeta_{\rm bulk}=10^4U^{-5}\). Then \(X^4\le Y<10^{188}\), \(X^2Y^2<U^2\), and \(1/a_A<U^4\). If the total restored scalar error is at most \(U^{-5.65}\), the per-name raw-loss term remains \(10U^{-15}\), and the actual matching and incidence laws give \(\nu\le U^{-5.95}\) and \((\nu+2U^{-5.7})N\) in P, the following comparisons hold. These are numerical consequences, not substitutes for the named signed, pressure, raw or marked tests.

\begin{itemize}
\tightlist
\item
  The doubled structural lower and upper costs \(2\cdot10^{10}X^4Y\zeta_{\rm bulk}\) and \(2\cdot10^8X^2Y\zeta_{\rm bulk}\) are at most \(1.143\cdot10^{-859},1.143\cdot10^{-953}\). Thus they fit \(b_0\) and \(a_A/1000\) with the separately measured \(X(a_A+2/N)\), scalar and incidence terms.
\item
  The marked error \(100(U^{-5.65}+10XU^{-14.2}+2\nu+2U^{-5.7})<10^{-1404}\) fits \(\Gamma\sigma_{1,-}^2\delta_-^2/100>10^{-1336}\). The mixed raw term \(10^5X^3\zeta_{\rm bulk}\le10^{-1098}\) fits the smallest mixed threshold \(\Gamma p_-^2\delta_-/10^8>10^{-1083}\).
\item
  For the four-raw spending comparison use \textbf{only its actual terms}: \(10U^{-15}+2\nu+2U^{-5.7}<10^{-1418}
  <\Gamma p_-^4/10^8=9.37890625\cdot10^{-1410}\). Do not add the generic scalar bound to this test. The separate \(120U^{-7}+16(\nu+4U^{-8})\) comparison with \(\Gamma p_-^4/10^5\) holds as well. Finally \(b_0/p_-<10^{-667}\) and \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\). The direct \(a_A\) inequalities of Spokes-50 hold with the new endpoints: in particular \(\Gamma p_-\lambda_-/10^5=8.75\cdot10^{-943}>a_A\). No tolerance is added to the independent trimming allowance.
\end{itemize}

If the S branch supplies the same true inputs at \(t=41\), its row is \(\delta_S=10^{-43},\ \chi=10^{-46},\
\epsilon_S=10^{-370}\). \(600/U<\chi,\ X^5<(U/100)^2\); the same doubled structural charge is at most \(2\cdot10^{-394}\). With the separate sparse bounds, scalar \(U^{-5.65}\) and true S incidence \((\nu+2U^{-5.3})N\) it fits \(\epsilon_S/1000\). Its own local order is \(N\ge10^{144t+624}=10^{6528}\).

\subsubsection*{2. Local A–F}

Use the exact real-rank D/E construction and the support comparisons of Real-rank-path §§1--2. Since even the smaller \(\sigma_{1,-}\) here is larger than at \(t=43\), the same positive references \(b_{\rm loc}=10^{-1170}\) and \(\zeta_D=\zeta_E=10^{-1810}\) are valid. The A/C transposition exponent is at least \(N^{.4}/10^{3690}\), and all finite edits fit (41). The proposal test \(N^{.3}\ge10^{3090}>4\mathrm e\Pi^2\) holds and \(\Pi\) still concerns conditional proposals only.

For D/E use the same reserve, and in the two calls set respectively \(\tau_D=\lambda_-^2/2,\ \tau_E=d/10\), \(h_D=10^{-644}, h_E=10^{-612}\). The reciprocal logarithms of \(\tau_D,\tau_E\) are \(186.9031\ldots,192.6020\ldots\). The two \(\mu_{\rm path}\) reciprocal logarithms are \(1918.623\) and \(1920.817\) or less, respectively; use \(L=4(10^{-12}\tau)^{-3}\) and \(\mu_{\rm path}=10^{-80}h/L^2\). Consequently \(A_{\rm WP}+1<4533,\ \lambda_{\rm path}>10^{-2025}\) and \(s_{\rm PN}^{-J}<10^{1990}\). For the real-rank normalized ceilings \(b_l=m^{-.68-.20(l-2)}\) the \(d_{\rm lab}=1\) numerator costs at most 1163 decades using \(j\le2,\ l\le3\) at \(\tau^{-1}<10^{193}\); its spare is \(.12\log_{10}m\ge1236\). All larger-label-deficit cases have greater margin by the same \(.26d_{\rm lab}\) comparison. Pair mass \(4Q/m\) still fits the original \(.32\log_{10}m\) slack. The normalized live exponent exceeds \(m^{.20}/10^{2000}\); the unit-credit and support exponents exceed \(m^{.68}/10^{6100}\) and \(m/10^{6600}\). These follow by substituting the stated bounds into Real-rank-path's actual jump, drift, cumulative variance and fixed-reserve tests; no additional ordinary pair cap is assumed. The conditional repair and level-set comparisons are smaller requirements.

With \(\Gamma=10^{-658}\), the (W-D) threshold \([10^{10}9^4/(\Gamma 10^{-1810})]^3\) fits \(10^{7446}\). Keep exact aggregate C losses \(\le3N/2\) in D (23) and hence \(100\lambda_-^{-2}/N<c\), not the old per-row proxy. For E require the actual rounded pool size, projection, \(k/(\tau^3m)\le h\), and \(k m^{-.4}\le(\gamma_D^2\tau_E^4)^2\). The reciprocal log of the latter tolerance before squaring is \(<2007\), so the exact side-count repair and the same Hoeffding inequality hold. The (F1), Live-free and finite projection conditions of F with the smaller \(\gamma_F\) are all below \(10^{110(t+17)}\). Keep all individual row and anchor errors.

\subsubsection*{3. G}

Retain Real-rank-path §3 with \(s=s_G=10^{-100}/2\), \(M=\lceil s^{-27.1}\rceil\), and \(b=m/2\ge s^{-101.55}\); the actual absorber budget \(s^{20}n_1\), fresh choices, orientation score cap, nested common-neighbor tests, local matching and fibre assignment are unchanged. The halved-or-smaller bookkeeping lower endpoints are used only here and satisfy Smooth-G (S2) in the same direction, without altering any actual F density, edge count or evenness condition. Now \(2s^{-101.55}+2<10^{10186}\). All other G sizes are lower. This proves (41) conditionally. \(\square\)
\subsection{Conditional Local-path Calibration at Stock}\label{src:Stock-forty-seven-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-forty-seven-path.md}\par\smallskip\noindent\emph{Conditional local-path calibration at stock \(t=47\)}\par\smallskip
This is a local finite-size and arithmetic supplement to \hyperref[src:Stock-forty-nine-path]{Stock-forty-nine-path} and \hyperref[src:Cubic-absorber]{Cubic-absorber}. It assumes the actual P stock, protected and signed entry estimates, all six geometric (DE) requirements (or their separately verified Chernoff consequences), parity, distinct-endpoint atoms and \(\Pi\le U^6\). Do not infer any of them from the local threshold. Keep exactly the same \(N=2n+1,\ m=N-1\), rounded quotas and A--G route. At \(t=47,\ U=10^{275}\) all local sizes fit \FitDisplay{m\ge10^{14400}.\quad\text{(L47)}} This retains the old \(N^{-.4}\) estimate in equation (23). Section 3 gives an optional exact-count improvement to \(10^{13650}\).

\subsubsection*{1. Stocks and branch arithmetic}

Put \(v_0=t+17=64,\ X=10^{52},\ \zeta=10^4U^{-5}\). Use the following reciprocal exponents, with the usual half endpoints in the first four columns: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&51&105&110&319&650&676&716&702&670&1041 .
\end{array}} Then \(b_0=10^{-937},\ p_-=1.75\cdot10^{-210},\
p_-\delta_-=8.75\cdot10^{-262}>U^{-1}\), \(d=10^{-215}/4,\ \gamma_F=10^{-40}d,\ s=10^{-107.5}/2\). The exact (RP) and stock ratios of Stock-forty-nine-path continue to hold. The live-set threshold is below \(10^{38t+502}=10^{2288}\). The path choice is \(c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8)\), with \(\log_{10}(1/c)=5540.484\ldots\), hence \(1/c<10^{5541}<U^{21}\). This checks the numerical (P0) scales. It does not waive the actual parent, erasure and delayed counts.

For \hyperref[src:Reduced-spokes]{Reduced-spokes} at its actual scalar and sparse input accuracies, set \(Y=100/p_-\). Then \(X^4\le Y\), \(X^2Y^2<U^2\), and its doubled lower and upper structural bounds are below \(2\cdot10^{-941}\) and \(2\cdot10^{-1047}\). They fit \(b_0\) and \(a_A/1000\), respectively, with the same separate scalar and integrated deficits. At \(\nu\le U^{-6.15}\) and actual backup caps \(2U^{-5.3}N\) in S and \(2U^{-5.8}N\) in P: * the P marked charge \(100(U^{-5.9}+XU^{-15}+2\nu+2U^{-5.8})<10^{-1592}\) is below \(\Gamma\sigma_{1,-}^2\delta_-^2/100>10^{-1460}\); * the mixed raw cost \(10^5X^3\zeta=10^{-1210}\) fits all four thresholds, the smallest of which exceeds \(10^{-1195}\); * \(10U^{-15}+2\nu+2U^{-5.8}<10^{-1594}\) fits \(\Gamma p_-^4/10^8>10^{-1564}\), and \(120U^{-7}+16(\nu+4U^{-8})\) fits the version with \(10^5\) in the denominator; * \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\) since \(b_0/p_-<10^{-727}\), with all other terms smaller. The individual raw, parity and (P0) inequalities are unchanged.

For S, \(\delta_S=10^{-49},\ \chi=10^{-52},\
\epsilon_S=10^{-418}\), so \(600/U<\chi\) and the doubled structural cost is at most \(2\cdot10^{-434}\). Together with the same given scalar and sparse comparisons and \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\), this fits \(\epsilon_S/1000=10^{-421}\). Its local terminal order \(N\ge10^{144t+624}=10^{7392}\) is separate. In both cases these are numerical comparisons only: the mere choice of the new backup law does not prove their pressure or occupancy inputs.

\subsubsection*{2. Actual A–G sizes}

Use \(10^{-1450}\) for the A/C finite reference scale, as all the positive factors in \hyperref[src:Cubic-absorber]{Cubic-absorber} §3 are at least as large as before. Its \(d_*\) transposition exponent here is at least \(N^{.4}/10^{4370}\), and the independent A estimates and deterministic edited-count bounds are stronger. The smallest order considered here, \(m\ge10^{13650}\), already gives \(N^{.3}\ge10^{4095}>4\mathrm e\Pi^2\), and the exact counts, finite parity adjustments and retained Hall ratios use their same stock and geometric premises.

Keep \(\zeta_D=\zeta_E=10^{-55v_0}\) for the D/E retained forecasts, with the same fixed reserve and live-codegree proof. In base ten use \FitDisplay{\log(1/\tau)<217,\quad\log Q<2200,\quad\log L<688,\quad
 \log(1/h)\le702,\quad\log(1/\mu_{\rm path})<2158,\quad
 \log(1/e_0)\le762,\quad\log(1/\zeta')\le4284.} For example \(\tau_D=\lambda_-^2/2,\tau_E=d/10\), and \(\log(1/\tau_E)=216.602\ldots\). The fixed reserve definitions then give \(A_{\rm WP}+1<5080\), \(\lambda_{\rm path}>10^{-2262}\), \(s_{\rm PN}^{-J}<10^{2230}\). In the initial codegree estimates of \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} the spare powers \(.32\log m\), \(.14\log m\) and \(.3d_{\rm lab}\log m\) (for \(d_{\rm lab}\ge2\)) cover the same pair and position counts. For private padding at three interiors, use the actual \(9\log(1/\tau)<1953\), less than \(.16\log m\ge2184\); extra interiors add whole powers of \(m\). Here \(d_{\rm lab}\) is the free-label deficit, not the physical density. The entered normalized, unit-credit and support exponents exceed \(m^{.18}/10^{2240}\), \(m^{.68}/10^{6800}\) and \(m/10^{8800}\), respectively, by the same jump, drift, cumulative variance and local support arguments with \(s_{\rm PN}^{-J}<10^{2230}\). All sums and repairs still retain the first entered failure and the actual conditional prefix laws. No support or success event is used as an earlier sampling condition.

The actual (W-D) proxy is \([10^{10}(D_{\rm path}+1)^4/(\Gamma 10^{-55v_0})]^3
 <10^{12750}\). In (RP), \(e=\gamma_D^2\tau_E^4\) has \(\log_{10}(1/e)<2219\), so the original \(km^{-.4}\le e^2\) and rounding failure sums fit at \(m\ge10^{13650}\). The retained \((10^5/\gamma_D)^{20}=10^{13620}\), F and live-set conditions fit as well. Use the cubic absorber and the \(M=s^{-28}\) nested proof in Cubic-absorber §§1--2; \(2s^{-122}+2<10^{13153}\) and the other two (LG) floors are lower. When retaining the older (23) error use \(100\lambda_-^{-2}N^{-.4}<c\) at (L47), since \(5760>212.603+5541\).

\subsubsection*{3. Optional stronger (23) comparison}

The approximate density in \hyperref[src:Stage-D]{Stage-D} (23) uses only the sums of the surviving request counts over \(J_1\) and \(J_2\). Before C their quotas are exact at full \(N\). In C the deleted-\(o\) step routes at most \(N\) requests and the paired-index step at most \(N/2\), across all guests and groups. The deficits of the two sums jointly are consequently at most \(3N/2\), irrespective of their distribution among guests. In the exact density expression of D they cost at most \(11(3N/2)\) edges. Retaining the existing replacement of \(\rho=\lambda-1/N\) and of \(m(m-1)\) by \(N^2\) leaves relative error at most \(100\lambda_-^{-2}/N\) in (23), by the same density lower bound \(d_D\ge12\lambda^2\). Only that scalar proxy improves; all per-guest error bounds in C, D, E and F stay as before. Thus the comparison with \(c\) also holds at \(m\ge10^{13650}\), completing the optional smaller order. \(\square\)
\subsection{Conditional Local Path Calibration at the Stated Stock}\label{src:Stock-forty-three-path}
\noindent\emph{Archival source: }\nolinkurl{proof/Stock-forty-three-path.md}\par\smallskip\noindent\emph{Conditional local path calibration at stock \(t=43\)}\par\smallskip
Keep all actual hypotheses of \hyperref[src:Stock-forty-five-path]{Stock-forty-five-path}, including the independently supplied reserved paths, masks, protected and raw estimates, the six (DE) conditions or their verified tail substitutes, actual parity leaves, and the ordinary matching with \(\Pi\le U^6\). Use \(10^{257}\le U\le10^{284}\). Use full order \(N=2n+1\), active order \(m=N-1\), and the original full-order integer quotas. None of these hypotheses is inferred from the local size. On the following stock the sufficient local A--G order, including its auxiliary tests, is \FitDisplay{m\ge10^{12100}.\quad\text{(43)}}

\subsubsection*{1. Inputs and conditional arithmetic}

Put \(v_0=60,\ X=10^{48},\ \zeta_{\rm bulk}=10^4U^{-5}\). Use the half endpoints of the first four stock entries: \FitDisplay{\begin{array}{c|rrrr|rrr|rr|r}
 &\delta_+&\lambda_+&\sigma_{0,+}&\sigma_{1,+}
 &\gamma_E&\gamma_D&\Gamma&h_D&h_E&a_A\\\hline
 -\log_{10}&47&97&102&299&610&636&676&662&630&977 .
\end{array}} Thus \(p_-=1.75\cdot10^{-194},\ p_-\delta_-=8.75\cdot10^{-242}>U^{-1}\), \(b_0=10^{-881}\) and \(d=\lambda_-\sigma_{0,-}=10^{-199}/4\). For G only use the smaller positive bookkeeping endpoints \(\lambda_{G,-}=\lambda_-/2,\ \sigma_{0,G,-}=\sigma_{0,-}/2\); these are still lower bounds on the original integer fractions. Put \(s_G=\sqrt{\lambda_{G,-}\sigma_{0,G,-}}=10^{-99.5}/4<10^{-100}\) and \(\gamma_F=10^{-40}s_G^2\). This keeps the \(s\le10^{-100}\) hypothesis of the cubic local argument; one does \textbf{not} assume it for \(10^{-99.5}/2\). No earlier quota, stock or \(d\) changes. For F use the \hyperref[src:Live-free]{Live-free} replacement of the first (CF) restriction, namely \(\sigma_{1,+}\le10^{-50}d\delta_-\) using the actual earlier \(d\). The other (CF) conditions still hold with the smaller \(\gamma_F\); in particular \(\sigma_{1,+}^2=10^{-598}<10^{-60}\gamma_F d\delta_-^2\), whose reciprocal logarithm is \(594.408\ldots\). The Live-free proof uses \(\gamma_F\) only in the final transfer and (F1), where it uses exactly this squared condition and the chosen smaller target tolerance. Its bounds for finding and packing paths use the original \(d,\delta,\sigma_1,\gamma_E\). The standard ratios and (RP) hold; the live-set floor is below \(10^{38t+502}=10^{2136}\). Continue to use \FitDisplay{c=\Gamma p_-^{16}\delta_-^{16}\sigma_{1,-}^2/(9\cdot10^8),
       \qquad \log_{10}(1/c)=5140.484\ldots <21\log_{10}U .} These verify the numerical clip and (P0), not (DE).

Here are conditional entrance comparisons if a caller supplies the same actual error laws as \hyperref[src:Spokes-50]{Spokes-50} with \(\nu\le U^{-5.95}\), full backup incidence \((\nu+2U^{-5.3})N\) in S and \((\nu+2U^{-5.7})N\) in P; no such rate is proved here. Take \(Y=100/p_-\), so \(X^4\le Y<10^{196},\ X^2Y^2<U^2\). At the smallest \(U\) the doubled lower/upper structural costs are at most \(1.143\cdot10^{-883}\) and \(1.143\cdot10^{-981}\). Thus they fit \(b_0\) and \(a_A/1000\), respectively, with the separately controlled \(X(a_A+2/N)\), normalized scalar and actual incidence errors. As in Spokes-50 even a marked-proximity error \(10XU^{-14.2}\) is harmless: \FitDisplay{\begin{aligned}
 100(U^{-5.9}+10XU^{-14.2}+2\nu+2U^{-5.7})
           &<10^{-1462}<\Gamma\sigma_{1,-}^2\delta_-^2/100,\\
 10U^{-15}+2\nu+2U^{-5.7}
           &<10^{-1464}<\Gamma p_-^4/10^8 .
 \end{aligned}} The tighter second threshold equals \(9.37890625\cdot10^{-1460}\). The mixed raw charge \(10^5X^3\zeta_{\rm bulk}\le10^{-1132}\) fits the worst threshold, with reciprocal log \(1118.815\ldots\). The separate comparison with denominator \(10^5\) and terms \(120U^{-7}+16(\nu+4U^{-8})\) also holds. The remaining \((2Xa_A+b_0+3/n)/p_-+a_A/\delta_-<\Gamma/10^6\) follows from \(b_0/p_-<10^{-687}\); \(a_A<\Gamma p_-\lambda_-/10^5\), \(12a_A/\delta_-<\Gamma/10^5\), and the other direct inequalities continue to hold. Keep signed (R), preliminary-normal erasures and immutable raw/parity deletions in their own categories.

The analogous S row is \(\delta_S=10^{-45},\ \chi=10^{-48},\ \epsilon_S=10^{-386}\). Here \(600/U<\chi,\ X^5<(U/100)^2\), and the doubled structural cost is at most \(2\cdot10^{-406}\). With the same scalar, sparse and actual incidence costs it fits \(\epsilon_S/1000\). The independent local S order is \(N\ge10^{144t+624}=10^{6816}\).

\subsubsection*{2. A–F}

Use the finite A/C reference floor \(10^{-1450}\), \(D_{\rm path}=8\), and the same unconditioned probability and deterministic comparisons as Stock-forty-five-path §2. All positive reference factors from the \(t=52\) calculation have increased, with (DE) still separate. At (43), the transposition exponent is at least \(N^{.4}/10^{4290}\), and \(N^{.3}\ge10^{3630}>4\mathrm e\Pi^2\).

For D/E retain the positive support floor \(\zeta_D=\zeta_E=10^{-55v_0}
=10^{-3300}\) from the same argument. Use the actual two fixed-reserve rows \(\tau_D=\lambda_-^2/2,\ \tau_E=d/10\), \(h_D=10^{-662},h_E=10^{-630}\) separately, so \(-\log_{10}\tau_D<199,\ -\log_{10}\tau_E<205\). Then \(Q<10^{2080}\), \(L<10^{651}\), \(1/e_0\le10^{722}\), and \(1/\zeta'\le10^{4024}\). The reciprocal logarithms of \(\mu_{\rm path,D}\) and \(\mu_{\rm path,E}\) are less than \(2008.623\) and \(2010.817\). Thus \(A_{\rm WP}+1<4741\), \(\lambda_{\rm path}>10^{-2115}\) and \(s_{\rm PN}^{-J}<10^{2080}\). The initial private-token comparison has \(.16\log_{10}m\ge1936>9\log_{10}(1/\tau)+\log_{10}16\). All other fixed-label support cases retain the \(.32,.14,.3d_{\rm lab}\) slack comparisons in Fast-terminal-stock. The normalized codegree, unit-credit and support exponents exceed respectively \(m^{.18}/10^{2090},\ m^{.68}/10^{6400},\ m/10^{8300}\) by the same entered-round variances, jumps and drift. For the last one the reciprocal cost is below \(2(2010.817)+4024+185<8300\). The initial split and conditional repair have the same, smaller, order requirements. No success event is used to condition an earlier proposal or support test.

In (W-D) the actual exponent is below \(11970\). In D (23) retain the at-most-\(3N/2\) aggregate request loss from the actual C operations, not a bound \(\sum_s N^{.6}\); this gives \(100\lambda_-^{-2}/N<c\) while keeping all per-guest errors. As in Stock-forty-five-path §2 use the direct E projection \(\exp(30L_E/(\delta_-N))-1\le\gamma_D\), stock inequality \(N^{.4}\ge2/\sigma_{1,-}\), local \(k/(\tau^3m)\le h\), and \(k m^{-.4}\le e^2\), for \(e=\gamma_D^2\tau_E^4\) with \(\log_{10}(1/e)<2091\). Then the side-bit probability \(100m^3\exp(-e^4m/10^4)<1\) and the exact flip budget are as before. Neither the larger (RP-size) nor its inherited E order proxy is required. F uses unchanged exact stock and parity, its largest extra order smaller than \(10^{110v_0}\) at \(L_F=4\) including the specified smaller \(\gamma_F\).

\subsubsection*{3. G}

Use Stock-forty-five-path §3 with \(s=s_G\), retaining the same cubic menu, \(\lceil s^{-28}\rceil\) last-scale parameter and \(b=m/2\ge s^{-120}\). The F-to-G translation may use the smaller stated lower endpoints: actual F output densities and counts are untouched, and the inequalities in Smooth-G (S2) and its small order terms only use the lower bounds in the direction preserved on decreasing them; \(d_6/\pi\) is controlled by the same actual ratios. The more stringent \(\gamma_F\) has already been supplied as the F output tolerance above. All exact role constraints and F→G projections therefore remain. Here \(2s^{-120}+2<10^{12013}\), and both other local host orders are smaller. This proves (43) on the stated conditional scope. \(\square\)
\subsection{Weight the Two Matching Exposures by Their Actual Test Support}\label{src:Support-weighted-exposure}
\noindent\emph{Archival source: }\nolinkurl{proof/Support-weighted-exposure.md}\par\smallskip\noindent\emph{Weight the two matching exposures by their actual test support}\par\smallskip
This supplies only the signed-potential and still-active tests of \hyperref[src:Continuous-credits]{Continuous-credits} (CC) and \hyperref[src:Shorter-epoch]{Shorter-epoch}. Keep their ordinary matching, incoming fractional law, exact deterministic survival schedule, first-entered failure convention, pair bounds for drift, active unit credit and higher-codegree conditions. The first-crossing proof of the latter is a separate requirement, not a conditional law imposed at earlier rounds. No public, backup, geometry or terminal hypothesis follows from this note.

Use \(U\ge10^{224}\), \(N\ge U^{36}\), \(B\le U^{5.011}\) for the rank upper bound, \(J\lambda<U^{.02}\), and the actual CC per-token sum of bit probabilities at most \(4\lambda\) on an entered round. Here a bit is an ordinary assignment mark or a token's extra removal coin. Its probability at the start of an entered round is known. The unused coins and marks can always be coupled by the same independent bits on all alternatives of a within-round exposure.

\subsubsection*{1. The support and change counts}

Fix one of the CC tests. Its real support \(\mathcal S\) is the set of tokens it reads, with \(|\mathcal S|\le4N\). Assign each read token a nonnegative weight \(c_v\) such that a change of states on a set \(D\) changes the test potential by at most \(4\sum_{v\in D\cap\mathcal S}c_v\). For disjoint bounded single-token terms or bounded vacancy blocks, use their absolute coefficients on the factors; the inequality follows by telescoping inside each block. The large missed-position coefficients are only on atom tokens and can be reduced to bounded offset tests exactly as in \hyperref[src:Predictable-repair]{Predictable-repair}. Equivalently the atom-only tests may retain their coefficients if \FitDisplay{H_0=\sum_{v\in\mathcal S} c_v\le4N,\qquad
 b(f)=\sum_{v\in f\cap\mathcal S}c_v\le B\quad\text{(1)}} on every proposal \(f\). These are the only support bounds below. They hold for the actual bounded tests and the unit-weight offset subsets. Write \(H_j\le H_0\) for the weight of active factors at the start of round \(j\). Take \(c_v=0\) outside the support or for factors already inactive in the round's increment. No test is altered after seeing the ordinary matching.

Changing one mark can change the touched states on its own tokens and the accepted assignments consisting of that proposal and at most \(B\) others: potential isolated assignments meeting that proposal are disjoint when its mark is off. Thus the total weight whose state can change is at most \((B+2)B\); the same bound holds when comparing the unrevealed outcomes by the independent-bit coupling. Changing a single removal coin affects only that token. The conditional Doob jump bound \(8B^2\) suffices for both; extra minus signs or previously fixed factors do not increase it.

\subsubsection*{2. Two different variance bounds}

First expose all marks meeting \(\mathcal S\), and the support extra coins. Their total probability is at most \(4\lambda|\mathcal S|
\le16\lambda N\), counting repeated incidence only on the upper side. Even the uniform jump bound of §1 therefore gives conditional variance at most \(1024\lambda B^4N\) in this exposure. This bound does not multiply by the rank again.

Conditional on this exposure, the provisional isolated marked proposals meeting \(\mathcal S\) are disjoint. Outside marks can only destroy their acceptance, and do not change the touched or active state of any support token. Only marks meeting these provisional proposals need to be exposed. For such an outside mark \(g\) its change bound is \FitDisplay{L_g=4\sum_{\substack{f\text{ provisional}\\f\cap g\ne\varnothing}}
                                                   b(f).} The maximum is at most \(4B^2\), since each token of \(g\) can meet at most one provisional proposal. More importantly, swapping the two finite sums and using the per-token probability bound gives \FitDisplay{\sum_g p_g L_g
 \le4\sum_{f\text{ provisional}} b(f)
          \sum_{x\in f}\sum_{g\ni x}p_g
 \le16\lambda B\sum_{f\text{ provisional}}b(f)
 \le64\lambda BN.} The outside bits remain independent with their entered-round probabilities under this conditioning. Therefore the second-exposure variance is at most \((4B^2)(64\lambda BN)=256\lambda B^3N\). The stated bound for the change of the test accounts for both signs and for every affected block.

Concatenate centered within-round differences through every entered round, including the first failed one, and set later increments to zero. Both stages telescope to the signed test increment minus its conditional mean on every reached prefix. The jump is \(<U^{10.03}\) and the cumulative conditional variance is at most \FitDisplay{(1024+256)J\lambda B^4N < U^{20.10} N .\quad\text{(2)}} For example \(1280<U^{.014}\) and \(.014+.02+4(5.011)<20.10\). At centered tolerance \(t=U^{-6.20}N\), the Bernstein exponent \(t^2/[2(V+Lt/3)]\) with the bounds of (2) exceeds \(N/U^{32.8}\). This exceeds \(N^{.08}\) at \(N\ge U^{36}\). The original polynomial union over tests and their endpoints succeeds with its former failure budget. These estimates replace only the previous two-exposure variance bound.

\subsubsection*{3. The simpler active-support test}

The still-active sum depends only on the first exposure, not on acceptance. Changing a mark on \(f\) \textbf{or} a removal coin changes it by at most \(b(f)\) (a coin is a singleton). Thus its per-round variance is at most \FitDisplay{\sum_f p_f b(f)^2\le B\sum_f p_f b(f)
            \le 4\lambda B H_j\le 16\lambda BN .} The conditional mean in that round is exactly \(s_j H_j\). For a fixed prefix endpoint \(k\) discount the centered differences of round \(j<k\) by the deterministic \(S_k/S_{j+1}\le1\). Through entered rounds the variance is at most \(16J\lambda BN<U^{5.05}N\) and the jump is at most \(B\). With the same \(t\), Bernstein now gives exponent \(>N/U^{17.6}\); on every reached successful prefix \FitDisplay{H_k\le S_k H_0+U^{-6.20}N\le 5S_kN} using the CC survival bounds. The extra support test introduces no condition on how the signed comparison in §2 was sampled. The prefix estimate pays the same CC singleton drift budget. Use the original higher-hit drift, end conversion and tolerated precision \(\nu\) once the independent degree and hierarchy requirements hold. The centered error \(U^{-6.20}N\) is \(<\nu N/100\) there. Consequently the same simultaneous signed, vacancy and missed-weight conclusions of CC hold under its actual structural and input hypotheses. The separate proposal and conditional repair arguments are unchanged. \(\square\)
\subsection{Terminal Path Completion in the Unbounded Range}\label{src:T36-path-7800}
\noindent\emph{Archival source: }\nolinkurl{proof/T36-path-7800.md}\par\smallskip\noindent\emph{A 7,800-decade local P floor with the same t36-equivalent stock}\par\smallskip
Keep the stock and every external input of \hyperref[src:Larger-P-stock-36]{Larger-P-stock-36}, with the entrance allowance of \hyperref[src:T36-path-8050]{T36-path-8050}, and require the actual proposal constant \(\Pi\le U^{5.02}\), with \(10^{224}\le U\le10^{225}\). For example the shorter ordinary schedule and unchanged backup bound give \(\Pi\le U^5(5.98\log U+2/U)<U^{5.02}\). This ceiling is an input here, not a claim of new common exposure. The sufficient \textbf{local} order is \FitDisplay{m=N-1\ge10^{7800}.} The real named paths, parity leaves, all A tests, exact edge and mask budgets, and actual support requirements are unchanged.

\subsubsection*{1. Use the actual C transposition jump}

For A test 5 replace its cap by \FitDisplay{R=\lceil4\mathrm e U^{10.04}+100\log N\rceil .} The same chronological factorial calculation from Path-AB gives \(N^2(2\Pi^2)^R/R!\le N^2 2^{-R}<.01\), on successful experiments, with no acceptance independence imposed. The required \(N^{.3}>4\mathrm e\Pi^2\) also holds numerically. Stage C uses the cap only for the initial non-\(o\) endpoint count and in the transposition jump. For the first use \(R+1<\lceil\sqrt N\rceil\); for the second use \(8R\). In particular no row of marks, paired indices or saturation thresholds is enlarged.

Use the same \(d_*N=\Gamma 10^{-992}N/(10^{12}9^4)\) concentration deviation, where \(d_*\) is a fraction. At the minimum order \(R<10^{2261}\), and the C exponent \FitDisplay{(d_*N)^2/(128 N R^2)>10^{66}} pays \(2(4N)^{60}\) and the same error comparison. In checking this bound one may replace \(R\) in the denominator by \(4\mathrm e U^{10.04}+100\log N+1\); \(N/[(\log N)(4\mathrm e U^{10.04}+100\log N+1)^2]\) is increasing here. The A independent-bit, ordinary rounding, parity and \(O(N^{.7}+\sqrt N+1)\) deterministic error bounds are unaffected. The selected-leaf greedy and (DE) inequalities remain separate, just as in T36-path-8050.

\subsubsection*{2. The actual spare vacancy in D/E}

In the independent repair split of Fixed-path-reserve use \(\sigma=10^{-7}\) rather than \(10^{-12}\), with the same formulas \(L=4(\tau\sigma)^{-3}\), \(\mu=10^{-80}h/L^2\), \(e_0=10^{-60}h\) and \(\zeta'=e_0\zeta/100\). This is allowed because for E, Relative-pressure §4 gives \(d'_{ab}\ge2\lambda\sigma_0\) and \(d_{ab}\le20\lambda^2\). The actual target physical vacancy is at least \(.1\sigma_{0,-}/\lambda_+\ge5\cdot10^{-7}\); the E slot vacancy exceeds .8 and both D vacancy types exceed .9. After the independent reserve the target unreserved vacancy is therefore above \(3.9\cdot10^{-7}\). Each ordinary candidate's bounded split factor, the conditional normalization of a resource on its own unreserved bit, and the old \(4Q/m\) cap continue to hold, with \(1-\sigma> .999\). In every positive order-four vacancy forecast the product is still above \(10^{-32}\). Its expectation before the split is still exact: \(\mathbb E f_r=1-a_r\) at each token, and only distinct tokens are multiplied. All fixed-reserve concentrations use the same bounds, with a larger reserve. The deterministic repair acceptance and every repair hit estimate are unchanged because \(L\sqrt\mu=10^{-40}\sqrt h\) and \(L^2\mu=10^{-80}h\) are unchanged. Hence no repair error is increased by the higher unmatched tolerance.

In Whole-paths §§2--4 take matching rate \(\ell=\mu/[10^{53}(A+1)]\) instead of the rate with \(10^{100}\), with its original \(A,z,J\). The actual drift constant for \(B=14,C=260\) is \FitDisplay{100 B^3(3C+3)^{B+1}=100\cdot14^3\cdot783^{15}<10^{49}.} Consequently the signed potential drift, \(M_{\rm PN}t(J\ell)(2\ell+\ell/8+\bar b)\), is \(<4\cdot10^{-4}\mu t\), using \(\bar b<\ell\) below. Individual coin legality, stopped unit/higher-credit deviations, and the whole-round exposure and conditional survival argument are identical. In particular this uses the old cap \(1+\ell/8\), not a new probabilistic independence assertion.

The reciprocal \(\mu\) logs are now \(1707.62266\ldots\) and \(1709.81648\ldots\), 30 decades below Larger-P-stock-36. Thus \(A+1<4050\), \(\ell>10^{-1767}\), \(z^{-J}<10^{1758}\) by the exact-rate bound, and the old \(Q<10^{1760}\) still applies. Use the real-rank ceilings \FitDisplay{b_l=m^{-.6823-.228(l-2)}\quad (l\ge2).} The initial pair ceiling has spare exponent \(.3177\). For one label deficit the refined forcing numerator, including the factor four, is below \(10^{695.72}\), against \(m^{.0897}\ge10^{699.66}\). At deficit \(d\ge2\) the spare exponent is at least \(.544d-.6823\ge.20285d\), more than the \(10^{1100d}\) comparison. The largest active pair mass is now bounded by \(\bar b=10^{1758}m^{-.6823}\), which is far below \(\ell\). The same two martingale proofs give exponents \FitDisplay{m^{.228}/10^{1769},\qquad m^{.6823}/10^{5312}} for normalized live and unit tests, respectively: the latter uses \(10^{15}\bar b\) variance, \(10^4\bar b\) jump, and \(\ell/32>10^{-1767}/32\). Their decimal logs at the minimum exceed 9 and 9.9, respectively, so they dominate the earlier polynomial unions there and as the order increases. The unchanged support tests still have exponent \(m/10^{6100}\). Keep the precise W-D and aggregate (23) comparisons.

For the independent E side-bit error and flip caps alone use \(e_{\rm side}=10^{-1550}\): \(.4\log_{10}m\ge3120>
3100+\log_{10}8\). Its other side conditions \(12e_{\rm side}/\tau_E^2,2e_{\rm side}/\tau_E^3,
26e_{\rm side}/\lambda_-\ll\gamma_D\) are still valid with the same actual row forecasts; the separate \(r_1\) comparison is unchanged. This is not an increase in any RP vacancy tolerance. F, Live-free and all finite repair bounds remain smaller.

\subsubsection*{3. Smaller G bottom level}

At the same \(s=10^{-85.5}/2\) use the rank-three rate \(\ell_G=s^5/[10^{69}(A_G+1)]\). The whole-run signed drift bound with \(B=3,C=8\) remains far below the required \(s^5 q/10\) tolerance. Since \(A_G+1<1022\), \(\ell_G/32\ge s^{5.86}\), \(J\le s^{-6.2}\) and \(z^{-2J}\le s^{-10.6}\). Use the same deterministic pair bound \(s^{-14.6}/n_i\) at a level of size \(n_i\). The unit variance and jump \(s^{-.12}\bar b\), \(s^{-.03}\bar b\) have not increased. The unit exponent at this rate is at least \(n_i s^{26.46}\): \(2(5.86)+14.6+.12=26.44\), with .02 for the Bernstein constant. Use bottom size \(M_G=\lceil s^{-26.65}\rceil\) in place of \(\lceil s^{-27.1}\rceil\), so this exponent and all local support, nested-sample, projection, greedy and fibre exponents still pay the same unions. The local signed support calculation retains \(s^{5.070}\) tolerance factor, \(s^{-.064}\) jump and exponent \(n_i s^{19.42}\).

The cubic absorber bound is now \(10^{19}s^{-79.95}\): the menu is cubic in the bottom order and its old constant includes rounding and \(\alpha=10^{-4}\). At \(b=m/2\ge s^{-90.75}\) this is still less than \(s^{10.5}n_1\) exactly as in Tighter-P-floor, since \(2\cdot10^{23}s^{.30}<1\). Thus the old fresh choices, deletion ratio, orientation with deviation \(s^{40}\), all tested counts, and the exact absorber and fibre corrections remain valid. Finally \(2s^{-90.75}+2<10^{7787}<10^{7800}\). No step asserts this local threshold without the named inputs. \(\square\)
\subsection{The T36-equivalent Path Floor at 8,050 Decades}\label{src:T36-path-8050}
\noindent\emph{Archival source: }\nolinkurl{proof/T36-path-8050.md}\par\smallskip\noindent\emph{The t36-equivalent path floor at 8,050 decades}\par\smallskip
Keep the local D/E rank construction, reserve laws, exact parity and all external input hypotheses of \hyperref[src:Larger-P-stock-36]{Larger-P-stock-36}. This is a replacement finite-order check, not a new geometry or ordinary-matching lemma. The t36-equivalent stock and the original core threshold are unchanged. The order requirement becomes \(m=N-1\ge 10^{8050}\).

In the marked entrance check one may allow the preliminary normal omission \(10X_PU^{-10.25}\) instead of \(10X_PU^{-12.30}\) if it is supplied by \hyperref[src:Spokes-36]{Spokes-36}, since at \(U\ge10^{224}\) it is \(<10^{-2253}\). This does not enlarge the raw or actual spending; the original \(<10^{-1263}\) marked-error bound still holds. All other stock, raw and realized inputs of §1 survive at the stated order, including the proposal ceiling \(N^{.3}>4\mathrm e\Pi^2\) as a separate input.

For D and E keep the .228 real-rank slope and simply choose the starting ceiling \FitDisplay{b_\ell=m^{-.685-.228(\ell-2)}\qquad(\ell\ge2)} instead of the earlier starting exponent .680. All rank-dependent continuation comparisons use the same ratio \(b_{\ell+1}/b_\ell\). At label deficit \(d=1\), the two-site prescribed completion of Larger-P-stock-36 has total coefficient \(<10^{699}\), including the inflation allowance, against \(m^{.087}\ge10^{700.35}\), leaving the initial factor four. For \(d\ge2\) the worst exponent gain from the rank calculation is \(.544d-.685\ge .2015d\); even at \(d=2\) this pays \(10^{.2015\cdot8050d}\), stronger than the \(10^{1100d}\) comparison in Tighter-P-floor §2, including its factor-four margin. There is no new loss in continued supports after the split. Thus the maximum active pair size is now \(10^{1788}m^{-.685}\). The unit-credit exponent is strictly larger than \FitDisplay{m^{.685}/10^{5496}\ \ge\ 10^{18.25},} while the local drift/variance constants, reserve and repair inequalities, and support-test scales are unchanged. Normalized live-exposure exponent \(m^{.228}/10^{1799}\) is above \(10^{36}\) at the new minimum and covers the same tests. The support exponents \(m/10^{6100}\) also still suffice.

For A/C keep \(b_{\rm loc}=10^{-992}\). The retained positive reference scales, parity and actual odd-host removals are unchanged. The paired-index transposition exponent \(N^{.4}/10^{3212}\) is at least \(10^8\), against at most \(2(4N)^{60}\) tests at the minimum; the exponent grows faster than their logarithm thereafter. The E side-only replacement still has \(.4\log_{10}m\ge3220>3200+\log_{10}8\), and (W-D) and the direct-projection and F thresholds are strictly smaller. The G floor \(2s_G^{-92.10}+2<10^{7903}\) is unchanged. No deterministic payment, request, parity rule or integer edge ledger is altered. \(\square\)
\subsection{Effective Stage G with Telescoping Projections}\label{src:Telescoping-G}
\noindent\emph{Archival source: }\nolinkurl{proof/Telescoping-G.md}\par\smallskip\noindent\emph{Effective Stage G with telescoping projections}\par\smallskip
This is a \textbf{replacement parameter window}, not a further requirement on \hyperref[src:Effective-G]{Effective-G}. It uses only the actual chest from Stage F. We change the nested matching tests, their accounting and the reserve split for the fourth role; simply substituting a larger number for the original \(r\) in the old theorems would not suffice.

\subsubsection*{1. New interface}

Use \(4\le L_F\le20\) (a larger supplied order may be truncated to 20 for this transfer) and the rounded parameters of \hyperref[src:Path-AB]{Path-AB}, \hyperref[src:Stage-D]{Stage-D} and \hyperref[src:Stage-F]{Stage-F}, including \(\lambda\le\delta_-^2/100,\ \lambda\le\delta/100,\ 0<\sigma_{0,-}\le\lambda_-\). With these fixed lower endpoints use \FitDisplay{s=(\lambda_-\sigma_{0,-})^{1/2},\qquad
 \boxed{\quad 0<\gamma_F\le s^{148}=(\lambda_-\sigma_{0,-})^{74},\qquad
 N\ \ge\ \left\lceil\max\left\{2s^{-700000}+2,\
                1000 L_F/(\gamma_F\delta_-),\ 2/\lambda_-\right\}\right\rceil .\quad}\quad\text{(T1)}} The other stages must be calibrated at this \(\gamma_F\) or better. We have \(s\le10^{-6}\) even from \(\lambda\le .01/100,\ \sigma_0\le\lambda/10^4\). The scale \(s\) is not a guest name; we use \(g\) for a guest and retain \(m,b,V,U,p,d_i\) from \hyperref[src:Orientation]{Orientation}.

The counts and test transfer of Effective-G §§1--3 apply verbatim except for the size and tolerance conclusions. Here \(m\ge s^{-700000},\ b\ge m/2,\ \gamma=400\gamma_F\le s^{147}\), and we have the chest tests of \textbf{total order at most four}. More precisely, only the following two kinds of tests from F are needed: * The paired-index test with at most four fixed constraints \textbf{in total} across its five lists. The lists arise by translating the at most four distinct fixed indices and guests as in Effective-G §3. * The guest test on \(J_0\) with at most four specified indices in total: at each, require either a single free label or terminal membership. Distinct fixed roles use distinct physical indices.

The exact counts and degree identities remain necessary. For \(L_F<20\), use the same error estimate with at most four factors and \(400\gamma_F\) as a uniform upper bound. This transfer does not itself reduce the order of earlier stages in the absence of their separate parameter checks. The density and margin facts used below are \FitDisplay{\begin{gathered}
 p=d_1\ge 2s^2,\qquad d_6\ge\lambda_-\ge s,\qquad
 d_4,d_5\ge\delta/2,\qquad d_4d_5\ge25\lambda_-\ge25s,\\
 d_6|U|=pb\ge s^2m,\qquad d_4d_5d_6|U|\ge25s^3m,\\
 \max(b_x,c_y)\le 3\lambda |U|\le .06\min(d_4,d_5)|U|\qquad(x,y\in V).
 \end{gathered}\quad\text{(T2)}} Here \(b_x,c_y\) are the outgoing and incoming colour-1 degrees, respectively. We have not assumed \(p\ge s\) or \(|U|\ge sm\).

\subsubsection*{2. Orientation and induction sets}

Use Orientation §1 with additive tolerance \(e=s^{145}\) and intermediate cap parameter \(t=s^{138}\) (this local \(t\) is not the number of index pairs). Its first union estimate holds since \(e^2b\ge s^{290}m/2\) and \(m\ge s^{-700000}\); the bound increases relative to \(\log(20m)\) with \(m\). The pre-correction errors are at most \(2eb\) including \(20/b\) in the normalized denominator adjustment and \(\gamma\le s^{147}\). The prescribed scores have the same totals as before and differ from the initial scores by at most \(4eb\). At a reversal at most \((4s^7+6t)b<(p^2-2e)b\) intermediates are excluded. This gives exact balance. Each test of order at most four into a role class has density product at least \(s^{16}\), hence relative error at most \((2e+24t)/s^{16}<s^{121}\) after corrections. This includes tests combining ordinary incidences with a fixed guest mask. Tests with guest as variable are unchanged.

Use the proof of \hyperref[src:Vortex]{Vortex} with \FitDisplay{\alpha=s^{11},\qquad \rho=s^{104},\qquad
           \nu=s^{3600},\qquad M=\lceil s^{-160000}\rceil .} Here \(\rho\) is the crossing-vacancy probability parameter in Vortex, \textbf{not} the fraction of unfinished paths. Use the same nested classes \(V_j\) of size \(n_j\) per role, outer and inner sizes \(w=n-u,\ u=\lfloor\alpha n\rfloor,\ n=n_j\). Call a level tracked if \FitDisplay{n_j\ge s^{35} b .} The final size \(v\le2M/\alpha\) is below this threshold. At every tracked level preserve in the sample and its complement the common-neighbour counts with \textbf{one extra fixed guest mask} as well as the physical tests, using order at most four in total. For untracked levels use just the original physical tests. Uniform sampling retains all these original-graph counts to relative error at most \(s^{120}\): the accumulated normalized sampling loss is at most \(4M^{-1/3}\), the products at least \(s^{16}\), and at any tracked step \(m\le2s^{-35}n\le n^2\). Thus at most \(10^4n^{11}\) counts per step replace the earlier count in the hypergeometric union bound, still giving failure below one since \(u\ge M,\ n\le2u/\alpha\). We need not control arbitrarily many guest masks at the smallest levels.

Keep the absorber of Vortex §1, with the adjusted ring order \(1,3,5,2,4,6\) for six sites and \(1,6,8,5,9,7,3,2,4\) for nine sites. In the triangulation specified there each new ring site has at most two previously named ring neighbours: in the nine-site case the extra diagonals are \(13,35,15,16,68,18\), and in the six-site case just the first three. Together with the two ends of its original side this uses at most four fixed physical labels. Each position has at least \(p^4 b/2\ge s^{10}b/2\) choices before exclusions; the \(3\alpha b+10^4v^4\) exclusions fit, and \(10^4v^4<s^{1000}n_1\) from the given lower bound on \(b\). The construction, private edges, two decomposition modes and balance are unchanged.

\subsubsection*{3. Exact fractional correction}

At each level the same induction hypothesis as Vortex §2 gives maximum deleted degree \(10\rho n/\alpha\), with the graph on \(I=V_{j+1}\) itself untouched. Counts into either outer or inner classes in the current graph have \textbf{additive} error at most \(s^{81}\) times the corresponding class size: at most \(80\rho n/\alpha\le160s^{82}u\) candidates are lost in any test of order at most four. This also holds for the guest-mask counts just specified; the masks themselves are fixed. Within \(I\) the original physical tests still have relative error \(s^{120}\).

The following substitutions check every correction of Vortex §2.

\begin{itemize}
\tightlist
\item
  For §2a use a path fraction \(s^7\) in the signed transport, with cost multiplier \(s^{-8}\). In a crossing rectangle of sizes \(l_1,l_2\) the number of three-paths is at least \(p^3l_1l_2/4\). In a link on two outer classes it is at least \(p^5 w^2/4\ge p^3 l_1l_2/16\), since \(p w/2\le l_i\le2pw\). These exceed \(s^7l_1l_2\); \(3+9s^{-7}<s^{-8}\).
\item
  For §2b use the same \(s_X,s_Y,s_Z,D_x\) and prescribed margins. Relative to the opposite class size, the required adjustment to constant \(\rho\) has modulus at most \FitDisplay{s^{81}\rho+6s^{120}u/w\le s^{26}\rho .} Indeed the errors from internal pair counts are bounded by \(s^{120}u^2\) and \(|D_x|\le4s^{120}u\), and \(u/w\le2s^{11}\). Thus the corrected crossing vacancies satisfy \(B_e=\rho(1\pm s^{18})\) and the target is exactly balanced.
\item
  In §2c retain the original \(w_1,w_0\). The maximum initial deficit is bounded by \(2s^{81}/p^2+\rho s^{18}\le s^{76}\). For a link, the multiplier from maximum incident demand to triangle weight is at most \(2s^{-8}/(p w)\le s^{-11}/n\). Inner-link corrections therefore cost at most \(s^{65}/n\) per triangle, leaving outer deficits at most \(s^{64}\). The outer \(Z\)-link corrections cost at most \(s^{53}/n\), leaving maximum modulus \(s^{52}\) on the zero-row, zero-column residual. Its four-cycle expansion and coning cost at most \FitDisplay{(20s^{52}/p^3)\,2/(p^4w)\le s^{37}/n} at a triangle. The crossing and link transports use at most three fixed physical labels at a time, as does the pivot in the four-cycle expansion. The cone test uses exactly four, distinct because the cycle is complete between its two rows and two columns. The final corrections total at most \(s^{36}/n\) per triangle. The weights remain positive, at most \(2/(p^2n)\), with exactly the intended loads.
\end{itemize}

\subsubsection*{4. Matching and exact cover-down}

Use Vortex §3's numerical matching ledger with its scale replaced by \(s\); the same \(\nu=s^{3600}\) and \(M\) suffice. In particular \(2/(p^2 n)\le2/(s^4 n)\le s^{72000}/\log n\) by \(\log n\le\sqrt n,\ n\ge M\). At \textbf{each tracked level}, retain the projection tests of condition 4 on all its current role vertices against every \(g\in U\). They still use one assigned-triangle observable per outgoing edge and add at most \(3nm\le3n^3\) tests; the total stays below \(n^8\).

Conditions 1--3 hold with \(D_*=p\rho u,\ \delta_*=s^{16}\). Indeed \(p^kD_*\ge s^{110}u\) for \(k\le2\), the relative vacancy perturbation is at most \(s^{18}\), and the physical count error relative to \(p^{k+1}u\) is at most \(s^{81}/p^3\). For intersections \(p^2\rho^2u\ge s^{212}u\), and the product of two vacancy probabilities is still \((1\pm3s^{18})\rho^2\). The additive matching error \(\nu n\) is smaller than \(s^{20}\) times any of these lower bounds or \(\rho\alpha u\), since \(u\ge\alpha n/2\). Thus the \(2\rho\alpha u\) veto count, the \(2\rho^2u\) overlap bound and the \(p^2\rho^2u/2\) greedily available intersections all hold. In particular \(2\nu n\) earlier deletions cannot exhaust a common set.

In Vortex §4 after greedy payments the relative size error in \(t_v\) is at most \(s^{15}\) and the relative degree and upper codegree errors in (2) at most \(s^{14}\). Here use (2) with the same density \(p\). Allow at most \(s^8 t_v\) deletions at each vertex for the factor step. The small cut argument is unchanged since \(s^8<p/4\). For \(t=t_v,\ i,j>pt/4\), the variance bound is \(t^2+3s^{14}p^2t^3\). Since \(t\ge p\rho\alpha n/4\ge s^{-100}\), Cauchy--Schwarz and deletion together cost at most \FitDisplay{3s^7pt^2+s^8t^2 < pij/2 ,} using \(ij\ge p^2 t^2/16\) and \(p\ge2s^2\). This proves the same factor criterion. The next-level veto costs \(2\rho\alpha u<s^8t_v/4\). The stopped depletion argument uses the same overlap bounds, so its expectation cap \(192\rho^2 n/p^2\) is below \(s^8t_v/100\). The failure bound for a future test is \(\exp(-s^8t_v/4)\), summable over the \(6n^2\) tests at that level with sum below one. Therefore the cover-down, deletion bound \(3\rho n\) on the inner level and untouched next inner set all hold, and the absorber can pay the balanced final remainder.

\subsubsection*{5. Why the projection errors do not accumulate}

Fix a physical index in one of the three roles and any guest \(g\). Write \(a,b'\) for the two mask densities in the \emph{other} roles, among \(d_4,d_5,d_6\). We count selected triangles there satisfying both corresponding masks. Set \(P=pab'\).

At a tracked level containing the vertex, count triangles through it with the two variable vertices in assigned outer or inner classes of sizes \(n',n''\). For each pattern with at most one inner vertex overall, the count obeys \FitDisplay{p^3ab'n'n''\ \pm\ 3s^{81}n'n'' .\quad\text{(2)}} Indeed first require adjacency to the fixed vertex and the first mask, then adjacency to the two previous vertices and the second mask. The two previous physical labels are distinct since adjacent, and no test requires the \textbf{same variable} to meet two masks for the same guest. Use the current additive bounds of §3. The two factors are counts of proportions in \([0,1]\), so telescoping errors add.

Substitute the density products in (2) into the original weights \(w_0,w_1\) of Vortex §2c. For an outer vertex the resulting projected prediction is exactly \FitDisplay{P\left[w-(1-\rho)u+2(1-\rho)u\right]
            =P(n-\rho u).} For an inner vertex only the outer--outer pair of variables is allowed, so the prediction is \(P(1-\rho)w\). These are within \(\rho n\) of \(Pn\) and \(Pw\), respectively. Thus an inner vertex defers precisely \(Pu\) of its \emph{ideal} contribution to the next level. This is essential: bounding every inner incidence as an untested error would be too expensive.

The error from (2) in the weighted count is at most \(18s^{81} n/p^2\) since there are at most three patterns and the initial weights are at most \(2/(p^2n)\). The signed corrections contribute at most \(s^{36}n\) by §3. The rounded matching adds at most \(\nu n\) error. All further triangles at this level through the fixed vertex number at most \((3\rho+\nu)n\): for an outer vertex use conditions 1 and 2 of Vortex §3, and for an inner vertex charge one of its crossing vacancies to each triangle. Hence the actual count at this level differs from \(Pn\) at retirement or \(Pw\) upon continuation by at most \(s^{35}n\).

Sum only over the tracked levels reached. The errors sum to at most \(2s^{35}b\) since \(n_{j+1}\le\alpha n_j\). If the vertex retired during tracking, the ideal masses telescope to \(Pb\). Otherwise the ideal unpaid mass is at most \(s^{35}b\), and every triangle still to be counted lies either entirely inside the first untracked sets (class sizes below \(s^{35}b\)), or uses an absorber edge at this vertex. There are at most \(2s^{35}b+\Delta(A)\) such triangles. For a retired vertex only absorber edges can still contribute. This bound includes the final two-mode decomposition: any final triangle through an exterior vertex uses an absorber edge there, and a triangle through an inner vertex not charged to such an edge uses an edge inside the untracked sets. The degree in that role differs from \(pb\) by at most \(\gamma b\) by the original chest tests and exact orientation. In total the error relative to the role degree times \(ab'\) is below \FitDisplay{5s^{35}b+\Delta(A)+\gamma b\ <\ s^{32}m.\quad\text{(3)}} This is simultaneous for all requested vertices and guests.

\subsubsection*{6. The fourth role with a larger reserve}

Use \hyperref[src:Fourth-role]{Fourth-role} with projection tolerance \(\xi=s^{32}\), not its original scale. We specify the other substitutions and verify their inequalities. The triples now have (3), the essential fibres have the same sizes as there and the guest-side test tolerance is at most \(\gamma\le s^{147}\).

\textbf{Split.} In its §2 take \FitDisplay{q=1/4,\qquad \lambda_{\rm R}=s^4,\qquad
 D=(1-q)^2d_4d_5d_6|U|\ge 14s^3m,\qquad \pi=q^2d_4d_5 .} Here \(\lambda_{\rm R}\) replaces the expansion parameter called \(\lambda\) in that lemma. The conditional mean for a main pair of colour 4 is at most \((1-q)(b_x d_5d_6+\xi m)\le D+\xi m\) by (T2), since \(.06<1-q\). Colour 5 is the same with \(c_y\). This is why a constant reserve is possible in this application. The independence arguments are unchanged. For row codegrees use the following modification to stay at order four. The unsampled reserve degree scale \(q^2d_4d_5d_6|U|\) exceeds \(s^3m\), \(\pi\ge s\), and \(3\xi m\le s^{28}D\). The deviations by \(\xi m\) pass the same union bound. Thus the maximum and essential minimum degree bounds hold with error \(s^{28}\), both reserve minimum degrees exceed \(\lambda_{\rm R}m\), and \(\pi\ge2\lambda_{\rm R}\).

For a fixed \(z\), extend the reserve-link graph temporarily to \textbf{all} columns \(g\in U\), testing just the two reserve pairs of colours 4 and 5, whether or not \(zg\in E_6\). The restriction to \(U_z\) is exactly the repair graph already specified. In the extended graph, row degrees have mean \((1\pm\gamma)\pi|U|\); row codegrees for rows with disjoint \(x,y\) labels have mean \((1\pm\gamma)\pi^2|U|\) using four fixed physical labels, with \textbf{no} condition at \(z\). Add these tests to the same split (at most \(60m^3\) total Hoeffding prefactors). Each estimate then has absolute error at most \(3\xi m\) from its main term. The individual minimum degrees in the actual restricted graph still use three fixed labels on the row side and (3) on the column side. As in Fourth-role, each row has at most three untested partners including itself. For a row set \(A\), if \(d_A(g)\) is the number of extended links into \(A\), we get \FitDisplay{\sum_{g\in U}(d_A(g)-\pi|A|)^2\le10\xi m|A|^2+3m|A|.} Every column set of interest lies in \(U_z\subseteq U\), so Cauchy--Schwarz on any required rectangle of the restricted graph still gives an error at most \FitDisplay{\sqrt{40\xi/\lambda_{\rm R}+48/(\lambda_{\rm R}^2m)}
                 <\lambda_{\rm R},\qquad \pi\ge 2\lambda_{\rm R}.}

\textbf{Rounding.} In its §3 use \FitDisplay{\nu_{\rm R}=s^{16},\quad \tau=s^{20},\quad B=1-\tau,\quad
 k=\lceil18\log(1/s)/\tau\rceil,\quad D_i=DB^{3i},\quad
 e_i=s^{28}+4i s^{52}.} Then \(k\le s^{-21},\ s^{19}\le B^k\le s^{18},\ D_i\ge s^{61}m,\ e_i\le\tau/10\). Use \(s^{52}D_i\) as degree deviation threshold and \(s^{52}m\) as group deviation threshold. With selection probability \(P_i=B\tau/D_i\), the conditional-degree difference from \(d(v)B^3\) is bounded by \(10P_iD_i\le s^{52}D_i\) by the order of \(m\). The two degree errors together are at most \(4s^{52}D_{i+1}\), and every requested deviation is at least \(s^{113}m\). The per-round failure bound becomes \(40m^2\exp(-s^{226}m/2000)<1\). All removals, expectations and exposure bounds are those in that proof; the final unmatched allowance follows from \FitDisplay{s^{18}+s^{-21}(74s^{40}+7s^{52})<s^{16}.} \textbf{Repair.} Use \(J=s^{10}m\) in its §4. We have \FitDisplay{3\nu_{\rm R}m+18\nu_{\rm R}m^2/J+2J<\lambda_{\rm R}m/2,\qquad
                  \lambda_{\rm R}^2m/4>2J+1 .} So the same counter caps and five-edge augmentations give an exact assignment. This completes all three internal edge colours and the terminal incidences without repeating any free site in the same guest. Effective-G §4 translates the result to precisely the required physical paths. No other large-order assumption enters the replacement. \(\square\)
\subsection{Local Path Order 4,480 and the Smaller-rank Spending Test}\label{src:Thicker-path-4480}
\noindent\emph{Archival source: }\nolinkurl{proof/Thicker-path-4480.md}\par\smallskip\noindent\emph{Local path order 4,480 and the smaller-rank spending test}\par\smallskip
The first part changes only the local order in \hyperref[src:Thicker-path-4500]{Thicker-path-4500}, retaining both legitimate paired entrance variants and their actual bulk, parity, proposal, \(\mathrm{DE}\), and rounding hypotheses. The second part only recalibrates a separate physical spending observable for a future ordinary rank. Neither part supplies an ordinary matching, exposure, lower-deficit comparison or a new common cutoff.

\subsubsection*{1. The two path matchings at \(m\ge10^{4480}\)}

Use the actual thicker stock and rates of \hyperref[src:Thicker-path-stock-entry]{Thicker-path-stock-entry}. Keep every physical and guest vacancy, reserve, realized assignment law, rate, stopping rule and signed/repair tolerance. In the two bounded path calls take the normalized real-rank ceilings \FitDisplay{b_l=m^{-.6873-.2304(l-2)}\qquad(l\ge2).} For label deficit one the only tight case has \(j=2\) prescribed interior positions; the \emph{two}-prescribed-site refinement of \hyperref[src:Fast-terminal-stock]{Fast-terminal-stock} charges at most two forced physical edges and both slots, and \(l\le3\). The initial numerator, including the factor-four safety margin, is at most \FitDisplay{4\,[4\tau_E^{-4}\,2^6\,14^2].} With \(\tau_E=d/10=1.6\cdot10^{-91}\) its reciprocal comparison has decimal log \(368.48608\ldots\), below \((1-.6873-.2304)4480=368.704\). Here \(\tau_E\) is the smaller of the two relevant lower scales, so it also pays the D numerator. At deficit \(d_{\rm lab}\ge2\) the spare power is \(.5392d_{\rm lab}-.6873\ge .19555d_{\rm lab}\), against the unchanged \(10^{550d_{\rm lab}}\) estimate. This includes the starting pair ceiling and the private padding as in the real-rank proof; no higher exponent is charged to an inflated count of prescribed positions.

In the unit test use the actual \hyperref[src:Whole-paths]{Whole-paths} conditional variance coefficient \(32C^2B^2(A+1)\), \(C=260,B=14\), instead of \(10^{15}\). The old two calls have reciprocal \(\mu_{\rm path}\) logs less than \(964.980\). Thus \(A+1<2331.08\) by \(A=1+\log(10^{10}(2\cdot260^{15}+1)/\mu_{\rm path})\); with the unchanged divisor \(10^{53}(A+1)\) the reciprocal log of \(\ell/32\) is less than \(1022.853\). The active pair inflation has log at most \(1.0001(A+1)/\log 10<1012.478\) (here \(\log\) is natural). In particular the entered active pair bound is \(\bar b=10^{1012.478}m^{-.6873}\), much smaller than \(\ell\). The total unit drift is bounded by \(4CB^2(A+1)\bar b<\ell/64\). At tolerance \(\ell/32\), the Bernstein denominator, relative to \(m^{.6873}\), has reciprocal logarithmic cost at most \FitDisplay{2(1022.853)+1012.478
       +\log_{10}(32\cdot260^2\cdot14^2\cdot2331.08)
       +\log_{10}4 < 3070.79 .} The alternative jump term with \(2CB\bar b\) is smaller. Thus the unit exponent has log greater than \(.6873(4480)-3070.79=8.314\). The live real-rank induction has its old exponent with the new gap, \(m^{.2304}/10^{1024}\), log at least \(8.192\). Both dominate the original \(m^{1000}\) test and prefix union (including the tails on first entered failure), and the comparisons to \(\log m\) improve thereafter. The positive support tests \(m/10^{3850}\), independent E side-bit errors/flips, (RP), the exact (23) and (W-D) conditions all retain their strict inequalities at 4480.

For A--C keep \(b_{\rm loc}=10^{-790}\) exactly as in Thicker-path-4500. Its proof now has \(d_CN>10^{3331}\) versus mate bias \(4KR<10^{3275}\) at the minimum, and the independent-sign exponent is \(>10^{27}\) from \(d_C^2N/(128R)\). Also \(R+1<\sqrt N\). The \(N^{.7}\) and \(\sqrt N\) deterministic comparisons still pay \(\Gamma b_{\rm loc}N\) or \(a_A N\) separately; the independent A tails remain larger than \(N/10^{3676}\). The unchanged F and G floors are smaller than \(10^{4480}\). All these use precisely the same paired maps and exact physical, guest, parity, and path ownership as before.

\subsubsection*{2. A conditional rare-spending variant at rank \(w\ge3.77\)}

Use the same test and proof as \hyperref[src:Rare-physical-spending]{Rare-physical-spending}, but assume the actual entered law is available at \(N\ge U^{20}\), \(U=10^{224}\), \(B<U^{4.131}\), and the true initial mass is at most \(10^{-713}N\). For its special-secondary example this follows from \(8X^3\zeta N<10^{-713}N\) with \(X=8.5\cdot10^{41}\), \(\zeta=10^4U^{-w}\), \(w\ge3.77\); the underlying host-level link cap and raw secondary column count are still required. This does not import Matching-six's existence below its own order.

Use centered tolerance \(t=10^{-712}N\), leaving its same nonpositive drift, whole-run upper variation and actual proposal law unchanged. With the larger variance \(U^{12.43}N\) the exponent is \(>N/10^{4210}\), so the same polynomial and prefix unions hold. Consequently \(H_j\le H_0+t<2t\) and \(A_J\le t+2tJ\lambda<10^{-700}N\). This is only the true accepted ordinary rare-spending cost. In the raw-loss use of \hyperref[src:Witnessed-repairs]{Witnessed-repairs} and \hyperref[src:Relative-paired-entry]{Relative-paired-entry} it may replace the previous \(10^{-735}N\) input: even at \(k=4\), \(E_k>10^{-683.81}N\), and adding it to the unchanged \(L_h\) and deterministic earlier costs leaves their strict comparison intact.
\subsection{A Conditional 4,500-decade Local Path Floor}\label{src:Thicker-path-4500}
\noindent\emph{Archival source: }\nolinkurl{proof/Thicker-path-4500.md}\par\smallskip\noindent\emph{A conditional 4,500-decade local path floor}\par\smallskip
Use the exact thicker \(J_1\) data of \hyperref[src:Thicker-path-stock-entry]{Thicker-path-stock-entry}, \hyperref[src:Thicker-path-stock-F]{Thicker-path-stock-F}, and \hyperref[src:Paired-fibres]{Paired-fibres}, with either its original absolute entrance or the separately verified \hyperref[src:Relative-paired-entry]{Relative-paired-entry}. This changes only the local size to \(m=N-1\ge10^{4500}\) and the auxiliary finite-deviation scale specified below. In particular the genuine geometry (DE), projections, row and path supplies, raw and marked comparisons and \(\Pi\le U^{4.8}, U=10^{224}\) remain conditional inputs. Neither S, C nor the ordinary exposure threshold changes.

\subsubsection*{A–C: use the actual thicker support}

In \hyperref[src:Paired-path-4900]{Paired-path-4900} §1 and the thicker handoff take \(b_{\rm loc}=10^{-790}\). For A2 at most 16 old free-status factors \(\delta_-/2\) and one smallest guest group \(\sigma_{1,-}/2\) cost \FitDisplay{16\log_{10}(2/\delta_-)+\log_{10}(2/\sigma_{1,-})
       <784.94 .} Occupied factors are at least \(.9\) and the same count of 16 bounds the \textbf{total} number of statuses. A repeated consistent mate only increases a positive forecast. For C the corresponding conservative bound of four physical and eight free-status factors with an order factor \(1/3\) costs fewer than 662 decades. The other positive anchor, mark and parity supports are larger, as before. Use the unmodified formula \FitDisplay{d_C=\Gamma b_{\rm loc}/(10^{12}9^4)
           >10^{-1149}} for the C finite deviation per site. An A independent concentration test can even use \(d_A=a_A d_C\): both entrance alternatives have \(a_A\ge10^{-688}\), so \(d_A>10^{-1837}\) and \(d_A^2N/100>N/10^{3676}\). Deterministic edits and projections, including \(O(N^{.7}+\sqrt N+1)\), are still compared to \(\Gamma b_{\rm loc}N\) or separately to the raw surplus \(a_A N\), never to their product.

Keep the real A5 cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\). At the minimum size it is below \(10^{2152}\) and \(R+1<\lceil\sqrt N\rceil\). The independent-sign C exponent is at least \FitDisplay{\frac{d_C^2N}{128R}>10^{47}.} The within-row mate bias \(4KR<10^{3275}\) is below \(d_CN>10^{3351}\) even with \(K=\lceil100U^5\rceil\). All comparisons to their polynomial unions improve above the floor, using \(R\le4\mathrm e U^{9.6}+100\log N+1\) and the monotonicity of \(N/(R_{\rm upper}(N)\log N)\) for \(\log N\ge2\). Formula \(8DcN+8D\) with the same \(c=10^{-1350}\) beats \(\Gamma b_{\rm loc}N/10^8\). The greedily paid special host and same-index edges and the true oriented parity matching have precisely their old hypotheses; no assumption on an unmatched cap is being inferred from the local order.

\subsubsection*{D–G: no new proof of the completions}

Keep \(\zeta_D=\zeta_E=10^{-1060}\) and every vacancy, rate and repair constant of Thicker-path-stock-entry. The (W-D) comparison now costs fewer than 4251 decades. For \hyperref[src:Paired-path-4900]{Paired-path-4900} §2's deficit-one initial rank test, \(m^{.084}\ge10^{378}\) still exceeds the numerator \(10^{375}\), already including its factor four. The other label deficits use \(m^{.197d_{\rm lab}}\) against \(10^{550d_{\rm lab}}\). The thicker live and unit exponents are respectively greater than \FitDisplay{m^{.230}/10^{1024},\qquad m^{.686}/10^{3076},} each at least \(10^{11}\) at the new floor. These pay the same explicit polynomial and prefix unions. The unchanged worse support bound \(m/10^{3850}\) suffices. For E's side-bit tolerance \(10^{-800}\), the lower exponent \(.4\log_{10}m\ge1800\) still pays its squared tolerance and both exact flip comparisons. The (RP) inequalities \(30m^{-.4}<\gamma_D\tau_E,\ k/(\tau^3m)\le h\) and \(100\lambda_-^{-2}N^{-.4}<10^{-1350}\) hold directly.

In F retain the actual thicker \(J_1\) free and anchor tests, chosen guest/path and separated conditional edge-loss bounds. At the new floor (F1) and the stronger stock sizes have ample slack: its smallest local set is at least \(d^2\Delta N\), the old \(B^{-1}<10^{1209}\) bounds its monitored test supports, and the chord exponent \(\gamma_F BN/(1600L)\) grows linearly with \(N\). The value of \(\mu\) is the new \(10^{-277}\) and the original counts are unchanged. In G all constants and forecasts remain exactly as in Paired-path-4900 §3 with the Paired-fibres substitution; its size cutoff is already \(2s^{-92.6}+2<10^{4158}\). Thus every local step acts on the same part of the original partial packing, consumes the same real resources and leaves the same exact quotas and parity invariants. This is a conditional local improvement only.
\subsection{Paired Terminal Handoff with the Thicker Stock}\label{src:Thicker-path-stock-entry}
\noindent\emph{Archival source: }\nolinkurl{proof/Thicker-path-stock-entry.md}\par\smallskip\noindent\emph{Paired terminal handoff with the thicker \(J_1\) stock}\par\smallskip
This is a \textbf{terminal-only} calibration conditional on the genuine paired exposure, A--B forecasts (including the two reference orientations), rounds, raw spending, attachment/slot reservations, old parity witness, and (DE). It changes neither the S stock nor the core threshold. It uses \hyperref[src:Thicker-path-stock-F]{Thicker-path-stock-F} for F and \hyperref[src:Paired-fibres]{Paired-fibres} for G.

Keep the all-host paired model and path budgets of \hyperref[src:Paired-path-entrance]{Paired-path-entrance}, with \(U=10^{224}\), \(m=N-1\ge10^{4900}\), \(\Pi\le U^{4.8}\). Take the same \(\delta_+,\lambda_+,\sigma_{0,+}\) and actual \(\delta\ge.99\delta_+\). Change only \FitDisplay{\begin{gathered}
 \sigma_{1,+}=2\cdot10^{-135},\quad \sigma_{1,-}=10^{-135},\\
 \gamma_E=10^{-277},\quad\gamma_D=10^{-303},\quad\Gamma=10^{-343},
 \quad h_D=10^{-329},\quad h_E=10^{-297},\\
 a_A=3\cdot10^{-688}.
\end{gathered}} Keep \(c=\xi_{\rm path}=10^{-1350}\), \(p_-=1.12\cdot10^{-84}\), \(d=\lambda_-\sigma_{0,-}=1.6\cdot10^{-90}\), \(s=\sqrt d\), and \(\gamma_F=10^{-40}d\). In F alone the stronger lower bound \(\Delta=.99\delta_+\) can be used in the one-guest and discrepancy estimates. All lower endpoints otherwise remain the old ones (including the safe half lower bound for \(\delta\)).

The row counts have the same integer construction and keep \(\sigma_{1,+}\ll\sigma_{0,-}\). The sense of a larger stock is more \(J_1\) guests and more eleven-edge requests per such guest; \(J_0,J_2\) and their quotas do not otherwise change. The bulk must actually supply the new \(J_1\) marked comparisons. Its tolerated absolute marked error (in units of \(N\)) is \FitDisplay{\Gamma \sigma_{1,-}^2\delta_-^2/100
               \ \ge\ 2.5\cdot10^{-696}.} The raw (A1/B.v) comparison at total order four is still an \textbf{absolute} one: \FitDisplay{4a_A=1.2\cdot10^{-687}<\Gamma p_-^4/10^8
                       =1.5735\ldots\cdot10^{-687}.} This is stronger than the bound on the actual incidence edits required in \hyperref[src:Restricted-AB]{Restricted-AB} and the paired version of the index tests. The other absolute entrance, \(12a_A/\delta_-<\Gamma/10^5\), drift, and marked trim allowances of \hyperref[src:Paired-path-4900]{Paired-path-4900} hold directly, with strictly larger scale margins. This is not a bound on the actual expenditure; the displayed \(a_A\) must be met in the caller's raw and degree controls, before relative tests are used.

The lower support and repeated-index comparisons of Paired-path-4900 §1 are no worse. In particular \(b_{\rm loc}=10^{-835}\) still underestimates every protected positive reference forecast. Use its cap \(R=\lceil4\mathrm e\Pi^2+100\log N\rceil\); neither the mate pairing nor its conditional variance is changed. The smaller absolute signed errors have a larger allowed scale, since \(\Gamma\) is increased. All deterministic \(N^{.7}\) edits remain separately charged to \(\Gamma b_{\rm loc}N\) or to \(a_AN\) for raw supply, not to the product; all probabilities are from the prelisted comparisons. Retain J1's unpaired two-free and anchor-plus-free column tests over \emph{every} distinct pair of physical labels, even if signs later give those labels the same index. These come from their unrestricted A2/A4 tests; no changes are made to those J1 data in D/E. C's \(O(\sqrt N)\) edits are negligible on their own forecasts, which are at least a constant times \(\sigma_{1,-}^2\delta_-N\) or \(\sigma_{1,-}\delta_-^2N\). This supplies (1) of Thicker-path-stock-F without attributing same-index tests to the paired J0 law.

For D/E keep Paired-path-4900 §2's same positive support floor \(\zeta_D=\zeta_E=10^{-1060}\), vacancies, relative-window ratios, independent \(10^{-7}\) reserves and rate divisor \(10^{53}(A+1)\). The \(\lambda_-,\tau_D,\tau_E\) denominators do not change. The two reciprocal \(\mu_{\rm path}\) logs are reduced by \(92\) to \(962.78558\ldots,964.97940\ldots\); the positive tests with a \(\sigma_{1,-}\) factor have larger support. Thus \(Q<10^{938}\), \(A+1<2332\), \(\ell>10^{-1022}\), and \(z^{-J}<10^{1013}\) by \(-\log z\le1.0001\ell\). The actual rate also gives \(\ell/32>10^{-1023}\). In the same real-rank \(m^{-.686-.230(l-2)}\) bounds the initial forcing comparison is unchanged and the stochastic live and unit exponents improve to \(m^{.230}/10^{1024}\) and \(m^{.686}/10^{3076}\), respectively, using the previous (larger) variance and jump constants. All signed, repair and local support exponents improve. The (W-D) inequality has a larger allowance as well. Use the same E side-bit tolerance \(10^{-800}\) and exact flips: after division by the tested supports its error fits the weaker \(\gamma_D\) with more slack. Nonnegative near-block density comparisons still hold with the terms \(22\sigma_1^2\), which remain negligible next to \(d\). No denominator in D/E requires a new lower bound on such a correction term.

Apply Thicker-path-stock-F, not the old (LF) linear or squared stock restrictions. The new side-product ratio and row-aware edge-loss bounds preserve the same F output at \(\gamma_F\). All G bounds of Paired-path-4900 and Paired-fibres use the unchanged \(\delta,\lambda,\sigma_0,d,s,\gamma_F\); the \(J_1\) paths are already paid and its rows absent there. Thus the same conditional local A--G size \(m\ge10^{4900}\) is enough for the thicker stock. No stronger upper- or lower-order claim is made about the ordinary, S or C constructions. \(\square\)
\subsection{Charge the First Signed Exposure to Marked Support}\label{src:Thin-signed-exposure}
\noindent\emph{Archival source: }\nolinkurl{proof/Thin-signed-exposure.md}\par\smallskip\noindent\emph{Charge the first signed exposure to marked support}\par\smallskip
This supplement sharpens both matching-exposure variances of \hyperref[src:Support-weighted-exposure]{Support-weighted-exposure}, then retunes the local heavy-pair schedule of \hyperref[src:Local-heavy-credits]{Local-heavy-credits-r32} at \(x=11\). The argument also covers its stated \(x=10\) row, \textbf{conditionally}: the applicable higher-list proof, message normalization, geometry, paired and ordinary raw laws, signed pressure and backup opportunity hypotheses must be provided separately at each row. The only extra stops below are auxiliary test martingales; the actual matching is unchanged.

\subsubsection*{1. First exposure: a predictable signed variance}

Use the support \(\mathcal S\), active coefficient mass \(H_j\le4N\), and the weight \(b(f)\le B\) of a proposal through the current active support as in Support-weighted-exposure §1. In an entered round, its ordinary marks are independent Bernoulli bits and the extra-removal coins can be coupled on every alternative, with the same total incident bit-probability upper bound \(4\lambda\) at each token. Use \(p_f\) for an entered-round bit probability. In particular \FitDisplay{\sum_{f\text{ meeting }\mathcal S}p_f b(f)\le4\lambda H_j
                                                     \le16\lambda N.\quad\text{(1)}} A support extra-removal coin has its singleton weight in (1).

Expose the bits meeting the active support first, in a fixed order. For this \textbf{test} truncate after the first bit, if any, where the sum of \(b(g)\) over revealed \textbf{marked ordinary proposals} exceeds \(128\lambda N\). On the original entered-round law, even when the full weight mass at the beginning of the round is arbitrary, the probability of this event is at most \FitDisplay{\exp\{- [128-16(\mathrm e-1)]\lambda N/B\}
                                      \ \le\exp(-100\lambda N/B).\quad\text{(2)}} Indeed \(0\le b(g)/B\le1\); use the exponential moment at \(1/B\), (1), and independence through this exposure. No conditioning on this event or its complement is used.

At an entered first-exposure mark \(f\), couple the entire unrevealed bit vector between its two outcomes. Changing this bit can affect test states on its own support tokens and through other accepted proposals whose acceptance changes. Each such proposal \(g\) intersects \(f\), is marked in the common coupling, and must itself meet the active support to matter. For those \(g\) already revealed its indicator \(X_g\) is known; for the unrevealed ones its conditional mean is \(p_g\). Thus the absolute difference of the two conditional test means is at most \FitDisplay{\begin{aligned}
 L_f={}&4b(f)
       +4\sum_{\substack{g\sim f\\ g\text{ revealed}}}X_g b(g)
       +4\sum_{\substack{g\sim f\\g\ne f,\ g\text{ unrevealed}}}
                                                       p_g b(g),
 \end{aligned}\quad\text{(3)}} where \(g\sim f\) means the distinct ordinary proposals share a token. For an extra coin take \(L_f=4b(f)\). The usual deterministic jump bound \(8B^2\) still holds for the whole coupled vector: when \(f\) is off, the isolated marked proposals meeting it are mutually disjoint. In particular the two different bounds imply conditional variance at most \(p_f (8B^2)L_f\).

We bound the sum of this last estimate pathwise over all entered first-exposure bits (possibly through the truncating bit). For any proposal \(g\), the total of \(p_f\) over other proposals meeting \(g\) is at most \(4\lambda B\). Rearrange the revealed sum of (3): the relevant \(g\) are strictly before some entered later bit, so their total actual marked support weight is at most \(128\lambda N\). The truncating bit itself never contributes to that revealed sum. For the unrevealed sum, use the same \(4\lambda B\) bound and (1). Consequently \FitDisplay{\sum_{f\text{ entered}}p_f L_f
   \le64\lambda N+4(4\lambda B)(128+16)\lambda N
   <65\lambda N\quad\text{(4)}} if \(2304\lambda B<1\). There is no restriction on the global number of proposals or on the number of uncovered support blocks. The \textbf{predictable} first-exposure variance is now less than \(520\lambda B^2N\); the full score need not have a smaller worst-case jump.

\subsubsection*{2. Second exposure and full prefixes}

If the first exposure is truncated, make all subsequent increments zero in this test martingale. Otherwise the provisional isolated marked proposals meeting \(\mathcal S\) are disjoint and have total \(b(f)\) at most \(128\lambda N\). Only outside proposals intersecting one of them can change the test. For each such bit use \FitDisplay{L_g=4\sum_{f\text{ provisional},\ f\cap g\ne\varnothing}b(f)
          \le4B^2 .} Their original independent conditional law and the same interchange as Support-weighted-exposure §2 show \(\sum_g p_g L_g\le16\lambda B\,(128\lambda N)\). The second-exposure variance is at most \(8192\lambda^2B^3N\), which is below \(4\lambda B^2N\) under \(2304\lambda B<1\). Thus over both stages it is below \(600\lambda B^2N\). The simpler active-support variance and discount in Support-weighted-exposure §3 can be used unchanged.

Concatenate these differences in every entered matching round, including the first round which may fail the separate unit or higher-list tests. The actual test increment minus its original conditional mean telescopes on every reached prefix with no auxiliary truncation. On other paths the truncated martingale still obeys the predictable bounds. For \(J\) rounds its jumps are bounded by \(8B^2\), its cumulative variance by \(600J\lambda B^2N\), and the probability of any auxiliary failure for a test is at most \(J\exp(-100\lambda N/B)\) by (2). One may union this over the same full prelisted tests, including the bounded offset-subset atom tests. The signed and active-support central estimates here do not condition on a true matching being extended successfully.

\subsubsection*{3. Two schedules and their arithmetic}

Assume \(x=11\) or \(10\), \(U\ge10^{218}\), \(U^{x+19}\le N\le10^{8100}\), \(v=\log N\le N^{.00066}\), \(X\le U^{.188}\), and \(T=U^{-x}N/v\). Choose \(4.70\le k_*\le4.735\) with \(\eta=U^{-k_*}\), \(e=\eta/1000\), and \(K=\lceil100U^{k_*}\rceil\), so \(B=2K+2<U^{k_*+.011}\). Here \(k_*\) is a rank exponent, not the stock parameter \(\kappa\). At either lower endpoint the displayed log bound holds and improves. As usual keep Short-bridges and the actual Global-links assignment and all-order estimates. Use the same local heavy pair type, amounts \(m_i(z)\) and Hloc multiplier \(\min(1,m_i(z)/T+U^{-4.8})\); now put \FitDisplay{b_H=U^{.65-x}/v,\qquad b_L=b_H U^{-9.65} .} The Short-bridges one-primary bound \(2X^3(m_i(z)+2U)/N\) is below a quarter of its local cap because \(8X^3<U^{.65}\) and \(2U/T\ll U^{-4.8}\). The heavy-to-high divisor is unchanged: \(b_L/(b_H U^{-4.8})=U^{-4.85}\). In the local unit jump \(B U^{-4.8}\le U^{-.054}<1\). The light initial bound \(U^8/N+U^{24}/N^2\) is \(<b_L/8\) at either order, using the finite upper bound on \(v\). As in Local-heavy-credits §2, \(KX^3/T\ll1\) gives the same negligible pre-match deleted weight and the \(1020v b_H/S_j< U^{.04}b_H/S_j\) unit jump. The higher-list propagation remains a separate first-entered-round requirement.

Put \(q=x/2\), and take \FitDisplay{\begin{gathered}
 \lambda=U^{-q-4.90},\quad
 \nu=U^{.50-q},\quad
 \beta_j=U^{.40-q}S_j^{-.82},\qquad
 S_{j+1}=S_j[1-\lambda(1+\beta_j)],\quad S_0=1,\\
 J=\lceil(q-.47)\log U/\lambda\rceil .
 \end{gathered}} Then \(U^{q-.47}\le S_J^{-1}<U^{q-.469}\), \(\beta_j\le U^{-.88}\), \(J\lambda<U^{.02}\), and \(s_j^{-B}<2\) for \(s_j=S_{j+1}/S_j\). For the survival bounds use the deterministic first crossing: prior to \(S_j^{-1}\ge U^{q-.469}\), \(\beta_j\le U^{.40-q+.82(q-.469)}\le U^{-.88458}\), and \(-\log s_j\le\lambda(1+2U^{-.88})\). These checks do not require \(\beta_j\le U^{-1}\).

The CC unit-credit drift and variance are \(8U^{.03}b_H/S_k\) and \(U^{.04}b_H/S_k\), using \(B^2b_L\le U^{-.158}b_H\), and we have the localized jump \(U^{.04}b_H/S_k\) just above. At \(t_k=U^{.40-q}S_k^{-.82}/64\), \FitDisplay{\frac{t_k^2}{U^{.04}b_H/S_k}
     =\frac{v}{4096}U^{.11}S_k^{-.64},
 \qquad
 \frac{t_k}{U^{.04}b_H/S_k}
     =\frac{v}{64}U^{q-.29}S_k^{.18}
     >\frac{v}{64}U^{3.894}.} A fourth of the smaller ratio exceeds \(1000v\). The drift is \(<t_k\); unit degree failures are excluded by the same full-prefix union, without conditioning on the separate hierarchy.

Use \(t=U^{.25-q}N\) for the signed differences and the active-support difference. Sections 1--2 give cumulative variance \(<U^{10.06}N\) and jumps \(<U^{10.03}\). Also \(\lambda N/B>N^{.48}\), even at the smaller order. At \(t\), the signed Bernstein exponent is \(>N/U^{20.60}\) for \(x=11\), and \(>N/U^{19.60}\) for \(x=10\); each exceeds \(N^{.31}\). The discounted active-support test still gives \(H_k\le4S_kN+t\le5S_kN\) on every reached prefix. With these estimates the signed drift in Continuous-credits §3 is bounded, after division by \(N\), by \FitDisplay{15U^{.40-q}/.18 + 40B\lambda
                +11b_H/S_J+176J\lambda^2 <\nu/10 .} Here \(\beta_0/\nu=U^{-.10}\), \(B\lambda/\nu<U^{-.654}\), \(b_H/(S_J\nu)<U^{-.319}/v\). The centered error \(t<\nu N/100\) and active-terms conversion \(10U^{.47-q}<\nu/50\) fit. Consequently the usual projected vacancy, signed and missed-mass conclusions hold at \(\nu\) under the separate stated hypotheses. With restricted per-atom proposal coefficient \(U^{4.70}/N\) the chronological proposal constant is \(<U^{4.72}\), using the same proof and \(J\lambda+2U^{-.70}<U^{.02}\). For the paired entrance use its explicit cap \(\lceil4\mathrm e\Pi^2+100\log N\rceil\), not an assertion that it is below \(N^{.3}\) at this order.

The same predictable backup lemma, \textbf{when its ordinary availability and weighted missed-input tests hold}, gives per-host charge \((\nu+2U^{.75-q})N\) by taking \(a_{\rm rep}=q-.75\). Its compensator \(2X(10^4+10^5)\nu<U^{-a_{\rm rep}}/10\) follows from \(.25-.188=.062\), the already explicit \(\nu\), and \(U\ge10^{218}\). It remains necessary to check these true charges against the separate P and S terminal bounds. \(\square\)
\subsection{A Thinner Rank for the Paired Matching}\label{src:Thinner-rank}
\noindent\emph{Archival source: }\nolinkurl{proof/Thinner-rank.md}\par\smallskip\noindent\emph{A thinner rank for the paired matching}\par\smallskip
This ordinary-matching lemma assumes the actual input estimates of \hyperref[src:Sparse-four]{Sparse-four} (SF), retuned to the parameters below, and the signed and localized test setup of \hyperref[src:Thin-signed-exposure]{Thin-signed-exposure} (TS). In particular it needs the true pre-match and weighted missed-input tests, legal opportunities and full earlier-label separation for the parent-first backup rule. The ordinary main law needs its uniform all-order upper bound, including the one-factor saving in \hyperref[src:Two-triangles]{Two-triangles} (TT), as well as the lower-order estimates actually used for initial pressure and signed references. No external comparison or stock is supplied here.

\subsubsection*{1. Two orders}

Take \(x\in\{10,11\}, q=x/2\) and \FitDisplay{\begin{gathered}
 U\ge10^{218},\quad U^{x+19}\le N\le10^{8100},\quad
 v=\log N\le N^{.00066},\quad X\le U^{.188},\quad T=U^{-x}N/v,\\
 4.70\le w\le4.735,\quad K=\lceil100U^w\rceil,\quad
 B=2K+2<U^{4.746}.
 \end{gathered}} Use \hyperref[src:Short-bridges]{Short-bridges}, in particular no common or adjacent attachment positions; keep the genuine earlier anchor incident-order and link-degree stops. No linked-pair multiplicity bound is assumed. For the ordinary process take \FitDisplay{\begin{gathered}
 b_H=U^{.65-x}/v,\quad b_L=U^{-x-9}/v,\qquad
 b^{\rm H}_{(i,y),yz}
  = b_H\min\{1,m_i(z)/T+U^{-4.8}\},\\
 S_0=1,\quad \beta_j=U^{.40-q}S_j^{-.82},\quad
 \lambda=U^{-q-4.90},\quad
 S_{j+1}=S_j(1-\lambda(1+\beta_j)),\quad
 J=\lceil(q-.47)v_U/\lambda\rceil,\qquad v_U=\log U .
 \end{gathered}} Here \(m_i(z)\) is the actual number of attachments at this anchor in guest \(i\). Apply TS, with its deletion of negligible ordinary subweight before matching. These ceilings use \(b_L/b_H=U^{-9.65}\), \(B^2b_L/b_H<U^{-.158}\), \(B U^{-4.8}<1\), and \(b_L/b^{\rm H}_{(i,y),yz}\le U^{-4.85}\). In particular the local jump and the sum of simultaneous-hit corrections use \textbf{different} heavy bounds. We have \(S_J^{-1}<U^{q-.469}\), \(\beta_j\le U^{-.88}\); use the exact \(S_j^{l-1}\) normalization on lists of length \(l\), with no resetting.

\subsubsection*{2. Lists and their initial masses}

For the ordinary family use \(b_L N^{-\alpha}\) above pairs; for the designated endpoint family use \(U^{4.70}N^{-1-\alpha}\). Through length 33 take \(\alpha=.329(l-2)\), retaining precisely SF's exceptions with their original values: ordinary triangles \(.22\), the two-slot internal-edge-and-attachment four-list \(.59\), restricted two-label five-list \(.88\) and three-label eight-list \(1.93\). At \(l\ge34\) use the exact induced masses and flags \(m(L)\) of \hyperref[src:Induced-lists]{Induced-lists}, with \FitDisplay{\alpha=.329\cdot31+.487+.329(l-34)+.158(m(L)-16).} The tests for actual pairs, endpoint proposals and signed observables are not restricted by this induced rule.

TS gives the initial localized bound; the light pair uses \(U^8/N+U^{24}/N^2<b_L/8\), and the designated pair is unchanged. For larger ordinary lists use TT's \(t\) new labels, \(N^i\) atom-count scale and \(d=t-i\). As \(16KX^3<U^{5.325}\) and \(K\ge U^{4.70}\), the generic ordinary and restricted ratios are at most \FitDisplay{U^{21.10+5.325t}v N^{-d+\alpha},\qquad
 U^{5.325t-8.35}N^{-(t-1-\alpha)} .} Indeed the fixed factors are bounded as in TT by splitting the statuses in at most \(16^{t+1}\) ways, and the designation fixes one position in the restricted count. One may round \(5.325\) up to \(5.35\) at low orders. The following checks give all ratios below a quarter before the negligible deletion.

\begin{itemize}
\tightlist
\item
  At \(d=1,l=3\) use TT's forced-position or fixed-guest edge counts. The special and other ratios are at most \(2^8 U^{22.2}v N^{-.78}\) and \(2^8 U^{22.2}(T/N)v N^{-.671}\); in the latter the one attachment fixes a position and \(\sum_{\rm incident}|A|\le T\). At \(l=4\), both prescribed positions omit the secondary tag if the specified attachment is primary. For a secondary attachment the two incoming links instead give \(2KU<T\). As \(b_L=U^{-x-9}/v\), the ratio is at most \(2^{10}U^{10.2}N^{-.41}\).
\item
  At \(d=2,i\le1\) compare through \(l=4\), at \(l=5\) and at \(l=6\), respectively, \FitDisplay{29(1.342-.00066)>37.15,\qquad
     29(1.013-.00066)>37.15-9.4,\qquad
     29(.684)>37.15-9.4-10+\log_U24 .} At five and \(i=1\), the \(4NK\) rather than \(NK^3\) count of TT uses either one forced position or a pair of incident internal edges. At \(i=0\) one attached position is fixed, saving \(K\) on \(t=2\), and \(21.10+2(5.35)-4.70<37.15-9.4\). At six the \(6KT\) count uses the incident order in the named guest. There is no two-label sextuple.
\item
  For \(3\le d\le5,\ i\le1,\ l=2d+2\), TT saves \(K^2\) and additionally \(N/T\) at \(i=1\) by the forced attachments. Compare \(29(1.026-.00066)>37.15-9.4\) at \(d=3\); the slack increases. At \(d=3,l=7\) the slot at \(i=1\) saves \(K\) by summing atom orders in that guest, so \(29(1.355-.00066)>42.50-4.70\); at \(i=0\) compare to \(37.15\). At \(d=3,l\le6\) use \(29(1.684-.00066)>42.50\). For \(d=4,5,l\le2d+1\) and \(d\ge6,l\le2d+2\), respectively, use \FitDisplay{29(.342d+.329-.00066)>21.10+5.35(d+1),\qquad
     29(.342d-.00066)>21.10+5.35(d+1).} At \(i=2,d\ge2\), \(l\le d+1\) gives \(d-\alpha\ge.671d+.329\).
\item
  Restricted low orders use \(29(.12)>2.35\) at \(t=2\) and \(29(.355)>7.70\) at \(t=3,l\le7\). At \(t=3,4\) and \(l=2t+2\) both distinct attachment positions are forced besides the designation, so compare \(29(.07)>7.70-9.4\) and \(29(.368)>13.05-9.4\). At \(t=4,l\le9\) the denominator power is at least \(.697\); from \(t=5\) use \(29(.342t-1)>5.35t-8.35\).
\item
  At high orders \(m(L)\le d+6\), so \(\alpha\le .816d-1.422\). With the \textbf{unrounded} per-position exponent, \FitDisplay{29(.184d+1.422-.00066)>21.10+5.325(d+2)} since \(29(.184)=5.336\). For restricted lists \(m(L)\le t+4\) gives \(t-1-\alpha\ge.184t+.738\); the same slope works.
\end{itemize}

\subsubsection*{3. Entered-round propagation}

Apply the two-component calculation of SF §3, with the same actual visibility and forced-completion proofs. Through a localized heavy pair even \(B\) possible atom choices in a mark are paid by \(BU^{-4.85}<1\); the triangle coefficient sum on those choices is at most one because each assignment has one atom. For the four-list the gap \(.59-.22>.329\) pays the regular estimate from a special triangle. Otherwise \(.59-.329=.261\), with at most four possible extending tokens. Its outgoing regular gap is \(3(.329)-.59>.329\). In the restricted family the rare gaps are \(.88-.658=.222\) and \(1.93-5(.329)=.285\). Thus the common exceptional gap \(.21\) and the bound of 16 options still suffice. At length 33 and higher, induced enlargement by \(k\) tokens gains \(.487+.329(k-1)\); \(20BS_J^{-1}N^{-.329}<1/2\) pays its whole geometric sum.

The cumulative drift through the first failed round is bounded by \(8J\lambda(2b_H+B^2b_L)/S_J<1/8\). In the two displays of TT §3 for jumps and variance take the ordinary slope \(a=.329\) through length 32 and \(a=.487\) thereafter, and \(.21\) on the sparse part where present. The Bernstein exponent at \(1/4\) exceeds \FitDisplay{\min\{N^a U^{-q-4.325},\ U^{4.8}v,\
                              N^{.21} U^{-q+.39}\},} omitting the last term off sparse steps. Indeed \(B S_J^{-1}<U^{q+4.277}\), \(B^2 b_L S_J^{-1}<U^{.023-q}/v\), and the ordinary and sparse cushions \(.048,.079\) pay even \(10^7\). The low, high and sparse powers above \(v\) exceed \(.025,4.765,1.08\), respectively: for the first two the worst row is \(x=11\), giving \(30(.329-.00066)-9.825=.0252\) and \(30(.487-.00066)-9.825=4.7652\). They pay \(1000v\) and \((10B+40)v\) as applicable. No bound uses a law conditioned on matching success.

This supplies the separate higher-list hypothesis of TS. Keep the actual pre-match and backup tests of \hyperref[src:Predictable-repair]{Predictable-repair}; the size checks include \(T/Y_*>N^{.59}\) for \(Y_*\le U\), \(K/T<U^{-14}\), \(96U^2K/T<1\), and \(4KU^2<10^4N\). Hence TS gives the signed, vacancy, missed-mass and chronological proposal conclusions at \FitDisplay{\nu=U^{.50-q},\qquad
  \text{actual backup incidence}\le(\nu+2U^{.75-q})N,\qquad
  \Pi<U^{4.72}.} The last bound uses the true paired cap, not \(4\mathrm e\Pi^2<N^{.3}\). Any use must still verify the true input laws, final pressure, and terminal budgets at these rates. \(\square\)
\subsection{Three Pin Accuracies Instead of One}\label{src:Three-accuracies}
\noindent\emph{Archival source: }\nolinkurl{proof/Three-accuracies.md}\par\smallskip\noindent\emph{Three pin accuracies instead of one}\par\smallskip
This refines \hyperref[src:Pin-projections]{Pin-projections} (PP) at the same masks, roles, raw physical subcolors, test lists, injection rule and stopping assumptions. Assume \FitDisplay{U\ge10^{235},\quad 100\log U<h\le X\le U^{.188},
 \quad 13\le x\le15,\quad r=x+27,\quad
 N\ge U^r,\quad v=\log N,\quad T=U^{-x}N/v .} Use the PP definitions of \(K,\eta,e\) and the actual pair cap \(\lfloor T/(U^zK^2)\rfloor\), now \(1\le z\le1.8\). Require \(p_-\delta_->U^{-1},\ 1/c\le U^{21},\ 1/a_A\le U^6,\ Y\le U\) in P. Retain PP's main, grouped, backup and nonpin conclusions, with the following explicit changes to tolerances and finite estimates. This is a public and geometric lemma, not an ordinary matching, path supply or pressure-transfer theorem.

\subsubsection*{1. Separate accuracies and restoration}

Use the same deterministic denominators as in \hyperref[src:Ideal-pin]{Ideal-pin} (IP), and the following bounds, including the substitution of actual denominators where applicable: \FitDisplay{\rho_0=U^{-7.55}\ \text{for the unmodified counts},\qquad
 \rho_D=U^{-6.61}\ \text{with a direct tag},\qquad
 \rho_E=U^{-6.48}\ \text{for the other pin sums}.} Only the first bound is required for surplus, and \(2\rho_0<U^{-7}\). For each mixed sum the change due to the denominator alone is at most \(10^3 X^2\rho_0<U^{-7.15}\) by the absolute majorants of IP §3. Indeed the unmodified term, or the term with just the one direct or normal tag, has absolute sum at most two, and the incoming test at most \(100X\) as there. These inequalities use only additive precision smaller than one for those public sums. No change is made to the actual injection martingales.

Replace the PP scalar term by \FitDisplay{2X^4\rho_D+2X^3\rho_E
             \quad\text{before the common }4\cdot10^{12}.} Even including this constant the two terms together cost \(<U^{-5.79}\). Here is the count of fixed factors.

\begin{itemize}
\tightlist
\item
  For a direct predecessor, PP §1 leaves no second predecessor when the first is a free pin. In (3) of \hyperref[src:Separate-shadow]{Separate-shadow} count the unrestricted density at most two, the shadow, the optional normal slot at the second label, the first-child coefficient if present and the common normal physical factor if present. This is \(2X^4\). There is only \textbf{one} optional slot in that signed test; the second copy in RF item 2 was a deliberate overestimate. The direct tag itself is inside the public sum.
\item
  For ordinary internal edges and one-site/column sums, the conditional density or joint density and any normal primary edge are inside the sum. The only fixed tags left are the two tested slots and the common physical factor, or fewer for a single site. An extra slot in the primary-edge comparison occurs with just one prescribed position, not with two additional slots on an internal edge. The first-child modifier for a primary at the fixed target is inside the incoming (B) comparison, together with any extra slot. Its common physical factor remains outside. Thus \(2X^3\) suffices. In these assertions late attachments are dealt with by LS \textbf{before} averaging the earlier endpoint, and actual anchored edges charged by link counts are not estimated via a later reciprocal times a public error. Prescribed raw tests, absolute majorants and terminal pin-site terms require no further large factor. All factors in the argument are on the same normalized scales as PP §1 and IP §3.
\end{itemize}

\subsubsection*{2. Size and public exposure}

Use PP's \(V_b,V,R_h,B_0,D,q_0,A,\epsilon_0\) unchanged as functions of \(x,U,N\). We have \(v\le N^{.00047}\) already at \(10^{9400}\). Keep the same pilot with read bound \(U^{.64}N^{.00055}\). For its common comparison \(1000U^{20}N^{-8}<U^{-290}\) suffices; the overload event is charged once. Take \FitDisplay{\epsilon_1=U^{-7.145}D^{-1}N^{-.0002},
       \qquad W=U^{7.80}D N^{.001}.} The additions fit by \(3U^{.64}N^{.00055}/\epsilon_j\) as in PP. Its original hub, old multiplicity and sorted bounds hold; in particular \(D(q_0+2)<N,\ e^2T>4K^2,\ q_0+2U^{.2}q_0^2<U^{-11.5}N/10\) and \(5V+q_0V_b<U^{-11.68}N\), since \(x+.25+.00142r+\log_U3-27<-11.688\). The ratios are \FitDisplay{W/N\le U^{7.80+5.018+.00147r-27}<U^{-14.12},\quad
 AD/N\le U^{14.23+5.018+.00127r-27}<U^{-7.698},\quad
 V^2/N\le U^{x-16.5+.0019r}\le U^{-1.42}.}

Allow \(U^{-8.1}N^{-.0002}\) per exposure on the pins. The read-Hoeffding and read-Bernstein exponents are above \FitDisplay{N^{.999}/(U^{21.1}V)>N^{.01},\qquad
 N^{.998}/(U^{21.2}D)>N^{.006}} by \(2(8.1+2)=20.2,\ 16.2+4+.64=20.84\). Nonpin powers and read thresholds are unchanged. The accumulated deviations are below \(U^{-8.05}\). The unmodified and raw direct-tag predictors have zero conditional overlap drift. The mixed pin drift is at most \(800(L+1)U^{.573}D\epsilon_1<U^{-6.529}\); terminal pin sites use the smaller relation and range \(U^2\), as in PP.

The weighted erasure argument retains \(d_*=U^{-20}N^{-.001}\), final thresholds \(U^{-18}\), by \(20qU^{.2} B_0/N<d_*/10,\ d_*N/D>N^{.04}\). All other erasure tails are still above \(N^{.0009}\) or \(10^5\log N\) as appropriate. In \hyperref[src:Weighted-erasure]{Weighted-erasure} §§3--4 the cost against \(f_j,g_y,g'_y\) of each added prohibition is its weight times the \emph{actual modifier}. For an unmodified count there is none. The free-pin predecessor uses only a direct tag, of range \(U\). The other nonterminal pin sums use \(X^3\) or at most \(100X^2\), as in RG §1: either a normal tag and two-position transition density, or an incoming coefficient and optional slot. The terminal sites have the bounded group count of TP §3, with actual erased indicators charged directly. Thus the additional weighted costs are at most \FitDisplay{10^5 (U^{-18}+AD/N)\cdot
            \begin{cases}1&\text{unmodified},\\
                           U&\text{direct},\\
                           U^{.573}&\text{other}.
             \end{cases}} They are respectively \(<U^{-7.67},U^{-6.67},U^{-7.10}\). The initial cost \(10^7U^{12.2}V/N<U^{-9.47}\) also suffices. Including the accumulated deviations, bias, drift and final denominator change gives the three stated accuracies. Preliminary normal suppressions are still treated by the signed/integrated argument, not by a pointwise positive-weight assertion about suppressed terms.

\subsubsection*{3. Other checks}

The regular and exceptional message omissions \(100R[W+(K+20)V]/N\) are below \(U^{-13.54},U^{-12.16}\) respectively; the uniform backup cost \(100U^4(K+20)V/N<U^{-12.5}\) suffices. Other nonpins pay \(10^5(U^{3.61}V+U^2W)/N<U^{-12.09}\), preserving the \(U^{-11.5}\) grouped precision including the unchanged drift and accumulated deviations. Pure direct means still have omission cost \(100UV/N\). In the final-only independent old-proposal smoothing take tolerance \(U^{-16}\) rather than \(U^{-17}\). The per-guest absolute range \(20X^2U^2/N\) with at most \(2N\) independent guests gives Hoeffding exponent \(>N/U^{37}\). This error is added on that scale, and even \(10^4X^3 U^2\) times it fits with the branch-first change cost, so the final \(U^{-9}\) comparison remains. The grouped exponent exceeds \(N^{.42}\); LS retains \(N^{.4}\).

Now \(K/T,B_0/N<U^{-21},\ 8U^zK^2/T<U^{-16.95+z}\le U^{-15.15}\). SH's fixed-ball compensator is below \(U^{-12.9}\) and the separate per-step geometric bound remains \(U^{-15}\). Use \(3T|F|<U^{-12}N,\ 3(T/N)V(V+R_h)/N<U^{-16}\) in OP. Then \(C_*\le10^3UV/a_A+10W<U^{-14.1}N\), giving \(10^7U^6C_*/N<U^{-8.06}\) for the geometric charge and \(10^4(2UX^6)W/N<U^{-11.5}/100\) in (T2). Use \(4U^{-8}\) in (R) and \(10XU^{-14.1}\) for a separate extra normal marked loss when required. In (DE), \(1604V^2<p_-\delta_-N/1000,\ 400Vv<cN,\ .50905r>x+5.25+1+5/235\), with the remaining comparisons as in PP by the new bounds relative to \(N\). These estimates are compatible with the separate measured raw charges, which do not count extra-relation suppressions as paid edges. This proves only the conditional accuracy and geometry assertions. \(\square\)
\subsection{Three Separate Public Scales at Height 26}\label{src:Three-scales}
\noindent\emph{Archival source: }\nolinkurl{proof/Three-scales.md}\par\smallskip\noindent\emph{Three separate public scales at height 26}\par\smallskip
Assume the paired laws and conditional requirements of \hyperref[src:Direct-support]{Direct-support} (DSup) and \hyperref[src:Optional-slot]{Optional-slot}, with their actual auxiliary probabilities in both branches, except for these replacements: \FitDisplay{U=10^{224},\qquad x=8,\qquad N\ge U^{26},\qquad
 v=\log N\le N^{.00075},\qquad X=8.5\cdot10^{41}<U^{.188},\quad Y=10^{120},} \FitDisplay{T=U^{-8}N/v,\quad 4.70\le\alpha\le4.735,\quad
  \eta=U^{-\alpha},\quad e=\eta/1000,\quad
 K=\lceil 100/\eta\rceil,\qquad\bar K=\lceil100U^5\rceil .} The log bound holds at \(10^{5824}\) and improves. Require surplus \(U^{-5}\) in the pin expectation, \(a_A^{-1}<U^4\) in P, and use the true \(K,\eta\) except for the numerical message estimate. Retain the two separation conventions of \hyperref[src:Local-messages]{Local-messages} (LM), unaltered role pretests, and all actual first-crossing and link conditions. This gives only public, geometry, message and trigger inputs to separately calibrated scalar, ordinary matching, repair and terminal comparisons.

\subsubsection*{1. The relations}

Use \(q_0=3N/T,\ B_0=7N/(eT),\ D=\lceil100Kv U^8\rceil\) and \FitDisplay{B_0,D\le U^{12.754}v,\qquad
 (V_b,V,R_h)=(U^{8.25},U^{13},U^{12.72})N^{.0016}.} Thus the two old caps absorb \(U^{.2}q_0,U^{.2}B_0\) respectively with their original slack and \(v^2\) absorbed in the indicated power of \(N\). In particular \(K/T,B_0/N<U^{-13.20},\ e^2T>8K,\ D(q_0+2)<N,\ B_0<N/(10K)\), and \FitDisplay{q_0+2U^{.2}q_0^2<U^{-9}N,\qquad 5V+q_0V_b<U^{-9.60}N,
 \qquad V/N\le U^{-12.9584}.} All these inequalities use the actual original-hub rules; no auxiliary hubs or pair-saturation charge are introduced.

Keep the same quadratic pilot, indexed predictors and paired reads. Here \(1000U^{20}N^{-8}<U^{-187}\), \(L+3\le U^{.03}N^{.0001}\), \(603(\ell+1)\le U^{.240}N^{.000075}\), and \(100(L+1)q(\ell+1)\le U^{.64}N^{.00087}\), using \(1.15(.00075)<.00087\). Use the initial host-pair threshold \(U^{-12.52}\), and in \hyperref[src:Indexed-drift]{Indexed-drift} (ID) take \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-7.50},U^{-12.40},U^{-5.50}/D)N^{-.0002},
 \qquad (A_p,A,W)=(U^{7.742},U^{12.643},U^{5.744}D)N^{.00030}.} Each addition fits three times the indexed row sum divided by the corresponding threshold. Then \(4U^{12.52}+A+2<R_h<V/10\), and \FitDisplay{A_pD/N<U^{-5.476},\qquad W/N<U^{-7.474},\qquad
 C_*/N=(10^3 XV/a_A+10W)/N<U^{-7.42}} (omit \(1/a_A\) in S). For the first two bounds use \(7.742+12.754+.00105(26)-26=-5.4767\) and likewise \(-7.4747\). Keep (B) with the one optional backup slot on genuinely separated names, not on the \(Q_1\)-close exceptions.

\subsubsection*{2. Nonpin lists and messages}

Use DSup §2's actual support and its same raw-first order. Per exposure take \(N^{-.0002}\) times \FitDisplay{U^{-11.72},\ U^{-10.50},\ U^{-11.20},\ U^{-4.30},\ U^{-10.60}} on regular main, exceptional main, pure direct, uniform backup and remaining nonpins, respectively. The main ranges are \(U^{.564},U^{1.94}\), the direct range is \(2Y\), and backup costs at most \(U^4\). Remaining ranges are bounded by \(U^{1.30}\) except for two or three directs, where the raw estimate uses \(U^{1.80}\) with no conditional read loss and the later squared sum is at most \(U^{2.23}/N\). Even the full \(U^{1.80}\) range would suffice at the new grouped tolerance. In particular \FitDisplay{2(11.72+.564)+.64<25.21,\qquad
 2(10.50+1.94)+.64=25.52,\qquad 2(10.60+1.80)+.64=25.44 .} The exponents exceed \(N^{.998}/U^{25.65}>N^{.01}\), allowing the same paired raw doubling.

Set \(\omega_g=U^{-10.5}\). As in DSup the range \(R\) with more than one nonraw factor in a remaining list is at most \(U^{1.30}\). The bias \(10^5 R U^{-12.52}\), drift \(800(L+1)R\epsilon_0\), two-sided omissions \(10^5(100X^5+2X^3Y^2)V/N\) and summed deviations fit this tolerance. Use the original positive-only argument on the third direct tag. For pure direct means keep \(U^{-11.10}\); for uniform backup use \(.01\) with all earlier-label restrictions and the one-extra-tag mean (\(100U^4(K+20)V/N<U^{-4.17}\)). The pure direct estimate has at most \(100UV/N\) sparse cost, with its one nonraw or raw factor as before.

For the two main ranges, \(100R(K+20V)/N<U^{-12.37},U^{-11.00}\) respectively; the same bias and drift give step errors \(U^{-11.65}\), \(U^{-10.30}\). At the single true pin entrance use the earlier \(U^{.94}\) range and add the special drift and role omission \FitDisplay{800(L+1)U^{.94}\epsilon_p+100U^{.94}W/N<U^{-6.50}.} The raw unmodified terminal tests in S, including the witness on the weaker pair, still have drift \(<U^{-7.45}\). Keep the ordinary message tolerance \FitDisplay{\tau_{\rm main}=U^{-11.5},\qquad
        KU^{-11.65}+3U^{-10.30}+U^{-6.50}<\bar K \tau_{\rm main}.} Use \(8\bar K X^6\) only in this once-restored term. These are the same single and adjacent prescriptions and all-order upper bounds as in LM, not arbitrary two-prescription comparisons.

\subsubsection*{3. Pin bounds}

Use deviations \(U^{-5.55},U^{-5.12}\), each times \(N^{-.0002}\), in ID's two classes. Retain its raw ranges \(U^{.1},U^{1.1}\) and conditional variance bounds \(U^{.72}D/N,U^{1.43}D/N\). Including raw mates, the raw exponent exceeds \(N^{.999}/(U^{12.55}V)>N^{.008}\); the later exponent exceeds \(N^{.998}/(U^{12.60}D)>N^{.01}\), since \(2(5.12+1.1)=12.44,\ 11.1+.72+.64=12.46,\ 10.24+1.43+.64=12.31\). Total deviations are below \(U^{-5.51},U^{-5.08}\).

Use \(d_*=U^{-12}N^{-.001}\) and \(U^{-10}\) in Weighted-erasure. We have \(20q U^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.02}\) and the same second chord exponent above \(N^{.0009}\). Initial ideal omissions \(10^7U^{4.2}V/N<U^{-8.7}\) and actual old costs \(10^5U\cdot U^{-10}\) fit. The new entrance cost satisfies \(10^5A_pD/N<U^{-5.454}\), before the ordinary mixed multiplier \(U^{.574}\); the direct product uses ID's aggregated \(400A_pD/N\) lower charge and positivity for the upper. The mixed drift \(800(L+1)U^{.5732}D\epsilon_1<U^{-4.883}\). Thus take \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-5.42},U^{-5.02},U^{-4.80}).} Indeed the normalization charge \(10^3X^2\rho_0<U^{-5.030}\) fits the direct and mixed rates. As before, for a deleted direct factor restore only for the exposed comparison and pay the realized injection-ball charge separately. In particular \FitDisplay{2\rho_0<U^{-5},\qquad
 2X\rho_D+\rho_0<10^{-20}\eta,\qquad
 2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-4.08}.}

\subsubsection*{4. Final comparisons}

The unweighted sparse fraction is \(<10U^{-12.90}\), and the fixed-ball bound \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-11.5}\). Use \(U^{-9}N\) for the centered (T2) charge at the final scale, with exponent \(>N^{.003}\), since \(18+2+6(.188)+4.735+6/224<.997\cdot26\); this and \(10^4(2X^3)W/N\) fit \(U^{-6.6}\). The grouped and late-secondary exponents are \(>N^{.09}\) by \(21+5/224,\ 14+2+12(.188)+5+6/224<.91\cdot26\).

Independent old smoothing uses \(U^{-10.62}\), range \(100X^3Y^2/N\) and exponent \(>N/U^{24.62}>N^{.04}\). Keep the same preliminary \(U^{-7.65}\) and final (DS) charge since \FitDisplay{10^4X^3Y^2
   (U^{-7.66}+10^6Vv/N+V/N+U^{-10.62}+2U^{-11.10})<U^{-5.97}.} The reverse loss \(3(T/N)V(V+R_h)/N<U^{-7.90}\) and the forbidden-domain term \(3T|F|/N<U^{-7.39}\) use their own budgets. This concludes the geometry calculation. \(\square\)
\subsection{Separate Geometric Exclusions from Normal-color Exclusions}\label{src:Tiered-projection}
\noindent\emph{Archival source: }\nolinkurl{proof/Tiered-projection.md}\par\smallskip\noindent\emph{Separate geometric exclusions from normal-color exclusions}\par\smallskip
This substitutes only for the \textbf{exposure and geometry} of \hyperref[src:Mass-exits]{Mass-exits} (ME) §3. Use ME §§1--2 and the scalar estimates in \hyperref[src:Smaller-floor]{Smaller-floor} at \(x=73\), the branch hypotheses of \hyperref[src:Balanced-stock]{Balanced-stock} or other separately verified stock and precision comparisons, and the same matching, path and terminal obligations, checked separately. The smaller exposure requirement is \FitDisplay{U\ge10^{650},\qquad N\ge U^{210},\qquad
  \omega=U^{-26},\quad \eta=b=U^{-5},\quad K=\lceil100U^{10}\rceil,
  \quad \xi=U^{-73},\quad T=\xi N/\log N .} Both roots \(X,h\) of the scale comparisons may be at most \(U^{1/6}\), \(h=200/\kappa\), \(h\ge100\log U\). Use \(p_-\delta_->U^{-1}\) in P. In particular the new \(N\) still permits \(\log N\le N^{.0001}\).

Use \hyperref[src:Weighted-projection]{Weighted-projection} (WP), \hyperref[src:Short-projection]{Short-projection} (PS), \hyperref[src:Realized-layers]{Realized-layers} (RL) and \hyperref[src:Public-tests]{Public-tests} (PT). Use their conventions for \emph{addresses}, normalization, grouping and the fixed lists; \hyperref[src:Tree-messages]{Tree-messages}, \hyperref[src:Separate-shadow]{Separate-shadow} and \hyperref[src:Delayed-skeleton]{Delayed-skeleton} are TM, SS and DS. We use two nested symmetric relations on distinct guest and host names. \textbf{Only the smaller one} means close. Being in the larger relation merely bars the normal physical color and the normal and shadow slot colors. In particular it does not forfeit a potential pin, a direct edge, a terminal mask, a backup or a protected bit. This distinction avoids multiplying the largest exceptional degree by the largest inverse pin probability.

\subsubsection*{1. Three caps}

Put \FitDisplay{B_0=7N/(eT)\le U^{78.01}N^{.0001},\quad e=\eta/1000,\qquad
  V=U^{78.75}N^{.0003},\qquad W=U^{37}D N^{.001}.} Here \(D=\lceil4K e^{-2}\log N/\xi\rceil\le U^{93.1}N^{.0001}\) is still the inverse-pin parameter of ME, not the actual skeleton multiplicity. We have \(60KD+2<2N/D\), \(e^2T>4K^2\); hence ME §§1--2 apply, also with the optional enlargement to \(7N/(eT)\) in \hyperref[src:Side-exits]{Side-exits}. Some useful bounds are \FitDisplay{10^5 U^{26}V^2/N<U^{-26.3},\quad
  10^5 U^{8.01}DV/N<U^{-29},\quad
  10^5 U^{26}W/N<U^{-53}.\quad\text{(T1)}} They follow by substitution at \(N=U^{210}\), with decreasing left sides thereafter.

When inserting hubs by decreasing size and minimum eligible load, cap the cumulative sum of \textbf{one plus skeleton degree} at a host: forbid further insertions there once it reaches \(U^{.20}B_0\). The total is at most \(6B_0N\) and each increment is at most \(2B_0\). Other exclusions cost at most \(B_0+2B_0^2 U^{.20}<\omega N\), by charging the used pairs at each already placed neighboring hub. Therefore the chosen load is at most \(\tau/(1-6U^{-.20}-\omega)<\tau+\kappa/4\). Fresh hosts are always eligible. Only the case \(t_*>1\) needs a sharper prefix bound: there the last insertion at a maximizing host has normalized size \(w\ge\kappa/2\), since \(1-\tau\ge\kappa\). Every host in the prefix has at most \(4/\kappa\) occurrences, so this extra cap is \textbf{inactive throughout that prefix}. Thus the former \(\tau+2\omega\) bound there and \hyperref[src:Clipped-pilot]{Clipped-pilot} (CP) §4's count of at most \(100/\kappa^3\) low outliers stand. The minimum-load proof in the case \(t_*\le1\) needs no sharper comparison: the low-outlier restriction is unused there. These estimates give both the original load ceiling and the sharper multiplicity. The exceptional guests number at most \((100/\kappa^3)2U^{.20}B_0<V/100\); hence the union \(Z\) of their hub names has size at most \(V^2\). In all ideal omissions and restricted-law errors of WP §4 one may use \(V^2\) instead of \(D^2\).

\subsubsection*{2. Pilot and projections}

Start with adjacency in the original hub incidence graph and \((P^2)_{ab}\ge U^{-76}\) in WP §2. Include equality when forbidding labels. Use these initial exclusions before the experiment. The raw proof in WP uses at most six nonraw factors and group coefficient sum \(U^{20}/N\). Thus its oscillation computation costs at most \(10^5 U^{26-76}\) on a whole nonpin list. Its normalized-pin products and extra raw bits still factor exactly by the same disjointness rules.

Take \(q=2^L\) the least power of two at least \(h^3\log N\), and keep the RL deletion and short-run rule with this \(L\), \(\rho=1/h\). In particular \(L+3\le U^{.02}N^{.0001}\); the run cutoff can be taken to be \(\ell=\lceil16Lh\log(16Lh)\rceil\), so \(100(L+1)q(\ell+1)\le U^{.8} N^{.00006}\). Indeed for \(v=\log N,\ H_0=\log h+\log v\), use \(v\le N^{.00005}\), \(L+3\le 8H_0\), \(\ell+1\le 1000h H_0^2\) and \(H_0\le 2(\log U)v^{.05}\). Thus \(100(L+1)q(\ell+1)\le 2\cdot10^6h^4 v H_0^3\), giving the stated bound for every larger \(N\) also. Generate independent pilot copies on each incident entry with probability \(w_e/(1-\rho)\) per copy, where \(w_e\) is the protected conditional intensity of RL. Abort on \textbf{any} overloaded address. Indeed the mean load is at most \((1-10\rho)q\) and the union failure is at most \(3N^2\exp(-20\rho^2 q)<N^{-400}\), even conditional on all raw variables. On the complementary event color this entire multigraph, with no deletion, and use RL's exact layer thinnings and final retention \FitDisplay{d_e=(1-\rho)/(1-\rho/(4L))^L .} This is at most one. The prediction (L1) starts at \(Z_e(0)=(1-\rho)C_e/q\) for copy count \(C_e\). At the pilot exposure for concentration only, use its one-ended version, zeroing \textbf{at the queried address only} if overloaded. These predictors agree simultaneously on success; they are bounded with the usual ranges. Compared to unclipped predictors their means change by at most \(N^{-300}\) per group on the normalized sum scale, since the overload probability is as above, the expected incident amount at a slot is at most one, and even a crude unclipped sum over \(2D\) entries times \(UD\) is below \(N^2\). The clipped and unclipped sums are compared without conditioning on success. Within a product the trial sets for the one-ended predictors are disjoint by nonadjacency of the fixed names as in WP. At this stage one trial is read only from its two endpoints, by at most four variable groups.

For projections take the realized address overlap graph of RL §3. Enlarge the initial close relation to \(Q_0\) by the old witness rule (addresses sharing a variable name), with threshold \(\varepsilon_0N\); use the same rule to define \(Q_1\supseteq Q_0\) with threshold \(\varepsilon_1N\), where \FitDisplay{\varepsilon_0=U^{-65}N^{-.0002},\qquad
    \varepsilon_1=U^{-35.5}D^{-1} N^{-.0002}.} The respective degrees are below \(V/10,W/10\): in addition to the initial \(2U^{.20}B_0+B_0+U^{76}\), use \(3U^{.8}N^{.00006}/\varepsilon_j\). These are realized, not preconditioned, exclusions. The sum of the absolute product drifts for lists avoiding the relevant relation is bounded as in (L2), using groups. For ordinary lists this is at most \(800(L+1)U^{26}\varepsilon_0<U^{-38.9}\); for pin lists at most \(800(L+1)U^{8.01}D\varepsilon_1<U^{-27.4}\). A single nonraw factor needs neither separation. We use \(Q_0\) for all nonpin lists, \(Q_1\) for products involving a pin, except that the terminal products with a pin also use \(Q_0\) as justified below.

\subsubsection*{3. Concentration including one normalized pin}

As in PT and PS, group by variable name and use signed majorants. Use the read bounds in \hyperref[src:Bounded-reads]{Bounded-reads}, conditionally for each exposure. Their neighborhood derivation gives \(12D\) at the raw step, 4 for pilot copies, and at most \(3U^{.8}N^{.00006}\) at any later step. We test \textbf{all} initially permitted lists before retaining just the separated ones.

For TM (8) and the one-label direct means in DS §4 use group size bound \(2U^7/N\) (the latter has coefficient \(O_0(r)/N\le2/N\) and one tag). Use per-exposure tolerance \(U^{-39}N^{-.0002}\). For other nonpin lists use \(U^{26}/N\) and \(U^{-27}N^{-.0002}\). The read-Hoeffding exponent in both cases is at least \(N^{.999}/(U^{107}D)>N^{.03}\). At the raw exposure the same estimate suffices for pin lists at the latter tolerance: the normalized pin \textbf{mean} is at most 3, by the protection denominators.

For the remaining exposures of each pin list keep the PS absolute group bound \(U^{8.01}D/N\). We supply a first-moment argument since the squared supremum alone would now be too large. Add the list obtained by taking absolute coefficients and dropping all factors other than the normalized pin. Use the resulting nonnegative sum of predictions. At the raw stage its total is at most \(200U^6\) (at most \(3N\) groups, each with coefficient sum at most \(20U^6/N\)). It is a martingale on each entered layer by RL, with pilot exception already accounted for; at pilot clipping its conditional mean can only decrease. Stop if this auxiliary total exceeds \(400U^6\), retaining the crossing step. On entry, the sum of conditional expected absolute group values for the actual list or its auxiliary list is at most \(400U^7\): besides its one pin it has at most one nonraw factor, costing \(U\); independent raw multipliers cost at most one. This bound \textbf{does not} require independence within a product. Thus the sum of conditional variances is at most \(U^{16}D/N\). The read-Bernstein bound of CP §2 at \(U^{-27}N^{-.0002}\) has exponent at least \FitDisplay{N^{.998}/(U^{72}D)>N^{.15}.} This applies to all auxiliary lists also; the total allowed deviation over all layers is below one, so no stop occurs on simultaneous success. The same argument covers final thinning and resource coloring. All unions over \(N^{100}\) lists with majorants, exposures and layers use \(N^{.03}>10^6\log N\). The entrance conditions only freeze past inputs, never the final choice of \(Q_j\).

For the terminal tests (I), (J) in \hyperref[src:Atoms]{Atoms} containing pin sites the ordinary drift estimate with \(Q_0\) suffices. Indeed for one hub the numerator groups at most \(w_h\) eligible parents with weights of modulus at most one. The \(1/w_h\) in the preliminary injection law cancels this multiplicity. When the variable is a guest the sum of predicted entry indicators across its hubs at a fixed slot is at most one. When the variable is a host the same fact holds \textbf{in the single tested guest} after adding its hubs. The other factor is a mask, a terminal physical indicator or raw bits. Thus absolute group predictions are bounded by \(U^2/N\), also at the fully exposed stage. With deterministic denominators this follows directly from the preliminary average \(\sum_u I_h(u)f(u)/[(1+\eta)w_h]\); substitution of the actual count is done afterwards. All these tests can use the first-moment concentration just proved. This terminal exception is only for the pin sites themselves, not ordinary positions below them.

Together the pre-omission errors in TM and the direct means are below \(U^{-38.5}\); in the remaining lists they are below \(U^{-26.8}\). Here the number of layers was charged on the realized drifts and on the per-step deviations; the bias in raw means is paid only once.

\subsubsection*{4. Old vertices and the smaller relation}

Apply DS with the actual earlier-neighbor rule and the opposite-boundary requirement in \hyperref[src:Bounded-reads]{Bounded-reads}. Use \textbf{only} \(Q_0\) for geometry. With the pilot frozen, cap the cumulative one-plus-skeleton-degree of nonhub old images at each host by stopping at \(U^{.20} B_0\log N\). Before a stop, combined hub and nonhub multiplicities and played-pair counts are below \(V/10\) even with the last step. A step with \(j\) earlier skeleton neighbors excludes at most \(3V+jV\) labels (one earlier opposite boundary, a repeated slot, near guest, and actual earlier edge conflicts). Thus point probabilities are at most \(4/N\). Dividing the accumulated weight by \(2B_0\) gives jumps at most one and compensator at most 12, since the overall sum before placement is at most \(6B_0N\). The failure bound \(N\exp(12(\mathrm e-1)-U^{.20}\log N/2)\) suffices. The changed proposals have compensator at most \(100V^2\), so use \(H=400V^2\), with failure at most \(\exp(-H/2)\). All structural weight charges use ME §2.

Perform the usual DS deletions and zeroing with the smaller relation. The per-name changes of slots, pairs and the number of winning entries lost at a target are bounded by \(10V\); at a single hub use \(10V\) as well. Indeed these are the row or column losses of slots, or played incident pairs, with at most one winner per lost resource. Use \(D\) as before for minimum pin mass. A pin average costs at most \FitDisplay{10^4 U^{8.01}(V^2+DV)/N<U^{-29}} in centered comparisons, by the PS winner count and public omission convention on \(Z\times Z\). Each normalized hub count retains error below \(\omega\). No pin is ever suppressed by \(Q_1\setminus Q_0\).

Additionally zero \textbf{only} the normal physical tags \(E\) on \(Q_1\) and the normal and shadow slot tags \(G_i,U_i\) on \(Q_1\). This additional step affects no pin, direct or secondary tag, backup, \(R^0,M_i\), raw mask or parity witness. These deletions change the usable colors, not the earlier trial predictions, direct placement rules, or earlier geometry. Surplus resources remain unavailable as in DS. For nonpin tests allow \(10^4(V^2+W)U^{26}/N<U^{-26.3}\) for all omissions. The one-label direct means and TM tests cost less than \(U^{-38.2}\): charge \(6UV^2/N\) at ideal scale for the public physical omissions, and \(100(K+20)(V+W)U^7/N\) for the remaining restrictions. TM may use \(\tau=U^{-38}\), since \(8K\tau U^{12}<U^{13}\omega\) and \(2K\tau<\omega\); this replaces \(U^{-60}\) in the short-message proof, not its final conclusion. At DS (3) or (DS) the slot changes cost \(O(W)\) guest terms, while actual \textbf{direct} changes still affect at most \(10V^2\) old occurrences. Hence the cost there is at most \(10^4 U^{10}(V^2+W+H)/N<U^{-38}\) before one-label smoothing. Use independent-proposal tolerance \(U^{-36}\), whose Hoeffding exponent is above \(N/U^{94}\); even restoring the two direct means and the final coefficients in DS still costs less than \(\omega\). More explicitly, the old direct-mean substitutions cost at most \(1000U^2 U^{-38}\), and the last slot-only test costs at most \(U^{-26.2}\).

All fixed small-ball tests in SS §3 still refer to \(Q_0\): \(100(V+1)^2/N\), even multiplied by \(400XU^2\), is less than \(\omega/10\). The same is true with \(8N/T\) extra names. Unlike an arbitrary small adaptive set, a ball about a prescribed \(y\) is fixed before the pin injections and new-anchor trials. The separate adaptive-set estimate is unchanged.

\subsubsection*{5. Where the larger relation enters}

The only additional issue is a product involving a normalized pin and a suppressed tag. The two types below exhaust PT. In all cases use the preliminary products, with deterministic denominators, the smaller-relation erasures of §4 and then the ordinary injection normalizations of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}. Geometric deletions in §4 cost less than \(\omega\) with the stated margins. There is no averaging conditional on the final relations.

\textbf{Free-pin predecessor of a new anchor.} Its injection average with a direct tag \(D(u,y)\) occurs with the shadow factor \(U_i(y)\). If this factor is nonzero, \(i,y\) are outside \(Q_1\) and the product estimate is valid. The direct tag was not additionally suppressed; the presentation of the earlier endpoint is unchanged. If the factor is zero, the term is zero in the slot-weighted expression, including its version with the direct factor averaged out. For (A) and later actual-label tests the earlier direct images, guest and any prescribed exceptional labels need only satisfy \(Q_0\)-separation. All relevant nonpin comparisons already include the extra slot omissions, so both the earlier denominator and the lower estimate with no extra slot in SS §3 continue to hold.

\textbf{Primary of ordinary positions.} First take a specified new-position label \(y\) in a fixed guest \(i\). When testing the one-site estimate (C) or the internal-edge upper estimate of \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE) §§4,6, the pin average with a physical \(E(u,y)\) is needed only if \(G_i(y)\ne0\). Hence \(i,y\) are outside \(Q_1\). For a nonnegative upper estimate, first restore the suppressed \(E\)-entries in that factor only, then use the product estimate. For the signed or two-sided version of (C) charge the extra difference separately, as with \(h_i(y)\) of EE §4. Explicitly, at the realized injection, in each guest let \(a\) run over free-pin primaries, \(u_a\) their images and \(m_a\) the total ordinary basic mass at that primary (all incident primary role weights \(\sum(1+d_v)\), before any label test). The additional absolute error is at most \FitDisplay{U^6 H_i(y),\qquad
       H_i(y)=N^{-1}\sum_{a\text{ in }i} m_a
                               {\bf1}_{u_a\in Q_1(y)}.\quad\text{(T2)}} Indeed the restored test uses the same fixed-label expansion and point bound as EE, changing only a single fully specified first-edge factor; all expansions at variable positions use the actual tags as in TM. The scaled ideal transition, normal slot and first-edge tags cost at most \(U^3\) together. Therefore this allowance covers bounded signed marked-site tests also. For a row, \(\sum_y H_i(y)\le10 W\). For a column, the unary pin test (B), followed by ME's fixed-host injection concentration, bounds the arriving basic mass \(\sum_{a:u_a=u}m_a\) by \(100N\) at each \(u\). This uses \textbf{no extra tag}, and is therefore unaffected by \(Q_1\). Thus \(\sum_i H_i(y)\le100W\). The extra normalized error in either sum is \(<\omega/100\), by (T1). It uses no assumption of pointwise relative retention on an individual small set. The original one-site upper estimate, as required individually, does not pay (T2).

For the primary physical pressure in direction \(y,z\) the extra \(G_i(z)\) occurs inside test (B) with variable guest. Here \(E(y,z)\ne0\) is necessary, so \(y,z\) are outside \(Q_1\). Restore the suppressed \(G_i(z)\) for the nonnegative upper estimate only; use its product test with the pin as before. No two-sided estimate with this extra slot is used for the ordinary pressure upper bound or for the vertex-incidence lower estimate in SS §3. If a later argument needs the \textbf{integrated} cost of this particular restoration in both directions, the relevant normalized majorant, before at most \(U^6\) in fixed factors, is \FitDisplay{N^{-1}\sum_{i: i\in Q_1(z)}\ 
         \sum_{a\text{ in }i:u_a=y}m_a .} Its sum over \(z\) at fixed \(y\) is at most \(100W\) by the same unary bound, and over \(y\) at fixed \(z\) it is at most \(10W\) by the guest totals. This is not a pointwise lower bound. For clarity about signed deficits: including the common normal edge/slot factors, on the pressure scale these extra one-sided losses in each row or column are below \(10^5U^{12}(V^2+W)\) in total. Indeed a suppressed tested physical pair costs at most \(U^6\) on the ideal scale per missing pair. A suppressed slot in an internal-pair test costs at most \(U^6/N\) per contributing guest by the two-site scaling, hence at most \(2WU^6/N\) per pair. For a suppressed primary edge inside an internal-pair test use (T2) with internal-edge weights, integrated in the argument carrying that edge; if the argument is fixed first, use its column bound, and otherwise its row bound summed over the guests and divided by \(N\). For primary-edge losses use the immediately preceding display in both directions. The other actual sparse changes were charged already, before each \(\omega\) comparison. This estimate is smaller than \(U^{-30}N\) and is \textbf{only} for the extra geometric deficits; a separate lower estimate without these suppressions is required if two-sided pressure is used.

For ordinary roles in terminal S or marked P tests, use (C) in its two summed versions just proved. Pin sites in S have the uncoupled terminal estimate of §3. These tests use \(Q_0\), including the request-row condition for an actual free-pin parent; no \(Q_1\) mask loss is incurred. This accounts for all pin products of PT. The changes in the nonterminal estimates fit the already charged \(10^6U^{19}\omega\) allowance: the added summed cost in (T2) is below \(\omega/100\), the other new omission errors are included before each previous \(\omega\) comparison, and all the stopping and structural mass bounds of ME are unchanged.

\subsubsection*{6. Remaining size checks}

For S the nonfar count is below \(V\); raw degree and terminal-eligibility losses allow \(4W+10V^2<\epsilon_S N/100\). The total number of excluded normal colors per row or column is bounded by \(4W+10V^2\), including public omissions; the latter term need not be multiplied by an inverse pin probability. In P use \((4W+10V^2)/N<U^{-50}\) in the raw spending comparison, with the immutable-half loss bounded by the number of played skeleton edges. The parity and trimming parameters of \hyperref[src:Delayed-masks]{Delayed-masks} can be taken to be \FitDisplay{P_0,P_1\le 4V,\quad E_{\rm erase}\le V,\quad
  H=400V^2,\quad R_{\rm mask}\le 4W ,} respectively for the two parent multiplicities, per-site losses, proposal changes and row/column exclusions. Indeed each parent occurrence supplies at most two leaves. For the multiplicity of independent proposals first apply the same exponential moment as in §4 independently of the tags. Consequently \FitDisplay{2H+4V^2< p_-\delta_-N/1000,\quad
  p_-\delta_-N/(10^5 V)>N^{.5},\quad
  4W+8W/\delta_-<N^{.7},\quad 4W<a_A N/100.} For the parent Hall criterion \((16V+2)/(\delta_-N(p_-\delta_-/2)^2)<(p_-\delta_-/100)^2\); and \(400V<cN/\log N\) using \(1/c\le U^{20}\). These follow by direct substitution, with \(1/a_A\le U^{20}\). As in PS the separate order hypotheses of the subsequent P stages, including any retained auxiliary-size test, still apply. All uses of the larger relation are \textbf{colored omissions} after the predictions or an extra separation hypothesis only for the indicated product estimates. Substituting it indiscriminately in place of the geometric relation would not justify this order. \(\square\)
\subsection{Three-step Pilot Separation and a Linear Dependence on the Hub Exponent}\label{src:Tight-geometry}
\noindent\emph{Archival source: }\nolinkurl{proof/Tight-geometry.md}\par\smallskip\noindent\emph{Three-step pilot separation and a linear dependence on the hub exponent}\par\smallskip
This is a replacement for \hyperref[src:Bulk-geometry]{Bulk-geometry}, addressing \textbf{only} the common exposure, geometry and sparse perturbations of S and P, including \hyperref[src:Mutable-Q]{Mutable-Q} when that variant is used. It does not change the required pressure margins or prove a matching threshold. For example \hyperref[src:Whole-credit]{Whole-credit} supplies a separate matching check at \(x=485\).

Use \hyperref[src:Realized-layers]{Realized-layers}, \hyperref[src:Public-tests]{Public-tests}, \hyperref[src:Delayed-skeleton]{Delayed-skeleton}, \hyperref[src:Delayed-masks]{Delayed-masks} (RL, PT, DS, DM), \hyperref[src:Paired-exits]{Paired-exits}, \hyperref[src:Tree-messages]{Tree-messages} (TM), and \hyperref[src:Separate-shadow]{Separate-shadow} (SS). Keep their construction except for the substitutions below. Assume the stated kernel and color conditions, including \(h,X\le U^{.1}\), and in P \(D_{\rm path}\le10\), \(a_A,c,\delta_-,p_-,\Gamma,b_*\ge U^{-20}\), where \(a_A=a\) if no mutable subdivision is used. In S require \(\epsilon\ge200/U\). All separate path and terminal size conditions remain. The new common size condition is \FitDisplay{U\ge10^{5500},\qquad 300\le x\le760,\qquad
 \xi=U^{-x},\quad T=\xi N/\log N,\qquad N\ge U^{5x+575}.\quad\text{(TG)}} It replaces the old (Q), (Q+), (L0) size tests for these exposure steps. Use the definitions of \(D,M\) from \hyperref[src:Common-inversion]{Common-inversion} §1 with this \(\xi\), and \FitDisplay{V=UM,\qquad W=V^3,\qquad
             \varepsilon_*=U^{-300}D^{-2}.} There is \textbf{no} single large \(R_*\) substituted in the old inequalities. Separate the count of altered proposals from local losses. Useful uniform bounds are \FitDisplay{\begin{gathered}
 D\le U^{x+31}\log N,\quad M\le U^{47}D,\quad
 V\le U^{x+80}N^{.0001},\\
             U^{150}V^5/N<N^{-.004},\qquad
             U^{285}D^5/N<N^{-.02}.                                 
 \end{gathered}\quad\text{(TG1)}} These follow from \(K=\lceil100U^{10}\rceil\le U^{10.01}\), \(\log N\le N^{.0001}\), and, for example, \((5x+550)/(5x+575)+.0005<.996\) even at \(x=760\). In particular \(V^3<N^{.60}\), \(V<N^{.20}\). The constants used in the thinning argument still fit: \(L\le4.34\log h,\ q\le2h^3,\ \ell\le76h(\log h)^2,\ 100(L+1)q(\ell+1)\le U\).

\subsubsection*{1. Pilot separation and grouped tests}

Use radius \textbf{three}, not eight, in RL, PT and DS for the original hub-incidence exclusions, keeping the additional realized-overlap relation. To verify this change, consider the graph on resources whose edges are all prospective pin entries. One entry step changes one name along a hub incidence. A preliminary trial variable is the binomial copy experiment for one edge of this graph. Before any merge the prediction at an address uses the retained copy counts on incident edges, so it reads only trials incident to this address or to one of its neighbors, by the overload rule at either endpoint. If two such predictions read the same trial they have resource distance at most three: reach one endpoint, cross the trial edge if needed, reach the other queried address. The unordered name distance is no larger. For the initial raw averaging only bits at the address and its neighbors enter the conditional intensity. Thus distance greater than three suffices for the pilot and raw product calculations. This does not claim locality of the arbitrary proper coloring: as in RL its effect vanishes from the initial predictions. For extra raw multipliers keep PT's exact disjointness rule. A fine raw color in Mutable-Q uses only its own address.

Use the same conditional one-layer thinnings, overlap projection and drift calculation as in RL. The degree bound is now \(3U/\varepsilon_*+2D^3\le W\). The bound (L2) is at most \(3200(L+1)U^{47+40-300}<U^{-150}\).

For concentration use the actual PT lists, including those in DS §4 after smoothing. \textbf{Group by the variable name}. In one group the union of possible addresses still lies on at most 20 fixed spokes. In particular, different pin indicators in a guest group use the same slot address; their direct or ordinary resource partners in a computation are read through this one address. In (J), (P3) and the raw counts, the extra bits use the stated fixed names too. For any degree test involving many source guests split the outgoing count by hub, testing its own injection normalizer, then sum the errors with weights \(w_h/N\) whose sum at a source is at most one. The incoming count is (B) with unit weights.

The \textbf{sum of absolute coefficients} in one group before the variable tags is at most \(U^{20}/N\). For the only potentially large groups, those over pins of different hubs of guest \(i\), the normalized coefficient at fixed host \(y\) is the structural weight at the hub times \(O_h(y)/N^2\), by (B) of \hyperref[src:Exposure-and-errors]{Exposure-and-errors} §2. The absolute structural weights sum to at most \(10N\) per guest before the bounded modifiers (at most \(U^6\)); signed majorants use the same bound. This includes tests with terminal parents or an extra normal slot. For the remaining grouped terms of (DS) all old tags are already removed. Local individual-hub, raw, anchor and TM tests have one term per variable, or a bounded split into such lists, as in PT. Thus a group has range at most \(2U^{40}D/N\), allowing one pin tag in a product.

A fixed address is read at at most two variable names of a centered list. At the pilot and initial raw stages the address interaction degree is at most \(2(2D+1)^3\) by the preceding resource argument. At each later conditional exposure it is at most \(U\). Hence \(U^2D^3\) dependence colors suffice for the grouped terms, counting both orientations and every possible pair of spokes. There are at most \(3N\) groups. The class count times the sum of squared ranges is at most \(12U^{82}D^5/N\). By (TG1) the Hölder--Hoeffding exponent at tolerance \(U^{-100}\) exceeds \(N^{.02}\), covering the same trial union. This proves RL at the required precision for PT and TM (8), still \textbf{before} deciding which lists to retain.

\subsubsection*{2. Local counts and the delayed proposals}

The sorting exclusions are at most \(2D^3\), negligible even against \(\omega N\). There is a stronger outlier count than in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC). In the overloaded case let \(w\) be the normalized size of the maximizing host's final insertion, \(b_0\) its load just before. Since \(b_0\le\tau+2\omega\), \(w>1-b_0\ge\kappa/2\) by the supply margins. Every hub inserted up to this step had at least this size. Throughout that prefix there were at most \(4/\kappa\) hubs at a host and at most \(2/\kappa\) in a guest. The excluded hosts at that step therefore number at most \(100/\kappa^3\le U\), using the earlier \(d+d^3\) calculation with \(d=4/\kappa\). Every host with final load less than \(b_0\) was excluded at this step. Thus the sizes of the exceptional host set, guest set and union of their hub images are at most \(U,UD,UD^2\), respectively. Use these bounds in the original allowed-domain and correction estimates. In the nonoverloaded case the sets are empty.

In DS §2 require distinct labels in each guest, the nonhub distance tests against the guest and its other nonhub images, and no repeated co-occurrence with an earlier skeleton image of the same guest. The latter alone enforces the needed physical edge condition. Omit the extra restrictions from the \textbf{standalone} Joint-pins terminal: no length-six/eight incidence-cycle condition, no mutual guest separation at a host, no at-most-one exceptional occurrence condition. None is used in the atom argument. Old-neighbor separation is only inside a guest, the cross-guest direct products are handled by DS §4, and the S terminal uses eligible parents only at ordinary positions or free pins. Keep all actual exceptional-domain restrictions on pins, new anchors and ordinary placements.

Stop at \(M\) nonhub occurrences. At a step at most \(V^4\) labels are excluded: use \(D\) occupied labels, \((D+1)(W+1)\) distance exclusions and at most \(2MD^2\) co-occurrences. Reversing these counts, a fixed label is excluded at at most \(V^5\) steps: count at most \((2M+1)(W+1)D\) for the distance tests, \(2MD\) for occupancy and \((2MD)^2\) for previous co-occurrences (each partner's guest occurrences times the number of steps there). With \(2DN\) steps the rejection compensator is at most \(4DV^4\), so the number of changed proposals is at most \(V^5\) except with probability \(\exp(-V^5/2)\). The point and cap estimates in DS §2 persist; impose the bound \(M\) also on the independent nonhub baseline multiplicity by the same moment argument, so both total multiplicities including hubs are at most \(2M\).

The paired-exit lower bound \(60KD+2<e^2T/2\) follows from \(e^2T\ge4N/D\) and (TG1). The support checks on \(\xi\) of AC and the charge estimates are unchanged: \(\omega^2N/(10^5U^{16}KT)>U^{200}\log N\). The same deterministic per-guest mass bounds apply.

\subsubsection*{3. Propagating the sparse losses}

The number of forbidden partners per name in the final geometry is at most \(4W\): use the preceding exceptional sets, near relation, at most \(2M\) skeleton occurrences at each host and at most \(2MD\) occupied skeleton edges. For a fixed hub at most \(8W\) pin candidates are lost. For a fixed source or target host at most \(16DW\) candidate entries are lost by slot or physical restrictions, by the \(2D\) incidence cap. Thus each actual normalizer changes by at most \(8W/w_h\le 4DW/N\) on the relative scale. Continue to use the full coefficient majorants for all injection estimates as in DS.

In a PT average the extra costs to omit whole variable groups are at most \FitDisplay{100(K+20) D W\cdot 2U^{40}D/N.} Indeed each tested name has its \(4W\) partner list; a physical or slot exclusion for a candidate entry additionally involves at most \(2D\) choices. The factor \(K+20\) allows all local TM exclusions too. Grouping here is by the union of exceptions: once one term at an index is affected one can bound the entire group at that index. The displayed cost is below \(U^{-100}\) by (TG1), \(K\le U^{10.01}\). Likewise the cost of smoothing DS §4 is bounded using at most \(8W\) affected guests for the two slot tags, \(8MW\) occurrences for direct tags and \(V^5\) changed proposals. At cost \(U^{10}/N\) per occurrence this is below \(U^{-100}\). Keep the same conditional mean and Hoeffding estimates there.

For the remaining SS estimates use \(4W\) per neighborhood, and count sparse losses directly, not by the earlier \(R^2,R^3\). At (A) each step forbids at most \(100(D+1)(W+1)+8N/T\) labels for distances, per-guest skeletal omissions and multiplicity-cap partners, before the adaptive direct-neighborhood and occupancy losses. For the small-neighborhood estimate the conditional expectation bound is \(400XU^2 W N\), and the fixed skeleton portion is at most \(100MWN\) by multiplicity. These fit inside \(\omega N^2/10\). In the guest-average losses of SS §3 there are at most \(100(M+1)(W+1)\) guests either near a given name, carrying a skeleton label near it, or affected by a missing slot or old direct tag at that name. Charge the whole guest as in DS §4. At a late predecessor use the prespecified-neighborhood estimate exactly as there. The omitted skeleton edges and the exceptional guest contributions to the formal densities are at most \(100U^4(4W+D)/N\) after normalization, using the same estimates as AC. These errors fit the old sparse allowances by (TG1), without treating direct-neighborhood and occupancy costs as sparse. In particular all local one-variable tests still have their required \(U^{-60}\) or \(\omega\) tolerance. No estimate for an earlier large-radius or full-tuple test is needed.

\subsubsection*{4. S and P interfaces}

In S \(4W/N\ll\epsilon\), concretely \(4W/N<\epsilon/100\), and the raw probes, degree and three-spoke tests are among the PT estimates. For P keep the separate costs to the mutable half where applicable. In DM and \hyperref[src:Path-AB]{Path-AB} replace the single incidence cap by these three bounds:

\begin{itemize}
\tightlist
\item
  at most \(4W\) forbidden slots in any row or column;
\item
  at most \(4M\) provisional or final parity leaves at a host, and at most \(2MD\) deleted immutable edges at a host;
\item
  at most \(2V^5\) moving parity leaves in total.
\end{itemize}

Thus the analogue of the parity error in DM §2 is \(2V^5+8M^2D<\delta_-p_-N/1000\) by (TG1), \textbf{not the square of the total mobility}. The incidence-dependent Chernoff exponents exceed \(p_-\delta_-N/(1000M)>N^{.7}\). Trimming now costs at most \(4W+8W/\delta_-+N^{.9}\) changes against the comparison row in a column and at most \(8W\) changes in any row. In particular \(4W+8W/\delta_-<N^{.7}\), \(4W<a_A N/100\), and the earlier deviations and finite-error allowances of DM apply. In Path-AB the cap on real parents is \(4M<cN/\log N\), and its Hall error \((4M+2)/(\delta_- N m_0^2)<(p_-\delta_-/100)^2\), where \(m_0=d_A\delta/2\). These are all uses there of an incidence cap stronger than (TG); the actual protected-bit and matching errors and path inputs must still be paid separately. This proves the exposure comparison. \(\square\)
\subsection{A Smaller G Base Without Changing Its Matching}\label{src:Tighter-G-floor}
\noindent\emph{Archival source: }\nolinkurl{proof/Tighter-G-floor.md}\par\smallskip\noindent\emph{A smaller G base without changing its matching}\par\smallskip
This only sharpens the numerical floors of \hyperref[src:Local-greedy-G]{Local-greedy-G} (LG), leaving its actual triangle law, rank-three matching, greedy completion, exact projection and guest assignment unchanged. Assume the same Stage F input, with \(s=\sqrt{\lambda_-\sigma_{0,-}}\le10^{-100}\), \(\gamma_F\le10^{-40}s^2\), \(p\ge2s^2\), and all of LG's masks and balance. Keep \(\alpha=10^{-4},\rho=10^{-18}s^2,\beta=10^{-24},\mu=s^5\). It is sufficient to replace LG's \(s^{-370}\) physical half-order by \(s^{-318}\) and its \(M\) by \(\lceil s^{-70}\rceil\), specifically \FitDisplay{N\ge\left\lceil\max\{2s^{-318}+2,\ 1000 L_F/(\gamma_F\delta_-),
                       \ 2/\lambda_-\}\right\rceil .} This also supersedes the obsolete large minimum in Smooth-G (S2). It is not a replacement of any other stage's lower bound.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Orientation, nesting and absorber.} With \(b=(N-1)/2\ge s^{-318}\), the orientation deviation exponent \(2s^{100}b\) beats the polynomial union and the same \(s^{35}\) reversal cap and exact score expectations apply. In the fourth-role Cauchy--Schwarz check, \(\pi\ge25s,\ d_6\ge s,\ D=\pi d_6|U|\ge25s^3m\) give terms \(3\gamma |U|/j\le12\gamma/(\pi d_6)\) and \(3|U|/(\pi^2ij)\le48m/(\pi^2D^2)\) for \(i,j\ge D/4\). The former is below \(10^{-35}\) and the latter \(O(1/(s^8m))\). The final exponential fibre tests at exponent \(.008D\) are ample at this order. Use the same nested sampling, including the physical complement of the union at the first step. Its total relative error \(4M^{-1/3}s^{-8}\le4s^{46/3}\) is below \(10^{-34}s^2\). In particular the same untracked tail cutoff \(s^5b\) applies; the level at which a vertex stops being tracked does not change any projection bound. The final side size \(v_{\rm abs}\le2M/\alpha\le3s^{-70}/\alpha\) gives \(10^4v_{\rm abs}^4<10^{22}s^{-280}\) edges of absorber and labels used. Since \(n_1\ge\alpha b/2\), this is below \(s^{35}n_1\) by \(2\cdot10^{26}s^3<1\). This pays the original \(p^4 b/3\) supply of fresh choices and the same \(4s^{35}n_1\) initial removed-candidate allowance. The integral switch and counts are identical.
\item
  \textbf{Same matching precision.} A nonfinal level has \(n\ge M\). In LG §1 with \(X=s^{-5}\), the ambient pair threshold is satisfied: \FitDisplay{\frac{2\log n}{p^2 n}\le35s^{66}\log(1/s)<s^{60}=X^{-12}.} The inequality uses monotonicity of \((\log n)/n\) and evaluation at \(n=s^{-70}\). The local support threshold is \((4a_\star H_0/s^9)^2\le16s^{-68.1}<s^{-70}\), as in LG, using \(a_\star\le X^{.01}\) and \(H_0\le X^5\). Thus the same simultaneous LG local vacancy and projection estimates hold, including both relative lower and upper tests. No new dependence of marks or alternative vacancy predictor is invoked.
\item
  \textbf{Complete every edge and all guests.} The conditional greedy and next-inner comparisons of LG §§2--4 use the same quantitative hypotheses: \(u\ge\alpha n/2\), the next-inner size \(u\ge M\) when sampled, \(pt_v\ge p^2\rho\alpha n/4\), and \(|Y|\ge p^4\alpha^2u/8\) for a counted target. The nontrivial lower exponents \(\Omega(p^2\rho^2u)\), \(\Omega(p^kp\rho u)\) for \(k\le2\), and \(10^{-27}|Y|\) are all bounded below by \(10^{-60}s^8 n\) when used (for the last put \(u\ge\alpha n/2\)). At \(n\ge s^{-70}\) this beats \(100\log(10n)\), increasingly in \(n\). Losses are therefore still conditional first-hit charges, not simultaneous independence assumptions. The absorber comparison in the untracked tail improves with \(10^4v_{\rm abs}^4<s^{35}n_1\) already proved. Both the charges on missing crossings and the resulting integrally assigned triangles are unchanged. This proves the same exact output as LG.
\end{enumerate}

On the \hyperref[src:Large-stock-path]{larger P stocks} with \(v=t+17\) and \(s=10^{-2t-13.5}/2\), the new host threshold is less than \(10^{636t+4393}\), including the other two terms with their fixed powers. In particular it fits \(10^{600v}\) for \(60\le t\le96\); at \(t=96\) the sufficient G exponent is \(65\,449\), below the direct A--F exponent \(67\,800\). \(\square\)
\subsection{An Local Order for the Enlarged P Stock}\label{src:Tighter-P-floor}
\noindent\emph{Archival source: }\nolinkurl{proof/Tighter-P-floor.md}\par\smallskip\noindent\emph{An \(m\ge10^{8400}\) local order for the enlarged P stock}\par\smallskip
Keep every stock, quota, exact resource budget, P raw and marked input, (DE) condition or verified replacement, ordinary matching and actual proposal condition of \hyperref[src:Larger-P-stock]{Larger-P-stock}. Keep \(U\ge10^{235}\), \(m=N-1\), and its original \(\theta=10^{-39}\). This note changes only finite A/C references, the numerical path matching ceilings, and G's deliberately conservative orientation and absorber budgets. It does not change S, geometry, or any preceding pressure or slot estimate. The new sufficient \textbf{local} order is \FitDisplay{m\ge10^{8400}.\quad\text{(TP)}}

\subsubsection*{1. Actual reference floor for finite A/C errors}

Use \(b_{\rm loc}=10^{-1040}\) in the finite absolute deviations of \hyperref[src:Real-rank-path]{Real-rank-path} only. The retained A test 2 reference has at most sixteen free-mask factors \(\delta_-/2\) and one smallest group \(\sigma_{1,-}/2\); their reciprocal log is \(<955\). The one-group/one-anchor and two-marked-fraction comparisons in A/C cost fewer than 900 decades (including any required eight free factors or the two free factors and an exterior constant respectively). In C the indexed test uses at most four factors \(p_-\), eight free masks \(\delta_-/2\) and an exterior fraction \(1/3\). The reciprocal log is at most \FitDisplay{4\log_{10}(1/p_-)+8\log_{10}(2/\delta_-)+\log_{10}3
                    <1036.322.} Occupied factors are larger than the declared free-mask floor. Single-star or direct-side tests have fewer factors, as in the same retained test list. Thus all positive finite forecasts still exceed \(b_{\rm loc}\) in their original normalization. The deviation \(\Gamma b_{\rm loc}N/(10^{12}9^4)\) gives C transposition exponent \(>N^{.4}/10^{3348}\). This exceeds \(10^{12}\) at (TP), and its ratio to the logarithm of the order increases. The \(O(N^{.7}+\sqrt N+1)\) edits and separate Hall and miscellaneous finite tests still fit. Nothing in a raw, protection, (P3), trimming or systematic (DE) input is changed.

\subsubsection*{2. Precise inflation and the two path rounds}

Keep the successful reserve and exact law of Larger-P-stock §2, except use the real-rank normalized ceilings \(b_l=m^{-.68-.228(l-2)}\). The refined \(d_{\rm lab}=1\) forcing cost \(<10^{730}\) remains below its slack \(m^{.092}\ge10^{772.8}\). At \(d_{\rm lab}\ge2\) the spare power is at least \(.544d_{\rm lab}-.68\ge.204d_{\rm lab}\); the original \(10^{1100d_{\rm lab}}\) bound and the factor four are absorbed. The pair ceiling is unchanged.

For the actual path matching rate \(\ell=\lambda_{\rm path}\) write \(z=1-\ell(1+\ell)\). Instead of the coarse factor 1.01 in \(-\log z\), use \FitDisplay{-\log z\le\ell(1+2\ell),\quad
  J\ell\le A_{\rm WP}+\ell,\quad z^{-J}\le\exp(A_{\rm WP}+1)
                       <10^{1856}.} The first inequality follows by \(-\log(1-c)\le c+c^2/(2(1-c))\) with \(c=\ell+\ell^2\) and \(\ell<.01\), and the others use \(J\) and the much smaller actual \(\ell\) of Larger-P-stock. This changes no conditional survival law. Its two D/E live exponents now exceed \(m^{.228}/10^{1867}\) from the same normalized jump \(2B10^{1856}m^{-.228}\) and variance at most \(8B(J\ell)\) times this. The entered pair cap is \(\bar b=10^{1856}m^{-.68}\). For the unit-credit estimate the same total variance \(10^{15}\bar b\), jump \(10^4\bar b\), and deviation \(\ell/32>10^{-1912}/32\) give exponent \(>m^{.68}/10^{5700}\). Indeed the reciprocal cost \(4\cdot10^{1871}(32\cdot10^{1912})^2\) is below \(10^{5700}\). The two exponents dominate \(1000\log m\) at (TP) and above; drift also fits the same bounds. Every other reserve, local-potential and support exponent from Larger-P-stock has smaller floor. The matched paths, per-guest injectivity and pairwise physical ownership are untouched. For the independent E side comparison keep \(e_{\rm side}=10^{-1600}\) and \(.4\log_{10}m\ge3360>3200+\log_{10}8\). All other D/E/F floor inequalities (including exact aggregate (23)) remain below (TP).

\subsubsection*{3. The real G orientation and absorber costs}

Use the same \(s=10^{-89.5}/2\), \(M=\lceil s^{-27.1}\rceil\), rank-three matching and cubic absorber of Larger-P-stock §3. We can use \(b=m/2\ge s^{-92.10}\), as follows.

\textbf{Orientation.} Smooth-G §2 first makes every target orientation score the exact expectation. Use independent orientations, deviation \(e=s^{40}\) and intermediate cap \(\lceil t b\rceil\), \(t=s^{25}\), in that same correction. Its Hoeffding exponent \(2e^2b=2s^{80}b\) pays the previous polynomial union. At most \(s^{15}b\) intermediate labels are full, since the total number of correction units is at most \(e b^2\) and \(e/t=s^{15}\). A label is an endpoint of at most \(eb\) corrections and an intermediate of at most \(\lceil tb\rceil\), so fewer than \(3tb\) incident arcs change. For each correction the initial two-path count is at least \(p^2b/2\), as before; excluding the full labels and the at most \(6tb\) previously touched paths leaves a valid unused two-path, by \(p\ge2s^2\). A test has at most four fixed incidences. Its additional error is at most \((e+12t)s^{-8}\le13s^{17}\) relatively, far below \(10^{-35}s^2\). The existing bias bound \(3000\gamma+20/b\) therefore still gives the exact Relative-G entrance tolerance \(2\cdot10^{-34}s^2\). No orientation rate appears in the later correction costs.

\textbf{Absorber.} The cubic menu still has fewer than \(10^{19}s^{-81.3}\) labels and edges. This is less than \(s^{10.5}n_1\) because \(n_1\ge\alpha b/2\), \(\alpha=10^{-4}\), and \(2\cdot10^{23}s^{.30}<1\) at the new \(b\). As before all auxiliaries lie in the tested complement of the first three samples, so fresh unit choices have at least \(p^4b/3\) candidates before omitting the already used labels; the new label budget is negligible against that count. On the first tracked graph the actual loss of any test is at most \(4\Delta(A)\). Dividing by its target \(p^4\alpha^2 b/4\) gives loss at most \(s^{2.5}/\alpha<10^{-34}s^2\), since \(\Delta(A)\le s^{10.5}n_1,\ n_1\le\alpha b,\ p\ge2s^2\). No absorber edge is internal to the next set. For projection the total omitted coarse allowance \(2s^5b+\Delta(A)\) is still less than \(10^{-8}Pb\) at \(P\ge2s^4\). Thus the same nested relative induction, balance, projected triangle obligations and fibre assignment apply. The exact absorber menu and two-mode use are unchanged.

Now \(2s^{-92.10}+2<10^{8272}\). The other G entrance sizes, all level-size tests, the nested concentration and the G matching ledger of Larger-P-stock are unchanged or have strictly smaller thresholds. The fibre denominator is still bounded with the actual \(\pi d_6\ge25s^2\), with the extra \(O((s^{10}b)^{-1})\) negligible at the new \(b\). Hence G as well as A--F fits (TP). This is a local substitution, not a bound on common construction or on the needed stock. \(\square\)
\subsection{Actual Marked Upper and Secondary Tests with Split Rates}\label{src:Tighter-rows}
\noindent\emph{Archival source: }\nolinkurl{proof/Tighter-rows.md}\par\smallskip\noindent\emph{Actual marked upper and secondary tests with split rates}\par\smallskip
Use the P row of \hyperref[src:Split-rates-123]{Split-rates} (SR), its actual initial and chronological hypotheses and the prescribed terminal stock of \hyperref[src:Inhomogeneous-paired-entry]{Inhomogeneous-paired-entry}. Write \(U=10^{224},\ U^{12.3}\le N\le10^{8100}\), \(X=8.5\cdot10^{41},Y=10^{85}\), and \FitDisplay{K<U^{2.669},\quad B<U^{2.671},\quad w=2.66,\quad
 \zeta=10^4U^{-w},\quad c=2,\quad \nu=U^{-1.985},\quad
 Z=2X^2.} The row fractions satisfy \(h_i\le h_*=4\cdot10^{-42}\) on \(J_0,J_2\). Use the prelisted reference sides, genuine chronological trials and distinct-address and merged-index rules of \hyperref[src:Shorter-companions]{Shorter-companions} (SC) and \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits} (RE). The actual preliminary slot and reserve tests, fractional forecasts and lower physical comparison remain separate inputs.

\subsubsection*{1. Real secondary incidences}

Use both orientations in \hyperref[src:Both-companions]{Both-companions} and the qualified raw lists of SC §1. For \(h\) other physical factors and actual effective mask product \(u\) put \(b'=p^h u\), \(B_*=\Gamma p^{h+1}u/10^3\). Require the same public upper \(8b'N/Y\): independent raw factors within a term, with deterministic probabilities at most \(p+4a\) or \(u_i+a\) as appropriate, have the same slack; \(p_-^3N/Y>N^{.87}\) suffices for the bounded-multiplicity estimates. The actual comparison uses only the required subcolor on the spending edge; other addresses are distinct and we keep both reference halves separately. Use the SR single-position cost \(2YZ/N\), not \(2YX^3/N\). The initial combined mass on the two orientations, including the bare list, is bounded by \FitDisplay{H_0/N\le96 b' Z\zeta<\min(10^{-505},10^{-74}B_*).} Here \(B_*/b'\ge1.12\cdot10^{-430}\). At the same stopped test \(t_0=N\min(10^{-489},B_*/100)>10^{-684}N\), \(8(2b_H+B^2b_L)/S_J<1/2\). In \hyperref[src:Decaying-companions]{Decaying-companions} use \(\lambda N/B>N^{.14}\), \(2304\lambda B<1\), \FitDisplay{64J\lambda B^3t_0<U^{8.04}t_0,\qquad
 600J\lambda B^2N<U^{5.37}N,\qquad
 8B^2<U^{5.35}.} The active and accepted exponents exceed \(N/10^{2580}\); indeed \(8.04(224)+684+\log_{10}8\) and \(5.37(224)+1368+\log_{10}8\) are smaller than 2580. This pays the simultaneous and auxiliary unions. Thus the actual accepted loss is at most \(2H_0+3t_0<N\min(4\cdot10^{-489},B_*/20)\). This is not a bound on the remaining prior and repaired edges.

\subsubsection*{2. A4}

Require the preliminary normal and backup slot sums \(\le2\lambda_+N\) at each fixed column on each of \(J_0,J_2\), and the actual uniform-last-transition bound \(2G_i(y)/N\) at that column. With SC §2 these give initial and repair bounds per volume \(H_*=2\cdot10^{-83}\) on each of those groups. For \(J_1\) use the same \(H_*=10^{-225}\) by the \(2\sigma_{1,+}^2N^2\) endpoints and slot ceiling \(X\). Preserve the actual indexed zeros, extra future-mate tests, and all prelisted fixed weight combinations.

As in SC §2 an injective proposal has at most one marked hit in a fixed column. Thus \(32\lambda B^2 H_j\) suffices for the active-mass variance in a round, with \(H_j\le2N\) before stopping. Use \(\epsilon=10^{-540},10^{-670}\) respectively for the centered errors in active and accepted mass per \(N\). At the smaller tolerance the exponent exceeds \(10^{200}\) because \(12.3(224)-5.37(224)-1340-\log_{10}8>200\); the SR jump and truncation also fit. Use \(D\le16(2b_H+B^2b_L)/S_J<U^{-2.03}\) for the excess survival. The full accepted errors per \(N\) are bounded by \FitDisplay{2\epsilon+2(H_*+\epsilon/S_J)(S_J+U^{-2}/.18+D+2B\lambda)
     <\begin{cases}10^{-524}&(J_0,J_2),\\10^{-665}&(J_1).\end{cases}} Indeed \(U^{-2}/S_J<U^{.001}<2\). For actual repairs use the SC normalized atom offsets (\(KX<10^{-225}N\)) and the genuine parent-integrated backup opportunity \(8 W_i(y)/N\). Then \(8\nu H_*<10^{-526},10^{-667}\), respectively, and the same positive chord at jump \(K\) allows separate actual repair charges per \(N\) below \(10^{-524},10^{-665}\). In particular \(10^{-665}N/K>10^{1490}\).

\subsubsection*{3. A3 upper and the actual row tests}

Apply RE §1 unchanged. On the designated part, the slot \((i,y)\) has no heavy partner: no guest anchor can be an ordinary name, and the endpoint's only neighbor is ordinary. The ignored-slot credit for the designated part divided by \(q_y=b_y+10^{-43}\), with initial classified mass \(b_y\), therefore has variance at most \(112\lambda b_H/S_j\), jump \(2b_H/S_j\) and ignored drift \(48\lambda b_H/S_j\). Indeed \(q_y^{-1}<B\), \(B^2 b_L<b_H\). The unit estimates of SR suffice even with 48 in place of 40 on drift.

For every tested \(x\) not preplaced in \(i\) and \(y\ne x\), multiply the backward payment on \(xy\) by the classified value \textbf{frozen} at \(b_y\) while active and given by the actual acceptance status on retirement of the slot. Use RE §2 and SR's \(Q_{\rm def}\), so \(r_0^{\rm pay}<1.01\cdot10^{-433}\). The pair is light; the covariance is bounded by \(\lambda b_L/S_j+32\lambda^2\). Retain the separate signed sums weighted by the real \(Q,Q^+\) indicators and the active \(q_y\) support. At \(10^{-488}N\), including any doubling, the exponents exceed \(10^{560}\), since \(12.3(224)-5.37(224)-976-\log_{10}32>560\). The active support upper \(5\cdot10^{-42}S_jN+10^{-488}N\) gives a total slot drift per \(N\) below \FitDisplay{5\cdot10^{-42}(3U^{-2}/.18+8B\lambda)
   +10^{-488}(3J\lambda\max\beta_j+8JB\lambda^2)<10^{-487}.} Surviving slots cost at most \(2\cdot10^{-488}N\) at their frozen values, and SR's covariance and exceptional sums are below \(10^{-686}N\). This gives initial-to-accepted deviations below \(4\cdot10^{-486}N\) for both signed raw sums, and an accepted designated count at normal holes at most \((1.01\cdot10^{-433}h_i+10^{-486})N\).

For missed atoms keep RE §3's offsets of support \(L=h_*N/K+2\) and tolerance \(t=10^{-485}N/K\). Here \(\lambda L>10^{340}\), and both \FitDisplay{\frac{10^{-970}N}{4800J\lambda B^2K h_*},
 \qquad\frac{10^{-485}N}{32B^2K}} exceed \(10^{22}\), using \(J\lambda<3\log U\) and the actual \(K,B\) bounds. This suffices even throughout the finite window since \(v<8100\log10\) bounds the logarithmic union cost. The full debit in RE (2), with \(c=2\), remains below \(4\cdot10^{-485}N\): in particular \(K(S_J+3U^{-2}/.18+8B\lambda)L<10^{-487}N\). No independence from the eventually chosen row is used.

Consequently each actual raw row on \(Q,Q^+\) differs from its own initial weighted sum by less than \(5\cdot10^{-485}N\). Including nonnormal exceptions of degree at most \(10^{-683}N\), and the newly inserted endpoints, yields \FitDisplay{|N_{H_A\setminus Q^+}(x)\cap A_i|<10^{-474}N .} This upper uses the coupling to actual normal edges; neither raw independence nor a physical degree bound alone proves it. The two original fractional comparisons with their respective densities and the lower bound on the raw graph after spending must still be supplied separately. \(\square\)
\subsection{Separate Full-token Losses from Entrance-role Losses}\label{src:Token-roles}
\noindent\emph{Archival source: }\nolinkurl{proof/Token-roles.md}\par\smallskip\noindent\emph{Separate full-token losses from entrance-role losses}\par\smallskip
Continue \hyperref[src:Role-local]{Role-local} (RLc), including the request-row and triple tests of \hyperref[src:First-position]{First-position} (FP). This is a geometric and public-estimate result only, at \FitDisplay{U\ge10^{224},\quad 100\log U<h=200/\kappa\le X\le U^{.188},
 \qquad N\ge U^{37},\quad x=13,\quad z=.95,\qquad
 v=\log N,\quad T=U^{-13}N/v .} Use \(K=\lceil100U^5\rceil\), the same \(e,\zeta\), clipping and inflation hypotheses, and require in P \(1/a_A\le U^4,\ 1/c\le U^9,\ p_-\delta_->U^{-1},\ Y\le U\). The actual stock, mask and allocation bounds, the ordinary matching, scalar and terminal transfers, and \textbf{parity incidence and (DE) at this order}, are separate hypotheses. We retain all three public pin accuracies and the same raw masks as RLc. The realized \(Q_1\) prohibition still applies only to the two first-position roles in RLc §1.

\subsubsection*{1. Old charges before and after the products}

Use \FitDisplay{\begin{gathered}
 q_0=3N/T,\quad B_0=7N/(eT)\le U^{18.018}v,\qquad
 D=\lceil100K v U^{13}\rceil\le U^{18.019}v,\\
 (V_b,V,R_h)=(U^{13.25},U^{18.25},U^{16.3})N^{.0011}.
 \end{gathered}} Here \(v\le N^{.00053}\) already at \(10^{8288}\) and above, so \(v^2\) fits. The \hyperref[src:Sliding-hubs]{Sliding-hubs} construction retains \(B_0\le D,\ B_0<N/(10K),\ q_0<eD,\ D(q_0+2)<N,\ e^2 T>4K^2\). Two earlier numerical proxies are not needed:

\begin{itemize}
\tightlist
\item
  In decreasing-size sorting the non-cap exclusions are at most \(q_0+2U^{.2}q_0^2<U^{-10.74}N\). These exclusions concern the eligible-load denominator, not a later centered comparison. Together with both old caps the excluded fraction is at most \(16U^{-.2}+U^{-10.74}<\kappa/4\). Thus a step producing a maximum above one must have size at least \(\kappa/2\), by the mean bound \(1-S\le1-\kappa\). In the prefix through this step the caps are inactive by the same \(4/\kappa\) count as in \hyperref[src:Original-hubs]{Original-hubs}. Only the non-cap exclusions enter the tighter overload calculation, and \(U^{-10.74}<\delta_S^2/100\) at \(\delta_S=10^{-41}\) (also below \(\theta^2/10^6\) at \(\theta=10^{-39}\)). This is the sorted kernel comparison; in particular there is no demand that this fraction be \(\omega_{\rm g}/10\). On the underloaded branch no overloaded prefix is needed.
\item
  For nonhub placements \(5V+q_0V_b<U^{-10.68}N\) by \(26.25+.00163\cdot37+\log_U3<26.32\), so the actual \(4/N\) bound and both stopped occupancy estimates apply. The weighted changed-proposal comparison in RLc now starts from compensator \(80U^{-10.68}N^2\) and has threshold \(U^{-10.66}N^2\) by \(U^{.02}>10^4\). For independent smoothing use tolerance \(U^{-15}\) with exponent \(>N/U^{35}\), using the same \(20X^2U^2/N\) per-guest range. In (DS) the two direct-mean substitutions use the same \(U^{-14.1}\) tolerance. The changed terms, smoothing and omissions give the \textbf{last} product error \FitDisplay{10^4 X^3U^2
   \big(U^{-10.66}+10^6Vv/N+W/N+U^{-15}+2U^{-14.1}\big)<U^{-8}.} This includes the full exterior factors. Pay it at that final restored scale; do not use it for any earlier denominator, basic hit or stopped comparison. Grouped martingale and eligibility tests retain \(\omega_{\rm g}=U^{-11.5}\), and the separate \(U^{-8.25}\) input on old step probabilities and preliminary means uses their actual bounds, not this final error.
\end{itemize}

\subsubsection*{2. Read, drift and erasures}

Use the same pilot and overlap definitions. The comparison \(1000U^{20}N^{-8}<U^{-275}\) suffices. We have \(L+3\le U^{.03}N^{.0001}\) and \(100(L+1)q(\ell+1)\le U^{.64}N^{.00061}\) since \(16\cdot10^6(\log U)^3<U^{.069}\) and \(1.15(.00053)<.00061\). Take \FitDisplay{\begin{gathered}
 (\epsilon_p,\epsilon_0,\epsilon_1)=
     (U^{-10.34},U^{-13.57},U^{-6.936}D^{-1})N^{-.0002},\\
 A_p=U^{11}N^{.00085},\quad A=U^{14.23}N^{.00085},
       \quad W=U^{7.59}D N^{.001}.
 \end{gathered}} Three times the read bound divided by the corresponding threshold suffices, including space in \(W\) for the initial name restrictions. Thus \FitDisplay{A_pD/N<U^{-7.929},\qquad W/N<U^{-11.334},
                          \qquad V^2/N<U^{-.418}.} The last power is not used to pay all parity counts.

For the pin exposures set per-round tolerance \(U^{-7.64}N^{-.0002}\). The raw range is at most \(U^{1.1}\) by \hyperref[src:Host-balls]{Host-balls} (HB) §2, including the actual terminal pin groups: their coefficient moduli are at most one, at most \(w_j\) parents cancel each \(1/w_j\), and raw entry means at a common slot sum to at most one. Thus even \(U^{1.2}\) suffices at raw exposure, with exponent \(>N^{.999}/(U^{17.8}V)>N^{.01}\) from \(2(7.64+1.2)=17.68\). At later stages keep the same HB auxiliary lists and stopping. Use \(U^{2.72}D/N\) for their variance and that of the tests: the earlier \(U^{1.1}D/N\) pointwise bound times \(2U^{1.6}\) suffices. The terminal pointwise range \(U^2/N\) fits the same pointwise bound. Read-Bernstein gives exponent \FitDisplay{>N^{.998}/(U^{18.74}D)>N^{.003},} by \(15.28+2.72+.64=18.64\) and \(37(.998-.00053-.003)>18.74+18.019\). The nonpin exponents \(N^{.998}/U^{33}\) also pay their unions. These bounds dominate \(10^6 v\) already at the floor.

The accumulated pin deviations are \(<U^{-7.60}\). Use \hyperref[src:Weighted-erasure]{Weighted-erasure} (WE) thresholds \(d_*=U^{-17}N^{-.001}\) and \(U^{-15}\): \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), and the second chord exponent exceeds \(N^{.0009}\). The late costs are at most \(10^5(U^{-15}+A_pD/N)\) with exactly the multipliers of FP §3. For the \textbf{initial} ideal omissions, replace the WE shorthand \(10^7U^{12.2}V/N\) by \(10^7U^{4.2}V/N<U^{-14}\). Indeed in a single-hub sum at most \(10V\) ideal entries are lost per restriction with scaled density \(\le U\), times at most \(U^{1.1}\) in variable modifiers (either a direct tag, or the ordinary factors). At a specified incoming target charge the omitted \(30VU^{.2}N\) structural mass of WE §4, with at most \(100s_j\) per hub before modifiers, one formal marginal \(\le U\), and at most a primary coefficient and slot of cost \(X^2\). Fixed factors are outside and no inverse pin mass remains. The terminal sums have bounded coefficients and ordinary unmodified omitted counts. Thus even the indicated larger allowance suffices. With \(100X^3\le U^{.573}\) the late mixed drift is below \(U^{-6.320}\). This proves the same \(\rho_0,\rho_D,\rho_E\) as in FP including its denominator substitution, restored direct comparison and separate prespecified-ball tests.

The first main step now allows \(U^{-8}\): its drift is below \(U^{-8.35}\), and its omissions cost \(100U^{1.94}[W+(K+20)V]/N<U^{-9.38}\). At the other steps the omission cost \(100R(K+21)V/N\) is below \(U^{-13.12}\) at \(R=U^{.564}\), below \(U^{-11.74}\) at \(R=U^{1.94}\). With the other drifts and deviations retained we still have \FitDisplay{KU^{-12.75}+3U^{-11.2}+U^{-8}<KU^{-12.65}.} S request-row and auxiliary tests with a close pin have drift \(800(L+1)U^2\epsilon_p<U^{-8.29}\); no terminal mask condition is relaxed. Uniform backups use \(100U^4(K+20)V/N<U^{-9}\). Other nonpins use \(10^5 U^{3.61} V/N<U^{-15}\) with the same \(U^{-11.527}\) drift or zero as in RLc. The pure direct comparisons still pay \(100UV/N\). This retains the grouped, backup and pure-direct accuracies.

\subsubsection*{3. Charge the omission at the scale where it occurs}

In RLc §1 (T2) is an error on the \textbf{summed} signed one-site comparisons, not on a subsequent predecessor trial. After the LS step, the geometric term there is at most \FitDisplay{10^4(2X^3)W/N<U^{-10.74}} in a normalized row or column. As in RLc the optional restricted LS test is also valid, since \(23.4+2+6(.188)+5+6/224<.9\cdot37\). Combining its centered error if used, allow \(U^{-10.70}\) on the final normalized sum. In \hyperref[src:Exposure-and-errors]{Exposure-and-errors} §§4,6 the signed comparisons are summed for host degrees, or with the bounded prescribed terminal observables. These sums already include the tested terms and their conditional probabilities. Thus pay the allowance \textbf{once} on that scale, with no second restoration by a grouped coefficient. Slot-capacity upper bounds omit the prohibited terms and need no (T2) loss. For an internal pair or incoming directed pressure, keep the integrated charge below. The only change to the common replicated scalar terms is to permit the two summands \(U^{-8}+U^{-10.70}\) of §§1 and 3 inside the common replication bracket. Neither enters a stopped denominator.

For the separate geometric term of (R), put \FitDisplay{C_{\rm base}=10^3UV/a_A,\qquad
 C_*=C_{\rm base}+10W<U^{-11.30}N} (omit \(1/a_A\) in S). Keep the original \(U^6\) on the base losses, including HB §4's intensity comparison. For the \(10W\) term use \(U^4\), as follows. No \textbf{whole} physical pair or slot has been deleted by \(Q_1\setminus Q_0\): RLc removes only the first slot and primary attachment on actual pin roles. For a suppressed role in an internal-pair test the absolute restored term costs at most \(2UX^6<U^3\) including the joint scaled density, both slots, common physical tag, primary and possible secondary. For a suppressed primary pair in either orientation use the fixed-anchor bound \(X^3\) on basic masses (special links charged separately as in LS). Each of the restrictions, at the fixed or moving argument, has the two summed majorants of RLc §1 or their incoming counterpart. They sum to at most \(400W\) after the other argument's normalization by guest counts, with the same short enumeration of orientations and terms in \hyperref[src:Secondary-messages]{Secondary-messages} §3. If the tested primary pair itself is close, bound that ideal term by the same fixed-anchor or unmodified ideal density bound, at most \(U^3\), once per forbidden partner. There is no use of a nonseparated pin approximation in this calculation. Thus the integrated geometric loss is bounded by \FitDisplay{10^7\big(U^6 C_{\rm base}+10 U^4 W\big)/N<U^{-7.25}.} In particular \(4U^{-6.25}\) in (R) suffices. A separate preliminary marked loss may use \(10XU^{-11.30}\). This is solely an integrated comparison, not additional actual spending.

Finally \(B_0/N,K/T<U^{-18}\). The \hyperref[src:Shorter-epoch]{Shorter-epoch} first-crossing argument gives \(8\zeta U^{.95}K^2/T<U^{-17.9}\). The actual per-step geometric fraction is below \(U^{-15}\) and the fixed-ball compensator below \(U^{-15.5}\). Use \(3T|F|<U^{-12}N\), \(3(T/N)V(V+R_h)/N<U^{-13}\). The unrestricted grouped and LS exponents exceed \(N^{.36}\), since \(14+2+12(.188)+5+6/224<.64\cdot37\). We have \(400Vv<cN\), \(4V+8V/\delta_-<N^{.7}\), \(4V<a_A N/100\) and \((16V+2)/(\delta_-Nm_0^2)<\beta^2\) at the same Hall inputs. A separate \textbf{parity-specific} bound for \(H,P_0,P_1\) is needed; neither \(800V^2\) nor \(4V\) for these charges is asserted to suffice. This completes the conditional replacements. \(\square\)
\subsection{Carry Only the Index and Guest Tests That G Consumes}\label{src:Total-order}
\noindent\emph{Archival source: }\nolinkurl{proof/Total-order.md}\par\smallskip\noindent\emph{Carry only the index and guest tests that G consumes}\par\smallskip
This is an optional restriction on the \textbf{set of conclusions} maintained during C--F. It does not infer large joint counts from small marginals. It is applicable with an order-\(l\) terminal proof where \(l=4\) or \(5\) and every fixed incidence in the chest gives one fixed entry in the translated test. In particular use \(l=5\) with \hyperref[src:Wider-G]{Wider-G}; \(l=4\) requires the separate order-four verification for the final triangle and fourth-role steps. The full, stronger test lists in the earlier versions are not conclusions of this parameter pass.

\textbf{Parameters.} We may take \FitDisplay{D=2l,\qquad L_C=5,\qquad k_D=5,\qquad
 L_E=L_F=l,\qquad k_E=2l .} Here \(D\) is the A--B order, and \(k_D,k_E\) are the numerical values of \(k\) in the two path calls. In \hyperref[src:Tuned-D]{Tuned-D} retain the factors with \(k=k_D=5\) even if \(l=4\). In \hyperref[src:Tuned-E]{Tuned-E} \(k_E\ge8\) is enough for the eight-vertex paths. Use all other hypotheses and tolerances of those notes, \hyperref[src:Tuned-AB]{Tuned-AB}, \hyperref[src:Tuned-F]{Tuned-F} and the chosen G proof. It is equally safe to keep large numerical constants in the E or F estimates while testing the smaller list, whenever the stated size and error inequalities are met. This note justifies replacing the order lower bounds in those estimates, not a general change to \href{https://arxiv.org/pdf/2106.11720v3\#page=25}{Allen et al., Definitions 28 and 32}.

\textbf{Test lists.} Retain all setup conditions other than Quasi 1 and Quasi 6 unchanged, as well as C.v, the additional old-anchor test used in D, quotas and parity. Replace the two variable-order conditions as follows, keeping their original exclusions and density targets: * Quasi 1: \(|S_1|+|S_2|+|T_1|+|T_2|+|T_3|\le l\). These are the two sets of fixed neighbourhood labels, the two lists of rows required free on one side each, and the list of rows where the tested index is marked. * Quasi 6: \(|S_1|+|S_2|+|T|\le l\). These are the free labels, occupied labels and tested marked indices for a variable guest. In the two groups with no marked indices take \(T=\varnothing\).

The following checks explain why the shorter list is closed under all transfers.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{C.} In \hyperref[src:Stage-C]{Stage-C} §1 the initial Hall estimates use at most two neighbourhood names and two rows simultaneously, and at most two free labels in the guest tests. The greedy routes, including the same-index step, use no more. In §2 a side of the paired-index calculation uses \((S_i,T_i\cup T_3)\) in test 1 of \hyperref[src:Path-case]{the canonical tests in Section 2 of the path interface}; each of these sets has size at most \(l\). Replacing each marked index in the guest test by two free labels uses at most \(2l\le D\) free labels and at most \(l\) occupied ones, so test 2 suffices. For C.v the extra marked-another-index test uses test 4 with two free labels at the other index and one anchored label. All remaining side and adjacency tests are unchanged. The small baselines in §2 still hold: in the product of the two side counts there are at most \(l\) physical factors and \(2l\) free factors. The transposition union counts still fit \((4N)^{5D+20}\) as \(L_C\le D\). For the marked-row change by \(4cN\) in C, use its actual baseline \(b_3N\) and (TA) in Tuned-AB; for \(O((D+1)\sqrt N)\) changes use (TA-size) and (C0) as before. This covers the uses of \(D\ge3L_C\) without requiring that inequality.
\item
  \textbf{D, sampling.} In the indexed inclusion--exclusion of Tuned-D §2, moving each selected row from \(T_1\) or \(T_2\) into \(T_3\) leaves the total size unchanged. Thus the C index tests needed are all on the retained list. In the guest-test expansion each monomial uses at most \(l\) relevant physical indices; even after adding both sites at each sampled index, it uses at most \(2l\) old free labels in total. Use the original unrestricted A--B test 2 at these fixed labels, with the C occurrence adjustments as in Tuned-D. This is not a joint distribution assertion about the two sites of a marked index coming from Quasi 6 of C. The all-free tests with terminal restrictions needed in D are exactly those produced by taking subsets of the occupied list as additional free labels; their total size remains at most \(l\). The old-anchor subtraction uses C.v and the two-label Quasi 8 already retained. All signed error sums and sampling bounds in Tuned-D still apply: the new number of labels is at most \(2l\le 6k_D\), and \(8k_D=40\le5D\) in the explicit concentration comparison.
\item
  \textbf{D and E, packing.} Each Path-PN input common-neighbour count uses one row mask and at most two fixed neighbours in a side test. Anchor adjacency uses Quasi 4 and 5, and physical pressure uses a two-free-label count, a free/anchor or free/terminal count, and the old-anchor calculation in D. All are present. For output, the old indexed test is used at exactly the same lists, multiplied by vacancies, with fixed marked members. The expansion of a guest requirement for occupied labels moves a subset to the free list, erasing the other occupied names, and hence does not increase total order. Each such product has at most \(l\) vacancy factors, each token occurring at most twice per test, and at most \(l\) stars. A single-row adjacency estimate uses just one star. The path lemma's \(4k\) limits therefore hold even in D with \(k_D=5\); no use of a larger generic family of tests in Path-PN §4 is needed. The lower-support, probability-union and error estimates in Tuned-D and Tuned-E remain valid since \(l\le k_D,k_E\). For E in particular the only other tests for its random side assignment are the aggregate and single-row endpoint counts and the two-label eligibility counts already present. In (TE), \(k_E\ge8\) gives all numerical inequalities there: \((100k_E/\tau)^{10}=Q\), \(h\le\tau/Q^3\), \(1000k_E\gamma_D/\tau+2Q^2h<\gamma_E/10\), and \(k_E m^{-.4}\le\gamma_D^2\) from \(m\ge(10^5/\gamma_D)^{20}\). The quotas and exact one-bit repairs are unchanged.
\item
  \textbf{F and handoff.} The random path exposures at F require at most two neighbours and one guest in a side count, and correcting a pair requires a two-label guest test. The initial discrepancies use the original one-label and anchor tests. Only the requested indexed sets and single stars are monitored for preservation, and the guest masks of \(J_0\) do not change. For \(L=l\) the envelope \((4N)^{9L}\) still bounds all pairs of fixed label and monitored set; (F1) ensures \(\gamma_F BN/(800L)\ge125L\sqrt N\). The remaining conditions of Tuned-F are unchanged. In the translation at \hyperref[src:Effective-G]{Effective-G} §3, each required fixed incidence in the chest names exactly one of the entries of the corresponding indexed or guest test, with disjoint projected labels satisfying all necessary exclusions. Thus total order \(l\) really supplies the entire list consumed by an order-\(l\) G argument. One can retain 20 as the multiplier-order in (G1) or its replacement and \(400\gamma_F\) for the chest tolerance.
\end{enumerate}

This proves the restriction claim without changing which physical edges or guest sites are used. It does not by itself license a smaller test order than the selected G argument requires.
\subsection{Tree Messages Instead of a Full-tuple Supremum}\label{src:Tree-messages}
\noindent\emph{Archival source: }\nolinkurl{proof/Tree-messages.md}\par\smallskip\noindent\emph{Tree messages instead of a full-tuple supremum}\par\smallskip
This is a concentration replacement in \hyperref[src:Separate-shadow]{Separate-shadow} (SS) for both P and S, not a matching lemma. Use the tag law of \hyperref[src:Short-locality]{Short-locality} §2 and the geometry of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} (AC), with \hyperref[src:Paired-exits]{Paired-exits}. Retain SS's \(U,\eta,\omega,K\), in particular \(K\le U^{11},\omega=U^{-35}\); for the anchor estimates take \(\xi=U^{-10000}\) or smaller. Instead of the second bound of (Q) it is sufficient here that \FitDisplay{N/\log N\ge U^{10^7}R^{100}.\quad\text{(Q+)}} Any new matching and endpoint requirements remain separate. Our conclusions are the same scaled one-, two- and three-position estimates as in AC, including the denominator estimate, and additionally, \textbf{simultaneously for every atom and every list of \(j\) distinct ordinary positions and prescribed individual labels}, \(1\le j\le |A|\), \FitDisplay{p_A(\text{all }j\text{ prescriptions})\le (U^4/N)^j .\quad\text{(TM)}} Both conclusions hold with the backup colors as well, before any collision conditioning.

\subsubsection*{1. Uniform local tests}

Use the three exposures of Short-locality, in particular its exact conditional replacement and the disjointness rules for any extra raw protection bits. Set \(\tau=U^{-60}\). We need single-sum estimates with coefficients fixed before these exposures, including nonnegative sums of the form \FitDisplay{\sum_y P_v(y\mid r) f(y)\prod_{z\in Z} T_z(y).\quad\text{(8)}} Here \(v\) is a variable position, \(P_v\) its ideal transition probability given parent label \(r\) (or initial marginal), \(0\le f\le1\) a prescribed function, and \(T_z(y)\) the normalized slot or physical tag at \(\{z,y\}\). There are at most six fixed names \(z\), pairwise far; omit inadmissible tag addresses and require \(y\) far from each of these names. Replace variable tags by 1 to additive error at most \(\tau/2\), including the omissions from the ideal sum. Indeed \(P_v(y\mid r)\le U/(2N)\), the addresses are separated, and the initial omissions cost at most \(12UR/N\). For a restricted law use its own probabilities and, at any unreachable parent, extend the stochastic kernel by a bounded probability row. No restriction on an earlier variable's eventual random value is used to justify (8): test every possible \(r\).

For detail on the simultaneous estimates, aside from the atom-tuple sums that we replace below, only bounded-length products are used in AC's averaging rule. In the two applications these are the pin sums, including the absolute majorants for (B); the single-label sums in (A), (D), (F), their stopped versions in SS and the final averages over guests; and the one-site protection, degree and witness tests including (I), (J) and (P3). There are at most 20 variable tags or raw bits per term: pin terms have at most one pin and the extra slot or predecessor edge, anchor tests involve a slot and at most three predecessor or tested edges, the fixed-guest averages at most two slots and two fixed skeleton edges, and the protection tests include only the indicated additional masks or common-neighbor factors. These are not the later path-stage common-neighbor tests. After division to unit scale the coefficient at a summation index is at most \(U^{20}/N\): transition or tag-test coefficients are bounded as in AC, and groups at one guest or predecessor have at most \(10N\) basic mass before dividing by \(N^2\). This bound does not incorporate an actual pin normalizer, which is replaced exactly as in AC. It also covers (8). All repeated fixed factors are outside these sums.

Thus with AC's at most \(RN\) terms, at most \(R\) occurrences of an address, and at most \(R^4\) dependency colors, the conditional range at a term is at most \(R^2U^{50}/N\) at each of the three exposures. This includes one possible normalized pin of size at most \(UD\). The number of colors times the sum of squared ranges is at most \(R^{10}U^{100}/N\). At tolerance \(\tau/10\) the same Hölder--Hoeffding estimate has failure probability at most \(2\exp(-\tau^2N/(100R^{10}U^{100}))<N^{-300}\) per exposure. The deterministic geometric omissions in the other tests, at most \(R^3\) terms per sum as in AC, also cost less than \(\tau/10\) on the ideal scale. The extra lists (8) use fewer than \(N^{30}\) choices: an atom, the variable and at most three prescribed positions with their labels, up to two attached anchor labels, a parent label, the choices of slot and incident edge tags, and the functions specified below. No list of \(K\) labels is tested. This fits the union allowance of AC. Retain the old tolerance \(\omega\) for all the other calculations.

In applying (8) enforce, in addition, separation from earlier assigned variable labels, the at most three prescribed labels, attachment labels, the guest and the primary's earlier direct neighbors as in the atom geometry. Any \emph{additional} forbidden set of at most \((K+10)R\) labels costs at most \((K+10)RU^7/N<\tau/2\) even on the tagged scale. Hence the local bound with all these restrictions is \(\tau\), uniformly over arbitrary eligible histories. This last estimate is deterministic; it does not use a concentration statement conditional on those histories.

\subsubsection*{2. At most three prescribed labels}

Root each atom as in its ideal transition law, with the primary attachment as incoming edge to the first position where applicable. Fix \(j\le3\) prescribed positions and labels satisfying all fixed-label restrictions. If a fully prescribed resource has zero tag the numerator vanishes. Otherwise multiply the unnormalized numerator by \((N/U)^j\) and set aside the tags on fully prescribed resources (including edges to attached anchors). Every fixed position now contributes an ideal factor at most one: its transition probability times \(N/U\). If its parent is variable, put this factor and the connecting edge tag on that parent. Otherwise the ideal factor is constant. A fixed vertex may have variable children, whose initial transitions are from its fixed label.

What remains is a rooted forest of variable positions. On visiting a vertex \(v\) in parent-first order pay its ideal transition \(P_v\), the slot tag, the incoming physical tag if any, the secondary tag if incident, and all the factors and tags just assigned to it from its fixed children. This uses at most \(1+1+1+j\le6\) tags. Each is centered at the current variable with mutually far other names: the two attached anchors, when present, are linked and far, and earlier variable choices enforce separation from the fixed labels. Thus (8) applies to each step, including the corresponding versions with backup tags.

To see the error without a product-of-suprema bound, temporarily remove the tags and the variable-label restrictions. All ideal future sums are at most one: the transitions are stochastic and every additional prescribed-label factor is at most one. Given the current variable value \(y\), the product of its prescribed-child factors and the ideal integral of all its variable descendant branches is a deterministic function \(f_v(y)\in[0,1]\). The outside components of the unvisited forest contribute just a scalar in \([0,1]\), depending on the preceding history but not on \(y\). This is the rooted-tree factorization; the final secondary edge carries a tag, \textbf{not} a second conditional transition. Use \(f_v\) in (8), and also test \(f=1\).

Compare the sums with the first \(h\) variable steps tagged and restricted and the remaining steps ideal, for \(h=0,\ldots,|A|-j\). At step \(h\) the conditional difference is at most \(\tau\) per unit of preceding mass by (8) with \(f_v\). The preceding mass is at most \((1+\tau)^{h-1}\), by the bound with \(f=1\) and positivity. This proves total error at most \(2K\tau\) in the scaled sum before restoring the fixed tags. In particular the normalization is \(1\pm 2K\tau\) by \(j=0\). If there are no variable steps the comparison is exact. For \(j>0\) restore at most \(3j\) fixed tags by the forest count and the factor \(U^j\) to work in units of \(N^{-j}\). The scaled error after normalization is at most \(8K\tau U^{4j}\le U^{13}\omega\), as required. Fully prohibited prescriptions have probability zero and are treated by the same geometric omission rules as before.

\subsubsection*{3. All orders}

For an upper bound only, visit \textbf{all} positions in parent-first order, charging each its own slot, incoming edge if present and secondary edge if present, together with its transition. At a prescribed position a single label costs at most \((U/2)^4/N\). At an unspecified position the sum over legal next labels is at most \(1+\tau\) by (8) with \(f=1\); ignore all future prescriptions at this step. This uses only the guest, one parent and at most one secondary label as fixed names, not a test on the list of prescriptions. The normalization bound of §2 gives \FitDisplay{\frac{(1+\tau)^K}{1-2K\tau}\left(\frac{(U/2)^4}{N}\right)^j
          \le (U^4/N)^j} for every \(j\ge1\). Hence (TM) holds on the same single event, without a union over high-order lists.

The other uses of (Q), excluding its separate matching input, are elementary small-set and placement bounds. For example the SS §3 prespecified-ball estimate needs \(100XU^2R/N\ll\omega\) and \(20MR/N\ll\omega\), both immediate from (Q+); the AC jump exponent \(\omega^2 N/(10^5U^{16}KT)\) exceeds \(300\log N\) by the choice of \(\xi\). All fixed-order omission and cap estimates there use only the displayed powers through \(R^{20}\) and polynomial factors in \(K,U,1/\omega\); the exponential \(U^{40K}\) was used to cover the full-tuple supremum, now replaced above. \(\square\)
\subsection{A Larger Surplus and the True Tagged Cost at Height Twenty}\label{src:True-tagged-cost}
\noindent\emph{Archival source: }\nolinkurl{proof/True-tagged-cost.md}\par\smallskip\noindent\emph{A larger surplus and the true tagged cost at height twenty}\par\smallskip
This is the exposure part of the \(x=6\) argument. Keep \hyperref[src:Unweighted-links]{Unweighted-links} (UL), \hyperref[src:Signed-probes]{Signed-probes} (SP) §§2,4 and all its references for the actual support conditions, signs and conditional, predeclared comparisons. In particular use \hyperref[src:Short-bridges]{Short-bridges}, the paired \(J_0\) law on P, the two separate separation conventions for ordinary and backup assignments, and no link-saturation test. Use \FitDisplay{U=10^{224},\quad U^{20}\le N\le10^{8100},\quad
 v=\log N\le N^{.00090},\quad T=U^{-6}N/v,\quad
 \alpha=3.77,\quad X=8.5\cdot10^{41},\quad Y=10^{105}.} Here \(\log_{10}(4480\log10)<4.014<.00090(4480)\). Use the \textbf{true} auxiliary physical reciprocal \(Y\) on both branches, and require \(a_A^{-1}<U^4\) on P. Increase the surplus in each pin offer to \(U^{-4.30}\); the protection caps, actual nominal color fit and unused-winner accounting at that surplus are separate obligations. In particular this is not a proof of a matching or of either terminal pressure.

\subsubsection*{1. Counts}

Keep UL's finite read and drift constants (including both paired factors), with \(1000U^{20}N^{-8}<U^{-139}\). Use \FitDisplay{q_0=3U^6v,\quad B_0,D\le U^{9.789}v,\qquad
 (V_b,V,R_h)=(U^{6.25},U^{10.20},U^{10.16})N^{.0019}.} These still absorb \(U^{.2}q_0v,U^{.2}B_0v\). Then \(K/T,B_0/N<U^{-10.19}\), \(e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\) and \FitDisplay{q_0+2U^{.2}q_0^2<U^{-7.74}N,\quad
 5V+q_0 V_b<U^{-7.68}N,\quad V/N\le U^{-9.762}.} Use the threshold \(U^{-9.96}\) for the initial two-step host test and \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-5.29},U^{-9.77},U^{-4.73}/D)N^{-.0002},
 \qquad (A_p,A,W)=(U^{5.517},U^{9.997},U^{4.957}D)N^{.00030}.} The indexed cost \(603(\ell+1)<U^{.226}\) gives \(4U^{9.96}+A+2<R_h<V/10\). We have \(A_pD/N<U^{-4.669}\), \(W/N\le U^{-5.23}\), and \(C_*/N<U^{-5.20}\) by \(5.517+9.789+.0012(20)-20=-4.670\) and \(4.957+9.789+.0012(20)-20=-5.230\). The last input uses \(C_*=10^3 XV/a_A+10W\) in P with the usual S convention.

\subsubsection*{2. Pin estimates}

Use the unmodified, direct and mixed classes of UL §2. Inflation by the common \(1+U^{-4.30}\) is included in the deterministic initial intensity and divided out in each normalized pin use: the excess intensity itself is \textbf{not} an additive error of the denominator test. The estimates \(5w_j/N,10w_j/N\) for the occurrence and trial majorants and the raw sum bounds in UL still apply (the intensity multiplier is below \(1.001\)); no conditional clipping, per-layer or grouping rule changes. Take per-exposure tolerances \FitDisplay{U^{-4.61},\qquad U^{-4.18},\qquad U^{-3.98}} times \(N^{-.0002}\). At the raw stage \FitDisplay{\max\{2(4.61+.03),2(4.18+.49),2(3.98+.60)\}=9.34.} The raw exponent exceeds \(N^{.999}/(U^{9.44}V)>N^{.01}\). At subsequent stages use \FitDisplay{\max\{9.22+.06,8.36+.62,7.96+1.43\}+.628=10.018 .} Thus, even allowing \(10^{10}<U^{.045}\), the exponent exceeds \(N^{.999}/(U^{10.064}D)>N^{.005}\). These estimates apply also to the auxiliary stops through the crossing. Summing over \(L+3\le300\) costs at most \(U^{-4.59},U^{-4.16},U^{-3.96}\), respectively.

In \hyperref[src:Weighted-erasure]{Weighted-erasure} take \(d_*=U^{-9.10}N^{-.001}\) and final thresholds \(U^{-7.70}\). Then \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\). The first chord exponents are at least \(d_*N/(2D)\), the second at least \(U^{-7.70}/(5d_*)\), each exceeding \(10^6v\). The initial omission and old-image charges are bounded by \(10^7U^{4.2}V/N<U^{-5.53}\) and \(10^5 U U^{-7.70}\). The resulting entrance cost \(10^5 A_pD/N<U^{-4.64}\) is before the extra mixed multiplier \(U^{.574}\); as before, use the aggregated direct lower cost \(400A_pD/N\) and the separate actual injection-ball cost, not this extra multiplier on a direct. The mixed drift \(800(L+1)U^{.5732}D\epsilon_1<U^{-4.13}\) and denominator cost \(10^3X^2U^{-4.55}<U^{-4.16}\) fit \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-4.55},U^{-4.14},U^{-3.91}).} In particular \(2\rho_0<U^{-4.30}\), \(2X\rho_D+\rho_0<10^{-20}\eta\), and at the tolerance in §3, \FitDisplay{2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-3.33}.}

\subsubsection*{3. Groups and messages}

Use \(\omega_g=U^{-8.43}\) also on the unweighted link precursor, with per-stage tolerances in UL §3 order \FitDisplay{U^{-8.95},\quad U^{-7.30},\quad U^{-8.87},\quad U^{-4.30},\quad U^{-8.46}} times \(N^{-.0002}\). Use the conditional raw three-direct computation as before. For the remaining raw lists with at most two direct tags \(2(8.46+1.22)=19.36\); at later stages \FitDisplay{\max\{2(8.95+.564),2(7.30+1.94),2(8.87+.54),
               2(4.30+4),2(8.46)+2\}+.628=19.656.} The exponents exceed \(N^{.998}/U^{19.77}>N^{.005}\), including the original split and paired factors. On products with at least two nonraw factors in the remaining class take \(R\le U^{1.22}\); their bias \(10^5R U^{-9.96}\), drift \(800(L+1)R\epsilon_0\) and omissions \(10^5RV/N\) are below \(U^{-8.71},U^{-8.52},U^{-8.51}\). These give the stated tolerance. Pure direct retains \(U^{-8.70}\) since \(100UV/N<U^{-8.75}\). Backup and extra-tag tests retain \(.01\) since \(100U^4(K+20)V/N<U^{-1}\).

Use the same bias/drift estimates with \(R=U^{.564},U^{1.94}\) and omissions \(100R(K+20V)/N\) to obtain regular and exceptional errors \(U^{-8.90},U^{-7.25}\). At the unique entrance \FitDisplay{800(L+1)U^{.94}\epsilon_p+100U^{.94}W/N<U^{-4.275}.} The raw first-row and witness drifts are below \(U^{-5.26}\). Thus \FitDisplay{K U^{-8.90}+3U^{-7.25}+U^{-4.275}<\bar K U^{-9.27}.} Use \(\tau_{\rm main}=U^{-9.27}\), the same single and adjacent approximations and the original all-orders upper rule.

\subsubsection*{4. Restorations}

In the independent old comparison use \hyperref[src:Early-directs]{Early-directs} §5 with threshold \(U^{-8.53}\): the exponent exceeds \(N/U^{19.5}>N^{.02}\). The preliminary \(U^{-7.65}\) and final \(U^{-5.97}\) comparisons persist by §1 and \(10^4X^3Y^2(U^{-7.66}+10^6Vv/N+V/N+U^{-8.53}+2U^{-8.70})<U^{-5.97}\). No larger-relation \(W\) term occurs at an old primary: the role-only veto is confined to an actual first position below a free pin. Use \(3(T/N)V(V+R_h)/N<U^{-5.51},\ 3T|F|/N<U^{-5.40}\). The unweighted sparse allowance is \(10U^{-9.75}\), the fixed-ball expression \(400XY^2[10^6(R_h+1)v+100(V+1)]/N<U^{-8.57}\).

The grouped and late-secondary exponents exceed \(N^{.01}\), since \(16.86+5/224,\ 12.70+2(.47)+12(.188)+3.779+6/224<.99(20)\). The same centered \(U^{-6.35}N\) tolerance is valid for the restricted one-position loss. Together with \(10^4(2X^3)W/N\) this costs \(<U^{-4.60}\) in (T2); the meeting term \(10^3YX^6 K/T<U^{-8.57}\) is separate. UL §5 gives the unweighted link precursor with \FitDisplay{4\cdot10^{12}\left(U^4\omega_g+\rho_0+2X\rho_D+
                     U^{-5.97}+U^{-4.60}+U^{-6.35}\right)<\eta/100.} This keeps the old \(U^{5.5}\omega_g\) in the other grouped tests.

Keep the predeclared signed orientations and all occupancy and fixed-primary mixed lists of SP §4, including the omitted-role rule. In its integrated bound the term \(2UX^6\) for a lost larger-relation role uses \textbf{one} possible secondary subcolor. More precisely the scaled two-position comparison costs at most \(2YX^6\): the scaled joint position factor, both normal slots, common normal physical tag and primary are covered by the six \(X\)'s, and the actual optional secondary is at most \(Y\). The fixed-anchor charge \(X^3\) and the corresponding ideal comparison are smaller. No restoration of an earlier conditional predecessor is applied to this actual summed loss. With the same summed role majorants in the two directions and the same base and comparison-only loss conventions, this yields \FitDisplay{10^7(10^3U^6 V+10^3 XV/a_A+20Y X^6 W)/N <U^{-3.50}.} The dominant powers including constants are at most \(-3.717\) on the first term and \(-3.55\) on the last. No signed assertion is made on the omitted terms themselves. Actual exceptional incidence, sorting and scalar comparisons, vacancy, and terminal estimates must still be supplied separately. \(\square\)
\subsection{Smaller A-B Error Cost: Trim Within the Tested Support}\label{src:Tuned-AB}
\noindent\emph{Archival source: }\nolinkurl{proof/Tuned-AB.md}\par\smallskip\noindent\emph{Smaller A–B error cost: trim within the tested support}\par\smallskip
This supplement keeps the allocation and parity proof of \hyperref[src:Path-AB]{Path-AB}, but removes the squared small-group fraction from the slack \(a\) needed to reach Stage C. The important distinction is between trimming a fixed row set \emph{before} a marked test and changing the terminal graph. The former has much smaller losses, whereas the latter can still cost an absolute \(O(aN)\) in a marked row.

\subsubsection*{1. Constants}

Retain the explicit upper bounds on \(\theta,\kappa,\delta,\lambda,\sigma_0,\sigma_1,\Gamma=\gamma_A\) of Path-AB §1 and any smaller later-stage bounds. Define \(p_-=7\lambda_-^2,\ \beta=p_-\delta_-/100,\ \epsilon=\beta/100\) as there. Use two separate loss scales, \FitDisplay{b_1=p_-^{2D}\delta_-^D,\qquad b_3=2p_-\sigma_{1,-}.} Instead of the Path-AB condition on \(a\) use \FitDisplay{0<a\le\min\left\{\frac{\kappa}{100},\frac{\theta}{10^4},\lambda_-^2,\,
       \frac{\Gamma\,\delta_-^2 \min(b_1,b_3)}{10^9(D+1)^2},\,
       \frac{\beta^4\delta_-}{10^9}\right\}.\quad\text{(TA)}} Retain \(b_*=p_-^{2D}\delta_-^{2D}\sigma_{1,-}^2\) for the auxiliary parameters and finite threshold, not for (TA). Take \(0<c,\xi\le\min(a/100,\Gamma b_*/(10^8(D+1)))\). This explicitly pays the \(4cN\) change in Stage-C §2 even at the old scale. Use the bulk bound and Path-AB (1) with this \(a,c,\xi\), and impose \FitDisplay{N^{1/10}\ge \frac{10^{10}(D+1)^4}{a\Gamma b_*}.\quad\text{(TA-size)}} In particular we still have all three numerical consequences (C0) of \hyperref[src:Stage-C]{Stage-C}, now using (TA-size) for the first one. The other two follow from Path-AB (1) since \(\delta\lambda^2\ge a\) and \(B_*\ge D+1\). No change to the argument in C or later is needed.

Use the actual marked-test error of the bulk proof: its last row of the error table through (P3) in \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff} is \(U^{18}b\), where its \(b=a/U^{20}\). Even allowing twice this amount for the indicated separate matching and backup errors, the raw marked (P3) test errors are at most \(2aN/U^2\). This is a precision already available with the same \(U\ge200/a\), not an estimate on the final masks or an extra smaller slack.

\subsubsection*{2. Independent uniform trimming}

Conditional on the initial skeleton/hub data, each raw \(Z_i\) is an independent Bernoulli sample of probability \(u_i+a\), and the inadmissible labels for it are deterministic. Let \(V_i\) be the deterministic allowed universe after deleting those labels. It differs from the whole host in at most \(R_*\) labels and, at any host, at most \(R_*\) rows omit it. The raw graph \(Q\) is independent of all these mask bits. These are the raw arrays of Path-tilt, not arrays derived by conditioning on successful bulk matching.

Independently in each row, trim \(Z_i\cap V_i\) uniformly to \(u_iN\) labels. The usual simultaneous size test in Path-AB leaves a surplus between \(aN/2\) and \(2aN\). For an unconditional probability calculation define the output on an insufficient row to be an independent uniform \(u_iN\)-subset of \(V_i\); that outcome is charged as a failure, not used in the embedding. In either outcome symmetry of the original bits implies that the output \(\widehat Z_i\) is uniform of size \(u_iN\) on \(V_i\). Consequently these outputs are mutually independent and independent of the raw graph. The bulk construction still uses the original protections, not the smaller trimmed masks. We may sample the independent thinning coins \textbf{after} fixing its outcomes; this does not change their joint law with the raw draws. On successful surplus, all occupied positions remain outside \(\widehat Z_i\).

Here and below the explicit estimates can use a common additive deviation \(N^{.9}\) for independent and hypergeometric sums of at most \(N\) indicators. Fewer than \((4N)^{6D+20}\) tests or intermediate intersections are made, with total failure probability at most \(2(4N)^{6D+20}\exp(-N^{.8}/100)<.01\) by Path-AB (1). Finite deterministic errors of at most \(100(D+1)^2(R_*+1)\) and cumulative deviations of at most \(100(D+1)N^{.9}\) are below \(a\Gamma b_*N/100\) with the explicit slack in (TA-size).

\subsubsection*{3. Verify all Stage A tests}

\textbf{Common neighbors with any mixture of rows (test 1).} First take the common neighbors in raw \(Q\) of the specified hosts \(S\), with forecast \((p-2a)^{|S|}N\) up to at most \(|S|\) omitted fixed sites. For each of the at most \(D\) distinct rows intersect successively with its uniform trimmed set. At a given step the expected fraction is \(u_iN/|V_i|\) on \(V_i\), and omitting the at most \(R_*\) labels outside it costs at most \(R_*\) more in the count. The mean differs from \(u_i\) times the current set size by at most \(2R_*\). Hypergeometric concentration and the preceding finite error allowance prove the direct product forecast in the actual trimmed masks. Replacing \(Q\) by \(H_A\) costs at most \(8DaN\) in the count, by the usual at-most-\(4aN\) change at each host. Replacing \(p-2a\) by \(d_A=p+(1+\delta)/n\) costs at most \(6DaN\) by telescoping. The smallest reference count is at least \(b_1N\). Thus (TA) gives relative error below \(\Gamma/10\). The argument uses mixed tuples of path and parity rows.

\textbf{Guest free/occupied patterns (test 2).} Work directly with the independent uniform trimmed rows. Drop the at most \(2D R_*\) rows with an inadmissible tested label. In every remaining row the probability of a pattern with \(f\) free and \(r\) occupied specified labels is the corresponding hypergeometric ratio, within additive \(4D(R_*+4D)/N\) of \(u_j^f(1-u_j)^r\). Indeed expose the statuses of the \(f+r\) labels successively; each factor differs from the indicated density or complement by at most \(2(R_*+4D)/N\). Concentrate the sum over independent rows. These errors fit the finite allowance, and their positive reference counts are at least \(b_*N\). In particular no division by \(|J_1|\) is charged to \(a\).

\textbf{Marked row (test 3).} The stronger (P3) estimate gives the raw \(Q\)-adjacency to the endpoint set of a guest at a label still free after trimming. Such a label was not removed by the deterministic exclusions and therefore meets (P3)'s distance condition. Changing the graph costs at most \(4aN\), and changing \(p-2a\) to \(d_A\) costs at most \(3aN\); the raw-test error is smaller than \(aN\). This is the only small-group scale charged to \(a\), and its target is at least \(b_3 N\), linear in \(\sigma_{1,-}\). By (TA) it has the required tolerance.

\textbf{Marked column with up to two other labels free (test 4).} Use the original raw masks and the already chosen endpoint images in the second (P3) test. Its forecast \(M_0=h_j|J_j|(u_j+a)^{|B|}\) is at least \(2\sigma_{1,-}^2\delta_-^2N\). By (TA), \(a\le 2\Gamma\delta_-^2 p_-\sigma_{1,-}/[10^9(D+1)^2]\). Therefore \(2aN/U^2\le a^3N/20000\) is below \(\Gamma M_0/100\), including in \(J_1\). Deterministic exclusions change at most \(2R_*\) of the qualified rows. Conditional on raw data and successful earlier assignments, the number of remaining qualified rows lost to trimming is a sum of independent deletion indicators, with each mean at most \(4a/\delta_-\) since \(|B|\le2\). Its mean is at most \(8aM_0/\delta_-\), and deviation \(N^{.9}\) suffices. Only the \textbf{initially qualified rows} can be lost. Replacing \((u_j+a)^{|B|}\) by \(u_j^{|B|}\) costs at most \(4a/\delta_-\) relatively. All errors fit \(\Gamma/10\) under (TA), (TA-size). We did not condition the raw marked test on the chosen trimmed outputs.

These concentration events are simultaneous with the raw size, combined atom and endpoint multiplicity events. For the test 4 thinning choices use the conditional failure bound just given, and for tests 1--2 use the independent unconditional mask law; no independence of the entire final matching and final masks is asserted. Test 5 is unchanged. The column deletion bound needed for the real parity witnesses still holds: independent trimming removes in expectation at most \(4aN/\delta_-\) incidences per column, and deterministic exclusions cost at most \(R_*\). Thus the previous \(10aN/\delta_-\) bound is available simultaneously with all the foregoing tests. The exact total and the actual parity parents of Path-AB are unchanged.

\subsubsection*{4. Stage B and C entrance}

The direct route uses the five tests in Appendix~\ref{src:Path-case}, Section 2, but does not construct or use a virtual scaffold. The explicit parity matching in Path-AB §5 uses no smaller value of \(a\) than ensures those tests and its displayed \(\beta^4\delta_-/10^9\) condition. It pays the same leaves, with the same parity and maximum-degree bounds. For B.v the density replacement and loss bound is \(8DcN+8D\). Compare this to \(\Gamma b_1N\), since B.v is a common-neighbor test with at most \(D\) mask factors, not a marked guest test. This is sufficient by (TA) and (TA-size). Therefore Stage C has exactly the original input including its explicit error tolerances and, separately, (C0). \(\square\)
\subsection{C: Larger Aggregate Window by a Strong Forest Coloring and Explicit Rescaling}\label{src:Tuned-C}
\noindent\emph{Archival source: }\nolinkurl{proof/Tuned-C.md}\par\smallskip\noindent\emph{C: larger aggregate window by a strong forest coloring and explicit rescaling}\par\smallskip
This refinement uses the same construction and notation as \hyperref[src:Effective-C]{Effective-C} §§1--5, hence \hyperref[src:Aggregate-core]{Aggregate-core} (C), \hyperref[src:Mixed]{Mixed} (M) and \hyperref[src:Variable-linear]{Variable-linear} (VL). Use \textbf{this} parameter table in place of the earlier table, not in its original-offset benchmark (§6). All rate changes are given below; the induced-slot proof is now recorded in C §1. None of the archived prior versions needs modification.

\textbf{Claim.} Put \(N=2n+1\). For integers \(n\ge10^{7200}\) the C conclusion holds for arbitrary families of trees of at most \(n\) edges apiece with total size at most \(nN\) and \FitDisplay{\sum_F\max(s(F)-1,0)\le\Gamma n^2,\qquad \Gamma=10^{-3620}/4,} where \(s(F)\) counts nonleaves. Thus the common abundance parameter \(\Gamma/162\) available to the other branches is \(10^{-3620}/648\). These estimates are sufficient and make no lower-bound or optimality claim.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Location
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Parameters
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
VL, regular-block classes & \(\eta=10^{-100}\) and \(\delta=10^{-140}\) unchanged; \(\rho=10^{-160},\ \theta=10^{-162}\) (heavy-site threshold), \(\beta=10^{-650},\ \gamma=10^{-1200}\). The exceptional \textbf{count cap} is still \(\rho^2 n\), not \(\theta n\). \\
VL §§1.2--4 & Good-site constant \(C_g=10^{160}\), host cap multiplier \(K=10^{166}\), exclusion bound \(\lambda=10^{-170}\), placement tolerance \(\varepsilon=10^{-148}\), mask discrepancy \(z_m=\rho^8\). Owner and sample constants unchanged. \\
M and C & \(c=\gamma/4\), \(\epsilon=10^{-20}\gamma^2\), \(D_0=\lceil64/\gamma\rceil\), induced-matching fraction \(\zeta=10^{-4}\gamma^2\). Keep \(B_*=10^{-302}\beta n,\ a=10^{-305}\beta\), all original caps on donors and per-guest forest placements, and all M parameters. \\
Threshold & \(n\ge \gamma^{-6}=10^{7200}\), \(b=2\lfloor\beta n/2\rfloor\), \(T=\lceil4\gamma n\rceil\). Thus \(b\ge\beta n/2\ge n^{.9}\), \(T/b\le10^{-549}\), \(1/n\le10^{-7200}\). \\
\end{longtable}

\subsubsection*{1. Induced-matching supply}

Use the strong forest coloring in \hyperref[src:Aggregate-core]{C §1}: the fraction of induced slots is at least \(\zeta=10^{-4}\gamma^2\), with endpoint degrees at most \(D_0\). All rate changes below refer to E's original quantitative recipe.

\subsubsection*{2. Heavy classes and placement caps}

Use the class widths and permutations of Effective-C §2 with this \(\theta\). Here \(r=2/\theta=2\cdot10^{162}\) and \(L=100r^3=8\cdot10^{488}\). There are at most \(100\rho^{-2}=10^{322}\) classes, and at most \(r(1+2/\theta^2)<10^{487}\) buckets per class. Consequently the number discarded by pruning rare buckets is below \(10^{322+487}\cdot100L/\beta<10^{1950}\), and at most \(10^{322}b\le10^{-328}n\) are lost in short final blocks. The total is below \(\rho^2 n\). At most \(6\cdot10^{487}/\beta\) block-bucket tests are needed, each failing with probability at most \(e^{-2L}\). The permutations, the heavy-load bound \((\rho/10+2\theta)n\) and the exact diagonal regularization of Effective-C §2 still apply, since \(2\theta n+b<.9\rho n\). In particular the primary payment uses only its own diagonal copies. All unplaced weights are at most \(2\rho t\).

The requirement \(T/b\le\rho^{100}/1000\) from the old VL parameter selection is replaced by the following direct verification of VL §2.1. For degree and later weight in units of \(T,t\) respectively, three good loads, the bad charges and the preassigned roles cost at most \(12000 C_g+2\cdot10^7+2r+20<K\). Both the one-insertion and fixed-host exclusions, measured as fractions of \(q\) or \(qt\), obey \FitDisplay{\begin{aligned}
 22(T/b)(1+K+14000+(2001+r)K)&<\lambda,\\
 22(T/b)(2K+2+32000K+K^2)&<\lambda,
 \end{aligned}} where \(q\ge b/22\) is the pool size. Also \(11KT<10^{-10}b\). The good-weight losses \(4t/C_g\) and final bad contribution \(2\cdot10^7t/C_g+2\rho t\) are within the slack of VL §§1--4; in the diffuse mean bound the loss \(4/C_g=4\rho\) is still within \(10^6\rho\). The mask and sample choices in §§1--2 therefore use the same eligibility bounds as before.

\subsubsection*{3. Masks and the split of tiny weights}

Use the random ordinary rule now just for \(\tau<\varepsilon^2/(1000\log n)\); in the intersection test take \(k_*=\lceil\log(1000\log n/\varepsilon^2)\rceil\). This is the Effective-C §3 rule with \(\varepsilon^2\) rather than \(\rho\). The three Hoeffding bounds there still succeed: \(z_m^2 b\ge
10^{-2560} n^{.9}\), and the mean intersection is at least \FitDisplay{.001 b(\varepsilon^2/(1000\log n))^7\ge n^{.57}} by \(\varepsilon^2=10^{-296}\ge n^{-296/7200}\) and \(1000\log n\le n^{.005}\). This beats \(\exp(2(\log n)^2)\) tests using the Chernoff exponent one third of the mean. Owner choices and both sample-expansion estimates in Effective-C §3 are unchanged. The per-owner cap \(2000\) and all owner charge caps are unchanged.

For mask discrepancy (1) of VL, the usual exceptional guest count holds since \(2z_m/(\sigma_m\rho)<\varepsilon\) for \(\sigma_m=.001\). In the deterministic rule \(\lambda<\min(\sigma_m\rho/2,
\sigma_m\varepsilon/6)\) and \(\sigma_m\varepsilon/12000>\rho\); these are the reachability and terminal-weight requirements of VL §3.1. Since \(2\rho<10^{-10}\varepsilon\), its bounds (2) hold without change. The deterministic exceptional-tip argument still uses \(k=\lceil\log(1/\tau)\rceil\le k_*\) and \(k\tau<.05\).

In the random rule of VL §3.2 the mask integration still gives at most \(4\rho^4 q\) exceptional guests, but for the others use denominator error \(2\lambda q\) instead of \(2\rho^4q\) since exclusions can now be larger. The crude denominator \(.95\sigma_m q\) remains. For a fixed host before stopping, the total conditional mean upper bound, and lower bound on completion, now have errors at most \(10^5\lambda t\) in place of \(\rho^2t\). Indeed the mask weight error, basic exclusion loss and exceptional guest mass in units of \(qt\) are bounded by \(z_m,\lambda,4.04\rho^4\) respectively; divide by \(\sigma_m-2\lambda\) on the good denominators, allowing another \(2.2\lambda\) in the numerator for perturbation, and charge the exceptional mass additionally at \(.95\sigma_m\). Include the factor \(b_x\le1.02\). At guests also masking another prescribed site the crude two-mask bound is still \(.003t\). The chord calculation of Effective-C §3 gives error \(\varepsilon t\) with failure probability \(\le2n^{-125}\) per test; \(10^5\lambda<\varepsilon\) suffices for (2). Finally \FitDisplay{2\cdot10^5\varepsilon+2\cdot10^7/C_g+10^6\rho+100\rho
   <\delta/10,} so the mean load, sample compensation, heavy error, initial roles and core losses in VL §3.3 fit in the same ledger. Internal payment and the regular factor in VL §4 are unchanged.

\subsubsection*{4. Remaining quantitative checks}

\begin{itemize}
\tightlist
\item
  \textbf{Exceptional and donor scales.} Here \(f\le10^{-320}n\), \(p\le2\epsilon n=2\cdot10^{-2420}n\) and \(|D|\le2\epsilon n\). Use \(b\le10^{-650} n\) instead of \(b\le\rho^5n\) for donor rounding, still less than \(h/100\). The donor intervals and header losses in Effective-C §4 still fit: e.g.~far \(2f/\chi\le2\cdot10^{-218}n<h/100\) and near \(2(f+22\eta M_0+3)/.01<h/100\). Both M tests \(10^6D_0\epsilon<10^{-300}\beta\) and \(10^6J\epsilon<\rho^3\) hold. The three-cell argument now has \(m\ge1/(150\gamma)>10^{1197}\) when used. At this threshold the heavy-pair error bounds \(2(10^{32}m^{.01})^3<10^{-100}m\) and \(20018(10^{32}m^{.01})^3<10^{-100}m\) still hold. Moreover \(4m^2\exp(-10^{-6}m^{.01})<.01\) already there, and the exponent beats \(2\log m\) increasingly thereafter. The guard and spread inequalities requiring \(q>K_0\) or \(p>K_0\) are unaffected; they do not rely on the three-cell threshold in the small remainder.
\item
  \textbf{Unrestricted guests.} We have \(D_0\le65/\gamma<an\), \(2\epsilon n/a<h/20\), \(p<\zeta n\) and \(D_0p\le130\cdot10^{-20}\gamma n<B_*=10^{-952}n\). The C §4 and §5 tests become \FitDisplay{4\epsilon n/B_* + 2D_0p/(\alpha n)+(2p+1)/n<10^{-11},\qquad
   2D_0^2 p/(.03n)<6\cdot10^{-15},\qquad
   2D_0 n^{-1/3}\le130\gamma .} These suffice for the same forest placements and anchored compatibility estimates, including the two union bounds of Effective-C §5. The advertised far bound \(10209m+(J+200)p+(10^{10}+1)q<10^{-190}n\) also holds.
\item
  \textbf{Final shares.} Replace \(\ell\ge10^{5000}\) in Effective-C §5 by \(\ell\ge10^{650}\). This still gives \(6\ell\exp(-10^{-11}\eta^2\ell)<.01\). We have \(1/b,\ell/(2n)<10^{-200}\) and \(B_*/b\le2\cdot10^{-302}\); all remaining final-cut and chunk estimates of that section thus apply literally. Counts and colorings remain integral.
\end{itemize}

The C corollary with these parameters gives \(c\epsilon=
10^{-20}\gamma^3/4=10^{-3620}/4\), as claimed.
\subsection{A Smaller Stage D Interface}\label{src:Tuned-D}
\noindent\emph{Archival source: }\nolinkurl{proof/Tuned-D.md}\par\smallskip\noindent\emph{A smaller Stage D interface}\par\smallskip
This supplement keeps \hyperref[src:Stage-D]{Stage-D}'s construction, its exact path and degree budgets, and all eight setup tests. It improves its sufficient parameter choices, without using a later stage or changing the data at C. There are two changes: do the terminal-index tests in \textbf{relative} precision before adding outer paths, and apply the support-relative version of the path-packing tests after. The very small support fraction now affects only a direct size requirement, not either error in the allocation hierarchy.

\subsubsection*{1. Parameters}

After \hyperref[src:Stage-C]{Stage-C}, set \(k=L_D\ge5,\ L_C\ge3k,\ D\ge3L_C\); thus the path-packing call order is \(k\), not \(2L_D\). Require \(\lambda\le\delta_-^2/100\) as before. Set \FitDisplay{\tau=\min(.01,\delta_-/10,\lambda_-^2/2),\quad
 Q=(100k/\tau)^{10},\quad
 \zeta=(\delta_-\lambda_-\sigma_{0,-}\sigma_{1,-}/100)^{12k}.} In place of (D0), take \(0<\gamma_D\le.01\) and \FitDisplay{\begin{aligned}
 0<h&\le\min\{\tau/Q^3,\ \gamma_D/(10^5 k^2 2^{6k}Q^2)\},\\
 0<\Gamma=\gamma_A&\le
 \min\{10^{-5}/D,\ h/[10^9(D+1)^3 2^{4k}]\}.
 \end{aligned}\quad\text{(TD)}} Besides Path-AB and C, require \FitDisplay{N^{1/10}\ge \frac{10^{10}(D+1)^4}{\Gamma\zeta^2}.\quad\text{(TD-size)}} For the outer-path call require either \hyperref[src:Relative-Path-PN]{Relative-Path-PN} with support parameter \(\zeta\) (including its (D1)), or the scaled-reserve implementation of the same relative tests in \hyperref[src:Tuned-E]{Tuned-E}, with \(h_0=h\zeta\) used for its (D1). A nonzero count below always has target at least \(2\zeta N\) before or after the appropriate path-survival factors. To check this in the indexed tests, there are at most \(2k\) edge factors of size at least \(\lambda_-^2\), at most \(2k\) vacant-site fractions of size at least \(\delta_-/2\), at most \(3k\) marked-index fractions of size at least \(\lambda_-/2\), and an outside factor at least \(N/3\). The guest tests use at most \(6k\) old mask factors and group/terminal/anchor fractions, all bounded below by their indicated lower endpoints divided by two. The single-star tests with nonempty anchor supports use \(\sigma_{1,-}N/8\) anchors or more, by C. These estimates leave room for the at most \(2k\) indices dropped temporarily in the path lemma.

\subsubsection*{2. Relative terminal-index sampling}

Use the same notation \(m=N-1,\rho=\lambda-1/N,F=\delta+10\rho,w=F-2\rho\) and select the uniform \(\rho N\)-subsets \(I_s^-\) of \(I_s^C\) independently across \(J_0\), as in Stage-D §2. For the calculation compare everything to full-\(N\) normalized targets; the active-set fractions differ by at most \(2/N\) in each factor. Set \(G_0=1000(D+1)\Gamma\) and \FitDisplay{\eta_D=10^5(D+1)k\,2^{2k}\Gamma.} For clarity, the outcome we need is all the Stage-D §2 estimates at relative error \(\eta_D\), order \(k\), including (D-old). Also require all-free tests at up to \(2k\) labels in \(J_0\) together with at most \(k\) disjoint terminal indices, under the same different-index restrictions. The latter will be used when expanding the final occupied-label tests.

\textbf{Index products.} The inclusion--exclusion calculation is the one in Stage-D §2. The probability for each positively stipulated selection is exactly \(\rho N/|I_s^C|\), canceling the \(|I_s^C|\) factor in that C count. Every expectation in the expansion has relative error at most \(G_0\), since its C row lists have size at most \(3k\). In the signed sum the main term for each affected row is \(F-2\rho\), whereas the sum of absolute main terms uses \(F+2\rho\). Consequently the absolute error is at most \(G_0[(F+2\rho)/(F-2\rho)]^{2k}\) times the target, at most \(2^{2k}G_0\) relatively. The errors are bounded separately before summing. This does not require common signs on errors in different C tests.

\textbf{Guest patterns: test only the old free sites.} Fix three lists: sites required free \(L_+\), sites required occupied \(L_-\), and indices required terminal \(T\). All indices of the tested sites are distinct from one another and from \(T\), as in the specified \(J_0\) tests; there are at most \(3k\) indices overall, including the extra all-free tests above. Write \(f_x(s)\) for the old free indicator, and \(m_j(s)\) for the indicator \(j\in I_s^-\). If \(j(x)\) is the index of \(x\), its new free indicator is exactly \(f_x(1-m_{j(x)})\); the occupied indicator is its complement. For a fixed row expand the exact product \FitDisplay{\prod_{j\in T}m_j
  \prod_{x\in L_+}(f_x-f_xm_{j(x)})
  \prod_{x\in L_-}(1-f_x+f_xm_{j(x)}).} Every signed monomial requires some old free sites and \(r\le3k\) sampled indices. A sampled index forces \textbf{both} its sites to be old free; explicitly add both to that monomial's old-free list, counting its original tested site only once. The resulting list has at most \(2(|L_+|+|L_-|+|T|)\le6k\) distinct labels. No old occupied-status tests or joint model of the two labels of an index is needed. The needed old all-free count over \(J_0\) is within relative \(G_0\) of \(|J_0|F^{b}\) for a list of \(b\) labels by the unrestricted A test 2. As before, the changes of at most \(\lceil\sqrt N\rceil\) rows' status per label during C and \(10/N\) in the old free fraction are absorbed by (TD-size).

Conditional on such an all-free row, the mark requirement has probability \((R)_r/(M_s)_r\), where \(R=\rho N,\ M_s=|I_s^C|\) and \((u)_j=u(u-1)\cdots(u-j+1)\). By C.v, \(R/M_s=(1\pm2G_0)x_0\) for \(x_0=2\rho/F^2\). The ratio of the falling-factorial probability to \((R/M_s)^r\) lies between \(1-r^2/R\) and 1, by multiplying the factors \((1-i/R)/(1-i/M_s)\). Here \(r^2/R\le18D^2/(\lambda_-N)\le G_0\) by (TD-size), \(R\ge\lambda_-N/2\), \(r\le3k\) and \(k\le D\) in both order conventions. Thus the expected row sum for a signed monomial has absolute error at most \(25kG_0\) times its positive model value \(|J_0|F^b x_0^r\), even though the \(M_s\) may vary by row.

The signed model values sum to \(|J_0|(2\rho)^{|T|}w^{|L_+|}(1-w)^{|L_-|}\): a sampled index gives \(F^2x_0=2\rho\), a free site gives \(F-2\rho=w\), and an occupied site gives its complement. The absolute sum of the model values replaces those last factors by \(F+2\rho\) and \(1+F+2\rho\). The ratio at each ordinary site is less than \(1.1\), using \(\delta\le .01\) and \(\rho\le\lambda\le\delta_-^2/100\). Hence the relative error in the whole expected count is at most \(25kG_0(1.1)^{3k}\le25kG_0 2^k\), within the original allowance \(\eta_D\), even after the concentration below. Concentrate the original indicators, not each signed term. This proves the same mixed free/occupied and terminal conclusions without sampling exclusions or reconstructing all old status patterns. With the \hyperref[src:Total-order]{total-order option}, the same expansion calls only for at most \(2l\) old labels when its tested lists have total size at most \(l\).

\textbf{Anchor tests.} For (D-old) the two terms in the subtraction have main terms \(2\rho F |J_0|\) and \((2\rho)^2|J_0|\), with relative error at most \(4G_0\) by C.v, C's disjoint-index Quasi 8 and the same single-index thinning. Their total absolute error divided by the difference target is at most \(8G_0\). In the adjacency tests at a single row, the old sets are treated as in Stage-D §2, and the new anchor-side classes are a uniform thinning of the \(I_s^C\) tests. Their conditional expected degree is within \(G_0\) relatively. All unchanged tests keep their C tolerances; the cross-side structure of the new anchors is exact.

Concentrate to additive \(N^{.9}\) as in Stage-D §2, using Azuma for the permutation exposure, or independent row indicators. The same probability bound \(2(4N)^{8k+20}\exp(-N^{.8}/(100k))<1\) applies, also for the extra all-free tests (there are at most \(2k\) sites and \(k\) indicated indices per such test). Under (TD-size) an \(N^{.9}\) deviation and the at-most-one-site active/full errors are together below \(G_0\) relatively at each positive target. All the stated estimates fit \(\eta_D\).

\subsubsection*{3. Outer pieces and all post-packing tests}

In the one-block Path-PN inputs of Stage-D §3 the pressure calculations now use relative errors \(\eta_D\), including the joint free/fixed-terminal and old-anchor/free counts on different indices. The same three hypotheses hold with accuracy \(h\). For the one- or two-neighbor common counts, sum the appropriate two side terms, then replace \(wN\) by the exact active free size (difference at most one); error at most \(2\eta_D\) relatively. For anchor adjacency, sum the old and new anchor contributions to \(d_C(4\rho N)\); the error is at most \(2\eta_D N\), below \(hm\). For pair pressure the main terms are \(8\rho |J_0|/N\) for both-free roles and \(4\rho |J_0|/N\) for each of the two anchor-free orders. The denominators are \(wN\pm1\); the relative count corrections and these denominators cost below \(10\eta_D\) relatively, hence below \(100\eta_D\) absolutely. The \(100/N\) conversion to \(d_C-d_D\) is negligible by (TD-size). The remaining density and slot slack requirements are unchanged.

For the Path-PN vacancy tests freeze the restrictions as in Stage-D §4. The largest indexed test uses at most \(2k\) edge factors and \(2k\) slot factors, meeting the \(4k\) factor/multiplicity/star limits. The test count and rank conditions of Path-PN do not require the larger \(2L_D\). All-free row tests used to expand occupied sites have at most \(2k\) vacancy factors. Their list was checked in §2. Each physical ratio \(d_D/d_C\) and affected slot ratio is at least \(.9\), by the exact eight-edge removal, \(\sigma_0\le\lambda/10^4\), and \((w_s-6\rho N)/w_s\ge .9\). Thus even the absolute \(Q^2hs\) error in the support-scaled option is relative at most \(2^k Q^2h\) to the actual test prediction, since a product of \(4k\) factors of size at least \(.9\) exceeds \(2^{-k}\). Terms restored after dropping coincident physical tokens cost at most another \(hs\), by the explicit size requirement; enlarge the relative error by a factor two. In this application original test coefficients are zero or one, and all zero supports are exact.

For the indexed tests the reference targets are exactly obtained, up to the stated one-site corrections, by turning \(d_C,w\) into \(d_D,w'=\delta+2\rho\); the marked index quotas are unchanged. Anchor adjacency and one-label/anchor-free counts use the same multiplicative transfer. For a guest-pattern test at order \(k=L_D\) requiring occupied labels, expand their complementary free indicators. In summing errors at most \(k\) model factors change from \(1-w'\) to \(1+w'\), since the absolute sum over subsets has these latter factors. Their ratio product is at most \(2^k\). No comparison to a support of order \(m\) is made: the proportional estimates apply individually to the all-free terms. The unchanged tests for \(J_1,J_2\) remain at the C errors. All active/full conversions are also within the (TD-size) slack.

Combining these errors gives at most \(10\cdot 2^{2k}(\eta_D+Q^2h)\) relatively, below \(\gamma_D/10\) by (TD). The exact density and equation (23) follow from Stage-D §§1,4 unchanged, as do all forbidden-set, terminal-count and distinctness requirements. All the explicit size constraints are monotone conditions on \(m\) or \(N\) and are separate from the tolerance losses. This completes the tuned version. \(\square\)
\subsection{Scaled Reserves and a Smaller Stage E Tolerance Loss}\label{src:Tuned-E}
\noindent\emph{Archival source: }\nolinkurl{proof/Tuned-E.md}\par\smallskip\noindent\emph{Scaled reserves and a smaller Stage E tolerance loss}\par\smallskip
This alternative to the \textbf{parameter choices} in \hyperref[src:Path-PN]{Path-PN} and \hyperref[src:Stage-E]{Stage-E} gives the same output with the complete set of tests, including small \(J_1\) anchor classes. It uses \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} unchanged. It does not require a stochastic analysis of the backup placements.

\subsubsection*{1. Multiplicative vacancy tests}

Retain Path-PN's hypotheses \(k,\tau,Q,h\) and its three distribution conditions. Use tests with coefficients in \([0,1]\) only; each nontrivial vacancy test must have \textbf{predicted sum} at least \(\zeta m\), \(0<\zeta\le1\). The unmatched-path counts in the algorithm are separate additive tests. Put \FitDisplay{h_0=h\zeta,\qquad Z=Q h_0^{-2k},\qquad \mu=(h_0/(100kZ))^4 .} Compute (D1) with \(h_0\) in place of \(h\), including in the matching call. The conclusion is now that every nontrivial vacancy test has relative error at most \(Q^2h\), rather than error \(Q^2hm\) in absolute units. As in Path-PN §4, at most \(2k\) repeated-token terms may be removed from each test before matching and restored afterwards. The lower bound on prediction can be imposed \textbf{before} those omissions.

Indeed keep the original fractional laws, including their \(Qh\) pressure errors and \(Q/m\) pair cap. In Path-PN §3 reserve with probability \(h_0\) and use tolerance \(h_0\) for concentration of the two law totals and the unreserved resource masses. The original bounded-differences proof only uses the pair cap and original resource load at most one, so (D1) with \(h_0\) suffices. After normalization an ordinary unreserved resource's load is within \(4Qh\) of the target usage: the old error is at most \(Qh\), and the rescaling and concentration cost at most \(8h_0\). Its load is below one because the target vacancy is at least \(\tau\); this follows for a slot from \(w_{sa}-g_{sa}\ge\tau m\), and for an edge from \(d'_{ab}\ge\tau\). The pair cap of the ordinary law is still \(4Q/m\).

For terms touching no reserved token the predicted vacancy product changes by a relative factor at most \FitDisplay{(1+4Qh/\tau)^{4k}-1 \le 32kQh/\tau ,} also bounding the possible decrease. This can be summed against the original predictions without cancellation. The terms involving reserved tokens, the matching error, backup changes and omitted indices together cost, in absolute units, at most \FitDisplay{(32k^2 h_0 +\mu+96 k^3\sqrt\mu)m+2k
 \le 200 k^3 h_0m,} by exactly the star, incidence and deterministic repair bounds of Path-PN §3 with the smaller reserve. Divide by \(\zeta m\); the total relative error is at most \((32kQ/\tau+200k^3)h<Q^2 h\). Empty tests are exact. This proof also applies in the one-block option.

\subsubsection*{2. Application to E}

Keep \(k=2L_E\), with \(L_E\ge 8\) here. Use \FitDisplay{\begin{aligned}
 \tau&=\min(.001,\sigma_{0,-}\lambda_-,\delta_-)/10,\qquad Q=(100k/\tau)^{10},\\
 \zeta&=\min(\tau^{10k},\sigma_{1,-}\tau/100),\\
 0<\gamma_D&\le\min\left(\frac{\gamma_E\tau^3}{10^{10}kQ^2},
                                      \frac{\tau^4}{10^6 Q^3}\right),
 \qquad h=10^6\gamma_D/\tau^3 .
 \end{aligned}\quad\text{(TE)}} Retain \(m\ge(10^5/\gamma_D)^{20}\) and use the modified (D1) above. The minimum in \(\tau\) no longer includes \(\sigma_{1,-}\). For verification impose also \(N^{.4}\ge 2/\sigma_{1,-}\) so each \(J_1\) guest has at least \(\sigma_{1,-}N/2\) remaining paths.

No earlier use in Stage-E §§1--3 of the tolerance or density lower bounds is lost. The projection still satisfies \(\exp(30L_E/(\delta_-N))-1\le\gamma_D\) and \(km^{-.4}\le\gamma_D^2\). The lower bounds on \(d'_{ab}\) use only \(\sigma_{0,-}\lambda_-\); all absolute errors on the \(J_1\) quota terms use \(N^{1.6}\), not its reciprocal relative mass. The eligibility tests, path counts and three-bit repairs concern \(J_2\) only. These computations use the index tests through order \(L_E\) and one- and two-label tests, and do not need \(L_E\ge20\).

For Stage-E §4 the predictions for the surviving \(J_0,J_1\) paired indices and stars are within relative \(1000 k\gamma_D/\tau\) of their new reference sums. A positive paired-index reference is at least \(m\tau^{5L_E}/2\), since the normalized masks, terminal fractions and block densities are at least \(\tau\). A positive single-star reference is at least \(m\tau\min(\lambda_-/2,\sigma_{1,-}/8)\). Both bounds exceed \(2\zeta m\). Thus §1 applies, and \FitDisplay{1000 k\gamma_D/\tau + 2Q^2h < \gamma_E/10 .} All other tests are unchanged, and both normalization conventions are covered as before. In particular the small \(J_1\) support enters the order threshold through \(h_0\), \textbf{not} the tolerances \(\gamma_D,h\) passed to the preceding steps.
\subsection{A Larger Correction Stock at F}\label{src:Tuned-F}
\noindent\emph{Archival source: }\nolinkurl{proof/Tuned-F.md}\par\smallskip\noindent\emph{A larger correction stock at F}\par\smallskip
Use \hyperref[src:Stage-F]{Stage-F} with the following two changes: \FitDisplay{L= L_F = 8,\quad L_E\ge L,\qquad
 \sigma_{1,+}\le\chi\sqrt{\frac{\gamma_F}{10^5L}} .\quad\text{(TF)}} Retain \(\gamma_E\le\min(\gamma_F/100,\chi\delta_-^2\sigma_{1,-}^2/10^4)\), the other stock bounds and (F1). We justify both changes. This is a strengthening of the sufficient input window, not an extra assumption about the positions of the anchors.

For a fixed host \(x\), the number of paths in \(J_1\) with \(x\) as an anchor is at most \(3\sigma_1^2N\), by the \textbf{initial} test on \(j(x)+k(x)\) from Stage-F §2. Here each of the two centers is at most \(\sigma_1^2N\) and the relative error is at most \(3\gamma_E\). Corrections can prescribe \(x\) on at most \(2\gamma_E N\) further paths, since its discrepancy moves toward zero in units of two. In total, \(x\) is a fixed position on at most \(4\sigma_1^2N\) paths, rather than the crude \(2\sigma_1 N\).

The correction loop is unchanged. In particular \(14\sigma_1<\chi/10\) by (TF) and \(\gamma_F\le .01\), so its free-choice and exclusion bounds hold. In the predictable hit sum in Stage-F §3, fixed \(x\) contributes at most \(8\sigma_1^2 |Y|/\chi\); fixed labels of \(Y\) give at most the same again. Two-free-position costs are unchanged. Thus \FitDisplay{\sum_i \mathbb E_{i-1} X_i
 \le (16\sigma_1^2/\chi+22\sigma_1^2/\chi^2)|Y|
 \le \frac{38\gamma_F}{10^5L}|Y|
 < \frac{\gamma_F}{1000L}|Y|.} The target-ratio bound still holds since \(11L\sigma_1^2/\alpha\le11\gamma_F\chi^2/(10^5\alpha)\le 11\gamma_F/10^5\). This proves all the original error bounds.

The local checks in F use at most two host labels for extending a path and the degree and two-site guest tests. The high-order tests are merely carried forward at order \(L\): \((4N)^{9L}\) still exceeds the number of choices of their five sets and one fixed host and of the single-star tests when \(L=8\). The bound in (F1), with this value, still gives the union estimate: using \(\log(4N)\le2\sqrt N\), its final term gives \(\gamma_F B N/(800L)\ge125 L\sqrt N\). No larger order is used. In \hyperref[src:Effective-G]{Effective-G} and \hyperref[src:Wider-G]{Wider-G} use this \(L=8\) in the supplied test order and keep 20 as a conservative multiplier in the error and size bounds. The only common-neighbor tests required for G have \textbf{total} order at most eight. All three row lists and both host lists in an individual translated test therefore meet the smaller order. The factor \(400\gamma_F\) remains valid.
\subsection{Two Credit Tolerances for the Ordinary Matching}\label{src:Two-epochs}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-epochs.md}\par\smallskip\noindent\emph{Two credit tolerances for the ordinary matching}\par\smallskip
Use \hyperref[src:Short-rigid]{Short-rigid} with \hyperref[src:Rigid-four]{Rigid-four} (R4) and \hyperref[src:Predictable-repair]{Predictable-repair} (PR) for ordinary matching and reserve traversal only. Keep the initial fractional and tag estimates, actual pressure assumptions, link, role and separation rules, simultaneous lists, weight normalizations and conditional reserve comparisons. In particular we still require PR's (PB), the corresponding raw backup tests, and the incidence bound \(B(a)\le T\) at every anchor carrying an ordinary atom. Here \FitDisplay{U\ge10^{257},\quad X\le U^{.2},\quad N\ge U^{48},\quad
 v=\log N\le N^{.0004},\quad K=\lceil100U^5\rceil,\quad
 B=2K+2\le U^{5.01},\qquad T=U^{-18}N/v .} The hypotheses concerning exposure, stopped anchor estimates, terminal errors and sizes are separate.

\subsubsection*{1. Deterministic schedule}

Keep \(\nu=U^{-5.95},\ \lambda=U^{-11.25},\
J=\lceil6.10\log U/\lambda\rceil\). Let \(j_0=\lceil\log U/\lambda\rceil\), and for \(0\le j<J\) set \FitDisplay{\beta_j=\begin{cases}U^{-6.03}&j<j_0,\\
                       U^{-5.38}&j\ge j_0,\end{cases}\qquad
 s_j=1-\lambda(1+\beta_j),\qquad
 S_0=1,\quad S_{j+1}=s_j S_j .} Thus \(J\lambda<U^{.02},\ s_j^{-B}<2,\
U\le S_{j_0}^{-1}\le U^{1.01},\
U^{6.10}\le S_J^{-1}\le U^{6.13}\) by \(1-s_j\le-\log s_j\le(1-s_j)/s_j\). The second tolerance is deliberately larger. We use it only after verifying that the weight left active in each test is small.

Everywhere in the ordinary process replace \(s^j\) by \(S_j\) and the one-round survival by \(s_j\). Thus the original mark probabilities are \(\lambda w_f(j)\) with weights \(w_f(0)S_j^{-(k_f-1)}\) on survivors of rank \(k_f\). Normalize a size-\(l\) codegree by \(S_j^{l-1}\), and keep the same conditional auxiliary update ignoring those \(l\) removals. Unit degrees and credits must stay within \(\beta_j/8\) of their initial values after round \(j\), and hence on entry to the next. There is no reset at \(j_0\). As before the conditional chance of any incident mark is \(\le(1+\beta_j/8)\lambda\), so the independent extra removal attaining survival \(s_j\) exists and has parameter \(\le2\lambda\). All one-step arguments of the cited notes now use these deterministic values at that round. We always expose the whole first failing round; later increments are zero.

\subsubsection*{2. Initial data and codegrees}

Retain the actual saturation cap \(\lfloor T/(UK^2)\rfloor\). We have \(8UK^2/T<U^{-18.95},\ K/T<U^{-24}\), and \(T/Y_*>N^{.59}\) at \(Y_*\le U\). Retain the heavy-primary chord and all backup-mass conditions. Use the ceilings \FitDisplay{b_2^{\rm all}=U^{-17.35}/v,\qquad
 b_l=U^{-27.35}N^{-\alpha_l}/v,\qquad
 b_l^{\rm res}=U^5N^{-1-\alpha_l},\qquad
 \alpha_l=.235\min(l-2,4)+.344\max(l-6,0).} The middle family starts at light pairs; for the rigid ordinary quadruples only use \(\alpha_4^*=.370\). Restricted statuses and this fixed classification are unchanged.

All starting ratios are below \(1/4\). The heavy and single-label light estimates \(20X^3T/N,\ 2UX^3T/(UK^2N)\) fit as before, and \(U^{13}/N+U^{24}/N^2\) fits the light remainder. For the larger lists use the counts of R4 §2:

\begin{itemize}
\tightlist
\item
  For \(d\ge2\) and \(r\le1\), compare \(U^{28.45+5.7(d+1)}v\) with \(N^{.312d+.436}\), since \(l\le2d+2\). At \(d=2\) there is already a gap \(48(1.06-.0004)-45.55>5\) in powers of \(U\). For \(r=2\) replace \(d+1\) by \(d+2\) for \(d\ge3\); at \(d=2\) use the actual \(l\le3\).
\item
  For \(d=1,l=3\) the two bounds are \(U^{34.15}vN^{-.765}\) and \(2^8U^{29.55}vN^{-.765}\). At \(l=4\) they are \(2^9 U^{29.55}vN^{-.630}\) on the rigid part and \(2^9U^{29.55}(T/N)vN^{-.530}\) otherwise, using the fixed-guest attachment count \(\sum |A|\le T\). Here \(48(.630-.0004)>30.2\).
\item
  The restricted higher ratios are at most \(U^{5.7t-8.9}N^{-.312t+.564}\) for \(t\ge2\); \(48(.624-.564)=2.88>2.5\). Keep the restricted pair upper already imposed.
\end{itemize}

Use the entered ordinary and light bounds \(\bar b=U^{-11.22}/v,\ \bar b_{\rm L}=U^{-21.22}/v\). In particular \FitDisplay{8J\lambda(2\bar b+B^2\bar b_{\rm L})<U^{-6.03}/32.} The split variance proof of R4 §3 applies with \(6.13\) in place of \(6.4\), slope \(a=.235\) through size five and \(.344\) thereafter, and rigid increment \(.135\). At tolerance \(1/4\) the exponent exceeds \FitDisplay{\min\{N^aU^{-11.22},\ U^{11}v,\
                              N^{.135}U^{-6.24}\}.} The last term occurs only for triples. Indeed the variance is at most \FitDisplay{2J\lambda\big(48BU^{6.13}N^{-a}+4B^2\bar b_{\rm L}
       +192U^{6.13}N^{-.135}+64\bar b_{\rm L}\big)} and the jump at most \(2BU^{6.13}N^{-a}+8U^{6.13}N^{-.135}\), omitting rigid terms when absent. The powers left after dividing by \(v\) are at least \(.0408,5.2728,.2208\) respectively for low slope, high slope, and the rigid contribution. These cover \(1000v\) at low orders and \((10B+40)v\) at high orders, including all prefixes.

\subsubsection*{3. Degree and credit prefixes}

For each unit test apply the same concatenated Bernstein estimate at each endpoint, from round zero, with drift as in §2. For endpoints through \(j_0\) the pair bounds can instead use \(U^{-16.34}/v,\ U^{-26.34}/v\) throughout, by \(S_{j_0}^{-1}\). The variance and jump, from \(J\lambda(256\bar b+64B^2\bar b_{\rm L})\) and \(2B\bar b\), are then at most \(U^{-16.28}/v,\ U^{-11.32}/v\). For later endpoints use the whole-run bounds \(U^{-11.16}/v,\ U^{-6.20}/v\). At the applicable \(\beta_j/16\) these give exponent \(>1000v\) in both ranges: in the second, \(11.16>2(5.38)\) and \(6.20>5.38\). This covers all \(N^{200}\) unit and time costs and ensures the entered-round assumptions through first failure.

\subsubsection*{4. Active support pays for late drift}

Track the \textbf{absolute active coefficient mass} of each test as in \hyperref[src:Reduced-rank]{Reduced-rank} §4, counting each active factor of every vacancy block separately. Each such sum is initially at most \(4N\), and its conditional mean next round is \(s_j\) times its present value. Use the same disjoint test supports, atom-only large coefficients, and PR offset subsets. For each fixed endpoint \(k\le J\), discount each centered increment in round \(j<k\) by \(S_k/S_{j+1}\le1\). This telescopes on every entered prefix including the first failure. The two-exposure jump and variance for both the support mass and the signed potentials are still \(U^{10.1}\) and \(32J\lambda B U^{20.2}N\le U^{25.3}N\). At \(\nu N/100\) the exponent exceeds \(U^{-38}N>N^{.20}\). Use in particular the support tests at \(j_0,J\), with failures included in the same polynomial union. At \(j_0\), if reached, support is at most \(4S_{j_0} N+\nu N/100<5U^{-1}N\). It is nonincreasing thereafter. This is a bound on active terms, not on the number of distinct assignments.

For the singleton drift the absolute cost per active unit is \(3\lambda\beta_j+8B\lambda^2\) by \hyperref[src:Split-rates]{Split-rates} §2. In the first-order expansion for a product, any inactive factor has zero change; the other factors have modulus at most one. Keep even the full original higher-hit cost. Hence on successful prefixes the total drift is at most \FitDisplay{J\lambda N\left[
 3(4U^{-6.03}+5U^{-1}U^{-5.38})+32 B\lambda
                      +11(\bar b+16\lambda)\right]<\nu N/10 .} This argument uses the separate high-probability support event after the centered estimates, without conditioning their law on it. At the end \(4S_JN+\nu N/100<\nu N/50\); converting remaining active terms to uncovered therefore gives all tests to \(\nu N\). This proves PR's missed-weight estimate by the same deterministic offset integration. For prescribed proposal rounds the survival factor \(S_j\) cancels the restricted estimate \(S_j^{-1}U^5/N\) as in \hyperref[src:Proposal-survival]{Proposal-survival}. Thus \(\Pi=U^6\). The entire PR traversal and its prior-use, conditional and chord estimates apply as in Short-rigid §3: retain \(a=5.3\) in S and \(5.7\) in P, with actual incidence at most \((\nu+2U^{-a})N\). The weights, signed and terminal uses of these conclusions must be checked independently. \(\square\)
\subsection{Aggregate-core Stock}\label{src:Two-tier-49}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-tier-49.md}\par\smallskip\noindent\emph{Aggregate-core stock \(10^{-49}\)}\par\smallskip
\textbf{Companion to \hyperref[src:Larger-regular]{Larger-regular}.} Keep the regular \hyperref[src:Four-owner-tiles]{Four-owner-tiles} and \hyperref[src:Short-stock-87]{Short-stock-87} (SS87) output interface, now with regular \(\gamma=9\cdot10^{-39}\), \(T=\lceil4\gamma n\rceil\), \(\beta=10^{-18}\), and fewer than \(1.41\cdot10^{-9}n\) exceptional labels before any forced bin exceptions. Use \hyperref[src:Two-tier]{Two-tier} (TT), \hyperref[src:Large-exceptional-finish]{Large-exceptional-finish} (LEF), and the actual parent/child pair-cap construction and downstream estimates of \hyperref[src:Two-tier-52]{Two-tier-52} (T52), changing only the scales and the auxiliary-prefix accounting below. At \(n\ge10^{1800}\) use \FitDisplay{\gamma_L=10^{-22},\quad T_L=\lceil4\gamma_L n\rceil,\quad
 \gamma'=T_L/n\le5\cdot10^{-22},\quad \epsilon=\gamma_L/128,\quad
 \Gamma_C=\gamma_L\epsilon/4=10^{-44}/512 .} The aggregate C input is \(\sum_G(s(G)-1)^+\le\Gamma_C n^2\) on the original family, where \(s(G)\) denotes the number of nonleaves of \(G\). Normalization preserves this fee. This supplies \(\Gamma_C/162>10^{-49}\) for the complementary branches, not a new estimate on their order.

\subsubsection*{1. Bins and pair caps}

The TT forced intermediate exception count \(\Gamma_C n/(4\gamma)\) is below \(5.43\cdot10^{-10}n\), so \(f<2\cdot10^{-9}n\) even including the other regular exceptions. All donor and giant-bin counts of T52 remain at the same margins: in particular the far \(h_F\ge10^{-7}n\), near \(h_N\ge.0044n\), palette-size bounds \(s\), and \(W_0,W_D,Y\) are unchanged. The total giant/unrestricted deletions of at most \(2\epsilon n\) are negligible there. The reserve keeps \(D_0=64,D_1=64/\gamma_L\), \(p\le1.01\epsilon n<\gamma_Ln/100,\ D_1p\le.505n\).

Use \(a=4\cdot10^{-16},B_*=10^{-15}n,B^\dagger=10^{-11}b\) in the unrestricted forest. The high-vertex count is \(2\epsilon n/a<3.91\cdot10^{-9}n<h_F/20\), and \(D_1<an<B_*/2,\ D_0p<B_*\). With \(\alpha=(1000D_0)^{-1}\), \FitDisplay{4\epsilon n/B_*=3.125\cdot10^{-9},\quad
 [2D_0p/\alpha+2p+1]/n<6.5\cdot10^{-18},\quad
 2D_0^2p/(.03n)<2.2\cdot10^{-19},\quad
 2D_0 n^{-1/3}<130\gamma_L .} The two-direction \({B^\dagger}/3\) exclusions cost at most \(6b B_*/B^\dagger=.0006n\). This and the old non-injectivity exclusions together cost below \(.001n\), so the original \(.03n\) conditional choice and private-anchor compatibility remain valid. As in T52 only \(R\)-to-\(R\) low-forest edges use this cap; its physical \textbf{per-pair} degree bound is unchanged. The global row correction pays \(B_*=10^{-15}n\), still below its own margin.

\subsubsection*{2. Separate assisted prefixes from cyclic budgets}

Take \(J=10^5,\xi=1/J=10^{-5},K_0=10^{16},H=300\). Then \(K_0T_L\le5\cdot10^{-6}n\), \(Jp<7.9\cdot10^{-20}n\), and \(((H+18)+8(J+102))/K_0<10^{-10}\). Keep M's single, cyclic and spread alternatives. In particular \(p>K_0\) whenever one has no single choice, \(J+p/20<p/8\), \(d\ge p/20>K_0/20\) in a spread factor, and \(q>K_0\) in an assisted remainder as in LEF.

Do \textbf{not} require \(3\cdot10^6q<(J+102)p\) at the smaller \(J\). In C §§2--3 the assisted guard/center prefix is charged instead directly to its own \(.1n\) available weight, and costs at most \(3\cdot10^6q<2.7\cdot10^{-18}n\). In a larger remainder use just the own-label outside site and later selected sites of an assisted guest in \(Z\). Its guards and centers are in \(Q=P\), not in \(Z\). A guest with a cyclic or spread prefix has no assisted prefix. For selection in \(Z\), the skipped, assigned or reserved prefix weight and overshoot are therefore at most \FitDisplay{9m+\max((J+102)p,3\cdot10^6q)} in each guest; this plus \(309m\) still fits the original stock. In the \textbf{degree, injection and crossing tests at \(Z\)} keep the original \((J+102)p\) bound: the assisted prefix was never there, and its outside site has weight \(<p\). All actual guards, centers and their leaf targets use the separate \(Q\) ledger. For \(m<p/8\) keep C §2 so that \(Q=P\cup C\) and there is no selected-site completion on \(Q\). At \(p=0\) keep the no-auxiliary mixed-selected completion.

As in T52, keep the \(400m\) stop. The local caps are \FitDisplay{100\gamma'[409+8(J+200)]<5\cdot10^{-14},\qquad
 200\gamma'(10^{10}+1)<1.01\cdot10^{-9}.} Thus the \(Z\) core-degree/weight caps and \(.0001m\) parent edge test in T52 stay valid. Outside \(Q\), at most \(J\) earlier cyclic contacts cost \(5J\cdot10^{-14}m\); the two preassigned guards at a donor cost at most \(1.01\cdot10^{-9}q\). With \(15T_L,b\) and the small terms from SS87 these costs are below \(10^{-15}n\) in \(W_0\). The separate \(W_D\) estimates still use \(401|D|+15T_L+b\).

For the spread process the fixed-label loss \(20000\gamma' p(101p+1200p)\le2.602\cdot10^{-13}dp\); the \(10^{-10}d\) donor test excludes at most \(1.01\cdot10^{-6}d\) donor candidates and each update \(101p/K_0\le2.02\cdot10^{-13}d\). The latter is a \(Z\)-label exclusion; it and \(2\cdot10^{-10}d\) earlier edges still cost \(<10^{-8}d\) in M §3.2. Use the original sample chord at \(1/\xi\), which beats both unions: for \(j/d\le10^{-6}\) at \(v=\frac12\log(d/j)\) its exponent is stronger than \(10j\log(j/d)\); for \(10^{-6}\le j/d\le .5\), \(v=.2\) gives an exponent less than \(-100j\). By the fixed-label inequalities the final auxiliary load differs from its average in \([100p,(100+\xi)p]\) by at most \((\xi+10^{-8})p\) down and \((\xi+10^{-6}/10)p\) up. Thus all degrees are in \(100p\pm.001p\), enough for the same \(p\)-factor. For assisted guards, the \(10^{-6}q\) prior incidence test excludes at most \(1.5\cdot10^{-7}d\) donor positions and one update is at most \(3\cdot10^{-10}q\); the original fresh and common-neighbor margins are much larger. The guard spanning star forests themselves are unchanged.

\subsubsection*{3. Fixed remainder and rejoin}

When using the three cells, \(m\ge1/(150\gamma_L)>6.6\cdot10^{19}\). Keep light weights up to \(m^{.885}\), \(c_m=2201m^{.115}\), and LEF's cyclic interval bound \FitDisplay{\mathcal B=(J+c_m)(1+2J+2Jc_m+c_m^2).} At \(m=6.6\cdot10^{19}\), \(\mathcal B/m<.002036\), decreasing thereafter. A heavy choice has more than \(.33m\) eligible labels; the lost weight at any fixed label is at most \(309m\mathcal B+10^{-7}m^2<.63m^2\). Use \((m\mu_H/3+9m)/(.33m)+9m<\mu_H+22m\) and the fixed-cell inequality of T52 to keep the lower \(\mu_H-20m\). Keep the same light bounds: \(.333m\) choices, mean between \(\mu_L-.01m\) on completion and \(\mu_L+12m\) until stopping. The two conditional pair means of T52 now use the same \(5\cdot10^{-14}m\) cap and \(K_0=10^{16}\); their sum is still below \(.01m\). The union probability \(8m^2\exp(-.55m^{.115})<.01\) at \(6.6\cdot10^{19}\) since the exponent exceeds \(104.61\) and the log prefactor is below \(93.36\); the ratio improves thereafter. Thus the same no-stop, \(259m\) selected-tail lower bound, \(20m\) overlap cap and \(238m>230m\) Hall payment as in T52 give exact completion of \(K_Z\).

Finally \(q\le9p/8\) gives \((10^{10}+1)q<9\cdot10^{-15}n\) and \(Jp+200p<8\cdot10^{-20}n\); the unchanged \(409f,318f\) and this new guard/prefix ledger pay the \(10^{-6}n\) early crossing caps. The \(D_1p\) bound is still charged only in the appropriate early color, and only the physically spent heads are deleted from later same-guest palettes. Exact row totals, disjoint donor palettes, orientation/divisibility and the pairwise damaged list colorings have the same tests and actual edge ownership as T52. Undo normalization and fillers as in TT. \(\square\)
\subsection{Aggregate-core Stock}\label{src:Two-tier-52}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-tier-52.md}\par\smallskip\noindent\emph{Aggregate-core stock \(10^{-52}\)}\par\smallskip
This is a numerical supplement to \hyperref[src:Two-tier]{Two-tier} (TT), \hyperref[src:Large-exceptional-finish]{Large-exceptional-finish} (LEF), and \hyperref[src:Two-tier-55]{Two-tier-55} (T55), not a change to their construction. Use the same regular \hyperref[src:Four-owner-tiles]{Four-owner-tiles} and \hyperref[src:Short-stock-87]{Short-stock-87} (SS87) interface. For \(n\ge10^{1800}\) take only the exceptional and unrestricted scales larger: \FitDisplay{\gamma_L=3\cdot10^{-24},\quad T_L=\lceil4\gamma_L n\rceil,\quad
 \gamma'=T_L/n\le5\gamma_L=1.5\cdot10^{-23},\quad
 \epsilon=\gamma_L/128,\quad
 \Gamma_C=\gamma_L\epsilon/4=9\cdot10^{-48}/512.} Under the original sizes and counts, the aggregate hypothesis \(\sum_G(s(G)-1)^+\le\Gamma_C n^2\), with \(s(G)\) the number of nonleaves of \(G\), suffices for C. Thus the common stock \(\Gamma_C/162>10^{-52}\) is available. This note does not by itself lower any non-C threshold or allow independently prescribed exceptional mass.

\subsubsection*{1. Entry, donor sets and low forests}

Apply TT §1 at these scales. The regular threshold is still \(T=\lceil4\cdot10^{-41}n\rceil\), so forcing intermediate bins with too many core sites to \(E\) costs fewer than \(4.40\cdot10^{-10}n\) labels. Even adding the \(1.41\cdot10^{-9}n\) regular-class exceptions leaves \(f<2\cdot10^{-9}n\). The \(W_0,W_D,Y\) supply, \(h_F\ge10^{-7}n\) far and \(h_N\ge.0044n\) near, and both bounds on \(s\) therefore remain as in SS87. The larger giant and unrestricted counts delete at most \(2\epsilon n\) from donor stock, within the same margins. At \(D_0=64,D_1=64/\gamma_L\), use \(p\le1.01\epsilon n<
\gamma_Ln/100\) and \(D_1p\le.505n\) as before.

In T55 §1 take \(a=10^{-17}\), \(B_*=3\cdot10^{-17}n\), and retain \(B^\dagger=10^{-11}b\). Now \(2\epsilon n/a=4.6875\cdot10^{-9}n<h_F/20\); again \(D_1<an<B_*/2\) and \(D_0p<B_*\). For \(\alpha=(1000D_0)^{-1}\) the forest tests are \FitDisplay{4\epsilon n/B_*=3.125\cdot10^{-9},\quad
 [2D_0p/\alpha+2p+1]/n<2\cdot10^{-19},\quad
 2D_0^2p/(.03n)<7\cdot10^{-21},\quad
 2D_0 n^{-1/3}<130\gamma_L.} Use both directions of the T55 pair cap, so the deterministic extra loss at a low-parent step is at most \(6bB_*/B^\dagger=1.8\cdot10^{-5}n\). The previous global placement exclusions plus this are less than \(.001n\); hence the same \(.03n\) choices and compatibility bounds hold. The individual pair cap is unchanged. Its proof counts aggregate incoming arcs from an entire opposing block; using a fixed-label inbound bound merely by guest count is not sufficient here. No high or slot edge is treated as such an \(R\)-to-\(R\) arc.

\subsubsection*{2. Exceptional and assisted costs}

Keep \(J=4\cdot10^6,\xi=1/J,H=300\) and take \(K_0=3.3\cdot10^{17}\). We have \(K_0T_L\le4.95\cdot10^{-6}n\), \(Jp<9.5\cdot10^{-20}n\), and \(((H+18)+8(J+102))/K_0<10^{-10}\). Thus the leaf stock, prefixes, single-choice tests, and \(q>K_0\) alternatives of LEF §1 remain; in particular \(3\cdot10^6q<(J+102)p\) in the assisted branch. As in T55 the \(m<p/8\) case uses \textbf{C §2}, with \(Q=P\cup C\) and no selected placement on \(Q\); \(p=0\) uses the no-auxiliary mixed-selected completion. The \(m\)-estimates below are only for the three-cell branch.

The selected-stop overshoot stays \(409m\). The two local degree estimates become \FitDisplay{100\gamma'[409+8(J+200)]<5\cdot10^{-14},\qquad
 200\gamma'(10^{10}+1)<4\cdot10^{-11}.} In M §3.1 the total donor incidence charge to \(Z\) is therefore below \(5\cdot10^{-14}m^2\), and each insertion increases it at any one donor by at most \(10^{-10}m\) by \(K_0\). This still pays the \(.0001m\) edge cap at a parent. The \(2\cdot10^6m\) selected-child weight cap and \(1200p\) spread-child cap are unchanged. The first contact estimate for older cyclic and other earlier auxiliary labels is \(5\cdot10^{-14}Jm\). Together with \(15T_L,b\) and the smaller terms from SS87 it is below \(10^{-15}n\), leaving the stated whole-block selection margins intact. Separate giant donor tests use \(401|D|+15T_L+b\), as before.

For spread auxiliaries, the eligibility bound at a fixed label is \(20000\gamma' p(101p+1200p)<8\cdot10^{-15}dp\) since \(p\le20d\). The test at \(10^{-10}d\) excludes at most \(100\gamma'101p/(10^{-10})\le3.03\cdot10^{-8}d\) donor choices, and one update \(101p/K_0<6.13\cdot10^{-15}d\). Consequently the \(2\cdot10^{-10}d\) parent-edge loss and \(10^{-8}d\) combined exclusion remain valid in M §3.2. The chord and exact \(p\)-factor do not change. For the assisted procedure the \(10^{-6}q\) incidence test excludes at most \(100\gamma'(3\cdot10^{12})d\le4.5\cdot10^{-9}d\) donor choices and its update is at most \(3\cdot10^6q/K_0<
10^{-11}q\). Both are below the margins in C §3.1. A donor's at most two earlier guards cost the second local degree estimate above; even charging it to \(f\) uses fewer than \(8\cdot10^{-20}n\) more choices. No guard placement or spanning-star payment changes.

\subsubsection*{3. The finite three-cell stopping test}

Whenever this step is used, \(m\ge1/(150\gamma_L)>2.2\cdot10^{21}\). Keep the light threshold \(m^{.885}\) and the LEF interval bound \FitDisplay{c_m=2201m^{.115},\qquad
 \mathcal B=(J+c_m)(1+2J+2Jc_m+c_m^2).} At \(2.2\cdot10^{21}\) one has \(\mathcal B/m<.011368\), and the ratio decreases as in LEF. Heavy placements thus have at least \(.32m\) options since \(m/3-1-.011368m-.0001m>.32m\). For the upper bound use \((m\mu_H/3+9m)/(.32m)+9m<\mu_H+22m\) with \(0\le\mu_H\le309m\). For the lower bound at any fixed label the co-occurrence and used parent-edge exclusion loses total weight at most \(309m\mathcal B+10^{-7}m^2<3.513m^2\), where the second term is \((5\cdot10^{-14}m)(2\cdot10^6m)\). M §4's fixed-label inequality gives \FitDisplay{m\mu_H/3-9m\le (m/3+1)(H_x+9m)+3.513m^2 .} It implies \(H_x\ge\mu_H-20m\): after division the co-occurrence and edge loss costs less than \(10.539m\), and the remaining cell rounding costs at most \(954<.001m\) beyond the \(9m\) rest. The heavy contribution to each \(Q_{xy}\) is still at most \(9m\).

Light placement retains \(.333m\) choices. Its fixed-label injection and parent exclusions total at most \(5\cdot10^{-14}(H+9)m^2+10^{-7}m^2\). With cell rounding this retains the mean bounds \(\mu_L-.01m\) on completion and \(\mu_L+12m\) up to the stop. The two pair mean contributions are at most \FitDisplay{(5\cdot10^{-14}m+1)(H+9)/.333,\qquad
            409m(H+9)/(.333K_0),} summing to less than \(.01m\). Keep the light deviations \(20m,3m\) from LEF; their union bound is less than \(8m^2\exp(-.55m^{.115})\) and this is \(<.01\) already at \(m=2.2\cdot10^{21}\) (the exponent exceeds \(156\), and \(\log(8m^2)<101\)), decreasing thereafter. As in LEF the event excludes the \(400m\) stop. Then \(L_x\ge259m\) and \(Q_{xy}\le20m\), so the Hall eligibility bound \((259-20-1)m=238m\) still exceeds the unchanged \(230m\) two-cell guest cap.

\subsubsection*{4. Rejoin without changing any edge budget}

In LEF §3 the first special load still fits \(10^{-6}n\): \(q\le9p/8\) gives \((10^{10}+1)q<2.7\cdot10^{-16}n\), while \((J+200)p<9.5\cdot10^{-20}n\), \(409m\le409f\) and \((H+18)m\le318f\) are unchanged. The near/far earlier-head subtractions, giant-pivot exclusion sets and separate palette colorings therefore retain their margins. In the exact row correction charge the new global \(B_*\) (still below \(10^{-16}n\)); individual damaged-list colors continue to use the unchanged \(B^\dagger\). Accordingly T55 and LEF complete the edge partition without weakening any conclusion. \(\square\)
\subsection{Two-tier Core Threshold with Both Directions of Pair Damage Capped}\label{src:Two-tier-55}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-tier-55.md}\par\smallskip\noindent\emph{Two-tier core threshold with both directions of pair damage capped}\par\smallskip
\textbf{Quantitative C supplement.} Use \hyperref[src:Two-tier]{Two-tier} (TT), \hyperref[src:Large-exceptional-finish]{Large-exceptional-finish} (LEF) and the same regular \hyperref[src:Four-owner-tiles]{Four-owner-tiles} and \hyperref[src:Short-stock-87]{Short-stock-87} (SS) parameters and interface. We increase only the exceptional core and unrestricted mass scales to \FitDisplay{\gamma_{\rm L}=10^{-25},\quad
 T_{\rm L}=\lceil4\gamma_{\rm L}n\rceil,\quad
 \gamma'_{\rm L}=T_{\rm L}/n\le5\gamma_{\rm L},\quad
 \epsilon=\gamma_{\rm L}/128 .} Thus for the full original sizes and counts and \(n\ge10^{1800}\) the aggregate C threshold is \(\Gamma_C=\gamma_{\rm L}\epsilon/4=10^{-50}/512\). This supplies common stock \(\Gamma_C/162>10^{-55}\). No change to the ordinary analytic exposure, matching or P/S size is claimed. This is not an arbitrary prescribed exceptional mass at these parameters: the intermediate-size exception count is paid by aggregate stock exactly as in TT.

\subsubsection*{1. Entry, regular blocks, and the two orientations of damage}

Keep the fee-preserving normalization, bins, giant-pivot threshold and forced intermediate exception rule of TT. The merged regular candidates exceeding the small regular \(T=\lceil4\gamma n\rceil\) number at most \(\Gamma_C n/(4\gamma)<5\cdot10^{-13}n\) for \(\gamma=10^{-41}\). Adding the regular-class exceptions still gives \(f<2\cdot10^{-9}n\), so the same \(W_0,W_D,Y\) supply and stock counts hold in the same far/near split. The larger unrestricted and giant counts cost at most \(2\epsilon n\) deleted donor candidates, negligible there. The passive slot supply at \(D_0=64,D_1=64/\gamma_{\rm L}\) gives \(p\le1.01\epsilon n<\gamma_{\rm L}n/100\) and \(D_1p\le.505n\).

In TT §2 use \(a=10^{-18}\), global \(B_*=10^{-17}n\) and the unchanged \textbf{individual-pair} cap \(B^\dagger=10^{-11}b\). The high count \(2\epsilon n/a<1.563\cdot10^{-9}n<h/20\) fits, and \(D_1<an<B_*/2,\ D_0p<B_*\). The relevant normalized forest inequalities are \FitDisplay{\begin{gathered}
 4\epsilon n/B_*<4\cdot10^{-10},\qquad
 [2D_0p/\alpha+2p+1]/n <10^{-20},\\
 2D_0^2p/(.03n)<10^{-20},\qquad2D_0n^{-1/3}<130\gamma_{\rm L},
 \qquad\alpha=(1000D_0)^{-1}.
 \end{gathered}} Here \(B_*\) is the maximum charge at any low-forest host as in TT. The aggregate incoming bound by \(\epsilon n\) alone would \textbf{not} fit \(B^\dagger\); replace it by the following two-direction rule.

At a low parent \(x\) of block \(i\), exclude opposing blocks in which the count of previous outward arcs from \(x\) is at least \(B^\dagger/3\). These blocks contain at most \((3B_*/B^\dagger)b=3\cdot10^{-6}n\) labels. Also exclude every possible child label \(y\) at which the count of earlier \textbf{incoming} arcs from all of block \(i\) reaches \(B^\dagger/3\). There are at most \(3b B_*/B^\dagger\) such labels: the total number of earlier arcs out of block \(i\) is at most \(bB_*\), even when summed over all destination blocks. Both tests are deterministic at the choice, so they do not change the C §5 conditional probability method, and add only \(6\cdot10^{-6}n\) to its exclusions. There is at most one earlier low neighbor in \(R\); roots and the private anchor need no such tests. All after each insertion, both the incoming count from and outgoing count to each opposing block are at most \(B^\dagger/3+1\), so each pair has missing degree below \(B^\dagger\). No such rule is imposed on initial high labels in \(Y\) or the later physical edges from \(R\) to protected slots in \(S\). The safe partners, \(.03n\) choices, private labels and all compatibility estimates in TT §2 therefore apply. In TT §3 charge the new \(B_*\) only in the row share sum; \(10^{-17}n\) still fits both correction bounds. Use the same \(B^\dagger\) for actual prescribed colors.

\subsubsection*{2. Donors, assisted slots and finite \(m\)}

In LEF use \(K_0=10^{19}\), \(J=4\cdot10^6\), \(\xi=2.5\cdot10^{-7}\), \(H=300\), and the same \(400m\) mixed load stop. Then \(K_0T_{\rm L}\) is still at most \(5\cdot10^{-6}n\), \(Jp<3.2\cdot10^{-21}n\), and the same stock and small-\(q\) implications in LEF §1 hold. In particular for \(m<p/8\) use \textbf{C §2}, not the overwritten instruction in M §2: the whole remaining clique \(K_Q\) has \(Q=P\cup C\), and \textbf{no} selected-site VL procedure is run there. Its stars and ordinary slots are exactly those of C §§2--3. For \(p=0\) use the no-auxiliary version of the mixed selected proof, as in LEF.

Use \FitDisplay{100\gamma'_{\rm L}[409+8(J+200)]<2\cdot10^{-15},\qquad
 200\gamma'_{\rm L}(10^{10}+1)<2\cdot10^{-12}.} Then the fixed-label core cap is \(2\cdot10^{-15}m\) at the three-cell step; substitute this in the four consequences of LEF. In particular the donor contact cost \(2J10^{-15}f\) together with \(15T_{\rm L},b\) and the smaller terms is \(<2\cdot10^{-17}n\). The physical parent-edge cap \(.0001m\), the absolute loss in spread rows, and the thresholds on small assisted labels still follow from the actual tests: \(20000\gamma'_{\rm L}p(101p+1200p)
<3\cdot10^{-16}dp\) in the spread step, its incidence test at \(10^{-10}d\) loses at most \(1.1\cdot10^{-9}d\) donor choices, and a single update is \(101p/K_0<2.1\cdot10^{-16}d\). In the assisted step an update is at most \(3\cdot10^6q/K_0
=3\cdot10^{-13}q\); the additional donor incidence cap of \(10^{-6}q\) loses at most \(1.5\cdot10^{-10}d\) choices. The guard cap, \(q\)-pool eligibility, cyclic offsets, auxiliary factors and small estimates are otherwise exactly those of LEF.

Whenever the mixed three cells are used, \(m>6\cdot10^{22}\). Keep light weights \(\le m^{.885}\), \(c_m=2201m^{.115}\), and the interval co-occurrence bound \FitDisplay{\mathcal B=(J+c_m)(1+2J+2Jc_m+c_m^2).} At \(m=6\cdot10^{22}\) its ratio to \(m\) is below \(.0006696\) and decreases thereafter (degree three in \(m^{.115}\)). Thus the same combined injection/pair exclusions and parent-edge loss still leave at least \(.332m\) choices at heavy insertions; light insertions have no pair avoidance and still leave \(.333m\). At a fixed heavy label the corresponding missed weight is \(\le309m\mathcal B+4\cdot10^{-9}m^2<.208m^2\), using the new donor-degree cap in the second term. The heavy bounds remain \(\mu_H+22m\) and \(\mu_H-10m\): for the upper use \((m\mu_H/3+9m)/(.332m)+9m\) and \(\mu_H\le309m\). For the lower, divide by \(m/3+1\) in the fixed-label sum and pay at most \(.624m\) for the new lost weight beyond the \(9m\) overshoot and less than 1000 edges for the cell rounding. The light mean lower and the light pair mean \(<.01m\) still follow with the new core coefficient \(2\cdot10^{-15}\) and \(K_0=10^{19}\), keeping the same upper mean \(350m\). Precisely, the older two fixed-label weight losses are at most \(2\cdot10^{-15}(H+9)m^2\) for injection and \(4\cdot10^{-9}m^2\) for the donor-child bound; the two conditional pair contributions are bounded by \FitDisplay{(2\cdot10^{-15}m+1)(H+9)/.333,\qquad
        409m(H+9)/(.333K_0).} Their margin is much larger than any rounding term. The unchanged large deviations \(20m\) and \(3m\) now give the union \(8m^2\exp(-.55m^{.115})<.01\) already at \(6\cdot10^{22}\) (exponent above \(229\), log union cost below \(112\)). Thus the same no-stop, \(L_x\ge269m,\ Q_{xy}\le20m\), and Hall proof with \(230m\) guest two-cell cap apply. No approximation to individual small remainders substitutes for this separate fixed-\(m\) check.

\subsubsection*{3. Rejoin}

The enlarged \(T_{\rm L}\) in the original special-donor and giant-partner caps is still counted in its own donor sets, not combined with the regular core threshold. The early pending degrees at \(I=Q\cup C\) remain \(<10^{-6}n\) by the same LEF displays, since the auxiliary term \(Jp+200p\) is \(<3.2\cdot10^{-21}n\) and \((10^{10}+1)q<10^{-17}n\). The original \(409m\) and \((H+18)m\) terms are unaffected. Keep the actual separate crossing color, the same global row identity and share corrections, and the \textbf{two-sided} pair cap from §1 in each individual damaged-list coloring. The downstream result therefore has exactly the same demand, parity and edge ownership conclusions as TT and LEF. \(\square\)
\subsection{Two Distinct Core Thresholds and Local Pair Damage}\label{src:Two-tier}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-tier.md}\par\smallskip\noindent\emph{Two distinct core thresholds and local pair damage}\par\smallskip
This is an aggregate C reduction, \textbf{not} the stronger assertion with a separately prescribed exceptional mass. Use \hyperref[src:Aggregate-core]{Aggregate-core} (C), \hyperref[src:Variable-linear]{Variable-linear} (VL), \hyperref[src:Mixed]{Mixed} (M), \hyperref[src:Deferred-C]{Deferred-C}, and the regular/row estimates of \hyperref[src:Four-owner-tiles]{Four-owner-tiles} and \hyperref[src:Short-stock-87]{Short-stock-87} (SS). The companion exceptional-clique ledger must be used with the larger threshold below; SS alone does not give that part.

Let \(n\ge10^{1800},\ N=2n+1\). Write \(s(G)\) for the number of nonleaves of a nontrivial guest tree and \(c(G)=(s(G)-1)^+\). In addition to the usual size bounds \(e(G)\le n,\ \sum e(G)\le nN\), suppose \FitDisplay{\sum c(G)\le\Gamma_C n^2,\quad
 \gamma_L=10^{-29},\quad\epsilon=\gamma_L/128,\quad
 \Gamma_C=\gamma_L\epsilon/4=10^{-58}/512 .} The regular block parameters are still \FitDisplay{\eta=10^{-4},\quad\delta=2.5\cdot10^{-7},\quad
 \beta=10^{-18},\quad b=2\lfloor\beta n/2\rfloor,\quad
 \gamma=10^{-41},\quad T=\lceil4\gamma n\rceil .} Use \(T_L=\lceil4\gamma_L n\rceil\) instead of \(T\) for special guests, including those outside donor blocks. The block guests \textbf{in} donor blocks retain \(T\).

\subsubsection*{1. Normalization}

Temporarily remove isolates and fill slack with stars of sizes at most \(n\). While two guests have at most \(n/2\) edges each, identify a nonleaf of each (either endpoint on a one-edge guest). This operation preserves the sum of the fees \(c\): for two one-edge guests the merged tree has one nonleaf, and merging a single edge with a larger tree leaves the latter's nonleaf count unchanged. With two larger trees the count drops by one from the sum. The former trees are edge-disjoint subtrees of the new one.

Call a resulting guest unrestricted just when \(c(G)>\gamma_L n/4\). There are at most \(\epsilon n\) such guests of total size at most \(\epsilon n^2\), each with \(s(G)>\gamma_L n/4\). All others are active, and \textbf{in the whole family} at most one size is \(\le n/2\). This replaces the mergers at the start of C. Subdivide unrestricted guests into giants and ordinary as in C with pivot parameter \(.02\). For ordinary mass \(A\), put \(p=\lceil A/n\rceil\le1.01\epsilon n\). There are between \(p\) and \(2p+1\) ordinary guests. Use the ordinary induced slots of Deferred-C §1 at threshold \(\gamma_L\), so \(D_0=64,\ D_1=64/\gamma_L,\ \zeta=\gamma_L/100,\ p<\zeta n\) and \(D_1p\le .505n\). Its deletion argument applies to the actual nonleaves after merging. The deferred-leaf loss is only on the early special tails, not the regular-pair charges below.

Fill \(M_0=N-p\) bins with active guests and giants in decreasing order, always choosing a lightest bin. There are at least \(M_0\) guests and the mean belongs to \([n,n+1)\); if exactly \(M_0\), every guest has size \(n\). Thus every first size is \(>n/2\). Each pre-insertion minimum is at most \(n\) by integrality. Final loads have span at most \(n\) by the last insertion at a maximum, are at most \(2n\), and contain at most four guests apiece. Use the C §1.1 bins \(D\) meeting giants, without merging their guests. Elsewhere follow the far/near rules of VL §5 and C. In a far bin make the combined tree by the same identification of nonleaves as above. In the near case the last size put at a maximum is \(>(1-\eta)n\), so all first sizes exceed this; keep the paired and unpaired special guests as in VL. All preclassification block candidates have at most \(1+4\gamma_L n/4<T_L\) nonleaves, and their fees sum to at most \(\Gamma_C n^2\).

\textbf{Before} applying the regular classification, send every block candidate with \(s(G)>T\) to \(E\) at its own bin label. Each such candidate costs at least \(T\), so this adds at most \FitDisplay{\Gamma_C n^2/T\le \Gamma_C n/(4\gamma)<10^{-19}n} labels. Apply the unchanged regular classification to the rest. The width \(10^{-7}n\), size interval \([n/2,2n]\), fewer than \(1.41\cdot10^{-9}n\) further exceptions and total \(f<2\cdot10^{-9}n\) now give exactly the SS interface. There are ample small donor blocks: in the far case at least \(\eta M_0/(8+\eta)-O(1)\) bins have load \(\le(1+\eta/8)n\) by the mean bound, before discarding \(D,E\); the width still permits the donor upper bound \((1+\eta/4)n\). In the near case all surviving first guests have size at most \(n\). Use the same \(h\) as SS, from \(10^{-7}n\) far or \(.0044n\) near, rounded up by less than \(b\). Every donor block has the identical regular factor. Even if there are no unrestricted guests, retain this forced-exception step and use the companion's zero-passive completion rather than assuming every candidate passes the smaller core threshold.

\subsubsection*{2. Independent global and pairwise caps}

In C §§1.2, 4--5 take \FitDisplay{a=10^{-21},\qquad B_*=10^{-20} n,\qquad B^\dagger=10^{-11}b .} The high positions in \(Y\) number at most \(2\epsilon n/a<1.563\cdot10^{-10}n<h/20\). We have \(D_1<an<B_*/2,\ D_0p<B_*\) and, for \(\alpha=(1000D_0)^{-1}\), \FitDisplay{4\epsilon n^2/B_*<4\cdot10^{-11}n,\qquad
 2D_0p/\alpha+2p+1<10^{-23}n,\qquad
 2D_0^2p/(.03n)<10^{-24}.} These give the C §4 total exclusions and §5 compatibility inequalities, with the same private labels and the original large- and small-\(p\) tests. In particular \(2D_0 n^{-1/3}<130\gamma_L\). Keep the global charge rule: charge full low degree on insertion into \(R\) and forbid a label with prior charge \(\ge B_*/2\). Its final charge is at most \(B_*\).

Orient each low-forest edge on \(R\) parent to child in placement order. At a parent \(x\), when choosing an image for a child, additionally exclude \textbf{all} blocks \(j\) whose count of earlier arcs from \(x\) to block \(j\) is at least \(B^\dagger/2\). This excludes at most \FitDisplay{(2B_*/B^\dagger)b=2\cdot10^{-9}n} images, deterministically. There is at most one prior low neighbor in these \(R\) placements. Roots, in particular the private anchor of an ordinary guest, need no such test. More than \(1.05n\) safe partners are available before exclusions; within-bin giant injectivity costs at most \(.16n\), ordinary injectivity at most \(n\), and used edges at most \(B_*\). The new losses and the preceding label exclusions together cost \(<.001n\). Thus the C choices still have at least \(.03n\) options, including under arbitrary prior successful choices. The extra rule is predictable before the uniform draw, so the same conditional-mean and chord estimates for ordinary compatibility hold. It affects neither preplaced high labels nor subsequent slot edges on the special side.

For an individual label, outward degree to any one opposing block is at most \(B^\dagger/2+1\). Inward degree from \textbf{all} blocks is at most \(\epsilon n\): each unrestricted guest uses a label at most once and each child has only one parent. Consequently every damaged block pair has maximum missing degree at most \(B^\dagger/2+1+\epsilon n<B^\dagger\). Damage still occurs only on safe pairs. The cycle and all other edge ownership are unchanged.

\subsubsection*{3. Rejoining the exact ledger}

Keep the SS exact row \(t_i-s-2.5b\le T'_i/b\le t_i\), where here \(s\) is the total number of special labels. For a row of block-pair damages \(r_{ij}\) use \(\sum_j r_{ij}\le bB_*\). This is the \textbf{global} cap, so the share-unit debit at a row is at most \(10^{-20}n\). In M §7 the mean shift far is at most \(1+2ns/|R|\) from the deleted labels and bin mean, and near at most \(\eta n\). Together with \(s/2+2.5b\), the preliminary \(10^{-4}\eta n\) change, the global debit and rounding cost \(\ell/2\) (\(\ell=|R|/b\)), these are still \(<.004\eta n\) far and \(<.00732n\) near: use \(s<1.021\cdot10^{-7}n\) far and \(s<.00481n\) near. The SS integral correction and chunk deficits are therefore unchanged. For the prescribed individual colors, forbidden heads, degree lower bounds and \(|a_y-k|\), instead use the \textbf{pair} cap \(B^\dagger/b=10^{-11}\) in place of the SS upper \(2\cdot10^{-11}\). In particular \(B^\dagger\le10^{-6}k\) even for \(k\ge(\eta/6)b\). The two uses of a missing-degree bound in M §§6--7 do not require the same numerical cap.

With the companion's exceptional-clique, special-tail and donor estimates at \(T_L\), the subtraction in C §7 is exact. Every physical edge is spent once before undoing mergers and dropping fillers. Finally \(\Gamma_C/162>10^{-63}\), in particular supplying stock \(10^{-65}\) for the S/P split. \(\square\)
\subsection{Separate Basic and Grouped Tolerances in the Stopped Tests}\label{src:Two-tolerance-stops}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-tolerance-stops.md}\par\smallskip\noindent\emph{Separate basic and grouped tolerances in the stopped tests}\par\smallskip
This supplements \hyperref[src:Side-root-stops]{Side-root-stops} (SR), \hyperref[src:Restored-factors]{Restored-factors} (RF), \hyperref[src:Old-primary]{Old-primary} (OP), and \hyperref[src:Late-secondary]{Late-secondary} (LS). Use the roles of \hyperref[src:Original-hubs]{Original-hubs}, with the same actual structural, first-crossing, conditional sampling and eligibility hypotheses, including the two basic ceilings \(3T\) on primary or secondary ordinary mass and \(T\) on ordinary degree. The point bounds are \(4/N\) on the old nonhubs, \(3XU^2/N\) on a new anchor trial, and the absolute (B) majorants on winner injections. Take \FitDisplay{U\ge10^{275},\quad N\ge U^{56},\quad X\le U^{.2},\quad
 K=\lceil100U^5\rceil,\quad T=U^{-20}N/\log N ,} with \(\eta,\zeta,e\) as in LS. Public tests, controlled omissions, slot and color margins, actual geometric and smoothing errors, terminal comparisons and matching are independent inputs. In particular retain the larger-order accuracy on the public nonpin averages even where we can allow a larger stopped deviation at an actual anchor. Use \FitDisplay{\omega_{\rm b}=U^{-8.7},\qquad
 \omega_{\rm g}=U^{-11.5},\qquad
 \rho_{\rm pin}=U^{-10},\qquad \tau_{\rm main}=U^{-16}.} The distinction between the first two tolerances is by test, not by the value observed or the outcomes of the stop.

\subsubsection*{1. Basic tests}

Use \(\omega_{\rm b}N\), after the indicated deterministic normalization, for these tests:

\begin{itemize}
\tightlist
\item
  actual single-host hit tests on basic masses at an old, new or injected label, including link, meeting, charge and occupancy stops;
\item
  unrestricted single-guest evaluations of basic masses at those labels, including their signed versions.
\end{itemize}

In each case the individual mass is bounded by \(10T\) and the sum at most \(10N\) per guest in each array. For fixed-host hits the sum of absolute conditional expectations is at most \(100U^{2.2}N\) after scaling the modifier to modulus at most one: apply the stated point bounds to at most \(20N^2\) total mass; on injections use the complete independent permutation at each hub, with at most one hit there and the conditional (B) bound. For the unrestricted single-guest tests use the squared mass bound; reveal any pin permutation in the original decreasing-mass order, with the same transposition coupling. Thus the SR jump \(40T\) and variance proxy \(10^4U^{2.2}TN\) hold, and the exponent at this tolerance is at least \FitDisplay{\omega_{\rm b}^2 N/(10^5 U^{2.2}T)
                          =U^{.4}\log N/10^5.} This includes the OP §3 predictable second-hit test using the realized basic mass of a guest at its first hit. There the conditional sum is at most \(400B_0\) through the actual basic hit stop, and the jump at most \(3T\); likewise for a term restricted to an earlier occupation. These are not estimates conditional on the final placements.

For these two types of tests only, use the \textbf{combined} evaluated and outside multiplier when assigning the error. It is at most \(U^{2.5}\), for the following reasons.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A charge or occupancy stop uses its unmodified mass. In a primary-edge hit at \(y\), counting first children with \(b_a/m_a\le X\), the extra \(G_i(z)\) costs \(X\) and the physical edge factor costs \(X\). Even with a further normal factor this costs at most \(X^4\). A proximity indicator only reduces the bound. At this step no direct tags are multiplied in \textbf{as well}: they occur in the subsequent expression for the conditional mean, not in the stopped actual hit. In particular a predictable restriction on the earlier linked endpoint does not introduce a direct factor in the summand on a hit. To charge a special or secondary upper estimate by actual multiplicity use its single-position cost \(2UX^3\) or less.
\item
  For a one-site or internal-edge comparison in a guest the full evaluated coefficient, with fixed tags restored, has at most two ideal densities, two normal slots, the normal primary and internal edge factors, and one secondary reciprocal. Thus \(2UX^6\) suffices, including either orientation and the absolute majorants. In the LS calculation the later factor is first averaged in its own test, not multiplied on an already restored error. The basic comparison left at the earlier image has no such additional factor. This includes the corresponding OP §2 tests and the averages for a free pin. The terminal masks and raw weights have modulus at most one.
\item
  In particular one can divide the tested evaluated coefficients by their ceilings before the martingale estimate, and then multiply its error by those ceilings and any \textbf{remaining} fixed factors. The above counts include both; the cost \(U^{2.5}\omega_{\rm b}\) is not multiplied by the predecessor ceiling of SR. The conditional sums are then compared separately. For example the errors in the fixed-host replacement of (E) and its later predecessor replacement add; multiplying the first by the direct tags in the second would not describe either comparison.
\end{enumerate}

This also gives the former cap proof through the first failure: unmodified basic errors are \(\le\omega_{\rm b}N\ll\eta N\); the exact primary loads do not need a \(U^{-11.5}N\) deviation there. In OP §4 the terms with a basic centered error may use \(\omega_{\rm b}\), since \(10^7X^6\omega_{\rm b}\) and \(10^6UX^3\omega_{\rm b}\) are below \(U^{-7}\).

\subsubsection*{2. Regrouped and prespecified tests}

Retain \(\omega_{\rm g}\) in the unrestricted \textbf{all-guest} predecessor and other grouped tests with their \(1/N\) scaling. Individual scaled weights are at most 10 and their sum at most \(20N\); their squared-jump proxy, including the decreasing-mass permutation estimate, is at most \(10^4N\) after SR's normalization to unit modulus. At tolerance \(\omega_{\rm g}N\) the exponent is at least \(N/(10^5U^{23})>N^{.58}\). Use the SR evaluated divisor \(U^{2.5}\) including the two possible direct tags and the shadow and extra slot. Restore the remaining factors at most \(2X^5U^2\le2U^3\), exactly as there. This is where the larger multiplier \(2U^{5.5}\) is used.

Prespecified singleton and neighborhood charges of \hyperref[src:Separate-shadow]{Separate-shadow} §3 retain their own chord estimate at \(\omega_{\rm g}N^2\), with jumps bounded by \(10N\) before scaling. This uses their actual small-set and point hypotheses, not a fixed-host basic hit estimate to tolerance \(\omega_{\rm g}N\). For example the compensator for a singleton is at most \(100U^{2.2}N\) by the point estimates or the absolute (B) majorant, so the failure bound \(\exp(-\omega_{\rm g}N/20)\) holds as before. For a prescribed ball require the same compensator \(<\omega_{\rm g}N^2/10\) as in the geometry calculation. There is no change in the all-set entropy comparisons for adaptive small sets. In particular one retains \(\omega_{\rm g}\), \textbf{not} \(\omega_{\rm b}\), in the \(\lceil Y/\zeta\rceil\)-singleton estimate of \hyperref[src:Weighted-spokes]{Weighted-spokes}.

\subsubsection*{3. Restoration}

Keep the original tolerances on the preliminary public tests, the \(\rho_{\rm pin}\) denominator estimates and the \(U^{-9}\) internal allowance at the final old-predecessor smoothing step. Use the geometry, rather than the basic hit test, for the actual changes of old proposals. The OP lost old incidences use \(3(T/N)V(V+R_h)/N\); require this to be \(\le U^{-15}\). The meeting-secondary bound of LS is paid separately using \(K/T\le U^{-20}\). Its additional centered test at \(U^{-7}N\) now has exponent larger than \(N^{.5}\) since \(.5\cdot56>14+2+2.4+5+6/275\); no \(N^{.6}\) comparison is needed for its polynomial union. As before the message error on the main tests is \(8KU^3X^7\tau_{\rm main}\le
U^{10}\tau_{\rm main}\). Thus with the original fixed replication allowances, including the OP and LS terms, the scalar total still fits \FitDisplay{4\cdot10^{12}\left(
       U^{2.5}\omega_{\rm b}+U^{5.5}\omega_{\rm g}
      +U^{3.4}\rho_{\rm pin}+U^{10}\tau_{\rm main}+U^{-7}
            \right)<U^{-5.9}.} Public or stopped scalar errors do not replace the separate structural, integrated and sparse costs. All signed tests are retained; in particular no hypothesis of the actual path or leaf completion follows from this scalar estimate alone. \(\square\)
\subsection{Two Sparse Triangle Types}\label{src:Two-triangles}
\noindent\emph{Archival source: }\nolinkurl{proof/Two-triangles.md}\par\smallskip\noindent\emph{Two sparse triangle types after shortening the list of bridges}\par\smallskip
This is a replacement ordinary hierarchy and matching lemma. Use \hyperref[src:Induced-lists]{Induced-lists} (IL), including the genuine input hypotheses on the two laws, exposure, credit, touched-token removal, proposals, signed comparisons and legal reserves. Require the two structural consequences of \hyperref[src:Short-bridges]{Short-bridges}: no position is incident to two attachments, and in every atom with two attachments their ordinary positions are at distance at least two within that atom. Use \FitDisplay{\begin{gathered}
 U\ge10^{218},\quad N\ge U^{33},\quad X\le U^{.188},\quad
 v=\log N\le N^{.00060},\quad T=U^{-13}N/v,\\
 K=\lceil100U^5\rceil,\quad B=2K+2<U^{5.011}.
 \end{gathered}} The logarithm bound holds already at \(N=10^{7194}\). Keep the exact IL deterministic survival law, with \(\lambda=U^{-11.25}\), \(J=\lceil5.97\log U/\lambda\rceil,\ S_J^{-1}<U^{5.971}\), and IL's unit and pair classes \(b_H=U^{-12.35}/v,\ b_L=U^{-22.35}/v\). Keep the actual earlier link and incidence charges, but \textbf{no linked-pair multiplicity cap} is needed for this matching lemma; if a cap is used for another purpose its eligibility losses still require a separate exposure proof. We prove no such surrounding estimate here.

\subsubsection*{1. Ordinary and restricted families}

As in IL normalize at \(l\) by \(S_j^{l-1}\), using the full ordinary and light pair ceilings and \(b_LN^{-\alpha}\) above pairs. Use the smaller \(U^{4.70}N^{-1-\alpha}\) on restricted endpoint lists. Through \(l=33\) set \(\alpha=.337(l-2)\), with these exceptions.

\begin{itemize}
\tightlist
\item
  Use \(\alpha=.22\) for ordinary triples of the following two types: (i) an atom, a slot and the attachment at that slot to an assigned anchor of this atom; (ii) two slots in a guest and the physical edge between their labels. Both types are fixed by the actual tokens: the first has a forced ordinary position and the second forces an internal edge. There are no rigid quadruples of IL, so no triple is removed.
\item
  In the restricted family use \(\alpha=.88\) on length-five lists naming exactly two new labels, and \(\alpha=1.93\) on length-eight lists naming exactly three new labels. The atom and its actual anchors are fixed on this family. A two-label sextuple is impossible in either family: with two new labels it would require both attachments and the internal edge.
\end{itemize}

At \(l\ge34\) retain IL's exact induced observables, name count and two flags \(m(L)\); put \FitDisplay{\alpha=.337\cdot31+.49+.340(l-34)+.150(m(L)-16).} As before every change here is to a test on the original assignments. No extra choice among predicted color classes is allowed by those changes.

\subsubsection*{2. Initial ratios}

Use \hyperref[src:Global-links]{Global-links} (GL) (1) with one immediate refinement: if none of the \(t\) prescribed positions carries the secondary tag, the bound is \(2X^{3t}N^{-t}\). Indeed that tag, if present, is then in an unspecified continuation-one sum. Keep the required uniform upper test, including the first-step exception and normalizer, so that the same factor two applies. We still require the actual \hyperref[src:Heavy-primary-pairs]{Heavy-primary-pairs} bound \(20X^3T/N\) for heavy pairs; the one-label two-attachment case no longer occurs.

The remaining \textbf{pair} costs total at most \(U^8/N+U^{24}/N^2\), below \(b_L/8\). For details, with an atom token use \(K^t\) choices. At \(t=2\) without that token, if a slot is specified use \(\sum_{A\text{ in guest}}|A|^2\le NK\); otherwise the two physical tokens have at least one attachment at a specified host, hence at most \(N\) atoms and at most \(K\) choices after fixing that attachment. At \(t=3\) with a specified slot or an attachment take the coarse \(NK^3\). With just two internal edges at \(t=3\), the number of choices is at most \(4\sum_A |A|^2\le4KN^2\) by counting ordered oriented edges, and with four new labels the crude \(N^2 K^4\) suffices. These estimates include the at most 16 label-status choices when combined with GL (1); for instance the leading three-label numerator is at most \(128 K U X^9<U^{7.8}\). The restricted pair has a specified position and fits by \(2UX^3/N\).

For ordinary higher lists use the IL nomenclature: \(t\) prescribed new labels, atom-count scale \(N^i,\ i\le2,\ d=t-i\). In particular \(d\ge1,\ l\le2d+2\), with \(l\le d+1\) if \(i=2\). In the ratio to the ceiling one may use \FitDisplay{U^{23.45+5.59t}v\,N^{-d+\alpha}.} Indeed \(2^{2l}\le16^{t+1}\) for all status subsets, and \(16KX^3<U^{5.59}\); \(2\cdot16\) is absorbed by \(U^{.10}\). This bound pays the status count on taking a maximum, not a separate summation over all atom-count classes. Likewise the restricted estimates of IL, now with the specified \(U^{4.70}/N\) pair, allow \(U^{5.7t-8.60}N^{-(t-1-\alpha)}\).

\textbf{Ordinary low orders.} The following comparisons all give less than a quarter in their indicated ratios.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At \(d=1,l=3,t=1\) there must be an atom, a slot and the sole attachment. At \(t=2\) without an attachment there are two slots and one internal edge. These are the two sparse triples, with at most one forced position choice or \(2N\) ordered internal edges in the fixed guest. The ratio is below \(2^8U^{24.55}vN^{-.78}\). With an attachment at \(t=2,i=1\) there must be a slot (three purely physical tokens on two new labels are impossible). A slot and two attachments would already fix the atom. With the one attachment use the incident sum through the specified anchor \(\sum|A|\le T\) of IL. This leaves at most \(2^8U^{24.55}(T/N)vN^{-.663}\).
\item
  At \(d=1,l=4\) we have two slots, their internal edge and one attachment. For a primary attachment neither prescribed position can have a secondary tag, by the distance assumption; use the refined bound above and \(\sum|A|\le T\). For a secondary attachment the specified guest and anchor have at most two \textbf{incoming} links. There are therefore at most \(2K\) choices, with the factor \(U\) still allowed. Since \(2KU<T\), the two cases together give at most \(2^{10}U^{10.55}N^{-.326}\); \(33(.326)>10.55+\log_U(4\cdot2^{10})\).
\item
  At \(d=2,i\le1,l\le4\) use \(33(1.326-.00060)>40.55\); in the remaining low-rank checks we may use the coarser \(5.7t\) in the numerator. At \(l=5,i=1\) the guest is specified by a slot: \(t=3\) allows at most two internal edges and two attachments. With an attachment use a fixed position and \(\sum |A|^2\le NK\) rather than \(NK^3\). Without one the three slots and two internal edges specify adjacent edges in a single atom, with at most \(4NK\) ordered choices. At \(i=0,t=2,l=5\) at least one position is fixed by an attachment. Thus \(33(.989-.00060)>30.55\) suffices in all cases including constant choices. At \(l=6\) only \(i=1\) is possible; use IL's \(6KT\) incident bound, against \(33(2-4(.337))>40.55-10-13+\log_U24\).
\item
  For \(d=3,4,5\), \(i\le1\), at \(l=2d+2\) either \(i=1\) and at least one slot and one attachment occur, or \(i=0\) and both attachments occur at \textbf{distinct} positions. In the first case at most a constant times \(TK^{t-2}\) choices remain, by fixing the attached position and using the incident-order sum in the specified guest. In the second at most a constant times \(K^{t-2}\) remain. Relative to the generic bound these save \(U^{10}\) and, in the first case, an additional factor \(N/T\). Even at \(d=3\), \(i=0\), \(33(.978-.00060)>40.55-10\), and the slack increases. At \(d=3,l=7,i=1\) a slot is necessary, so \(\sum|A|^4\le NK^3\) saves \(U^5\), enough as \(33(1.315-.00060)>46.25-5\). The other shorter lists fit generically: \(33(3-4(.337)-.00060)>46.25\); at \(d=3,l=7,i=0\) use \(40.55\); at \(d=4,5,l\le2d+1\) use \(33(.326d+.337-.00060)>23.45+5.7(d+1)\).
\item
  At \(d\ge6,i\le1\) use \(33(.326d-.00060)>23.45+5.7(d+1)\). At \(i=2,d\ge2\) use \(d-\alpha\ge.663d+.337\).
\end{enumerate}

\textbf{Restricted low orders.} At \(t=2,l\le5\) use \(33(.12)>2.8\). At \(t=3,l\le7\) use \(33(.315)>8.5\). At \(t=3,4,\ l=2t+2\) both attachments fix distinct positions, neither the designated endpoint. Save \(U^{10}\), so the exceptional octuple fits using \(33(.07)>8.5-10\), and at \(t=4\) use \(33(.304)>14.2-10\). For \(t=4,l\le9\) the denominator power reaches \(.641\). Finally at \(t\ge5\) use \(33(.326t-1)>5.7t-8.60\).

\textbf{High levels.} As in IL \(d\ge16,\ m(L)\le d+6\), so \(\alpha\le.830d-1.443\). Use the finer \(5.59\) numerator: \FitDisplay{33(.170d+1.443-.00060)>23.45+5.59(d+2).} For restricted lists \(m(L)\le t+4\) gives \(t-1-\alpha\ge.170t+.743\); use \(5.59t-8.60\) instead of \(5.7t-8.60\), by the same \(16KX^3\) estimate with one position fixed. This proves all initial quarter bounds.

\subsubsection*{3. First-crossing proof}

At each entrance, with the ordinary pair corrections and the normalization of IL, use the exact same proof of the high enlargement, now with the incremental exponent \(.49+.340(k-1)\). Thus the ordinary maximum is \(2S_j^{-1}N^{-a}\), where \(a=.337\) through \(l=32\) and \(.49\) thereafter, since \(20B S_J^{-1}N^{-.340}<1/2\). This refers to the nonexceptional part at the three steps below.

\begin{itemize}
\tightlist
\item
  At an ordinary pair the two exceptional triangle types have maximum \(S_j^{-1}N^{-.22}\). In type (ii) any two tokens force the third. In type (i) if the atom is known either its slot or an attachment gives at most two choices of the remaining token. If the atom is unknown, a slot and its attachment are globally heavy in GL. They do not occur at a light pair and at a full pair the extra ratio \(b_L/b_H=U^{-10}\) absorbs even \(B\) choices in a mark. The total coefficient on this last case is at most one by the current normalized mass bound: an assignment has exactly one atom token.
\item
  The restricted exceptional steps have gaps \(.88-.674=.206,\ 1.93-5(.337)=.245\). Through a four-list extending to the special five-list the two labels are already visible, as in IL. Through a seven-list in the other case all three labels are visible: the completed eight-list has three slots, two internal edges forming a tree, two attachments and the atom. Even on deleting a slot its label occurs on an internal edge. The atom and designated slot are never deleted in an extension of this family. There are thus at most 16 possible extending tokens, among slots at those labels and edges on those labels and the two fixed anchors. Outgoing gaps from all special levels meet the usual slope whenever nonexceptional.
\end{itemize}

Consequently the second part where present has total at most 16, maximum \(S_j^{-1}N^{-.206}\), and a mark touches coefficient sum at most \(16S_j^{-1}N^{-.206}\) there. There is no two-survival increment. No higher-order support split changes the unit corrections. By (M), reciprocal telescoping and the same two-part square bound, the jumps and summed variance are at most \FitDisplay{\begin{aligned}
 &4BS_J^{-1}N^{-a}+32S_J^{-1}N^{-.206},\\
 &192BS_J^{-1}N^{-a}+8B^2b_L S_J^{-1}
       +1536 S_J^{-1}N^{-.206}+2048 b_L S_J^{-1}.
 \end{aligned}} Omit the last two variance terms and the exceptional jump off those steps. The drift is unchanged from IL. At \(1/4\) the Bernstein exponent exceeds \FitDisplay{\min\{N^a U^{-11.03},\ U^6v,\ N^{.206}U^{-6.05}\},} again omitting the last term elsewhere. After division by \(v\) the powers of \(U\) exceed \(.071,5.12\) for the two ordinary slopes and \(.72\) for the exceptional part. These suffice for IL's identical low and high unions through the first failed round. The two credit powers remain \(.25,.1966\) or better.

\subsubsection*{4. Signed tests and reserves}

The \hyperref[src:Support-weighted-exposure]{Support-weighted-exposure} proof works with exactly these \(U,N\): \(1280<U^{.015}\), \(8B^2<U^{10.03}\), and \(.015+.02+4(5.011)<20.10\). Use \(N/U^{32.8}>N^{.006}>1000v\) and the same drift, including \(10U^{-5.97}<\nu/50\) at \(\nu=U^{-5.95}\). The polynomial unions and support on all actual prefixes follow. Keep the chronological cancellation: now \FitDisplay{\Pi\le J\lambda U^{4.70}+2U^4<U^{4.8},
                  \qquad N^{.3}\ge U^{9.9}>4\mathrm e\Pi^2.} At the new order \(T/Y_*>N^{.57}\) for \(Y_*\le U\), \(K/T<U^{-14}\), \(96U^2K/T<1,\ 4KU^2<10^4N\). Keep all actual \hyperref[src:Predictable-repair]{Predictable-repair} pre-match, incidence, conditional uniform support and backup hypotheses including the separate opportunity and extra-tag tests. The comparisons for \(2X(10^4+10^5)\nu<U^{-5.7}/10\) and prior use hold unchanged. Hence the same simultaneous signed, vacancy, missed and proposal conclusions hold, with actual cap exponents \(5.3,5.7\) in S and P. These size bounds do not supply the public, geometric, stock, or terminal steps. \(\square\)
\subsection{The Unweighted Link Precursor at Height 21}\label{src:Unweighted-links}
\noindent\emph{Archival source: }\nolinkurl{proof/Unweighted-links.md}\par\smallskip\noindent\emph{The unweighted link precursor at height 21}\par\smallskip
Continue \hyperref[src:Signed-probes]{Signed-probes} (SP), including its prelisted signed comparisons, both paired roles and the conditions on \(X,Y=10^{105},h\), \(a_A^{-1}<U^4\) and \(U^{-5}\) surplus. This supplies only the changed exposure and \textbf{unweighted link precursor} estimates. The actual upper and lower pressure, occupancy, missed, entered-round and final transfer estimates are separate obligations. Take \FitDisplay{U=10^{224},\quad U^{21}\le N\le10^{8100},\quad
 v=\log N\le N^{.0009},\quad x=6,\quad T=U^{-6}N/v,\quad\alpha=4.} The log bound holds since \(\log_{10}(4704\log10)<4.04\).

\subsubsection*{1. Counts}

Keep SP's pilot lengths using its same upper \(8100\log10\). We have \(1000U^{20}N^{-8}<U^{-147}\) and use \FitDisplay{q_0=3U^6v,\quad B_0,D\le U^{10.019}v,\quad
 (V_b,V,R_h)=(U^{6.25},U^{10.45},U^{10.42})N^{.0019}.} They dominate the original old caps and \(K/T,B_0/N<U^{-10.96},\ e^2T>8K,\ N>100(q_0+1)K^2,\ D(q_0+2)<N,\ B_0<N/(10K)\). Further \FitDisplay{q_0+2U^{.2}q_0^2<U^{-8.74}N,\qquad
 5V+q_0 V_b<U^{-8.68}N,\qquad V/N\le U^{-10.5101}.} Set the initial two-step threshold to \(U^{-10.36}\); take \FitDisplay{(\epsilon_p,\epsilon_0,\epsilon_1)=(U^{-5.57},U^{-10.17},U^{-4.88}/D)N^{-.0002},
 \qquad (A_p,A,W)=(U^{5.797},U^{10.397},U^{5.107}D)N^{.00030}.} The same indexed bound \(603(\ell+1)<U^{.226}\) gives \(4U^{10.36}+A+2<R_h<V/10\). Using \(5.797+10.019+.0012(21)-21=-5.1588\) gives \(A_pD/N<U^{-5.158},\ W/N<U^{-5.848}\), and hence \(C_*/N<U^{-5.80}\).

\subsubsection*{2. Pin accuracy}

In \hyperref[src:Early-directs]{Early-directs} (ED) §4 use \(U^{.03}\) for the raw range \textbf{and} the absolute stop of the unmodified lists, and \(U^{.03}D/N\) as the later point cap. Indeed the raw sum of absolute majorants is at most \(10^4\) by ED, below half this stop. The raw point bound before division by \(N\) is at most 500 from a single hub or an incoming guest by the same \(5w_j/N,100s_j,\sum_{j\in i}s_j\le N\) calculation. The stripped terminal tests have unnormalized extra indicators and a designated-parent count at most \(w_j\), canceling the denominator. Their point cap uses the slot sum at most one as in Pin-deviations §2, and even the old \(U^2/N\) terminal charge fits \(U^{.03}D/N\). For the other stripped lists use \(N/w_j\le D\) and the single-winner cap in each prediction, so \(100D/N\) suffices. Thus \(U^{.06}D/N\) controls the later variance by the same crossing argument. The direct and mixed estimates have exactly their SP ranges, auxiliary stops and representations.

Use deviations \(U^{-5.067},U^{-4.64},U^{-4.25}\), respectively, times \(N^{-.0002}\). The raw exponent exceeds \(N^{.999}/(U^{10.36}V)>N^{.005}\) by \FitDisplay{\max\{2(5.067+.03),2(4.64+.49),2(4.25+.60)\}=10.26 .} In the later read estimate the power is bounded by \FitDisplay{\max\{10.134+.06,9.28+.62,8.50+1.43\}+.628=10.822 .} Even allowing \(10^{10}<U^{.045}\) in the variance/jump constants, the exponent is greater than \(N^{.999}/(U^{10.87}D)>N^{.002}\). Both estimates dominate the polynomial union through first crossings. Sum the errors over \(L+3\le300\) to get \(U^{-5.05},U^{-4.62},U^{-4.23}\).

Use \(d_*=U^{-9.70}N^{-.001}\) and the threshold \(U^{-7.70}\) in Weighted-erasure. We have \(20qU^{.2}B_0/N<d_*/10,\ d_*N/D>N^{.04}\), with both chord exponents greater than \(N^{.0009}\). Thus initial and actual erasures have costs \(10^7U^{4.2}V/N<U^{-6.27}\) and \(10^5 U U^{-7.70}\). The entrance contribution is at most \(10^5 A_pD/N<U^{-5.13}\) before the mixed modifier \(U^{.574}\), with \(400A_pD/N\) in the aggregated direct lower comparison. Using the same rules of Indexed-drift §2, the mixed drift \(800(L+1)U^{.5732}D\epsilon_1<U^{-4.28}\) and normalization charge \(10^3X^2 U^{-5.04}<U^{-4.65}\) fit \FitDisplay{(\rho_0,\rho_D,\rho_E)=(U^{-5.04},U^{-4.56},U^{-4.16}).} In particular \(2\rho_0<U^{-5}\), \(2X\rho_D+\rho_0<10^{-20}\eta\), and \(2X^4(\rho_D+U\omega_g)+2X^3\rho_E<U^{-3.58}\) at the tolerance below.

\subsubsection*{3. Group and message estimates}

Use just one grouped tolerance \(\omega_g=U^{-8.90}\) including the link lists. Per stage use \(N^{-.0002}\) times the respective bounds \FitDisplay{U^{-9.47},\quad U^{-8.10},\quad U^{-9.35},\quad U^{-4.30},\quad U^{-8.95}} for regular main, exceptional main, pure direct, backup and the rest. Retain SP's conditional raw three-direct calculation, and use the later \(U^2\) squared-range power for the rest. Then \(2(8.95+1.22)=20.34\), and the later squared powers are bounded by \FitDisplay{\max\{2(9.47+.564),2(8.10+1.94),2(9.35+.54),
             2(4.30+4),2(8.95)+2\}+.628=20.708 .} All exponents exceed \(N^{.998}/U^{20.82}>N^{.005}\). On the remaining nonpin products with more than one nonraw predictor use \(R\le U^{1.22}\). The bias \(10^5R U^{-10.36}\), drift \(800(L+1)R\epsilon_0\) and two-sided omission \(10^5R V/N\) are below \(U^{-9.11},U^{-8.925},U^{-9.26}\). Use ED's one-address upper extension at three direct factors. The pure direct comparison keeps \(U^{-9.30}\) by \(100UV/N<U^{-9.50}\). The backup comparisons retain \(.01\), as \(100U^4(K+20)V/N<U^{-2}\).

The same bias/drift comparisons with \(R=U^{.564},U^{1.94}\) and omissions \(100R(K+20V)/N\) give regular and exceptional errors \(U^{-9.42},U^{-8.05}\). The single pin entrance adds \FitDisplay{800(L+1)U^{.94}\epsilon_p+100U^{.94} W/N<U^{-4.60}} and the raw witness drift is \(<U^{-5.54}\). Hence \(KU^{-9.42}+3U^{-8.05}+U^{-4.60}<\bar K U^{-9.52}\). Use \(\tau_{\rm main}=U^{-9.52}\) with the same support and prescription rules.

\subsubsection*{4. Old, signed and centered comparisons}

Use the old smoothing first-moment estimate of ED with threshold \(U^{-9.0}\) and exponent \(>N/U^{20.3}>N^{.02}\), retaining the preliminary \(U^{-7.65}\) and final \(U^{-5.97}\) estimates. Use \(3(T/N)V(V+R_h)/N<U^{-6.0},\ 3T|F|/N<U^{-5.40}\). The unweighted omission fraction is below \(10U^{-10.50}\); the same weighted fixed-ball expression as SP is \(<U^{-9.30}\).

Use the centered \(U^{-6.70}N\) tolerance for the separate one-position omission and late-secondary sums. With the actual \(K,Y\), \(13.40+2(.47)+12(.188)+4.01+6/224<.99(21)\), and the grouped exponent also exceeds \(N^{.01}\) since \(17.8+5/224<.99(21)\). Then \(10^4(2X^3)W/N\) with its centered cost fits \(U^{-5.24}\); the meeting contribution \(10^3 Y X^6 K/T<U^{-9.33}\) fits the separate final budget. Retain SP §4 including the incoming normal slot, both orientations, and the integrated geometric bound only at \FitDisplay{10^7(10^3U^6 V+10^3 XV/a_A+20U X^6 W)/N < U^{-3.65}.} The worst exponent before numerical constants is \(1+6(.188)-5.848=-3.720\). No positive lower law at omitted roles is inferred.

\subsubsection*{5. Restoring the unweighted link precursor}

Only for the positive \textbf{conditional} comparison of \hyperref[src:Height-28]{Height-28} §1 with \(W_i=1\) one may use \(U^4\omega_g\) where the earlier bound used \(U^{5.5}\omega_g\). Here is the accounting, retaining its contamination classes and stopping order.

Use the same conditional expression (3) in Separate-shadow §2. The child contribution at \(y\) before its predecessor tags is \(O_0(y)U_i(y)\le2X\); there is no transition coefficient, extra slot, or exterior physical reciprocal. Each earlier direct costs at most \(Y\), and there are at most two. At a new predecessor keep the entire list of its predetermined children, multiplied by \(1/N\), with their other fixed direct factor if present, as in Compensated-basic §1. The actual evaluated multiplier including the tested direct therefore costs at most \(2XY^2\); the grouped centered error at tolerance \(\omega_g\) is restored by at most this factor. In its conditional numerator the other incoming tags at the predecessor are \textbf{inside} the one-variable public comparison, already charged by §3, not in this centered multiplier. The (A) denominator and its changes contribute the same multiplicative \(1+O(XY^2\zeta)\) factors on the ideal mass and at most two on the additive terms, as in Height-28. The public numerator error has exterior factor at most \(2XY\). The final guest-variable shadow replacement after the direct removal costs no more than \(2X\) on a bounded coefficient. A distance restriction retained as a predictable zero in the earlier nonnegative sum requires no multiplier on a future value. Any separately charged fixed-ball omission would have the unaveraged coefficient at most \(2XY^2\). In particular even the previous \(U^{2.5}\) grouped divisor times \(2XY^2\) and the constant two fits \(U^4\). The same calculation applies to either exceptional primary count used for a link chord; it does not apply to the full primary hit at an oriented physical pair.

For fixed old predecessors retain the calibrated final (DS) error separately. For a free pin the one direct has the separate cost \(2X\rho_D\) (and the injection comparison uses \(\rho_0\)); it cannot be on a two-old bridge. The removal of a \textbf{direct factor itself} at a played pin still uses the actual unweighted injection-ball estimate, bounded after the \(2XY\) coefficient by \(U^4\omega_g\). Extend the nonnegative list past a putative charge crossing only through already reached predecessors as in Height-28, removing the reach indicator after their conditional upper estimate. The earlier smoothed groups and fixed-slot tests therefore still use predeclared weights. Consequently with the earlier replication constant even \FitDisplay{4\cdot10^{12}\left(U^4\omega_g+\rho_0+2X\rho_D+
                  U^{-5.97}+U^{-5.24}+U^{-6.70}\right)<\eta/100.} This changes no actual charge bound or conditional proposal law. Other grouped tests, including fixed-primary physical, signed and receiver calculations, retain their own restoration factors. \(\square\)
\subsection{Slot-weighted Real Spokes for the Second Shorter Clock}\label{src:Weighted-chronology}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-chronology.md}\par\smallskip\noindent\emph{Slot-weighted real spokes for the second shorter clock}\par\smallskip
Use the order of \hyperref[src:Earlier-short]{Earlier-short} (ES), \hyperref[src:Earlier-anchor]{Earlier-anchor} (EA) and \hyperref[src:Raw-slot-witness]{Raw-slot-witness} (RSW) for the actual raw masked tests. Keep their prelists and actual chronological and support assumptions at \FitDisplay{U=10^{224},\quad U^{13}\le N\le10^{8100},\quad
 w=2.78,\quad K<U^{2.789},\quad T\le U^{-4.86}N/\log N,
 \quad \zeta=10^{-618.72}.} Use \(K/T\le U^{-4.5},\ X=8.5\cdot10^{41},\
Y=10^{85},\ a=10^{-481},\ \nu=U^{-2.025},\ d=1.995\). Assume \hyperref[src:Shorter-clocks]{Shorter-clocks}' actual second clock guarantees, the weighted missed tests including \hyperref[src:Witnessed-repairs]{Witnessed-repairs} (WR) (1),(3), and the actual fixed-mask and unary inputs below. In particular require the old upper primary and weighted primary estimates at the true exterior tags, \(|Q_1(y)|/N\le U^{-2.20}\) and sparse earlier loss \(10U^{-3.35}N\) excluding the separately paid links. Keep full backup separation throughout each atom. None of the public inputs or the entered matching is inferred from the order alone.

For a reference test retain RSW's notation \(R_*(t)\), \(b=p^h u\), now using the bank \FitDisplay{B_*=\Gamma p^{h+1}u/10^3} with actual \(p\), as in \hyperref[src:Endpoint-raw-lower]{Endpoint-raw-lower} (ERL). Thus \(B_*/b\ge1.12\cdot10^{-430}\) and \(B_*\ge1.57\cdot10^{-682}\). The free mask product \(u\) here uses the actual distinct rows after merging, not the number of displayed factors before merging.

\subsubsection*{1. Public and small-family estimates}

Keep the unweighted slot-free upper test RSW (1) for all the original sublists, including direct colors in EA. Again \(bN/Y^3>N^{.80}\). Also require, for a fixed repair guest \(j\), the additional upper test \FitDisplay{\sum_t W_j(t)\,R_*(t)\prod_{c\in C} Z^0(c,t)\le8bN ,
                   \qquad |C|\le3.\quad\text{(1)}} Here \(W_j\) is the preliminary normalized \textbf{backup} slot before further nonnegative deletions; \(Z^0\) is the raw normalized backup physical subcolor. The centers in \(C\) are distinct nonhubs of \(j\), their addresses distinct from all retained raw requirements, with the original reference side, fixed-index omissions and singleton conventions. For (1) exclude guests \(j\) which occur among the raw mask rows or have a hub image at any of the \(h\) other physical centers. This is a deterministic prelist after sorting, not after seeing the used edges. In particular no factorization of a slot with its own protection, a mate slot in its row, or one of its own pin intensity bits is required. Use both predetermined reference sides; when extra fixed names require omitting a bounded number of indices, their total \(O(XY^3)\) fits within the same upper bound by using the preliminary comparison with slack.

Suppose \(V_b\le U^{5.20}N^{.0028}\) bounds the number of hub occurrences per label and let \(\mathcal D\) be the excluded guest set for the given mask and centers. Then \(|\mathcal D|\le 3V_b+3\). At each label \(x\) the number of earlier \textbf{primary} contacts available in \(\mathcal D\) is below \(10^{-490}N\), with the following standard additional prelists. Use the first-child weights of ERL §3 on these fixed sets, including the unary pin incoming estimate with error \(\le U^{-2.25}N\). Use the actual original old and free-pin comparisons, the one-direct \(4XY/N\) point cost for a new nonmeeting anchor, and \(4XY^2/N\) only with the at most \(6eN\) off-hull first children at two-direct meetings in a guest. Thus the predictable means cost at most \FitDisplay{10^5 XY|\mathcal D|+U^{-2.25}N <10^{-500}N.} These are unweighted first incidences, not charges for an entire descendant tree. The primary-hit chord at the old, pin-block and new stages has jump \(10T\) and handles the same polynomial unions. This also bounds any subset subsequently attempted on missed atoms. For earlier ordinary parents at \(x\), the number of child attempts in these guests is at most \(K|\mathcal D|<10^{-500}N\) by guest injectivity. Neither estimate restricts the predictable coefficients to a random family before testing.

\subsubsection*{2. Entered estimates}

The near comparison, the RSW mixed primary sum and its translated unit tests are unchanged since \(400XY U^{-2.20}<10^{-360}\ll b\). The preliminary auxiliary factors are bounded before erasures as in WR. The receiver estimates retain \(96XY^2K/T<1,\ XY^2(3\nu+4U^{-d})<1/4,\) \(2.2\cdot10^5\nu<.042U^{-d}\). The two receiver exponents exceed \(N^{.54}\), since \(.46(13)>2.025+2.789+.188+2(.38)\) and \(.46(13)>1.995+2.791\). All charges below include the step at the first possible stop, with zero charged after it.

In the first two cases of RSW (2), the earlier tested label \(t\) is an attachment. Keep the bounds \(2\cdot10^4b\nu N,\ 48bXY\zeta N\) respectively. For the third case \(x\) is earlier and \(t\) new. Pay the earlier-secondary and repeated-address exceptions by ES, separately below. Otherwise all contacts of the new position are nonhub images of the placement guest; its own hub images cannot be used for these attachments or as ordinary positions. In a guest outside \(\mathcal D\), apply (1) through the conditional normalizer lower bound \(1/2\). The probability cost is now \(16b\), not \(16Xb\). In \(\mathcal D\) use \(16Xb\) from the unweighted comparison, even if the slot and a raw mask would be incompatible. By the previous bounds and the usual true opportunity cap the total step compensator is at most \FitDisplay{16b(\nu+2U^{-d})N+32Xb\,10^{-490}N .}

For the fourth case \(t\) is the ordinary parent of a new position at \(x\). Use WR's bad-parent rule before assigning \(t\): any earlier contact at a companion center is paid by the unconditional reached-attempt charge \(6hKXY^2\). On the remaining guard \(I_t(x)\) the prospective physical address to \(x\) and both possible earlier contacts are distinct. For guests outside \(\mathcal D\), use (1) at \(t\) with the prospective extra tag, then the child's actual \(2W_j(x)k_v(x)/N\) point price with its parent factor removed. Integrate back to atom start, obtaining \(32\cdot10^4 b\nu N\) by WR (1). In \(\mathcal D\) use instead \(16Xb\) at the parent, and bound the \textbf{whole} remaining coefficient sum on these guests by \(10XYN|\mathcal D|\), using the true ordinary incidence totals, \(W_j(x)\le X\) and \(k_v(x)\le Y\) by Short-bridges. Thus the additional compensator is at most \(320X^2Yb|\mathcal D|\). These are again atom trials with jump one by injectivity at \(x\), allowing a child never reached to contribute zero.

Each displayed compensator divided by \(N\) is below \(B_*/10^4\): after removing \(b\) the largest ordinary coefficient is below \(10^{-444}\), and the separate bad-parent term \(6hKXY^2/N\) even fits the minimum bank directly. Apply the ES step and atom chords. For the deterministic earlier-contact exceptions at \(h\le1\) keep its original allowance. At \(h=2,3\) use ES's sublists with \(h-1\) nonclashing physical companions (all \(h\) at the reverse preplaced test), \textbf{without} using (1) there. Their estimates are identical, including the case \(x\) itself is a secondary. With the actual \hyperref[src:Shorter-companions]{Shorter-companions} charge, the total qualified loss is below \(B_*N\).

For the A3 lower row use ERL with its \textbf{own} tagged and exceptional-guest inputs and smaller missed-support proof. The earlier nonrepair losses there are below \(10^{-486}N\) by \(10U^{-3.35}+3\zeta+4\cdot10^{-489}<10^{-486}\). No global \(10^{-485}N\) upper bound on all repairs is used at this clock. Keep the independent weighted A3 upper proof and both accepted and repaired A4 tests of the two shorter-clock notes. \(\square\)
\subsection{Charge Erased Winners by Weight Rather Than the Largest Possible Weight}\label{src:Weighted-erasure}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-erasure.md}\par\smallskip\noindent\emph{Charge erased winners by weight rather than the largest possible weight}\par\smallskip
This replaces the exposure/geometry estimates of \hyperref[src:Tiered-projection]{Tiered-projection} (TP) with the same lists and two-tier interface. Use \hyperref[src:Short-exit-estimates]{Short-exit-estimates}, including the actual old-size bound there, and its threshold assumptions \FitDisplay{U\ge10^{390},\qquad N\ge U^{155},\qquad X,h\le U^{1/5},\quad
 \xi=U^{-60},\quad\omega=U^{-20},\quad \tau_{\rm msg}=U^{-35}.} Keep \(h=200/\kappa\ge100\log U,\ p_-\delta_->U^{-1}\) in P (the first comparison on \(h\) also in S). S and P stock, structural charges, matching, and terminal stages are separate requirements. Use TP's abbreviations throughout. In particular \(Q_0\) is the geometric relation, whereas \(Q_1\setminus Q_0\) bars only normal edges and normal and shadow slots. This difference is essential.

\subsubsection*{1. Two caps in the decreasing-size assignment}

Use \FitDisplay{\begin{aligned}
 B_0&=7N/(eT)\le U^{65.01}N^{.0001},\qquad
 D=\lceil4Ke^{-2}\log N/\xi\rceil\le U^{80.1}N^{.0001},\\
 V&=U^{65.85}N^{.0003},\qquad
 A=U^{45}N^{.0003},\qquad W=U^{31}D N^{.001}.
 \end{aligned}} As in ME, \(w_j\ge2N/D\) is the free-pin count at hub \(j\). Here \(D\) need \textbf{not} be smaller than \(\sqrt N\). For each hub let \(s_j\) count the vertices in all of its original off-hull branches, before cropping. These branches are disjoint by ME §1, so \(w_j\le s_j,\ \sum_{j\in i}s_j\le N\) in each guest \(i\). All free pins and the roles below them are inside those branches: the tree has no other connection to the hull. In particular the coefficients charging basic masses at those pins, or masses grouped there up to two earlier links as in SS, are dominated by \(100s_j\) in total before the displayed scalar and tag factors. Indeed each ordinary role is counted with one plus its ordinary incidences, total at most three times the size of the attached atom. Degrees over a pendant branch sum to at most twice its order. Grouping at a specified predecessor depth charges each role once within the branch (allow both depths and the incident link counts). A pin is a sole old attachment, not a two-old meeting.

In the decreasing-size placement, besides TP §1's cap \(U^{.20}B_0\) on cumulative one plus old degree, stop additional insertions at a host when \(\sum s_j\) there reaches \(U^{.20}N\). At most \(2U^{-.20}N\) additional hosts are then barred. The same inequalities apply with \(8U^{-.20}+\omega\) in the eligible-load denominator: \(8U^{-.20}\le .04\kappa\) and \(B_0+2U^{.20}B_0^2<\omega N\). Fresh hosts remain eligible. At the overloaded maximizing prefix both caps are inactive because each host has at most \(4/\kappa\) occurrences at cost at most \(2B_0,N\) respectively. Thus the prefix proof and the \(100/\kappa^3\) bound on low outliers apply. At every host \(t\), \FitDisplay{\sum_{j:x(j)=t}s_j\le2U^{.20}N.} The number of exceptional guests is at most \(2U^{.20}B_0\cdot100/\kappa^3<V/100\); their hub images form a set \(Z\) of size at most \(V^2\).

\textbf{Public physical restrictions.} Write \(F\) for the exceptional hosts themselves. Retain the exceptional guest slot and pin restrictions. For \emph{colors}, replace the public ban on \(Z\times Z\) by a ban on \(F\times F\), in addition to the usual loops, geometric exclusions and occupied pairs. To see feasibility, consider the formal pin contributions in both directions of a pair not in \(F\times F\). At a source outside \(F\) the denominator \(d_j\ge b_{\rm load}\) in \hyperref[src:Joint-pins]{Joint-pins} §1 gives a full-domain nonnegative \(O_j\), including exceptional targets. At a source in \(F\) the opposite target is nonexceptional, hence again \(O_j\ge0\). Deleting any forbidden contributions therefore cannot increase the formal total. The formal residual identity holds on the pair. Restriction of the exceptional law to allowed arguments has normalization error at most \(100U^4|F|/N\) by the same row/column calculation as TP; at a given source \(\sum w_j\le N\). Thus \(v_f\ge r-2\eta-\omega\) on all these pairs, which is the direction needed for physical coloring. The formal-law error when omitting exceptional guests from the ordinary ideal pressure is at most \(100U^4 V/N\) by their count and bounded formal kernels. At a forbidden pair or slot no ordinary color is claimed. This does not assert an upper bound on \(v_f\) near a forbidden target. In \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN) §1 still \textbf{discard from that comparison} all pairs in \(Z\times Z\) and pairs with a guest having hubs at both sites. The count is at most \(10V^2\) per site; on the remaining pairs the previous upper bound on \(v_f\) applies unchanged. An exceptional guest's pins and ordinary placements still avoid \(F\).

\subsubsection*{2. Public products and precision}

Follow TP §§2--3, including the abort on any overloaded address, one-ended pilot comparisons, simultaneous tests of all initially allowed lists, and clipping without conditioning on success. Use initial adjacency and the WP threshold \((P^2)_{ab}\ge U^{-51}\). The initial degree is at most \(2U^{.20}B_0+B_0+U^{51}\). Put \FitDisplay{\varepsilon_0=U^{-44}N^{-.00015},\qquad
 \varepsilon_1=U^{-29.3} D^{-1}N^{-.00015}.} With \(v=\log N\le N^{.0001}\) and TP's \(H_0\le2(\log U)v^{.05}\), use \FitDisplay{L+3\le U^{.03}N^{.0001},\qquad
 100(L+1)q(\ell+1)\le2\cdot10^6 h^4 v H_0^3\le U^{.9}N^{.000125}.} Consequently the \textbf{added} degree of \(Q_0\) is below \(A/10\), that of \(Q_1\) below \(W/10\), by dividing three times the last bound by \(\varepsilon_0,\varepsilon_1\) respectively. The total \(Q_0\)-degree is below \(V/10\). Initial exclusions are public, unlike the additions. The raw read bound here is \(12V\): the actual hub multiplicities and guest incidence degrees, not inverse pin masses, count the neighbors. Use 4 at the pilot and \(3U^{.9} N^{.000125}\) at subsequent steps.

Here are the group bounds used prior to sparse omissions. Retain the PT grouping and its signed majorants; take absolute coefficient sums within groups.

\begin{itemize}
\tightlist
\item
  TM (8) and the direct-tag means of DS use \(2U^7/N\) per group and per-exposure tolerance \(U^{-35.6}N^{-.00015}\). The ideal coefficient is at most \(U/N\), with at most six tags.
\item
  The remaining nonpin groups use \(U^{13}/N\) and \(U^{-21}N^{-.00015}\). In fact the coefficient bound before at most six tags may be taken as \(100U^6/N\). For (A) and the predecessor tests the anchor density is at most two and up to two additional ordinary transition densities cost at most \(X^2\); a tag at a fixed target not being averaged is kept outside. For ordinary guest groups use at most \(10N\) structural mass divided by \(N^2\) and the same one- and two-position density bounds obtained by conditional exposure in Atom-bulk §2. A slot test with the extra coefficient \(b_a/m_a\) costs at most another \(X\). Terminal marked and mask multipliers have modulus at most one. These are exactly PT §2's remaining groups; no array indexed by an adaptively chosen coefficient is admitted.
\item
  For a normalized pin keep TP's \(U^{8.01}D/N\) bound and the same second tolerance, using \(3U^{8.01}/N\) at the raw stage. Include the absolute lists with weights \(s_j\) in the unary incoming pin test, for every target. The terminal pin groups retain TP's \(U^2/N\) bound and require only \(Q_0\).
\end{itemize}

Thus the raw-product bias in a nonpin list is at most \(10^5 U^{13-51}\); the remaining raw factorization is unchanged. The realized overlap drifts are bounded by \(800(L+1)\) times respectively \(2U^7\varepsilon_0,\ U^{13}\varepsilon_0,\ U^{8.01}D\varepsilon_1\) for the three principal ranges, with \(U^2\varepsilon_0\) for terminal pin groups. These are less than \(U^{-36.9}, U^{-30}, U^{-21.2}, U^{-40}\) respectively. The read-Hoeffding exponents for nonpins and raw pin means exceed \(N^{.999}/(U^{86}V)>N^{.01}\), using \(2\cdot35.6+14=85.2\) at the tightest test. For pin terms after raw exposure use the stopped auxiliary totals of TP §3. The same conditional variance sum \(U^{16}D/N\) gives read-Bernstein exponent at least \(N^{.998}/(U^{60}D)>N^{.07}\). The pilot failure probability and comparison errors are as in TP (even a crude \(2UD^2<N^2\) still suffices). These exponents pay all polynomial unions. The accumulated errors before sparse losses are below \(U^{-35.5}\) for TM and the direct means, and \(U^{-20.8}\) for the other lists. No success event was conditioned on to estimate an earlier test.

\subsubsection*{3. A weighted erasure estimate}

There is a genuine issue at this scale: \(VD/N\) is no longer an admissible error. We count the terms actually lost, not their maximum mass multiplied by the maximum count.

Let \(I_j(t)\) be the preliminary winning indicator for hub \(j\) at target \(t\), including all surplus. Consider the following nonnegative test weights, the first two on host names and the third on guest names: \FitDisplay{\begin{aligned}
 f_j(t)&=I_j(t)/w_j,\\
 g_y(t)&=\sum_{j:x(j)=t}\frac{s_j I_j(y)}{Nw_j},\qquad
 g'_y(i)=\sum_{j\in i}\frac{s_j I_j(y)}{Nw_j}.
 \end{aligned}\quad\text{(WE)}} Each point is bounded by \(D/N\), since only one entry wins a given physical edge or slot. Before old-vertex deletions the totals are at most 10 by §2's one-hub and unary weighted tests: for the latter the ideal upper bound is \(2(1+\eta)\sum_j s_j/N^2\le 4(1+\eta)\). Only an upper bound is used, so public omissions can decrease it. Denote any one of the first two weights by \(f\).

\textbf{Fixed neighbors.} For every nonhub old vertex \(v\), let \(S_v\) be the set of its adjacent hub labels in the old skeleton, fixed before the pilot. Simultaneously \FitDisplay{\sum_{t\in S_v}f(t)\le d_*:=U^{-32}N^{-.001}.} Indeed a winner requires at least one successful pilot trial. Conditional on the raw bits the independent trials have probabilities at most \(10w_j/N\) each by the protection denominators. Replace each indicator by the number of successful copies in that entry. The expected dominating sum is at most \(20q U^{.20} B_0/N\), using \(\sum_{j:x(j)=t}s_j\le2U^{.20}N\) for \(g_y\). This is below \(d_*/10\). Each jump is at most \(D/N\); the exponential moment at \(N/D\) gives failure at most \(\exp(-d_*N/(2D))\). This comparison does not assume independence of the winning indicators.

\textbf{Delayed old images.} Now freeze the preliminary experiment and apply the placements of TP §4. The cap \(U^{.20}B_0\log N\) on cumulative one plus old degree at nonhub images gives total old weighted multiplicity and played degrees below \(V/10\), including the crossing step. At a step with \(j'\) earlier neighbors at most \(3V+j'V<N/10\) labels are barred. Point probabilities are at most \(4/N\). The cap and independent-proposal estimates of TP §4 give \(400V^2\) changed nonhub proposals; allow \(H=800V^2\) if counting moved parity witnesses as well.

The previous nonhub neighbors of any one \(v\) also have total \(f\)-weight at most \(d_*\) simultaneously, by the same scaled moment: the compensator is at most \(40B_0/N\), jumps at most \(D/N\). These tests can be stopped before placing any \(v\) whose earlier neighbors violate the bound. Their failure probabilities and the preceding cap probabilities are paid separately, not conditioned on when estimating the next trial.

Consequently for any fixed host \(z\) the total \(f\)-weight of partners of \(z\) on skeleton edges played \textbf{after} the pilot is at most \(2U^{-30}\). To verify this let \(A_v\) be the labels of all earlier neighbors at a placement \(r_v\). If \(z\in A_v\), the contribution is \(f(r_v)\) with jump bound \(D/N\); the sum of compensators is at most \(40V/N\) by the degree bound at \(z\). If \(r_v=z\), the contribution is \(\sum_{t\in A_v} f(t)\), now at most \(2d_*\) before stopping. Here the compensator sum is also at most \(40V/N\), since \FitDisplay{\sum_v\sum_{t\in A_v} f(t)\le V\sum_t f(t)\le10V} pathwise. Apply the exponential moment at \(1/(2d_*)\) to each, with threshold \(U^{-30}\) each. For occupied slots the same bound \(U^{-30}\) holds for the total \(f\)-weight of old nonhub labels in a fixed guest, and for the sum of \(g'_y(i(v))\) over placements with \(r_v=z\), for all \(y,z\). These have jump bound \(D/N\) and compensator at most \(40B_0/N\) each. All failure exponents here exceed \(N^{.0009}\) or \(10^5\log N\), also for arbitrarily large \(N\). This proves the stated estimates simultaneously.

\subsubsection*{4. Apply the erasures}

For a single hub use \(f_j\) for each lost target. For incoming primary mass at \(y\), use \(g_y\) for lost physical partners and \(g'_y\) for lost guest slots, also when the additional slot factor is at \(z\ne y\). For the additional direct or physical spoke at a fixed \(z\) in a one-hub average use the same \(f_j\) partner estimate at \(z\). These are all the nonterminal pin products in TP §5. The normalization by the ideal \(w_j\), including the usual surplus factor, precedes substitution of the actual count. The coefficients in these comparisons cost at most \(10^4U^{8.01}\) times the (WE) masses: for one hub the coefficient \(O_j(t)\) cancels against the pin normalization; for a weighted incoming term use the same cancellation, §1's \(100s_j\) bound, the PS modifiers up to \(U^6\), and the one additional tag up to \(U\). This also covers both signs by taking absolute majorants.

The remaining \textbf{added} \(Q_0\)-exclusions at any name cost at most \(AD/N\) in each such weight, since each point is at most \(D/N\). Accordingly the total late loss in the preceding averages is at most \FitDisplay{10^5 U^{8.01}(U^{-30}+AD/N)<U^{-21}.} Initial geometric prohibitions, original hub slots and played hub pairs are public, \textbf{not} late deletions. As in WP §4 compare the initial allowed sums on their domain, omitting the deleted ideal terms without inverse pin factors. A given hub loses at most \(10V\) potential labels. At a fixed incoming target, excluded guests or excluded source hosts cost at most \(10V\) names of each kind: for guests use the slot restrictions including exceptional guests, and for sources the public physical exclusions and occupied pairs. Their ideal \(s_j\)-mass is at most \(30VU^{.20}N\) by §1. The extra fixed spoke in a product is charged in the same way. Thus the initial cost even with \(10^5U^{12}\) in factors is below \(U^{-30}\) on the normalized scale. The geometric loss per hub is in particular below the spare precision in its retained count. Terminal pin products have the bounded grouped range of TP §3 and can charge the counts directly. No entry is lost on account of \(Q_1\setminus Q_0\). No earlier predictor is redefined to use a relation learned later.

For other nonpin comparisons \(10^5U^{13}(V+W)/N<U^{-29}\) covers the tag changes in the public tests, and the formal corrections of §1 fit also. In TM and the direct means use \FitDisplay{100U^7[\,W+(K+20)V\,]/N<U^{-35.3}.} Only the at most six tested spokes can need \(W\); the additional forbidden and occupied labels use \(Q_0\). Together with §2 this gives the required \(U^{-35}\). For (DS) the normalized absolute range per guest is at most \(20X^2 U^2/N\), by the two slots, at most two direct factors, marginal at most two and mass at most \(10N\). Slot changes affect at most \(10W\) guests, direct changes at most \(10V^2\) old occurrences, and proposals at most \(H\) occurrences. Thus even \(10^5 X^2 U^2(V^2+W)/N<U^{-20.7}\) suffices. For independent proposal averaging use tolerance \(U^{-25}\) with Hoeffding exponent above \(N/U^{56}\), then substitute the direct means at cost at most \(1000 U^2U^{-35}\); the final slot-only estimates use §2. These replacements and the fixed small sums of SS §3 fit \(\omega\), since \(400XU^2[100(V+1)^2+8N/T]/N<U^{-20.9}\). The structural and adaptive costs are not included in this last comparison.

\subsubsection*{5. Terminal and pressure handoff}

Now apply TP §5 without change to the larger relation, in both directions for RN. In particular the single-guest extra physical suppression in the first-edge factor of (C) is charged by (T2), not by a uniform relative lower bound on the winning targets. The extra \(G_i(z)\) loss in (B) is charged by the column and row sums there. The normalized integrated loss, including omitted pairs and both roles of a primary edge in an internal-edge comparison, is at most \FitDisplay{10^5U^{12}(V^2+W)/N<U^{-11}.} The (T2) contribution itself at \(100U^6 W/N\) is below \(\omega/100\). Use the separate error ledger of Short-exit-estimates, not the old \(10^6U^{19}\omega\) total. The same direct-tag and one-extra-slot lists were included in the preceding tests. In RN §1 take \(V\) as the hub-count cap, not \(D\); \(V^2/N<U^{-23}\) and the total lost physical partners or pin winners at a site are at most \(4W+10V^2<U^{-23}N\). Here the second inequality uses \(2\cdot65.85+.0006\cdot155=131.793\). The RN raw comparisons that use these counts thus hold at the stated order; terminal density and matching claims still require their separate scalar comparisons.

For S use nonfar degree below \(V\) and the same \(4W+10V^2\) bound on color and eligibility losses. In P take \FitDisplay{P_0,P_1\le4V,\quad E_{\rm erase}\le V,\quad
 H=800V^2,\quad R_{\rm mask}\le4V.} Indeed the larger relation changes no raw resource or parity witness. Each old occurrence supplies at most two witnesses, with the same multiplicity bound on the independent proposals as on the final placements. The TP §6 checks hold with \(V\) in place of \(W\) in the mask bounds: \(2H+4V^2<p_-\delta_-N/1000,\ p_-\delta_-N/(10^5V)>N^{.5},\ 4V+8V/\delta_-<N^{.7}\), and \(4V<a_A N/100,\ 400V<cN/\log N\) if \(1/a_A,1/c\le U^{20}\). The parent Hall comparison there follows directly using \(p_-\delta_->U^{-1}\). This completes the geometry and public-comparison part only. \(\square\)
\subsection{Integrate the Excess Survival Against the Active Mass}\label{src:Weighted-excess}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-excess.md}\par\smallskip\noindent\emph{Integrate the excess survival against the active mass}\par\smallskip
Use the P clock and genuine hypotheses of \hyperref[src:Expanding-light]{Expanding-light} (EL) and the retained stocks and actual tests of \hyperref[src:Tighter-rows]{Tighter-rows} (TR). Write \(U=10^{224},\ U^{11.60}\le N\le10^{8100}\), \(K<U^{2.439}, B<U^{2.441}, X=8.5\cdot10^{41}\), \(Y=10^{85}, Z=2X^2,\ \zeta=10^4U^{-2.43}\). Here \(c=1.980,\nu=U^{-1.965},d_{\rm rep}=1.935\). This supplies the qualified secondary spending, actual A4 charges and A3 upper and signed estimates, not the initial raw, weighted A3 lower or other allocation inputs. The changed physical prices may be as in \hyperref[src:Inhomogeneous-paired-entry]{Inhomogeneous-paired-entry} with \(a\le10^{-437}\) subject to the separate raw checks. Use the original chronological, stopping and resource assumptions on all actual comparisons.

\subsubsection*{1. The secondary and other classified credits}

Prelist TR §1 with \(b'=p^hu,\ B_*=\Gamma p^{h+1}u/10^3\), retaining the distinct-address and true merged-mask rules. Require the qualified support upper \(8b'N/Y\); \(p_-^3N/Y>N^{.86}\) suffices in the bounded-multiplicity estimate. The two orientations give \FitDisplay{H_0/N\le96b'Z\zeta<10^{-454}b'<10^{-23}B_*.} In \hyperref[src:Decaying-companions]{Decaying-companions} use \(t_0=B_* N/100>10^{-684}N\); now \(8(2b_H/S_J+B^2b_L/S_J^{5/4})<1/2\) with the EL moving light cap. We have \FitDisplay{64J\lambda B^3<U^{7.36},\quad
 600J\lambda B^2<U^{4.91},\qquad 8B^2<U^{4.89}.} The two stopped exponents exceed \(N/10^{2470}\): compare \(7.36(224)+684+\log_{10}8\) and \(4.91(224)+1368+\log_{10}8\) with 2470. The truncation uses \(\lambda N/B>N^{.10}\). This gives true accepted cost \(2H_0+3t_0<B_*N/20\). It does \textbf{not} give a bare degree bound \(10^{-486}N\).

For the lower A3 comparison prelist also each physical unit restricted to assignments spending its edge as an ordinary secondary. Use its own fixed initial degree \(c_y\) at \(xy\), zero for an absent token. The ignored unit argument of EL §4 applies without modification: the sum and outside-token bounds for nonnegative subsets only decrease, and each active prefix has deviation at most \(\beta_j/8\). Include the separate preliminary public tests on \(G_i(y) C(x,y)\) for \(x\) not preplaced in \(i\), where \(C\) is the true normalized secondary tag. Their verification and the backward physical-credit lower-row argument are not inferred from the qualified test above.

\subsubsection*{2. Marked columns}

Use the upper \(2G_i(y)/N\) on each actual designated tip; retain the preliminary normal and backup slot sums \(\le 2\lambda_+N\) on each \(J_0,J_2\) column, as well as the genuine future-mate tests, zero rules, and the \(8W_i(y)/N\) parent-integrated backup bound of \hyperref[src:Shorter-companions]{Shorter-companions} §2. Thus the two initial and repair bounds per volume are \(H_*=2\cdot10^{-83},10^{-225}\) on the larger groups and \(J_1\) respectively. Use \(\epsilon=10^{-540},10^{-670}\), respectively. The injective one-endpoint property at a column gives variance \(32\lambda B^2H_j\) in one round for its active mass. By \(H_j\le2N\) and the bounds above, the active and accepted exponents at \(\epsilon N\) exceed \(10^{150}\): even \(11.60(224)-4.91(224)-1340-\log_{10}32>150\).

In \hyperref[src:Rare-marked-slots]{Rare-marked-slots} (RM) put \FitDisplay{d_j=8\lambda(2b_H/S_j+B^2 b_L/S_j^{5/4}),\qquad
 D=\sum_{j<J}d_j/s_j
 \le16(2b_H+B^2 b_L)/S_J^{5/4}<U^{-1.5}.} The bound on \(D\) still gives \(H_j\le2S_j(H_*+\epsilon/S_J)N\) at every reached prefix by RM's discounted induction. It is too coarse if used directly for the final drift. Instead sum \(d_jH_j\) with the factor \(S_j\) retained: \FitDisplay{D_*=\sum_{j<J}S_jd_j
       \le8J\lambda(2b_H+B^2 b_L S_J^{-1/4})<U^{-3.48}.} Using the undiscounted centered tests also, RM now gives \FitDisplay{|A_J-H_0|/N\le 2\epsilon+2(H_*+\epsilon/S_J)
       (S_J+U^{-c}/.18+D_*+2B\lambda)
 <\begin{cases}10^{-521}&J_0,J_2,\\
                10^{-660}&J_1 .
   \end{cases}} In particular \(U^{-c}/S_J<U^{.001}<2\). The atom offsets are valid since \(KX<10^{-225}N\). Their actual missed mass gives compensator \(8\nu H_*N\), below \(2\cdot10^{-522}N\) and \(10^{-663}N\) respectively. The same entered chord at jump \(K\) gives separate actual repair charges below \(10^{-521}N,10^{-660}N\); \(10^{-660}N/K>10^{1390}\).

\subsubsection*{3. Upper incidence and marked rows}

Use \hyperref[src:Rare-endpoint-credits]{Rare-endpoint-credits} (RE) with the same \(h_*=4\cdot10^{-42}\), the EL classified unit estimate at \(q_y=b_y+10^{-43}\) and the frozen classified value \(b_y\) until retirement. For eligible \(x\) not already placed in \(i\), the slot \((i,y)\) and physical edge \(xy\) are light. Use the backward hole payment with \(r_0^{\rm pay}\le1.01\cdot10^{-433}\) and covariance \(\lambda b_L/S_j^{5/4}+32\lambda^2\), retaining the two signed raw rows separately. At \(10^{-488}N\) including doubling, the exponents exceed \(10^{500}\) since \(11.60(224)-4.91(224)-976-\log_{10}32>500\). The active \(q_y\) support is at most \(5\cdot10^{-42}S_jN+10^{-488}N\). The RE cumulative slot error per \(N\) is bounded by \FitDisplay{5\cdot10^{-42}(3U^{-c}/.18+8B\lambda)
  +10^{-488}(3J\lambda\max\beta_j+8JB\lambda^2)<10^{-483}.} The end conversion of these slots costs below \(2\cdot10^{-485}N\); EL's exceptional and covariance allowances are below \(10^{-686}N\). Thus the signed accepted errors are below \(10^{-482}N\), and the accepted cost at normal holes is at most \((1.01\cdot10^{-433}h_i+10^{-482})N\).

Use RE §3's translated atom supports of size at most \(L=h_*N/K+2\) and tolerance \(t=10^{-480}N/K\). Here \(\lambda L>10^{240}\), and \FitDisplay{\frac{10^{-960}N}{4800J\lambda B^2Kh_*},
   \qquad\frac{10^{-480}N}{32B^2K}
              \quad\text{both exceed }10^{32}.} Use the original stopped marked-support cutoff, not conditioning on its success. The full missed debit in RE (2) is below \(4\cdot10^{-480}N\), since \(K(S_J+3U^{-c}/.18+8B\lambda)L<10^{-483}N\) and the final centered-error multiplier there is \(<1\). This gives the following on each actual tested row: the two raw marked sums differ from their own initial fractional values by at most \(5\cdot10^{-480}N\) each; including new endpoints and the omitted graph of degree \(10^{-683}N\), \FitDisplay{|N_{H_A\setminus Q^+}(x)\cap A_i|<10^{-474}N .} The raw density shift, actual initial fractional errors and the lower row still need their own comparisons. \(\square\)
\subsection{Match the Uncovered Guest Mass, Not Just Its Number of Atoms}\label{src:Weighted-mass}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-mass.md}\par\smallskip\noindent\emph{Match the uncovered guest mass, not just its number of atoms}\par\smallskip
Use \hyperref[src:Degree-credit]{Degree-credit} (DC) with the substitutions here for the ordinary S and P matching, including \hyperref[src:Mutable-Q]{Mutable-Q}. There is no change to the fractional atom law, the lists of S/P terminal tests, or the separate geometric requirements. The purpose is to avoid a factor of \(K\) in the amount of backup work. All parameters are for this one matching, not the later P or S calls.

\subsubsection*{1. Weighted loss test}

Keep DC's assumptions except that \FitDisplay{U\ge10^{1100},\quad N\ge U^{480},\quad 0<\xi\le U^{-120},
 \qquad T=\xi N/\log N,\quad K=\lceil100U^{10}\rceil .} For every guest include the test \FitDisplay{\sum_{A\ \text{in the guest}} |A|\,1_{\{A\text{ missed}\}},} where \(|A|\) counts \textbf{new positions}, excluding attachment anchors. The coefficient is outside the unit observable. Their sum is at most \(N\) per such test. Its prediction vanishes because atom-token mass is one. Keep DC's unweighted host tests counting missed atoms attached at a host; no size-weighted host test is needed. Every test now has at most \(2N\) terms on distinct tokens, with coefficients of absolute sum at most \(2N\) and individual modulus at most \(K\). The unit-credit tests of DC are unchanged: the new functions are just the vacancy observations again.

Use \FitDisplay{\nu=U^{-21},\quad \lambda=\beta=U^{-32},\quad s=1-\lambda(1+\lambda),\quad
 J=\lceil22\log U/\lambda\rceil.} Then \(J\le U^{33},\ J\lambda\le22\log U+1,\ s^{-J}\le U^{23},\ s^{-B}\le2\) with \(B=2K+2\le U^{10.01}\).

\subsubsection*{2. Credit, concentration and weighted support}

Use the same ordinary and restricted codegree families and first-failure convention as DC, with \FitDisplay{b_l=\begin{cases}U^{-114}(\log N)^{-1}N^{-(l-2)/7}&\text{ordinary},\\
                   U^5 N^{-1}N^{-(l-2)/7}&\text{restricted},\end{cases}
                 \qquad \bar b=U^{-90}/\log N.} The initial pairs obey \(b_2/4\) by (DC1), including \(4U^4\xi\le4U^{-116}\), and by the designated-position bound (TM). The actual ordinary pairs stay below \(s^{-J}b_2\le\bar b\) while active before first failure. For \(l\ge3\) compare (W3) with \(b_l/4\). For \(l=3\) the spare power \(N^{6/7}\) covers \(4U^{204}\log N\); for \(l\ge4\), \(N^{5(l-2)/14}\) covers \(4U^{114+30l}\log N\). For restricted lists the bound of \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} §2 is \(U^{30l}N^{-1-(l-2)/4}\); \(N^{3(l-2)/28}>4U^{30l}\) for \(l\ge5\). At \(l=3,4\) use \(U^{30l}N^{-2}\): besides the prescribed slot and atom token another new label is forced because the prescribed position has no attachment. This leaves \(N^{1-(l-2)/7}>4U^{30l}\).

In the stopped calculation of DC §3 the normalized codegree drift is at most \(2B^2(J\lambda)\bar b<1/8\). The maximal jump is at most \(2BU^{23}N^{-1/7}\le U^{34}N^{-1/7}\), and total variance proxy at most \(U^{45}N^{-1/7}\). At tolerance \(1/4\) the exponent exceeds \(N^{1/7}/U^{46}\ge N^{.04}\), sufficient for \(N^{10B+20}\) tests with times since \(N^{.039}\ge U^{18.72}\) and \(\log N\le N^{.001}\). The unit-credit and degree drift and variance are bounded by \(U^{21}\bar b\), with jump at most \(2B\bar b\), so drift is less than \(\lambda/16\) and the exponent at \(\lambda/16\ge U^{-33}\) exceeds \(U^{-66}/(4U^{21}\bar b)>1000\log N\). Use the same concatenation of entered rounds, including a first failed round. Both failure unions together cost less than \(N^{-10}\).

For each potential test, all drift terms are summed with absolute coefficients. The whole conditional drift is at most \(144 B\lambda (22\log U+1)N<\nu N/10\). In either exposure of DC §4 the jump bound becomes \(2K(B^2+2B)\le U^{31}\) with unchanged total probability sum at most \(U^{21}N\); thus variance proxy is at most \(U^{83}N\). The same bounds apply to the sum of absolute coefficients on still-active support tokens, whose one-step conditional mean is \(s\) times its current value. At tolerance \(U^{-58}N\) the exponent exceeds \(U^{-200}N\ge N^{.57}\); union over both exposures, all tests and entered rounds costs less than \(N^{-10}\). Hence the accumulated centered error is at most \(2JU^{-58}N\), and final active absolute coefficient sum at most \(2s^JN+JU^{-58}N\le3U^{-22}N\). Converting each still-active value to uncovered costs at most twice its absolute coefficient. This proves error at most \(\nu N\) simultaneously, in particular both the new guest-mass test and the unweighted host-loss test.

\subsubsection*{3. Repair by actual mass}

In any guest at most \(\nu N\) \textbf{positions} are in missed atoms, and altogether at most \(2\nu N^2\). Every nonempty atom of size \(d\) spends at most \(d+1\le2d\) edges and new-position charges totaling at most \(4d\) under DC §5. Thus before an insertion there are at most \(8\nu U^6N\) capped hosts, \(4\nu N^2\) spent backup edges and \(\nu N\) occupied backup slots of this guest. Keep the cap \(U^{-6}N\), the post-insertion bound \(2U^{-6}N\), and the host-incidence bound \((\nu+2U^{-6})N\) of DC. The four collision terms there are now at most \FitDisplay{8K\nu U^{10}+K\nu U^4+2(\nu+2U^{-6})U^4+8K\nu U^8<1/2.} Thus the conditional point bound \(2U^4/N\) and \hyperref[src:Proposal-survival]{Proposal-survival} with \(\Pi=U^6\) still hold. The backup row cost \(\nu N\), column cost \(2U^{-6}N\), physical cost \((\nu+2U^{-6})N\) and matching errors fit the same \(10bN\) allowance with \(b=U^{-5}\). In the raw-graph bound of \hyperref[src:Lower14]{Lower14} use \(2\zeta+8YX^3\eta+2\nu+2U^{-6}\) with the \textbf{new} \(\nu\). The comparison there with \(10^3X^2Y^3\zeta\) is unchanged. Separate exposure, sparse omissions and nonbulk order conditions remain required. \(\square\)
\subsection{Weight the Old Prohibitions Before Taking Suprema}\label{src:Weighted-old-balls}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-old-balls.md}\par\smallskip\noindent\emph{Weight the old prohibitions before taking suprema}\par\smallskip
This is a conditional geometry, public and signed-loss supplement to \hyperref[src:Provisional-floor]{Provisional-floor} (PF), with the same hypotheses on laws, actual roles, exposures and protection margins. Use \FitDisplay{U=10^{224},\quad U^{13}\le N\le10^{8100},\quad
 v=\log N\le\min(N^{.0014},U^{.020}),\quad
 x=4.86,\quad T=U^{-x}N/v,\quad w=2.78 .} In particular \(\log_{10}(2912\log10)<3.83\). Keep \(K<U^{2.789}, X=8.5\cdot10^{41},Y=10^{85},
S\ge10^{-39}\), the \hyperref[src:Low-child]{Low-child} (LC) laws, and \(1/a_A\le U^{2.15}\) on P. This is not a matching, pressure, spending or completion claim.

\subsubsection*{1. The two actual thresholds}

Keep the frozen heavy prefix, true parity cap, old branches first and nonbranch chord of PF with \FitDisplay{\begin{gathered}
 q_0=3U^{4.86}v,\quad B_0\le U^{7.659}v,\quad
 D=U^{7.659}v,\quad D'=U^{-1.10}D,\\
 V_b=U^{5.11}N^{.0028},\qquad V=U^{7.68}v,\qquad R_h=U^{7}v .
 \end{gathered}} In \hyperref[src:Original-hubs]{Original-hubs} and \hyperref[src:Old-primary]{Old-primary} (OP) no further hubs are made at the obsolete threshold \(e^2T\). No comparison of that number with \(K\) is required. Indeed the only effective mass thresholds for hub or swallowed counts are \(a=T,eT\). At either one the sum \(M\) of the \(B(v)>a\) satisfies \(M\le N+4KM/a\) by the suppressed subtree and disjoint outside branches of Mass-exits. Since \(eT>8K\) this gives \(M\le2N\); the other low-site condition and its count in Side-exits are unchanged. Bare path interiors have \(B(v)\le2K\). The old nonhub masses are handled by OP, not by a small total mass of swallowed sites. For a true hub there are at most \(q_0\) directions into the original hull, so \(w_j\ge T/K-q_0-2\ge2N/D\). In particular \(D\) also majorizes \(B_0\).

We have \FitDisplay{\begin{gathered}
 N>100(q_0+1)K^2,\quad D(q_0+2)<N,\quad B_0<N/(10K),\\
 B_0/N<U^{-5.322},\qquad K/T<U^{-5.332},\qquad
 V/N\le U^{-5.3018},\qquad 5V+q_0 V_b<U^{-2.97}N,\\
 q_0+2U^{.2}q_0^2+2N/U^2+100/\kappa^3<3U^{-2}N .
\end{gathered}} Use the same surpluses \(U^{-2.40}, U^{-3.11}\) as PF with the small class now \(w_j\le NU^{-6.15}\). For the \textbf{experiment only}, increase each protected intensity by \(M_j=\max(1,N/(w_jD'))\le U^{1.10}\) and divide its final thinning probability by \(M_j\). Even at the largest order \(20 V_b/D'<U^{-1.32}\ll\kappa^2/100\). Thus the slack, affine conditional predictions and exact true initial means are as in PF. Use its full unweighted overlap score, with all cuts fixed before the last thinning. Use \FitDisplay{\epsilon_{\rm initial}=U^{-6.88},\qquad
 (\epsilon_p,\epsilon_0,\epsilon_1)
      =(U^{-3.22},U^{-6.50},U^{-2.69}/D')N^{-.0002}.} The degree allowances, including mates and base cuts, are \FitDisplay{(A_p,A)=(U^{3.45},U^{6.73})N^{.0003},\qquad
 W_f=W=U^{2.925}D' N^{.0003}.} In particular \(4U^{6.88}+A+2<R_h<V/10\), \(A_pD'/N\le U^{-2.9689}, W/N\le U^{-3.4939}\). Here \(6.559+.0017(13)-13=-6.4189\) before additions.

\subsubsection*{2. Use a separate variance at the last exposure}

Use PF §2 up to but excluding the last thinning, retaining all its prelists and the separate provisional link majorants. Take \(L+3\le300\), \(q<U^{.396}\); \(1000U^{20}N^{-8}<U^{-83}\). With per-exposure powers \(2.71,2.50,2.29,3.16\) times \(N^{-.0002}\) the raw and pre-final exponents are at least \(N^{.999}/(U^{6.54}V_b)\) and \(N^{.999}/(U^{5.76}D')\) for general, direct and mixed tests. For large individual counts use the previous \(6.653+6.15\), including the final step. All exceed \(N^{.005}\). Retain the original absolute auxiliary stops, including stripped, direct and terminal comparisons.

At the last exposure use \textbf{true} \(D\), zero drift and constant read as in PF. Use tolerances \FitDisplay{(U^{-2.56}, U^{-2.439}, U^{-2.29})N^{-.0002}} respectively. The old unmodified variance and read bound suffice: \(5.12+.06+.06=5.24\). For a one-hub direct numerator each possible winning label has one independent final retention coin; the direct factor was frozen at the raw exposure. By the absolute stop 20, the variance is at most \(20YD/N\), the jump at most \(YD/N\). At tolerance \(s\) the Bernstein exponent is at least \(s^2N/(50YD)\). In fact \FitDisplay{2(2.439)+\log_U(50Y)+7.659+.0018(13)<12.949 .}

For a mixed list, prelist its absolute nonnegative majorant as well, before any further nonnegative erasures. The pre-thinning estimate gives a conditional sum of first absolute moments at most \(10^5 X<U^{.22}\):

\begin{itemize}
\tightlist
\item
  At one fixed hub, with a variable pin label, a variable primary physical tag occurs only with the first density; any fixed next transition is outside, as in Frozen-child §2. The true mean uses the density cap two of the pin, a transition at most \(X\), and a normalized tag of mean at most one on that support. Without this tag, for two prescribed adjacent ordinary positions integrate the first conditional marginal against the pin law first; its result is a one-site density at most two, and the second transition is at most \(X\). The same upper holds for restrictions by dropping indicators.
\item
  At a fixed receiving label, the variable guest list has at most one conditional density and one normalized slot, with the initial pin comparison on separated names. Charge the density by \(X\) and average the slot at its unit upper; the original structural majorants have sum at most \(100N\) in a guest, and the pin density is at most two before the same scaling. The uniform backup counterpart omits the density. Terminal filters only restrict. These are positive majorants, not estimates conditional on a used slot.
\end{itemize}

The original pre-final errors and drifts are smaller than one. Hence the same bound holds with room at the last predictor. Its point range is \(U^{.384}D/N\); use variance sum \(U^{.604}D/N\) before the constant read adjustment. The power \(4.58+.604+.06=5.244\) suffices. All final exponents exceed \(N^{.003}\), paying the original polynomial unions. The absolute sum bound still holds with a factor two on the simultaneous event for the final positive lists.

PF's retained-sum chord charges \(8A_p D'/N\), with exponent at least \(A_p U^{-1.10}\); keep the separate \(2A_p U^{6.15}/N\) on a large count. Keep \(1600A_p D'/N\) for the \textbf{aggregate-only} direct erasure and \(1600X^2 A_p D'/N\) on the mixed lists. The \hyperref[src:Weighted-erasure]{Weighted-erasure} adjustment uses \FitDisplay{20qU^{.2+1.10}B_0/N<d_*/10,\quad
 d_*=U^{-3.50}N^{-.001},\qquad d_*N/D>N^{.04}} and final threshold \(U^{-3.38}\). The final old cost is at most \(10^5\max(Y,X^2)U^{-3.38}\) by the actual modifiers above, and \(10^4U^{-3.38}\) for counts. Initial ideal omissions use \(10^7U^{.60}V/N\) or \(20V/N\) on counts. Thus true count errors are at most \(U^{-2.53}\) generally and \(U^{-3.13}\) on large hubs. Use \FitDisplay{(\rho_{0,s},\rho_{0,l},\rho_D,\rho_E)
   =(U^{-2.45},U^{-3.13},U^{-2.43},U^{-2.25}).} Indeed the mixed drift is at most \(800 U^{.384}D'\epsilon_1<U^{-2.29}\), and denominator changes cost \(40U^{-2.53}\) and \(4\cdot10^5 X U^{-2.53}<U^{-2.31}\), respectively, by the actual positive auxiliary comparisons. The direct error uses the single last tolerance \(U^{-2.439}\), not 300 copies of it. Both the initial incoming small forecast \(8q_0 U^{-6.15}\) and the incident center charge \(V_b U^{-6.15}\) are below \(U^{-.90}/10\) throughout. Thus \(U^{-.90}N\) suffices for small winning incidences, and the same independent injection chord as in PF gives the true unused-winner bound \(20U^{-3.11}N\).

\subsubsection*{3. Preliminary lists against old erasures}

Take PF's five nonpin tolerances now with powers \(5.40,4.15,5.15,3.80,4.61\), multiplied by \(N^{-.0002}\). The postraw power is at most \FitDisplay{\max\{2(5.40+.564),2(4.15+1.94),2(5.15+.54),
        2(3.80+2),2(4.61)+2\}+.227<12.41 .} Use \(2(4.61+1.22)\) for the other raw lists and retain the actual three-direct upper-only split. Then \(N^{.998}/U^{12.56}>N^{.03}\) pays the same unions. At \(R\le U^{1.22}\), the bias \(10^5R U^{-6.88}\) and drift \(800(L+1)R\epsilon_0\) are below \(U^{-5.25}\); at \(R\le U^{.564}\) both are below \(U^{-5.90}\). For uniform backup \(100U^2(K+20)V/N<U^{-.49}\). The changes below concern the \textbf{two-sided} tests. Negative omissions may still be dropped on an upper-only numerator.

For every fixed legal list, include a preliminary positive majorant \(H\) of its variable term, using the absolute deterministic coefficient or its nonnegative envelope. Keep the original raw and public masks; no old nonhub has yet been placed. The following elementary bounds are simultaneous on the preliminary tests:

\begin{itemize}
\tightlist
\item
  On the \textbf{regular} main steps the sum over the variable host is at most \(10N\). Indeed use the actual transition density, the corresponding normal physical and slot tags and continuation at most one. With no prescribed child or special site this is the unprescribed comparison with unit ideal mass, including the uniform marked version. One raw direct factor alone has total at most \(2N\).
\item
  In the remaining two-sided host lists of PF §3, the direct and normal factors average to their unit upper on legal fixed names, retaining the disjointness and grouped masks there. One may thus use \(100X^2 N\) for the sum: the deterministic coefficients after the stated normalization have at most two varying density factors. In particular, in an old-primary one- or two-position test these are the conditional marginal densities; in a moving predecessor test the evaluated exterior factors stay outside. For a variable guest allow \(10^3 X^3 N\): each of the at most two slot factors is normalized and their product is tested on separated names, or there is just a single address. This also follows by bounding the \(100X^5\) envelope with the two genuine slot prices left inside their centered product test, and keeping up to three other factors by their ceilings. Fixed physical tags are outside the guest test. These upper bounds include the unit restrictions and the old-law factors of at most two. A deterministic restriction not averaged here may simply be dropped on the majorant.
\end{itemize}

Condition on all preliminary randomness, \textbf{not} on successful placements. On the old nonhub draws use the following stopped estimates, including the crossing.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For a fixed variable-host list of total \(\le CN\), the \(H\)-mass of occupied nonhub labels of a given guest is at most \(100CV\). The compensator is at most \(4CB_0\) and a jump at most \(U^{1.22}\) for these lists. The same bound up to a factor two holds on the partners in paid old edges of any given host \(z\). When the earlier label is \(z\), use the conditional point bound \(4/N\) on the other label through at most \(V\) prospective incidences. On placing \(z\) later, the sum on the earlier partners is known, and the compensator is at most \((4/N)V\sum_t H(t)\). The jump is now at most \((q_0+2)U^{1.22}\) and \(V/((q_0+2)U^{1.22})>10^6v\). This is the same chord as PF §3 with a prelisted weight instead of a single color.
\item
  For a variable-guest list of total \(\le CN\) the mass lost at a given slot label on old nonhub hits is at most \(100CV\), since the compensator is bounded by \(4B_0\sum_i H(i)/N\), and the jump is at most \(U^{1.22}\). Apply separately to each tested slot.
\end{enumerate}

Here one may charge deterministic initial hub and proximity exclusions separately, at most \(10^5U^{1.22}(R_h+V_b+1)/N<U^{-4.73}\) per normalized remaining list. The occurrence bound for \textbf{hubs} in this charge is \(V_b\), not the subsequent combined occupation count. Thus \(10^6X^3 V/N<U^{-4.71}\) covers the old charges on the remaining lists; the coefficient accommodates the bounded number of tested names with the above per-name constants. For pure direct use \(100Y(R_h+V_b+1)/N+10^5V/N<U^{-5.20}\). Consequently use \(\omega_g=U^{-4.54}\) and the pure direct allowance \(U^{-5.10}\).

Keep the actual LC regular price \(200X^2<U^{.385}\) for initial sparse losses, \(U^{.564}\) for the other regular bounds and the previous exceptional ranges. In particular the regular old charge above uses \(C=10\) and costs at most \(10^5V/N\), not a supremum times \(V/N\). The prescription scales, including \(NS/10\) and the uniform \(N\) at a marked last step, are unchanged. We obtain \FitDisplay{\begin{aligned}
 K[3U^{-5.36}+100U^{.385}(K+20(R_h+V_b+1))/N
        +10^5V/N]+3U^{-3.32}&<U^{-2.43}=\Delta_0,\\
 800U^{.752}\epsilon_p+100U^{.752}W/N
        &<U^{-2.43}=\Delta_p .
\end{aligned}} Indeed \(100U^{1.94}(K+20V)/N<U^{-3.34}\) on the exceptional steps. The extra first veto still occurs only at a true pin entrance. The initial S request and auxiliary witness drifts with indicator factors remain below \(U^{-3.20}\). The all-order point and continuation estimates, and uniform backup guards, use the original order without conditioning on future survival.

For the raw tests of \hyperref[src:Weighted-chronology]{Weighted-chronology} (WC) include its (1), for each fixed prospective repair guest \(j\). In PF §3 allow \textbf{three} auxiliary physical subcolors, and up to three further raw companions including the proper fixed slot masks, on the stated reference side. All physical addresses are distinct, physical centers are not hub labels of \(j\), and the own mask row is excluded. Keep the same original or supplementary law, index omissions, paired conventions and prohibition on repeating a raw factor. In particular a crossed mask uses the actual mate address. These are still disjoint from the raw inputs of the preliminary backup slot; for a supplementary uniform use the independent upper comparison of Earlier-anchor §2. With the true scaling of the marks the range is at most \(X Y^6<U^{2.47}\) since each raw companion used has reciprocal at most \(Y\). There is only one nonraw factor. Thus the raw oscillation proof with bounded multiplicity and the one-ended and later estimates, with zero merge drift, give error at most \(1/10\) in normalized units on the unrestricted legal comparison, with exponents above \(N^{.998}/U^6\). The bounded extra fixed-index exceptions are negligible at the stated slack. This gives the \(8bN\) upper in WC. Retain all PF unary groups, preliminary restricted first-child and incoming pin lists for the fixed excluded guests, and the two-slot test (A) of Endpoint-raw-lower with its supplementary \textbf{full} guest-only threshold \(U^{-1.64}N^{-.0002}\), degree at most \(U^{1.88}N^{.0003}\). Its drift and range are unchanged. These comparisons do not pay the costs of spending or of a subsequently selected set.

\subsubsection*{4. Two separate old estimates}

Use the old exclusion count in §1. Thus the rejection probability is at most \(2U^{-2.97}\). Use the preliminary \(U^{-2.925}\) price, and \(U^{-4.30}N\) for the basic old changes in one guest, by PF §4 with the same \(\sum_{\rm branch} b(v)j_v\le 6Tq_0\le18N\), compensator \(200V\) and jump \(3T\). Keep the factor two on summing these bounds. For the \textbf{fixed-host reversal} in OP §3 item 2 charge prospective incidences by their actual deterministic basic weights, not \(3T\) on all of them. For each earlier site \(u\) place on it the sum of the \(b(v)\)'s of later old nonhubs which must check a paid edge there, and similarly for an opposite boundary check. These lists precede the draws. Per guest, edges into branch sites cost at most \(18N\) as above, the other edge incidences at most \(20N\) since there are at most two earlier neighbors, and the opposite checks at most \(10N\), since a relevant later boundary has one such segment. Use the separate lists or sum them; for a fixed earlier site the total is at most \(20N\) by the basic array bound, allowing both kinds of check. For a fixed earlier \textbf{nonhub} label the \(4/N\) point bound thus gives compensator at most \(400N\) and the chord at \(1/(20N)\) gives a simultaneous upper \(10^5 Nv\). For earlier hubs charge at most \(3T V_b\) per label by the true old incidences. Hence at any fixed probed label the sum over its played partners or ball, after the \(N^{-2}\) scaling, is bounded by \FitDisplay{[3(T/N)V_b+10^5v](V+R_h)/N<U^{-4.90}.} This uses the per-label bounds on all labels, not an estimate on a prospectively selected random ball. The exceptional basic term \(3T|F_{\rm exc}|/N<U^{-4.28}\) is separate.

For \textbf{regrouped} old changes, keep the \(10N\) structural weights, not \(3T\). In a one-old-direct comparison multiply the altered-proposal weights by the frozen shadow \(U_i(y)\) and, if present, the optional slot \(G_i(z)\) (or backup counterpart), before using the chord. These are known before the old draws; for the upper charge take the preliminary tags before further nonnegative erasures. On admissible fixed names use \(\sum_i U_i(y)G_i(z)\le3N\) or the corresponding unary upper and optional-slot tests. The hidden outside weights are deterministic per guest and sum to at most \(10N\) within that guest. Thus the compensator is at most \(60U^{-2.97}N^2\) per class, with jumps at most \(10NX^2\); use threshold \(U^{-2.935}N^2\). One can also prepay the extra ordinary slot by the \(N/m_i\) weights of PF. For the two-old-direct term keep PF's nonbranch estimate at \(U^{-5.10}\) by \(400V/N<U^{-5.28}\). The independent old smoothing at \(U^{-5.10}\) still has exponent \(>N/U^{12.56}\).

Indeed, the shadow and extra slot are outside the old direct numerator. On an unmultiplied primary edge only the transition and the one changed direct tag remain; in the signed comparison allow one more factor \(X\) for the common tested physical tag. Other ordinary slot/aggregate uses may retain the extra factor \(X\) as well. Thus \FitDisplay{10^4\{X^jY U^{-2.935}
       +X^3Y^2[4U^{-5.10}+10^6Vv/N+V/N]\}
 <
 \begin{cases} U^{-2.31}&j=1,\\ U^{-2.10}&j=2 .\end{cases}} For the link-only version use the first term of PF with \(10\eta Y U^{-2.935}\) inside its \(10^4X^3\) multiplier, giving \(U^{-2.92}\) in total. Unchanged fixed-slot erasures themselves are accounted for by the original sparse tests, not by declaring the final tags independent of the redraws.

The actual \textbf{already multiplied} fixed-ball error is \FitDisplay{400XY^2 [10^6(R_h+1)v+100(V+1)]/N<U^{-4.32}.} Keep this separate from the centered public error. Unweighted sparse counts fit \(10U^{-4}\) apart from the named charges; \(10^3 Y X^6 K/T<U^{-3.80}\). Use \(U^{-3.48}N\) on the late-secondary centered tests, since \(6.96+2(.38)+12(.188)+2.789+6/224\) and \(9.08+5/224\) are below \(.995(13)\). The (T2) cost with \(10^4(2X^3)W/N\) fits \(U^{-2.90}\).

\subsubsection*{5. Missing intensities}

For the comparison-only degree of \hyperref[src:Host-balls]{Host-balls} §4, the initially absent hub incidences use \(V_b+q_0\), not \(V\). A hub lacks at most \(q_0+|F_{\rm exc}|+1\) targets by other hub sites and the exceptional rule; at one target at most \(V_b+4|F_{\rm exc}|/\kappa\) guests are responsible. Charge actual normalized hub weights in the initial intensity, whose sum is at most one at a source and at most one in a guest. As in Height-13 §3, retain the frozen \(Z\times Z\) exception, \(|Z|\le4q_0|F_{\rm exc}|/\kappa\). On the remaining pairs this gives \(\sum_z l_{yz}\le100X(V_b+q_0)\); discard only for comparison where \(l_{yz}>a_A/2\). There is no separate discard of all cohub pairs. Initial slot erasures, physical bans, and the ordinary proximity exclusions keep their actual costs. Thus take \FitDisplay{C_*=10^3 X(V_b+q_0)/a_A+10W+100V<U^{-3.46}N} with the S convention. The restricted-law correction \(20U^2V/N+1/N<a_A/2\) fits on P.

For BO's weak comparison retain mates and use \(W'=U^{1.60}D'N^{.00030}<U^{-4.81}N\) from the full threshold \(U^{-1.30}N^{-.0002}/D'\). As in PF there is no last-step drift. Both \(N^{.998}/(U^{4.1}D)\) and \(N^{.998}/(U^{4.1}V_b)\) exceed \(N^{.08}\). The positive comparison, independent injection and transposition exponents of PF §4 still pay the same unions. The resulting one-direction price, including the comparison-only intensity loss at unit cost, satisfies \FitDisplay{\frac{10^{10}}N
   [U^2V+X(V_b+q_0)/a_A+W+XW_f+X^6W']<U^{-3.10}.} Finally \(100(V+C_*+W+|Z|+1)<U^{-3.085}N/16\). These are geometric inputs, distinct from the actual uniform signed, repair and terminal comparisons. \(\square\)
\subsection{Weighted Projection of the Raw Exposure}\label{src:Weighted-projection}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-projection.md}\par\smallskip\noindent\emph{Weighted projection of the raw exposure}\par\smallskip
This supplement reduces the common size requirement in \hyperref[src:Clipped-pilot]{Clipped-pilot} (CP), keeping its hypothesis \(h\ge100\log U\), all pressure and endpoint requirements and the separate matching and terminal obligations. The numerical conclusion addresses \textbf{only exposure and geometry}. Use \FitDisplay{U\ge10^{1100},\quad 90\le x\le155,\quad \xi=U^{-x},\qquad
                          N\ge U^{2x+180}.\quad\text{(WP)}} Use the ordinary SS parameters, except that we permit \(\omega=U^{-26}\) for any such \(x\). The earlier \(\omega=U^{-35}\) can instead be retained when \(x\ge101\).

This change of tolerance is internal to bulk averaging, not a change of the prescribed terminal errors. In \hyperref[src:Separate-shadow]{Separate-shadow} (SS) and \hyperref[src:Mutable-Q]{Mutable-Q} all the old \(\omega\) errors after propagation are covered by \(10^6U^{19}\omega\), including the \(10^5U^{12}\omega\) grouped error. At the larger value this is \(10^6 U^{-7}<\eta/1000\) and is absorbed in exactly the same \(\zeta=10^4U^{-5}\) estimates, including \hyperref[src:Separate-charges]{Separate-charges}. Also \(2\eta+\omega<a_A\) is retained in the indicated stocks. All other input conditions involving \(\omega\) (e.g.~tilt slack) there hold with the same spare budgets. The multiplicity parameter \(M\) can be kept at its earlier larger value because we use a stronger actual cap below. We have \FitDisplay{\xi\le \omega^2/(200KU^{20}),\quad
 \omega^2N/(10^5 U^{16}KT)>U^4\log N,\quad
 U^{x+30}\le D\le U^{x+31}N^{.0001},} using \(K\le U^{10.01}\). The paired-exit conditions and the other \(\xi\) comparisons of CP follow directly. The arithmetic below uses \FitDisplay{W=U^{56}D N^{.0001},\qquad
 U^{112}D^2N^{.0001}/N<N^{-.01},\qquad
 U^{230}D/N<N^{-.02}.\quad\text{(WP1)}} Indeed the first numerator exponent in \(U\) is at most \(2x+174\) and the extra \(N\) power .0003; the second uses \(x+261\) and .0001. Here \(D\) is the bulk incidence cap, not the path order.

\subsubsection*{1. An additional old-edge cap}

During decreasing-size hub insertion track at each host the cumulative \textbf{skeleton degree} of hubs placed there, not just pairs already used. Forbid a further insertion there once this degree reaches \(U^{39}D\). The total such degree is at most \(4DN\), so this excludes at most \(4U^{-39}N\) hosts. The other exclusions use at most \(D\) labels of this guest and \(D(U^{39}D+D)\) neighbors of earlier adjacent hubs, since a skeleton degree increment is at most \(D\). Together the exclusions are below \(\omega N\) by (WP1). A fresh host is still eligible. The usual minimum-load argument gives the same \(\tau+2\omega\) bound and original hub incidence cap.

In \hyperref[src:Tight-geometry]{Tight-geometry} (TG) §2's maximizing prefix in the overloaded case, each host has at most \(4/\kappa\) occurrences. Thus this additional exclusion never operates in the prefix, since \(200/\kappa\le U^{.1}\). The CP proof that the union \(Z\) of hub images of exceptional guests has size at most \(D^2\) is unchanged. The exceptional host and guest sets have sizes at most \(U\) and \(UD\).

\subsubsection*{2. Deterministic near pairs}

On the original name graph write \(P_{ix}=P_{xi}=w_h/N\) for a guest \(i\) with hub \(h\) assigned to \(x\), zero away from such incidences. Here \(w_h\) is its free-pin count, not a conditional entry intensity. There is at most one such hub for a given \(i,x\). Row sums are at most one by the guest sizes and normalized load cap 2 at each host. In place of the radius-two condition of CP declare \textbf{distinct} names \(a,b\) close initially if adjacent or \FitDisplay{(P^2)_{ab}\ge U^{-120}.} This graph has maximum degree \(D+U^{120}\) or less. Include equality in forbidden neighborhoods. Use it for the public eligibility restrictions, and enlarge it later by realized overlap as in RL. We justify the new product rule; no metric triangle inequality for this new relation is needed.

In a centered product the nonraw addresses are \(\{a,y\}\) for distinct fixed names \(a\) and common variable \(y\). At the pilot comparison of CP §1 the one-end predictors read only incident trials. For two distinct addresses sharing a trial their two other names are adjacent, which is already excluded. Therefore CP's proof, including the error comparison at one normalized pin, needs no change. Keep the extra raw multiplier disjointness in \hyperref[src:Public-tests]{Public-tests} (PT). In particular a physical raw factor at \(v,y\) is disjoint from the slot intensity at \(i,y\) if \(i,v\) are not adjacent, and a second slot bit never occurs in that intensity.

At the raw stage work with the products of the \textbf{true} pilot means. Given all raw bits these are the prescribed normalized intensities. Apart from its own raw bits, an ordinary color mean at a resource depends only on raw bits at opposite resources joined to it by prospective entries. A change of a neighboring raw variable for a pin entry of hub \(h\) changes this mean by at most \(5U w_h/N\): the normalized affine color slope is at most \(U\), and the protected intensity of the entry is at most \(5w_h/N\) by the pin marginal bound 2 and the two protection denominators. Any subcolors are part of the same independent variable at that resource. The resource's own raw variable cannot occur in a different nonraw mean in the product, by nonadjacency.

For two slot addresses with variable host \(y\), common raw partners correspond to a shared hub image; for two physical addresses with variable host \(y\), they correspond to a shared guest at the other fixed host names. Indeed a shared slot partner of \(\{x,y\},\{z,y\}\) must have host \(y\). For two slots with \textbf{variable guest} \(i\) and distinct fixed hosts \(y,z\), a common physical partner must be \(\{y,z\}\), requiring that both hosts are images of hubs of \(i\). But both slots are then excluded beforehand. Such terms have no nonconstant slot tag and can be omitted. Opposite types have no shared neighboring resource, by bipartiteness. Consequently for each pair of ordinary means with fixed names \(a,b\) the sum over shared raw variables of the products of the two oscillation bounds is at most \(25U^2(P^2)_{ab}\).

For independent variables the covariance of bounded functions is at most the sum of these products of coordinate oscillations in absolute value: use the two Doob martingales in the same order and multiply matching increments. Apply this to one factor and the product of the preceding factors; for \(j\) preceding factors bound the product oscillation by \(U^{j-1}\) times the sum of their oscillations. Telescoping yields absolute discrepancy below \(10^4 U^{20-120}\) per product of up to 20 ordinary means. This uses only the nonclose fixed names, and also covers the ordinary factors after pulling out independent raw multipliers.

For a normalized pin the actual PT inventory gives exact raw factorization instead: besides its one slot it has at most one other nonraw address, either a physical tag at the common variable host (opposite types above) or a slot of the same variable guest at a different fixed host (the already excluded case above). No inverse pin probability enters the covariance bound. These statements include injection majorants; raw counts alone keep their original tests. Summed against the usual \(U^{20}/N\) per-group coefficient bound, the new bias is below \(U^{-75}\).

\subsubsection*{3. Different tolerances for the two lists}

Use \hyperref[src:Realized-layers]{Realized-layers} (RL) and \hyperref[src:Bounded-reads]{Bounded-reads} (BR) with \(\varepsilon_*=U^{-53}/D\). The total realized degree is at most \(3U/\varepsilon_*+D+U^{120}<W/10\) including the initial relation. The public estimates apply to every fixed list with initially separated names; as before we conclude only for those with final separation and pay subsequent omissions.

\begin{itemize}
\tightlist
\item
  \textbf{Without pins} keep the range bound \(2U^{40}/N\) per group in every exposure. Apply BR's conditional read bound \(k=U^2D\) with Hoeffding at tolerance \(U^{-70}\). The exponent exceeds \(N^{.02}\) by (WP1). The grouped overlap drift \(800(L+1)U^{40}\varepsilon_*<U^{-80}\). With the preceding raw and pilot comparisons the normalized error is below \(U^{-65}\). In particular the one-step label test (8) of \hyperref[src:Tree-messages]{Tree-messages} (TM) uses this family, not normalized pins: any pin serving as an already assigned anchor is a fixed label there.
\item
  \textbf{With a pin} use the more precise grouped coefficient sum \(U^7/N\): as in TG §1 the structural masses at one guest sum to at most \(10N\) before \(1/N^2\), the pivot density is at most 2 and the remaining bounded modifiers at most \(U^6\). A single-hub term has the latter bound and density divided by \(N\). By PT §2 and TM §1 there is at most one further nonraw factor. Group absolute values are thus bounded by \(U^9D/N\), and at the preliminary trial and raw steps their mean absolute values by \(3U^9/N\) by the argument of CP §2. Use CP's Bernstein bound with \(U^{18}\) in place of \(U^{80}\), \(k=U^2D\) at those steps; at later steps use \(k=U^2\) and squared ranges as there. At \(s=U^{-41}\) the exponents exceed \(N^{.01}\) by (WP1). The grouped drift is at most \(800(L+1)U^9 D\varepsilon_*<U^{-42}\). This yields total error below \(U^{-39}\), before subsequent sparse losses.
\end{itemize}

The same polynomial unions and \(L+3\) exposures are covered since \(L\le U^{.1}\). We only need \(\omega\), not \(U^{-60}\), on the second family: all uses in (B), the one-hub averages and the mask tests are precisely the bounded-length sums of \hyperref[src:Atom-random-cutoff]{Atom-random-cutoff}'s averaging step, not the atom continuation products. The absolute-majorant normalization \(4U^6\omega\) is kept.

\subsubsection*{4. Physical and slot exclusions}

Use CP's old multiplicity cap \(100D\), opposite-boundary placement and actual old-neighbor rule. Stop also when the sum of skeleton degrees of the assigned \textbf{nonhub} marks at one host reaches \(U^{40}D\log N\). Before stopping, the count of played pairs at that host is bounded by this plus \(U^{39}D+2D\) by §1, hence below \(W/10\). Thus with \(j\) earlier assigned neighbors the step excludes at most \(3W+jW\) labels, by (WP1) negligible against \(N\), giving conditional point probability at most \(4/N\). For one fixed host the compensator for the nonhub degree sum divided by \(D\) is at most 16, by total degree \(\le4DN\); jumps are in \([0,1]\). The exponential moment at one bounds the new stop probability by \(N\exp(16(\mathrm e-1)-U^{40}\log N)\). As \(\sum j\le2DN\), the changed independent proposals have compensator at most \(16DW\); take \(H=100DW\), except with probability at most \(\exp(-H/2)\).

Keep the distinction between the following counts:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Per name there are at most \(4W\) distance exceptions, skeleton slots or played pairs and forbidden slots of exceptional guests combined. These are the exclusions for pin candidates and the post-exposure changes. For each individual hub there are at most \(8W\) candidate losses; incoming at a fixed host use \(16DW\) ideal terms or \(8W\) \textbf{winners}, as in BR §3.
\item
  The physical restriction on \(Z\times Z\) of Atom-bulk §3 is \textbf{public}, not an extra distance prohibition. It is imposed on the colors, not on the act of placing a pin; it does not change any later tag. Use zero tags on such pairs from the start. Its only extra charge in a centered comparison is omission from the ideal average of at most \(D^2\) variable labels per physical spoke. In particular a pin with an extra physical tag is compared on the allowed labels and the removed \textbf{ideal} coefficients are bounded without \(1/A_e\). In a comparison at fixed actual labels use the actual zero factor. In the last old-label averaging of DS §4 the single direct-tag mean is taken over the independent proposal, so this public omission costs only \(2D^2/N\) in the corresponding ideal normalized count. The conditional eligibility at (A) already contains the direct tag; no condition of distance from every host in \(Z\) is imposed on new anchors. The formal exceptional-law corrections of CP §4 are at most \(100U^4D^2/N\), not their weaker \(D^3\) bound.
\end{enumerate}

Indeed by (WP1) the nonpin sparse cost, allowing \(K+20\) tested or omitted names as in TM, is at most \FitDisplay{100(K+20)(D^2+4W)U^{40}/N<U^{-60}.} This leaves room for the \(U^{-65}\) averaging error. In the pin lists there are at most 20 names and no \(K\)-label continuation. Using the sharper group bound of §3, their cost is at most \FitDisplay{10^4 U^9(D^2+DW)/N<U^{-40}.} For the unweighted one-hub normalizer the relative deterministic change is at most \(4DW/N\); use the original full intensity majorants in the injection tests. For DS §4 the changes of actual labels or tags cost at most \(U^{10}(8W+8(102D)W+H)/N<U^{-42}\). The SS small-neighborhood and late-predecessor bounds use \textbf{distance} exceptions only, plus occupancy, played and saturated partners as in SS: the weighted skeleton error uses \(102D\) occurrences per host times \(4W\), not \(102D\) times \(|Z|\). The physical suppression on \(Z^2\) has already been taken in the full direct averages. In particular \(100(102D+1)(W+1)/N\) and \([100(D+1)(W+1)+8N/T]/N\) are below \(U^{-50}\). All remaining comparison costs thus fit \(\omega\); no adaptive-set estimate is changed.

In S use \((4W+D^2)/N<\epsilon/100\) also for deterministic physical omissions. In P the immutable graph loses only skeleton edges; by (WP1) its parity loss satisfies \(2H+4(100D)W<\delta_-p_- N/1000\). Also \(p_-\delta_-N/(10^5D)>N^{.5}\), \(4W+8W/\delta_-<N^{.7}\), \(4W<a_A N/100\), and the other parent-cap and Hall checks of BR hold by its \(U^{-20}\) floors. This concludes the exposure comparison. \(\square\)
\subsection{Reach by the excluded weight over the whole witness set}\label{src:Weighted-reach}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-reach.md}\par\smallskip
This is a stronger \textbf{regular-block input}, not a change to the later donor or path constructions. Apply \hyperref[src:Wide-blocks]{Wide-blocks} and its dependencies with \FitDisplay{\beta=10^{-33},\quad\gamma=10^{-76},\quad
 \rho=10^{-21},\quad\theta_h=10^{-22},\quad\lambda=5\cdot10^{-26}.} Keep \(\eta=10^{-8},\ \delta=10^{-12},\ e=10^{-20},\ C_g=10^{22},\ K=3.2\cdot10^7,\ z_m=\rho^8\) and \(n\ge10^{1800}\). We obtain exactly the same conclusions at these parameters including size width \(10^{-15}n\), with the new exception bound \(f<2\cdot10^{-16}n\).

The point is that an earlier insertion missing \textbf{all} low-load witnesses carries its mass against many host budgets at once. There is no requirement that the set of witness labels be larger than the entire forbidden set for one insertion.

\subsubsection*{1. Charges and masks}

There are still at most \(1.4\cdot10^{17}\) classes. This time their short groups cost \(1.4\cdot10^{-16}n\); pruning still costs less than \(10^{388}\). The permutation union retains its bound, since \(r=4/\theta_h\) gives \(L=100r^3>10^{69}\), with the previous bucket upper bound intact. We still have \(4\theta_h n+b<\rho n/2\), \(4\theta_h n+T+4t/C_g<.01 A_0\). The \(10^6\rho t\) diffuse mean estimate holds as \(4/C_g=.4\rho\). In the mask and sample estimates \(z_m^2 b\ge10^{-336}n^{.9}\), \(\sigma e/2>z_m\), \(.08\alpha/(2\rho)>10\), and \((\alpha+2\rho)/21+2\rho<1.0001\alpha/21\). The bound \(k\tau<.05\) still follows from \(\tau\le2\rho\) and \(k=\lceil\log(1/\tau)\rceil\). The \(10^7\) sample caps, prefix proof, and \(1020\cdot180+2(2^{75}-1)(5e+2\rho)<10^6\) are unchanged. In the base exclusions \(T/b\le4.01\cdot10^{-43}\), so both are below \(10^{-26}\) and \(11KT<10^{-10}b\). Thus each fixed host has total excluded weight at most \(\lambda qt\) from the nonmask base exclusions of \hyperref[src:Dyadic-C]{Dyadic-C} §3, on every prefix and in particular for its earlier deterministic subtype insertions. There are no additional sample-only or bad-only tests on those insertions.

\subsubsection*{2. Missing the witnesses}

Use the deterministic subtype notation of Dyadic-C §4. Put \(r_0=5\cdot10^{-25}\). The terminal argument for a supposed low final adjusted load \(L_x<\mu_j-5et\) gives weight at least \(\sigma eqt/3\) of terminal insertions which could have used \(x\), since \(\lambda<\sigma e/6\). Their chosen labels form a set \(Y\) of size at least \(\sigma eq/15>r_0 q\): as there, each such label has actual subtype load at most \(L_x-c_{vj}+2\rho t\le5t\) through its last witness choice. Each member of \(Y\) has adjusted load at most \(L_x\) at the \textbf{start} of the terminal segment. Earlier adjusted loads can only be smaller.

By the simultaneous all-cuts mask bound, all but at most \(eq\) guests have at least \(\sigma|Y|/2\) mask positions in \(Y\), because \(2z_m/(\sigma r_0)<e\). The exceptional guests contribute at most \(1.01eqt\) earlier weight. Among the others, let \(B\) be the total weight of earlier insertions of this subtype with no eligible host in \(Y\). Sum, over \(y\in Y\), the weight of earlier insertions unavailable there by the nonmask exclusions. We obtain \FitDisplay{(\sigma |Y|/2)B\le |Y|\lambda qt ,
        \qquad B\le2\lambda qt/\sigma\le .01eqt.} The set \(Y\) may depend on the execution: both the mask estimate and all fixed-host bounds are simultaneous. Every other earlier insertion chose an adjusted pre-load at most \(L_x\). The monotonicity calculation of Dyadic-C now gives \FitDisplay{\mu_j\le\max(L_x,\max_v c_{vj})+2\rho t
               +(1.01+.01+1)et+2\rho t/q .} Since \(2\rho=.2e\), the error is below \(2.5et\). As in Dyadic-C either the adjustment is zero or \(\max_v c_{vj}\le\mu_j-8et\); this contradicts the alleged violation. The last-insertion upper bound still follows: if a host is above the mean, at least \(\sigma q/2\) labels finish no lower than that load minus \(2\rho t\), giving an excess at most \((10e/\sigma+2\rho)t<12000et\).

\subsubsection*{3. Remaining tests}

For random subtypes the denominator error is at most \(10^5\lambda t=.5et\); hence the same \(et\) chord deviation still fits the \(2et\) tolerance and prevents a stop. The host-error bound of Wide-blocks is below \(3\cdot10^{-14}t<\delta t/10\) with the new \(\rho\). The guest and payment costs still fit, since \(2T+2b<10^{-31}t\). Keep \(z=12\delta\) in its sampled reserve estimate. Thus the exact payment and individual degree and factor conclusions hold as asserted. \(\square\)
\subsection{Preserve the Common Mass in Spoke Comparisons}\label{src:Weighted-spokes}
\noindent\emph{Archival source: }\nolinkurl{proof/Weighted-spokes.md}\par\smallskip\noindent\emph{Preserve the common mass in spoke comparisons}\par\smallskip
This strengthens \hyperref[src:Further-spokes]{Further-spokes} (FS) at the \textbf{same} \(t=55\), \(X=10^{60}\), \(Y=100/p_-<10^{244}\), \(a=10^{-1169}\), \(b_0=10^{-1049}\), using instead \FitDisplay{u=310,\quad U=10^u,\quad N\ge U^{85},\quad
 \eta=U^{-5},\quad e=\eta/1000,\quad\zeta=10^4\eta=10^{-1546}.} Only the inequalities in this comparison use that order; it does \textbf{not} supply an exposure, matching or terminal size result. Retain the same output hypotheses as FS except for the separate S/P changes below. In particular \(\omega\le U^{-16}\), total restored scalar error \(\le U^{-5.9}\), the stated sparse budgets and any integrated loss (R) are independent hypotheses. Use \hyperref[src:Matched-spokes]{Matched-spokes} (MS), \hyperref[src:Separate-shadow]{Separate-shadow} (SS), \hyperref[src:Relative-neighborhoods]{Relative-neighborhoods} (RN) and \hyperref[src:Exposure-and-errors]{Exposure-and-errors} (EE). All grouped estimates use the same uncut-hull majorants, test order and stopping convention; one may add the bounded slot averages and one-site chord tests specified below. No activation, match or backup claim uses conditioning on a later success.

\subsubsection*{1. Marks and repair}

In P make the backup slot probability \(\kappa_P/100\) rather than \(2/U\). The extra \(\kappa_P/100\) fits the same \(\kappa_P/3\) slot margin with normal slack \(\kappa_P/20\), shadow \(\kappa_P/100\), protection \(\le\kappa_P/50\), and negligible inflation and sparse errors. Use the same disjoint colors and conditional sampling. No other probability is changed. The backup slot tag costs at most \(100/\kappa_P\le X\), a \textbf{smaller} maximum than before. For the sequential backup of \hyperref[src:Marked-pairs]{Marked-pairs} at \(\nu\le U^{-8.65}\), use saturation threshold \(U^{-6.25}N\). Its one-position unnormalized point cost is at most \(X^2Y^2/N<U^2/N\) from the transition, slot and at most two physical tags. Thus the additional collision and cap costs are at most \FitDisplay{U^2[8\nu U^{6.25}+\nu+2(\nu+2U^{-6.25})]<1/4.} Indeed every missed position contributes at most four to total new-position charge on average, and one insertion costs at most \(K+2\ll U^{-6.25}N\). So the actual new-position charge is at most \(2U^{-6.25}N\) and the actual incidence bound is \((\nu+2U^{-6.25})N\). The proposal bound is unaffected.

For (P2)--(P3), do not round the error up to the coarse \(10b\). The endpoint has a uniform last transition; its only restored tag is its normal slot, and the marked coefficients have modulus at most one. Thus MS §4 gives only the scalar and sparse errors in the fractional row and column, then a \(\nu N\) token error and at most \(\nu N\) new placements in a row or \(2U^{-6.25}N\) in a column. In particular the total, in units of \(N\), is at most \FitDisplay{100(U^{-5.9}+X U^{-15}+2\nu+2U^{-6.25})
 < \Gamma \sigma_{1,-}^2\delta_-^2/100.} Here the prespecified-ball totals and the entire marked-list tag averages are included in the scalar comparison exactly as in MS. The raw products in (P3) still use the \textbf{original} raw bits.

Use FS §2 unchanged, with \(2U^{-6.25}\) for the backup cap. Its last lower tests are \FitDisplay{10^5 X^3\zeta=10^{-1361}
 <\Gamma\min\{p_-\delta_-^3,p_-\delta_-^2,p_-^2\delta_-,p_-^2\}/10^8,
 \qquad 10U^{-15}+2\nu+2U^{-6.25}<\Gamma p_-^4/10^8 .} Its upper estimates still hold. The finite tests for the mask and adaptive chord arguments of MS §§1--2 and FS hold directly: for example \(12B_0XY^2\ll X\zeta p^2N,\ \lceil Y/\zeta\rceil\omega<\zeta\) and \(20XY^2\zeta<.001\).

\subsubsection*{2. A weighted adaptive test and special charges}

Write \(U_i(y)\) for the shadow slot tag, \(G_i(y)\) for the normal tag. Include the tests \FitDisplay{\sum_i U_i(y)\le 3N,\qquad
 \sum_i U_i(y)G_i(z)\le 3N} on the same permitted indices, for permitted physical pairs in the second test. As for FS, these use the usual public single- and two-slot averages, with the tests performed before any nonnegative deletion. For each adaptive-set comparison on a direct predecessor in MS (4) we may insert \textbf{one} factor \(U_i(y)\) in guest \(i\) and keep the bound \(10^7 X\zeta N^2\). This includes the small-set version of (4). Here is the proof.

\begin{itemize}
\tightlist
\item
  For old skeleton and free-pin terms use the original \textbf{unweighted} all-set chord estimate, at threshold \(10^6\zeta N^2\), then bound \(U_i(y)\le X\). The compensator is at most \(10^3\zeta N^2\) by \(4/N\) or the \(100N\) point mean of (B), for each basic class. Jumps cost at most \(10N\) per anchor or independent hub. No new slot tag is presumed independent of a prior placement.
\item
  For new predecessors the tags are already exposed. At a good trial the probability of the specified set is at most \(300 X\zeta\) by MS (1),(4). The weighted compensator is at most \(10N\cdot3N\cdot300X\zeta\); jumps cost at most \(10XN\). The exceptional centers in MS (1) have omitted weight at most \(X\lceil Y/\zeta\rceil\omega N^2<X\zeta N^2\) using the old prespecified singleton estimate \textbf{before} weighting. For the saturated partners of size \(\le4N/T\le10\zeta N/Y^2\) use the small-set calculation with no exceptional centers, including up to two prior direct factors.
\end{itemize}

In both cases the chord bound at parameter one in jump units, with the latter threshold \(10^6X\zeta N^2\), beats \(\exp(-90000\zeta N)\) per fixed set. The log number of sets is at most \(10\zeta N\log(\mathrm e/(10\zeta))<36000\zeta N\). This leaves the stated combined allowance, with all the original polynomial replications. If the majorant on a chosen guest was not fixed before the old skeleton, use the original uncut-hull structural majorant of MS there, not a modification chosen after the trials.

In a bridge the secondary is a \textbf{later new} anchor. At its placement it has at most one earlier direct neighbor because one earlier link is already the bridge. Its conditional probability to land in \(C_z\), the raw secondary neighbors of a fixed \(z\), is at most \(6X/Y\): use the two-mask intersection for distinct centers; if the direct center equals \(z\), the two subcolors are disjoint. Consequently: 1. For every guest and \(z\), at most \(100X\zeta N/Y\) special positions have secondary image in \(C_z\). 2. For each physical \(y,z\), at most \(100X\zeta N/Y\) bridges whose primary image is \(y\) have secondary image in \(C_z\).

Both tests use unit charges, counting up to two bridges per later trial. The primary is already known. There are at most \(4\eta N\) such incidences in a guest or \(2\zeta N\) at the primary host, using the original charge stop and its crossing convention. One may stop these tests also at their indicated total basic counts, by accepting only the first such incidences. At jump scale two the same chord tail is exponentially small in \(X\zeta N/Y\), enough for all tests; on the simultaneous success event every incidence is counted. Neither test concerns the \emph{sampled} tip of a bridge. Only a secondary image in \(C_z\) can give nonzero actual weight to a special position at \(z\).

\subsubsection*{3. Signed lower comparison}

\textbf{Primary.} In the SS (2a) loss term use §2's weighted capture of the earlier direct neighbor at the adaptive used-edge and saturated sets. Restoring \(2Y\), and in RN the extra slot, first-child weight and ordinary edge of combined cost \(X^3\), costs at most \(10^9 X^4Y\zeta\) for both orders. For the degree test without the latter three factors this is at most \(10^9XY\zeta\). There is at most one earlier link at a nonexceptional primary. For the bridge-predecessor version the saturated set is small, there is no direct factor and the same bound holds. Previous occupancy at \(y\) by a new name costs at most \(2\zeta N\) guests. In this last case charge the full slot maxima, giving at most \(4X^4Y\zeta\) per direction, or \(4XY\zeta\) in the degree test. Keep the distance exclusions and their predictable tests separately as in MS.

For the predecessor replacement in MS §3 use its numerator loss \(5000X^2 Y\zeta\) exactly as written. Instead of paying the outer shadow tag and the extra normal slot by maxima, sum their product with \(m_a\) grouped at guest \(i\): the sum of \(m_a\) is at most \(n\) there and §2 bounds the slot product summed over all guests by \(3N\). With \(O_0(y)\le2\) and the remaining first-child and physical factors \(\le X^2\), the loss is at most \(3\cdot10^4 X^4Y\zeta\) per order. With no exterior first-child, physical or extra slot it is at most \(3\cdot10^4X^2Y\zeta\). This estimate is on the predictable upper bound for the omitted nonnegative terms, not an independence assertion after placement. The ideal omissions of bridge roles and meeting children are as in MS.

\textbf{Internal and degree.} Use \(S\) for the nonpin fraction. By the path stock \(S\ge\theta=10^{-55}\); normal physical reciprocals are at most \(3/S\), and ordinary transition densities at most \(10/S\). The number \(l_i\) of internal ordinary edges in a guest is fixed before the tag test and \(\sum_i l_i\le S nN\): every one of these edges is outside the pin edges. Likewise for the total ordinary incidence \(d_i\) away from the primary anchors, \(\sum_i d_i\le2S nN\). The weighted public averages as in FS §1 give \FitDisplay{\sum_i l_iG_i(y)G_i(z)\le2S N^2,\qquad
  \sum_i d_iG_i(y)\le4S N^2.} These are the original bounded guest weights \(l_i/N,d_i/N\) (or their halves), with normalized additive error at most the scalar allowance, much smaller than \(S\). In the FS internal omission cost replace \(X^4\) by \((10/S)^4\) and use the first weighted sum. The resulting cost in an order is at most \(200 X Y\zeta\,10^4/S^3\). For the column lower estimate of (C) with incidence weights use the second sum: the fixed factors besides the slot are only a transition and a possible primary edge, so the cost is at most \(400 X Y\zeta\,10^2/S\). As usual discarded exceptional-primary, special, and meeting-child roles on the lower side cost their \textbf{ideal} mass, and proximity losses use their separate scalar or integrated budgets.

\subsubsection*{4. Upper and joined comparisons}

For primary terms outside the exceptional classes, use the \textbf{multiplicative} part of SS (2) at \(b_a/X\) and restore \(X\) and the common edge before estimating the \emph{excess}. Both denominators now cost \(e_1=20XY\zeta\) by omitting the children of meetings as in MS. The excess is at most ten times \(e_1\) times the ideal contribution plus the separate scalar errors. Similarly the normal internal upper estimate of MS and the slot upper comparison (C) may drop all nonnegative exclusions and pay the same uniform factor against the ideal sum. The latter ideal sum at an allowed slot is bounded by its physical slot capacity; the ordinary edge sums in both orientations are bounded by two after restoring the normal physical reciprocal by (P1). This last use is on allowed positive terms with the exceptional-source restrictions and sparse ideal errors of MS, not a bound on an arbitrary signed formal subset. In (C), the slot tag itself is already part of the restored ideal slot load at a normal slot.

On a special role in a single-guest slot upper test, or in an actual primary-edge test for a special first child, §2 gives cost at most \(200X^4\zeta\) using \(2YX^3/N\) per position. On all nonspecial exceptional roles there is no secondary factor and the same one-position bound is \(2X^3/N\); use the original exceptional charges. For internal edges touching a special position use the MS \(400X^6\zeta\) contribution: its proof uses only the two orientation counts, secondary \textbf{anchor} charge at each host, and the \(2N/Y\) size of each raw secondary neighborhood. As in MS, actual secondary edges have their own color; their separate load bound \(4\zeta Y X^3\) is much smaller than one, not a normal-edge pressure error.

Together, the lower ordinary-edge structural error is at most \FitDisplay{10^{10}X^4Y\zeta < 10^{-1052},} and the upper, slot and aggregate degree structural errors are at most \FitDisplay{10^8 X^2Y\zeta < 10^{-1174}.} For the latter use \(Y\ge X^4\) and \(1/S\le X/10^5\); even \(10^9XY\zeta\) fits. Scalar, matching and repair costs are separate and still give upper and degree errors below \(a/1000\). Adding \(X(a+2/N)\) and scalar errors on the lower side still fits \(b_0\), with integrated suppression separate. The unchanged entry and rounding comparisons of FS apply.

\subsubsection*{5. S}

In \hyperref[src:Mutable-S]{Mutable-S} offer each auxiliary physical subcolor at \(200/U\) instead of \(2/U\). They still fit jointly, since \(600/U<\chi\), and their tags now cost at most \(U/100\). The unsplit protection and normal laws are unchanged. This substitution changes the \textbf{physical direct and secondary structural} costs of SS to at most \(10^{14}X^2(U/100)^3\zeta=10^{-488}\). Indeed SS (3a) uses at most three such factors, all other uniform terms are dominated since \(X^5\le (U/100)^2\); no backup-slot factor enters the pre-matching structural calculation. Retain the former backup slot and the \(2U^{-5.3}\) new-position cap in S, so the actual consumption is at most \(2\zeta+8UX^3\eta+2\nu+2U^{-5.3}\) as before. Together with scalar and sparse errors this gives the FS leaf comparison within \(\epsilon_S/1000\). The independent S order requirement is unchanged. \(\square\)
\subsection{Whole-run Active Credit for the Ordinary Atom Matching}\label{src:Whole-credit}
\noindent\emph{Archival source: }\nolinkurl{proof/Whole-credit.md}\par\smallskip\noindent\emph{Whole-run active credit for the ordinary atom matching}\par\smallskip
This is a replacement for the matching estimates in \hyperref[src:Compact-layers]{Compact-layers} §2 and \hyperref[src:Codegree-hierarchy]{Codegree-hierarchy} (CH). Use their actual atom hypergraph, (TM) of \hyperref[src:Tree-messages]{Tree-messages}, the prescribed endpoint collars and the same original pressure and pair inputs. No path or terminal matching is changed. This supplies only the \textbf{matching} and the conditional endpoint-spread bound; the exposure and geometric checks at the stated scales must be given separately.

\subsubsection*{1. Parameters}

Use \(U\ge10^{5500},\ \eta=b=U^{-5},\ K=\lceil100U^{10}\rceil,\ \omega=U^{-35},\
 \nu=(b/(K^2 U^{12}))^2\). It suffices here to use \FitDisplay{\xi=U^{-485},\qquad T=\xi N/\log N,\qquad N\ge U^{3000}.\quad\text{(WC)}} The other transfer conditions \(\xi\le\min(\omega^2/(200KU^{20}),1/[200(K+1)^4U^{12}])\) hold.

Use \hyperref[src:Single-observable]{Single-observable} §1 with the parameters of \hyperref[src:Quantitative-potential-nibble]{Quantitative-potential-nibble} (PN) as in CH §1, in particular \textbf{no padding} and the active weights \(w_e(j)=w_e(0)s^{-(k_e-1)j}\). For clarity in this note \(\lambda,J,s=\!1-\lambda(1+\lambda)\) are the matching proposal rate, round count and survival probability. Even at this lower \(U\), \FitDisplay{B,C\le U^{10.01},\quad U^{-74.01}\le\nu\le U^{-74},\quad
 L_0\le U^{20.1},\quad L\le U^{41},\quad M\le U^{51},\quad
 A\le116\log U,\quad U^{-127}\le\lambda\le U^{-124}.} Here \(M=100B^3(3C+3)^2\) is the PN drift constant. For example \(K\le101U^{10}\) and \(B=2K+2,\ C=\max(K+5,150)\). Thus \(J\le U^{128},\ J\lambda\le A+1,\ a_\star\le U^{11},\ 1/\nu_{\rm PN}\le U^{225},\ V_1\le U^{116},\ H_0\le U^{568},\ N_{\rm PN}\le U^{1160}\) as before. Now \FitDisplay{s^{-J}\le\exp(1.001(A+1))\le U^{117}} because \(-\log s\le\lambda(1+\lambda)/s\) and \(\lambda\le U^{-124}\).

\subsubsection*{2. Codegree hierarchy}

Keep the two CH families, replacing the right sides of (H2) by \FitDisplay{b_l=
 \begin{cases}
 U^{-428}(\log N)^{-1} N^{-(l-2)/5} &\text{ordinary},\\
 U^5 N^{-1}N^{-(l-2)/5} &\text{restricted}.
 \end{cases}
 \qquad \bar b=U^{-310}/\log N .\quad\text{(W2)}} Then \(s^{-J}b_2\le\bar b\) for the ordinary family. Initial pair weights in CH are at most \(U^{53}\xi/\log N\) and \(U^4/N\), respectively, sufficient for \(b_2/4\).

For ordinary \(l\ge3\), strengthen the initial bound to \FitDisplay{U^{30l}N^{-\max(1,(l-2)/2)}.\quad\text{(W3)}} As in CH §2 classify the labels by the \(t\) new ones. Every physical token with one new label is then an attachment. There are at most \(t\) slots, \(t-1\) internal edges and two attachments. * With a specified atom, \(l\le2t+2\) and the cost in powers of \(N\) is \(N^{-t}\). * With a slot but no specified atom the guest is specified. Two attachments determine at most one atom, since both fixed anchor labels in this guest are known and a second such link would give a cycle. With at most one attachment \(l\le2t\); there are at most \(N\) atoms, leaving \(N^{-(t-1)}\). * With only physical tokens and at least one attachment, \(l\le t+1\). One fixed anchor host gives at most \(N\) attached atoms by the previously checked capacities, leaving \(N^{-(t-1)}\). With only internal edges, \(l\le t-1\), and the \(N^2\) possibilities leave \(N^{-(t-2)}\).

These exponents prove (W3), using the same assignment and subset factors \(2^{2l}K^tU^{4t}\le U^{30l}\) as in CH (\(t\le2l\)). The initial value is below \(b_l/4\): at \(l=3\) the net power of \(N\) is .8, and at \(l\ge4\) it is \(.3(l-2)\). Use \(N\ge U^{3000}\) and \(\log N\le N^{.001}\). For restricted tests retain CH's original \(U^{30l}N^{-1-(l-2)/4}\). Here the spare factor \(N^{(l-2)/20}\ge U^{150(l-2)}\) suffices since \(l\le3(l-2)\).

Run the same first-failure calculation as CH §3. The divided jump and variance proxy are at most \(N^{-.15}\), using \(2BU^{117}N^{-1/5}\le N^{-.15}\) and \(8\lambda B\le1\). The drift is less than \(U^{-140}b_l\) per step. At tolerance \(U^{-140} b_l\), the Bernstein exponent is at least \(U^{-280}N^{.15}/4\ge N^{.05}\), which covers \(N^{10BC+20}\) tests and rounds with failure below \(N^{-10}\). The total error \(2J U^{-140}b_l\) still fits.

\subsubsection*{3. Accumulate active credit before charging fluctuations}

Use the same pre-round stopping rule on degree, credit and both codegree families. For each PN observable on incident edges at a token \(v\), including the constant 1, follow its active sum until the first stop or loss of \(v\). In a live round use the usual random next sum \textbf{ignoring removal of \(v\)} but not of any other token. It equals the actual next sum whenever \(v\) survives. Take its centered fluctuation by the Doob martingale exposing that round's independent bits, then concatenate these differences across rounds. Enter the round only when live at its start; retain the differences in the whole entered round, and use zero in subsequent rounds if the process stopped or \(v\) was lost. Thus the concatenation is predictable at round entry, and no survival event is conditioned upon.

Until then the absolute drift against the active sum in that round is at most \(4CB^2\lambda\bar b\), as in CH §4. By the same current-pair calculation the martingale jumps are bounded by \(2CB\bar b\), and the predictable squared-increment sum per round is bounded by \(32\lambda B^2C^2\bar b\). Indeed for each independent bit the variance bound \(p_f c_f^2\) for its Doob difference holds conditionally as well, since its two possible conditional continuations differ by at most \(c_f\). Thus at any round end the cumulative drift, maximum jump and cumulative variance bounds are respectively \FitDisplay{4CB^2(A+1)\bar b\le U^{31}\bar b,\qquad
 2CB\bar b\le U^{21}\bar b,\qquad
 32 B^2C^2 (A+1)\bar b\le U^{41}\bar b.} The first is below \(\lambda/16\). The martingale Bernstein bound at \(\lambda/16\ge U^{-128}\) has exponent at least \(U^{-256}/(4U^{41}\bar b)>a_\star\log N\). Union over the same active observables and round ends as in PN. Thus, on every live prefix ending with \(v\) still active, its total change is at most \(\lambda/8\), half the PN active allowance. This is sufficient for the degree cap and the potential drift proof, which use current total deviation, not a separate allowance for every round. It covers the first putative failed round for all still-active tokens.

The remainder of CH §4 is unchanged. In particular every observed potential still has the original per-round two-stage concentration and final error \(\nu N\), and the sum of failure bounds is below \(1/10\). The restricted active mass per endpoint and label is now at most \(U^{122}/N\). As in CH §5 sum proposals over the rounds and allow the backup, giving \FitDisplay{\Pi=U^{124}\qquad
       (J\lambda U^{122}+2U^4\le U^{124}).} The path multiplicity argument therefore remains valid with this value. Its contribution \(U^{2480}\) to the twentieth power in Path-AB (1) is below (WC). \(\square\)
\subsection{Larger Block Widths with a Separated High-vertex Charge}\label{src:Wider-downstream}
\noindent\emph{Archival source: }\nolinkurl{proof/Wider-downstream.md}\par\smallskip\noindent\emph{Larger block widths with a separated high-vertex charge}\par\smallskip
\textbf{Conditional downstream interface.} Use \hyperref[src:Split-far-donors]{Split-far-donors} (SF), \hyperref[src:Wide-donor]{Wide-donor} (WD), \hyperref[src:Early-tail-palettes]{Early-tail-palettes} (ET) and \hyperref[src:Compact-C]{Compact-C} with the substitutions below. Assume precisely the full regular-block interface of WD at \FitDisplay{\eta=10^{-7},\quad\delta=10^{-11},\quad\beta=10^{-29},\quad
 \gamma=10^{-60},\quad n\ge10^{1800},} with size width at most \(10^{-13}n\) and exception cap \(f\le2\cdot10^{-14}n\). It must still embed cores and pay every internal edge in its own block, leave every guest and host demand within \(\delta t_i\) of the actual block mean \(t_i\), and give an untouched \(\lfloor.65t_i\rfloor\)-regular reserve. The conclusions are for the \emph{entire} C route and pure VL return, not just one local embeddability test. They remain conditional until the stated regular-block proof is supplied.

Take \(\epsilon=\gamma/128\), \(J=10^9,\xi=10^{-9},K_0=10^{50},H=10^4\). Then the C stock is \FitDisplay{\Gamma_{\rm C}=10^{-120}/512,\qquad
                    10^{-125}<\Gamma_{\rm C}/162 .} No conclusion about the current S/P size maximum is implied.

\subsubsection*{1. Near bin mass and donor capacity}

Far take the least whole donor union with \(h\ge10^{-12}n\); near keep \(h\ge10^{-5}n\). Overshoot is less than the block size \(b\). The far available bin count is again at least \(\eta n/10-f-|D|\), and the size width is smaller than \(\eta n/8\). The disjoint \(Y_1,Y_2,W_D,W_0\) donor sets and whole-block rounding are unchanged. Use \(W_H\subset W_0\) of size in \([h/5,h/5+b]\) for the far large secondary sites as in SF, and the original donor pool \(W\) in the pure VL return. All weight and special-head restrictions apply to the correct disjoint tail sets.

For the near count one should not use \(2nF\) as the total original special donor mass. In the normalized \(M_0\) bins all first guests are larger than \((1-\eta)n\), and total mass is \(\le M_0n+n\). Thus the extra edge mass is at most \(\eta M_0n+n\). There is at most one extra of size \(\le n/2\), so their number is at most \(2(\eta M_0n+n)/n+1<4.001\eta n\). Each paired bin consumes one of these extras and adds only its first guest, of size at most \(n\). In addition there are at most \(f\) exceptional first guests, individually at most \(n\). Removing giants and their partners cannot enlarge these counts. Consequently \FitDisplay{|U_0|<4.01\eta n,\qquad F<8.01\eta n,\qquad
    \text{total original special guest edge mass}<6.01\eta n^2 .} These are statements about actual bins, including the possible one short guest and nonintegral mean inequality, not estimates assuming one \(n\)-edge guest per bin. In either case \(p\le1.01\epsilon n\) and \(|D|\le2\epsilon n\). Hence \(s=|S|<1.021\cdot10^{-12}n\) far and \(s<1.041\cdot10^{-5}n\) near.

Keep the original-donor \(\chi=.25\) weight cap on small far and all near placements (and the distinct \(.51n\) final cap at \(W_D\)). Far \(F\le f\), so the \(4F+b<h/5\) distinct heavy assignment and the \(<.179h\) total small-donor forbidden-site proof of SF hold after scaling \(h,f\) by the same factor 100. A heavy donor role cannot come from an unpeeled guest, since its weight \(>.5n\) is greater than \(m+p\). Thus its root-primary and earlier-parent properties in SF are unchanged. Near use the refined mass bound: the four prior charge exclusions are bounded by \FitDisplay{F/5 +(6.01\eta n^2)/(.25n)+.042m+.42m<.257h .} The earlier-core, whole-block and injection bounds \(15T+b+J10^{-46}f+2500\gamma'f\) and \(401|D|+15T+b\) are each smaller than \(2\cdot10^{-29}n\). The auxiliary \(.2m+.001q\) count is also negligible (\(m\le f,\ q\le9p/8\)); hence all counts fit \(|W_0|\ge.625h\) or the far small pool \(\ge .425h-b\) respectively. The maximum original special leaf load at an ordinary donor is still at most \((1-\eta/2)n\) on heavy far tails and \(.75n\) otherwise. In particular the far combined degree remains \((1+\delta)(1+\eta/4)n+(1-\eta/2)n\le(2-.23\eta)n\). The near lists keep the margins of WD with the larger actual \(s\).

\subsubsection*{2. Genuine incidence inequalities}

Use the \textbf{larger} interblock-damage and high-vertex scales \FitDisplay{B_*=10^{-14}\beta n,\qquad a=10^{-16}\beta .} Keeping the old very small \(a\) would \emph{not} leave enough high donor labels at this \(\epsilon\). Here \(D_1=64/\gamma<an<B_*/2\), \(D_0=64,\ D_0p<B_*\), and \(2\epsilon n/a<1.563\cdot10^{-17}n<h/20\). The forest exclusion ratio \(4\epsilon n/B_*<4\cdot10^{-19}\) and both other DC2 forest inequalities have large margins at \(p\le1.01\epsilon n\). As before \(p<\gamma n/100\) supplies the slots and \(D_1p\le.505n\). Use the ET early \(Q\cup C\) crossing with initial lists \(>.49n\) and both tail and guest \(I\)-demand bounds \(<3\cdot10^{-10}n\). All subsequently allowed heads are still inferred at the \textbf{same} guest after these earlier choices. Far \(s+3\cdot10^{-10}n<.01\eta n\); near the exact \(.1n\) earlier-head count for each high-demand guest and remaining \(.75n\) original-donor tail bound retain \(|R|-.1n-.75n>n\). The other giant-pivot and donor palettes retain their slack, including \(s<\sigma n/2\) at \(Y\). Delayed leaf edges still never damage an \(R\)-interblock pair.

Replace the convenient but now false M §1 tests \(10^6D_0\epsilon<10^{-29}\beta\) and \(10^6J\epsilon<\rho^3\) by the actual downstream comparisons here. The former is not used for M's inactive bounded-degree well-separated-slot method; the required forest capacities have just been checked. For the latter, all uses of \(Jp\) are the actual skipped-prefix, selected and auxiliary stock bounds. We have \FitDisplay{Jp<8\cdot10^{-54}n,\qquad
 (H+18)m+(J+102)p+3\cdot10^6q<3\cdot10^{-10}n .} This includes the guard stock since \(3\cdot10^6q<(J+102)p\), and all initial degree and spread comparisons remain valid: \FitDisplay{K_0T<10^{-8}n,\quad
 100\gamma'(10209+8(J+200))<10^{-46},\quad
       200\gamma'(10^{10}+1)<2\cdot10^{-47}.} Use \(10^{-46}m\) for the actual selected/auxiliary core cap. The four ET consequences are donor exclusions \(J10^{-46}m\), blocked weight \(2\cdot10^{-40}m^2\), fixed-label injection weight \(10^{-46}(H+9)m^2\) and light-pair mean at most \((10^{-46}m+1)(H+9)/.333\) when the three cells are used. These fit all the original load/availability margins. The independent donor-parent, spread and guard caps still follow from the same incidence sums with \(\gamma'\le5\gamma\). Compact-C's \(J\xi=1\) cycle and its \(10^{-9}\) spread-overshoot calculations are unchanged. No large \(m\) is used in the assisted small remainder.

For any actually used three cells \(m\ge1/(150\gamma)>6\cdot10^{57}\). Split light at \(m^{.84}\) for the full selected/auxiliary class: the additive heavy count on either side is \(L_m=2J+12000m^{.16}\) as in ET, and hence \FitDisplay{20018 L_m^3/m
 \le80072[(2J)^3/m+12000^3m^{-.52}]<10^{-12},\qquad
                4m^2 e^{-10^{-6}m^{.16}}<.01 .} These inequalities hold at the given lower endpoint and improve thereafter. The lower-load cost of this actual lost heavy weight is \(<.001m\), and the insertion eligibility costs are still smaller than the original \(.333m\) margin after donor-parent loss. The unmodified stopped light exposure supplies the same two-sided load and paired-occurrence properties. This also works for VL with the smaller multiplicity caps and no cyclic roles.

\subsubsection*{3. Exact ordinary rejoin and damaged pairs}

Repeat WD §3 with the following actual bounds in units of \(n\): \FitDisplay{\begin{array}{c|cc}
 &\mathrm{far}&\mathrm{near}\\ \hline
 u=\max_i(\delta t_i+s+2b)&2.103\cdot10^{-11}&1.042\cdot10^{-5}\\
 \left|\sum_{j:ij\in G} x_{ij}-t_i\right|
                    &1.6\cdot10^{-12}&5.306\cdot10^{-6}\\
 |(T'_i-C_i)/b| & .001\eta &1.58\cdot10^{-5}
\end{array}} The first two follow from the actual \(s\), bin span and mean estimates of WD. Add the first two, the direction row change \(10^{-4}\eta n\), rounding and the new \(B_*\) to get the third. Thus the original capacities of WD again dominate all cuts. The same safe-pair intervals and first share \(k\le.49b\) hold; \(s\) is too small to affect \(.53\ell b>1.05n\). We have \(\ell\ge10^{29}\), \(1/b,\ell/(2n)<10^{-100}\), and \(6\ell e^{-10^{-11}\eta^2\ell}<.01\) even at this smaller \(\ell\). The second-load bound is \(D_i\le.56t_i+.011n\le.59t_i\) (near \(.56t_i+.01005n\)), giving the same \(P_i\ge.19n\) far and \(>.42n\) near, with unchanged reserve coverage. All demand totals and cycle congruences have their original exact meaning.

Take \(d_f=3\cdot10^{-10}\) and \(d_n=5.1\cdot10^{-5}\) as the equitable first matching deficits; each covers the branch's \(2u/P_i\) and one-edge rounding. Use \(\chi_0=6\cdot10^{-5}\) in the prescribed-degree coloring of M §6 in place of \(5\cdot10^{-5}\) for WD. The identical proof works: for \(k\le.49b\), \(.49(2+3\chi_0)(1+\chi_0)<.981\), \(250\chi_0=.015<.019\) and \((1+2\chi_0)k<b\). The larger \(B_*/b\le2\cdot10^{-14}\) is still below \(\chi_0(\eta/6)=10^{-12}\), hence below \(\chi_0k/b\) on damaged pairs in either branch. So \(2+k/(1-d_{f,n})<b\) and \(\le(1+\chi_0)k\) with strictly positive margins (\(d_f<\eta/50\), \(1/(1-d_n)-1<\chi_0\)). Both ordinary proper coloring and each prescribed physical leaf count still hold exactly. In pure VL the same direct row-span bounds preserve \(P_i,D_i\ge.22n\), \((1-\eta/20)b\) and \(.9b\) matching sizes, and its exact final coloring. Nothing in these closing counts depends on the regular-block proof except its specified interface. \(\square\)
\subsection{A Wider Input Window for Effective Stage G}\label{src:Wider-G}
\noindent\emph{Archival source: }\nolinkurl{proof/Wider-G.md}\par\smallskip\noindent\emph{A wider input window for effective Stage G}\par\smallskip
This optional parameter pass applies \textbf{only to the chest constructed by \hyperref[src:Effective-G]{Effective-G}}. It replaces the old sufficient tolerance \(\gamma_F\le(\lambda_-\sigma_{0,-}^2)^{1040}\) by \FitDisplay{\boxed{\quad \gamma_F\le (\lambda_-\sigma_{0,-})^{124},\qquad
 h=(\lambda_-\sigma_{0,-})^{1/8},\quad
 N\ge\left\lceil\max\{2h^{-700000}+2,\ 1000L_F/(\gamma_F\delta_-),\ 2/\lambda_-\}\right\rceil .\quad}\quad\text{(G+)}} Use \(L_F\in\{5,8,20\}\), \(L_E\ge L_F\) with the corresponding upstream certificates, \(\sigma_{0,-}\le\lambda_-\) (as with half-endpoint rounding), and impose the requirements of \hyperref[src:Path-AB]{Path-AB}, \hyperref[src:Stage-D]{Stage-D} and \hyperref[src:Stage-F]{Stage-F} with this choice. The smaller options need only the tests specified below: the F1 argument already applies at \(L=5,8\) (the discrepancy and availability steps use at most two labels per set, and the preservation union bound \(20L\sqrt N<\gamma_F BN/(800L)\) follows from F1). In particular \(\theta\le .01\), \(\delta\le\theta^3/10^8\), \(\lambda\le\delta_-^2/100\) and \(\sigma_0\le\lambda/10^4\) give \(h\le10^{-8}\). There is no change to the embeddings, quotas or tests supplied by F. This is a change to the \textbf{actual input tolerance} and not a reduction of the pre-existing numerical size bound alone.

Here are the substitutions and checks in proof order. In the three subordinate proofs replace their scale \(r\) by \(h\), with the changes below. Do \textbf{not} assume \(p\ge h\) or \(|U|\ge hm\). We retain their original names for local quantities except that \(h\) here denotes a number, not the hub vertex of Vortex §1.

\subsubsection*{1. The available density products}

\hyperref[src:Effective-G]{Effective-G} §§1--3 apply without changing their proof, using \(\gamma=400\gamma_F\le400h^{992}<h^{982}\) instead of its bound in (G1). Use the stated order with distinct physical labels. At order five it suffices to retain Quasi 1 and Quasi 6 at \textbf{total} order at most five, because each fixed colour incidence translates to exactly one member of exactly one of the five lists. To check the order throughout the argument: the orientation reversal uses two labels, the raw triangle tests at most three; Vortex takes nested restrictions of tests at the required order only, absorber placements use at most five earlier neighbours, transport links at most three, alternating cones four, and vacancy tests at most three. The fourth-role lemma's largest common-neighbour test is at two disjoint pairs of labels together with one terminal, totalling five. Thus no larger order is requested. All order-eight numerical estimates below remain upper bounds for this shorter list of tests. Write \(b=|V|\ge m/2\), \(m=|U|+|V|\ge h^{-700000}\). They give \FitDisplay{p=d_1\ge2h^8,\quad
 d_6\ge\lambda_-\ge h^4,\quad
 d_4,d_5\ge\delta/2\ge5h^2,\quad
 d_6|U|=pb\ge h^8m.} In the first pair of degree-slack inequalities for the fourth role the actual slack is at least \((\delta/4)|U|\), more than \(h^5|U|\). The proof uses these bounds directly; no exponent improvement would follow merely by substituting a larger lower bound for all densities.

\subsubsection*{2. Orientation and nesting}

In \hyperref[src:Orientation]{Orientation} use initial additive tolerance \(e=h^{978}\), intermediary cap parameter \(t=h^{955}\). The union estimate holds since \(b\ge m/2\) and \(e^2m\ge h^{-698044}\). The pre-correction count errors are at most \(2eb\) including the denominator correction. For a reversal at an excess/deficit pair at most \((4h^{23}+6t)b<(p^2-2e)b\) intermediates are forbidden. After correction, every required product at an index-variable test of order at most eight has density at least \(h^{64}\); the resulting relative error is at most \((2e+24t)/h^{64}\le h^{890}\). The guest-variable tests are unchanged. Thus the three weighted raw triangle observables of §2 have additive error at most \(2h^{888}b\), by the same two consecutive counts and the degree estimates.

In \hyperref[src:Vortex]{Vortex} put \(\alpha=h^{180}\), \(\rho=h^{700}\), \(\nu=h^{3600}\) and \(M=\lceil h^{-160000}\rceil\). The transported relative error on the original nested classes and differences is at most \(h^{870}\): the sample losses summed after normalization are at most \(4M^{-1/3}\), and the product is at least \(h^{64}\). Every absorber placement needs at most five earlier labelled neighbours and thus has at least \(h^{40} b/2\) candidates. The bound \(3\alpha b+10^4v^4\) on exclusions is smaller, since the last size \(v\le2M/\alpha\) and \(10^4v^4<h^{1000}n_1\) by \(b\ge h^{-700000}/2\). Neither the slot menu nor the signed triangulations change.

\subsubsection*{3. Exact fractional transport at each level}

Use the same outer and inner sizes \(w=n-u\) and \(\alpha n/2\le u\le\alpha n\). With previous maximum deletion degree \(10\rho n/\alpha\), the current tests into either part now have \textbf{additive} error at most \(h^{330}\) times that part's size, since \(80\rho n/\alpha\le160h^{340}u\). Within the inner set retain the unperturbed relative \(h^{870}\) tests.

\begin{itemize}
\tightlist
\item
  In §2a use path density \(h^{25}\) and transport cost \(h^{-26}\). In a crossing rectangle the three-path count is at least \(p^3st/4\). In the link rectangle both class sizes \(s,t\) are at most \(2pw\) as well as at least \(pw/2\). Hence \(p^5w^2/4\ge p^3st/16\ge h^{25}st\). The signed load multiplier \(3+9h^{-25}\) is below \(h^{-26}\).
\item
  In §2b the change from the constant crossing vacancy \(\rho\) in each required margin is at most \(h^{328}\rho\) times the opposite rectangle size. The crossing-degree error costs \(h^{330}\rho\) in this normalization. The internal corrections cost at most \(6h^{870}u/w\le12h^{1050}\), since \(|e_{YZ}-pu^2|\le h^{870}u^2\) and \(|D_x|\le4h^{870}u\) (on an outer row the normalized cost is smaller still). Thus \(B_e=\rho(1\pm h^{302})\) by transport.
\item
  In §2c every initial edge deficit is at most \(h^{313}\): the physical counts cost at most \(2h^{330}/p^2\) and the vacancy fluctuation at most \(\rho h^{302}\). The inner-link corrections have modulus at most \(h^{-26}h^{313}/(pw/2)\le h^{278}/n\). This leaves outer deficits at most \(h^{277}\). The next link corrections are at most \(h^{242}/n\) by the same calculation, leaving \(q_0=h^{241}\) on the final rectangle. Cone the same four-cycles; their charge at any triangle is at most \((20q_0/p^3)\,2/(p^4w)\le h^{184}/n\). Total correction is at most \(h^{183}/n\), preserving positivity and the upper bound \(2/(p^2 n)\).
\end{itemize}

\subsubsection*{4. Nibble and exact cover-down}

The displayed PN ledger in \hyperref[src:Vortex]{Vortex} §3 is unchanged: the numerical error remains \(\nu=h^{3600}\), and \(2/(p^2n)\le2/(h^{16}n)\le h^{72000}/\log n\) since \(n\ge M\). For the vacancy tests use \(D_*=p\rho u\), \(\delta_*=h^{40}\) as before. The reference terms \(p^k D_*\) for \(k\le2\) are at least \(h^{724}u\) and \(p^2\rho^2u\ge h^{1416}u\). The errors \(h^{302}\) in the vacancy ratios, \(h^{330}\) in the additive physical densities, and \(\nu n\) in the nibble fit these tolerances, including \(\nu n<\rho\alpha u/10\). At the first level the number of projection tests also fits since \(m\le2n\). The raw error and total discrepancy in §3a are bounded by \FitDisplay{2h^{888}n+15\alpha n/p^2+h^{183}n+2\nu n
            +\Delta(A)+3\rho n+2u < h^{160}m .} This is the required accuracy for \textbf{each} of the three projections, including after the final absorber.

All greedy and matching steps in §4 remain valid. For clarity, in the factor cut with \(i,j>pt/4\) use the sharper bound \(\min(i,j)h^{15}t\) on deletions in the cut, rather than \(h^{15}t^2\). Indeed \(i+j>t\) gives \(ij\ge pt^2/8\) and \(\min(i,j)t\le2ij\). The sum of the Cauchy--Schwarz error \(3h^{15}pt^2\) and the cut deletion is at most \(26h^{15}ij<pij/2\). In the small cut \(h^{15}<p/4\) suffices. For the next-level veto use \(2\rho\alpha u<h^{15}t_v/4\); the future-deletion estimate \(192\rho^2 n/p^2<h^{15}t_v/100\) holds since \(t_v\ge p\rho\alpha n/4\) and \(p\ge2h^8\). This still gives every exact payment with the same inductive deletion bound.

\subsubsection*{5. Fourth-role assignment}

In \hyperref[src:Fourth-role]{Fourth-role} use the same projection tolerance \(\xi=h^{160}\), the same reserve probability \(q=h^6\) and the same activation \(\tau=h^{100}\). Replace the expansion parameter by \(\lambda=h^{25}\) (local to that lemma), unmatched tolerance by \(\nu=h^{78}\) and counter cap by \(J=h^{52}m\).

In §2 the main degree scale \(D=(1-q)^2d_4d_5d_6|U|\) is at least \(h^{13}m\), so \(3\xi m<h^{130}D\). The common reserve degree before errors is at least \(h^{24}m\), and \(\pi=q^2d_4d_5\ge h^{16}\). The conditional nonessential degree bound uses the slack \(h^5>q+\gamma\) of §1 above. The square-mean error \(\sqrt{40\xi/\lambda+48/(\lambda^2m)}\) is below \(\lambda\) as required. All thinning estimates hold with \(m\ge h^{-700000}\).

In §3 use \(D_i\ge h^{260}m\) since \(D\ge h^{13}m\) and \(B^k\ge h^{81}\) there. Thus every degree deviation tolerance is at least \(h^{490}m\), and the round failure bound becomes \(40m^2\exp(-h^{980}m/2000)<1\). The group waste bound \(h^{80}+h^{-105}(74h^{200}+7h^{230})<h^{78}\) suffices. In §4 the excluded count \(3\nu m+18\nu m^2/J+2J<\lambda m/2\), while \(\lambda^2m/4>2J+1\). These are exactly the losses needed by the five-edge switch. All other counts, stopping rules and incidence constraints are unchanged. The assignment therefore gives the identical final paths of Effective-G §4. \(\square\)
\subsection{A Larger Trim and a Masked One-edge Loss}\label{src:Wider-masked-entry}
\noindent\emph{Archival source: }\nolinkurl{proof/Wider-masked-entry.md}\par\smallskip\noindent\emph{A larger trim and a masked one-edge loss}\par\smallskip
Keep \hyperref[src:Masked-relative-paired-entry]{Masked-relative-paired-entry} on the actual thicker paired stock, with all its geometry, ordinary matching, marked and real-spending hypotheses except as replaced below. This is a \textbf{conditional entrance comparison only}. It asserts neither the new weighted spending hypothesis nor the bulk packing.

Allow \(3\cdot10^{-576}\le a_A\le10^{-519}\). Preserve the actual parity interface by \hyperref[src:Parity-scale]{Parity-scale}: the valid sufficient upper bound is \(\delta_-^2p_-/10^5=2.8\cdot10^{-170}\) here, not the old \(\beta^4\delta_-/10^9\). This fact does not replace any A1 relative or (DE) input. Use the directly concentrated conditional within-support trim of \hyperref[src:Path-3360-AF]{Path-3360-AF} §2, or any independently proved valid version of the same comparison. In particular its independent conditional deviation is only charged to the retained relative forecast, not multiplied by the new \(a_A\).

\subsubsection*{1. Upper raw graph and A3}

The same independent \(Q^+\) coupling can use density at most \(p+10^{-476}\), since \(2Xa_A\le1.7\cdot10^{-477}\). Use the old paired/raw-address scopes and the corresponding actual prelisted masked one-hole lists and unmasked two-hole lists. Their direct support bound is still (1) of Masked-relative-paired-entry, obtained from the real raw product \(M(p_+')^{k-1}\prod_i(u_i+a_A)\) and the same concentration, even at the larger allowed \(Q^+\) density. The relative change of every raw forecast after replacing these marginals by \(q_A,u_i\) is at most \FitDisplay{100(a_A/\delta_-+(10^{-476}+3/N+2a_A)/p_-)
                        <\Gamma/10^5 .} Hence the old lower and upper mixed raw concentration tolerances still suffice. One may use the old masked leading and additive hole bounds unchanged, or their proved numerical replacements whose contributions are below the same actual relative comparisons. This is not a claim that the larger surplus itself implies the input degree deficit or the hole counts.

Require \(\Delta(H_A\triangle Q)\le10^{-474}N\) for the unmasked A3 comparison (or establish that A3 comparison directly). For example at the original one-hole coefficient \(U^{-2.14}\) and additive \(U^{-3.065}\), the unmasked lists, the same exceptional graph bound, the raw loss bound below and a degree-increase bound \(\Delta(Q^+\setminus Q)\le2\cdot10^{-476}N\) imply it; the latter follows from the bigger independent raw coupling. Then A3 changes by at most \(10^{-474}N\) plus the old density and parity differences and raw P3 error. Its replacement scale remains \(\Gamma p_-\lambda_-N/100>10^{-472}N\), with slack. All A4 comparisons and their genuine fractional, signed and repair inputs keep their old error tolerances, including the unrestricted \(J_1\) future-mate tests. Their masks-only trim fraction is still negligible.

\subsubsection*{2. First option: compare a one-edge loss at its actual number of masks}

For \(k\ge2\) keep the original witnessed physical-with-physical losses of Masked-relative-paired-entry §2 and their original \(E_k=\Gamma p_-^k\delta_-^{4-k}N/10^5\). For \(k=1\) use instead the error bank \FitDisplay{E_1(s)=\Gamma p_-\delta_-^sN/10^5,
                     \qquad 0\le s\le3,} where \(s\) is the number of effective distinct raw row factors (the \(J_0\) two-side request still has one factor). Require the actual unfiltered raw loss \(\Delta(Q\setminus H_A)\le10^{-521}N\). This is below \(E_1(s)\) for every \(s\le2\), since \(E_1(2)=2.8\cdot10^{-513}N\). For \(s=3\), require that the actual raw loss \textbf{restricted to candidates satisfying the same three original raw mask factors} is at most \(10^{-554}N<E_1(3)=1.4\cdot10^{-553}N\). This hypothesis includes every retained unpaired test on its candidate set and both fixed reference orientations of each paired test. The fixed names and indices are excluded, and the singleton is paid as before. The mask factors are fixed at the raw stage, not hypothetical independent masks on the final unmatched graph.

In the lower comparison on the qualified support, only those actual lost candidates can be removed from \(Q\). The chosen raw masks are already the ones eventually trimmed, so the within-qualified-support loss argument applies as before. For the actual forecast \(F=Mq_Au(T)\) one has \(E_1(s)\le3\Gamma F/10^5\); hence the new bank is sufficient even when it is larger than the old worst \(E_1=E_1(3)\). The mixed independent fluctuations can still use the old smaller bank, and the masked one-hole upper proof is unchanged apart from the harmless raw-density shift in §1. Thus the same original relative \(\Gamma/10\) A/B/C comparisons follow conditional on the stated real spending bounds.

\subsubsection*{3. Second option: charge all retained raw-mask witnesses directly}

For every \(k\ge1\) allow a genuine one-sided loss per chosen physical coordinate of size at most \FitDisplay{\Gamma p_-^k\,u(T)N/10^3\quad\text{(2)}} among candidates meeting all \(k-1\) other original raw physical requirements \textbf{and} the same actual raw free-mask requirements. Here \(u(T)\) is the product of the intended free fractions, one per effective row as in Masked-relative-paired-entry; in the raw qualification use the corresponding actual raw bits. In particular an index's two-side condition in a \(J_0\) row uses just its one bit. A smaller bank \(\Gamma p_-^k\delta_-^sN/10^3\) would also suffice. Apply (2) on the fixed labels, genuine singletons and prescribed reference orientations described there. This fully supersedes the first option's one-sided conditions if chosen. A separate unfiltered raw-loss/degree proof for A3 is still required unless already covered by the genuine unmasked tests.

To see the larger constant \(10^{-3}\) is valid, each positive reference \(F=M q_A^k u(T)\) has \(M\ge N/3\) and \(q_A\ge p_-\). The total loss from the chosen \(k\) factors is thus at most \(3k\Gamma F/10^3\le.012\Gamma F\). All other comparison errors stay as before: raw concentration, conditional trim, true geometric and integer charges, B's real edits, and the genuine relative upper and additive hole bounds. For example its raw count costs at most \(3\Gamma F/10^5\); the relative density shift and the leading upper contribution keep their \(10^{-5}\Gamma\) bounds. The old residual margins thus retain the \(\Gamma/10\) forecast. Qualification is on real prelisted bits, neither resampled after matching nor estimated by multiplying marginal loss counts.

In either option no symmetric degree estimate is interpreted as giving the finer masked loss, and no auxiliary color pays an edge twice. \(\square\)
\subsection{Relative Raw Losses During Genuine Repairs}\label{src:Witnessed-repairs}
\noindent\emph{Archival source: }\nolinkurl{proof/Witnessed-repairs.md}\par\smallskip\noindent\emph{Relative raw losses during genuine repairs}\par\smallskip
Use the paired P setting of \hyperref[src:Relative-paired-entry]{Relative-paired-entry} (RPE), with its raw physical graph \(Q\), the actual upper slot and extra-tag hypotheses of \hyperref[src:Receiver-27]{Receiver-27} (RC), and \hyperref[src:Predictable-repair]{Predictable-repair} (PR), including the actual separated backup rule. Keep the shorter bridges: no ordinary position has two attached anchors. Write \FitDisplay{U=10^{224},\quad U^{21}\le N\le10^{8100},\quad X=8.5\cdot10^{41},
 \quad Y=10^{105},\quad \eta=U^{-w},\quad 4\le w\le4.12,\quad
 K=\lceil100/\eta\rceil,\quad\zeta=10^4\eta.} Use \(T=U^{-6}N/\log N\), \(\nu=U^{-2.61},\ d=2.58\). Require all RC and \hyperref[src:Optional-slot]{Optional-slot} §1 inputs with these substitutions, \(|Q_1(y)|\le U^{-6}N\), including RC's grouped/absolute estimates leading to (1), and genuine uncovered-atom, attachment and signed bounds at \(\nu\). These are separate inputs, not consequences of the host size here.

The common RC §§1--2 conclusion remains valid: the near cost \(400XY|Q_1(y)|<10^{-1100}N\), \(96XY^2K/T<1,\ XY^2(\nu+2(\nu+2U^{-d}))<1/4\), and \FitDisplay{10^3\nu N^2/(KXY^2)>N^{.6},\qquad
 U^{-d}N/(2(K+2))>N^{.6},\qquad
 2.2\cdot10^5\nu<.042U^{-d}.} In particular the predictable normalizers exceed \(1/2\). Keep the stop after the first new-position charge crossing, and upper-bound every backup slot by its preliminary tag \(W_i(t)\le X\) fixed before any later erasures. Let \(Z(b,t)\le Y\) denote the normalized physical backup tag, and \(Z^0\) its unrestricted upper version (the independent raw color times \(Y\)). In the notation of PR §1, \(k_v(x)\) consists of the necessary guest guard and at most one attached physical tag. With \(c_v=1+d_v\), the actual missed set \(\mathcal M\) satisfies simultaneously \FitDisplay{\sum_{A\in\mathcal M}\sum_{v\in A} c_v W_i(x) k_v(x)
        \le 10^4\nu N^2\quad\text{(1)}} for each \(x\). For a first position with primary anchor \(b\) use \(k_v(x)\le Z^0(b,x)\); an unattached position uses the upper bound one. These base charge controls also work on S, which needs none of the companion tests below.

\subsubsection*{1. Extra physical tests}

Fix a physical center \(x\), \(1\le h\le3\), and write \FitDisplay{R(t)=\prod_{j=1}^h 1_Q(z_j,\sigma_j(t)).} Here \(\sigma_j\) is identity or takes the opposite mate in the predetermined pairing. These are the other requirements of one RPE test whose specified edge is \(xt\), using either orientation or just single labels. Omit the singleton and indices of fixed names, at constant cost. The \(h+1\) unordered addresses are distinct. Include all such lists, not only those later witnessing a raw loss.

For any at most three distinct centers \(b\) with no repeated address between the additional \(bt\)'s and these \(h\) raw factors, the public bound \FitDisplay{\sum_t R(t)\prod_b Z^0(b,t)\le 8p^hN\quad\text{(2)}} holds simultaneously. Indeed omit also indices of these centers, charging at most \(6Y^3\), and split into the two reference sides. On each side the summands are independent over indices, with means at most \(p^h\) and range \([0,Y^3]\); the joint law on different physical addresses is the original independent coloring, even when the same center occurs on opposite sides. The positive exponential chord, for example at threshold \(3p^h N\) on each side, has exponent at least \(p^hN/Y^3>N^{.8}\). This only uses physical raw bits; no independence of the exposed guest slots, the ordinary matching or the repairs is asserted. No factor is required at the same address twice.

For first positions with primary image \(b\), the extension of RC (2) with \(R(b)\) is \FitDisplay{\sum_{A,v\ {\rm first}}c_v W_i(x) k_v(x)R(b)
    \le 750N\,(8p^hN)+400XY|Q_1(x)|N
    <10^4p^hN^2.\quad\text{(3)}} Indeed use RC (1) off the larger neighborhood and its unweighted \(400N\) bound inside. Equation (2) is used on the primary image variable with extra center \(x\); omitted indices are not in the tested set. To transfer (3) to the actual missed set, divide the contribution of each atom by \(10^4p^hN\) and use PR's deterministic unit-interval tests. Each coefficient is at most \(4KXY/(10^4p^hN)<1\), the sum is at most \(N\), and at most \(2N^2+1\) translated tests of support at most \(N\) are added per list. Thus (3) on missed atoms has the additional factor \(\nu\). For both (1) and (3) do this before matching.

\subsubsection*{2. Counting repaired spokes}

For each list, the number of actual repair edges \(xt\) with \(R(t)=1\) is at most \FitDisplay{L_h=10^{-610-45(h-1)}N.\quad\text{(4)}} The following are upper bounds stopped at the first base charge crossing, inclusive. A test step not reached counts zero. Use PR's parent-first order in each atom. When \(v\) has an ordinary parent \(u\), a legal hit \(v=x\) requires \(I_u(x)=1\), the earlier guard at \(u\) in PR §3; this includes separation from the earlier contacts of \(u\). At the step of \(v\) its conditional probability is at most \(2 W_i(x)k_v(x)Z(r_u,x)/N\); omit the last tag for a root. Conditional upper bounds may be integrated at the atom's start by the tower property, without conditioning on the intervening success.

\begin{itemize}
\tightlist
\item
  If \(t\) is a previously placed primary anchor of \(v\) at \(x\), (3) gives a total step compensator at most \(2\cdot10^4p^h\nu N\). If \(t\) is instead the secondary anchor, pay all such incoming edges, without companions. There are at most \(2N/Y\) possible secondary images by the raw column sum for \(Z^0(\cdot,x)\), each with at most \(3\zeta N\) links by the anchor incidence cap. Even the point bound \(2XY^2/N\) gives total compensator \(12XY\zeta N\).
\item
  Suppose \(x\) is an earlier anchor or ordinary parent, and the later ordinary position is assigned \(t\). There are at most \((\nu+2U^{-d})N\) such reached opportunities: preplaced contacts by the missed attachment test and ordinary children by the charge at \(x\). Pay all cases with \(x\) itself a secondary anchor first by its \(3\zeta N\) links, regardless of who the already chosen ordinary parent is. In the remaining cases a conflict in (2) with another earlier physical contact is possible only at a secondary attachment to one of the \(z_j\). Indeed a first position is a root, and \(xt\) itself is not repeated. Charge all such exceptional edges by \(3h\zeta N\). Otherwise (2), the slot bound \(X\), and the normalization lower bound give conditional probability at most \(16Xp^h\). The total nonexceptional compensator is thus at most \(16Xp^h(\nu+2U^{-d})N\).
\item
  Finally suppose \(v=x\) is an ordinary child of \(u=t\). Before the step of \(u\) declare the case bad if \(u\) has an earlier physical contact at one of the \(z_j\). On each stopped history the number of such child attempts is at most \(3hKN\): a reached \(u\) which has children attempted has used an actual edge at \(z_j\), and has at most \(K\) children. Simplicity of the paid physical graph suffices here. Pay these attempts at the steps of \(v\) by \(2XY^2/N\) each, total at most \(6hKXY^2\). In the other case, at the step of \(u\), \FitDisplay{\mathbb E\!\left[1_{\rm good}I_u(x) Z(r_u,x) R(r_u)
                        \mid\text{prior history}\right]\le16Xp^h} by (2), since the at most two earlier contacts and \(x\) are distinct and the conflicting cases have been removed. Multiply by the later point bound with the parent tag removed, and integrate back to the atom's start. By (1) the total compensator, \textbf{over atoms}, is at most \(32\cdot10^4 Xp^h\nu N\). The counted good hits have jump at most one per atom by injectivity at \(x\).
\end{itemize}

Each displayed compensator is below \(L_h/100\), using \(p\le2.112\cdot10^{-83}\), \(p_-\ge1.12\cdot10^{-84}\); the tightest companion upper bound is at \(h=1\), with \(16Xp(\nu+2U^{-d})<10^{-616}\). Also \(3(h+1)\zeta N<L_h/100\). Apply the positive chord separately to each of the step and atom filtrations, with unit jumps and threshold \(L_h/10\); the failure probability per application is at most \(\exp(-L_h/20)\). This proves (4) with the simultaneous polynomial union. It uses neither disjointness across the tests nor a bound on the number of attempted repairs inferred from a later event.

For RPE §1 item 3, allow also prior physical deletions other than paid secondary edges of at most \(10U^{-11}N\) per host, at most \(3\zeta N\) at the anchor end of the latter, and a separate accepted-secondary bound \(10^{-735}N\) at the receiving end. These are required inputs. Then (4) plus these bounds is \(<E_{h+1}\) for each \(h\), even without filtering by guest requirements. At order one retain RC's ordinary total repair incidence estimate.

\subsubsection*{3. Marked repairs}

For the retained \(J_1\) A4 tests at fixed \(x\), let \(m_A\) denote the number of designated endpoints of \(A\) in those rows, zero outside \(J_1\). Then \FitDisplay{\sum_A m_A W_i(x)\le2\sigma_{1,+}^2 X N^2
                                <10^{-224}N^2 .} Indeed \(\sigma_{1,+}=2\cdot10^{-135}\); the group and per-row ceilings are \(\sigma_{1,+}N\) and \(2\sigma_{1,+}N\). Unit-interval tests as before, with divisor \(10^{-224}N\), give the same estimate times \(\nu\) on missed atoms. The marked tip has only its ordinary parent. The original PR extra-tag bound of four, with the same guard and atom-start argument, gives total compensator \(8\cdot10^{-224}\nu N\) and jump at most one. Thus the payment is \(<10^{-805}N\) by the chord and the polynomial union. For the other marked columns the total ordinary repair charge \(2U^{-d}N\) suffices; for a row use its own missed bound \(\nu N\). Extra raw restrictions cannot increase these payments. This is solely the actual backup part of the marked comparison. \(\square\)
\subsection{The X12 Basic Scalar, with the Actual Old Direct Ranges}\label{src:X12-basic-scalar}
\noindent\emph{Archival source: }\nolinkurl{proof/X12-basic-scalar.md}\par\smallskip\noindent\emph{The x12 basic scalar, with the actual old direct ranges}\par\smallskip
This is a scalar substitution for \hyperref[src:Compensated-basic]{Compensated-basic} and \hyperref[src:Pin-entrances]{Pin-entrances}, not a geometry, pressure or terminal transfer theorem. Use the actual Short-bridges structure and caller's independently verified role-local public, local-message, projection and stopped tests. Put \FitDisplay{\begin{gathered}
 10^{218}\le U\le10^{225},\quad X\le U^{.188},\quad
 N\ge U^{32},\quad v=\log N\le N^{.00065},\\
 T=U^{-12}N/v,\quad K=\lceil100U^5\rceil,\quad q_0=3N/T,\quad
 \eta=U^{-5},\quad e=\eta/1000,\quad
 (V_b,V,R_h)=(U^{12.25},U^{17.25},U^{13.85})N^{.0013}.
 \end{gathered}} For P keep its actual direct normalizer bounded by \(Y_*\le10^{168}\), not by \(U\) when restoring the product below. For S one may offer each of the three disjoint auxiliary physical marks at \(2\cdot10^{30}/U\), hence \(Y_*\le U/10^{30}\). This is still a subdivision of the original \(\chi=10^{-44}\) protection: \(6\cdot10^{30}/U<\chi\). Raw unsplit witness laws, addresses and actual spending tests are unchanged, and \(X^5<(U/10^{30})^2\) still holds for its structural cost comparison. Alternatively use only the precision required by a separate S entrance ledger.

\subsubsection*{1. Basic errors and the fixed compensator}

Use the same absolute and grouped tests that prove the \(400N\) predictable basic compensator in Compensated-basic §1. The exceptional meeting contribution still costs at most \(N\): \((72eN^2)(3XU^2/N)<N\), and the remaining estimates use the same conditional sums and prelisted tests. In particular an entered step uses the actual denominator, not a basic estimate about future hits; the extra compensator stop is prevented by the independent grouped absolute comparisons. Opposite-boundary, link/occupancy and other stops keep their first crossing. At \FitDisplay{\omega_{\rm b}=U^{-5.90}} the basic Bernstein exponent is greater than \(\omega_{\rm b}^2N/(10^5 T)=10^{-5}U^{.20}v\), sufficient for the original polynomial union. The pin permutation and old second-hit tests use the same absolute bounds as before. After the late-secondary substitution the exact \(2X^3\) exterior multiplier on the ungrouped comparison costs at most \(U^{.61}\), so the restored scalar summand is at most \(U^{-5.29}\).

Full two-position and predecessor-grouped errors are still paid on their separate all-guest scales. The original \(N/(10^5U^{23})\) grouped exponent and the \(U^{-7}\) late-secondary exponent both exceed \(N^{.27}\); for the latter use \(.73\cdot32>14+2+12(.188)+5+6/218\). Keep \(\omega_{\rm g}=U^{-11.5}\), and keep the separate signed losses, normalizations, singleton and prespecified-ball tests.

\subsubsection*{2. Old proposals, old physical losses and (DS)}

The actual branch-first exclusions satisfy \(5V+q_0V_b<U^{-7.68}N\), because \(24.25+.00195\cdot32+\log_U3<24.32\). As before the stopped chord for changed proposals has compensator \(80U^{-7.68}N^2\) at moment \(1/(10N)\) and threshold \(U^{-7.66}N^2\). The same structural lists are known before the old placements. The reverse old term is bounded by \FitDisplay{3(T/N)V(V+R_h)/N\le 6U^{22.50}N^{-.9974}/v<U^{-9},} and is \(<U^{-11}\) at \(N\ge U^{34}\). If \(|F|\le U\), then \(3T|F|/N<U^{-11}\), which is sufficient here.

In (DS) of \hyperref[src:Delayed-skeleton]{Delayed-skeleton} use the actual \(Y_*^2\) for its at most two direct factors. Its optional normal slot is for the tested child of a \textbf{new anchor}, not an ordinary first position attached to a free pin. Thus the final (DS) slot erasures only use the \(Q_0\) bound \(V\), not the extra-role bound \(W\); see \hyperref[src:Role-local]{Role-local} §2. This is a statement about the support of (DS), not a change in the \(Q_1\) guards where a pin role really uses them. Use the same actual weighted occupation bound \(10^6 Vv/N\), and independent old smoothing to \(U^{-13}\). Its Hölder/Hoeffding exponent is \(>N/U^{31.3}>N^{.02}\) by per-guest range at most \(100X^3Y_*^2/N\), and pays the same polynomial union. The final smoothing loss is bounded by \FitDisplay{10^4X^3Y_*^2
      (U^{-7.66}+10^6Vv/N+V/N+U^{-13}+2U^{-13.4})
           <U^{-5.33}.\quad\text{(DS12)}} Here \(Vv/N\) has exponent at most \(17.25-32(.99805)=-14.6876\). The dominant \(U^{-7.66}\) term including its exterior factors has exponent at most \(-5.535\) in P even at \(u=218\) using \(Y_*<10^{168}\), and at most \(-5.344\) in S using \(u\le225\) and \(Y_*\le U/10^{30}\). There is no lost raw resource charge in (DS12).

For the other Old-primary terms keep preliminary one-address errors at most \(U^{-7.65}\), using the actual averaged/centered inputs rather than substituting the basic tolerance. If the independent normal-loss allowance is at most \(C_*/N\le U^{-8.01}\), use \FitDisplay{10^8X^6(U^{-7.65}+2U^{-9})+
 10^7UX^3(U^{-7.65}+10U^{-8.01})+10^3U^{-7}<U^{-6.04}.} The first summand has exponent below \(-6.48\); the second has dominant exponent at most \(1+.564+7/218-7.65<-6.053\). This allowance is distinct from the raw expenditure and signed integrated bounds.

\subsubsection*{3. Combined scalar}

Use the actual pin-winning and injection controls for whichever P inflation is used (in particular \(\eta'_P=U^{-6.12}\) is a separate verified entry and is not an error in the scalar). If the separate pin-restored term is at most \(U^{-5.28}\), the once-per-sum role omission at most \(U^{-7.30}\), and the main message tolerance at most \(U^{-12.1}\), all these terms may be added once inside the common \(4\cdot10^{12}\) multiplier. In particular, \FitDisplay{4\cdot10^{12}\big(
 U^{-5.29}+U^{-5.28}+U^{-5.33}+U^{-7.30}
 +U^{5.5}\omega_{\rm g}+8KX^6U^{-12.1}
 +U^{-6.04}+U^{-7}\big)< U^{-5.20}.} The last step uses \(u\ge218\), and \(8KX^6U^{-12.1}<U^{-5.95}\). All the preceding sums had the original normalization before applying this multiplier. This is only the common scalar at the new scales. Neither the pressure construction, the \(400N\) prerequisite grouped laws, the backup conclusions nor any sharper relative path reserve is inferred merely from the new host order. \(\square\)
\subsection{A Deterministic Aggregate Reduction of the BHPT Conjecture}\label{src:Core-leaf-path-reduction}
\noindent\emph{Archival source: }\nolinkurl{roadmap/Core-leaf-path-reduction.md}\par\smallskip\noindent\emph{A deterministic aggregate reduction of the BHPT conjecture}\par\smallskip
Notation: N=2n+1, and a guest T has at most n edges. Let s(T) count its nonleaf vertices, p(T) count distinct vertices adjacent to leaves, and b(T) count the maximum number of pairwise vertex-disjoint bare paths of length 17. ``Bare'' here requires every vertex on the chosen path, including its ends, to have degree two in the original tree. The centers of two different guests count as different vertices. Isolated vertices can be set aside.

\textbf{Lemma.} For every tree T,

\begin{verbatim}
max(s(T)−1,0) ≤ 36 p(T) + 18 b(T).
\end{verbatim}

When s≤1 the result is immediate. Otherwise the induced core on the nonleaves is a tree. Each of its L leaves is adjacent to a leaf of T, so L≤p.~Remove all core vertices adjacent to a leaf of T and all degree-at-least-three vertices of the core. At most p+L−2≤2p−2 vertices were removed: a tree with L leaves has at most L−2 branching vertices. Moreover, if Q denotes the removed set, the number of surviving components is at most

\begin{verbatim}
1 + sum_{v∈Q}(deg_core(v)−1)
    ≤ 1 + (p−L) + (L−2) + (L−2)
    ≤ 2p−3.
\end{verbatim}

To see the middle inequality, the core leaves contribute zero, marked degree-two vertices contribute at most p−L, and branching vertices contribute one each plus their total degree excess L−2. Every surviving component is a path (allow a singleton) of vertices of degree exactly two in T: core-degree-two vertices were not adjacent to any removed original leaf. Split each component into consecutive blocks of 18 vertices and a residual of at most 17 vertices. Each full block is a bare 17-edge path, and the blocks are pairwise vertex-disjoint. Thus s≤\textbar Q\textbar+18b+17(2p−3)≤36p+18b, proving the assertion.

\subsubsection*{Relevance to an exact proof}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Pad unused edge budget with one-edge guest trees when helpful. If reducing guest count, merge two guests at a leaf only if their combined edge count is at most n.~This uses exactly their total number of edges and is reversible by restricting an eventual embedding. It does not assume n-edge bins exist.
\item
  If Σ max(s−1,0)≤γ n² for the sufficiently small C-case constant, apply the \hyperref[src:Aggregate-core]{aggregate core proof}.
\item
  Otherwise the displayed inequality forces either Σ p \textgreater{} γ n²/54 or Σ b \textgreater{} γ n²/54. These are positive aggregate stocks of distinct leaf parents or long bare paths. Reservoir theorems with these exact input hypotheses would cover the remaining families. They cannot be replaced by separate results on guest classes that do not allow arbitrary companions.
\end{enumerate}

The reduction does not embed any guest, assign any reserve or prove the unrestricted conjecture. In particular every asymptotic proof would still leave smaller n below the theorem's (possibly noneffective) threshold.

\clearpage
\section{In-file source concordance}\label{app:source-concordance}
The paths below are archival identifiers, not required external files.
Each appendix number is a link to the mathematical text in this
document. In renamed calibrations, the original numerical label is
retained here as an aid to reading cross-references in the archives.

\subsection{Eight estimates requested for the numerical argument}

{\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{.39\linewidth}p{.42\linewidth}r@{}}
\toprule
Name in manuscript & Original path & App.\ \\
\midrule\endfirsthead
\toprule Name in manuscript & Original path & App.\ \\
\midrule\endhead
Enlarged Aggregate-Core Allowance & \nolinkurl{proof/Far-reserve-39.md} & \ref{src:Far-reserve-39} \\
Donor Reserves at the Intermediate Core Scale & \nolinkurl{proof/Far-reserve-41.md} & \ref{src:Far-reserve-41} \\
Regular Blocks with a Broader Sampling Range & \nolinkurl{proof/Larger-regular-41.md} & \ref{src:Larger-regular-41} \\
Light-Pair Expansion & \nolinkurl{proof/Expanding-light.md} & \ref{src:Expanding-light} \\
Local Attachment-Weighted Credits & \nolinkurl{proof/Local-heavy-credits.md} & \ref{src:Local-heavy-credits} \\
Status Lists with Moving Ceilings & \nolinkurl{proof/Moving-ceiling.md} & \ref{src:Moving-ceiling} \\
Pressure and Receiver Estimates at Height 11.60 & \nolinkurl{proof/Height-116.md} & \ref{src:Height-116} \\
Marked-Path Transfer at Height 11.60 & \nolinkurl{proof/Height-116-path.md} & \ref{src:Height-116-path} \\

\bottomrule
\end{longtable}
}
\subsection{Continuation, normalization and relative precedence}
The finite-window spectral calibration (legacy \(J56\),
\nolinkurl{roadmap/Lower56.md}) is Appendix~\ref{src:Lower56}.
The large-order bridge-promotion calibration (legacy \(J34\),
\nolinkurl{roadmap/Lower34.md}) is Appendix~\ref{src:Lower34}.
The first-crossing charge stop on actual link degrees is required in
the latter. Only the separate, older linked-pair saturation test is
optional. The in-file continuation proposition and Appendix~\ref{src:Lower34}
control any contrary historical wording.

For the noncore branch the accounting is applied to the guests after
one normalization. Appendix~\ref{src:Direct-stock-both} contains the stronger nonpin estimate and the
common normalization and path proof. It is used wherever an earlier
note refers to the preceding version of that stock estimate. Do not
apply the baseline normalization in addition to the active one.

The inline versions in the earlier appendices, together with these
specific precedence rules, control when a historical source records
different thresholds. The sources below are printed with their
existing hypotheses, not asserted to apply outside them.
\subsection{General index of source texts}

{\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}p{.39\linewidth}p{.42\linewidth}r@{}}
\toprule
Name in manuscript & Original path & App.\ \\
\midrule\endfirsthead
\toprule Name in manuscript & Original path & App.\ \\
\midrule\endhead
Proof of the Core Interfaces & \nolinkurl{roadmap/Aggregate-core-audit.md} & \ref{src:Aggregate-core-audit} \\
A Deterministic Aggregate Reduction of the BHPT Conjecture & \nolinkurl{roadmap/Core-leaf-path-reduction.md} & \ref{src:Core-leaf-path-reduction} \\
Cutoff-map & \nolinkurl{roadmap/Cutoff-map.md} & \ref{src:Cutoff-map} \\
Accounting for Exceptional Terms in the Overlapping-Pin Estimate (J51-roles) & \nolinkurl{roadmap/J51-roles.md} & \ref{src:J51-roles} \\
Realized-layer calibration (J10) & \nolinkurl{roadmap/Lower10.md} & \ref{src:Lower10} \\
Mutable-reserve calibration (J11) & \nolinkurl{roadmap/Lower11.md} & \ref{src:Lower11} \\
Compact calibration (J12) & \nolinkurl{roadmap/Lower12.md} & \ref{src:Lower12} \\
Common-order calibration (J14) & \nolinkurl{roadmap/Lower14.md} & \ref{src:Lower14} \\
Weighted-exposure calibration (J15) & \nolinkurl{roadmap/Lower15.md} & \ref{src:Lower15} \\
Enlarged witness-stock corollary (J15a) & \nolinkurl{roadmap/Lower15a.md} & \ref{src:Lower15a} \\
Effective exit-mass calibration (J16) & \nolinkurl{roadmap/Lower16.md} & \ref{src:Lower16} \\
Mixed-vacancy calibration (J17) & \nolinkurl{roadmap/Lower17.md} & \ref{src:Lower17} \\
Sequential-backup calibration (J18) & \nolinkurl{roadmap/Lower18.md} & \ref{src:Lower18} \\
Normalized stopping calibration (J19) & \nolinkurl{roadmap/Lower19.md} & \ref{src:Lower19} \\
Second quantitative refinement (J2) & \nolinkurl{roadmap/Lower2.md} & \ref{src:Lower2} \\
Averaged-slot calibration (J20) & \nolinkurl{roadmap/Lower20.md} & \ref{src:Lower20} \\
Global-attachment calibration (J21) & \nolinkurl{roadmap/Lower21.md} & \ref{src:Lower21} \\
Side-root calibration (J22) & \nolinkurl{roadmap/Lower22.md} & \ref{src:Lower22} \\
Late-attachment calibration (J23) & \nolinkurl{roadmap/Lower23.md} & \ref{src:Lower23} \\
Predictable-reserve calibration (J24) & \nolinkurl{roadmap/Lower24.md} & \ref{src:Lower24} \\
Weighted-message calibration (J25) & \nolinkurl{roadmap/Lower25.md} & \ref{src:Lower25} \\
Raw direct-spoke calibration (J26) & \nolinkurl{roadmap/Lower26.md} & \ref{src:Lower26} \\
Two-epoch pilot calibration (J27) & \nolinkurl{roadmap/Lower27.md} & \ref{src:Lower27} \\
Two-level credit calibration (J28) & \nolinkurl{roadmap/Lower28.md} & \ref{src:Lower28} \\
Intermediate core-reserve calibration (J29) & \nolinkurl{roadmap/Lower29.md} & \ref{src:Lower29} \\
Stock-and-tilt calibration (J3) & \nolinkurl{roadmap/Lower3.md} & \ref{src:Lower3} \\
Normalized-stock calibration (J30) & \nolinkurl{roadmap/Lower30.md} & \ref{src:Lower30} \\
Enlarged path-quota calibration (J31) & \nolinkurl{roadmap/Lower31.md} & \ref{src:Lower31} \\
Separate pin-protection calibration (J32) & \nolinkurl{roadmap/Lower32.md} & \ref{src:Lower32} \\
Induced-token calibration (J33) & \nolinkurl{roadmap/Lower33.md} & \ref{src:Lower33} \\
Large-Order Continuation by Bridge Promotion (J34) & \nolinkurl{roadmap/Lower34.md} & \ref{src:Lower34} \\
Localized-attachment calibration (J35) & \nolinkurl{roadmap/Lower35.md} & \ref{src:Lower35} \\
Paired-reserve calibration (J36) & \nolinkurl{roadmap/Lower36.md} & \ref{src:Lower36} \\
Support-and-leaf calibration (J37) & \nolinkurl{roadmap/Lower37.md} & \ref{src:Lower37} \\
Rare-slot calibration (J38) & \nolinkurl{roadmap/Lower38.md} & \ref{src:Lower38} \\
Fixed-position calibration (J39) & \nolinkurl{roadmap/Lower39.md} & \ref{src:Lower39} \\
Terminal-precision calibration (J4) & \nolinkurl{roadmap/Lower4.md} & \ref{src:Lower4} \\
Discrepancy-reserve calibration (J40) & \nolinkurl{roadmap/Lower40.md} & \ref{src:Lower40} \\
Shorter-rank calibration (J41) & \nolinkurl{roadmap/Lower41.md} & \ref{src:Lower41} \\
Larger direct-offer calibration (J42) & \nolinkurl{roadmap/Lower42.md} & \ref{src:Lower42} \\
Witnessed-vacancy calibration (J43) & \nolinkurl{roadmap/Lower43.md} & \ref{src:Lower43} \\
Unweighted matching calibration (J44) & \nolinkurl{roadmap/Lower44.md} & \ref{src:Lower44} \\
Physical-cost calibration (J45) & \nolinkurl{roadmap/Lower45.md} & \ref{src:Lower45} \\
Weighted-extension calibration (J46) & \nolinkurl{roadmap/Lower46.md} & \ref{src:Lower46} \\
Single-entrance calibration (J47) & \nolinkurl{roadmap/Lower47.md} & \ref{src:Lower47} \\
Frozen-transition calibration (J48) & \nolinkurl{roadmap/Lower48.md} & \ref{src:Lower48} \\
Occupancy-loss calibration (J49) & \nolinkurl{roadmap/Lower49.md} & \ref{src:Lower49} \\
Short bulk-experiment calibration (J5) & \nolinkurl{roadmap/Lower5.md} & \ref{src:Lower5} \\
Guest-slot balance calibration (J50) & \nolinkurl{roadmap/Lower50.md} & \ref{src:Lower50} \\
Overlapping-pin calibration (J51) & \nolinkurl{roadmap/Lower51.md} & \ref{src:Lower51} \\
Provisional-hub calibration (J52) & \nolinkurl{roadmap/Lower52.md} & \ref{src:Lower52} \\
Repaired-endpoint calibration (J53) & \nolinkurl{roadmap/Lower53.md} & \ref{src:Lower53} \\
Balanced-interior calibration (J54) & \nolinkurl{roadmap/Lower54.md} & \ref{src:Lower54} \\
Shared direct-edge calibration (J55) & \nolinkurl{roadmap/Lower55.md} & \ref{src:Lower55} \\
Finite-Window Calibration by Spectral Correction (J56) & \nolinkurl{roadmap/Lower56.md} & \ref{src:Lower56} \\
Single-token calibration (J6) & \nolinkurl{roadmap/Lower6.md} & \ref{src:Lower6} \\
Reduced auxiliary-cost calibration (J7) & \nolinkurl{roadmap/Lower7.md} & \ref{src:Lower7} \\
Tree-message calibration (J8) & \nolinkurl{roadmap/Lower8.md} & \ref{src:Lower8} \\
Larger-stock calibration (J9) & \nolinkurl{roadmap/Lower9.md} & \ref{src:Lower9} \\
First quantitative refinement (J1) & \nolinkurl{roadmap/Smaller-cutoff.md} & \ref{src:Smaller-cutoff} \\
Price Pre-repair Secondary Spend Only at Accepted Path Endpoints & \nolinkurl{proof/Accepted-secondary-marked.md} & \ref{src:Accepted-secondary-marked} \\
Actual Two-Mask Projection for Final Completion & \nolinkurl{proof/Actual-projection-G-2240.md} & \ref{src:Actual-projection-G-2240} \\
The Actual Reserve Menu Gives Local Path Order 4,256 & \nolinkurl{proof/Actual-reserve-menu-4256.md} & \ref{src:Actual-reserve-menu-4256} \\
Aggregate-Core Packing & \nolinkurl{proof/Aggregate-core.md} & \ref{src:Aggregate-core} \\
Shared Partial Embedding & \nolinkurl{proof/Atom-bulk.md} & \ref{src:Atom-bulk} \\
Quantitative Exposure for Ordinary Atoms & \nolinkurl{proof/Atom-random-cutoff.md} & \ref{src:Atom-random-cutoff} \\
Ordinary Atoms and the Leaf Reservoir & \nolinkurl{proof/Atoms.md} & \ref{src:Atoms} \\
A Pre-matching Load Test for Backup Assignments & \nolinkurl{proof/Backup-mass.md} & \ref{src:Backup-mass} \\
Balanced Interior Corrections & \nolinkurl{proof/Balanced-interior.md} & \ref{src:Balanced-interior} \\
Balancing Ordinary Slots and Two Pin Surpluses & \nolinkurl{proof/Balanced-offers.md} & \ref{src:Balanced-offers} \\
Balanced S and P Scales: Charge the Live Degree, Not the Host Count & \nolinkurl{proof/Balanced-stock.md} & \ref{src:Balanced-stock} \\
Binary Leaf Completion & \nolinkurl{proof/Binary-terminal.md} & \ref{src:Binary-terminal} \\
Both Orientations of a Secondary Edge on a Qualified Support & \nolinkurl{proof/Both-companions.md} & \ref{src:Both-companions} \\
Bounded Reads and Sparseness at the Winning Entries & \nolinkurl{proof/Bounded-reads.md} & \ref{src:Bounded-reads} \\
Direct Geometry and Sparse-error Ledger & \nolinkurl{proof/Bulk-geometry.md} & \ref{src:Bulk-geometry} \\
Integration of Partial-Embedding Estimates & \nolinkurl{proof/Bulk-integration.md} & \ref{src:Bulk-integration} \\
Integral Capacity Cuts & \nolinkurl{proof/Capacity-cuts.md} & \ref{src:Capacity-cuts} \\
The Clipped Pilot Comparison & \nolinkurl{proof/Clipped-pilot.md} & \ref{src:Clipped-pilot} \\
Bypass Closed Triples When Tracking Joint Survival & \nolinkurl{proof/Closed-triples.md} & \ref{src:Closed-triples} \\
A Stopped Codegree Hierarchy for the Common Matching & \nolinkurl{proof/Codegree-hierarchy.md} & \ref{src:Codegree-hierarchy} \\
Reading a Coin in Its Own Paired Union & \nolinkurl{proof/Coin-reads.md} & \ref{src:Coin-reads} \\
Common Polynomial Ledger with Exact Short Pin Intensities & \nolinkurl{proof/Common-inversion.md} & \ref{src:Common-inversion} \\
Compact Regular-Block Estimates & \nolinkurl{proof/Compact-C.md} & \ref{src:Compact-C} \\
A Smaller Polynomial Envelope for Realized Layers & \nolinkurl{proof/Compact-layers.md} & \ref{src:Compact-layers} \\
Actual Companion Counts at Height Fifteen & \nolinkurl{proof/Companion-height-fifteen.md} & \ref{src:Companion-height-fifteen} \\
Accepted Secondary Spending with an Actual Companion Test & \nolinkurl{proof/Companion-spending.md} & \ref{src:Companion-spending} \\
Separate the Fixed-host Compensator from Its Realized Error & \nolinkurl{proof/Compensated-basic.md} & \ref{src:Compensated-basic} \\
Stepwise Normalization of Legal Placements & \nolinkurl{proof/Conditional-steps.md} & \ref{src:Conditional-steps} \\
A Deterministic Survival-dependent Credit Tolerance & \nolinkurl{proof/Continuous-credits.md} & \ref{src:Continuous-credits} \\
Crossing Corrections for Degree Balance & \nolinkurl{proof/Crossing-F.md} & \ref{src:Crossing-F} \\
A Cubic Universal Absorber and a Smaller Local P Endgame & \nolinkurl{proof/Cubic-absorber.md} & \ref{src:Cubic-absorber} \\
Telescope Actual Companion Spending at Height Sixteen & \nolinkurl{proof/Decaying-companions.md} & \ref{src:Decaying-companions} \\
Deferred Leaves in the Core Construction & \nolinkurl{proof/Deferred-C.md} & \ref{src:Deferred-C} \\
Degree-charged Atom Backup and Unit-credit Matching & \nolinkurl{proof/Degree-credit.md} & \ref{src:Degree-credit} \\
Trimming and Parity with Delayed Exclusions & \nolinkurl{proof/Delayed-masks.md} & \ref{src:Delayed-masks} \\
Delayed Skeleton and Fixed-predecessor Smoothing & \nolinkurl{proof/Delayed-skeleton.md} & \ref{src:Delayed-skeleton} \\
Denser Primary Masks on Regular Blocks & \nolinkurl{proof/Dense-masks.md} & \ref{src:Dense-masks} \\
Charge Paid Direct Addresses in Chronological Order & \nolinkurl{proof/Direct-addresses.md} & \ref{src:Direct-addresses} \\
Direct Size Comparison for the Two Path Matchings & \nolinkurl{proof/Direct-DE.md} & \ref{src:Direct-DE} \\
Track the Labels and Truncate Exceptional Unit Jumps & \nolinkurl{proof/Direct-labels.md} & \ref{src:Direct-labels} \\
Direct Finite Path Requirements, Without the Envelope & \nolinkurl{proof/Direct-path-size.md} & \ref{src:Direct-path-size} \\
Direct Side Roots Instead of Small Auxiliary Hubs & \nolinkurl{proof/Direct-side-roots.md} & \ref{src:Direct-side-roots} \\
Normalized Stock and Nonpin Supply & \nolinkurl{proof/Direct-stock-both.md} & \ref{src:Direct-stock-both} \\
Read the Actual Support of Direct Spokes & \nolinkurl{proof/Direct-support.md} & \ref{src:Direct-support} \\
Donor Assignment and Completion & \nolinkurl{proof/Donor-C.md} & \ref{src:Donor-C} \\
Dyadic Blocks for Regular Guests & \nolinkurl{proof/Dyadic-C.md} & \ref{src:Dyadic-C} \\
Filter the Earlier Anchor and Both Endpoint Rows & \nolinkurl{proof/Earlier-anchor.md} & \ref{src:Earlier-anchor} \\
Earlier Positions at the First Shorter Clock & \nolinkurl{proof/Earlier-short.md} & \ref{src:Earlier-short} \\
Conditioning on the Direct Spoke Colors at Height 24 & \nolinkurl{proof/Early-directs.md} & \ref{src:Early-directs} \\
Leaf Palettes at Early Tails & \nolinkurl{proof/Early-tail-palettes.md} & \ref{src:Early-tail-palettes} \\
C with Explicit Constants: Polynomial-size Heavy-role Scheduling & \nolinkurl{proof/Effective-C.md} & \ref{src:Effective-C} \\
Quantitative Triangle Completion & \nolinkurl{proof/Effective-G.md} & \ref{src:Effective-G} \\
Charge Realized Branch Mass, Not the Worst Atom at Every Incidence & \nolinkurl{proof/Effective-mass.md} & \ref{src:Effective-mass} \\
Quantitative Leaf Completion & \nolinkurl{proof/Effective-S-terminal.md} & \ref{src:Effective-S-terminal} \\
A Star of Holes Tested Against Its Own Row of Endpoints & \nolinkurl{proof/Endpoint-holes.md} & \ref{src:Endpoint-holes} \\
A3 Lower Comparison Against the Realized Path Row & \nolinkurl{proof/Endpoint-raw-lower.md} & \ref{src:Endpoint-raw-lower} \\
Transfer of the Entrance Estimates & \nolinkurl{proof/Entrance-transfer.md} & \ref{src:Entrance-transfer} \\
Light-Pair Expansion & \nolinkurl{proof/Expanding-light.md} & \ref{src:Expanding-light} \\
Exposure and Qualified Errors & \nolinkurl{proof/Exposure-and-errors.md} & \ref{src:Exposure-and-errors} \\
Fallback Masks and Balanced Charges on the Regular Blocks & \nolinkurl{proof/Fallback-masks.md} & \ref{src:Fallback-masks} \\
Enlarged Aggregate-Core Allowance & \nolinkurl{proof/Far-reserve-39.md} & \ref{src:Far-reserve-39} \\
Donor Reserves at the Intermediate Core Scale & \nolinkurl{proof/Far-reserve-41.md} & \ref{src:Far-reserve-41} \\
Aggregate-core Stock with the Actual Finite-site Floor & \nolinkurl{proof/Far-reserve-43.md} & \ref{src:Far-reserve-43} \\
Aggregate-core Stock : Downstream Calibration & \nolinkurl{proof/Far-reserve-45.md} & \ref{src:Far-reserve-45} \\
Aggregate-core Stock by Enlarging the Far Reserve & \nolinkurl{proof/Far-reserve-47.md} & \ref{src:Far-reserve-47} \\
Direct Prescribed-path Endgame with Live Finite Codegrees & \nolinkurl{proof/Fast-terminal-stock.md} & \ref{src:Fast-terminal-stock} \\
Smaller Original-hub Geometry & \nolinkurl{proof/Faster-hubs.md} & \ref{src:Faster-hubs} \\
A Smaller Count Suffices for the Last Old-label Smoothing & \nolinkurl{proof/Final-smoothing.md} & \ref{src:Final-smoothing} \\
Separating the First Ordinary Position at a Retained Pin & \nolinkurl{proof/First-position.md} & \ref{src:First-position} \\
Fixed Edge and Slot Reserves for Path Repair & \nolinkurl{proof/Fixed-path-reserve.md} & \ref{src:Fixed-path-reserve} \\
Four-owner Regular Tiles at Larger Size Width & \nolinkurl{proof/Four-owner-tiles.md} & \ref{src:Four-owner-tiles} \\
Assignment of the Guest Role & \nolinkurl{proof/Fourth-role.md} & \ref{src:Fourth-role} \\
Local Transport from Approximate Masked Laws to Exact Completion & \nolinkurl{proof/Fractional-transfer.md} & \ref{src:Fractional-transfer} \\
Pin Tests After Freezing the Next Transition & \nolinkurl{proof/Frozen-child.md} & \ref{src:Frozen-child} \\
Averaged Slots and Two Extra Raw Spokes & \nolinkurl{proof/Further-spokes.md} & \ref{src:Further-spokes} \\
Classify Slot-attachment Pairs Globally & \nolinkurl{proof/Global-links.md} & \ref{src:Global-links} \\
Average Secondary Tags in the Largest Initial Ordinary Pairs & \nolinkurl{proof/Heavy-primary-pairs.md} & \ref{src:Heavy-primary-pairs} \\
Pressure and Parity at Height 11.15 & \nolinkurl{proof/Height-1115.md} & \ref{src:Height-1115} \\
Marked-Path Transfer at Height 11.60 & \nolinkurl{proof/Height-116-path.md} & \ref{src:Height-116-path} \\
Pressure and Receiver Estimates at Height 11.60 & \nolinkurl{proof/Height-116.md} & \ref{src:Height-116} \\
Relative Physical Reserve and the Split Scalar Handoff & \nolinkurl{proof/Height-123.md} & \ref{src:Height-123} \\
The Genuine Second Shorter Scalar Row & \nolinkurl{proof/Height-13.md} & \ref{src:Height-13} \\
First Shorter Scalar and Endpoint Transfer & \nolinkurl{proof/Height-134.md} & \ref{src:Height-134} \\
Rejoin the Actual Endpoint Exposure at Height Fourteen & \nolinkurl{proof/Height-14.md} & \ref{src:Height-14} \\
A Slot Floor for the Signed Loss at Height Fifteen & \nolinkurl{proof/Height-15.md} & \ref{src:Height-15} \\
Pricing Pressure at Its Normal Capacity, Height Sixteen & \nolinkurl{proof/Height-16.md} & \ref{src:Height-16} \\
Summed Secondary Incidences at Height Seventeen & \nolinkurl{proof/Height-17.md} & \ref{src:Height-17} \\
One Incoming Equation at Height Eighteen & \nolinkurl{proof/Height-18.md} & \ref{src:Height-18} \\
Absorb the Incoming Transition at Height Nineteen & \nolinkurl{proof/Height-19.md} & \ref{src:Height-19} \\
Two-hole Transfer at Height 20 & \nolinkurl{proof/Height-20.md} & \ref{src:Height-20} \\
Reviving the Signed Normal Pressure at the Two-hole Heights & \nolinkurl{proof/Height-22.md} & \ref{src:Height-22} \\
Height 23: Ordinary Credits and Low Lists at X=7 & \nolinkurl{proof/Height-23-low-x7.md} & \ref{src:Height-23-low-x7} \\
The Thinner Physical Coloring at Height 23 & \nolinkurl{proof/Height-23.md} & \ref{src:Height-23} \\
Height 24: Ordinary Low Lists at X=7 & \nolinkurl{proof/Height-24-low-x7.md} & \ref{src:Height-24-low-x7} \\
Scalar Transfer at Height 24 & \nolinkurl{proof/Height-24.md} & \ref{src:Height-24} \\
Height 25: Ordinary Low Lists at X=7 & \nolinkurl{proof/Height-25-low-x7.md} & \ref{src:Height-25-low-x7} \\
Conditional Ordinary Matching at Height 26 & \nolinkurl{proof/Height-26-credits.md} & \ref{src:Height-26-credits} \\
Height 26: Small Ordinary Lists at X=8 & \nolinkurl{proof/Height-26-low-x8.md} & \ref{src:Height-26-low-x8} \\
The Two Lower Scalar Rows and Actual Charged Leaves & \nolinkurl{proof/Height-26.md} & \ref{src:Height-26} \\
Separate Physical Pressure from the Ordinary Slot Tolerance & \nolinkurl{proof/Height-27.md} & \ref{src:Height-27} \\
Stopped Charges and Marked Receivers at Height 28 & \nolinkurl{proof/Height-28.md} & \ref{src:Height-28} \\
One Lower Hub Height, with the Same Saturation-free Geometry & \nolinkurl{proof/Height-seven.md} & \ref{src:Height-seven} \\
Separate Host Balls and Weight the Old Proposals & \nolinkurl{proof/Host-balls.md} & \ref{src:Host-balls} \\
Restore Normalized Pin Averages at Their Ideal Mass & \nolinkurl{proof/Ideal-pin.md} & \ref{src:Ideal-pin} \\
A Projection Charged to a Uniform Output Index & \nolinkurl{proof/Indexed-drift.md} & \ref{src:Indexed-drift} \\
Track Induced Lists at High Ordinary Orders & \nolinkurl{proof/Induced-lists.md} & \ref{src:Induced-lists} \\
Independent Inhomogeneous Raw Edges at the Paired Path Entrance & \nolinkurl{proof/Inhomogeneous-paired-entry.md} & \ref{src:Inhomogeneous-paired-entry} \\
Interior Occupancy Is Nearly Constant & \nolinkurl{proof/Interior-occupancy.md} & \ref{src:Interior-occupancy} \\
Signed and Actual Repair Tests on the Small Group (J1-small-support) & \nolinkurl{proof/J1-small-support.md} & \ref{src:J1-small-support} \\
Joint Laws for Pins and Ordinary Vertices (Joint-pins) & \nolinkurl{proof/Joint-pins.md} & \ref{src:Joint-pins} \\
Exceptional Finishing at the Larger Core Scale & \nolinkurl{proof/Large-exceptional-finish.md} & \ref{src:Large-exceptional-finish} \\
The Prescribed Paths with Stock at the Larger P Stocks & \nolinkurl{proof/Large-stock-path.md} & \ref{src:Large-stock-path} \\
The Ordinary Clock with a Larger Physical Allowance & \nolinkurl{proof/Larger-allowance.md} & \ref{src:Larger-allowance} \\
A Third Conditional P Stock at & \nolinkurl{proof/Larger-P-stock-36.md} & \ref{src:Larger-P-stock-36} \\
A Second P-only Stock Increase with the Same Core Threshold & \nolinkurl{proof/Larger-P-stock-37.md} & \ref{src:Larger-P-stock-37} \\
A Larger Path Reserve at the Same Global Stock & \nolinkurl{proof/Larger-P-stock.md} & \ref{src:Larger-P-stock} \\
Regular Blocks with a Broader Sampling Range & \nolinkurl{proof/Larger-regular-41.md} & \ref{src:Larger-regular-41} \\
Wider Sampled Tiles at the Stock & \nolinkurl{proof/Larger-regular-43.md} & \ref{src:Larger-regular-43} \\
Regular Tiles for the Enlarged Exceptional Stock & \nolinkurl{proof/Larger-regular-45.md} & \ref{src:Larger-regular-45} \\
Charge Owner Conflicts Only in the Receiving Pool & \nolinkurl{proof/Larger-regular.md} & \ref{src:Larger-regular} \\
Average the Late Attachment Instead of Cutting High Spines & \nolinkurl{proof/Late-secondary.md} & \ref{src:Late-secondary} \\
A Fixed-neighborhood Cap on Ordinary Assignments & \nolinkurl{proof/Link-neighborhood-cap.md} & \ref{src:Link-neighborhood-cap} \\
Preserve the Live Free Sets While Correcting the Discrepancy & \nolinkurl{proof/Live-free.md} & \ref{src:Live-free} \\
Stage G at a Smaller Size by Local Vacancy Observations & \nolinkurl{proof/Local-greedy-G.md} & \ref{src:Local-greedy-G} \\
Local Attachment-Weighted Credits & \nolinkurl{proof/Local-heavy-credits.md} & \ref{src:Local-heavy-credits} \\
Local Separation in the Ordinary Tree Law & \nolinkurl{proof/Local-messages.md} & \ref{src:Local-messages} \\
Use the Low-child Kernel and the High-child Slot Separately & \nolinkurl{proof/Low-child.md} & \ref{src:Low-child} \\
Local Matching at Heights 28 and 27 & \nolinkurl{proof/Low-height-credits.md} & \ref{src:Low-height-credits} \\
Old Primaries at the Paired Heights & \nolinkurl{proof/Low-old-roles.md} & \ref{src:Low-old-roles} \\
Thinner Lists Below Height Twenty-nine & \nolinkurl{proof/Lower-order-lists.md} & \ref{src:Lower-order-lists} \\
A Marginal-weighted Overlap Score & \nolinkurl{proof/Marginal-overlap.md} & \ref{src:Marginal-overlap} \\
A3 by the Real Designated Row, Not by Unfiltered Graph Distance & \nolinkurl{proof/Marked-A3-entry.md} & \ref{src:Marked-A3-entry} \\
Charge by the Pairs Inside a Marked Assignment & \nolinkurl{proof/Marked-pairs.md} & \ref{src:Marked-pairs} \\
From Masked Fractional Endpoint Loads to Exact Assignment & \nolinkurl{proof/Masked-endpoints.md} & \ref{src:Masked-endpoints} \\
Mask the One-hole Lists Before the Ordinary Matching & \nolinkurl{proof/Masked-relative-paired-entry.md} & \ref{src:Masked-relative-paired-entry} \\
Charge Actual Atom Mass at Paired Exits & \nolinkurl{proof/Mass-exits.md} & \ref{src:Mass-exits} \\
Relative Path Accuracy from Matched Spokes & \nolinkurl{proof/Matched-spokes.md} & \ref{src:Matched-spokes} \\
Four Weighted Extension Steps at Height Eighteen & \nolinkurl{proof/Matching-eighteen.md} & \ref{src:Matching-eighteen} \\
A Weighted High Moment for Two Short Extensions & \nolinkurl{proof/Matching-nineteen.md} & \ref{src:Matching-nineteen} \\
Use the Secondary Incidence Sum at Height Seventeen & \nolinkurl{proof/Matching-seventeen.md} & \ref{src:Matching-seventeen} \\
Ordinary Matching for the Two-hole Comparison & \nolinkurl{proof/Matching-six.md} & \ref{src:Matching-six} \\
Two-hole Ordinary Matching with Shorter Atoms & \nolinkurl{proof/Matching-twenty-one.md} & \ref{src:Matching-twenty-one} \\
Height 20: Ordinary and Two-hole Matching Inputs at X=6 & \nolinkurl{proof/Matching-twenty.md} & \ref{src:Matching-twenty} \\
Paired Public Protections on One Class of Path Rows & \nolinkurl{proof/Mate-pilots.md} & \ref{src:Mate-pilots} \\
Basic Hit Tests: Charge the Second Direct Factor Only at Meetings & \nolinkurl{proof/Meeting-basic-stops.md} & \ref{src:Meeting-basic-stops} \\
Mixed Active and Exceptional Guests & \nolinkurl{proof/Mixed.md} & \ref{src:Mixed} \\
Divide Each Stopped Modifier by a Common Smaller Ceiling & \nolinkurl{proof/Moderate-stops.md} & \ref{src:Moderate-stops} \\
Status Lists with Moving Ceilings & \nolinkurl{proof/Moving-ceiling.md} & \ref{src:Moving-ceiling} \\
Reuse the Raw Graph As the Source of Auxiliary Colours & \nolinkurl{proof/Mutable-Q.md} & \ref{src:Mutable-Q} \\
Mutable Protection for Distinct-parent Leaves & \nolinkurl{proof/Mutable-S.md} & \ref{src:Mutable-S} \\
Near safe pairs with larger donor pools & \nolinkurl{proof/Near-safe-pairs.md} & \ref{src:Near-safe-pairs} \\
Rearrangeable Network for Exact Completion & \nolinkurl{proof/Network-absorber-G.md} & \ref{src:Network-absorber-G} \\
Direct Links Using Ordinary Edges & \nolinkurl{proof/Normal-directs.md} & \ref{src:Normal-directs} \\
Normalize the Stopped Coefficients and Charge Only an Attached Position & \nolinkurl{proof/Normalized-stops.md} & \ref{src:Normalized-stops} \\
Old Primaries Without Auxiliary Hubs & \nolinkurl{proof/Old-primary.md} & \ref{src:Old-primary} \\
An Optional Backup Slot Before the Ordinary Matching & \nolinkurl{proof/Optional-slot.md} & \ref{src:Optional-slot} \\
Orientation of the Physical Blocks & \nolinkurl{proof/Orientation.md} & \ref{src:Orientation} \\
Only the Original Hubs Need a Pin Law & \nolinkurl{proof/Original-hubs.md} & \ref{src:Original-hubs} \\
Spectral Correction of the Ordinary Matching & \nolinkurl{proof/Orthogonal-clock.md} & \ref{src:Orthogonal-clock} \\
Effective Trial Counts at Hubs & \nolinkurl{proof/Own-size.md} & \ref{src:Own-size} \\
A Closed Envelope for the Path Route Through F & \nolinkurl{proof/P-through-F.md} & \ref{src:P-through-F} \\
Pair Moments Instead of the Maximum Mark Size & \nolinkurl{proof/Pair-moments.md} & \ref{src:Pair-moments} \\
Charging Exceptional Active Pairs Only at Their Common New Position & \nolinkurl{proof/Pair-types.md} & \ref{src:Pair-types} \\
One- and Two-hole Tests Via a Backward Payment & \nolinkurl{proof/Pair-vacancies.md} & \ref{src:Pair-vacancies} \\
Paired Raw Slots: Stock, Tilt and Bulk Transfer & \nolinkurl{proof/Paired-bulk.md} & \ref{src:Paired-bulk} \\
No Dyadic Hub Selection: Paired Exits Along the Original Hull & \nolinkurl{proof/Paired-exits.md} & \ref{src:Paired-exits} \\
Matching Triangles to Guest Requests & \nolinkurl{proof/Paired-fibres.md} & \ref{src:Paired-fibres} \\
Height 32 for the Two Raw Laws & \nolinkurl{proof/Paired-height.md} & \ref{src:Paired-height} \\
Paired P Stock: a Conditional 4,900-decade Local Floor & \nolinkurl{proof/Paired-path-4900.md} & \ref{src:Paired-path-4900} \\
Paired Raw Masks in the Long-path Rows & \nolinkurl{proof/Paired-path-entrance.md} & \ref{src:Paired-path-entrance} \\
The Paired Entrance at Heights 30 and 29 & \nolinkurl{proof/Paired-small-heights.md} & \ref{src:Paired-small-heights} \\
The Parity Argument Does Not Require & \nolinkurl{proof/Parity-scale.md} & \ref{src:Parity-scale} \\
The Height 12.3 Path Finish Uses the Same Local A-G Proof & \nolinkurl{proof/Path-123-handoff.md} & \ref{src:Path-123-handoff} \\
Outer Path Completion with Order-Four Supports & \nolinkurl{proof/Path-2340-AF.md} & \ref{src:Path-2340-AF} \\
Charge an Internal Repair Edge Only at Compatible Anchors: A-F at & \nolinkurl{proof/Path-2530-AF.md} & \ref{src:Path-2530-AF} \\
Match the Local Path Floor to the Existing Terminal Network & \nolinkurl{proof/Path-2708-AF.md} & \ref{src:Path-2708-AF} \\
Bounded Paths at on the Actual Thick Paired Stock & \nolinkurl{proof/Path-2850-AF.md} & \ref{src:Path-2850-AF} \\
Direct C Scales and Bounded Paths at & \nolinkurl{proof/Path-3080-AF.md} & \ref{src:Path-3080-AF} \\
The Relative Entrance and A-F at & \nolinkurl{proof/Path-3360-AF.md} & \ref{src:Path-3360-AF} \\
Reserved Whole-path Proposals for A-F at & \nolinkurl{proof/Path-3584-AF.md} & \ref{src:Path-3584-AF} \\
A-F at with Degree-four Vacancy Tests & \nolinkurl{proof/Path-3808-AF.md} & \ref{src:Path-3808-AF} \\
A Conditional Local Path Floor at & \nolinkurl{proof/Path-4032.md} & \ref{src:Path-4032} \\
Reserve and Parity Correction & \nolinkurl{proof/Path-AB.md} & \ref{src:Path-AB} \\
Prescribed-Path Completion & \nolinkurl{proof/Path-case.md} & \ref{src:Path-case} \\
Matching for Prescribed Paths & \nolinkurl{proof/Path-PN.md} & \ref{src:Path-PN} \\
Density Corrections for the Path Reservoir & \nolinkurl{proof/Path-tilt.md} & \ref{src:Path-tilt} \\
Two Deviation Scales for the Same Pin Exposure & \nolinkurl{proof/Pin-deviations.md} & \ref{src:Pin-deviations} \\
Entrance Estimates for Separated Attachments & \nolinkurl{proof/Pin-entrances.md} & \ref{src:Pin-entrances} \\
Pin Projections After Late-attachment Averaging & \nolinkurl{proof/Pin-projections.md} & \ref{src:Pin-projections} \\
Record the Atom and the Occupied Positions at High Orders & \nolinkurl{proof/Position-induced.md} & \ref{src:Position-induced} \\
Matching with Tracked Potentials & \nolinkurl{proof/Potential-nibble.md} & \ref{src:Potential-nibble} \\
Ordinary Matching with Predictable Backup Incidence & \nolinkurl{proof/Predictable-repair.md} & \ref{src:Predictable-repair} \\
List Estimates for the Spectrally Corrected Matching & \nolinkurl{proof/Projected-lists.md} & \ref{src:Projected-lists} \\
Count Only Proposals Whose Atom Survived & \nolinkurl{proof/Proposal-survival.md} & \ref{src:Proposal-survival} \\
A Provisional Size Floor for the Merged Matchings & \nolinkurl{proof/Provisional-floor.md} & \ref{src:Provisional-floor} \\
Public Tests and the Ex-post Forbidden Relation & \nolinkurl{proof/Public-tests.md} & \ref{src:Public-tests} \\
Quadratic Pilot and Exceptional Message Steps & \nolinkurl{proof/Quadratic-pilot.md} & \ref{src:Quadratic-pilot} \\
Quantitative Matching with Tracked Potentials & \nolinkurl{proof/Quantitative-potential-nibble.md} & \ref{src:Quantitative-potential-nibble} \\
Rare Unit Credits on the Actual Designated Positions & \nolinkurl{proof/Rare-endpoint-credits.md} & \ref{src:Rare-endpoint-credits} \\
Signed Accuracy for Rare Marked Slots & \nolinkurl{proof/Rare-marked-slots.md} & \ref{src:Rare-marked-slots} \\
An Upper Test for Rare Physical Spending in the Ordinary Matching & \nolinkurl{proof/Rare-physical-spending.md} & \ref{src:Rare-physical-spending} \\
The Actual Lower Marked Row at Height & \nolinkurl{proof/Raw-lower-123.md} & \ref{src:Raw-lower-123} \\
Slot Witnesses on the Raw Physical Repairs & \nolinkurl{proof/Raw-slot-witness.md} & \ref{src:Raw-slot-witness} \\
Keep the Shadow at Raw Spokes & \nolinkurl{proof/Raw-spoke-geometry.md} & \ref{src:Raw-spoke-geometry} \\
Use Real Path Ranks and the Actual Absorber Budget at Stock 43 & \nolinkurl{proof/Real-rank-path.md} & \ref{src:Real-rank-path} \\
Realized Layers: Replacing the Exponential Pin Radius & \nolinkurl{proof/Realized-layers.md} & \ref{src:Realized-layers} \\
Charge the Backup Slot Only Where It Is Offered & \nolinkurl{proof/Receiver-27.md} & \ref{src:Receiver-27} \\
A Shorter Ordinary Matching at the Reduced Atom Rank & \nolinkurl{proof/Reduced-rank.md} & \ref{src:Reduced-rank} \\
Spoke and Backup Comparisons with Direct Averaging of the Late Attachment & \nolinkurl{proof/Reduced-spokes.md} & \ref{src:Reduced-spokes} \\
Relative Inheritance in G & \nolinkurl{proof/Relative-G.md} & \ref{src:Relative-G} \\
Relative Neighborhood Costs for the Initial Path Graph & \nolinkurl{proof/Relative-neighborhoods.md} & \ref{src:Relative-neighborhoods} \\
Relative Mixed Physical Tests at the Paired Path Entrance & \nolinkurl{proof/Relative-paired-entry.md} & \ref{src:Relative-paired-entry} \\
Relative vacancy tests for the explicit path packing & \nolinkurl{proof/Relative-Path-PN.md} & \ref{src:Relative-Path-PN} \\
Relative Pressure in Path Placement & \nolinkurl{proof/Relative-pressure.md} & \ref{src:Relative-pressure} \\
C: Rescaling the Aggregate Stock Without Changing the Packing Criterion & \nolinkurl{proof/Rescaled-C.md} & \ref{src:Rescaled-C} \\
Restore the Actual Factors of a Comparison & \nolinkurl{proof/Restored-factors.md} & \ref{src:Restored-factors} \\
Restricted Reserve and Parity Tests & \nolinkurl{proof/Restricted-AB.md} & \ref{src:Restricted-AB} \\
Use the Retained Test Floor in the Parity Clipping Budget & \nolinkurl{proof/Retained-parity-clipping.md} & \ref{src:Retained-parity-clipping} \\
An Asymmetric Fourth Level for Ordinary Matching & \nolinkurl{proof/Rigid-four.md} & \ref{src:Rigid-four} \\
A Second Sparse Level for the Survival-dependent Matching & \nolinkurl{proof/Rigid-six.md} & \ref{src:Rigid-six} \\
Put the Extra Prohibition on the Pin Role, Not on the Token & \nolinkurl{proof/Role-local.md} & \ref{src:Role-local} \\
Whole-Run Matching for Leaf Completion & \nolinkurl{proof/S-whole-run.md} & \ref{src:S-whole-run} \\
Basic and Grouped Scalar Checks at Height 29 & \nolinkurl{proof/Scalar-29.md} & \ref{src:Scalar-29} \\
Sum the Actual Secondary Factors in the Message Errors & \nolinkurl{proof/Secondary-messages.md} & \ref{src:Secondary-messages} \\
Keeping the Incidence and Pressure Charges Separate & \nolinkurl{proof/Separate-charges.md} & \ref{src:Separate-charges} \\
The Stripped Denominator and Adjacent Prescriptions at Height Nineteen & \nolinkurl{proof/Separate-denominators.md} & \ref{src:Separate-denominators} \\
Separate Shadow Slots & \nolinkurl{proof/Separate-shadow.md} & \ref{src:Separate-shadow} \\
Sequential Backup of the Missed Atoms & \nolinkurl{proof/Sequential-backup.md} & \ref{src:Sequential-backup} \\
Smaller Path Scales by Sequential Backup and Relative Tests & \nolinkurl{proof/Sequential-paths.md} & \ref{src:Sequential-paths} \\
Direct Edges from the Shared Ordinary Colour & \nolinkurl{proof/Shared-direct.md} & \ref{src:Shared-direct} \\
Promotion of Short Bridges & \nolinkurl{proof/Short-bridges.md} & \ref{src:Short-bridges} \\
Shorter C Stock at the Enlarged Far-donor Scale & \nolinkurl{proof/Short-C-stock.md} & \ref{src:Short-C-stock} \\
Shorter Exit and Scalar Estimates & \nolinkurl{proof/Short-exit-estimates.md} & \ref{src:Short-exit-estimates} \\
Shorter Decimal Inputs for Host-ball Geometry & \nolinkurl{proof/Short-height.md} & \ref{src:Short-height} \\
Short Local Pin Rounding and a Smaller Bulk Envelope & \nolinkurl{proof/Short-locality.md} & \ref{src:Short-locality} \\
Short-message Geometry at Order & \nolinkurl{proof/Short-message.md} & \ref{src:Short-message} \\
Short Projection Scales & \nolinkurl{proof/Short-projection.md} & \ref{src:Short-projection} \\
Shorter Exposure and Predictable Repair: Two Endgame Rows & \nolinkurl{proof/Short-repair-spokes.md} & \ref{src:Short-repair-spokes} \\
Shorter Stopping with the Rigid Fourth Level & \nolinkurl{proof/Short-rigid.md} & \ref{src:Short-rigid} \\
A Shorter First Separator Scale & \nolinkurl{proof/Short-separators.md} & \ref{src:Short-separators} \\
Spokes at the Shorter Link and Precision Scales & \nolinkurl{proof/Short-spokes.md} & \ref{src:Short-spokes} \\
Exact C Finishing with Fewer Selected Leaves and an Exact Row Total & \nolinkurl{proof/Short-stock-87.md} & \ref{src:Short-stock-87} \\
A Single Step-price Bound in Two Shorter Clocks & \nolinkurl{proof/Shorter-clocks.md} & \ref{src:Shorter-clocks} \\
Real Secondary Spending and Rare Marked Columns at Height Thirteen & \nolinkurl{proof/Shorter-companions.md} & \ref{src:Shorter-companions} \\
Matching Through a Shorter Final Epoch & \nolinkurl{proof/Shorter-epoch.md} & \ref{src:Shorter-epoch} \\
Shorter Local P Size at T=55 & \nolinkurl{proof/Shorter-fifty-five-path.md} & \ref{src:Shorter-fifty-five-path} \\
Exits that control the side neighbours of a meeting & \nolinkurl{proof/Side-exits.md} & \ref{src:Side-exits} \\
Stopped Scalar Tests at the Side-root Scales & \nolinkurl{proof/Side-root-stops.md} & \ref{src:Side-root-stops} \\
Two Grouped Accuracies and Signed Slot Probes at Height 22 & \nolinkurl{proof/Signed-probes.md} & \ref{src:Signed-probes} \\
Signed Tests under Single-Event Sampling & \nolinkurl{proof/Single-event-tests.md} & \ref{src:Single-event-tests} \\
A Single Test in the Ordinary Matching & \nolinkurl{proof/Single-observable.md} & \ref{src:Single-observable} \\
A Sliding Threshold for Original Hubs & \nolinkurl{proof/Sliding-hubs.md} & \ref{src:Sliding-hubs} \\
Direct Path-size Comparison for Smaller Stocks & \nolinkurl{proof/Small-paths.md} & \ref{src:Small-paths} \\
A Smaller True Auxiliary Reciprocal at Height 23 & \nolinkurl{proof/Smaller-auxiliary.md} & \ref{src:Smaller-auxiliary} \\
Floor for the Actual Matching and Exposure Estimates & \nolinkurl{proof/Smaller-floor.md} & \ref{src:Smaller-floor} \\
Position Induction at the Smaller Ranks & \nolinkurl{proof/Smaller-position.md} & \ref{src:Smaller-position} \\
Two Smaller Local Prescribed-path Orders & \nolinkurl{proof/Smaller-stock-paths.md} & \ref{src:Smaller-stock-paths} \\
Preservation of Triangle Projection Estimates & \nolinkurl{proof/Smooth-G.md} & \ref{src:Smooth-G} \\
Sparse Final-edge Indexing Gives Stage G at & \nolinkurl{proof/Sparse-final-G-3808.md} & \ref{src:Sparse-final-G-3808} \\
The Localized Unit Ceiling and One More Sparse List & \nolinkurl{proof/Sparse-four.md} & \ref{src:Sparse-four} \\
Separate far donor pools for the large secondary roles & \nolinkurl{proof/Split-far-donors.md} & \ref{src:Split-far-donors} \\
Two Ordinary Rates with a Common Height & \nolinkurl{proof/Split-rates-123.md} & \ref{src:Split-rates-123} \\
Separate the Allowed Credit Deviation from the Proposal Rate & \nolinkurl{proof/Split-rates.md} & \ref{src:Split-rates} \\
Paired Masks and Parity Multiplicity & \nolinkurl{proof/Spokes-36.md} & \ref{src:Spokes-36} \\
Separate the Kernel Margin from the Number of Terminal Leaves & \nolinkurl{proof/Spokes-37.md} & \ref{src:Spokes-37} \\
An Enlarged P Protection Allowance at the Original Core Threshold & \nolinkurl{proof/Spokes-38.md} & \ref{src:Spokes-38} \\
Spokes with the Direct Core Stock and Shorter Geometry & \nolinkurl{proof/Spokes-39.md} & \ref{src:Spokes-39} \\
Spoke Transfers with the Compensated Basic Tolerance & \nolinkurl{proof/Spokes-41.md} & \ref{src:Spokes-41} \\
Entrance Comparisons at Stock & \nolinkurl{proof/Spokes-43.md} & \ref{src:Spokes-43} \\
Spoke Comparisons on the Stock & \nolinkurl{proof/Spokes-45.md} & \ref{src:Spokes-45} \\
Spokes at Order & \nolinkurl{proof/Spokes-50.md} & \ref{src:Spokes-50} \\
Pairing the Host Vertices & \nolinkurl{proof/Stage-C.md} & \ref{src:Stage-C} \\
Embedding the Outer Segments & \nolinkurl{proof/Stage-D.md} & \ref{src:Stage-D} \\
Embedding the Seven-Edge Requests & \nolinkurl{proof/Stage-E.md} & \ref{src:Stage-E} \\
Balancing the Three Physical Blocks & \nolinkurl{proof/Stage-F.md} & \ref{src:Stage-F} \\
Calibrating Both Large-stock Branches & \nolinkurl{proof/Stock-family.md} & \ref{src:Stock-family} \\
Direct Finite P Stages at Stock T=55 & \nolinkurl{proof/Stock-fifty-five-path.md} & \ref{src:Stock-fifty-five-path} \\
Local P Endgame at Stock & \nolinkurl{proof/Stock-fifty-two-path.md} & \ref{src:Stock-fifty-two-path} \\
Conditional Prescribed-path Order at Stock & \nolinkurl{proof/Stock-forty-five-path.md} & \ref{src:Stock-forty-five-path} \\
Conditional Local-path Calibration at Stock & \nolinkurl{proof/Stock-forty-nine-path.md} & \ref{src:Stock-forty-nine-path} \\
Local P with Tightened F Stock at & \nolinkurl{proof/Stock-forty-one-path.md} & \ref{src:Stock-forty-one-path} \\
Conditional Local-path Calibration at Stock & \nolinkurl{proof/Stock-forty-seven-path.md} & \ref{src:Stock-forty-seven-path} \\
Conditional Local Path Calibration at Stock & \nolinkurl{proof/Stock-forty-three-path.md} & \ref{src:Stock-forty-three-path} \\
Weight the Two Matching Exposures by Their Actual Test Support & \nolinkurl{proof/Support-weighted-exposure.md} & \ref{src:Support-weighted-exposure} \\
Terminal Path Completion in the Unbounded Range & \nolinkurl{proof/T36-path-7800.md} & \ref{src:T36-path-7800} \\
The T36-equivalent Path Floor at 8,050 Decades & \nolinkurl{proof/T36-path-8050.md} & \ref{src:T36-path-8050} \\
Effective Stage G with Telescoping Projections & \nolinkurl{proof/Telescoping-G.md} & \ref{src:Telescoping-G} \\
Network Absorption with Capped Reuse & \nolinkurl{proof/Tested-hub-G-2530.md} & \ref{src:Tested-hub-G-2530} \\
Local Path Order 4,480 and the Smaller-rank Spending Test & \nolinkurl{proof/Thicker-path-4480.md} & \ref{src:Thicker-path-4480} \\
A Conditional 4,500-decade Local Path Floor & \nolinkurl{proof/Thicker-path-4500.md} & \ref{src:Thicker-path-4500} \\
Paired Terminal Handoff with the Thicker Stock & \nolinkurl{proof/Thicker-path-stock-entry.md} & \ref{src:Thicker-path-stock-entry} \\
Degree Balance with a Larger Path Reservoir & \nolinkurl{proof/Thicker-path-stock-F.md} & \ref{src:Thicker-path-stock-F} \\
Charge the First Signed Exposure to Marked Support & \nolinkurl{proof/Thin-signed-exposure.md} & \ref{src:Thin-signed-exposure} \\
A Thinner Rank for the Paired Matching & \nolinkurl{proof/Thinner-rank.md} & \ref{src:Thinner-rank} \\
Three Pin Accuracies Instead of One & \nolinkurl{proof/Three-accuracies.md} & \ref{src:Three-accuracies} \\
Three Separate Public Scales at Height 26 & \nolinkurl{proof/Three-scales.md} & \ref{src:Three-scales} \\
Marked-Path Transfer at Height 11.15 & \nolinkurl{proof/Ticks-path-1115.md} & \ref{src:Ticks-path-1115} \\
Separate Geometric Exclusions from Normal-color Exclusions & \nolinkurl{proof/Tiered-projection.md} & \ref{src:Tiered-projection} \\
Three-step Pilot Separation and a Linear Dependence on the Hub Exponent & \nolinkurl{proof/Tight-geometry.md} & \ref{src:Tight-geometry} \\
A Smaller G Base Without Changing Its Matching & \nolinkurl{proof/Tighter-G-floor.md} & \ref{src:Tighter-G-floor} \\
An Local Order for the Enlarged P Stock & \nolinkurl{proof/Tighter-P-floor.md} & \ref{src:Tighter-P-floor} \\
Actual Marked Upper and Secondary Tests with Split Rates & \nolinkurl{proof/Tighter-rows.md} & \ref{src:Tighter-rows} \\
Separate Full-token Losses from Entrance-role Losses & \nolinkurl{proof/Token-roles.md} & \ref{src:Token-roles} \\
Carry Only the Index and Guest Tests That G Consumes & \nolinkurl{proof/Total-order.md} & \ref{src:Total-order} \\
Tree Messages Instead of a Full-tuple Supremum & \nolinkurl{proof/Tree-messages.md} & \ref{src:Tree-messages} \\
A Larger Surplus and the True Tagged Cost at Height Twenty & \nolinkurl{proof/True-tagged-cost.md} & \ref{src:True-tagged-cost} \\
Smaller A-B Error Cost: Trim Within the Tested Support & \nolinkurl{proof/Tuned-AB.md} & \ref{src:Tuned-AB} \\
C: Larger Aggregate Window by a Strong Forest Coloring and Explicit Rescaling & \nolinkurl{proof/Tuned-C.md} & \ref{src:Tuned-C} \\
A Smaller Stage D Interface & \nolinkurl{proof/Tuned-D.md} & \ref{src:Tuned-D} \\
Scaled Reserves and a Smaller Stage E Tolerance Loss & \nolinkurl{proof/Tuned-E.md} & \ref{src:Tuned-E} \\
A Larger Correction Stock at F & \nolinkurl{proof/Tuned-F.md} & \ref{src:Tuned-F} \\
Two Credit Tolerances for the Ordinary Matching & \nolinkurl{proof/Two-epochs.md} & \ref{src:Two-epochs} \\
Aggregate-core Stock & \nolinkurl{proof/Two-tier-49.md} & \ref{src:Two-tier-49} \\
Aggregate-core Stock & \nolinkurl{proof/Two-tier-52.md} & \ref{src:Two-tier-52} \\
Two-tier Core Threshold with Both Directions of Pair Damage Capped & \nolinkurl{proof/Two-tier-55.md} & \ref{src:Two-tier-55} \\
Two Distinct Core Thresholds and Local Pair Damage & \nolinkurl{proof/Two-tier.md} & \ref{src:Two-tier} \\
Separate Basic and Grouped Tolerances in the Stopped Tests & \nolinkurl{proof/Two-tolerance-stops.md} & \ref{src:Two-tolerance-stops} \\
Two Sparse Triangle Types & \nolinkurl{proof/Two-triangles.md} & \ref{src:Two-triangles} \\
The Unweighted Link Precursor at Height 21 & \nolinkurl{proof/Unweighted-links.md} & \ref{src:Unweighted-links} \\
Linear Leaf Allocation & \nolinkurl{proof/Variable-linear.md} & \ref{src:Variable-linear} \\
Nested Triangle Completion & \nolinkurl{proof/Vortex.md} & \ref{src:Vortex} \\
Slot-weighted Real Spokes for the Second Shorter Clock & \nolinkurl{proof/Weighted-chronology.md} & \ref{src:Weighted-chronology} \\
Charge Erased Winners by Weight Rather Than the Largest Possible Weight & \nolinkurl{proof/Weighted-erasure.md} & \ref{src:Weighted-erasure} \\
Integrate the Excess Survival Against the Active Mass & \nolinkurl{proof/Weighted-excess.md} & \ref{src:Weighted-excess} \\
Match the Uncovered Guest Mass, Not Just Its Number of Atoms & \nolinkurl{proof/Weighted-mass.md} & \ref{src:Weighted-mass} \\
Weight the Old Prohibitions Before Taking Suprema & \nolinkurl{proof/Weighted-old-balls.md} & \ref{src:Weighted-old-balls} \\
Weighted Projection of the Raw Exposure & \nolinkurl{proof/Weighted-projection.md} & \ref{src:Weighted-projection} \\
Reach by the excluded weight over the whole witness set & \nolinkurl{proof/Weighted-reach.md} & \ref{src:Weighted-reach} \\
Preserve the Common Mass in Spoke Comparisons & \nolinkurl{proof/Weighted-spokes.md} & \ref{src:Weighted-spokes} \\
Whole-run Active Credit for the Ordinary Atom Matching & \nolinkurl{proof/Whole-credit.md} & \ref{src:Whole-credit} \\
Whole-Run Matching for Path Completion & \nolinkurl{proof/Whole-paths.md} & \ref{src:Whole-paths} \\
Baseline Regular Blocks with Wider Tiles & \nolinkurl{proof/Wide-blocks.md} & \ref{src:Wide-blocks} \\
Baseline Donor Palettes with Wider Blocks & \nolinkurl{proof/Wide-donor.md} & \ref{src:Wide-donor} \\
Larger Block Widths with a Separated High-vertex Charge & \nolinkurl{proof/Wider-downstream.md} & \ref{src:Wider-downstream} \\
A Wider Input Window for Effective Stage G & \nolinkurl{proof/Wider-G.md} & \ref{src:Wider-G} \\
A Larger Trim and a Masked One-edge Loss & \nolinkurl{proof/Wider-masked-entry.md} & \ref{src:Wider-masked-entry} \\
Relative Raw Losses During Genuine Repairs & \nolinkurl{proof/Witnessed-repairs.md} & \ref{src:Witnessed-repairs} \\
The X12 Basic Scalar, with the Actual Old Direct Ranges & \nolinkurl{proof/X12-basic-scalar.md} & \ref{src:X12-basic-scalar} \\

\bottomrule
\end{longtable}
}
\subsection{Historical audit snapshots and archive-only material}
The independent aggregate-core audit records the following SHA-256
digests for the particular earlier snapshots it examined. These are
historical digests, not new checksums for the present \TeX\ source.
\begin{description}
\item[Aggregate-core.md] \nolinkurl{1d162a8dbd37a6d92491b7f2815ff7a4eb27e1f10ec4672d3c7be171898bf2bc}
\item[Mixed.md] \nolinkurl{f57d645bf658d409990a3979702025743d87b35b13dac36abe5c9733971e468b}
\item[Variable-linear.md] \nolinkurl{a586bda4e25be3c86af156b9e82fda10259a8802817989bfe59764fd175352fc}
\end{description}
Historical executable checks, examples, archive metadata, and the
separate Lean files are not reproduced here. They are not used as
proofs for the cutoff in Theorem~\ref{thm:sharp-candidate}. Archival
index text may name them for context; no such item is a required
local file for this document. Published mathematical inputs retain
their citations and public links.